\documentclass[12pt,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{imakeidx}%
\usepackage{environ}
\PassOptionsToPackage{hypertexnames=false}{hyperref}
\makeatletter

\usepackage{lmodern}
\usepackage[sc]{mathpazo}
\usepackage{bm}
\usepackage{microtype}
\microtypesetup{stretch=15,shrink=15}

\usepackage{geometry}
\allowdisplaybreaks[2]

\usepackage{enumitem}
\setlist{topsep=4pt plus 2pt minus 1pt,itemsep=2pt plus 1pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.5em}
\setlist[enumerate]{leftmargin=2em}

\usepackage[newparttoc]{titlesec}
\usepackage{titletoc,fancyhdr}

\newcommand{\trilogy@spacedsc}[1]{{\scshape\textls[90]{\MakeLowercase{#1}}}}
\newcommand{\trilogy@headpar}{\rightskip=0pt plus 0.5\hsize\relax
  \parfillskip=0pt plus 0.5\hsize\relax\hyphenpenalty=10000\relax\exhyphenpenalty=10000\relax}

\titleformat{\part}[display]
  {\normalfont\centering}
  {\large\trilogy@spacedsc{\partname\ \thepart}}
  {22pt}
  {\fontsize{22}{28}\selectfont}
\assignpagestyle{\part}{empty}

\titleformat{\chapter}[display]
  {\normalfont\trilogy@headpar}
  {\trilogy@spacedsc{\chaptertitlename\ \thechapter}}
  {12pt}
  {\fontsize{20}{25}\selectfont}
\titleformat{name=\chapter,numberless}[display]
  {\normalfont\trilogy@headpar}
  {}
  {0pt}
  {\fontsize{20}{25}\selectfont\trilogy@starmark}
\titlespacing*{\chapter}{0pt}{12pt}{30pt}
\newcommand{\trilogy@starmark}[1]{#1\markboth{#1}{#1}}

\titleformat{\section}
  {\normalfont\fontsize{13.5}{17}\selectfont\bfseries\trilogy@headpar}{\thesection}{0.75em}{}
\titlespacing*{\section}{0pt}{22pt plus 4pt minus 2pt}{9pt plus 2pt}
\titleformat{\subsection}
  {\normalfont\normalsize\bfseries\trilogy@headpar}{\thesubsection}{0.75em}{}
\titlespacing*{\subsection}{0pt}{15pt plus 3pt minus 2pt}{6pt plus 1pt}
\titleformat{\paragraph}[runin]
  {\normalfont\normalsize\bfseries}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{9pt plus 2pt minus 1pt}{0.6em}

\newcommand{\shorthead}[2]{\expandafter\def\csname trilogy@sh@\detokenize{#1}\endcsname{#2}}
\newcommand{\trilogy@lookup}[1]{%
  \ifcsname trilogy@sh@\detokenize{#1}\endcsname
    \expandafter\let\expandafter\trilogy@headtext\csname trilogy@sh@\detokenize{#1}\endcsname
  \else
    \def\trilogy@headtext{#1}%
  \fi}
\newcommand{\trilogy@headfont}{\normalfont\small\itshape}
\DeclareRobustCommand{\trilogy@hd}[2]{%
  \ifx\relax#1\relax\else{\upshape#1}\hspace{0.8em}\fi#2}
\newsavebox{\trilogy@chapbox}
\newsavebox{\trilogy@secbox}
\newsavebox{\trilogy@cachedchapbox}
\newsavebox{\trilogy@cachedsecbox}
\newif\iftrilogy@headtoolong
\newif\iftrilogy@cachedheadtoolong
\let\trilogy@cachedheadkey\relax
\newcommand{\trilogy@computeheads}{%
  \trilogy@headtoolongfalse
  \sbox\trilogy@chapbox{\trilogy@headfont\nouppercase{\leftmark}}%
  \sbox\trilogy@secbox{}%
  \protected@edef\trilogy@l{\leftmark}%
  \protected@edef\trilogy@r{\rightmark}%
  \ifx\trilogy@r\@empty\else\ifx\trilogy@r\trilogy@l\else
    \sbox\trilogy@secbox{\trilogy@headfont\nouppercase{\rightmark}}%
  \fi\fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@ 4em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@chapbox{\trilogy@headfont\@chapapp\ \thechapter}%
    \trilogy@headtoolongtrue
  \fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@\wd\trilogy@secbox\advance\dimen@ 8em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@secbox{\trilogy@headfont
      \expandafter\let\csname trilogy@hd \endcsname\trilogy@hdnum\nouppercase{\rightmark}}%
  \fi}
\newcommand{\trilogy@heads}[1]{%
  \protected@edef\trilogy@headkey{%
    {\leftmark}{\rightmark}{\the\headwidth}%
    {\fontname\font}{\the\dimexpr1em\relax}{\thechapter}{\@chapapp}}%
  \ifx\trilogy@headkey\trilogy@cachedheadkey\else
    \trilogy@computeheads
    \global\setbox\trilogy@cachedchapbox=\copy\trilogy@chapbox
    \global\setbox\trilogy@cachedsecbox=\copy\trilogy@secbox
    \global\let\trilogy@cachedheadkey\trilogy@headkey
    \iftrilogy@headtoolong
      \global\trilogy@cachedheadtoolongtrue
    \else
      \global\trilogy@cachedheadtoolongfalse
    \fi
  \fi
  \setbox\trilogy@chapbox=\copy\trilogy@cachedchapbox
  \setbox\trilogy@secbox=\copy\trilogy@cachedsecbox
  \iftrilogy@cachedheadtoolong
    \ifx\relax#1\relax\else\PackageWarningNoLine{trilogy-style}{Running head too long on
      page \thepage; give the chapter a \string\shorthead}\fi
  \fi}
\newcommand{\trilogy@hdnum}[2]{\ifx\relax#1\relax\else\S\,{\upshape#1}\fi}

\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\normalfont\small\thepage}%
  }
\renewcommand{\chaptermark}[1]{\trilogy@lookup{#1}%
  \markboth{\trilogy@hd{\ifnum\c@secnumdepth>\m@ne\if@mainmatter\thechapter\fi\fi}{\trilogy@headtext}}{}}
\renewcommand{\sectionmark}[1]{\trilogy@lookup{#1}%
  \markright{\trilogy@hd{\ifnum\c@secnumdepth>\z@\thesection\fi}{\trilogy@headtext}}}

\contentsmargin{2.2em}
\titlecontents{part}[0pt]
  {\addvspace{16pt plus 2pt}\normalfont}
  {\trilogy@spacedsc{\partname\ \thecontentslabel}\hspace{1em}}
  {}
  {\hfill\contentspage}
  [\addvspace{4pt}]
\titlecontents{chapter}[2.2em]
  {\addvspace{7pt plus 1pt}\normalfont}
  {\contentslabel{2.2em}}
  {\hspace*{-2.2em}}
  {\hfill\contentspage}
\titlecontents{section}[4.8em]
  {\normalfont\small}
  {\contentslabel{2.6em}}
  {\hspace*{-2.6em}}
  {\titlerule*[0.9em]{.}\contentspage}

\indexsetup{othercode={\small\raggedcolumns\maxbalancingoverflow=\z@}}
\@ifpackageloaded{natbib}{%
}{}

\newlength{\trilogyenvskip}
\newtheoremstyle{plain}{\trilogyenvskip}{\trilogyenvskip}
  {\itshape}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{definition}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{remark}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\itshape}{.}{0.5em}{}

\usepackage[font=small,labelsep=period,skip=8pt]{caption}

\usepackage{etoolbox}
\patchcmd{\@footnotetext}{\footnotesize}{\small}{}{}

\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={},pdfpagemode=UseNone,pdfdisplaydoctitle=true,
  pdfstartview={FitH \hypercalcbp{\paperheight}}}

\makeatother
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\makeatletter
\def\ym@cref@first#1#2#3\@nil{#1}
\def\ym@cref@second#1#2#3\@nil{#2}
\def\cref@getref#1#2{%
  \expandafter\let\expandafter#2\csname r@#1@cref\endcsname%
  \expandafter\expandafter\expandafter\def%
    \expandafter\expandafter\expandafter#2%
    \expandafter\expandafter\expandafter{%
      \expandafter\ym@cref@first#2\@nil}}%
\def\cpageref@getref#1#2{%
  \expandafter\let\expandafter#2\csname r@#1@cref\endcsname%
  \expandafter\expandafter\expandafter\def%
    \expandafter\expandafter\expandafter#2%
    \expandafter\expandafter\expandafter{%
      \expandafter\ym@cref@second#2\@nil}}%

\makeatother
\usepackage{aliascnt}
\hypersetup{pdftitle={The continuum limit of three-dimensional SU(2) lattice Yang--Mills theory on a torus},pdfauthor={P. M. Aronow and Patrick Lopatto}}

\numberwithin{equation}{chapter}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newaliascnt{proposition}{theorem}

\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{example}{theorem}

\aliascntresetthe{example}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\crefname{remark}{Remark}{Remarks}
\crefname{chapter}{Section}{Sections}
\crefname{part}{Part}{Parts}

\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\crefname{table}{Table}{Tables}
\crefname{equation}{}{}
\crefformat{equation}{(#2#1#3)}
\Crefformat{equation}{(#2#1#3)}
\crefrangeformat{equation}{(#3#1#4)--(#5#2#6)}
\Crefrangeformat{equation}{(#3#1#4)--(#5#2#6)}
\crefmultiformat{equation}{(#2#1#3)}{ and~(#2#1#3)}{, (#2#1#3)}{ and~(#2#1#3)}
\Crefmultiformat{equation}{(#2#1#3)}{ and~(#2#1#3)}{, (#2#1#3)}{ and~(#2#1#3)}

\makeatletter
\newcommand{\npp@noteblock}[2]{%
  \ifx\relax#1\relax\else{\centering\trilogy@spacedsc{#1}\par}\vspace{6pt}\fi
  {\centering
   \begin{minipage}{0.84\textwidth}\small\normalfont\setlength{\parindent}{1.5em}%
     \noindent\ignorespaces#2\end{minipage}\par}}
\NewEnviron{warningpage}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  {\centering\includegraphics[width=0.84\textwidth]{figures/dragons}\par}%
  \vspace{24pt}%
  \npp@noteblock{Warning!}{\BODY}%
  \vspace*{\stretch{3}}%
  {\centering
   \begin{minipage}{0.84\textwidth}\footnotesize\normalfont\centering
     Image: detail from Abraham Ortelius, \emph{Theatrum orbis terrarum} (1570).\\
     Library of Congress, Geography and Map Division.\\
     \url{https://www.loc.gov/resource/g3200m.gct00126/?sp=106}
   \end{minipage}\par}
  \clearpage}
\NewEnviron{authorsnote}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  \npp@noteblock{Authors' note}{\BODY}%
  \vspace*{\stretch{3}}%
  \clearpage}
\NewEnviron{abstractpage}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  \npp@noteblock{Abstract}{\BODY}%
  \vspace*{\stretch{3}}%
  \clearpage}
\newcommand{\npptitlepage}[2]{%
  \hypersetup{pageanchor=false}%
  \begin{titlepage}
  \centering\normalfont
  \vspace*{\stretch{1}}
  {\fontsize{28}{35}\selectfont #1%
    \ifdefined\volumenumber~\volumenumber:\par\volumesubtitle\fi\par}
  \vspace{1.1in}
  {\Large\def\\{\par\vspace{10pt}}#2\par}
  \vspace*{\stretch{1.6}}
  \end{titlepage}%
  \hypersetup{pageanchor=true}}
\makeatother

\patchcmd{\thebibliography}{\clubpenalty4000}{\clubpenalty10000}{}{}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\SU}{\mathrm{SU}(2)}
\newcommand{\su}{\mathfrak{su}(2)}

\newcommand{\Id}{I}
\newcommand{\Torus}{\mathbb T_L^3}

\newcommand{\Lat}[1]{\Lambda_{#1}}
\newcommand{\Links}[1]{\mathcal E_{#1}}
\newcommand{\Faces}[1]{\mathcal P_{#1}}

\newcommand{\Conf}[1]{\mathcal U_{#1}}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\Hol}{Hol}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\Cov}{Cov}

\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\Law}{Law}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\one}{\mathbf 1}

\newcommand{\groupdist}{\rho_G}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\RepMap}{\widehat{\mathscr R}}

\newcommand{\OrbitLaw}{\lambda_{L,\gamma,[n_*]}}

\newcommand{\SmallChart}[1]{B_{#1}}
\newcommand{\SatChart}[1]{D_{#1}}

\newcommand{\Heat}[2]{P_{#1}^{#2}}
\newcommand{\Duhamel}[1]{\mathcal Q_{#1}}
\newcommand{\Polarized}[1]{\mathcal B_{#1}}
\newcommand{\Flowcov}{\Phi}
\newcommand{\Flowlat}[1]{\Psi^{(#1)}}
\newcommand{\SpaceA}{\mathcal A_L}
\newcommand{\SpaceG}{\mathcal G_L}
\newcommand{\OrbitSpace}{\mathcal X_L}
\newcommand{\WilsonTopology}{\mathcal T_W}
\newcommand{\CoordMetric}{d_c}
\newcommand{\EnergyL}{E_L}

\newcommand{\alpflow}{\alpha_{\mathrm{fl}}}
\newcommand{\betflow}{\beta_{\mathrm{fl}}}

\newcommand{\kapterm}{\kappa_{\mathrm{term}}}
\newcommand{\qanc}{q_{\mathrm{anc}}}
\newcommand{\Xnorm}[2]{\mathsf X_{#1}^{#2}}
\newcommand{\Ynorm}[2]{\mathsf Y_{#1}^{#2}}
\newcommand{\Hnorm}[2]{\mathsf H_{#1}^{#2}}
\newcommand{\Vnorm}[2]{\mathsf V_{#1}^{#2}}

\newcommand{\volumenumber}{IV}
\newcommand{\volumesubtitle}{Wilson flow and continuum measure}
\hypersetup{pdftitle={The continuum limit of three-dimensional SU(2) lattice Yang--Mills theory on a torus IV: Wilson flow and continuum measure}}
\input{cross-volume-labels}
\begin{document}
\frontmatter
\npptitlepage{The continuum limit of\\ three-dimensional SU(2)\\ lattice Yang--Mills theory\\ on a torus}{P.\ M.\ Aronow\\ Patrick Lopatto}
\begin{warningpage}
We have extensively audited this manuscript using large language models, including adversarial reviews by multiple models. However, the proof is too complex for Lean formalization at the present time, and it has not yet undergone verification by a human expert.
\end{warningpage}

\begin{authorsnote}
With the exception of this note, the entire document is machine-written. We have taken care to supervise this writing to ensure that the proofs meet a minimum standard of readability and that previous literature is appropriately cited. 

The manuscript began as an attempt to pursue the program of Magnen, Rivasseau, and S{\'e}n{\'e}or~\cite{MagnenRivasseauSeneor1993} using large language models. Our hope was that understanding the problem on the torus might offer some insight into the general case. The construction that resulted from this starting point is three-dimensional and lattice-based and draws extensively on Ba{\l}aban’s renormalization group methods.

As we were verifying these results, we learned that Alp\"oge and Sussman announced that they appear to have a YM4 existence argument, following Ba{\l}aban’s program (\url{https://github.com/ethanwsussman/Yang--Mills-LLM-experiment}). We are thrilled and look forward to learning more about these exciting developments. We hope that this manuscript nonetheless contributes to understanding constructive approaches to three-dimensional Yang--Mills theory. The first version of these results was posted to the first author's GitHub on October 17, 2026 (\url{https://github.com/pmaronow/3d-ym-torus}). Prior to posting the first version of this work, we did not inspect the ongoing work of Alp\"oge and Sussman. Further, to the best of our knowledge, the LLMs we used did not access their work during the mathematical development and drafting of this manuscript. This version contains additional clarifications relative to the first version; it has also been partitioned into five volumes.

We welcome suggestions concerning mathematical corrections, omitted citations, and attribution of ideas.

P.\ L.\ was partially supported by NSF grant DMS-2450004.

\end{authorsnote}
\begin{abstractpage}
We consider the Wilson lattice gauge measure for $\SU$ on a periodic three-dimensional torus of fixed size, with bare coupling $g^2=g_3^2a$ proportional to the lattice spacing $a$, as dictated by the superrenormalizability of three-dimensional Yang--Mills theory. Observables are Wilson loops of the lattice configuration evolved by the Wilson flow, the lattice gradient flow of the Wilson action, at positive flow time. We prove that, at every fixed value of the coupling, the joint laws of finitely many flowed Wilson loops converge as the lattice spacing tends to zero along the sequences of lattice sides $nM^k$, for fixed odd $M\ge3$ and fixed positive $n$ divisible by four. For each such refinement class, the limits are realized by a unique probability measure on the space of gauge orbits of Yang--Mills heat-flow trajectories at positive times, a version of the state space introduced by Cao and Chatterjee. At each fixed positive time, the energies of the selected trajectories $\pi_k(U)$, with $U$ distributed under the lattice Wilson measures, are tight uniformly in the lattice spacing. The limiting measure is invariant under the lattice symmetries and the center symmetries. We also show that, at short distances, the rescaled deficits $(1-W)/(g_3^2\varepsilon)$ of the normalized fundamental Wilson loops $W$ of loops $x+\varepsilon\ell$, flowed for time $\sigma\varepsilon^2$ with fixed $\sigma>0$, converge to explicit quadratic functions of the heat-smoothed Gaussian free field. As the coupling tends to zero, the measure concentrates on flat connections, with Gaussian fluctuations of explicit covariance near regular commuting holonomies and fluctuations governed by the constant-mode quartic form near the central holonomies. The proof is a multiscale renormalization group analysis in the tradition of Bałaban, carried out on a small-field event whose complement we show to have small probability, uniformly in the lattice spacing, using reflection positivity and chessboard estimates. It is combined with stochastic estimates for the lattice heat flow and a deterministic analysis of the Wilson flow for rough initial data.

\end{abstractpage}
\tableofcontents

\mainmatter
\setcounter{chapter}{23}
\setcounter{part}{6}
\part{Wilson flow and continuum comparison}\label{part:flow}
\chapter{Local Wilson flow and continuum solutions}\label{ch21:chapter}

This section proves the deterministic Wilson-flow estimates used to pass from the renormalization group variables to flowed Wilson loops. We also record an elementary comparison for exponential transforms of bounded random observables. The section has three parts.

The first part concerns the lattice. Let $a=L/n$ be the mesh and write a configuration close to the identity as $U_e=e^{aA_e}$. After a time-dependent gauge transformation, which adds a damping term, the Wilson flow $\Psi^{(n)}_t=\Phi^{\mathrm W}_{4t/a^2}$ becomes the parabolic equation
\begin{equation}\label{ch21:eq:intro-equation}
 \partial_tA=\Delta_aA+\mathcal N_a(A,A)+F_a(A),
\end{equation}
where $\Delta_a$ is the lattice Laplacian, $\mathcal N_a$ is an explicit bilinear map containing one lattice difference, and $F_a$ collects the terms of degree at least three (\cref{ch21:lem:wilson-local-algebra}). We write
\begin{equation}\label{ch21:eq:intro-decomposition}
 A(t)=x_a(t)+y_a(t)+r_a(t),\qquad x_a(t)=P^a_tA(0),\qquad
 y_a(t)=\int_0^tP^a_{t-s}\mathcal N_a\bigl(x_a(s),x_a(s)\bigr)\,ds,
\end{equation}
where $P^a_t=e^{t\Delta_a}$. As in \cref{s3:flow}, $x_a$ is the linear heat evolution and $y_a$ the quadratic Picard term, and $(x_a,y_a)$ is the flow data of $A(0)$. \Cref{ch21:thm:enhanced-local-flow} constructs a local solution on a time interval independent of the mesh, with remainder of order $(t+a^2)^{1-3\alpha/2}$, and proves Lipschitz dependence on these data. The probabilistic bounds on the flow data are proved in \cref{ch23:chapter,ch24:chapter,ch25:chapter}, using the bilinear estimate of \cref{ch21:lem:ordered-duhamel-products}.

The second part, \cref{ch21:sec:continuum}, concerns the Yang--Mills heat flow on $\Torus$ and is independent of the lattice. For smooth initial data near a compact family, it represents the flow on a finite time interval by finitely many local solutions of the DeTurck equation, joined by fixed gauge transformations.

The third part (\cref{ch21:sec:modified}) treats the flows of the actions $\sum_p(q(U_p)+c\,q(U_p)^2)$ with $0\le c\le C_0$, which appear in \cref{s2:thm:altflow}. The additional force begins in degree three and is $O(a^3)$ on every fixed bounded $C_a^1$ ball. We show that these flows have the same flow data as the Wilson flow, and that for the same flow data their solutions differ from the Wilson-flow solution by $O(a^\varepsilon)$ on the local time interval.

The inputs are the conventions of \cref{ch01:chapter}, in particular the weighted norms of \cref{ch01:def:enhancement} and the continuum conventions of \cref{ch01:def:orbit-space}; the finite-word analyticity and the plaquette bounds of \cref{ch02:lem:haar-and-forests}; and the heat kernel bounds, convolution estimates, and cardinal interpolation of \cref{ch13:lem:heat-and-chaining,ch13:lem:weighted-convolution,ch13:lem:cardinal-columns}. The lattice results are used in \cref{ch22:chapter} (continuation to fixed time intervals and stability), in \cref{ch23:chapter,ch24:chapter,ch25:chapter} (estimates for the flow data and convergence of flowed loops), in \cref{ch26:chapter,ch26:chapter-properties} (lattice energy, trajectories, and alternative flows), and in \cref{ch29:chapter,ch30:chapter}. The continuum theorem is used in \cref{ch22:chapter,ch25:chapter,ch26:chapter,ch26:chapter-properties,ch30:chapter}.

The lattice flow is the Wilson flow of L\"uscher \cite{Luscher2010WilsonFlow,Luscher2010a}; the factor $4/a^2$ in its time variable comes from our normalization of $q$, of the plaquette sum, and of the metric on $\SU$. Zwanziger \cite{Zwanziger1981}, DeTurck \cite{DeTurck1983} (for the Ricci flow), and Donaldson \cite{Donaldson1985} made gauge-invariant flows parabolic by adding a gauge velocity. The decomposition \eqref{ch21:eq:intro-decomposition} into a rough linear part and smoother corrections is the lattice analogue of the decomposition used by Cao and Chatterjee \cite[\S\S1.1 and 2.1]{CCHeat2022v4} for the Yang--Mills heat flow with random initial data, an idea that goes back to Bourgain \cite{Bourgain1996} and to Da Prato and Debussche \cite{DaPratoDebussche2003}. Here the subtracted term is the quadratic Duhamel term of the lattice equation, with the bilinear map fixed in \cref{ch21:lem:wilson-local-algebra}. The global smooth theory of the continuum flow is due to R\aa de \cite{Rade1992} and Charalambous and Gross \cite{CharalambousGross2013}; we use it in the form stated by Cao and Chatterjee \cite{CCState2023v4,CCHeat2022v4}. The explicit lattice coefficient, the weighted remainder estimates, and the finite continuation construction are proved in this section.

\section{The local equation for the Wilson flow}\label{ch21:sec:equation}

\paragraph{Notation.}
Throughout this section $L>0$ is fixed, $n\ge4$ is an integer, and $a=L/n$. A field $A$ on $\Lat n$ assigns to each positive link $(x,x+ae_i)$ an element $A_i(x)\in\su$; we use the norm $\abs X=(-2\tr X^2)^{1/2}$ on $\su$, for which $\abs{[X,Y]}\le\abs X\abs Y$, since the bracket corresponds to the cross product in $\R^3$. Let $T_i$ be the translation $(T_if)(x)=f(x+ae_i)$, and let
\[
 D_{a,i}^+=\frac{T_i-\Id}{a},\qquad D_{a,i}^-=\frac{\Id-T_i^{-1}}{a},\qquad
 \Delta_a=\sum_{i=1}^3D_{a,i}^-D_{a,i}^+
\]
act on each link component separately, a link being identified with its starting vertex. The heat semigroup $P^a_t=e^{t\Delta_a}$ acts componentwise and includes the constant mode. We write $\norm A_\infty=\max_e\abs{A_e}$, and $\norm{D_aA}_\infty$ for the maximum of $\norm{D_{a,j}^{\pm}A}_\infty$ over $j\in\{1,2,3\}$, both signs, and all link components. We set
\begin{equation}\label{ch21:eq:c1a-norm}
 \norm A_{C_a^1}=\norm A_\infty+\max_{j\in\{1,2,3\},\,\epsilon\in\{+,-\}}\norm{D_{a,j}^{\epsilon}A}_\infty .
\end{equation}
Since translations permute the sites of the periodic lattice, they are isometries for these norms and commute with $P^a_t$ and with all differences. More generally, $D_a^m$ denotes the maximum over all ordered products of $m$ differences $D^{\pm}_{a,k}$.

We identify tangent vectors at $U\in\SU$ with $\su$ through $X\mapsto(d/d\varepsilon)\,e^{\varepsilon X}U|_{\varepsilon=0}$. A curve $U(s)$ then has velocity $\dot UU^{-1}$, and the gradient $\nabla f(U)\in\su$ of a function $f$ on $\SU$ is defined by $\ip{\nabla f(U)}X=(d/d\varepsilon)\,f(e^{\varepsilon X}U)|_{\varepsilon=0}$; since the metric is bi-invariant, this is the Riemannian gradient. On $\Conf n$ we use the product metric. As in \cref{s2:model}, $\Phi^{\mathrm W}_s$ is the flow of $-\nabla\sum_{p\in\Faces n}q(U_p)$ and $\Psi^{(n)}_t=\Phi^{\mathrm W}_{4t/a^2}$; no coupling enters this time change.

All constants in \cref{ch21:sec:equation} depend only on the fixed finite stencils, the orders of the derivatives involved, and the margins of the logarithm charts, and not on $L$, $n$, the coupling, or any probability law. These are the dependences of item (1) of \cref{ch01:conv:constants}. Later constants may depend in addition on the quantities displayed in each statement.

\paragraph{Local analytic maps of a finite stencil.}
The terms of degree at least three in the flow equations of this section are functions of the link variables in a fixed finite neighborhood, with the same functional form at every link. We first record the estimates that such functions satisfy after the rescaling $\theta=aA$. Let $S_0$ be a finite set of pairs $(\eta,j)$ with $\eta\in\Z^3$ and $j\in\{1,2,3\}$. For a field $\theta$ and a site $x$, we write $Z_x(\theta)=(\theta_j(x+a\eta))_{(\eta,j)\in S_0}$ for the stencil array of $\theta$ at $x$. A map $G$ from fields to fields is a local analytic map with stencil $S_0$ if there exist functions $g_1,g_2,g_3$, real analytic in a neighborhood of $0$ in $\su^{S_0}$, such that $G(\theta)_i(x)=g_i(Z_x(\theta))$ whenever $\theta$ is small. For a homogeneous polynomial $P$ of degree $m$ on $\su^{S_0}$ with values in $\su$, let $\norm P_{\mathrm{coeff}}$ denote the sum of the norms of its coefficients in the monomial basis of the real coordinates. If $g_i$ extends to a bounded analytic function on a complex polydisc around $0$, then by the Cauchy estimates there exist constants $K_0,K_1$ such that the homogeneous parts $P_{m,i}$ of $g_i$ satisfy $\norm{P_{m,i}}_{\mathrm{coeff}}\le K_0K_1^m$.

\begin{lemma}\label{ch21:lem:stencil-analytic}
Let $G$ be a local analytic map with stencil $S_0$ whose Taylor coefficients at zero vanish through degree two, and suppose that the homogeneous parts of the $g_i$ satisfy $\norm{P_{m,i}}_{\mathrm{coeff}}\le K_0K_1^m$ for $m\ge3$; on $\{Z:K_1\norm Z<1\}$, where $\norm Z$ is the maximum of the norms of the entries, we use the convergent Taylor series $g_i=\sum_{m\ge3}P_{m,i}$ to define $g_i$ and hence $G$. Fix $0<\eta<1$. For $0<a\le1$ and a field $A$ with $K_1a\norm A_\infty\le\eta$, set $G_a(A)=a^{-3}G(aA)$ and $M_A=\norm A_\infty$, and let
\[
 b_j(M,a)=\begin{cases}M^{3-j},&0\le j\le3,\\ a^{j-3},&j>3.\end{cases}
\]
Then the following statements hold, with constants depending only on $S_0$, $K_0$, $K_1$, $\eta$, and the indicated orders.
\begin{enumerate}
\item The series $G_a(A)_i(x)=\sum_{m\ge3}a^{m-3}P_{m,i}(Z_x(A))$ converges absolutely.
\item For every $j\ge0$ and all fields $V_1,\ldots,V_j$,
\[
 \norm{D^jG_a(A)[V_1,\ldots,V_j]}_\infty\le C_j^{\mathrm{fld}}\,b_j(M_A,a)\prod_{r=1}^j\norm{V_r}_\infty .
\]
\item If $B$ is another field with $K_1a\norm B_\infty\le\eta$, then $\norm{G_a(A)-G_a(B)}_\infty\le K(\norm A_\infty^2+\norm B_\infty^2)\norm{A-B}_\infty$.
\item For every $m\ge1$,
\[
 \norm{D_a^mG_a(A)}_\infty\le C_m^{\mathrm{diff}}\sum_{j=1}^mb_j(M_A,a)\sum_{\substack{\nu_1+\cdots+\nu_j=m\\ \nu_r\ge1}}\prod_{r=1}^j\norm{D_a^{\nu_r}A}_\infty .
\]
\item If $B$ is as in (3) and $M=\max(\norm A_\infty,\norm B_\infty)$, then
\[
 \begin{split}
 \norm{D_a(G_a(A)-G_a(B))}_\infty\le K\bigl\{&M^2\norm{D_a(A-B)}_\infty\\
 &+M(\norm{D_aA}_\infty+\norm{D_aB}_\infty)\norm{A-B}_\infty\bigr\}.
 \end{split}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We write $g_i^a(Z)=a^{-3}g_i(aZ)=\sum_{m\ge3}a^{m-3}P_{m,i}(Z)$, so that $G_a(A)_i(x)=g_i^a(Z_x(A))$; every entry of $Z_x(A)$ has norm at most $M_A$. For a homogeneous polynomial $P$ of degree $m$, differentiating each monomial, we find
\[
 \abs{D^jP(Z)[W_1,\ldots,W_j]}\le m(m-1)\cdots(m-j+1)\,\norm P_{\mathrm{coeff}}\,\norm Z^{m-j}\prod_{r=1}^j\norm{W_r},
\]
where $\norm Z$ is as in the statement; the right side is zero when $j>m$. For $j\le3$ we have $a^{m-3}K_1^mM_A^{m-j}=K_1^3M_A^{3-j}(K_1aM_A)^{m-3}$, and for $j>3$ and $m\ge j$ we have $a^{m-3}K_1^mM_A^{m-j}=a^{j-3}K_1^j(K_1aM_A)^{m-j}$. Since $K_1aM_A\le\eta<1$, summing over $m$, we obtain (1) and (2), with
\[
 C_j^{\mathrm{fld}}=K_0K_1^{\max(3,j)}\sum_{m\ge\max(3,j)}m(m-1)\cdots(m-j+1)\,\eta^{m-\max(3,j)}<\infty .
\]
For $j=0$ the empty product in this sum is one. For (3), we write $G_a(A)-G_a(B)=\int_0^1DG_a(B+u(A-B))[A-B]\,du$. Since the field $B+u(A-B)$ has norm at most $\max(\norm A_\infty,\norm B_\infty)$, (2) with $j=1$ implies the claim.

For (4), we use that $G_a$ has the same form at every site. Since $Z_{x+ae_k}(A)=Z_x(T_kA)$, by the fundamental theorem of calculus we have
\[
 D^+_{a,k}\bigl(G_a(A)\bigr)=\int_0^1DG_a\bigl((1-u)A+uT_kA\bigr)\bigl[D^+_{a,k}A\bigr]\,du,
\]
and similarly $D^-_{a,k}(G_a(A))=\int_0^1DG_a((1-u)T_k^{-1}A+uA)[D^-_{a,k}A]\,du$. The fields $(1-u)A+uT_kA$ are convex combinations of translates of $A$, so they satisfy the same bound $K_1a\norm\cdot_\infty\le\eta$. The map $(W,V)\mapsto DG_a(W)[V]$ is again of the same form at every site, so the same identity applies to it; differences of the two arguments are differences of $W$ and of $V$, and differences of products obey $D^+_{a,k}(fg)=(D^+_{a,k}f)\,T_kg+f\,D^+_{a,k}g$ and $D^-_{a,k}(fg)=(D^-_{a,k}f)\,T_k^{-1}g+f\,D^-_{a,k}g$. By induction on $m$, $D_a^mG_a(A)$ is a finite sum, with a number of terms depending only on $m$, of integrals over $[0,1]^m$ of expressions $D^jG_a(W)[\widetilde V_1,\ldots,\widetilde V_j]$, where $1\le j\le m$, $W$ is a convex combination of translates of $A$, and each $\widetilde V_r$ is a convex combination of translates of a difference $D_a^{\nu_r}A$ with $\nu_r\ge1$ and $\nu_1+\cdots+\nu_j=m$. No factor $a^{-1}$ appears outside a difference of $A$. Since translations preserve the supremum norm, (2) implies (4).

For (5), we apply one difference to $\int_0^1DG_a(B+u(A-B))[A-B]\,du$ in the same way. The terms in which the difference falls on the second argument are bounded by $K\,b_1(M,a)\norm{D_a(A-B)}_\infty=KM^2\norm{D_a(A-B)}_\infty$. The other terms contain $D^2G_a$, evaluated at convex combinations of translates of $A$ and $B$, applied to a difference of $B+u(A-B)$ and to a translate of $A-B$; by (2) with $j=2$ they are bounded by $KM(\norm{D_aA}_\infty+\norm{D_aB}_\infty)\norm{A-B}_\infty$.
\end{proof}

\paragraph{The equation.}
We derive \eqref{ch21:eq:intro-equation} and fix the bilinear map $\mathcal N_a$. In the lemma and its proof we use dimensionless differences; the symbols $d_0$, $C_0$, and $H_0$ have the meaning given there only in this lemma and its proof.

\begin{lemma}\label{ch21:lem:wilson-local-algebra}
Let $L>0$, $n\ge4$, and $a=L/n$. Write $\nabla_i=T_i-\Id$, $d_0=-\nabla$, $(C_0\theta)_{ij}=\nabla_i\theta_j-\nabla_j\theta_i$ for $i<j$, and $H_0=\sum_i\nabla_i^*\nabla_i$, where adjoints are taken with respect to counting measure on sites, links, and positive plaquettes.
\begin{enumerate}
\item We have
\[
 C_0^*C_0+d_0d_0^*=H_0\Id,\qquad d_2C_0=0,\qquad\Delta_a=-a^{-2}H_0,
\]
where $d_2$ is the next forward exterior difference.
\item For $\theta$ in a sufficiently small fixed ball of link logarithms and the plaquette $p=p_{ij}(x)$, $i<j$, put
\[
 \begin{gathered}
 (v_{p,1},v_{p,2},v_{p,3},v_{p,4})=\bigl(\theta_i(x),\theta_j(x+ae_i),-\theta_i(x+ae_j),-\theta_j(x)\bigr),\\
 \mathfrak q_p(\theta)=\frac12\sum_{k<l}[v_{p,k},v_{p,l}],
 \end{gathered}
\]
so that $U_p=e^{v_{p,1}}e^{v_{p,2}}e^{v_{p,3}}e^{v_{p,4}}$ for $U=e^\theta$. Let $\norm\theta_{\infty,p}$ be the maximum of $\abs{\theta_e}$ over the four links $e$ of $p$. Then, with positive plaquettes counted once,
\[
 \begin{gathered}
 \Log U_p=(C_0\theta)_p+\mathfrak q_p(\theta)+O(\norm\theta_{\infty,p}^3),\\
 \sum_pq(U_p)=\frac18\norm{C_0\theta}_2^2+\frac14\ip{C_0\theta}{\mathfrak q(\theta)}+R_E(\theta),\qquad
 \abs{R_E(\theta)}\le C\sum_p\norm\theta_{\infty,p}^4 .
 \end{gathered}
\]
Each local remainder and each of its derivatives of fixed order is bounded on a smaller fixed ball, independently of $n$.
\item Let $s=t/a^2$, so that $\Psi^{(n)}_t=\Phi^{\mathrm W}_{4s}$ and the Wilson flow has velocity $-4\nabla\sum_pq(U_p)$ in the variable $s$. Add to this velocity the infinitesimal gauge transformation
\[
 (G_U\phi)_i(x)=\phi(x)-\Ad(U_i(x))\phi(x+ae_i),\qquad \phi=-d_0^*\theta .
\]
With $\mathcal J(\theta)=(e^{\ad\theta}-\Id)/\ad\theta$, the resulting velocity in logarithmic coordinates is $\mathcal J(\theta)^{-1}(-4\nabla\sum_pq+G_U\phi)$, and it has the expansion
\[
 \begin{gathered}
 \partial_s\theta=-H_0\theta+N_2(\theta)+R_3(\theta),\qquad
 N_2=-C_0^*\mathfrak q-D\mathfrak q(\theta)^*C_0\theta+G_2(\theta),\\
 (G_2)_i(x)=\frac12\bigl[\theta_i(x),(d_0^*\theta)(x)+(d_0^*\theta)(x+ae_i)\bigr].
 \end{gathered}
\]
The adjoint is given by
\[
 z_{p,k}=\frac12\Bigl[\sum_{l>k}v_{p,l}-\sum_{l<k}v_{p,l},\,y_p\Bigr],\qquad
 D\mathfrak q(\theta)^*y=\sum_{p,k}\epsilon_{p,k}T_{p,k}^*z_{p,k},
\]
where $v_{p,k}=\epsilon_{p,k}T_{p,k}\theta_{\mathrm{dir}(p,k)}$ with $\epsilon_{p,k}\in\{\pm1\}$ and a translation $T_{p,k}$, and $T_{p,k}^*$ also inserts the result in the direction $\mathrm{dir}(p,k)$.
\item Expand $N_2$ by the rules (i)--(iii) in Step~5 of the proof below. This gives a fixed finite list of terms, each a numerical multiple of $[T_\eta\theta_i,T_\zeta\nabla_k\theta_j]$ or $[T_\eta\theta_i,T_\zeta\nabla_k^*\theta_j]$ for translations $T_\eta,T_\zeta$. Replacing the first entry of each bracket by $au$, the second by $av$, and dividing by $a^3$, defines a bilinear map $\mathcal N_a$, which satisfies
\begin{equation}\label{ch21:eq:Na-form}
 \begin{gathered}
 a^{-3}N_2(aA)=\mathcal N_a(A,A),\qquad
 \mathcal N_a(u,v)=\sum_{\lambda=1}^{m_0}c_\lambda\bigl[T_{\lambda,1}u_{i_\lambda},T_{\lambda,2}D_{a,k_\lambda}^{\pm}v_{j_\lambda}\bigr],\\
 \norm{\mathcal N_a(u,v)}_\infty\le C\norm u_\infty\norm{D_av}_\infty ,
 \end{gathered}
\end{equation}
where each term also carries the insertion in the output direction prescribed by its rule. The number $m_0$, the coefficients $c_\lambda$, the directions, and the translations do not depend on $a$, $n$, or $L$. Further differences of $\mathcal N_a(u,v)$ are distributed by the exact rules $D_{a,k}^+[u,v]=[D_{a,k}^+u,T_kv]+[u,D_{a,k}^+v]$ and $D_{a,k}^-[u,v]=[D_{a,k}^-u,T_k^{-1}v]+[u,D_{a,k}^-v]$. Every later occurrence of $\mathcal N_a$ refers to this map; it is not symmetric in its two arguments.
\item There exist numerical constants $r_*>0$ and $C<\infty$ such that, if $\norm\theta_\infty,\norm{\theta'}_\infty\le r_*$, then
\[
 \norm{R_3(\theta)}_\infty\le C\norm\theta_\infty^3,\qquad
 \norm{R_3(\theta)-R_3(\theta')}_\infty\le C\bigl(\norm\theta_\infty^2+\norm{\theta'}_\infty^2\bigr)\norm{\theta-\theta'}_\infty .
\]
Moreover, $R_3$ is a local analytic map whose Taylor coefficients vanish through degree two and satisfy the hypotheses of \cref{ch21:lem:stencil-analytic}. In particular, for $0<a\le1$ the physical remainder $a^{-3}R_3(aA)$ is the sum of a convergent series whose term of degree $m$ carries the factor $a^{m-3}$, $m\ge3$, and on a fixed smaller ball it satisfies the bounds of \cref{ch21:lem:stencil-analytic}, uniformly in the mesh.
\item Let $A$ be a solution of
\[
 \partial_tA=\Delta_aA+\mathcal N_a(A,A)+a^{-3}R_3(aA)
\]
on an interval $[0,T]$ with $a\norm{A(t)}_\infty<r_*$ throughout. Let $k(t)\in\SU^{\Lat n}$ solve
\[
 \partial_tk_x\,k_x^{-1}=a^{-2}\phi_x\bigl(aA(t)\bigr),\qquad k_x(0)=\Id,
\]
for every site $x$. Then $k$ is a periodic lattice gauge transformation and, for every positive link $(x,y)$,
\[
 e^{aA_{xy}(t)}=k_x(t)\,\Psi^{(n)}_t\bigl(e^{aA(0)}\bigr)_{xy}\,k_y(t)^{-1},\qquad 0\le t\le T .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We first compute the linear algebra, then expand the plaquette logarithms and the energy, convert the group gradient into logarithmic coordinates, add the gauge velocity, fix the bilinear map, bound the remainder, and finally identify the flow.

\paragraph{Step 1: Hodge identities.}
With counting measure, $\nabla_i^*=T_i^{-1}-\Id$, and differences in different directions commute. We extend a function on positive plaquettes antisymmetrically by $z_{ji}=-z_{ij}$ and $z_{ii}=0$. By summation by parts, we have
\begin{equation}\label{ch21:eq:curl-adjoint}
 (C_0^*z)_i=-\sum_j\nabla_j^*z_{ij},\qquad d_0^*\theta=-\sum_j\nabla_j^*\theta_j .
\end{equation}
We obtain
\[
 (C_0^*C_0\theta)_i=H_0\theta_i-\nabla_i\sum_j\nabla_j^*\theta_j,\qquad
 (d_0d_0^*\theta)_i=\nabla_i\sum_j\nabla_j^*\theta_j,
\]
which proves the first identity. The component of $d_2C_0\theta$ in the directions $i<j<k$ is
\[
 \nabla_i(\nabla_j\theta_k-\nabla_k\theta_j)-\nabla_j(\nabla_i\theta_k-\nabla_k\theta_i)+\nabla_k(\nabla_i\theta_j-\nabla_j\theta_i)=0 .
\]
Finally $D_{a,i}^+=a^{-1}\nabla_i$ and $D_{a,i}^-=-a^{-1}\nabla_i^*$, so $D_{a,i}^-D_{a,i}^+=-a^{-2}\nabla_i^*\nabla_i$. This checks the signs of all three identities.

\paragraph{Step 2: plaquette logarithms and the energy.}
All matrix norms below are equivalent to the norm on $\su$, with numerical constants. We fix a complex neighborhood of zero in four copies of $\su_{\C}$ on which the product of the four exponentials lies in the domain of the identity logarithm chart. Expanding the exponentials through degree two, and then $\log(\Id+Z)=Z-Z^2/2+\cdots$, we obtain
\[
 \Log\bigl(e^{v_1}e^{v_2}e^{v_3}e^{v_4}\bigr)=\sum_kv_k+\frac12\sum_{k<l}(v_kv_l-v_lv_k)+\text{terms of degree at least three}.
\]
The linear term is $\sum_kv_{p,k}=\theta_i(x)+\theta_j(x+ae_i)-\theta_i(x+ae_j)-\theta_j(x)=(C_0\theta)_p$. The finite-word analyticity of \cref{ch02:lem:haar-and-forests} applies, since the word has four letters and all its arguments lie in the same fixed identity chart. Alternatively, the two convergent series give the coefficient bounds directly on a smaller polydisc. In either description the radius and the constants are numerical. If $w_p=\norm\theta_{\infty,p}$, the remainder has size at most $Cw_p^3$, and its derivatives of order $j\le3$ are at most $C_jw_p^{3-j}$; derivatives of higher fixed order are bounded on each smaller chart.

By \cref{ch02:lem:haar-and-forests}, $q(e^X)=\abs X^2/8+O(\abs X^4)$. Substituting the expansion of the logarithm, we obtain on each plaquette
\[
 q(U_p)=\frac18\abs{(C_0\theta)_p}^2+\frac14\ip{(C_0\theta)_p}{\mathfrak q_p(\theta)}+O(w_p^4).
\]
Summing over positive plaquettes, each counted once, we obtain the expansion of the energy. These estimates are local: a link lies in four positive plaquettes, so differentiating the energy with respect to one link introduces at most four of these plaquette remainders, and no volume factor.

\paragraph{Step 3: the group gradient in logarithmic coordinates.}
For a differentiable curve $\theta(s)$,
\[
 \Bigl(\frac{d}{ds}e^{\theta}\Bigr)e^{-\theta}=\int_0^1e^{u\theta}\dot\theta e^{-u\theta}\,du=\mathcal J(\theta)\dot\theta ;
\]
the integral formula follows by differentiating the exponential series term by term. The pullback of the bi-invariant metric to logarithmic coordinates is $g_\theta=\mathcal J(\theta)^*\mathcal J(\theta)$. Since the inner product is invariant, $\ad(\theta)^*=-\ad(\theta)$ for real $\theta$, and hence
\[
 \mathcal J(\theta)=\Id+\tfrac12\ad(\theta)+O(\abs\theta^2),\qquad g_\theta=\Id+O(\abs\theta^2).
\]
We write $E_W=\sum_pq(U_p)$ and let $\nabla_\theta$ denote its gradient in the Euclidean coordinates $\theta$ (only in the next formula). The velocity of $-4\nabla E_W$ in logarithmic coordinates is $-4g_\theta^{-1}\nabla_\theta E_W$. The metric correction first contributes in degree three, and by the energy expansion of Step~2 we have
\begin{equation}\label{ch21:eq:wilson-coordinate-force}
 \dot\theta_{\mathrm W}=-C_0^*C_0\theta-C_0^*\mathfrak q(\theta)-D\mathfrak q(\theta)^*C_0\theta+O_{\mathrm{loc}}(\theta^3),
\end{equation}
where $O_{\mathrm{loc}}(\theta^3)$ denotes a local analytic map vanishing to third order. The linear term $-\ad(\theta)/2$ of $\mathcal J^{-1}$ cannot be dropped unless the group gradient is also converted: the two corrections cancel only in the combination $g_\theta^{-1}=(\mathcal J^*\mathcal J)^{-1}$.

We now verify the formula for $D\mathfrak q(\theta)^*$. Varying the $k$th entry of a plaquette by $\delta v_k$ changes $\mathfrak q_p$ by
\[
 \frac12\sum_{l>k}[\delta v_k,v_l]+\frac12\sum_{l<k}[v_l,\delta v_k].
\]
The invariant inner product satisfies $\ip y{[h,v]}=\ip h{[v,y]}$ and $\ip y{[v,h]}=\ip h{[y,v]}$. Pairing with $y_p$, we obtain exactly $\ip{\delta v_k}{z_{p,k}}$. Since $\delta v_k=\epsilon_{p,k}T_{p,k}\delta\theta_{\mathrm{dir}(p,k)}$, transposing gives $\epsilon_{p,k}T_{p,k}^*z_{p,k}$, including the insertion in the direction $\mathrm{dir}(p,k)$. Adding the four entries and all plaquettes containing a given link proves the formula.

\paragraph{Step 4: the gauge velocity.}
If a lattice gauge transformation has velocity $\dot k_xk_x^{-1}=\phi_x$, then differentiating $k_xU_{xy}k_y^{-1}$ and multiplying on the right by its inverse gives the link velocity $\phi_x-\Ad(U_{xy})\phi_y$. For fixed $\phi$, the corresponding logarithmic velocity on the link $(x,x+ae_i)$ is
\[
 \begin{split}
 &\bigl(\Id-\tfrac12\ad(\theta_i)+O(\abs{\theta_i}^2)\bigr)\bigl(\phi_x-\phi_{x+ae_i}-[\theta_i,\phi_{x+ae_i}]+O(\abs{\theta_i}^2\abs\phi)\bigr)\\
 &\qquad=(d_0\phi)_i-\tfrac12[\theta_i,\phi_x+\phi_{x+ae_i}]+O_{\mathrm{loc}}(\abs\theta^2\abs\phi).
 \end{split}
\]
We now set $\phi=-d_0^*\theta$. The linear part is $-d_0d_0^*\theta$ and the quadratic part is $G_2$. Combining this with \eqref{ch21:eq:wilson-coordinate-force} and the identity $C_0^*C_0+d_0d_0^*=H_0$ proves the linear part $-H_0\theta$ and the formula for $N_2$. We define $R_3$ as the logarithmic velocity of part (3) minus $-H_0\theta+N_2(\theta)$.

\paragraph{Step 5: the bilinear map.}
We specify the expansion of $N_2$ by explicit rules, so that no choice of polarization is left to later applications. We write $T_\eta=\prod_{j=1}^3T_j^{\eta_j}$ for $\eta\in\Z^3$, and apply the rules in the following order.
\begin{enumerate}
\item[(i)] Expand $-C_0^*\mathfrak q$ using \eqref{ch21:eq:curl-adjoint}, the antisymmetric extension, and the six terms $[v_k,v_l]/2$, $k<l$. For each resulting outer $\nabla_j^*$ use, in the order displayed, the two terms
\[
 \nabla_j^*[u,v]=[\nabla_j^*u,T_j^{-1}v]+[u,\nabla_j^*v].
\]
In the first of these terms, move the difference into the second entry of the bracket by antisymmetry, keeping the minus sign.
\item[(ii)] Expand $-D\mathfrak q(\theta)^*C_0\theta$ using the formula for the adjoint in part (3), writing each $v_{p,l}$ as its signed translated link variable and each component of $C_0\theta$ as $\nabla_i\theta_j-\nabla_j\theta_i$. Distribute the translations over the brackets.
\item[(iii)] Expand $G_2$ using $d_0^*\theta=-\sum_j\nabla_j^*\theta_j$, and distribute its two translations.
\end{enumerate}
Within each rule, order the directions and the entries increasingly, and keep repeated terms. This produces one fixed finite list. Every entry is a numerical multiple of $[T_\eta\theta_i,T_\zeta\nabla_k\theta_j]$ or $[T_\eta\theta_i,T_\zeta\nabla_k^*\theta_j]$; these rules, and not a symmetrization, define the two entries. The product identity in rule (i) is exact, since both sides equal $[T_j^{-1}u,T_j^{-1}v]-[u,v]$. The number of entries and their integer translations do not depend on $n$ or $L$. The finite sum is read componentwise, and each term carries the insertion in the output direction prescribed by its rule.

In this list, we replace the first entry of each bracket by $au$ and the second by $av$, and divide by $a^3$. Since $\nabla_k=aD_{a,k}^+$ and $\nabla_k^*=-aD_{a,k}^-$, the result has the form \eqref{ch21:eq:Na-form}, and $a^{-3}N_2(aA)=\mathcal N_a(A,A)$ because the list is an exact expansion of the quadratic map $N_2$. The inequality $\abs{[X,Y]}\le\abs X\abs Y$ and the fact that translations are isometries give the bound in \eqref{ch21:eq:Na-form}. A further forward difference of a bracket is distributed by
\[
 D_{a,k}^+[u,v]=\frac{[T_ku,T_kv]-[u,v]}{a}=[D_{a,k}^+u,T_kv]+[u,D_{a,k}^+v],
\]
and a backward difference by $D_{a,k}^-[u,v]=[D_{a,k}^-u,T_k^{-1}v]+[u,D_{a,k}^-v]$. Iterating, we obtain the exact rules at each fixed order.

\paragraph{Step 6: the remainder.}
The logarithmic velocity $\mathcal J(\theta)^{-1}(-4\nabla E_W+G_U\phi)$ at a link is an analytic function of the link variables in a fixed finite neighborhood of that link, with the same form at every link. Indeed, the gradient of $E_W$ at a link involves the four plaquettes containing it, and $\phi$ involves the links at the two endpoints. By Step~2, by the analyticity of $\mathcal J^{-1}$ and of $\Ad$ near the identity, and by the Cauchy estimates on a fixed complex polydisc, $R_3$ is a local analytic map whose homogeneous parts satisfy $\norm{P_{m,e}}_{\mathrm{coeff}}\le K_0K_1^m$. Its Taylor coefficients vanish through degree two by Steps~3 and~4. For $0<a\le1$ we have
\begin{equation}\label{ch21:eq:physical-cubic-series}
 a^{-3}R_{3,e}(aA)=\sum_{m\ge3}a^{m-3}P_{m,e}(A),\qquad \norm{P_{m,e}}_{\mathrm{coeff}}\le K_0K_1^m,
\end{equation}
where $P_{m,e}$ is homogeneous of degree $m$ in the stencil of $e$. We choose $r_*$ so that $K_1r_*\le\eta<1$ for a fixed $\eta$. \Cref{ch21:lem:stencil-analytic} with $a=1$ implies the two bounds on $R_3$ in part (5). Explicitly, by Taylor's formula with integral remainder, we have
\[
 \abs{R_{3,e}(\theta)}\le C\max_{f}\abs{\theta_f}^3,\qquad
 \norm{DR_{3,e}(\theta)}\le C\max_f\abs{\theta_f}^2,
\]
where the maxima are over the stencil of $e$. Integrating the second bound along the segment from $\theta'$ to $\theta$, which stays in the chart, and using $((1-u)b+uc)^2\le b^2+c^2$ for $b,c\ge0$, we obtain the difference bound. Bounded incidence makes the constants independent of the number of links. \Cref{ch21:lem:stencil-analytic} with $0<a\le1$ implies the bounds on the physical remainder. On $K_1a\norm A_\infty\le\eta$, its $j$th field derivative is at most $C_{j,\eta}\norm A_\infty^{3-j}$ for $j\le3$ and $C_{j,\eta}a^{j-3}$ for $j>3$, and its spatial differences are finite sums of products of differences of $A$ with these field derivatives, with no inverse power of $a$ left over. The factors $a^{m-3}$ in \eqref{ch21:eq:physical-cubic-series} are nonnegative powers of $a$ for $m\ge3$ and $a\le1$.

\paragraph{Step 7: identification with the Wilson flow.}
On a finite lattice the Wilson vector field is smooth and gauge equivariant: the energy is gauge invariant, and the product metric is invariant under the action of each fixed gauge transformation. Let $A$ be as in part (6). We solve $\dot k_xk_x^{-1}=\lambda_x$ with $\lambda=a^{-2}\phi(aA)$ and $k_x(0)=\Id$. The matrix integral equation has a convergent Picard series on every bounded time interval, since its $m$th iterated integral is at most $(\int\norm\lambda)^m/m!$. Since $\lambda_x$ is skew-Hermitian and traceless, $k_x^*k_x=\Id$ and $\det k_x=1$ are preserved, and periodic coefficients give a periodic gauge transformation. In the variable $s=t/a^2$, the substitution $\theta=aA$ turns the equation of part (6) into $\partial_s\theta=-H_0\theta+N_2(\theta)+R_3(\theta)$, which by part (3) says that the links $U(t)=e^{aA(t)}$ move with velocity equal to the Wilson velocity (with factor $4/a^2$ in the variable $t$) plus the gauge velocity generated by $\lambda$. Differentiating $k_x^{-1}U_{xy}k_y$ cancels the gauge velocity, and the remaining velocity is the Wilson vector field with factor $4/a^2$, by gauge equivariance; the initial links are $e^{aA(0)}$. By uniqueness for this smooth finite-dimensional ordinary differential equation (for example by the local Lipschitz integral inequality), $k^{-1}Uk=\Psi^{(n)}_t(e^{aA(0)})$, which is the claimed formula. The chart is needed only to define the damping generator, and no coupling enters.
\end{proof}

Substituting $\theta=aA$ and $s=t/a^2$ into part (3) shows that the equation of part (6) is \eqref{ch21:eq:intro-equation} with $F_a(A)=a^{-3}R_3(aA)$, without approximation. We call the solution $A$ in part (6) the \emph{damped representative} of the Wilson flow started from $e^{aA(0)}$, and $k$ its \emph{damping gauge transformation}. The gauge velocity added in part (3) is the lattice analogue of the gauge damping of Zwanziger \cite{Zwanziger1981} and DeTurck \cite{DeTurck1983}. By \eqref{ch21:eq:curl-adjoint}, $\phi=-d_0^*\theta=\sum_j\nabla_j^*\theta_j$, so the generator of the damping gauge transformation, which we call the \emph{physical damping generator}, is
\begin{equation}\label{ch21:eq:lattice-damping-generator}
 \lambda_a=a^{-2}\phi(aA)=-\sum_jD_{a,j}^-A_j ,
\end{equation}
a linear function of $A$.

\section{Linear and quadratic flow data}\label{ch21:sec:data}

We recall the weighted norms of \cref{ch01:def:enhancement}. Throughout the rest of this section $1/2<\alpha<2/3$, and
\[
 \beta=\alpha-\tfrac12,\qquad \kappa=1-\tfrac32\alpha ;
\]
in the applications $\alpha=\alpflow$. Fix a horizon $T>0$ and write $v_a(t)=t+a^2$. For paths $x,y$ on $[0,T]$ with values in fields on $\Lat n$, and for a field $f$, set
\begin{equation}\label{ch21:eq:flow-norms}
 \begin{split}
 \Xnorm{\alpha}{a}(x)&=\sup_{0\le t\le T}\bigl\{v_a(t)^{\alpha/2}\norm{x(t)}_\infty+v_a(t)^{(\alpha+1)/2}\norm{D_ax(t)}_\infty\bigr\},\\
 \Ynorm{\alpha}{a}(y)&=\sup_{0\le t\le T}\bigl\{v_a(t)^{\beta}\norm{y(t)}_\infty+v_a(t)^{\alpha}\norm{D_ay(t)}_\infty\bigr\},\\
 \Hnorm{\sigma}{a}(f)&=\sup_{0\le t\le T}\bigl\{v_a(t)^{\sigma/2}\norm{P^a_tf}_\infty+v_a(t)^{(\sigma+1)/2}\norm{D_aP^a_tf}_\infty\bigr\},\qquad 0<\sigma<1-\alpha .
 \end{split}
\end{equation}
The horizon is part of the norms; when it matters we say that a bound holds on $[0,T]$. Each norm controls a value and every first difference, and translations do not change it. For paths $u,v$ we write
\[
 \Duhamel a(u,v)(t)=\int_0^tP^a_{t-s}\mathcal N_a\bigl(u(s),v(s)\bigr)\,ds,\qquad
 \Polarized a(u,v)=\Duhamel a(u,v)+\Duhamel a(v,u),
\]
with the bilinear map $\mathcal N_a$ of \cref{ch21:lem:wilson-local-algebra}; in general $\Duhamel a(u,v)\neq\Duhamel a(v,u)$.

\begin{definition}\label{ch21:def:two-grade-datum}
Fix $L,T>0$ and $\alpha$ as above. Let $a=L/n$ and let $A_0$ be a field on $\Lat n$. The \emph{flow data} of $A_0$ on $[0,T]$ are the linear heat evolution and the quadratic Picard term
\[
 x_a(t)=P^a_tA_0,\qquad y_a(t)=\Duhamel a(x_a,x_a)(t),\qquad 0\le t\le T,
\]
and we write $\norm{(x_a,y_a)}_{\mathrm{fl},a}=\Xnorm{\alpha}{a}(x_a)+\Ynorm{\alpha}{a}(y_a)$. The equation associated with $A_0$ is
\begin{equation}\label{ch21:eq:full-equation}
 \partial_tA=\Delta_aA+\mathcal N_a(A,A)+a^{-3}R_3(aA),\qquad A(0)=A_0,
\end{equation}
considered as long as $a\norm{A(t)}_\infty<r_*$. Differences of flow data on the same lattice are measured by the same two norms applied to the differences of the paths.

For comparisons between different lattices, let $I_a$ be the continuous cardinal interpolation of \cref{ch13:lem:cardinal-columns} on $\Lat n$, applied to each component of a field on positive links, each link being anchored at its starting vertex. It is applied to the value array of a path and, separately, to each of its difference arrays $D^{\pm}_{a,j}$. For flow data $(x,y)$ on the mesh $a$ and $(\widetilde x,\widetilde y)$ on the mesh $\widetilde a$, set
\begin{equation}\label{ch21:eq:comparison-metric}
 \begin{split}
 d_T\bigl((x,y),(\widetilde x,\widetilde y)\bigr)=\sup_{0<t\le T}\Bigl\{&t^{\alpha/2}\norm{I_ax(t)-I_{\widetilde a}\widetilde x(t)}_\infty\\
 &+t^{(\alpha+1)/2}\max_{j,\pm}\norm{I_a(D^{\pm}_{a,j}x(t))-I_{\widetilde a}(D^{\pm}_{\widetilde a,j}\widetilde x(t))}_\infty\\
 &+t^{\beta}\norm{I_ay(t)-I_{\widetilde a}\widetilde y(t)}_\infty\\
 &+t^{\alpha}\max_{j,\pm}\norm{I_a(D^{\pm}_{a,j}y(t))-I_{\widetilde a}(D^{\pm}_{\widetilde a,j}\widetilde y(t))}_\infty\Bigr\}.
 \end{split}
\end{equation}
The interpolated difference array $I_a(D^{\pm}_{a,j}x)$ is a separate component of this comparison; it is not the derivative of $I_ax$. The definition involves neither a choice of gauge nor a comparison of the maps $\mathcal N_a$ on different lattices.
\end{definition}

We record four elementary properties.

\emph{Interpolation.} The one-dimensional cardinal weight $\zeta$ of \cref{ch13:lem:cardinal-columns} is nonnegative and satisfies $\sum_{m\in\Z}\zeta(u-m)=1$. Multiplying three such identities and periodizing shows that the weights in each row of $I_a$ are nonnegative and sum to one, so $\norm{I_af}_\infty\le\norm f_\infty$. This applies separately to each difference component, and it uses no derivative estimate for an interpolant. The maps $I_a$ do not depend on time.

\emph{Behavior at time zero.} On a fixed lattice all arrays are finite dimensional and the heat matrices are continuous in $t$, so $x(t)$, $D^{\pm}_{a,j}x(t)$, $y(t)$, and $D^{\pm}_{a,j}y(t)$ are continuous and bounded on $[0,T]$. Since the four weights in \eqref{ch21:eq:comparison-metric} have positive exponents, each weighted component of $d_T$ extends continuously by zero to $t=0$.

\emph{Comparison of weights.} Since $t^c\le(t+a^2)^c$ for $c>0$, the interpolation bound implies
\[
 \begin{split}
 \sup_{0<t\le T}\Bigl\{&t^{\alpha/2}\norm{I_ax(t)}_\infty+t^{(\alpha+1)/2}\max_{j,\pm}\norm{I_a(D^{\pm}_{a,j}x(t))}_\infty\\
 &+t^\beta\norm{I_ay(t)}_\infty+t^\alpha\max_{j,\pm}\norm{I_a(D^{\pm}_{a,j}y(t))}_\infty\Bigr\}\le\norm{(x,y)}_{\mathrm{fl},a}.
 \end{split}
\]
In particular, bounds in the norms with weights $t+a^2$ imply bounds in the weights of $d_T$; the reverse does not hold uniformly near $t=0$. The local existence arguments below use the norms with weights $t+a^2$.

\emph{Exactness.} On a fixed lattice, the substitution $\theta=aA$, $s=t/a^2$ in \cref{ch21:lem:wilson-local-algebra}(3) gives \eqref{ch21:eq:full-equation} without approximation, and the quadratic Duhamel term generated by $A_0$ in this equation is $y_a$, with the map $\mathcal N_a$ fixed there.

\section{Local existence for the Wilson flow}\label{ch21:sec:local}

We first explain the choice of exponents. Suppose that a field satisfies $\norm{A(t)}_\infty\lesssim t^{-\alpha/2}$ and $\norm{D_aA(t)}_\infty\lesssim t^{-(\alpha+1)/2}$, as the linear heat evolution of initial data of regularity $-\alpha$ does. Then the sources in \eqref{ch21:eq:full-equation} have the following sizes:
\[
 \begin{array}{c|c|c}
 \text{source}&\text{size}&\text{integrable at }t=0\\ \hline
 \mathcal N_a(A,A)&t^{-\alpha-1/2}&\text{no, since }\alpha>1/2\\
 a^{-3}R_3(aA)&t^{-3\alpha/2}&\text{yes, since }\alpha<2/3
 \end{array}
\]
The Duhamel integral of the cubic term has size $t^{1-3\alpha/2}=t^\kappa$. The quadratic term is too singular to be integrated with these bounds, and its Duhamel integral cannot be estimated from bounds on $x_a$ alone. This is why the quadratic Picard term $y_a$ is part of the data: it is the Duhamel integral of the most singular source, and in the applications its bound is proved in \cref{ch23:chapter,ch24:chapter,ch25:chapter} using the probabilistic structure of $x_a$. After $x_a$ and $y_a$ are subtracted, every remaining source is bounded by a multiple of $(t+a^2)^{-3\alpha/2}$ (see the table in the proof below), and the remainder is of order $(t+a^2)^\kappa$. The restriction $\alpha>1/2$ corresponds to the regularity of the initial data in the applications (see \cref{s3:flow}), and it makes $\beta=\alpha-1/2$ positive.

\begin{lemma}\label{ch21:lem:source-convolution}
Let $0<p<1$, $a^2\le T\le1/2$, and $K\ge0$, and let $f$ be a measurable path on $[0,T]$ with values in fields on $\Lat n$ and $\norm{f(t)}_\infty\le K(t+a^2)^{-p}$ for $0\le t\le T$. Then $z(t)=\int_0^tP^a_{t-s}f(s)\,ds$ satisfies, for $0\le t\le T$,
\begin{equation}\label{ch21:eq:source-convolution}
 \norm{z(t)}_\infty\le C_{p,L}K(t+a^2)^{1-p},\qquad
 \norm{D_az(t)}_\infty\le C_{p,L}K(t+a^2)^{1/2-p}.
\end{equation}
One may take $C_{p,L}=6(1+C_L)/(1-p)$, where $C_L$ depends only on $L$; in particular $C_{p,L}$ is bounded uniformly for $p$ in each interval $(0,1-\delta]$, $\delta>0$.
\end{lemma}

\begin{proof}
Since the heat kernel is nonnegative with mass one, $P^a_s$ contracts the supremum norm, and
\[
 \norm{z(t)}_\infty\le K\int_0^t(s+a^2)^{-p}\,ds\le\frac{K}{1-p}(t+a^2)^{1-p}.
\]
By \cref{ch13:lem:heat-and-chaining} with one difference and horizon one, $\norm{D_aP^a_sh}_\infty\le C_L(s+a^2)^{-1/2}\norm h_\infty$ for $0\le s\le1$, where $C_L$ depends only on $L$; this applies since $0\le t-s\le T\le1/2$. Hence
\[
 \norm{D_az(t)}_\infty\le C_LK\int_0^t(t-s+a^2)^{-1/2}(s+a^2)^{-p}\,ds .
\]
The integral is bounded by a multiple of $(t+a^2)^{1/2-p}$ by \cref{ch13:lem:weighted-convolution}, whose hypotheses are $0\le p<1$ and exponent $1/2<1$. To see the dependence on $p$, we split the integral at $s=t/2$. For $s\le t/2$ we have $t-s+a^2\ge(t+a^2)/2$, and the integral of $(s+a^2)^{-p}$ over $[0,t/2]$ is at most $(t+a^2)^{1-p}/(1-p)$. For $s\ge t/2$ we have $(s+a^2)^{-p}\le2^p(t+a^2)^{-p}$, and the integral of $(t-s+a^2)^{-1/2}$ over $[t/2,t]$ is at most $2(t+a^2)^{1/2}$. Combining the two parts, we obtain
\[
 \int_0^t(t-s+a^2)^{-1/2}(s+a^2)^{-p}\,ds\le\Bigl(\frac{\sqrt2}{1-p}+2^{p+1}\Bigr)(t+a^2)^{1/2-p}\le\frac{6}{1-p}(t+a^2)^{1/2-p}.
\]
Measurable sources with the stated bound are integrable since $a>0$, and no other property of $f$ is used.
\end{proof}

\begin{theorem}\label{ch21:thm:enhanced-local-flow}
Fix $L>0$, $1/2<\alpha<2/3$, and $R<\infty$, and let $\kappa=1-3\alpha/2$. There exist $T_R\in(0,1]$, $a_R>0$, and $C_R<\infty$, depending only on $L$, $\alpha$, $R$, and the stencil and chart of \cref{ch21:lem:wilson-local-algebra}, such that the following holds for every mesh $a=L/n\le a_R$. Let $A_0$ be a field on $\Lat n$ whose flow data on $[0,T_R]$ satisfy $\norm{(x_a,y_a)}_{\mathrm{fl},a}\le R$. Then \eqref{ch21:eq:full-equation} has a unique solution on $[0,T_R]$ of the form $A_a=x_a+y_a+r_a$ with $r_a(0)=0$ and finite remainder norm
\begin{equation}\label{ch21:eq:remainder-norm}
 \norm r_{\mathsf R_a}=\sup_{0\le t\le T_R}\bigl\{(t+a^2)^{-\kappa}\norm{r(t)}_\infty+(t+a^2)^{1/2-\kappa}\norm{D_ar(t)}_\infty\bigr\},
\end{equation}
and $\norm{r_a}_{\mathsf R_a}\le C_R$. Uniqueness holds among mild solutions with these flow data and finite remainder norm.

Let $A_0'$ be a second field on $\Lat n$ whose flow data $(x'_a,y'_a)$ satisfy the same bound, the two fields being compared as arrays, without a gauge transformation between them, and let $d_a=\Xnorm{\alpha}{a}(x_a-x'_a)+\Ynorm{\alpha}{a}(y_a-y'_a)$. Then
\[
 \norm{r_a-r'_a}_{\mathsf R_a}\le C_Rd_a,\qquad
 \sup_{s\le t\le T_R}\norm{A_a(t)-A'_a(t)}_{C_a^1}\le C_{R,s}d_a\qquad(0<s<T_R).
\]
After reducing $a_R$, the whole interval lies in the logarithm chart:
\[
 a\sup_{t\le T_R}\norm{A_a(t)}_\infty\le Ra^{1-\alpha}+Ra^{2-2\alpha}+C_Ra(T_R+a^2)^\kappa<r_* .
\]
Consequently, by \cref{ch21:lem:wilson-local-algebra}(6), $e^{aA_a(t)}$ is a periodic time-dependent gauge transform, equal to the identity at $t=0$, of the Wilson flow $\Psi^{(n)}_t(e^{aA_0})$ at physical time $t$. The constants do not depend on the coupling, on $n$ beyond the restriction $a\le a_R$, or on any probability law. They depend on $R$ and $s$, and they are not uniform as $R\to\infty$ or $s\downarrow0$.

The same conclusions hold on every horizon $0<T\le T_R$, with $T_R$ replaced by $T$ in the hypotheses, norms, and conclusions, for meshes $a\le\min\{a_R,\sqrt T\}$; the constants are unchanged.
\end{theorem}

Here a mild solution is a continuous path $A$ on that horizon with $a\norm{A(t)}_\infty<r_*$ and $A(t)=P^a_tA_0+\int_0^tP^a_{t-s}(\mathcal N_a(A,A)+a^{-3}R_3(aA))(s)\,ds$. Uniqueness in \cref{ch21:thm:enhanced-local-flow} holds among the mild solutions $A$ for which $A-x_a-y_a$ has finite remainder norm.

\begin{proof}
We construct $r_a$ as the fixed point of a contraction on a ball for the norm \eqref{ch21:eq:remainder-norm}. The equation for $r$ is obtained by subtracting the equations satisfied by $x_a$ and $y_a$; this removes the most singular source $\mathcal N_a(x_a,x_a)$. We then check, term by term, that the remaining sources are bounded by $(t+a^2)^{-3\alpha/2}$, choose the radius, the time, and the mesh threshold in this order, and prove uniqueness, Lipschitz dependence, and the chart bound. The construction, contraction, estimates, and uniqueness within the constructed ball use the cubic term only through the bounds \eqref{ch21:eq:cubic-physical-bounds} on the set $\{B:a\norm B_\infty\le r_*/2\}$; we use this in the proof of \cref{ch21:thm:common-enhancement-alternative-flow}. Uniqueness in the larger class of chart-valued mild solutions also uses local Lipschitz continuity of the finite-dimensional vector field on the full chart, as explained in Step~5.

\paragraph{Step 1: bounds on the flow data.}
We write
\[
 \beta=\alpha-\tfrac12,\qquad p=\tfrac32\alpha<1,\qquad \kappa=1-p,\qquad \delta=\frac{1-\alpha}{2}>0 .
\]
We may assume $R\ge0$, since otherwise no field satisfies the hypothesis. For a tentative $T\le1/2$ and $a^2\le T$, we set $v=t+a^2$. If the flow data satisfy $\norm{(x,y)}_{\mathrm{fl},a}\le R$ on $[0,T]$, then
\begin{equation}\label{ch21:eq:grade-bounds}
 \begin{array}{ll}
 \norm{x(t)}_\infty\le Rv^{-\alpha/2},&\norm{D_ax(t)}_\infty\le Rv^{-(\alpha+1)/2},\\
 \norm{y(t)}_\infty\le Rv^{-\beta},&\norm{D_ay(t)}_\infty\le Rv^{-\alpha},
 \end{array}
\end{equation}
and these bounds include all translations. Since $v\le2T\le1$ and $\alpha/2-\beta=\delta>0$, we have in particular $\norm{x(t)+y(t)}_\infty\le2Rv^{-\alpha/2}$.

\paragraph{Step 2: the equation for the remainder.}
Recall that $F_a(A)=a^{-3}R_3(aA)$. We take $a\le1$. By \cref{ch21:lem:wilson-local-algebra}(5) and \cref{ch21:lem:stencil-analytic}(2), with $j=0$, and (3), on the set $\{B:a\norm B_\infty\le r_*/2\}$,
\begin{equation}\label{ch21:eq:cubic-physical-bounds}
 \norm{F_a(B)}_\infty\le C\norm B_\infty^3,\qquad
 \norm{F_a(B)-F_a(B')}_\infty\le C\bigl(\norm B_\infty^2+\norm{B'}_\infty^2\bigr)\norm{B-B'}_\infty,
\end{equation}
with $C$ independent of $a$. Since $\partial_tx=\Delta_ax$ and $\partial_ty=\Delta_ay+\mathcal N_a(x,x)$ with $x(0)=A_0$, $y(0)=0$, the path $A=x+y+r$ solves \eqref{ch21:eq:full-equation} if and only if $r(0)=0$ and $\partial_tr=\Delta_ar+\mathcal N_a(A,A)-\mathcal N_a(x,x)+F_a(A)$. Expanding $\mathcal N_a(A,A)$ by bilinearity, we obtain the source
\begin{equation}\label{ch21:eq:remainder-source}
 \begin{split}
 \mathscr F_{x,y}(r)={}&\mathcal N_a(x,y)+\mathcal N_a(y,x)+\mathcal N_a(y,y)\\
 &+\mathcal N_a(x,r)+\mathcal N_a(r,x)+\mathcal N_a(y,r)+\mathcal N_a(r,y)+\mathcal N_a(r,r)+F_a(x+y+r),
 \end{split}
\end{equation}
where every occurrence of $\mathcal N_a$ uses the bilinear map fixed in \cref{ch21:lem:wilson-local-algebra}. The fixed-point equation is
\begin{equation}\label{ch21:eq:remainder-map}
 \mathscr M_{x,y}(r)(t)=\int_0^tP^a_{t-s}\mathscr F_{x,y}(r)(s)\,ds,\qquad r=\mathscr M_{x,y}(r).
\end{equation}

\paragraph{Step 3: bounds on the sources.}
If $\norm r_{\mathsf R_a}\le S$, then $\norm{r(t)}_\infty\le Sv^\kappa$ and $\norm{D_ar(t)}_\infty\le Sv^{\kappa-1/2}$. By \eqref{ch21:eq:Na-form}, we have $\norm{\mathcal N_a(u,w)}_\infty\le C\norm u_\infty\norm{D_aw}_\infty$. Together with \eqref{ch21:eq:grade-bounds}, this gives the following bounds for the quadratic sources, up to a constant depending only on the stencil:
\[
 \begin{array}{c|c|c}
 \text{source}&\text{amplitude}&\text{power of }v\\ \hline
 \mathcal N_a(x,y),\ \mathcal N_a(y,x)&R^2&-p\\
 \mathcal N_a(y,y)&R^2&-p+\delta\\
 \mathcal N_a(x,r),\ \mathcal N_a(r,x)&RS&-p+\delta\\
 \mathcal N_a(y,r),\ \mathcal N_a(r,y)&RS&-p+2\delta\\
 \mathcal N_a(r,r)&S^2&-p+3\delta
 \end{array}
\]
For example, in the third row $\mathcal N_a(x,r)$, with the difference on $r$, has exponent $-\alpha/2+\kappa-1/2=1/2-2\alpha=-p+\delta$, and $\mathcal N_a(r,x)$, with the difference on $x$, has exponent $\kappa-(\alpha+1)/2$, which is the same number. In the fourth row the exponents of $\mathcal N_a(y,r)$ and $\mathcal N_a(r,y)$ are $-\beta+\kappa-1/2$ and $\kappa-\alpha$, both equal to $-p+2\delta$. In the first row the exponents of $\mathcal N_a(x,y)$ and $\mathcal N_a(y,x)$ are $-\alpha/2-\alpha$ and $-\beta-(\alpha+1)/2$, both equal to $-p$. In this way each quadratic term is estimated with its arguments in the order displayed in \eqref{ch21:eq:remainder-source}.

By \eqref{ch21:eq:grade-bounds} and \eqref{ch21:eq:cubic-physical-bounds}, the cubic source at $r=0$ is at most $CR^3v^{-p}$. For $r,r'$ in the ball of radius $S$, by \eqref{ch21:eq:cubic-physical-bounds} we have
\[
 \begin{split}
 \norm{F_a(x+y+r)-F_a(x+y+r')}_\infty
 &\le C\bigl\{R^2v^{-\alpha}+S^2v^{2\kappa}\bigr\}v^\kappa\norm{r-r'}_{\mathsf R_a}\\
 &\le C(R^2+S^2)v^{-p+2\delta}\norm{r-r'}_{\mathsf R_a},
 \end{split}
\]
where we used $-\alpha+\kappa=-p+2\delta$ and $v^{3\kappa}\le v^{-p+2\delta}$, the exponents differing by $2-2\alpha=4\delta>0$, with $v\le1$. Subtracting each quadratic row gives the same table with one factor $S$ replaced by $\norm{r-r'}_{\mathsf R_a}$. Bounding every positive extra power of $v$ by its maximum on $[0,T]$, we obtain
\begin{equation}\label{ch21:eq:source-lipschitz}
 \begin{split}
 \norm{\mathscr F_{x,y}(0)(t)}_\infty&\le K_Rv^{-p},\\
 \norm{\mathscr F_{x,y}(r)(t)-\mathscr F_{x,y}(r')(t)}_\infty&\le K_{R,S}(2T)^\delta v^{-p}\norm{r-r'}_{\mathsf R_a},
 \end{split}
\end{equation}
where $K_R$ depends only on $R$ and the stencil and chart, and $K_{R,S}$ depends in addition on $S$.

\paragraph{Step 4: choice of the parameters.}
By \cref{ch21:lem:source-convolution} with $p=3\alpha/2$,
\[
 \norm{\mathscr M_{x,y}(0)}_{\mathsf R_a}\le C_{\alpha,L}K_R,\qquad
 \norm{\mathscr M_{x,y}(r)-\mathscr M_{x,y}(r')}_{\mathsf R_a}\le C_{\alpha,L}K_{R,S}(2T)^\delta\norm{r-r'}_{\mathsf R_a}.
\]
We choose $S=1+2C_{\alpha,L}K_R$, and then $T_R\in(0,1/2]$ so that $C_{\alpha,L}K_{R,S}(2T_R)^\delta\le1/2$. Neither choice involves the mesh. We then reduce $a_R$ so that $a_R\le\min(1,\sqrt{T_R})$ and
\begin{equation}\label{ch21:eq:reserved-chart}
 Ra_R^{1-\alpha}+Ra_R^{2-2\alpha}+Sa_R(2T_R)^\kappa<r_*/2 .
\end{equation}
All three exponents of $a_R$ are positive. Since $v\ge a^2$, we have $av^{-\alpha/2}\le a^{1-\alpha}$, $av^{-\beta}\le a^{2-2\alpha}$, and $av^\kappa\le a(2T_R)^\kappa$, so every candidate $x+y+r$ with $\norm r_{\mathsf R_a}\le S$ satisfies $a\norm{x+y+r}_\infty<r_*/2$ for $a\le a_R$. In particular, \eqref{ch21:eq:cubic-physical-bounds} is never used outside its domain.

\paragraph{Step 5: existence and uniqueness.}
On a fixed lattice, the continuous paths $r$ on $[0,T_R]$ with $r(0)=0$ and finite $\mathsf R_a$ norm form a complete space: $v$ is bounded below by $a^2>0$, there are finitely many coordinates, and the differences are continuous linear maps. By Step~4 and the choice of $S$, $\mathscr M_{x,y}$ maps the closed ball of radius $S$ into itself and is a contraction with constant $1/2$ there. Starting from zero, successive iterates differ by at most $2^{-m}$ times the first difference, so they converge in this space to a fixed point. The same estimate gives uniqueness inside the ball. The heat convolution vanishes at $t=0$, so $r(0)=0$. This constructs the solution, and we take $C_R\ge S$.

Uniqueness in the larger class of the theorem does not require an a priori bound on the radius of a second remainder. On a fixed lattice, a continuous mild solution in the chart is differentiable, since its heat integral is finite dimensional, and it satisfies the ordinary differential equation \eqref{ch21:eq:full-equation}. On a compact subinterval of the time interval on which both solutions stay in the full chart, local Lipschitz continuity of the analytic vector field gives a finite Lipschitz constant $K_a$. For two solutions with the same initial value, $\sup_{u\le t}\abs{A(u)-A'(u)}\le K_at\sup_{u\le t}\abs{A(u)-A'(u)}$. Taking $K_at<1$ and restarting at time $t$ proves equality on that interval, and finitely many such intervals give equality on the whole common interval. The flow data are determined by the initial value, so this proves uniqueness among mild solutions with the given flow data and finite remainder norm. The argument needs no bound on $K_a$ that is uniform in $a$.

\paragraph{Step 6: Lipschitz dependence.}
For two flow data in the ball, \eqref{ch21:eq:grade-bounds} applies to their differences with $R$ replaced by $d_a$. In each quadratic term of \eqref{ch21:eq:remainder-source}, we write the difference by changing first the first argument and then the second. The first three terms are then bounded by $C_Rd_av^{-p}$, and the terms involving a fixed remainder of norm at most $S$ by $C_{R,S}d_av^{-p}$, since $v\le1$. For the cubic term, the difference of $x+y$ is at most $2d_av^{-\alpha/2}$ and both arguments are bounded by $(2R+S)v^{-\alpha/2}$, so by \eqref{ch21:eq:cubic-physical-bounds} its difference is also at most $C_{R,S}d_av^{-p}$. Writing $r-r'=(\mathscr M_{x,y}(r)-\mathscr M_{x',y'}(r))+(\mathscr M_{x',y'}(r)-\mathscr M_{x',y'}(r'))$ and applying \cref{ch21:lem:source-convolution} to the first difference and the contraction estimate to the second, we obtain
\[
 \norm{r-r'}_{\mathsf R_a}\le C_{R,S,\alpha,L}d_a+\tfrac12\norm{r-r'}_{\mathsf R_a}.
\]
We enlarge $C_R$ to absorb the factor two. On $[s,T_R]$ all weights in \eqref{ch21:eq:grade-bounds} and in \eqref{ch21:eq:remainder-norm} are bounded by constants depending only on $s$, $R$, $\alpha$, and $L$. Adding the bounds for $x-x'$, $y-y'$, and $r-r'$, we obtain the estimate for $\norm{A(t)-A'(t)}_{C_a^1}$.

\paragraph{Step 7: the chart and the identification.}
Since the value bounds for $x$ and $y$ decrease in time and the value bound for the remainder increases, we have
\[
 a\sup_{t\le T_R}\norm{x(t)+y(t)+r(t)}_\infty\le Ra^{1-\alpha}+Ra^{2-2\alpha}+C_Ra(T_R+a^2)^\kappa .
\]
If necessary we reduce $a_R$ again after the last enlargement of $C_R$, so that this bound is less than $r_*$ on the whole interval. The last term is of order $a$; it is not replaced by its smaller value at $t=0$. Part (6) of \cref{ch21:lem:wilson-local-algebra} now applies on $[0,T_R]$ and identifies $e^{aA_a(t)}$ with the gauge transform of the Wilson flow by the periodic damping gauge transformation, which is the identity at $t=0$. All choices above have the stated dependence. The proof gives $T_R\le1/2$ and $a_R\le\min(1,\sqrt{T_R})$.
\end{proof}

\section{Bilinear estimates for the Duhamel integral}\label{ch21:sec:bilinear}

The probabilistic estimates of \cref{ch23:chapter,ch24:chapter,ch25:chapter} decompose the flow data into many pieces and estimate the Duhamel terms of their products. The following lemma bounds such a term when one argument is a heat path with the regularity of $x_a$ and the other a heat path with the better exponent $\sigma<1-\alpha$. Since $\mathcal N_a$ is not symmetric, we estimate $\Duhamel a(u,v)$ and $\Duhamel a(v,u)$ separately.

\begin{lemma}\label{ch21:lem:ordered-duhamel-products}
Fix $L,T>0$, $1/2<\alpha=\alpflow<2/3$, and $0<\sigma<1-\alpha$. For every mesh $a=L/n$, $n\ge4$, and all fields $f,g$ on $\Lat n$, let $u(t)=P^a_tf$ and $v(t)=P^a_tg$. Then, with the norms \eqref{ch21:eq:flow-norms} on $[0,T]$,
\[
 \Ynorm{\alpha}{a}\bigl(\Duhamel a(u,v)\bigr)+\Ynorm{\alpha}{a}\bigl(\Duhamel a(v,u)\bigr)\le C_{L,T,\alpha,\sigma}(T+a^2)^{(\alpha-\sigma)/2}\,\Xnorm{\alpha}{a}(u)\,\Hnorm{\sigma}{a}(g).
\]
In particular the same right side bounds $\Ynorm{\alpha}{a}(\Polarized a(u,v))$. The constant depends only on $L$, $T$, $\alpha$, $\sigma$, and the stencil of $\mathcal N_a$; it does not depend on the mesh, the fields, the coupling, or any probability law. The estimate includes $t=0$, all translations in the stencil, and every first difference. For $a\le1$ it follows from heat kernel estimates uniformly in $a$; the finitely many lattices with $1<a\le L/4$ are included by a finite maximum.
\end{lemma}

\begin{proof}
We first assume $a\le1$. The horizon $T$ is the same in the norms and in \cref{ch13:lem:heat-and-chaining}; every heat time below is $t-s\in[0,T]$, so the heat estimates are used only on this fixed horizon, with the constant mode included. Let $w(t)=t+a^2$, $K_u=\Xnorm{\alpha}{a}(u)$, and $K_g=\Hnorm{\sigma}{a}(g)$. By the definition of the norms, for $0\le s\le T$,
\[
 \begin{array}{ll}
 \norm{u(s)}_\infty\le K_uw(s)^{-\alpha/2},&\norm{D_au(s)}_\infty\le K_uw(s)^{-(\alpha+1)/2},\\
 \norm{v(s)}_\infty\le K_gw(s)^{-\sigma/2},&\norm{D_av(s)}_\infty\le K_gw(s)^{-(\sigma+1)/2}.
 \end{array}
\]
By \eqref{ch21:eq:Na-form}, both $\mathcal N_a(u(s),v(s))$ and $\mathcal N_a(v(s),u(s))$ are bounded by $CK_uK_gw(s)^{-p}$, where
\[
 p=\frac{\alpha+\sigma+1}{2}<1 .
\]
The bound for $\mathcal N_a(u(s),v(s))$ uses the displayed bound on $D_av$, and the bound for $\mathcal N_a(v(s),u(s))$ uses the displayed bounds on $v$ and $D_au$.

By \cref{ch13:lem:heat-and-chaining} with zero and one difference, for either Duhamel term $z$,
\[
 \begin{split}
 \norm{z(t)}_\infty&\le CK_uK_g\int_0^tw(s)^{-p}\,ds\le CK_uK_gw(t)^{1-p},\\
 \norm{D_az(t)}_\infty&\le C_{L,T}K_uK_g\int_0^t(t-s+a^2)^{-1/2}w(s)^{-p}\,ds\le C_{L,T,p}K_uK_gw(t)^{1/2-p}.
 \end{split}
\]
In the last inequality we used \cref{ch13:lem:weighted-convolution}, whose hypotheses are $0<p<1$ and exponent $1/2<1$. The weight of the value in $\Ynorm{\alpha}{a}$ adds $\beta=\alpha-1/2$, and the weight of the difference adds $\alpha$; both resulting powers of $w(t)$ equal $(\alpha-\sigma)/2>0$. Their suprema on $[0,T]$ are bounded by $(T+a^2)^{(\alpha-\sigma)/2}$. At $t=0$ both integrals vanish. Every translation in the stencil is an isometry and commutes with the heat semigroup and with differences. Adding the bounds for $\Duhamel a(u,v)$ and $\Duhamel a(v,u)$ proves the inequality, and the triangle inequality implies the bound for $\Polarized a$. For $a\le1$ the constant consists of the constant of the stencil, the two heat kernel constants on the horizon $T$, and the constant of the scalar convolution estimate.

It remains to include $a>1$ at the fixed side $L$. Let
\[
 \mathcal I_L=\{n\in\N:4\le n<L\},\qquad a_n=L/n .
\]
This finite set consists of the possible coarse lattices, and it is empty when $L\le4$. The formula \eqref{ch21:eq:Na-form} and its bound hold for every $a>0$, since they use no smallness of $a$; let $C_{\mathrm{st}}$ be the constant in that bound. For every field $h$, each difference satisfies $\norm{D^{\pm}_{a,j}h}_\infty\le2a^{-1}\norm h_\infty$, since translations preserve the supremum, and the heat semigroup contracts the supremum. Hence, for the two argument orders displayed below,
\[
 \norm{\mathcal N_a(P^a_sf,P^a_sg)}_\infty,\ \norm{\mathcal N_a(P^a_sg,P^a_sf)}_\infty\le2C_{\mathrm{st}}a^{-1}\norm f_\infty\norm g_\infty .
\]
For either Duhamel term $z$, we obtain
\[
 \norm{z(t)}_\infty\le2C_{\mathrm{st}}Ta^{-1}\norm f_\infty\norm g_\infty,\qquad\norm{D_az(t)}_\infty\le2a^{-1}\norm{z(t)}_\infty,
\]
and the second inequality holds for all translated difference components. With $\beta=\alpha-1/2>0$ and $\eta=(\alpha-\sigma)/2>0$, the two weights of $\Ynorm{\alpha}{a}$ are maximal at $t=T$. The terms at $t=0$ of the input norms give $K_u\ge a^\alpha\norm f_\infty$ and $K_g\ge a^\sigma\norm g_\infty$. The sum of the two output norms is then at most
\begin{equation}\label{ch21:eq:coarse-ordered-product}
 4C_{\mathrm{st}}Ta^{-1-\alpha-\sigma}\bigl\{(T+a^2)^\beta+2a^{-1}(T+a^2)^\alpha\bigr\}K_uK_g .
\end{equation}
We define
\[
 C_{\mathrm{coarse}}=\max_{n\in\mathcal I_L}4C_{\mathrm{st}}Ta_n^{-1-\alpha-\sigma}\bigl\{(T+a_n^2)^{\beta-\eta}+2a_n^{-1}(T+a_n^2)^{\alpha-\eta}\bigr\},
\]
with value zero if $\mathcal I_L$ is empty. It is finite and depends only on $L$, $T$, $\alpha$, $\sigma$, and the stencil, and \eqref{ch21:eq:coarse-ordered-product} is at most $C_{\mathrm{coarse}}(T+a^2)^\eta K_uK_g$ on every coarse lattice. Taking the maximum of $C_{\mathrm{coarse}}$ and the constant for $a\le1$ proves the lemma.
\end{proof}

\section{Gauge transformations, energy, and loop observables}\label{ch21:sec:gauge}

We next control changes of gauge, holonomies, the lattice energy, and exponential transforms of bounded observables.

For a closed lattice path based at $z$, the holonomy of a configuration changes by conjugation at $z$ under a lattice gauge transformation, so only conjugation-invariant functions of it, such as characters, are gauge invariant. For a smooth connection $b$ and a smooth gauge transformation $k$ we use $b^k=kbk^{-1}-(dk)k^{-1}$, as in \cref{ch01:def:orbit-space}, and we write $b|_a$ for the field $(b|_a)_i(x)=b_i(x)$ obtained by restriction to the sites. The parallel transport along a path $\ell$ solves $H'(s)=H(s)b(\ell(s))\dot\ell(s)$, $H(0)=\Id$.

\begin{lemma}\label{ch21:lem:local-matrix-gauge-and-loops}
The following deterministic statements hold on the periodic lattice.
\begin{enumerate}
\item Let $k$ be a smooth periodic gauge transformation and $b$ a smooth connection. For a field $A$ define
\[
 \mathscr G_{a,k}(A)_i(x)=a^{-1}\Log\bigl(k(x)e^{aA_i(x)}k(x+ae_i)^{-1}\bigr),
\]
the logarithm of the lattice gauge transform of $e^{aA}$ by the restriction of $k$ to the sites. On every fixed ball $\{\norm A_{C_a^1}\le\rho\}$, for sufficiently small $a$,
\[
 \norm{\mathscr G_{a,k}(A)-\mathscr G_{a,k}(A')}_{C_a^1}\le C_k\norm{A-A'}_{C_a^1},\qquad
 \norm{\mathscr G_{a,k}(b|_a)-(b^k)|_a}_{C_a^1}\le C_{k,b}a .
\]
The constants and the threshold for $a$ depend on $\rho$, $\norm k_{C^3}$, and, for the second bound, $\norm b_{C^2}$; they do not depend on the mesh. For a coordinate edge from $x$ to $x+ae_i$, the parallel transport of $b$ along the edge and $e^{ab_i(x)}$ differ by at most $C\norm b_{C^1}a^2$ in operator norm. The products of these matrices along a lattice path of physical length at most $\ell$ differ by at most $C_{\ell,b}a$, and so do their normalized traces.
\item Let $A_a$ and $A'_a$ be the solutions of \cref{ch21:thm:enhanced-local-flow} for two fields $A_0,A_0'$ on the same lattice, compared as arrays, and let $d_a$ be as there. For every $0<s<T_R$, every closed lattice path of physical length at most $\ell$, and every $t\in[s,T_R]$, the normalized traces of the holonomies of $\Psi^{(n)}_t(e^{aA_0})$ and $\Psi^{(n)}_t(e^{aA_0'})$ along the path differ by at most $C_{R,s,\ell}d_a$. For $0\le t\le T_R$ we also have
\[
 \norm{D_a(A_a-A'_a)(t)}_\infty\le C_Rd_a\bigl\{(t+a^2)^{-(\alpha+1)/2}+(t+a^2)^{-\alpha}+(t+a^2)^{\kappa-1/2}\bigr\}.
\]
Let $\lambda_a=a^{-2}\phi(aA_a)$ and $\lambda'_a$ be the physical damping generators \eqref{ch21:eq:lattice-damping-generator} of the two solutions. Then $\norm{\lambda_a-\lambda'_a}_\infty\le C\norm{D_a(A_a-A'_a)}_\infty$ and $\int_0^{T_R}\norm{\lambda_a(t)-\lambda'_a(t)}_\infty\,dt\le C_Rd_a$, uniformly in $a$. The two damping gauge transformations $k,\widetilde k$ of \cref{ch21:lem:wilson-local-algebra}(6), both equal to the identity at $t=0$, satisfy $\norm{k_x(t)-\widetilde k_x(t)}_{\mathrm{op}}\le C_Rd_a$ for every site $x$ and $0\le t\le T_R$. For a closed path based at $z$, the holonomies $H_{\mathrm d}(t)$ of the damped links $e^{aA_a(t)}$ and $H_{\mathrm W}(t)$ of $\Psi^{(n)}_t(e^{aA_0})$ satisfy $H_{\mathrm d}(t)=k_z(t)H_{\mathrm W}(t)k_z(t)^{-1}$. Consequently the based holonomy matrices of the two Wilson flows along such a path differ by at most $C_{R,s,\ell}d_a$ for the same $0<s<T_R$ and $t\in[s,T_R]$.
\end{enumerate}
The constants in part (2) have the dependence of \cref{ch21:thm:enhanced-local-flow}, and depend in addition on $s$ and $\ell$ as indicated.
\end{lemma}

\begin{proof}
We use the operator norm for matrix products; it is equivalent to the norm on $\su$ with numerical constants.

\paragraph{Part (1): smooth gauge transformations.}
We define
\[
 h_{a,i}(x)=k(x)k(x+ae_i)^{-1},\qquad q_{a,i}(x)=a^{-1}\Log h_{a,i}(x).
\]
These are defined for all sufficiently small $a$, depending on $\norm k_{C^1}$ and a fixed margin of the logarithm chart. We claim that $\norm{q_{a,i}}_{C^2}\le C_k$ and
\begin{equation}\label{ch21:eq:sampled-gauge-generator}
 \norm{q_{a,i}+(\partial_ik)k^{-1}}_{C^1}\le C_ka,
\end{equation}
where here and below $C^j$ norms of functions depending on the parameter $a$ are norms of continuous functions on $\Torus$, taken before restriction to the sites. To verify this without dividing a remainder by $a$, we set $h_i(u,x)=k(x)k(x+ue_i)^{-1}$. Then $h_i(0,x)=\Id$ and $\partial_uh_i(0,x)=-(\partial_ik)k^{-1}$. Taylor's formula with integral remainder for $\Log h_i(u,x)$ in $u$ gives \eqref{ch21:eq:sampled-gauge-generator}, using two derivatives in $u$ and one in $x$. For the bound in $C^2$, we use instead $q_{a,i}=\int_0^1\partial_u\Log h_i(ua,x)\,du$ with two spatial derivatives. These derivatives involve at most three derivatives of $k$; since $k^{-1}=k^*$, the inverse has the same derivative bounds.

Let $B_i(x)=\Ad(k(x))A_i(x)$. The transformed link is $k(x)e^{aA_i(x)}k(x+ae_i)^{-1}=e^{aB_i(x)}e^{aq_{a,i}(x)}$. The function
\[
 F_a(B,q)=a^{-1}\Log\bigl(e^{aB}e^{aq}\bigr)=B+q+aK_a(B,q)
\]
has a removable singularity at $a=0$, and $K_a$ and its derivatives of fixed order are bounded on each fixed bounded set of $(B,q)$, for sufficiently small $a$. Indeed, the convergent product and logarithm series have linear term $a(B+q)$, all other terms carry at least $a^2$, and their geometric majorants can be differentiated on a smaller ball. We conclude that $\mathscr G_{a,k}(A)_i(x)=F_a(B_i(x),q_{a,i}(x))$, and the transformed links lie in the logarithm chart.

For the first bound of part (1), let $A,A'$ lie in the ball. Then $B$, $D_aB$, and the corresponding quantities for $A'$ are bounded in terms of $\rho$ and $k$. We write
\[
 F_a(B,q)-F_a(B',q)=\int_0^1\partial_BF_a\bigl(B'+u(B-B'),q\bigr)(B-B')\,du .
\]
By the shifted product rule, a difference $D_a$ of this expression falls either on $B-B'$ or on the coefficient under the integral. In the second case, the integral form of the chain rule used in the proof of \cref{ch21:lem:stencil-analytic} bounds it by $C(\norm{D_aB}_\infty+\norm{D_aB'}_\infty+\norm{D_aq}_\infty)\norm{B-B'}_\infty$. It follows that the $C_a^1$ norm of the difference is at most $C_k\norm{A-A'}_{C_a^1}$. Forward and backward differences obey the same calculation, with a backward translation in place of a forward one. For a sample $A=b|_a$ of a smooth connection, \eqref{ch21:eq:sampled-gauge-generator} in $F_a=B+q+aK_a$ shows that $\mathscr G_{a,k}(b|_a)_i$ is the restriction of $\Ad(k)b_i-(\partial_ik)k^{-1}+O_{k,b}(a)=(b^k)_i+O_{k,b}(a)$, the error being of order $a$ in continuous $C^1$. Restriction to the sites preserves this bound for both differences, since $D_{a,j}^+f(x)=\int_0^1\partial_jf(x+uae_j)\,du$ and the backward difference is the average of $\partial_jf$ over the preceding segment. This proves both bounds.

For the transport, let $V(s)$ solve $V'=Vb_i(x+se_i)$, $V(0)=\Id$, and let $E(s)=e^{sb_i(x)}$. The derivative of $V(s)E(a-s)$ is $V(s)(b_i(x+se_i)-b_i(x))E(a-s)$, whose outer factors are unitary. Integrating from $0$ to $a$, we obtain
\[
 \norm{V(a)-E(a)}_{\mathrm{op}}\le\int_0^a\norm{b_i(x+se_i)-b_i(x)}_{\mathrm{op}}\,ds\le Ca^2\norm b_{C^1}.
\]
Reversed edges use inverses, and $\norm{V^{-1}-E^{-1}}=\norm{V-E}$. For a product of $m$ such factors, we replace the factors one at a time; the other factors are unitary, so the errors add up to at most $mCa^2\norm b_{C^1}$, and $ma\le\ell$ gives $C_{\ell,b}a$. A normalized trace has absolute value at most the operator norm, so the same bound holds for traces.

\paragraph{Part (2): holonomies and damping gauge transformations.}
For skew-Hermitian $X,Y$, differentiating $e^{(1-u)X}e^{uY}$ in $u$, we find
\[
 e^X-e^Y=\int_0^1e^{(1-u)X}(X-Y)e^{uY}\,du,
\]
and hence $\norm{e^{aA_e}-e^{aA'_e}}_{\mathrm{op}}\le Ca\abs{A_e-A'_e}$; inverses satisfy the same bound. Telescoping along a closed path with at most $\ell/a$ links, we obtain the bound $C\ell\norm{A(t)-A'(t)}_\infty$ for the difference of the holonomies of the damped links. By \cref{ch21:thm:enhanced-local-flow} on $[s,T_R]$, this is at most $C_{R,s,\ell}d_a$. The holonomy of the Wilson flow is conjugate to the damped holonomy at the basepoint, so the two have the same trace, and the trace bound follows.

Before the time weights are suppressed, Step~6 of the proof of \cref{ch21:thm:enhanced-local-flow} gives exactly
\[
 \norm{D_a(A-A')(t)}_\infty\le C_Rd_a\bigl\{(t+a^2)^{-(\alpha+1)/2}+(t+a^2)^{-\alpha}+(t+a^2)^{\kappa-1/2}\bigr\},
\]
the three terms coming from $x-x'$, $y-y'$, and $r-r'$. By \eqref{ch21:eq:lattice-damping-generator}, the damping generator is a linear combination of differences of $A$, so $\norm{\lambda_a-\lambda'_a}_\infty$ is at most a numerical constant times the last display. The three negative powers have exponents $(\alpha+1)/2$, $\alpha$, and $1/2-\kappa$, all strictly less than one. For $0\le q<1$,
\[
 \int_0^{T_R}(t+a^2)^{-q}\,dt\le\int_0^{T_R}t^{-q}\,dt=\frac{T_R^{1-q}}{1-q},
\]
which yields the bound on the integral of $\norm{\lambda_a-\lambda'_a}_\infty$, uniformly in $a$.

Let $k$ and $\widetilde k$ solve $\dot k=\lambda k$ and $\dot{\widetilde k}=\lambda'\widetilde k$ with identity initial values. Direct differentiation gives
\[
 \frac{d}{dt}\bigl(k^{-1}\widetilde k\bigr)=k^{-1}(\lambda'-\lambda)\widetilde k,
\]
and the outer factors are unitary. Integrating, we obtain $\sup_x\norm{k_x(t)-\widetilde k_x(t)}_{\mathrm{op}}=\sup_x\norm{\Id-k_x(t)^{-1}\widetilde k_x(t)}_{\mathrm{op}}\le\int_0^t\norm{\lambda-\lambda'}_\infty\le C_Rd_a$. No exponential factor depending on the individual generators appears. For a closed path based at $z$, the damped links are $k_xU_{xy}k_y^{-1}$ by \cref{ch21:lem:wilson-local-algebra}(6), so $H_{\mathrm d}=k_zH_{\mathrm W}k_z^{-1}$. Undoing the two dampings adds at most $2\norm{k_z-\widetilde k_z}_{\mathrm{op}}\le2C_Rd_a$ to the difference of the damped holonomies, which implies the bound for the based holonomy matrices of the Wilson flows. Here we used that both damping gauge transformations start at the identity.
\end{proof}

\begin{lemma}\label{ch21:lem:lattice-energy}
Write
\[
 \mathcal E_a(U)=\frac4a\sum_pq(U_p),\qquad F_{a,p}=a^{-2}\Log U_p,\qquad \norm{F_a}_{2,a}^2=a^3\sum_p\abs{F_{a,p}}^2 .
\]
There exist numerical constants $n_{\mathrm{cov}},r_{\mathrm{cov}},c_0,c,C>0$ such that the following holds for $n\ge n_{\mathrm{cov}}$. If $\abs{\Log U_p}\le r_{\mathrm{cov}}$ for every plaquette, then $c\norm{F_a}_{2,a}^2\le\mathcal E_a(U)\le C\norm{F_a}_{2,a}^2$. The Wilson flow $U(t)=\Psi^{(n)}_t(U(0))$ exists for all $t\ge0$, and $\mathcal E_a(U(t))$ is nonincreasing. If the plaquette bound holds at a time $t_0$, $\mathcal E_a(U(t_0))\le E_0$, and $aE_0\le c_0$, then $\abs{\Log U_p(t)}\le r_{\mathrm{cov}}/2$ for every plaquette and every $t\ge t_0$. No smallness of $E_0$ itself is assumed.
\end{lemma}

The normalization of $\mathcal E_a$ differs by a factor two from the lattice energy \eqref{s2:eq:lattice-energy}: $\mathcal E_a=\mathsf E_a/2$. For $U=e^{aA}$ with $A=b|_a$ the sample of a smooth connection, $\Log U_{p_{ij}(x)}=a^2F_{ij}(x)+O(a^3)$ and $q(e^X)=\abs X^2/8+O(\abs X^4)$, so $\mathcal E_a(U)$ approximates $(1/2)\sum_{i<j}\int_{\Torus}\abs{F_{ij}}^2\,dx=E_L(b)/2$ and $\mathsf E_a(U)$ approximates $E_L(b)$; see \cref{ch26:lem:lattice-energy-supplier}.

\begin{proof}[Proof of \cref{ch21:lem:lattice-energy}]
By \cref{ch02:lem:haar-and-forests}, on the principal chart of the plaquette variables, $\abs{\Log U_p}^2/(2\pi^2)\le q(U_p)\le\abs{\Log U_p}^2/8$. Since $\norm{F_a}_{2,a}^2=a^{-1}\sum_p\abs{\Log U_p}^2$, we may take $c=2/\pi^2$ and $C=1/2$. We choose any numerical $0<r_{\mathrm{cov}}<1$ and take $n_{\mathrm{cov}}=4$.

On a fixed lattice the configuration space is a compact manifold and the Wilson vector field is smooth, so its flow exists for all times by the standard theorem on smooth vector fields on compact manifolds: a solution on a maximal interval with a finite endpoint would, by the bounded speed, have a limit at that endpoint, from which it could be continued. Along the flow,
\begin{equation}\label{ch21:eq:lattice-energy-descent}
 \frac{d}{dt}\mathcal E_a(U(t))=-\frac{16}{a^3}\norm{\nabla E_W(U(t))}_2^2\le0,\qquad E_W=\sum_pq(U_p),
\end{equation}
since $\mathcal E_a=4E_W/a$ and $U(t)$ moves with velocity $-(4/a^2)\nabla E_W$. An added gauge velocity contributes zero to this derivative, since $E_W$ is invariant under lattice gauge transformations at the link endpoints. Under the assumptions at $t_0$, each nonnegative plaquette term satisfies $q(U_p(t))\le aE_0/4$ for $t\ge t_0$. We fix $0<c_0\le2(1-\cos(r_{\mathrm{cov}}/4))$. Then $q(U_p(t))<1-\cos(r_{\mathrm{cov}}/4)$. Since $q(U)=1-\cos(\groupdist(U)/2)$ and this function is strictly increasing for $0\le\groupdist(U)\le2\pi$, we obtain $\groupdist(U_p(t))<r_{\mathrm{cov}}/2$. These plaquette variables avoid $-\Id$, and their principal logarithms have norm $\groupdist(U_p(t))<r_{\mathrm{cov}}/2$. This argument uses only the energy of the compact configuration; it requires no representative with small link variables and no curvature estimate at later times, and $E_0$ may be large.
\end{proof}

\begin{lemma}\label{ch21:lem:exponential-transforms}
Let $W=(W_i)_{i=1}^m$ and $W'=(W'_i)_{i=1}^m$ be random vectors in $\R^m$ on a common probability space with $\abs{W_i},\abs{W'_i}\le1$. For a number $U\ge0$ and $u\in\C^m$ with $\sum_i\abs{u_i}\le U$,
\[
 \bigl\lvert\E e^{u\cdot W}-\E e^{u\cdot W'}\bigr\rvert\le e^{U}U\,\E\norm{W-W'}_\infty .
\]
More generally, for every event $\mathcal O$,
\[
 \bigl\lvert\E e^{u\cdot W}-\E e^{u\cdot W'}\bigr\rvert\le e^{U}U\,\E\bigl[\norm{W-W'}_\infty\one_{\mathcal O^c}\bigr]+2e^{U}\Prob(\mathcal O).
\]
For real $u$ with $\sum_i\abs{u_i}\le U$, $\E e^{u\cdot W}\ge e^{-U}$. Let $U_*>0$ satisfy $e^{U_*}-1<1/2$. On the complex neighborhood $\mathcal V=\{u:\sum_i\abs{u_i}<U_*\}$, the transform $\E e^{u\cdot W}$ has an analytic logarithm vanishing at $u=0$, and if a sequence of such transforms converges uniformly on compact subsets of $\mathcal V$, then every partial derivative of fixed order of their logarithms converges uniformly on compact subsets of $\mathcal V$. For characters of representations of dimensions $d_i$, the same statements hold with the bounds $\abs{W_i},\abs{W'_i}\le d_i$ and with $\sum_i\abs{u_i}$ replaced by $\sum_id_i\abs{u_i}$.
\end{lemma}

\begin{proof}
The segment from $W$ to $W'$ stays in the unit cube. For complex $u$ with $\sum_i\abs{u_i}\le U$, by the fundamental theorem of calculus we have
\[
 \bigl\lvert e^{u\cdot W}-e^{u\cdot W'}\bigr\rvert\le\int_0^1e^{\operatorname{Re}(u\cdot((1-v)W+vW'))}\sum_i\abs{u_i}\abs{W_i-W'_i}\,dv\le e^{U}U\norm{W-W'}_\infty .
\]
Taking expectations, we obtain the first bound. On $\mathcal O$ each of the two integrands has modulus at most $e^{U}$, which gives the second bound. For real $u$ the integrand is at least $e^{-U}$.

Since the observables are bounded, the exponential series and each of its derivatives converge uniformly on bounded sets of $u$, so $M(u)=\E e^{u\cdot W}$ is entire. Moreover $\abs{M(u)-1}\le e^{\sum_i\abs{u_i}}-1$, which is less than $1/2$ on $\mathcal V$. Hence
\[
 \log M(u)=\sum_{m\ge1}\frac{(-1)^{m+1}}m\bigl(M(u)-1\bigr)^m
\]
converges uniformly on $\mathcal V$ and vanishes at the origin. Integrating $1/w$ along the segment between two points of the disc $\{\abs{w-1}<1/2\}$ shows that the logarithms of two such transforms differ by at most twice the difference of the transforms. In particular, uniform convergence of transforms on a compact subset of $\mathcal V$ implies uniform convergence of their logarithms there. For a multi-index $\nu$ and a compact set in $\mathcal V$, we choose closed polydiscs of radii $\rho_j>0$ around its points lying in a compact subset of $\mathcal V$. The Cauchy integral formula bounds the difference of the derivatives $\partial^\nu$ at the center by $\nu!\prod_j\rho_j^{-\nu_j}$ times the supremum of the difference of the logarithms on the distinguished boundary, and the convergence of derivatives follows. For characters of dimensions $d_i$, the same calculation applies with $\sum_i\abs{u_i}$ replaced by $\sum_id_i\abs{u_i}$ and the bound $1$ replaced by $d_i$.
\end{proof}

\section{Smooth solutions of the Yang--Mills heat flow}\label{ch21:sec:continuum}

In this subsection we work on the trivial periodic $\SU$ bundle over $\Torus$. For an integer $r\ge1$ let $\mathcal A^r=C^r(\Torus;\su^3)$, with the norm $\norm b_{C^r}$ given by the maximum of all component derivatives of order at most $r$; replacing it by their finite sum changes only constants depending on $r$. We write $\mathcal A^\infty=\SpaceA$ for the smooth connections. The Yang--Mills heat flow $\partial_tA_i=\sum_jD_jF_{ji}=-(d_A^*F)_i$ and its semigroup $\Flowcov$ on smooth periodic gauge orbits are as in \cref{ch01:def:orbit-space}. The DeTurck equation is
\begin{equation}\label{ch21:eq:deturck}
 \partial_tb_i=\Delta b_i+\sum_j\bigl\{2[b_j,\partial_jb_i]-[b_j,\partial_ib_j]+[b_j,[b_j,b_i]]\bigr\},
\end{equation}
and we write its right side as $\Delta b+\mathscr N(b)$, with $\mathscr N=\mathscr N_2+\mathscr N_3$ the sum of its quadratic and cubic parts. A mild solution on $[0,d]$ is a path $b\in C([0,d];\mathcal A^r)$ with $b(t)=P_tb_0+\int_0^tP_{t-s}\mathscr N(b(s))\,ds$, where $P_t$ is the continuum heat semigroup acting on each component.

\paragraph{Inputs from the literature.}
We use the following deterministic statements; page numbers refer to the arXiv versions cited. These papers work on the unit torus with a compact Lie group and the trivial bundle, and $\SU$ is allowed.
\begin{enumerate}
\item[(C1)] \cite[Definition~3.13, pp.~24--25, and Theorem~3.14, p.~25]{CCState2023v4}. For every initial connection in $H^1$ there exists a unique solution of the Yang--Mills heat flow in the following class: it is continuous with values in $H^1$, its curvature $F(t)$ lies in $H^1$ for $t>0$, it has a strong $L^2$ time derivative equal to $-d_A^*F$, its curvature is bounded in $L^\infty$ on compact intervals of positive times, and $t^{3/4}\norm{F(t)}_\infty$ is bounded near $t=0$. Smooth initial data give a solution that is smooth up to $t=0$. The proof of this theorem \cite[Appendix~B, p.~58]{CCState2023v4} obtains existence from Charalambous and Gross \cite[Theorem~2.5]{CharalambousGross2013} or R\aa de \cite[Theorem~1]{Rade1992}, uniqueness from \cite[Theorem~9.15]{CharalambousGross2013}, and smoothness for smooth data from \cite[Theorem~1]{Rade1992}; on the torus the boundary conditions of Charalambous and Gross are vacuous.
\item[(C2)] \cite[Theorem~1.2 and Lemma~1.3, p.~3]{CCHeat2022v4}: local existence and uniqueness of smooth solutions of the DeTurck equation for smooth periodic initial data.
\item[(C3)] \cite[Lemma~C.3, p.~56]{CCHeat2022v4}: for $f\in C^q$, with $q\ge0$ an integer, $\norm{P_tf}_{C^q}\le\norm f_{C^q}$ and $\norm{P_tf}_{C^{q+u}}\le C_ut^{-u/2}\norm f_{C^q}$ for $u>0$ and $0<t\le1$.
\item[(C4)] \cite[Lemma~C.2, p.~55]{CCHeat2022v4}: $\norm{\mathscr N_2(b)}_{C^q}\le C_q\norm b_{C^q}\norm b_{C^{q+1}}$ and $\norm{\mathscr N_3(b)}_{C^q}\le C_q\norm b_{C^q}^3$, and, with $M_q=\max(\norm b_{C^q},\norm c_{C^q})$,
\[
 \begin{split}
 \norm{\mathscr N_2(b)-\mathscr N_2(c)}_{C^q}&\le C_q\bigl\{M_q\norm{b-c}_{C^{q+1}}+M_{q+1}\norm{b-c}_{C^q}\bigr\},\\
 \norm{\mathscr N_3(b)-\mathscr N_3(c)}_{C^q}&\le C_qM_q^2\norm{b-c}_{C^q}.
 \end{split}
\]
\item[(C5)] \cite[(C.9) and Corollary~C.6, p.~58; Lemmas~C.12 and~C.13, p.~61]{CCHeat2022v4}: for a smooth initial datum and $0<T\le1$, a fixed point in $C([0,T];C^1)$ of the Duhamel map (C.9) belongs to $C([0,T];C^q)$ for every $q$ and is a smooth solution of the DeTurck equation on $[0,T)$; conversely, a smooth solution satisfies the Duhamel equation on each closed subinterval $[0,T']$ with $T'<T$.
\end{enumerate}
All connections to which we apply these statements are smooth periodic connections on the trivial $\SU$ bundle, and hence belong to $H^1$. The statements are transferred from the unit torus to $\Torus$ by
\[
 \widetilde b(y)=Lb(Ly),\qquad \widetilde t=t/L^2,\qquad F_{\widetilde b}(y)=L^2F_b(Ly),\qquad E_1(\widetilde b)=LE_L(b).
\]
Differentiating the first formula shows that both evolution equations are preserved under this change of variables, and $C^j$ norms change by the factors $L^{1+m}$, $0\le m\le j$. Constants may depend on $L$; no coupling is rescaled. With the convention of \cref{ch01:def:orbit-space}, our gauge transformation $k$ corresponds to $k^{-1}$ in \cite[(1.1), p.~2]{CCState2023v4}; the statements (C1)--(C5) involve no gauge transformation, and all gauge calculations below use our convention. The local estimates in $C^r$, the removal of the gauge fixing, and the construction of the neighborhoods in the following theorem are proved here.

\begin{theorem}\label{ch21:thm:continuum-atlas}
The following statements hold.
\begin{enumerate}
\item For every integer $r\ge1$ and $R<\infty$ there exists $d=d(r,R,L)>0$ such that, for every $b_0\in\mathcal A^r$ with $\norm{b_0}_{C^r}\le R$, the equation \eqref{ch21:eq:deturck} has a unique mild solution $D_\cdot b_0\in C([0,d];\mathcal A^r)$ (here $D_t$ denotes the solution map, not a covariant derivative), and, for two such initial data,
\[
 \sup_{t\le d}\norm{D_tb_0}_{C^r}\le2(R+1),\qquad
 \sup_{t\le d}\norm{D_tb_0-D_tb'_0}_{C^r}\le2\norm{b_0-b'_0}_{C^r}.
\]
If $b_0$ is smooth, then, after reducing $d$ once if necessary (depending only on $r$, $R$, and $L$), the solution is the restriction to $[0,d]$ of a smooth solution on $[0,2d)$. If $b$ is such a smooth solution, then the solution $k$ of
\[
 \partial_tk=-k\,d^*b=k\sum_i\partial_ib_i,\qquad k(0)=\Id,
\]
is a smooth periodic gauge transformation, and $b(t)^{k(t)}=\Flowcov_t(b_0)$. Finally, for every integer $q\ge0$ there exists a polynomial $P_{q,L}$ with nonnegative coefficients such that every smooth periodic gauge transformation $k$ with $B=A^k$, for smooth connections $A$ and $B$, satisfies
\[
 \norm{k^{\pm1}}_{C^{q+1}}\le P_{q,L}\bigl(1+\norm A_{C^q}+\norm B_{C^q}\bigr).
\]
\item For every integer $r\ge1$, every finite horizon $T>0$, and every set $\mathscr K\subset\mathcal A^\infty$ that is compact in the $C^r$ topology, there exist a $C^r$-open neighborhood $\mathscr U$ of $\mathscr K$, a finite open cover $(\mathscr U_\lambda)$ of $\mathscr U$, and a partition $0=t_0<\cdots<t_Q=T$ with the following property. For every smooth $b_0\in\mathscr U_\lambda$ there exist smooth solutions $b_{\lambda,i}(s;b_0)$, $0\le s\le t_{i+1}-t_i$, of \eqref{ch21:eq:deturck}, with $b_{\lambda,0}(0;b_0)=b_0$, and smooth periodic gauge transformations $k_{\lambda,i}$ that do not depend on $b_0\in\mathscr U_\lambda$, such that
\[
 b_{\lambda,i+1}(0;b_0)=b_{\lambda,i}(t_{i+1}-t_i;b_0)^{k_{\lambda,i}},\qquad
 [b_{\lambda,i}(s;b_0)]=[\Flowcov_{t_i+s}(b_0)] .
\]
The numbers of cover members and of intervals, the $C^r$ bounds of the $b_{\lambda,i}$, and their Lipschitz constants as maps from $\mathscr U_\lambda$, with the $C^r$ norm, to $C([0,t_{i+1}-t_i];\mathcal A^r)$ are finite and uniform on $\mathscr U$. For every $q$, the $C^q$ norms of the finitely many $k_{\lambda,i}^{\pm1}$ are bounded. These constants depend on $L$, $T$, $r$, $\mathscr K$, and the construction, and on $q$ where indicated; they do not depend on any coupling, lattice mesh, lattice side, $M$, or $J$.
\item Fix an integer $r\ge3$ and a finite horizon $T>0$, and let $b_0,b_0'$ be smooth. As $b'_0\to b_0$ in $C^r$, or $b'_0\to b_0^h$ in $C^r$ for a fixed smooth time-independent gauge transformation $h$, every finite vector of values $W_{\ell_i,\chi_i,t}$ of loops and characters along the trajectory of $b_0'$, and the energies $\EnergyL(\Flowcov_tb'_0)$, converge to the corresponding quantities for $b_0$ uniformly for $t\in[0,T]$, and
\[
 \sup_{0\le t\le T}\ \inf_{k\in C^\infty(\Torus;\SU)}\norm{\Flowcov_tb_0-(\Flowcov_tb'_0)^k}_\infty\longrightarrow0 .
\]
The map $b_0\mapsto([\Flowcov_tb_0])_{t>0}$ from the smooth connections, with the $C^r$ topology, to $(\OrbitSpace,\WilsonTopology)$ is continuous, and hence Borel. The energy is nonincreasing along the flow, and
\[
 \EnergyL(\Flowcov_tb_0)\le\EnergyL(b_0)\le CL^3(K_1+K_1^2)^2,\qquad K_1=\norm{b_0}_{C^1}.
\]
\item If $\mathscr K$ is a set of smooth connections that is compact in the $C^3$ topology, then there exist a neighborhood $\mathscr U$ as in part (2) with $r=3$ and $\eta>0$ such that every smooth connection at $C^3$ distance less than $\eta$ from $\mathscr K$ lies in $\mathscr U$. In particular, smooth connections approaching $\mathscr K$ in $C^3$ eventually lie in $\mathscr U$; no assumption on the closure of the approximating family is needed.
\end{enumerate}
\end{theorem}

In part (2), the members $\mathscr U_\lambda$ of the cover are neighborhoods of initial data, while the index $i$ labels time intervals; the construction is not a chart on the space of gauge orbits. On one member of the cover, the representative of the trajectory is obtained by alternating local solutions of the DeTurck equation and fixed gauge transformations:
\begin{equation}\label{ch21:eq:atlas-diagram}
 b_0=c_0\xrightarrow{\ D_{h_0}\ }D_{h_0}c_0\xrightarrow{\ (\cdot)^{k_0}\ }c_1\xrightarrow{\ D_{h_1}\ }D_{h_1}c_1\xrightarrow{\ (\cdot)^{k_1}\ }c_2\longrightarrow\cdots\longrightarrow c_{Q-1}\xrightarrow{\ D_{h_{Q-1}}\ }D_{h_{Q-1}}c_{Q-1},
\end{equation}
where $h_i=t_{i+1}-t_i$ and $c_i$ represents the orbit at time $t_i$.

\begin{proof}
We first prove the local estimates in $C^r$ and identify smooth solutions with the solutions of (C2) and (C5). Next we remove the gauge fixing and prove the bounds on gauge transformations. The neighborhoods of part (2) are then constructed around one reference trajectory, by propagating errors through \eqref{ch21:eq:atlas-diagram}, and finally around a compact family. The remaining steps prove parts (3) and (4).

\paragraph{Step 1: the local solution map in $C^r$.}
By the product rule and $\abs{[X,Y]}\le\abs X\abs Y$, for $r\ge1$ and $\norm b_{C^r},\norm c_{C^r}\le S$,
\begin{equation}\label{ch21:eq:continuum-nonlinearity}
 \norm{\mathscr N(b)}_{C^{r-1}}\le C_r(S^2+S^3),\qquad
 \norm{\mathscr N(b)-\mathscr N(c)}_{C^{r-1}}\le C_r(S+S^2)\norm{b-c}_{C^r}.
\end{equation}
Indeed, for $\abs\nu\le r-1$, $\partial^\nu[b_j,\partial_kb_i]=\sum_{\mu\le\nu}\binom\nu\mu[\partial^\mu b_j,\partial^{\nu-\mu}\partial_kb_i]$, and both factors involve at most $r$ derivatives. For the cubic brackets, we distribute $\nu$ over the three factors. For differences, we replace one factor at a time by the corresponding factor of $b-c$ and keep the other factors at $b$ or $c$. The constants depend only on $r$ and the conventions for directions and $\su$; these formulas also give the estimates (C4).

By (C3), after the rescaling to $\Torus$, for $0<h\le\min(1,L^2)$,
\[
 \norm{P_hf}_{C^r}\le\norm f_{C^r},\qquad\norm{P_hf}_{C^r}\le C_{r,L}h^{-1/2}\norm f_{C^{r-1}} .
\]
The heat semigroup is strongly continuous at zero in $C^r$: each derivative of order at most $r$ is continuous and periodic, and convolution with the positive approximate identity converges uniformly to it. For a continuous path $f$ with values in $C^{r-1}$ and bounded by $K$, the heat convolution $\int_0^tP_{t-s}f(s)\,ds$ has $C^r$ norm at most $2C_{r,L}\sqrt t\,K$. It is also continuous with values in $C^r$, including at $t=0$. To see this, we split off the upper part of the integral, of length $\eta$, whose norm is at most $2C_{r,L}\sqrt\eta\,K$. On the remaining interval the heat times are bounded below, so the kernel and all derivatives needed are continuous and bounded, and dominated convergence applies. We then let $\eta\to0$.

For $R\ge0$ we set $S=2(R+1)$ and use the Banach space $C([0,2d];\mathcal A^r)$ with the supremum norm. On its closed ball of radius $S$, we consider
\[
 \mathscr M_{b_0}(b)(t)=P_tb_0+\int_0^tP_{t-s}\mathscr N(b(s))\,ds .
\]
We choose $d>0$ such that $2d\le\min(1,L^2)$ and
\begin{equation}\label{ch21:eq:continuum-lifespan-choice}
 2C_{r,L}C_r\sqrt{2d}\,(S^2+S^3)\le S-R,\qquad
 2C_{r,L}C_r\sqrt{2d}\,(S+S^2)\le\tfrac12 .
\end{equation}
These choices depend only on $r$, $R$, and $L$. By \eqref{ch21:eq:continuum-nonlinearity}, the map preserves the ball and is a contraction with constant $1/2$. Its iterates converge, since successive differences form a geometric series. Subtracting the fixed-point equations for two initial data, we find
\[
 \sup_{t\le2d}\norm{D_tb_0-D_tb_0'}_{C^r}\le\norm{b_0-b_0'}_{C^r}+\tfrac12\sup_{t\le2d}\norm{D_tb_0-D_tb_0'}_{C^r},
\]
which implies the Lipschitz bound with constant two; the ball gives the size bound. Any two mild solutions in $C^r$ are bounded on a common compact interval. On an interval of length $h$, by \eqref{ch21:eq:continuum-nonlinearity}, their difference is at most $C\sqrt h$ times its supremum when the initial values agree. Choosing $h$ so that this coefficient is less than one and restarting the mild equation by the semigroup property, finitely many intervals give uniqueness. (If $R<0$ there are no initial data, and any choice made for $R=0$ will do.)

\paragraph{Step 2: smooth initial data.}
Let $b_0$ be smooth. The solution just constructed is a fixed point in $C([0,2d];C^1)$ of the map (C.9) of \cite[p.~58]{CCHeat2022v4}, and the time $2d$ corresponds to a unit-torus time at most one. By (C5) it belongs to $C([0,2d];C^q)$ for every $q$ and is a smooth solution on $[0,2d)$; conversely, a smooth solution satisfies the mild equation on every closed subinterval of its interval of definition. The local smooth existence and uniqueness of (C2) describe the same solution. Restriction to $[0,d]$ leaves a smooth solution beyond the right endpoint, which is used at the endpoints of the intervals below.

\paragraph{Step 3: removal of the gauge fixing.}
Let $v=\sum_i\partial_ib_i=-d^*b$. Expanding the curvature and the covariant derivatives gives
\begin{equation}\label{ch21:eq:continuum-damping-identity}
 \Delta b+\mathscr N(b)=-d_b^*F_b+d_bv .
\end{equation}
Indeed, in components $\sum_jD_jF_{ji}$ has linear part $\Delta b_i-\partial_iv$, quadratic part $[v,b_i]+2\sum_j[b_j,\partial_jb_i]-\sum_j[b_j,\partial_ib_j]$, and cubic part $\sum_j[b_j,[b_j,b_i]]$, and adding $(d_bv)_i=\partial_iv+[b_i,v]$ cancels the two terms $-\partial_iv$ and $[v,b_i]$.

At every point, we solve $\dot k=kv$, $k(0)=\Id$. The ordered integral series converges on each finite interval on which $b$ is smooth. Its spatial derivatives also converge: after any fixed number of derivatives, their absolute majorant is a polynomial in the index of the iterated integral times the same factorially convergent series, with constants from finitely many derivatives of $v$. It follows that $k$ is smooth in space and time. Its coefficient is traceless and skew-Hermitian, and differentiating $kk^*$ and $\det k$ shows that $k\in\SU$. Uniqueness for the matrix integral equation and periodicity of $v$ give periodicity of $k$.

For a time-dependent gauge transformation, we set $\lambda=\dot kk^{-1}$. Differentiating the gauge action, we find
\begin{equation}\label{ch21:eq:continuum-moving-gauge}
 \partial_t(b^k)=\Ad(k)\partial_tb-d_{b^k}\lambda .
\end{equation}
For example, the derivative of $-\partial_ik\,k^{-1}$ is $-\partial_i\lambda-[\lambda,\partial_ik\,k^{-1}]$, and combining it with the derivative $[\lambda,kb_ik^{-1}]+\Ad(k)\partial_tb_i$ of $kb_ik^{-1}$ gives the covariant term. Since $\dot k=kv$, we have $\lambda=\Ad(k)v$, and the covariance $\Ad(k)d_bv=d_{b^k}\Ad(k)v$ cancels the last term of \eqref{ch21:eq:continuum-damping-identity}. Hence $b^k$ solves the Yang--Mills heat flow with initial value $b_0$.

The initial datum is a smooth periodic connection on the trivial $\SU$ bundle, so (C1) applies, and the global solution is smooth up to $t=0$. The connection $b^k$ belongs to the same solution class on the interval where it is defined: it is smooth on a compact initial time interval, its strong time derivative is given by the equation, and its curvature is bounded there, which also bounds $t^{3/4}\norm{F(t)}_\infty$ near zero. Uniqueness in (C1) implies that $b(t)^{k(t)}=\Flowcov_t(b_0)$.

\paragraph{Step 4: fixed gauge transformations.}
For a smooth time-independent gauge transformation $h$, differentiating the gauge formula, we find $F(A^h)=\Ad(h)F(A)$ and $d_{A^h}\Ad(h)z=\Ad(h)d_Az$. In particular, a fixed gauge transformation maps smooth solutions of the Yang--Mills heat flow to smooth solutions, and by the uniqueness in (C1) we have $\Flowcov_t(A^h)=\Flowcov_t(A)^h$. Time translation and uniqueness give the semigroup property. These two consequences identify the orbits on successive intervals below.

If $B=A^k$, rearranging the formula for the gauge action in our convention, we obtain
\begin{equation}\label{ch21:eq:continuum-gauge-derivatives}
 \partial_ik=kA_i-B_ik,\qquad\partial_ik^{-1}=k^{-1}B_i-A_ik^{-1}.
\end{equation}
The norms of order zero of $k$ and $k^{-1}$ are fixed. Applying $\partial^\nu$ to the first identity, we obtain
\[
 \partial^\nu\partial_ik=\sum_{\mu\le\nu}\binom\nu\mu\bigl((\partial^\mu k)(\partial^{\nu-\mu}A_i)-(\partial^\mu B_i)(\partial^{\nu-\mu}k)\bigr).
\]
By induction on $\abs\nu\le q$, all derivatives of $k$ of order at most $q+1$ are bounded by a polynomial with nonnegative coefficients in $1+\norm A_{C^q}+\norm B_{C^q}$. The second identity gives the same bound for $k^{-1}$, after enlarging the polynomial. This defines $P_{q,L}$; no normalization at a point is needed. For a fixed $k$, the identity $A^k-B^k=k(A-B)k^{-1}$ and the Leibniz rule give a Lipschitz bound in $C^r$ for the action of $k$, involving at most $r$ derivatives of $k$. The inhomogeneous term of the action involves at most $r+1$ derivatives of $k$.

\paragraph{Step 5: a neighborhood of one reference trajectory.}
Fix a smooth reference $b_*\in\mathscr K$. By (C1), $A_*(t)=\Flowcov_tb_*$ is smooth on $[0,T]$; we set
\[
 R_*=1+\sup_{t\le T}\norm{A_*(t)}_{C^r}<\infty .
\]
We choose a partition whose lengths $h_i=t_{i+1}-t_i$ are at most $d(r,R_*,L)$. On the $i$th interval, let $b_i^*(s)$ be the solution of the DeTurck equation started from $A_*(t_i)$. By Step~3 and the semigroup property, there exists a smooth periodic gauge transformation $k_i^*(s)$ with $(b_i^*(s))^{k_i^*(s)}=A_*(t_i+s)$. For each $i<Q-1$ set $k_i=k_i^*(h_i)$. These fixed gauge transformations depend only on the reference and the partition, and they map the right endpoints exactly: $(b_i^*(h_i))^{k_i}=A_*(t_{i+1})$. They and their inverses have bounded derivatives of every fixed order, by smoothness and compactness, or quantitatively by \eqref{ch21:eq:continuum-gauge-derivatives}.

Let $L_i\ge1$ be a Lipschitz constant in $C^r$ for the action of $k_i$, and set $K_0=1$ and $K_{i+1}=2L_iK_i$. We fix $\rho_*>0$ so small that $K_i\rho_*<1/2$ for every $i$. For $b_0$ in the open ball $\norm{b_0-b_*}_{C^r}<\rho_*$ define successively
\begin{equation}\label{ch21:eq:atlas-recursion}
 c_0(b_0)=b_0,\qquad b_i(s;b_0)=D_sc_i(b_0),\qquad c_{i+1}(b_0)=\bigl(D_{h_i}c_i(b_0)\bigr)^{k_i},
\end{equation}
as in \eqref{ch21:eq:atlas-diagram}. By induction, $\norm{c_i(b_0)-A_*(t_i)}_{C^r}\le K_i\norm{b_0-b_*}_{C^r}<1/2$. Indeed, $c_i(b_0)$ lies in the ball of radius $R_*$, the local solution map has Lipschitz constant two by Step~1 and maps $A_*(t_i)$ to $b_i^*$, and the fixed gauge transformation $k_i$ then contributes the factor $L_i$. This proves the induction step, and it shows that every map in \eqref{ch21:eq:atlas-recursion} is defined on the whole ball. Arguing in the same way for two data in the ball, we obtain
\[
 \norm{c_i(b_0)-c_i(b_0')}_{C^r}\le K_i\norm{b_0-b_0'}_{C^r},\qquad
 \sup_{s\le h_i}\norm{b_i(s;b_0)-b_i(s;b_0')}_{C^r}\le2K_i\norm{b_0-b_0'}_{C^r}.
\]
The solutions on the intervals have $C^r$ norm at most $2(R_*+1)$. For smooth initial data all the solutions $b_i$ and all the transformed endpoints are smooth.

On the first interval, Step~3 shows that $b_0(s;b_0)$ represents the orbit of $\Flowcov_s(b_0)$. If the right endpoint of the $i$th interval represents $[\Flowcov_{t_{i+1}}b_0]$, then the fixed gauge transformation $k_i$ preserves this orbit, and by Step~3, Step~4, and the semigroup property the next solution represents $[\Flowcov_{t_{i+1}+s}b_0]$. By induction, the orbit identity holds on every interval. This argument provides, for each interval, a smooth periodic gauge transformation relating the representative to the Yang--Mills heat flow; no continuous choice of such gauge transformations in $b_0$ is needed.

\paragraph{Step 6: compact families.}
The open balls of Step~5 around the points of $\mathscr K$ cover $\mathscr K$. By compactness in $C^r$ finitely many of them suffice; let $\mathscr U$ be their union and let these balls be the $\mathscr U_\lambda$. We take maxima of the finitely many bounds and Lipschitz constants; for each $q$, the finitely many fixed gauge transformations and their inverses have a finite maximal $C^q$ norm. To obtain one partition for all members of the cover, we take the union of the finitely many partitions. When a new time subdivides an interval, we restrict the solution and translate its time origin; it still solves the autonomous DeTurck equation. We use the identity gauge transformation at each new endpoint and keep the original fixed gauge transformation at each old endpoint. The recursion, the orbit identities, and all bounds persist, and the number of intervals remains finite. This proves part (2). Only the finitely many references, their smooth trajectories, the fixed gauge transformations, and the local constants in $C^r$ enter the dependence of the constants. Compactness in $C^r$ is not used to bound higher derivatives of the whole family.

\paragraph{Step 7: observables and continuity.}
Let $r\ge3$ and let smooth $b'_0\to b_0$ in $C^r$. We use one member of the cover containing $b_0$. All sufficiently close data lie in it, and by the bounds of Step~5 the representatives on each interval converge in $C^r$ uniformly in time. For two representatives $b,c$ and a piecewise $C^1$ loop $\ell$, we subtract their transport equations in a fixed unitary representation $\varrho$. By the variation-of-constants argument of \cref{ch21:lem:local-matrix-gauge-and-loops}(1), we have
\[
 \norm{\Hol_\ell(b)-\Hol_\ell(c)}_{\mathrm{op}}\le C_\varrho\operatorname{length}(\ell)\norm{b-c}_\infty,
\]
where $C_\varrho$ is the norm of the differential of $\varrho$, a linear map on the finite-dimensional Lie algebra. Taking the trace costs at most the dimension of $\varrho$. By gauge invariance, these characters coincide at the endpoints of the intervals with the characters of the Yang--Mills heat flow. We conclude that every finite vector of loop and character values converges uniformly on $[0,T]$.

On a bounded set in $C^1$, by the formula for the curvature, we have
\[
 \norm{F_b-F_c}_\infty\le C(1+\norm b_{C^1}+\norm c_{C^1})\norm{b-c}_{C^1},\qquad
 \norm{F_b}_\infty\le C(\norm b_{C^1}+\norm b_{C^1}^2).
\]
Using $\abs{\abs X^2-\abs Y^2}\le(\abs X+\abs Y)\abs{X-Y}$ and integrating over the volume $L^3$, the energies of the representatives converge uniformly. By gauge invariance they are the energies of the Yang--Mills heat flow, also at the endpoints of the intervals.

To check the convergence of the orbit infimum without using any later result on metrics, we write the two representatives at time $t$ as $b=(\Flowcov_tb_0)^h$ and $c=(\Flowcov_tb'_0)^{h'}$ for smooth periodic gauge transformations $h,h'$. We apply $h^{-1}$ to both. The inhomogeneous terms cancel in the difference, and the linear part is a pointwise isometry, so
\[
 \norm{\Flowcov_tb_0-(\Flowcov_tb'_0)^{h^{-1}h'}}_\infty=\norm{b-c}_\infty .
\]
The infimum in part (3) is at most this quantity, and the bounds are uniform in $t$, which implies the uniform limit. If instead $b'_0\to b_0^h$ for a fixed smooth time-independent $h$, first use $\Flowcov_t(b_0^h)=\Flowcov_t(b_0)^h$ from Step~4; characters, energies, and the infimum take the same values.

By the global smooth semigroup of (C1), $t\mapsto[\Flowcov_tb_0]$ is a compatible trajectory at positive times, that is, a point of $\OrbitSpace$. Each function $W_{\ell,\chi,t}$ that generates $\WilsonTopology$ is a continuous function of $b_0$ by what we have just proved. Since $\WilsonTopology$ is the weakest topology for which these functions are continuous, the trajectory map is continuous; preimages of open sets are open, so it is Borel. No completeness or separability of a metric on orbits enters this argument.

\paragraph{Step 8: the energy.}
For a smooth solution of the Yang--Mills heat flow, differentiation and periodic integration by parts give
\[
 \begin{split}
 \frac{d}{dt}\EnergyL(A)&=2\sum_{i<j}\int\ip{F_{ij}}{D_i\dot A_j-D_j\dot A_i}\,dx\\
 &=-2\sum_i\int\Bigl\langle\sum_jD_jF_{ji},\dot A_i\Bigr\rangle\,dx=-2\sum_i\int\abs{\dot A_i}^2\,dx\le0 .
 \end{split}
\]
The integration by parts for the brackets uses the invariance of the inner product, and periodicity eliminates boundary terms. The bound on $\norm{F_b}_\infty$ in Step~7 at $t=0$ then implies $\EnergyL(b_0)\le CL^3(K_1+K_1^2)^2$.

\paragraph{Step 9: approximation of a compact family.}
Let $\mathscr K$ be compact in $C^3$ and consist of smooth connections, and apply part (2) with $r=3$. For each point of $\mathscr K$, we choose a ball around it contained in $\mathscr U$, cover $\mathscr K$ by finitely many of the balls with half these radii, and let $\eta$ be smaller than half the least chosen radius. Every point within $\eta$ of $\mathscr K$ then lies in one of the original balls, hence in $\mathscr U$. Smooth connections approaching $\mathscr K$ in $C^3$ eventually lie in $\mathscr U$.
\end{proof}

\section{Modified plaquette actions}\label{ch21:sec:modified}

In this subsection $c\ge0$ is a parameter of the action. For a fixed upper bound $C_0\ge0$ and $0\le c\le C_0$ set
\[
 \mathcal A_c(U)=\sum_{p\in\Faces n}\bigl\{q(U_p)+c\,q(U_p)^2\bigr\},\qquad
 \Psi^{(n,c)}_t=\Phi^{\mathcal A_c}_{4t/a^2},\qquad a=L/n,
\]
where $\Phi^{\mathcal A_c}$ is the flow of $-\nabla\mathcal A_c$ for the product metric of \cref{ch21:sec:equation}. In particular $\Psi^{(n,0)}=\Flowlat n$, and these are the flows of \cref{s2:thm:altflow}. The vector field is smooth on the compact configuration space, so its flow exists for all times, as for the Wilson flow. Since the action is gauge invariant and the metric is invariant under gauge transformations, the flow commutes with lattice gauge transformations.

The Taylor expansion of $q(U_p)^2$ in link logarithms starts in degree four, so its force begins in degree three. The linear operator and the bilinear map of the damped equation are unchanged, and the modified flows have the same flow data. On every fixed bounded $C_a^1$ ball, the plaquette logarithms are $O(a^2)$ and the added physical force is $O(a^3)$, by \eqref{ch21:eq:quartic-curvature-gain} below. In \cref{ch21:thm:common-enhancement-alternative-flow} we use this factor near rough initial data by measuring the difference of the solutions in a norm with a slightly weaker time weight, which leaves a positive power of the mesh.

\begin{lemma}\label{ch21:lem:quartic-plaquette-force}
Let $C_0\ge0$, and use the stencil, $\mathcal J$, the gauge velocity, $\mathcal N_a$, and $R_3$ of \cref{ch21:lem:wilson-local-algebra}. Decreasing $r_*$ if necessary, depending only on the stencil, the following holds. The damped equation for $\mathcal A_c$, obtained as in \cref{ch21:lem:wilson-local-algebra}(3) with $\sum_pq(U_p)$ replaced by $\mathcal A_c$ and the same gauge velocity, is, for $a\norm A_\infty\le r_*$,
\begin{equation}\label{ch21:eq:quartic-force-equation}
 \partial_tA=\Delta_aA+\mathcal N_a(A,A)+F_a(A)+E_{a,c}(A),\qquad F_a(A)=a^{-3}R_3(aA).
\end{equation}
For $0\le c\le C_0$ and $0<a\le1$, the following statements hold uniformly in the mesh and the volume.
\begin{enumerate}
\item $E_{a,c}(A)=a^{-3}\mathscr E_c(aA)$, where $\mathscr E_c$ is a local analytic map whose Taylor coefficients vanish through degree two; after rescaling, its term of degree $m$ carries the factor $a^{m-3}$, $m\ge3$. If $M=\norm A_\infty$ and $aM$ lies in a fixed smaller ball, then for every $j\ge0$
\begin{equation}\label{ch21:eq:quartic-field-jets}
 \norm{D^jE_{a,c}(A)[V_1,\ldots,V_j]}_\infty\le K_{j,C_0}
 \begin{cases}M^{3-j},&0\le j\le3,\\ a^{j-3},&j>3,\end{cases}
 \ \cdot\prod_{r=1}^j\norm{V_r}_\infty,
\end{equation}
with the usual conventions for $j=0$ and $M^0$. In particular,
\[
 \norm{E_{a,c}(A)}_\infty\le K_{C_0}M^3,\qquad
 \norm{E_{a,c}(A)-E_{a,c}(B)}_\infty\le K_{C_0}\bigl(\norm A_\infty^2+\norm B_\infty^2\bigr)\norm{A-B}_\infty .
\]
\item All forward and backward differences obey the composition rule of \cref{ch21:lem:stencil-analytic}, with the exact lattice translations: for $m\ge1$,
\begin{equation}\label{ch21:eq:quartic-shifted-jets}
 \norm{D_a^mE_{a,c}(A)}_\infty\le K_{m,C_0}\sum_{j=1}^mb_j(M,a)\sum_{\substack{\nu_1+\cdots+\nu_j=m\\ \nu_r\ge1}}\prod_{r=1}^j\norm{D_a^{\nu_r}A}_\infty,
\end{equation}
where $b_j(M,a)=M^{3-j}$ for $j\le3$ and $b_j(M,a)=a^{j-3}$ for $j>3$. For two fields in the same smaller ball, with $M=\max(\norm A_\infty,\norm B_\infty)$,
\[
 \begin{split}
 \norm{D_a(E_{a,c}(A)-E_{a,c}(B))}_\infty\le K_{C_0}\bigl\{&M^2\norm{D_a(A-B)}_\infty\\
 &+M(\norm{D_aA}_\infty+\norm{D_aB}_\infty)\norm{A-B}_\infty\bigr\}.
 \end{split}
\]
\item For $A$ in the smaller ball,
\begin{equation}\label{ch21:eq:quartic-curvature-gain}
 \norm{E_{a,c}(A)}_\infty\le K_{C_0}a^3\bigl(\norm{D_aA}_\infty+\norm A_\infty^2\bigr)^3 .
\end{equation}
Consequently $E_{a,c}(A)=O_{C_0,\rho}(a^3)$ on $\{\norm A_{C_a^1}\le\rho\}$.
\end{enumerate}
The constants depend only on the stencil, the margin of the smaller ball, the orders, and $C_0$, and not on $L$, $n$, the coupling, or any probability law. Part (6) of \cref{ch21:lem:wilson-local-algebra} holds for \eqref{ch21:eq:quartic-force-equation} with $\Psi^{(n,c)}$ in place of $\Psi^{(n)}$, with the same damping equation, started at the identity.
\end{lemma}

\begin{proof}
We first compute the added force exactly on the group, then bound it with \cref{ch21:lem:stencil-analytic}, prove the bound \eqref{ch21:eq:quartic-curvature-gain} from the size of the plaquette logarithms, and identify the flow.

Let $e$ be a positive link and $p$ a plaquette containing it. We vary $U_e$ to $e^{\varepsilon X}U_e$. If $P$ is the product preceding the entry of $e$ in the oriented plaquette word, then
\[
 \frac{d}{d\varepsilon}U_p(\varepsilon)\Big|_{\varepsilon=0}U_p^{-1}=B_{p,e}X,\qquad
 B_{p,e}=\begin{cases}\Ad(P),&\text{if $e$ enters positively},\\ -\Ad(PU_e^{-1}),&\text{if $e$ enters negatively}.\end{cases}
\]
Each $B_{p,e}$ is an isometry. Direct differentiation, with $\ip XY=-2\tr(XY)$, gives
\[
 h(V)=\nabla q(V)=\frac{V-V^{-1}}8,\qquad h(e^X)=\frac{\sin(\abs X/2)}{2\abs X}X,\qquad\nabla_eq(U_p)=B_{p,e}^*h(U_p),
\]
the quotient being continuous at $X=0$. Since $\nabla(c\,q_p^2)=2c\,q_p\nabla q_p$, the added velocity in logarithmic coordinates, in the variable $s=t/a^2$ and with the factor four, is exactly
\begin{equation}\label{ch21:eq:quartic-exact-metric-force}
 \mathscr E_{c,e}(\theta)=-8c\,\mathcal J(\theta_e)^{-1}\sum_{p\ni e}q(U_p(\theta))\,B_{p,e}(\theta)^*h(U_p(\theta)).
\end{equation}
This is the additional negative-gradient velocity expressed in logarithmic coordinates: the factor $\mathcal J(\theta_e)^{-1}$ converts the velocity on the group into the logarithmic velocity, and the Euclidean gradient in the coordinates $\theta$ is not used. The gauge velocity is unchanged. Substituting $\theta=aA$ and $s=t/a^2$ and multiplying by $a^{-3}$, we obtain \eqref{ch21:eq:quartic-force-equation}.

On a fixed small ball all functions of the finite plaquette words in \eqref{ch21:eq:quartic-exact-metric-force} are analytic, and $\Log U_p=O(\norm\theta_{\infty,p})$, $q(U_p)=O(\norm\theta_{\infty,p}^2)$, $h(U_p)=O(\norm\theta_{\infty,p})$. The inverse $\mathcal J^{-1}$ is analytic on a smaller fixed ball. We conclude that the Taylor coefficients of \eqref{ch21:eq:quartic-exact-metric-force} vanish through degree two. Its Taylor series at an output link is a series in a fixed finite stencil, and, extending the finite exponential, inverse, and trace formulas to a smaller complex polydisc and using the Cauchy estimates there, its homogeneous part of degree $m$ has coefficient sum at most $K_1K_2^mC_0$. \Cref{ch21:lem:stencil-analytic}, with $K_0=K_1C_0$ and the smaller ball chosen so that $K_2aM\le\eta<1$, implies \eqref{ch21:eq:quartic-field-jets}, the bound on the values and their differences, \eqref{ch21:eq:quartic-shifted-jets}, and the estimate for the difference of two fields. In these estimates every intermediate stencil is a convex combination of translates of the fields, hence lies in the same ball, and no factor $a^{-1}$ remains outside a difference of $A$.

For \eqref{ch21:eq:quartic-curvature-gain}, note that the four entries of the plaquette $p_{ij}(x)$ for $\theta=aA$ have sum $a^2(D_{a,i}^+A_j-D_{a,j}^+A_i)(x)$. The Baker--Campbell--Hausdorff formula on the fixed ball, with quadratic error bounded by a constant times the square of the largest entry, gives
\[
 \abs{\Log U_p}\le Ka^2\bigl(\norm{D_aA}_\infty+\norm A_\infty^2\bigr).
\]
On the plaquette chart, $\abs{q(e^X)}\le K\abs X^2$ and $\abs{h(e^X)}\le K\abs X$. Inserting these bounds into \eqref{ch21:eq:quartic-exact-metric-force}, and using bounded incidence and the boundedness of $\mathcal J^{-1}$, we obtain $\abs{\mathscr E_{c,e}(aA)}\le KC_0a^6(\norm{D_aA}_\infty+\norm A_\infty^2)^3$; multiplication by $a^{-3}$ gives \eqref{ch21:eq:quartic-curvature-gain}.

Finally, we remove the damping by solving the same equation for the damping gauge transformation, started at the identity. Gauge equivariance of $\nabla\mathcal A_c$ cancels the gauge velocity exactly, as in Step~7 of the proof of \cref{ch21:lem:wilson-local-algebra}. The remaining ordinary differential equation is the one that defines $\Psi^{(n,c)}$, and uniqueness identifies the flows. This argument uses the force \eqref{ch21:eq:quartic-exact-metric-force}, not a truncation of it. All formulas involve boundedly many links, which gives the stated dependence of the constants.
\end{proof}

\begin{theorem}\label{ch21:thm:common-enhancement-alternative-flow}
Fix $L>0$, $1/2<\alpha<2/3$, $0\le R<\infty$, and $0\le C_0<\infty$, and let $\kappa=1-3\alpha/2$. There exist $T_{R,C_0}\in(0,1/2]$, $a_{R,C_0}>0$, and $K_{R,C_0}<\infty$ such that the following holds for every mesh $a\le a_{R,C_0}$, every $c\in[0,C_0]$, and every field $A_0$ whose flow data, as in \cref{ch21:def:two-grade-datum}, satisfy $\norm{(x_a,y_a)}_{\mathrm{fl},a}\le R$ on $[0,T_{R,C_0}]$. The equation \eqref{ch21:eq:quartic-force-equation} with $A(0)=A_0$ has a unique solution of the form
\[
 A_a^c=x_a+y_a+r_a^c,\qquad r_a^c(0)=0,\qquad\norm{r_a^c}_{\mathsf R_a}\le K_{R,C_0},
\]
where the remainder norm \eqref{ch21:eq:remainder-norm} is taken on $[0,T_{R,C_0}]$; uniqueness holds in the class of \cref{ch21:thm:enhanced-local-flow}. The Lipschitz bounds of \cref{ch21:thm:enhanced-local-flow} for two fields, at the same $c$, hold uniformly in $c\in[0,C_0]$. These solutions represent the flows $\Psi^{(n,c)}$ in their damping gauges, started at the identity.

For every fixed $0<\varepsilon<2-3\alpha$ put $\kappa_\varepsilon=\kappa-\varepsilon/2>0$ and
\[
 \norm w_{\mathsf R_a^{\kappa_\varepsilon}}=\sup_{0\le t\le T_{R,C_0}}\bigl\{(t+a^2)^{-\kappa_\varepsilon}\norm{w(t)}_\infty+(t+a^2)^{1/2-\kappa_\varepsilon}\norm{D_aw(t)}_\infty\bigr\}.
\]
The time $T_{R,C_0}$ can be chosen independently of $\varepsilon$ such that, for the same field $A_0$ and uniformly in $c\in[0,C_0]$,
\begin{equation}\label{ch21:eq:quartic-early-comparison}
 \norm{A_a^c-A_a^0}_{\mathsf R_a^{\kappa_\varepsilon}}\le K_{R,C_0,\varepsilon}a^\varepsilon .
\end{equation}
In particular, for every fixed $t_0\in(0,T_{R,C_0}]$, $\norm{A^c_a(t_0)-A^0_a(t_0)}_{C_a^1}\to0$ as $a\to0$, uniformly in $c$. The damping gauge transformations of $A^c_a$ and $A^0_a$, both equal to the identity at $t=0$, differ by $O_{R,C_0,\varepsilon}(a^\varepsilon)$ at every site, uniformly on $[0,T_{R,C_0}]$ and in $c$. The constants depend only on $L$, $\alpha$, $R$, $C_0$, $\varepsilon$, and the stencil and chart, and not on any coupling or probability law.
\end{theorem}

\begin{proof}
The existence part repeats the contraction of \cref{ch21:thm:enhanced-local-flow} with the cubic term $F_a$ replaced by $F_a+E_{a,c}$. The new information is the comparison: the difference of the two solutions satisfies a difference equation with the inhomogeneous source $E_{a,c}(A^c_a)$, which \eqref{ch21:eq:quartic-curvature-gain} bounds by $a^\varepsilon$ times a power of $t+a^2$ that is still integrable.

\paragraph{Step 1: construction.}
We write $p=3\alpha/2<1$, $\delta=(1-\alpha)/2$, and $v=t+a^2$, and let $r_*$ be as in \cref{ch21:lem:quartic-plaquette-force}. By \cref{ch21:lem:wilson-local-algebra}(5), \cref{ch21:lem:stencil-analytic}, and \cref{ch21:lem:quartic-plaquette-force}(1), the map $F_a+E_{a,c}$ satisfies the bounds \eqref{ch21:eq:cubic-physical-bounds} on $\{B:a\norm B_\infty\le r_*/2\}$, with a constant depending also on $C_0$ and uniform in $c\in[0,C_0]$. Subtracting the equations for $x_a$ and $y_a$ from \eqref{ch21:eq:quartic-force-equation} leaves the source
\[
 \begin{split}
 &\mathcal N_a(x,y)+\mathcal N_a(y,x)+\mathcal N_a(y,y)\\
 &\quad+\mathcal N_a(x,r)+\mathcal N_a(r,x)+\mathcal N_a(y,r)+\mathcal N_a(r,y)+\mathcal N_a(r,r)+(F_a+E_{a,c})(x+y+r).
 \end{split}
\]
The linear operator and the map $\mathcal N_a$ are the same as in \cref{ch21:thm:enhanced-local-flow}. The five types of quadratic sources therefore have the exponents $-p$, $-p+\delta$, $-p+\delta$, $-p+2\delta$, and $-p+3\delta$, with the amplitudes $KR^2$, $KR^2$, $KRS$, $KRS$, and $KS^2$, respectively, as in the table in Step~3 of that proof, with the arguments in the displayed order. The cubic source at $r=0$ is at most $K_{R,C_0}v^{-p}$, and its Lipschitz constant in $r$ is at most $K_{R,S,C_0}v^{-p+2\delta}\norm{r-r'}_{\mathsf R_a}$. For the latter, the possible term $S^2v^{3\kappa}$ is bounded by this power, since $3\kappa-(-p+2\delta)=4\delta>0$ and $v\le1$. Steps~3--7 of the proof of \cref{ch21:thm:enhanced-local-flow} now apply with constants depending also on $C_0$: the heat integral of the source at $r=0$ has norm at most $K_{R,C_0}$, and on a ball of fixed radius $S$ the contraction constant is at most $K_{R,S,C_0}(2T)^\delta$. We choose $S$ larger than twice the first bound, then $T\le1/2$ such that the second is at most $1/2$, and then $a_{R,C_0}\le\min(1,\sqrt T)$ such that
\[
 Ra^{1-\alpha}+Ra^{2-2\alpha}+Sa(2T)^\kappa<r_*/2 .
\]
Every candidate then stays in the ball where the estimates hold. The complete space of remainders on a fixed lattice and the Picard iteration give the fixed point. Subtracting the sources for two fields with distance $d_a$ gives an additional source bounded by $K_{R,S,C_0}d_av^{-p}$, and the contraction yields the Lipschitz bound for the same $c$. Uniqueness in the class of \cref{ch21:thm:enhanced-local-flow}, outside the constructed ball, also uses local Lipschitz continuity of the finite-dimensional vector field on the full chart and follows on successive compact subintervals as in Step~5 of that proof. After reducing $a_{R,C_0}$ as in Step~7, the solution stays in the chart, and \cref{ch21:lem:quartic-plaquette-force} identifies it with $\Psi^{(n,c)}$ in its damping gauge. The construction applies on every shorter time interval, so $T_{R,C_0}$ may be decreased further below.

\paragraph{Step 2: bounds on the solutions and on the added force.}
For $v\le1$ the constructed solutions satisfy
\[
 \norm{A_a^c(t)}_\infty\le Kv^{-\alpha/2},\qquad\norm{D_aA_a^c(t)}_\infty\le Kv^{-(\alpha+1)/2}.
\]
Indeed, the value bounds of $x$, $y$, and $r^c$ are $Rv^{-\alpha/2}$, $Rv^{-\beta}$, and $Sv^\kappa$, and $-\beta>-\alpha/2$, $\kappa>0$. The difference bounds are $Rv^{-(\alpha+1)/2}$, $Rv^{-\alpha}$, and $Sv^{\kappa-1/2}$; here $\alpha<(\alpha+1)/2$ since $\alpha<1$, and $\kappa-1/2+(\alpha+1)/2=1-\alpha>0$. By \eqref{ch21:eq:quartic-curvature-gain} and $v^{-\alpha}\le v^{-(\alpha+1)/2}$, we obtain
\[
 \norm{E_{a,c}(A_a^c(t))}_\infty\le Ka^3v^{-p-3/2}\le Ka^\varepsilon v^{-p-\varepsilon/2},
\]
where in the last inequality we used $a/\sqrt v\le1$ and $\varepsilon<2-3\alpha<3$. Let $p_\varepsilon=p+\varepsilon/2$. Then $p_\varepsilon<1$ exactly because $\varepsilon<2-3\alpha$, and $\kappa_\varepsilon=1-p_\varepsilon$.

\paragraph{Step 3: the comparison.}
For $0<\kappa'<1$ define $\norm\cdot_{\mathsf R_a^{\kappa'}}$ as in the statement with $\kappa'$ in place of $\kappa_\varepsilon$; thus $\mathsf R_a^\kappa=\mathsf R_a$. By \cref{ch21:lem:source-convolution}, for $0<q<1$,
\begin{equation}\label{ch21:eq:quartic-source-heat}
 \norm{f(t)}_\infty\le H(t+a^2)^{-q}\quad\Longrightarrow\quad
 \Bigl\lVert\int_0^\cdot P^a_{\cdot-u}f(u)\,du\Bigr\rVert_{\mathsf R_a^{1-q}}\le K_{L,q}H,
\end{equation}
including $t=0$, where $K_{L,q}=2C_{q,L}$ is bounded uniformly for $q$ in every interval $(0,1-\delta']$, $\delta'>0$.

The flow data cancel in $w=A^c_a-A^0_a=r^c_a-r^0_a$, and $w(0)=0$. Subtracting the two equations and treating $E_{a,c}(A^c_a)$ as an inhomogeneous source, we write the remaining source for this difference $w$ as $\mathcal L(w)$, so that
\[
 \partial_tw=\Delta_aw+\mathcal L(w)+E_{a,c}(A^c_a),\qquad
 \mathcal L(w)=\mathcal N_a(w,A^c_a)+\mathcal N_a(A^0_a,w)+F_a(A^c_a)-F_a(A^0_a).
\]
Expanding $A^c_a=x+y+r^c$ and $A^0_a=x+y+r^0$, the terms of $\mathcal L(w)$ are $\mathcal N_a(w,x)$, $\mathcal N_a(x,w)$, $\mathcal N_a(w,y)$, $\mathcal N_a(y,w)$, $\mathcal N_a(w,r^c)$, $\mathcal N_a(r^0,w)$, and the difference of $F_a$.

Let $W=\norm w_{\mathsf R_a^{\kappa_\varepsilon}}$, so that $\norm{w(t)}_\infty\le Wv^{\kappa_\varepsilon}$ and $\norm{D_aw(t)}_\infty\le Wv^{\kappa_\varepsilon-1/2}$. The quadratic terms containing $x$ and $w$ have exponent $-p_\varepsilon+\delta$: for instance $-\alpha/2+\kappa_\varepsilon-1/2=-p_\varepsilon+\delta$ and $\kappa_\varepsilon-(\alpha+1)/2=-p_\varepsilon+\delta$. Those containing $y$ and $w$ have exponent $-p_\varepsilon+2\delta$, and those containing $r^c$ and $w$, or $w$ and $r^0$, have exponent $-p_\varepsilon+3\delta$. By \eqref{ch21:eq:cubic-physical-bounds} and the value bound of Step~2 for both solutions, the difference of $F_a$ is at most $Kv^{-\alpha}Wv^{\kappa_\varepsilon}$, with exponent $-p_\varepsilon+2\delta$. Since $v\le1$, we obtain $\norm{\mathcal L(w)(t)}_\infty\le K_{R,S,C_0}Wv^{-(p_\varepsilon-\delta)}$.

We apply \eqref{ch21:eq:quartic-source-heat} with $q=p_\varepsilon-\delta$; the output is bounded in $\mathsf R_a^{\kappa_\varepsilon+\delta}$, and multiplying by $(2T)^\delta$ bounds it in $\mathsf R_a^{\kappa_\varepsilon}$, since $v^{-\kappa_\varepsilon}=v^\delta v^{-\kappa_\varepsilon-\delta}$. The constants $K_{L,q}$ are bounded uniformly, because $q=p_\varepsilon-\delta\in[p-\delta,1-\delta)$ and $p-\delta=2\alpha-1/2>1/2$. Hence, decreasing $T_{R,C_0}$ once, independently of $\varepsilon$, we may assume that the heat integral of $\mathcal L(w)$ has $\mathsf R_a^{\kappa_\varepsilon}$ norm at most $W/2$. We then reduce the mesh threshold so that $a_{R,C_0}\le\sqrt{T_{R,C_0}}$ for this final time. This preserves $v\le2T_{R,C_0}$ and the hypothesis of \cref{ch21:lem:source-convolution}; both reductions depend only on $R$, $C_0$, $L$, and $\alpha$.

For the inhomogeneous term, \eqref{ch21:eq:quartic-source-heat} with $q=p_\varepsilon<1$ and Step~2 give the bound $K_\varepsilon a^\varepsilon$ in $\mathsf R_a^{\kappa_\varepsilon}$. On a fixed lattice $W$ is finite, since $w$ is continuous, $w(0)=0$, and $v\ge a^2$; so the inequality $W\le W/2+K_\varepsilon a^\varepsilon$ implies $W\le2K_\varepsilon a^\varepsilon$, which is \eqref{ch21:eq:quartic-early-comparison}. At a fixed $t_0>0$, this implies $\norm{w(t_0)}_{C_a^1}\le2K_\varepsilon a^\varepsilon(1+t_0^{\min(\kappa_\varepsilon-1/2,0)})$, which tends to zero uniformly in $c$.

\paragraph{Step 4: the damping gauge transformations.}
The gauge velocity is the same for all $c$, so by \eqref{ch21:eq:lattice-damping-generator} both damping generators are the same linear combination of differences of the respective solutions. Their difference is bounded by $3\norm{D_aw(t)}_\infty\le Ka^\varepsilon v^{\kappa_\varepsilon-1/2}$. Since $\kappa_\varepsilon-1/2>-1/2$ and $T_{R,C_0}\le1/2$, the integral of $v^{\kappa_\varepsilon-1/2}$ over $[0,T_{R,C_0}]$ is bounded uniformly in $a$, so the integral of the difference of the generators is $O(a^\varepsilon)$. For skew-Hermitian generators, the variation-of-constants argument in the proof of \cref{ch21:lem:local-matrix-gauge-and-loops}(2) bounds the difference of the two gauge transformations, started at the identity, by this integral. Together with Step~1, this proves the statements on the gauges and the identification of the flows. The choices of $S$, $T_{R,C_0}$, and $a_{R,C_0}$ were made in this order and have the stated dependence.
\end{proof}

\chapter{Consistency and continuation of the Wilson flow}\label{ch22:chapter}

This section completes the deterministic theory of the Wilson flow used in the rest of the paper. It turns bounds on the flow data of a lattice initial potential, which the stochastic estimates of \cref{part:stochastic} provide, into statements about flowed Wilson loops at fixed positive times. \Cref{ch21:chapter} solved the damped Wilson equation on a short time interval for initial potentials with bounded flow data (\cref{ch21:thm:enhanced-local-flow}). For a compact set of smooth initial data, it also constructed a continuation of the Yang--Mills heat flow using a finite reference family: finitely many smooth DeTurck solutions on consecutive time intervals, joined by fixed gauge transformations (\cref{ch21:thm:continuum-atlas}). At a fixed mesh the Wilson flow exists for all times, since it is the gradient flow of a smooth function on a compact manifold. The problem is to obtain estimates in physical units that are uniform as $a\to0$, together with logarithmic representatives of the flowed configuration in which these estimates hold.

We prove that every initial potential with bounded flow data can be continued to any fixed time interval $[\tau,T]$ with $\tau>0$, uniformly in the mesh. We also prove that the based holonomy matrices and the characters of flowed Wilson loops are Lipschitz functions of the flow data (\cref{ch22:lem:bounded-input-continuation,ch22:thm:root-matrix-modulus,ch22:cor:bounded-input-trace-stability}). For initial potentials depending on finitely many real parameters, we bound two parameter derivatives of the based holonomy matrices of the coordinate cycles uniformly in the mesh. For fixed smooth families of initial data, we identify the limits of these matrices and their derivatives (\cref{ch22:thm:real-flow-variations}). Finally, we show that the flows of the plaquette potentials $q+cq^2$, $0\le c\le C_0$, give asymptotically the same flowed loops as the Wilson flow (\cref{ch22:lem:alternative-uniform-handoff}). The main tools are the consistency of the lattice vector field on smooth fields (\cref{ch22:rem:full-smooth-coefficients,ch22:thm:sampled-smooth-stability}), stability in $C^1_a$ near smooth solutions (\cref{ch22:lem:physical-volterra}), and smoothing after a positive time together with compactness (\cref{ch22:thm:positive-window-bootstrap,ch22:lem:fixed-time-compactness}).

The section contains three kinds of comparison, with different kinds of error.
\begin{center}
\begin{tabular}{p{0.3\textwidth}p{0.28\textwidth}p{0.32\textwidth}}
\toprule
Comparison & Hypothesis & Conclusion\\
\midrule
Wilson flow from the exponentials of a sampled smooth solution, versus that solution & initial link-logarithm error $O(a^2)$ & link-logarithm error $O(a^2)$; error $O(a)$ for loops of bounded length\\
Lattice solution versus a selected smooth DeTurck solution & initial error $\eta$ in $C^1_a$ & error $C(\eta+a)$ in $C^1_a$\\
Two lattice solutions on the same lattice & difference $d_a$ of the flow data & difference $Cd_a$ in $C^1_a$ after a waiting time, and in the based holonomy matrices\\
\bottomrule
\end{tabular}
\end{center}
Only the last comparison has no additive error in the mesh; this makes the flowed loops Lipschitz functions of the flow data. For matrices, as opposed to characters, we must track every gauge transformation applied at the basepoint.

Two observations organize the proofs. First, we expand the lattice vector field completely before taking the continuum limit. The contributions of the two plaquettes on either side of a link cancel at order $a^2$, and their common part also cancels at order $a^3$; what remains at order $a^3$ is the DeTurck vector field. Second, after smoothing for a positive time, all solutions whose flow data obey a fixed bound are uniformly close to a compact set of smooth connections. Finitely many selected smooth DeTurck solutions then give continuation and stability uniformly over these solutions, without assuming that the initial potentials converge as the mesh varies. We work both in dimensionless units, with link logarithms $\theta=aA$ and time $s=t/a^2$, where the lattice structure is simplest, and in physical units. Since $\partial_s\theta=a^3\partial_tA$, a dimensionless error $O(a^4)$ is a physical error $O(a)$, which explains the factors $a^{-3}$ below.

We use the local formulas for the Wilson vector field, the local solution, the sampled gauge transformations, and the continuation of the smooth flow from \cref{ch21:lem:wilson-local-algebra,ch21:def:two-grade-datum,ch21:thm:enhanced-local-flow,ch21:lem:local-matrix-gauge-and-loops,ch21:thm:continuum-atlas}; the estimates for the modified plaquette potential in \cref{ch21:lem:quartic-plaquette-force,ch21:thm:common-enhancement-alternative-flow}; and the heat estimates \cref{ch13:lem:cardinal-columns,ch13:lem:fixed-prefix-heat}. All existence statements for the continuum flow used here are contained in \cref{ch21:thm:continuum-atlas}, which rests on the deterministic smooth-data results of Cao and Chatterjee \cite{CCHeat2022v4,CCState2023v4}; no result about random initial data is used. The Wilson flow was introduced by L\"uscher \cite{Luscher2010WilsonFlow}. The damping gauge transformation that turns it into a parabolic equation is in the spirit of the method of Zwanziger \cite{Zwanziger1981}, DeTurck \cite{DeTurck1983}, and Donaldson \cite{Donaldson1985}, and for the Wilson flow it is described in \cite[Section~2]{Luscher2010WilsonFlow}. The arguments are standard parabolic ones (weakly singular Volterra estimates, a bootstrap for higher differences, and compactness by the Arzel\`a--Ascoli theorem), carried out on the exact lattice equation with constants independent of the mesh. The results are used in \cref{ch25:chapter,ch26:chapter} for the convergence of flowed loops and energies and for the construction of the limiting measure, in \cref{ch29:chapter} for macroscopic loops in the short-distance analysis, and in \cref{ch30:chapter,ch31:chapter,ch32:chapter} for holonomy matrices and their parameter derivatives at weak coupling.

\section{Conventions and heat estimates}\label{ch22:sec:conventions}

Throughout this section $a=L/n$, with $n\ge4$, is a lattice mesh, and $\Lambda_{L/a}$ is the corresponding periodic lattice. For a continuous field $f$ on $\Torus$ we write $S_af=f|_{\Lambda_{L/a}}$ for its sample on this lattice. A link field $A$ has components $A_i(x)\in\su$ on the positively oriented links $(x,x+ae_i)$. We locate each component at the starting vertex $x$ of its link, and we write $T_i$ for translation by $ae_i$. We write $D_a$ for any physical forward or backward difference $D^\pm_{a,j}$, and $D_a^\nu$ for an ordered composition of such differences. In a norm, $D_a^m$ stands for the maximum over all ordered compositions of order $m$ and over all link and color components. For a composition $\nu$ we write $\partial^\nu$ for the corresponding composition of partial derivatives. As in \cref{ch21:thm:enhanced-local-flow}, we use the norm
\[
 \|A\|_{C_a^1}=\|A\|_\infty+\max_{j,\epsilon\in\{+,-\}}\|D_{a,j}^{\epsilon}A\|_\infty .
\]
Translations do not change these norms, since they permute the sites of the periodic lattice. In dimensionless coordinates we write $\nabla_i=T_i-I$ and $H_0=\sum_i\nabla_i^*\nabla_i$, so that $\Delta_a=-a^{-2}H_0$, and $S_s^a=e^{-sH_0}=P_{a^2s}^a$ for the heat semigroup in dimensionless time. This semigroup differs from the sampling $S_a$.

\paragraph{Flow data.}
As in \cref{ch21:def:two-grade-datum}, the flow data of a lattice initial potential $A_0$ on mesh $a$ are the linear heat evolution and the quadratic Picard term
\[
 x_a(t)=P_t^aA_0,\qquad
 y_a(t)=\mathcal Q_a(x_a,x_a)(t)=\int_0^tP_{t-r}^a\mathcal N_a(x_a(r),x_a(r))\,dr .
\]
Here $\mathcal N_a$ is the ordered bilinear map fixed in \cref{ch21:lem:wilson-local-algebra}; it is not symmetric, and we always take its arguments in the displayed order. On a time interval $[0,T_0]$ we write
\[
 \|(x_a,y_a)\|_{\mathrm{fl},a}=\Xnorm{\alpha}{a}(x_a)+\Ynorm{\alpha}{a}(y_a),
\]
with the norms of \cref{ch01:def:enhancement} taken on $[0,T_0]$. These norms contain the weighted first differences, with all translated components. Differences of flow data on the same lattice are measured by the same norms applied to the difference. Throughout, $1/2<\alpha<2/3$, and we write
\[
 \beta=\alpha-\tfrac12,\qquad \kappa=1-\tfrac32\alpha,\qquad v_a(t)=t+a^2 .
\]
The remainder norm of \cref{ch21:thm:enhanced-local-flow} is
\[
 \|r\|_{\mathsf R_a}=\sup_{0\le t\le T_R}\bigl\{v_a(t)^{-\kappa}\|r(t)\|_\infty+v_a(t)^{1/2-\kappa}\|D_ar(t)\|_\infty\bigr\}.
\]

\paragraph{The chart and damped representatives.}
Let $r_*$ be the radius of the link-logarithm chart in \cref{ch21:lem:wilson-local-algebra}. A potential $A$ on mesh $a$ lies in the chart if $a\|A\|_\infty<r_*$. All local analytic bounds below are used on a fixed smaller chart $\{a\|A\|_\infty\le r'\}$ with $r'<r_*$, and the corresponding constants may depend on $r_*-r'$. In the chart, the damped Wilson equation in physical units reads
\[
 \partial_tA=\Delta_aA+\mathcal N_a(A,A)+a^{-3}R_3(aA),
\]
with the analytic remainder $R_3$ of \cref{ch21:lem:wilson-local-algebra}. By that lemma, a solution in the chart is related to the Wilson flow by
\[
 e^{aA_i(x,t)}=k(x,t)\,\bigl(\Psi_t^{(n)}U\bigr)_i(x)\,k(x+ae_i,t)^{-1},\qquad U=e^{aA(0)},
\]
where the damping gauge transformation $k$ solves $\partial_tk\,k^{-1}=a^{-2}\phi(aA(t))$ with $k(0)=I$, and $\phi$ is the damping parameter of \cref{ch21:lem:wilson-local-algebra}. As in \cref{ch21:chapter}, we call $A$ the damped representative of the Wilson flow. The Wilson flow is used at physical time $t$, that is, at time $4t/a^2$ for the vector field $-\nabla\sum_pq(U_p)$; there is no coupling factor in this conversion. When the flow is restarted at a time $t_0$ from a gauge-transformed configuration, the new damping gauge transformation has value $I$ at $t_0$.

\paragraph{Constants.}
A constant that comes only from the finite local formulas (the finitely many terms of $\mathcal N_a$, the analytic remainder $R_3$, and their derivatives) depends only on the chart radius $r'$ and on the order of differentiation, as in item~(1) of \cref{ch01:conv:constants}. Other constants may in addition depend on $L$, on the displayed bounds, waiting times, and horizons, and on finitely many smooth DeTurck solutions selected in the proofs; this is the dependence described in item~(7) of \cref{ch01:conv:constants}. No constant in this section depends on the coupling, on a probability measure, on the number of averaging steps, or on $M$ and $J$. When applying the local results of \cref{ch21:chapter}, we may decrease the chart radius and the local existence time, and increase the minimal lattice side; we do this once, before choosing the constants below. Every restriction $a\le a_*$ on the mesh is chosen after the displayed data and before the particular initial potentials to which it is applied.

\begin{lemma}\label{ch22:lem:heat-calculus}
Fix $L,H_1>0$ and an integer $q\ge0$. The lattice heat semigroup $P_u^a$ is positivity preserving, preserves constants, is a contraction for the supremum norm, and commutes with every translation and every difference. Further,
\[
 \|D_a^qP_u^af\|_\infty\le C_{q,H_1/L^2}(u+a^2)^{-q/2}\|f\|_\infty,\qquad 0\le u\le H_1 .
\]
In particular, for $a\le1$ and $0\le s\le H_1/a^2$,
\[
 \|S_s^a\|_{\infty\to\infty}\le1,\qquad
 \|\nabla S_s^a\|_{\infty\to\infty}\le C_{H_1/L^2}(1+s)^{-1/2}.
\]
For $p<1$, $0\le q<1$, and $\epsilon>0$,
\begin{equation}\label{ch22:eq:beta-bound}
 \int_0^t(r+\epsilon)^{-p}(t-r+\epsilon)^{-q}\,dr\le C_{p,q}(t+\epsilon)^{1-p-q},
\end{equation}
and the same bound holds for $\epsilon=0$ and $t>0$.
\end{lemma}

\begin{proof}
We have $\Delta_a=a^{-2}(\sum_i(T_i+T_i^{-1})-6I)$. Factoring out $e^{-6u/a^2}$ and expanding the exponential of the remaining sum of translations shows that $P_u^a$ is positivity preserving and preserves constants; in particular it is a contraction for the supremum norm. It commutes with translations and differences, since all translations commute. For the difference bound we apply \cref{ch13:lem:cardinal-columns} with equal input and output meshes, physical horizon $T=H_1$, and refinement ratio one. The cardinal interpolation is then the identity, and the heat estimate of that lemma is the displayed bound for every lattice array. (Where the lemma is used below for fixed smooth interpolants, the refinement ratio is the integer $H/a$, and the horizon is the displayed finite $T$.) Multiplying by $a$ and setting $u=a^2s$, we obtain the dimensionless bounds.

We now prove \eqref{ch22:eq:beta-bound}. Suppose first that $p<0$. Then $(r+\epsilon)^{-p}\le(t+\epsilon)^{-p}$, and the integral of the remaining factor is at most $(t+\epsilon)^{1-q}/(1-q)$, which gives the bound. Suppose now that $p\ge0$. If $t\ge\epsilon$, we bound the integrand by $r^{-p}(t-r)^{-q}$ and substitute $r=tv$. The integral of $v^{-p}(1-v)^{-q}$ over $[0,1]$ is finite, as we see by bounding $(1-v)^{-q}$ by $2^{q}$ on $[0,1/2]$ and $v^{-p}$ by $2^p$ on $[1/2,1]$. Since $t\le t+\epsilon\le2t$, we obtain the bound, and the same argument proves the case $\epsilon=0$. If $t<\epsilon$, the integral is at most $t\epsilon^{-p-q}\le\epsilon^{1-p-q}$, which is at most a constant times $(t+\epsilon)^{1-p-q}$ because $\epsilon\le t+\epsilon\le2\epsilon$. These arguments apply for either sign of $1-p-q$.
\end{proof}

We use the ordered expansion of $\mathcal N_a$ fixed in \cref{ch21:lem:wilson-local-algebra}: a fixed finite sum of brackets of translated components, with one physical difference in the second argument of each bracket. Differences of brackets obey the exact product rules
\begin{equation}\label{ch22:eq:shifted-product}
 D_{a,k}^+[u,v]=[D_{a,k}^+u,T_kv]+[u,D_{a,k}^+v],\qquad
 D_{a,k}^-[u,v]=[D_{a,k}^-u,T_k^{-1}v]+[u,D_{a,k}^-v].
\end{equation}
Repeated application distributes a fixed number of differences among the factors and produces finitely many terms with bounded translations. Whenever we take differences of a discrete nonlinearity, we use these identities and never differentiate an interpolated product.

\section{Consistency for fixed smooth interpolants}\label{ch22:sec:fixed-interpolants}

The first consistency statement concerns the flow data of a fixed finite family of smooth cardinal interpolants. Such families arise in \cref{ch25:chapter} from finite-scale reconstructions, the fields reconstructed from finitely many RG steps. The point is that the constants do not depend on the finer mesh on which the flow is computed.

\begin{lemma}\label{ch22:lem:fixed-prefix-coefficients}
Fix $L,T,H>0$ with $L/H\in\N$, and $M_H<\infty$. Let $f=I_Hv$ and $g=I_Hw$ be the smooth cardinal interpolants, as in \cref{ch13:lem:cardinal-columns}, of link fields $v,w$ on the lattice of mesh $H$ with $\|v\|_\infty+\|w\|_\infty\le M_H$. For every mesh $a=H/m$ with $m\in\N$, set
\[
 x_a=P_\cdot^a(S_af),\qquad z_a=P_\cdot^a(S_ag),\qquad x=P_\cdot f,\qquad z=P_\cdot g .
\]
Let $\mathcal N_0$ be the continuum bilinear map obtained from the fixed expansion of $\mathcal N_a$ by replacing every translation by the identity and every physical difference by the corresponding partial derivative. Then
\[
 (\mathcal N_0(b,b))_i=\sum_j\bigl\{2[b_j,\partial_jb_i]-[b_j,\partial_ib_j]\bigr\}.
\]
Uniformly over this family of inputs and over $0\le t\le T$, the values and all first differences of $\mathcal N_a(x_a,z_a)$ differ from the samples of $\mathcal N_0(x,z)$ and of its corresponding first derivatives by at most $C_{H,M_H,L,T}\,a$, and the same holds for $\mathcal N_a(z_a,x_a)$ and $\mathcal N_0(z,x)$. The same estimate holds for
\[
 \mathcal Q_a(x_a,z_a)(t)-S_a\int_0^tP_{t-s}\mathcal N_0(x(s),z(s))\,ds
\]
and its first differences, and for the reversed order of the arguments. Consequently, for every bounded finite sum $f$ of such interpolants, the flow data of $S_af$ converge, after separate interpolation of value and difference arrays, to the continuum pair $(x,\int_0^tP_{t-s}\mathcal N_0(x(s),x(s))\,ds)$ in the four weighted uniform norms of \cref{ch21:def:two-grade-datum}, whose weights are powers of $t$, and $\|(x_a,y_a)\|_{\mathrm{fl},a}$ is bounded uniformly in $a$. The constants are deterministic, do not depend on $a$, and may grow arbitrarily as $H\downarrow0$. The lemma compares two discretizations of the same smooth input on the mesh $a$; it does not compare the quadratic term $\mathcal Q_H$ on the mesh $H$ with $\mathcal Q_a$.
\end{lemma}

The diagonal formula for $\mathcal N_0$ is the quadratic part of the DeTurck form of the Yang--Mills heat flow, written in \cref{ch21:thm:continuum-atlas}; compare the gauge-fixed flow of L\"uscher \cite[Section~2.2]{Luscher2010WilsonFlow}. We verify it from the lattice formula, since its sign and the factor two must match the lattice map exactly.

\begin{proof}
\emph{Step 1: bounds on the inputs.} For each integer $q\ge0$, by the bounds for cardinal interpolants in \cref{ch13:lem:cardinal-columns}, we have
\[
 \|f\|_{C^q}+\|g\|_{C^q}\le C_q(1+H^{-q})M_H .
\]
By heat contraction on differentiated smooth data, and its discrete counterpart, every fixed spatial difference of the input fields is bounded uniformly in $a$ and $t\le T$. Applying \cref{ch13:lem:fixed-prefix-heat} through order two, and not only through order one, we obtain
\begin{equation}\label{ch22:eq:prefix-two-differences}
 \max_{0\le q\le2}\sup_{t\le T}
 \bigl(\|D_a^qx_a-S_a\partial^qx\|_\infty+\|D_a^qz_a-S_a\partial^qz\|_\infty\bigr)\le C_{H,M_H,L,T}\,a .
\end{equation}
The maximum includes every ordered choice of differences; for $q=0$ the stronger error $O(a^2)$ is available. A translation by any vector of the fixed stencil changes a sampled smooth $q$th derivative by at most $Ca\|\partial^{q+1}x\|_\infty$, and the same holds for $z$.

\emph{Step 2: the diagonal of $\mathcal N_0$.} Recall that $\mathcal N_0$ is defined by the termwise replacement in the statement. To identify its diagonal, let $(Cb)_{ij}=\partial_ib_j-\partial_jb_i$ and $Q(b)_{ij}=[b_i,b_j]$, extended antisymmetrically in $i,j$. At zero translation the logarithms of the four factors of the plaquette in \cref{ch21:lem:wilson-local-algebra} are $b_i,b_j,-b_i,-b_j$, and half the sum of their pairwise brackets is $Q(b)_{ij}$. By the adjoint formula in \cref{ch21:lem:wilson-local-algebra}, we have
\[
 (C^*Q(b))_i=\sum_j\partial_j[b_i,b_j],\qquad
 (DQ(b)^*Cb)_i=\sum_j[b_j,\partial_ib_j-\partial_jb_i].
\]
For the second identity, note that a variation $h_i$ of $b_i$ changes $[b_i,b_j]$ by $[h_i,b_j]$, and invariance of the inner product moves this bracket to $[b_j,(Cb)_{ij}]$. Combining the two orientations of each plaquette, we obtain the displayed formula. Further, since $d_0^*(ab)/a^2$ tends to $\sum_j\partial_jb_j$, the quadratic gauge term $G_2$ of \cref{ch21:lem:wilson-local-algebra}, divided by $a^3$, tends to $[b_i,\sum_j\partial_jb_j]$. The diagonal coefficient is therefore
\[
 -C^*Q(b)-DQ(b)^*Cb+[b,\operatorname{div}b]
 =\Bigl(\sum_j\bigl\{2[b_j,\partial_jb_i]-[b_j,\partial_ib_j]\bigr\}\Bigr)_i,
\]
where we used $[\partial_jb_i,b_j]=-[b_j,\partial_jb_i]$, and the terms $[b_i,\partial_jb_j]$ cancel. This verifies the sign and the factor two without symmetrizing the ordered map.

\emph{Step 3: the nonlinearity.} Every summand of $\mathcal N_a(x_a,z_a)$ is a bracket of a factor of order zero and a factor of order one. Applying \eqref{ch22:eq:shifted-product} once, we obtain factors of orders $(1,1)$ or $(0,2)$, with the corresponding translations. By \eqref{ch22:eq:prefix-two-differences} and Step 1, each factor differs from its continuum counterpart by $O(a)$, and every other factor is bounded by a constant depending on the family. Using the inequality $|[u,v]|\le|u||v|$ and subtracting the two products, we obtain the asserted $O(a)$ errors for the values and the first differences. Reversing the inputs replaces the factors by $z_a,x_a$ in the same list; their bounds through order two and their errors are again those in \eqref{ch22:eq:prefix-two-differences}, which gives the estimate for the reversed order.

\emph{Step 4: the Duhamel integrals.} Let $h(t)=\mathcal N_0(x(t),z(t))$, a uniformly bounded smooth family at every fixed spatial order. In the value of the Duhamel integral we first replace $\mathcal N_a(x_a,z_a)$ by $S_ah$; by contraction this costs at most $CTa$. Then we replace $P_{t-r}^aS_ah(r)$ by $S_aP_{t-r}h(r)$. By the general smooth-input bound of \cref{ch13:lem:fixed-prefix-heat}, applied separately at each $r$, this costs at most $CT^2a^2\sup_r\|h(r)\|_{C^4}$. For a first difference of the integral, we commute the difference through $P_{t-r}^a$ onto the source. The replacement of the source difference by $S_a\partial h$ costs $CTa$, and the heat comparison on $\partial h(r)$ together with the comparison of $D_aS_a$ with $S_a\partial$ cost at most $C_{H,M_H,L,T}\,a$ after integration. This order of comparisons avoids dividing a value error by $a$. Replacing $h$ by $\mathcal N_0(z,x)$ gives the assertion for the reversed order.

\emph{Step 5: weighted norms and convergence.} We first bound the flow data near time zero, without using any convergence. Let $B=\|f\|_\infty+\|g\|_\infty$. By \cref{ch22:lem:heat-calculus} and the bound $\|\mathcal N_a(u,v)\|_\infty\le C\|u\|_\infty\|D_av\|_\infty$, we have
\[
 \|x_a(t)\|_\infty+\|z_a(t)\|_\infty\le B,\qquad
 \|D_ax_a(t)\|_\infty+\|D_az_a(t)\|_\infty\le CB(t+a^2)^{-1/2},
\]
\[
 \|\mathcal Q_a(x_a,z_a)(t)\|_\infty\le CB^2\sqrt t,\qquad
 \|D_a\mathcal Q_a(x_a,z_a)(t)\|_\infty\le CB^2 .
\]
In the last inequality we used $\int_0^t(t-r+a^2)^{-1/2}(r+a^2)^{-1/2}\,dr\le\pi$. For a fixed family one can instead bound all input and source differences by its smooth bounds, which also covers $t=0$. Since $a\le H$ and all four weights $v_a^{\alpha/2}$, $v_a^{(\alpha+1)/2}$, $v_a^{\beta}$, $v_a^{\alpha}$ have positive exponents, multiplying by them we obtain a bound on $\|(x_a,y_a)\|_{\mathrm{fl},a}$ depending only on the data of the family. Interpolation of each array separately is a contraction, since the cardinal weights are nonnegative and sum to one. Because of its support radius, it has error at most $Ca\|\partial F\|_\infty$ for a smooth $F$. Then the uniform errors already proved imply convergence in all four weighted uniform norms. For the quadratic Picard term we take $g=f$, and for a finite sum of interpolants we use the corresponding bounded smooth family. All constants have the asserted dependence, and $\mathcal Q_H$ is never compared with $\mathcal Q_a$.
\end{proof}

\section{Consistency and stability for smooth initial data}\label{ch22:sec:smooth-data}

We now expand the exact lattice vector field on sampled smooth potentials. This vector field consists of the Riemannian gradient of the plaquette action for the bi-invariant product metric and the damping term, written in logarithmic coordinates by means of the inverse differential of the exponential. All three parts enter the term of order $a^3$.

\begin{lemma}\label{ch22:rem:full-smooth-coefficients}
Let $\mathcal F$ be the dimensionless damped logarithmic vector field of \cref{ch21:lem:wilson-local-algebra}, so that the damped Wilson equation reads
\[
 \partial_s\theta=\mathcal F(\theta)=-H_0\theta+N_2(\theta)+R_3(\theta)
\]
in dimensionless time $s=t/a^2$. Let $K_0>0$, and let $b$ be a smooth periodic connection with $\|b\|_{C^3}\le K_0$. If $a$ is so small that $K_0a$ lies in a fixed smaller chart, then
\[
 a^{-3}\mathcal F(aS_ab)=S_a\bigl\{\Delta b+\mathcal N_0(b,b)+\mathscr N_3(b)\bigr\}+O_{K_0}(a),
 \qquad (\mathscr N_3(b))_i=\sum_j[b_j,[b_j,b_i]],
\]
and
\[
 a^{-3}R_3(aS_ab)=S_a\mathscr N_3(b)+O(a).
\]
More generally, for every integer $q\ge0$ the errors in both identities remain $O(a)$ after any $q$ physical differences, compared with the samples of the corresponding derivatives, uniformly over families of $b$ bounded in $C^{q+4}$. The constants depend only on $q$, on the smooth bounds, and on the chart.
\end{lemma}

\begin{proof}
\emph{Step 1: the exact vector field.} For $i\ne j$, let
\[
 P_{ij}(x)=U_i(x)U_j(x+ae_i)U_i(x+ae_j)^{-1}U_j(x)^{-1},
 \qquad
 p(V)^c=-2\tr(\tau_cV),
\]
and identify the color vector $p(V)$ with its Lie-algebra element. For $V=e^f$ in the plaquette chart, $p(e^f)=2\sin(|f|/2)f/|f|=f+O(|f|^3)$. When $j<i$ we have $P_{ij}(x)=P_{ji}(x)^{-1}$ and $q(V^{-1})=q(V)$, so each unoriented plaquette is counted once. Varying $U_i(x)$ by $e^{\varepsilon w}U_i(x)$ in $4\sum_pq(U_p)$ gives $\langle w,p(P_{ij}(x))\rangle$ from the plaquette $P_{ij}(x)$ and
\[
 -\bigl\langle w,\Ad(U_j(x-ae_j)^{-1})\,p(P_{ij}(x-ae_j))\bigr\rangle
\]
from the plaquette $P_{ij}(x-ae_j)$; the second formula follows by moving the varied inverse factor cyclically inside the trace. The negative gradient for the bi-invariant metric, in right trivialization, is therefore
\begin{equation}\label{ch22:eq:staple-force}
 V_{{\rm W},i}(x)=\sum_{j\ne i}\bigl\{\Ad(U_j(x-ae_j)^{-1})\,p(P_{ij}(x-ae_j))-p(P_{ij}(x))\bigr\}.
\end{equation}
This is an identity at every configuration. By \cref{ch21:lem:wilson-local-algebra}, with $U_i(x)=e^{\theta_i(x)}$, the damping parameter, the damping velocity, and the logarithmic vector field are
\begin{equation}\label{ch22:eq:full-log-force}
 \begin{gathered}
 \phi(x)=\sum_j\bigl(\theta_j(x-ae_j)-\theta_j(x)\bigr),\\
 V_{{\rm g},i}=\phi(x)-\Ad(e^{\theta_i(x)})\phi(x+ae_i),\qquad
 \mathcal F_i(\theta)=\mathcal J(\theta_i)^{-1}\bigl(V_{{\rm W},i}+V_{{\rm g},i}\bigr),
 \end{gathered}
\end{equation}
where $\mathcal J(\theta)=(e^{\ad\theta}-I)/\ad\theta$ is the differential of the exponential in right trivialization.

\emph{Step 2: expansion of one plaquette.} Let $\theta=aS_ab$, that is, $U_i(x)=e^{ab_i(x)}$, and write
\[
 F_{ij}=\partial_ib_j-\partial_jb_i+[b_i,b_j],\qquad v=\sum_j\partial_jb_j .
\]
By Taylor expansion at $x$ through order $a^3$, the logarithms of the four factors of $P_{ij}(x)$ are
\[
 \begin{split}
 ab_i,&\quad ab_j+a^2\partial_ib_j+\tfrac12a^3\partial_i^2b_j+O_{K_0}(a^4),\\
 &-ab_i-a^2\partial_jb_i-\tfrac12a^3\partial_j^2b_i+O_{K_0}(a^4),\quad -ab_j .
 \end{split}
\]
Taking the finite analytic product and the logarithm, we obtain
\begin{equation}\label{ch22:eq:face-sample-expansion}
 p(P_{ij}(x))=a^2F_{ij}(x)+a^3B_{ij}(x)+O_{K_0}(a^4),\qquad \|B_{ij}\|_{C^1}\le C_{K_0}.
\end{equation}
Here $B_{ij}$ is the homogeneous coefficient of $a^3$ in the product of the four factors, with their logarithms replaced by the displayed jets. It is a fixed polynomial in the two-jets of $b$, and its first derivative involves only three-jets. Taylor's integral remainder for each translated $b$ and the analytic remainder of fourth order of the finite product are bounded by $C_{K_0}a^4$. The coefficient of $a^2$ is $F_{ij}$: these logarithms add up to $a^2(\partial_ib_j-\partial_jb_i)$ modulo $O(a^3)$, and half the sum of their pairwise brackets is $a^2[b_i,b_j]$ modulo $O(a^3)$, as in Step 2 of the proof of \cref{ch22:lem:fixed-prefix-coefficients}. Replacing the logarithm by $p$ changes the result only by $O_{K_0}(a^6)$. This proves \eqref{ch22:eq:face-sample-expansion} without computing the polynomial $B_{ij}$.

\emph{Step 3: cancellation between the two plaquettes.} At the neighboring basepoint, $F_{ij}(x-ae_j)=F_{ij}(x)-a\partial_jF_{ij}(x)+O_{K_0}(a^2)$ and $B_{ij}(x-ae_j)=B_{ij}(x)+O_{K_0}(a)$, and the adjoint in \eqref{ch22:eq:staple-force} is $I-a\ad(b_j(x))+O_{K_0}(a^2)$. Subtracting the contribution of $P_{ij}(x)$, we obtain
\[
 V_{{\rm W},i}(aS_ab)=-a^3\sum_j\bigl(\partial_jF_{ij}+[b_j,F_{ij}]\bigr)+O_{K_0}(a^4).
\]
The terms of order $a^2$ and the common terms $a^3B_{ij}$ cancel before the inverse differential $\mathcal J^{-1}$ is applied. For the damping parameter we have
\[
 \phi=-a^2v+a^3w+O_{K_0}(a^4),\qquad w=\tfrac12\sum_j\partial_j^2b_j,\qquad \|w\|_{C^1}\le C_{K_0}.
\]
The translated terms $a^3w$ cancel in $V_{\rm g}$, and expanding the adjoint gives $V_{{\rm g},i}=a^3(\partial_iv+[b_i,v])+O_{K_0}(a^4)$. Then the total group velocity is $O_{K_0}(a^3)$. Since $\mathcal J(ab_i)^{-1}=I+O_{K_0}(a)$, applying this inverse changes it only by $O_{K_0}(a^4)$. Finally,
\[
 -\sum_j\bigl(\partial_jF_{ij}+[b_j,F_{ij}]\bigr)+\partial_iv+[b_i,v]
 =\Delta b_i+\sum_j\bigl\{2[b_j,\partial_jb_i]-[b_j,\partial_ib_j]+[b_j,[b_j,b_i]]\bigr\},
\]
and by \cref{ch22:lem:fixed-prefix-coefficients} the right side is $(\Delta b+\mathcal N_0(b,b)+\mathscr N_3(b))_i$. This proves the first identity. The only condition on $a$ is that $K_0a$ lie in a fixed smaller chart, and all spatial remainders used at most three derivatives of $b$.

\emph{Step 4: the analytic remainder.} By \cref{ch21:lem:wilson-local-algebra},
\[
 a^{-3}\mathcal F(aS_ab)=\Delta_aS_ab+\mathcal N_a(S_ab,S_ab)+a^{-3}R_3(aS_ab).
\]
Central-difference consistency gives $\Delta_aS_ab=S_a\Delta b+O(a)$, and the calculation of Step 3 of the proof of \cref{ch22:lem:fixed-prefix-coefficients}, applied to the smooth field $b$, implies that $\mathcal N_a(S_ab,S_ab)=S_a\mathcal N_0(b,b)+O(a)$. Subtracting these from the first identity, we obtain the second.

\emph{Step 5: differences.} For a first difference, we regard the finite sampled formula for $a^{-3}\mathcal F(aS_ab)$ as a smooth function $B_a(u)$ of a continuous basepoint $u\in\Torus$, evaluating every stencil entry at $u+a\xi$ instead of $x+a\xi$ for the corresponding stencil vector $\xi$. Differentiating the Taylor calculation of Steps 2 and 3 in $u$, we find that $\partial_kB_a$ differs from $\partial_k\{\Delta b+\mathcal N_0(b,b)+\mathscr N_3(b)\}$ by $O(a)$, since this calculation uses one additional bounded spatial derivative of $b$. Using the exact identity
\[
 D_{a,k}^+B_a(x)=\int_0^1\partial_kB_a(x+rae_k)\,dr
\]
we compare the difference with the sampled continuum derivative, at error $O(a)$; for a backward difference we integrate over $x-rae_k$ instead. Repeating this argument at a fixed order $q$, we obtain the assertion through order $q$ on families bounded in $C^{q+4}$. The same argument applies to $a^{-3}R_3(aS_ab)$. There is no negative power of $a$ in the remainder: its term of degree $d$ in the analytic series has coefficient $a^{d-3}$, $d\ge3$, by \cref{ch21:lem:wilson-local-algebra}. On a smaller chart, the derivatives of this series converge absolutely after multiplication by polynomial factors in $d$ of fixed order. Hence the product-rule argument applies to the whole analytic remainder, not only to its cubic truncation.
\end{proof}

\begin{theorem}\label{ch22:thm:sampled-smooth-stability}
Fix $L,T,K_0,C_{\rm init}>0$. Let $b$ be a smooth periodic solution on $[0,T]$ of the DeTurck equation of \cref{ch21:thm:continuum-atlas}, continuously differentiable in time, with $\sup_{t\le T}\|b(t)\|_{C^3}\le K_0$. For $a=L/n$ write $s=t/a^2$, $S=T/a^2$, and $\theta^{\rm ref}(s,x)=ab(a^2s,x)$. There is $a_*>0$ such that the following statements hold for all $a\le a_*$.
\begin{enumerate}
\item The residual of $\theta^{\rm ref}$ for the exact vector field $\mathcal F$ of \cref{ch21:lem:wilson-local-algebra} satisfies
\[
 \sup_{s\le S}\|\partial_s\theta^{\rm ref}(s)-\mathcal F(\theta^{\rm ref}(s))\|_\infty\le C_{K_0}a^4 .
\]
Here $\mathcal F$ contains the Riemannian gradient of the plaquette action, the damping term, and the inverse differential of the exponential.
\item Let $\vartheta(s)$ be a path on $[0,S]$, not necessarily a solution, with $\|\vartheta\|_\infty\le K_0a$ and $\|\nabla\vartheta\|_\infty\le K_0a^2$. Its linearized lower-order operator $\mathsf A_\vartheta=D\mathcal F(\vartheta)+H_0$ satisfies
\[
 \|\mathsf A_\vartheta z\|_\infty\le C_{K_0}\bigl(a\|\nabla z\|_\infty+a^2\|z\|_\infty\bigr).
\]
Define
\[
 \|z\|_{\mathsf R_{\rm sm}}=\sup_{s\le S}\|z(s)\|_\infty+\sup_{s\le S}\sqrt{1+s}\,\|\nabla z(s)\|_\infty
\]
and
\[
 \mathsf L_\vartheta z(s)=\int_0^se^{-(s-r)H_0}\mathsf A_\vartheta(r)z(r)\,dr .
\]
Then $\|(I-\mathsf L_\vartheta)^{-1}\|_{\mathsf R_{\rm sm}\to\mathsf R_{\rm sm}}\le C_{L,T,K_0}$, uniformly in $a$. A forcing $F$ enters through its whole Volterra integral, and if $\sup_s\|F(s)\|_\infty\le c$, then
\[
 \Bigl\|\int_0^\cdot e^{-(\cdot-r)H_0}F(r)\,dr\Bigr\|_{\mathsf R_{\rm sm}}\le C_{L,T}\,c\,(1+S).
\]
\item If $\|\theta(0)-\theta^{\rm ref}(0)\|_\infty\le C_{\rm init}a^2$, then the damped lattice solution $\theta$ with this initial value exists in the chart on $[0,S]$, is a damped representative of the Wilson flow, and satisfies
\[
 \|\theta-\theta^{\rm ref}\|_{\mathsf R_{\rm sm}}\le C_{L,T,K_0,C_{\rm init}}\,a^2 .
\]
\item Let $b_0$ be smooth, and let the partition $0=t_0<\cdots<t_Q=T$, the DeTurck solutions $b_i$ on $[0,t_{i+1}-t_i]$, and the fixed smooth gauge transformations $k_i$ be those given by \cref{ch21:thm:continuum-atlas} for the initial value $b_0$. Start the Wilson flow from $\exp(aS_ab_0)$, and at each time $t_{i+1}$ apply the gauge transformation $k_i$, sampled at the lattice sites, to the links before restarting the damped equation. Let $\theta_{a,i}(s)$ be the link logarithms of the damped representative restarted on the $i$th interval, with lattice time $s=(t-t_i)/a^2$. Then, uniformly for $t\in[t_i,t_{i+1}]$, $\|\theta_{a,i}((t-t_i)/a^2)-aS_ab_i(t-t_i)\|_\infty=O(a^2)$, and hence the links of this representative differ from $\exp(aS_ab_i(t-t_i))$ by $O(a^2)$.
\end{enumerate}
The constants and $a_*$ depend only on $L,T,K_0,C_{\rm init}$, and in (4) also on the smooth bounds and margins of the continuation. The hypothesis of (3) is an initial error of order $a^2$; an initial link error that is only $o(a)$ is not covered.
\end{theorem}

The proof follows the usual pattern for semilinear parabolic equations: a consistency estimate for the residual, a bound on the linearized Volterra operator in a weighted norm, and a contraction argument for the error. The only delicate point is the scaling. In dimensionless units the coefficient of the first difference in $\mathsf A_\vartheta$ is $O(a)$, the time interval has length $T/a^2$, and the weight $e^{-\lambda s}$ must be taken with $\lambda$ of order $a^2$.

\begin{proof}
\emph{Step 1: the residual.} By \cref{ch22:rem:full-smooth-coefficients},
\[
 \mathcal F(\theta^{\rm ref}(s))=a^3S_a\bigl\{\Delta b+\mathcal N_0(b,b)+\mathscr N_3(b)\bigr\}(a^2s)+O_{K_0}(a^4).
\]
By the DeTurck equation the bracket is $\partial_tb$, and $\partial_s\theta^{\rm ref}=a^3S_a\partial_tb$. This proves (1). The threshold only requires that $K_0a$ lie in a fixed smaller chart.

\emph{Step 2: the linearized operator.} Let $\vartheta$ satisfy the two bounds in (2). We have $\mathsf A_\vartheta=DN_2(\vartheta)+DR_3(\vartheta)$. By \cref{ch21:lem:wilson-local-algebra}, the quadratic part $N_2$ is a fixed sum of translated products of the form $[u,\nabla v]$. In $DN_2(\vartheta)z$, the terms with the difference on $z$ are bounded by $CK_0a\|\nabla z\|_\infty$, and the terms with the difference on $\vartheta$ by $CK_0a^2\|z\|_\infty$. The derivative of the remainder satisfies $\|DR_3(\vartheta)z\|_\infty\le C\|\vartheta\|_\infty^2\|z\|_\infty$. This proves the bound for $\mathsf A_\vartheta$.

\emph{Step 3: the Volterra inverse.} Let $k(u)=(1+u)^{-1/2}$, and for $\lambda>0$ consider the equivalent weighted norm
\[
 \|z\|_\lambda=\sup_{s\le S}e^{-\lambda s}\|z(s)\|_\infty+\sup_{s\le S}e^{-\lambda s}\sqrt{1+s}\,\|\nabla z(s)\|_\infty .
\]
For every $\lambda>0$,
\begin{equation}\label{ch22:eq:weighted-kernels}
 \int_0^\infty e^{-\lambda u}k(u)\,du\le C\lambda^{-1/2},\qquad
 \sup_s\int_0^se^{-\lambda(s-r)}k(r)\,dr\le C\lambda^{-1/2}.
\end{equation}
The first bound follows from $k(u)\le u^{-1/2}$ and rescaling. For the second, if $s\le\lambda^{-1}$ we discard the exponential and integrate $r^{-1/2}$. If $s>\lambda^{-1}$, the intervals $r\le s/2$ and $r\ge s/2$ contribute at most $C\sqrt se^{-\lambda s/2}$ and $C/(\lambda\sqrt s)$ respectively, and each of these is at most $C\lambda^{-1/2}$. We also use the elementary inequality
\[
 \sqrt{1+s}\,k(s-r)k(r)\le k(s-r)+k(r),\qquad 0\le r\le s,
\]
which follows from $\sqrt{1+s}\le\sqrt{1+r}+\sqrt{1+s-r}$. We insert the bound for $\mathsf A_\vartheta$ into the Volterra integral. For the value we use that $e^{-(s-r)H_0}$ is a contraction, and for the first difference the bound $\|\nabla e^{-(s-r)H_0}\|_{\infty\to\infty}\le Ck(s-r)$ of \cref{ch22:lem:heat-calculus} with $H_1=T$. Using \eqref{ch22:eq:weighted-kernels} and the elementary inequality for the term with $a\|\nabla z\|_\infty$ in the differentiated estimate, we obtain
\begin{equation}\label{ch22:eq:resolvent-contraction}
 \|\mathsf L_\vartheta\|_{\lambda\to\lambda}\le C_{L,T,K_0}\Bigl\{\frac a{\sqrt\lambda}+\frac{a^2}{\lambda}+\frac{a^2\sqrt{1+S}}{\sqrt\lambda}\Bigr\}.
\end{equation}
The last term comes from the coefficient of order zero in the differentiated estimate. We take $\lambda=\kappa_0a^2$ with $\kappa_0=\kappa_0(L,T,K_0)$ so large that the right side is at most $1/2$; here we used $a\sqrt{1+S}=\sqrt{a^2+T}\le\sqrt{1+T}$ for $a\le1$. The series $\sum_{j\ge0}\mathsf L_\vartheta^j$ then converges, with weighted norm at most two, and removing the weight costs at most $e^{\lambda S}=e^{\kappa_0T}$. This proves the bound on $(I-\mathsf L_\vartheta)^{-1}$ in $\mathsf R_{\rm sm}$.

\emph{Step 4: the forcing.} An initial heat term $e^{-sH_0}z_0$ has $\mathsf R_{\rm sm}$ norm at most $C_{L,T}\|z_0\|_\infty$. A forcing of uniform norm $c$ has a value integral at most $cs$, and its weighted first difference is at most
\[
 Cc\sqrt{1+s}\int_0^s(1+s-r)^{-1/2}\,dr\le2Cc(1+s).
\]
This proves the forcing bound in (2), including the constant Fourier mode, on which the heat semigroup does not decay.

\emph{Step 5: the error.} Let $\theta$ be the damped solution with the initial value in (3), set $z=\theta-\theta^{\rm ref}$, and let $\mathcal R=\partial_s\theta^{\rm ref}-\mathcal F(\theta^{\rm ref})$ be the residual of (1). Since $N_2$ is quadratic, the difference satisfies the exact equation
\begin{equation}\label{ch22:eq:smooth-error-equation}
 z'=-H_0z+\mathsf A_{\theta^{\rm ref}}z+N_2(z)+Q_{\theta^{\rm ref}}(z)-\mathcal R,
 \qquad
 Q_\vartheta(z)=R_3(\vartheta+z)-R_3(\vartheta)-DR_3(\vartheta)z .
\end{equation}
By analytic Taylor expansion on a smaller chart, we have
\[
 \|Q_\vartheta(z)\|_\infty\le C\bigl(K_0a\|z\|_\infty^2+\|z\|_\infty^3\bigr),
\]
and the difference of $Q_\vartheta$ at two points of a ball of radius $\delta$ has the corresponding factor $K_0a\delta+\delta^2$. If $\|z\|_{\mathsf R_{\rm sm}}\le\delta$, the quadratic source $N_2(z)$ has size at most $C\delta^2k(s)$. Its Volterra integral has $\mathsf R_{\rm sm}$ norm at most $C\delta^2\sqrt{1+S}$; for the differentiated component we use $\int_0^sk(s-r)k(r)\,dr\le\pi$ and multiply by $\sqrt{1+s}$. By Step 4, the integral of $Q_{\theta^{\rm ref}}(z)$ costs at most $C(K_0a\delta^2+\delta^3)(1+S)$. After the Volterra inverse, the Lipschitz constant of these nonlinear terms on the ball of radius $\delta$ is at most
\begin{equation}\label{ch22:eq:smooth-nonlinear-gain}
 C_{L,T,K_0}\bigl\{\delta\sqrt{1+S}+K_0a\delta(1+S)+\delta^2(1+S)\bigr\}.
\end{equation}
The initial heat term and the residual in \eqref{ch22:eq:smooth-error-equation} have $\mathsf R_{\rm sm}$ norm at most $C_{L,T,K_0,C_{\rm init}}(a^2+a^4(1+S))\le Ca^2$, by Step 4 and (1). Let $D$ be twice this constant multiplied by the bound for the Volterra inverse, and set $\delta=Da^2$. Every term in \eqref{ch22:eq:smooth-nonlinear-gain} then tends to zero: the first two are $O_{L,T,K_0,D}(a)$ and the last is $O_{T,D}(a^2)$. For $a$ small enough, the mild form of \eqref{ch22:eq:smooth-error-equation} defines a map of the ball of radius $\delta$ into itself which is a contraction with factor at most $1/2$. Iteration from zero converges in the complete space defined by the norm $\mathsf R_{\rm sm}$; this proves existence of the mild solution and the error bound in (3). The mild solution solves the finite-dimensional differential equation. Since its amplitude is at most $K_0a+Da^2<r_*$, it does not leave the chart. Local uniqueness for the differential equation and the gauge identification of \cref{ch21:lem:wilson-local-algebra} show that it is the damped representative of the Wilson flow.

\emph{Step 6: continuation by restarts.} We use the continuation of \cref{ch21:thm:continuum-atlas} with $r=3$ and its fixed margins. On one interval, Step 5 gives an error $O(a^2)$ for the link logarithms, and thus $O(a^2)$ for the links. At a restart time we apply the fixed sampled gauge transformation to the links. Left and right multiplication are isometries, and the logarithm is Lipschitz on the next smaller chart. By \cref{ch21:lem:local-matrix-gauge-and-loops}, applying the gauge transformation to the exponentials of a sample differs from sampling the transformed smooth connection by $O(a^2)$ per link. Then the initial error on the next interval is again of the form $C_{{\rm init},i}a^2$, which is the hypothesis of (3). Iterating over the finite partition preserves this order, with the maximum of finitely many constants and the minimum of finitely many restrictions on the mesh. This proves (4).
\end{proof}

\section{Continuation near smooth solutions}\label{ch22:sec:reference}

We now pass to physical units and to the norm $C^1_a$, and we write $S_ab=b|_a$. In physical time, the damped equation of \cref{ch21:lem:wilson-local-algebra} reads
\[
 \partial_tB=\Delta_aB+N_a(B),\qquad
 N_a(B)=\mathcal N_a(B,B)+\mathscr C_a(B),\qquad
 \mathscr C_a(B)=a^{-3}R_3(aB).
\]
We write
\[
 \mathscr B_a(B)V=\mathcal N_a(B,V)+\mathcal N_a(V,B)+D\mathscr C_a(B)V
\]
for the linearization of $N_a$ at $B$. Here $D$ on the cubic-and-higher remainder $\mathscr C_a$ differentiates in the field, and $D_a$ is a physical spatial difference. On the smaller chart,
\begin{equation}\label{ch22:eq:cubic-variation-bounds}
 \|D^j\mathscr C_a(B)[V_1,\ldots,V_j]\|_\infty\le C\|B\|_\infty^{3-j}\prod_{i=1}^j\|V_i\|_\infty,\qquad 0\le j\le3,
\end{equation}
where for $j=0$ the empty product is one. Indeed, the derivative is $a^{j-3}D^jR_3(aB)$, and since the Taylor coefficients of $R_3$ vanish through order two, $D^jR_3(aB)$ has a factor $(a\|B\|_\infty)^{3-j}$; for $j=3$ we use the bounded analytic third derivative on the smaller chart. All translated components are included. We use these bounds to show that, on a bounded set of the norm $C^1_a$, say $\|B\|_{C^1_a},\|B'\|_{C^1_a}\le K$ in the chart,
\begin{equation}\label{ch22:eq:smooth-reference-force-lipschitz}
 \|N_a(B)-N_a(B')\|_\infty\le C_K\|B-B'\|_{C_a^1}.
\end{equation}
For the quadratic term, we write the difference as $\mathcal N_a(B,B-B')+\mathcal N_a(B-B',B')$ and use $\|\mathcal N_a(u,v)\|_\infty\le C\|u\|_\infty\|D_av\|_\infty$ from \cref{ch21:lem:wilson-local-algebra}. For the remainder we use the Lipschitz bound for $R_3$ in that lemma, rescaled to physical units. No interpolation enters \eqref{ch22:eq:smooth-reference-force-lipschitz}.

\begin{lemma}\label{ch22:lem:physical-volterra}
The following statements hold.
\begin{enumerate}
\item Fix $L,h,K>0$. Let $B_a(t)$ be a damped lattice solution on $[0,h]$ in the smaller chart with $\sup_{t\le h}\|B_a(t)\|_{C_a^1}\le K$. Then the solution of
\[
 V(t)=P_t^aV_0+\int_0^tP_{t-r}^a\bigl\{\mathscr B_a(B_a(r))V(r)+f(r)\bigr\}\,dr
\]
satisfies
\begin{equation}\label{ch22:eq:physical-volterra-bound}
 \sup_{t\le h}\|V(t)\|_{C_a^1}\le C_{L,h,K}\bigl(\|V_0\|_{C_a^1}+\sup_{r\le h}\|f(r)\|_\infty\bigr).
\end{equation}
The same bound holds if the right side is replaced by $C_{L,h,K}$ times the norm in $C([0,h];C^1_a)$ of the whole inhomogeneous term $P_t^aV_0+\int_0^tP^a_{t-r}f(r)\,dr$. The constant is uniform in small meshes, and no derivative of $f$ is needed.
\item Let $b$ be a fixed smooth DeTurck solution on $[0,h]$ whose spatial derivatives through order five are bounded by $K_b$. There are $\eta_b,a_b>0$ and $C_b<\infty$, depending only on $L,h,K_b$, and the chart, such that every lattice initial field with $\|B_a(0)-S_ab(0)\|_{C_a^1}\le\eta\le\eta_b$, on a mesh $a\le a_b$, has a damped solution through time $h$ with
\begin{equation}\label{ch22:eq:reference-C1-stability}
 \sup_{t\le h}\|B_a(t)-S_ab(t)\|_{C_a^1}\le C_b(\eta+a),\qquad
 \sup_{t\le h}\|B_a(t)\|_{C_a^1}\le C_b .
\end{equation}
The same holds on each time interval of a fixed continuation as in \cref{ch21:thm:continuum-atlas}, when the flow is restarted with its fixed sampled gauge transformations. In particular, this comparison supplies the $C^1_a$ bound that is the hypothesis of the smoothing on later time intervals in \cref{ch22:thm:positive-window-bootstrap}.
\item If two initial fields satisfy the hypothesis of (2) with respect to the same solution $b$, and their solutions are restarted with the same fixed sampled gauge transformations, then
\begin{equation}\label{ch22:eq:paired-C1-stability}
 \max_i\ \sup_{t\in I_i}\|B_a^{(i)}(t)-B_a'{}^{(i)}(t)\|_{C_a^1}\le C_b\|B_a(0)-B'_a(0)\|_{C_a^1}.
\end{equation}
Here $I_i$ are the finitely many time intervals of the continuation (or the single interval $[0,h]$), $B_a^{(i)}$ and $B_a'{}^{(i)}$ are the representatives on $I_i$, and the constant may also depend on the continuation.
\item Fix $L,h>0$ and a set $\mathscr K\subset C^\infty(\Torus;\su^3)$ that is compact in the $C^3$ topology. There are $\eta_{\mathscr K},a_{\mathscr K}>0$, $C_{\mathscr K}<\infty$, and finitely many continuations as in \cref{ch21:thm:continuum-atlas} with the following property. For every $b_0\in\mathscr K$, every $a\le a_{\mathscr K}$, and any two lattice initial fields with
\[
 \max\bigl(\|B_a(0)-S_ab_0\|_{C_a^1},\|B'_a(0)-S_ab_0\|_{C_a^1}\bigr)\le\eta_{\mathscr K},
\]
one of these continuations gives the bound $\sup\|B_a(t)\|_{C^1_a}\le C_{\mathscr K}$ through time $h$ for both solutions, and \eqref{ch22:eq:paired-C1-stability} with constant $C_{\mathscr K}$. The constants depend on $L,h,\mathscr K$, on the bounds of the finitely many selected smooth DeTurck solutions, and on the margins of the chart and of the continuations. Higher derivatives are only bounded for these finitely many selected solutions, not on a $C^3$ neighborhood of $\mathscr K$.
\end{enumerate}
In (2)--(4), every representative is gauge equivalent to the Wilson flow from its initial links.
\end{lemma}

\begin{proof}
\emph{Part (1).} By the bound on $\mathcal N_a$ and \eqref{ch22:eq:cubic-variation-bounds}, we have $\|\mathscr B_a(B)V\|_\infty\le C_K\|V\|_{C_a^1}$. We use \cref{ch22:lem:heat-calculus} with physical horizon $h$. The heat semigroup is a contraction for $C_a^1$, since it commutes with differences, and for $t>0$
\[
 \|P_t^af\|_{C_a^1}\le C_{L,h}\bigl(1+(t+a^2)^{-1/2}\bigr)\|f\|_\infty\le C_{L,h}(1+t^{-1/2})\|f\|_\infty .
\]
In the weighted norm $\|V\|_\lambda=\sup_{t\le h}e^{-\lambda t}\|V(t)\|_{C_a^1}$, the integral operator $V\mapsto\int_0^tP^a_{t-r}\mathscr B_a(B_a(r))V(r)\,dr$ has norm at most
\[
 C_{L,h,K}\int_0^\infty e^{-\lambda v}(1+v^{-1/2})\,dv=C_{L,h,K}\bigl(\lambda^{-1}+\sqrt\pi\lambda^{-1/2}\bigr).
\]
We choose $\lambda$, independently of the mesh, so that this is at most $1/2$. The Neumann series then gives an inverse of weighted norm at most two, and removing the weight costs $e^{\lambda h}$. The initial heat term has norm at most $\|V_0\|_{C_a^1}$, and the integral of the forcing has unweighted norm at most $C_{L,h}(h+2\sqrt h)\sup\|f\|_\infty$. This proves both linear assertions.

\emph{Part (2).} Set $b_a=S_ab$ and $e_a=\partial_tb_a-\Delta_ab_a-N_a(b_a)$. The residual in \cref{ch22:thm:sampled-smooth-stability}(1) is $O(a^4)$ in dimensionless link-logarithm units. Since $\theta=ab$ and physical time is $a^2$ times dimensionless time, we divide by $a^3$ and obtain $\sup_t\|e_a(t)\|_\infty\le C_{K_b}a$. For $Z=B_a-b_a$ the mild difference equation is
\[
 Z(t)=P_t^aZ(0)+\int_0^tP_{t-u}^a\bigl\{N_a(b_a(u)+Z(u))-N_a(b_a(u))-e_a(u)\bigr\}\,du .
\]
Up to the first time at which $\|Z\|_{C_a^1}=1$, the difference of the nonlinear terms is at most $C_{K_b}\|Z\|_{C_a^1}$ by \eqref{ch22:eq:smooth-reference-force-lipschitz}. Using the weighted estimate of Part (1) on every such interval, we obtain
\[
 \sup_t\|Z(t)\|_{C_a^1}\le C_b(\eta+a).
\]
We choose the constants in the following order: first the reference solution and the horizon; then $\lambda$ and $C_b$; then $\eta_b$ and $a_b$ so small that $C_b(\eta_b+a_b)\le1/2$ and $a_b(\sup\|b\|_\infty+1)$ is strictly below the radius of the smaller chart. No first time with $\|Z\|_{C^1_a}=1$ exists, since it would contradict the bound $1/2$. At fixed mesh, the finite-dimensional analytic differential equation can be continued as long as the solution stays in a compact part of the chart, which gives existence through time $h$. The gauge identification of \cref{ch21:lem:wilson-local-algebra} applies through time $h$. This proves \eqref{ch22:eq:reference-C1-stability}.

\emph{Part (3) and continuations.} For two solutions we subtract their exact equations. The source is $N_a(B_a)-N_a(B'_a)$, and there is no residual. Using the common bound in $C_a^1$ already proved and the estimate of Part (1), we obtain \eqref{ch22:eq:paired-C1-stability} on one interval. By \cref{ch21:lem:local-matrix-gauge-and-loops}, at a restart with the fixed smooth gauge transformation $k$ of the continuation, we have
\[
 \begin{gathered}
 \|\mathscr G_{a,k}(B_a)-S_a(b^k)\|_{C_a^1}\le C_k\|B_a-S_ab\|_{C_a^1}+C_{k,b}\,a,\\
 \|\mathscr G_{a,k}(B_a)-\mathscr G_{a,k}(B'_a)\|_{C_a^1}\le C_k\|B_a-B'_a\|_{C_a^1},
 \end{gathered}
\]
where $\mathscr G_{a,k}(A)_i(x)=a^{-1}\Log(k(x)e^{aA_i(x)}k(x+ae_i)^{-1})$. Let $L_i$ be the constant of \eqref{ch22:eq:reference-C1-stability} or \eqref{ch22:eq:paired-C1-stability} on the $i$th interval, let $C_i,C'_i$ be the Lipschitz constants of the restart, and let $d_i=C_{k_i,b_i}$ be the coefficient of $a$ in the first restart estimate. For the errors $e_i$ relative to the selected DeTurck solution at the restart times, we have the finite affine recurrence $e_{i+1}\le L_iC_i(e_i+a)+d_ia$. For the differences $\delta_i$ of a pair at the restart times, we have the homogeneous recurrence $\delta_{i+1}\le L_iC'_i\delta_i$. Their finite products and sums give the asserted constants. We choose the initial error and the mesh only afterwards, below the threshold of every interval divided by the resulting finite multiplier. This proves the assertions for continuations. It also provides the $C^1_a$ bound needed for the later smoothing, without using that smoothing.

\emph{Part (4).} For each $c\in\mathscr K$ we take one continuation through time $h$ from \cref{ch21:thm:continuum-atlas}. Its finitely many DeTurck solutions are smooth on their closed time intervals and have finite $C^5$ bounds, and its gauge transformations are fixed and smooth. Parts (2) and (3) give an initial radius $\varepsilon_c>0$, a threshold $a_c>0$, and finite constants for this continuation. The sets $\{b_0:\|b_0-c\|_{C^1}<\varepsilon_c/4\}$ are open in the $C^3$ topology and cover $\mathscr K$; we select a finite subcover. By the fundamental theorem of calculus along coordinate segments, sampling has operator norm at most two from the continuum $C^1$ maximum norm into the sum norm $C_a^1$. Thus, if $\eta_{\mathscr K}\le\min_c\varepsilon_c/4$ and $\|b_0-c\|_{C^1}<\varepsilon_c/4$ for a selected $c$, both lattice initial fields are within $3\varepsilon_c/4<\varepsilon_c$ of $S_ac$. We apply Parts (2) and (3) with this $c$ and take the maximum of the finitely many constants and the minimum of the finitely many thresholds. This proves Part (4).
\end{proof}

\section{Smoothing after a positive waiting time}\label{ch22:sec:smoothing}

In the statements about loops below, a closed lattice path $\ell_a$ approximating a continuum loop $\ell$ is required to have bounded physical length. It must also be joined to $\ell$ by a based piecewise smooth homotopy whose swept area, counted with multiplicity, tends to zero, as in \cref{s2:def:approx}. An area bound $O(a)$ suffices, and coordinate polygons whose vertices lie on the lattice can be taken exactly. The following estimate for a smooth connection $b$ explains this condition.

Let $\Gamma(h,r)$, $h,r\in[0,1]$, be a smooth homotopy with $\Gamma(h,0)$ and $\Gamma(h,1)$ equal to a fixed basepoint, and let $V(h,r)$ be the parallel transport along $\Gamma(h,\cdot)$ up to $r$, so that $\partial_rV=V\,b(\partial_r\Gamma)$ and $V(h,0)=I$, where $b(\xi)=\sum_ib_i\xi^i$. We define $X=\partial_hV-V\,b(\partial_h\Gamma)$. Differentiating the transport equation in $h$ and subtracting the $r$-derivative of $V\,b(\partial_h\Gamma)$, we find $\partial_rX=X\,b(\partial_r\Gamma)+V\,F_b(\partial_h\Gamma,\partial_r\Gamma)$, where $F_b(\xi,\zeta)=\sum_{i,j}F_{ij}\xi^i\zeta^j$ and $F_{ij}=\partial_ib_j-\partial_jb_i+[b_i,b_j]$. Since the basepoint is fixed, $X(h,0)=0$ and $\partial_hV(h,1)=X(h,1)$. Solving for $XV^{-1}$, we obtain that $\partial_hV(h,1)V(h,1)^{-1}$ is the integral over $r\in[0,1]$ of the conjugate $VF_b(\partial_h\Gamma,\partial_r\Gamma)V^{-1}$. Since conjugation by unitary matrices has norm one and $\|X\|_{\rm op}=|X|/2$ for $X\in\su$, this proves
\begin{equation}\label{ch22:eq:smooth-path-area}
 \|\Hol_b(\Gamma(1,\cdot))-\Hol_b(\Gamma(0,\cdot))\|_{\rm op}\le C\|F_b\|_\infty\int\!\!\int|\partial_h\Gamma\wedge\partial_r\Gamma|\,dr\,dh,
\end{equation}
where $C$ only converts the componentwise curvature norm into the norm of a two-form. Subdivision gives the same estimate for piecewise smooth homotopies. A moving basepoint only adds a conjugation, which does not change traces. The approximation error therefore tends to zero uniformly on each bounded set of smooth connections.

The next lemma is a compactness statement for lattice arrays with bounded differences. In its proof, limits of difference arrays are identified with derivatives by discrete summation by parts, not by differentiating an interpolation of the arrays.

\begin{lemma}\label{ch22:lem:fixed-time-compactness}
Let $a_k\to0$ be meshes, and let $A_k$ be $\su$-valued link fields on $\Lambda_{L/a_k}$. Suppose that for every integer $m\ge0$ there are $K_m<\infty$ and $k_m$ such that $\max_{|\nu|\le m}\|D_{a_k}^\nu A_k\|_\infty\le K_m$ for all $k\ge k_m$, where $\nu$ ranges over ordered compositions of forward and backward differences.
\begin{enumerate}
\item There are a subsequence $(k_j)$ and a smooth $b\in C^\infty(\Torus;\su^3)$ with $\|\partial^\nu b\|_\infty\le K_{|\nu|}$ for all $\nu$ such that, for every $\nu$,
\[
 \|D_{a_{k_j}}^\nu A_{k_j}-S_{a_{k_j}}\partial^\nu b\|_\infty\longrightarrow0 .
\]
Equivalently, the cardinal interpolants of \cref{ch13:lem:cardinal-columns}, applied separately to each difference array $D^\nu_{a_{k_j}}A_{k_j}$, converge to $\partial^\nu b$ uniformly on $\Torus$.
\item Let $\mathscr K$ be the set of all $b\in C^\infty(\Torus;\su^3)$ with $\|\partial^\nu b\|_\infty\le K_{|\nu|}$ for every $\nu$. Then $\mathscr K$ is compact in the $C^3$ topology, and it contains $0$.
\item Suppose that for each mesh $a$ a set $\mathcal F_a$ of link fields on $\Lambda_{L/a}$ is given such that, for every $m$, the bound $\max_{|\nu|\le m}\|D_a^\nu A\|_\infty\le K_m$ holds for all $A\in\mathcal F_a$ whenever $a\le a_m$. Then
\[
 \sup_{A\in\mathcal F_a}\inf_{b\in\mathscr K}\|A-S_ab\|_{C_a^1}\longrightarrow0\qquad(a\to0).
\]
Here the outer supremum is defined to be zero when $\mathcal F_a=\varnothing$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part (1).} An array $g$ on mesh $a$ whose first differences are bounded by $K$ has oscillation at most $CK(|x-y|+a)$ between two lattice sites $x,y$, as we see by following a shortest coordinate path on the torus. Since cardinal interpolation is a convex combination of samples within distance $Ca$, the interpolated array has the same modulus of continuity, up to a fixed constant and an additional $CKa$. It also takes the given values at the lattice sites. Applying this to $D^\nu A_k$ with the bound $K_{|\nu|+1}$, we find that the interpolants of the arrays of order $|\nu|$ are bounded by $K_{|\nu|}$ and have modulus $CK_{|\nu|+1}(|x-y|+a_k)$. We choose finite nets of $\Torus$ with spacing tending to zero. The bounded values at the points of one net have a convergent subsequence, and the modulus of continuity extends the convergence uniformly over the torus up to an error that vanishes as the spacing and $a_k$ tend to zero. By successive extractions and a diagonal subsequence, we obtain, for every one of the countably many $\nu$, a continuous limit $b_\nu$ of the interpolants of $D^\nu A_{k_j}$, with $\|b_\nu\|_\infty\le K_{|\nu|}$. Since the interpolants take the given values at the lattice sites, $\|D^\nu A_{k_j}-S_{a_{k_j}}b_\nu\|_\infty\to0$.

Let $b=b_\emptyset$ be the limit of the arrays themselves. For a smooth periodic test function $\varphi$, discrete summation by parts gives
\[
 a^3\sum_xD_a^\nu A(x)\varphi(x)=(-1)^{|\nu|}a^3\sum_xA(x)\widetilde D_a^\nu\varphi(x),
\]
where $\widetilde D_a^\nu$ reverses the order of the differences and exchanges forward and backward differences. By Taylor expansion of $\varphi$ and Riemann sums, along the subsequence the left side tends to $\int b_\nu\varphi$ and the right side to $(-1)^{|\nu|}\int b\,\partial^\nu\varphi$. We conclude that $b_\nu=\partial^\nu b$ in the sense of distributions, for every forward or backward choice in $\nu$. Further, the left side is bounded by $K_{|\nu|}a^3\sum_x|\varphi(x)|$, which gives
\begin{equation}\label{ch22:eq:distributional-bound}
 |\langle\partial^\nu b,\varphi\rangle|\le K_{|\nu|}\|\varphi\|_{L^1},
\end{equation}
with all direction and color components included. To see that these derivatives are classical, we convolve $b$ with a nonnegative smooth periodic approximate identity $\chi_\epsilon$ of mass one. Then $\partial^\nu(b*\chi_\epsilon)=b_\nu*\chi_\epsilon$ is bounded by $K_{|\nu|}$ by \eqref{ch22:eq:distributional-bound}, and it converges uniformly to $b_\nu$ as $\epsilon\to0$, because $b_\nu$ is continuous; also $b*\chi_\epsilon\to b$ uniformly. By the fundamental theorem of calculus along coordinate segments, when a sequence of functions and their first derivatives converge uniformly, the limit is continuously differentiable with the limiting derivatives. Applying this order by order, we conclude that $b$ is smooth, with $\partial^\nu b=b_\nu$ and $\|\partial^\nu b\|_\infty\le K_{|\nu|}$. The equivalence with uniform convergence of the interpolants follows from the modulus of continuity and the fact that the interpolants take the sampled values at the lattice sites.

\emph{Part (2).} The bounds on the derivatives of order four imply that the derivatives of order at most three of the elements of $\mathscr K$ are bounded and equicontinuous. By the Arzel\`a--Ascoli theorem, $\mathscr K$ is relatively compact in $C^3$. Let $b_n\in\mathscr K$ converge in $C^3$ to $b$. The uniform bounds at every higher order allow a diagonal subsequence along which every derivative of $b_n$ converges uniformly. The fundamental theorem of calculus along coordinate segments identifies the limits with the derivatives of $b$. Hence $b$ is smooth and satisfies the same bounds, and $\mathscr K$ is closed in $C^3$. This uses the bounds at every order; a family controlled at only one finite order need not have a closure consisting of smooth fields.

\emph{Part (3).} If the assertion fails, there are $\epsilon>0$, meshes $a_k\to0$, and $A_k\in\mathcal F_{a_k}$ with $\inf_{b\in\mathscr K}\|A_k-S_{a_k}b\|_{C^1_{a_k}}\ge\epsilon$. Part (1) implies that a subsequence satisfies $\|A_k-S_{a_k}b\|_\infty\to0$ and $\|D_{a_k}A_k-S_{a_k}\partial b\|_\infty\to0$ for some $b\in\mathscr K$. Since $\|D_aS_ab-S_a\partial b\|_\infty\le Ca\|b\|_{C^2}\le CaK_2$, it follows that $\|A_k-S_{a_k}b\|_{C^1_{a_k}}\to0$, a contradiction.
\end{proof}

\begin{theorem}\label{ch22:thm:positive-window-bootstrap}
Fix $L$, $1/2<\alpha<2/3$, and $R$, and let $T_R$ be the local existence time of \cref{ch21:thm:enhanced-local-flow}. For every integer $m\ge0$ and every $0<s<T_R$ there are $a_{m,R,s}>0$ and $C_{m,L,R,s,T_R}<\infty$ such that
\[
 \sup_{a\le a_{m,R,s}}\ \sup_{s\le t\le T_R}\ \max_{|\nu|\le m}\|D_a^\nu A_a(t)\|_\infty\le C_{m,L,R,s,T_R}
\]
for all solutions $A_a$ given by \cref{ch21:thm:enhanced-local-flow} whose flow data satisfy $\|(x_a,y_a)\|_{\mathrm{fl},a}\le R$ on $[0,T_R]$. All ordered compositions of forward and backward differences and all translated components are included. More generally, the same conclusion holds on any smaller interval that begins after a positive waiting time inside a time interval on which a restarted damped representative is used, provided that this representative lies in the smaller chart and a uniform bound in $C_a^1$ on the preceding interval is given. The constant then depends on that bound, on the waiting time, on the length of the interval, and on $m$.

Suppose that $b$ is a continuous periodic field and that such solutions, along meshes $a_k\to0$, satisfy $\|A_{a_k}(s)-S_{a_k}b\|_{C^1_{a_k}}\to0$ at a fixed time $s\in(0,T_R)$. Then $b$ is smooth, with bounds on its derivatives of every order depending only on the order and on $L,R,s,T_R$. The closure in $C^3$ of the set of all such limits is compact and consists of smooth connections, so \cref{ch21:thm:continuum-atlas} applies to it for every finite horizon. For each such limit $b$, the Wilson flow started from $\exp(aS_ab)$ has link error $O(a^2)$ on every time interval of a continuation as in \cref{ch21:thm:continuum-atlas}, including the restarts with the sampled fixed gauge transformations. The normalized traces of its holonomies around closed lattice paths of bounded length that approximate continuum loops, in the sense described before \cref{ch22:lem:fixed-time-compactness}, converge to the corresponding continuum traces.

On each later time interval of a continuation by restarts with fixed smooth gauge transformations, the first paragraph applies as soon as a uniform $C^1_a$ bound for the restarted representative is known, for example from \cref{ch22:lem:physical-volterra}. Then every fixed difference order is bounded at every fixed positive later time. The $C^1_a$ bound is a hypothesis of this statement; it is not deduced from the smoothing. The constants are deterministic and do not depend on the mesh below the stated thresholds. No bound is claimed as the waiting time tends to zero, and no bound on high norms at time zero follows from the compactness in $C^3$.
\end{theorem}

The proof of the first assertion is the standard parabolic bootstrap, carried out on the lattice equation. In a difference of order $m-1$ of the nonlinearity, the only difference of order $m$ of the solution appears linearly, with a bounded factor in front. The heat semigroup gains one difference at the integrable cost $(t-r)^{-1/2}$, and the resulting term can be absorbed on a short interval.

\begin{proof}
\emph{Step 1: the base case.} By \cref{ch21:thm:enhanced-local-flow}, on $[s/2,T_R]$ we have
\begin{equation}\label{ch22:eq:bootstrap-base}
 \|A_a(t)\|_\infty+\|D_aA_a(t)\|_\infty\le K_1(L,R,s,T_R).
\end{equation}
This proves the cases $m=0,1$. In the smaller chart the equation is
\begin{equation}\label{ch22:eq:bootstrap-equation}
 \partial_tA_a=\Delta_aA_a+\mathcal N_a(A_a,A_a)+a^{-3}R_3(aA_a).
\end{equation}

\emph{Step 2: the highest difference.} Let $m\ge2$, and suppose that all differences through order $m-1$ are bounded on a preceding interval, by $K_1,\ldots,K_{m-1}$. We show that
\begin{equation}\label{ch22:eq:highest-difference}
 \bigl\|D_a^{m-1}\bigl\{\mathcal N_a(A_a,A_a)+a^{-3}R_3(aA_a)\bigr\}\bigr\|_\infty\le B_m(K_1,\ldots,K_{m-1})+C_mK_1\|D_a^mA_a\|_\infty .
\end{equation}
Each summand of $\mathcal N_a$ contains exactly one physical difference. When we apply \eqref{ch22:eq:shifted-product} $m-1$ times, a factor of order $m$ occurs only when all these differences fall on the factor that already carries a difference; its companion is then a value of $A_a$, bounded by $K_1$. If at least one difference falls on the companion, both factors have orders at most $m-1$ and are bounded by the $K_j$. The number of terms and all translations depend only on $m$ and on the fixed stencil. In the analytic remainder, the term of degree $d$ in physical units has the factor $a^{d-3}$, $d\ge3$, and a difference of order $m-1$ of a product involves differences of $A_a$ of order at most $m-1$ only. To see that the series converges uniformly, we shrink the threshold so that $aK_1$ lies in a fixed smaller chart. A differentiated term of degree $d$ is bounded by a fixed polynomial in $d$ times its coefficient in the series times products of the finitely many $K_j$. The remaining undifferentiated factors keep a geometric factor from the smaller chart. The resulting series, even multiplied by the polynomial, is summable uniformly in $a$. This proves that the remainder contributes only to $B_m$, with no negative power of the mesh. These observations prove \eqref{ch22:eq:highest-difference} for every ordered choice of forward and backward differences and all translated components.

\emph{Step 3: absorption.} We start the mild equation at a time $u_0$ in the preceding interval, and define
\[
 Z_m(d)=\sup_{0<v\le d}\sqrt v\,\|D_a^mA_a(u_0+v)\|_\infty .
\]
At each fixed mesh this number is finite, since the arrays are finite dimensional. We commute $m-1$ differences onto the initial value and onto the source, and place one difference on the heat semigroup, whose bound is $C(v+a^2)^{-1/2}\le Cv^{-1/2}$. Multiplying the resulting mild estimate by $\sqrt v$ and using \eqref{ch22:eq:highest-difference}, we obtain
\begin{equation}\label{ch22:eq:window-absorption}
 Z_m(d)\le C_mK_{m-1}+C_mB_md+C_mK_1\sqrt d\,Z_m(d).
\end{equation}
For the last term we used $\int_0^v(v-r)^{-1/2}r^{-1/2}\,dr=\pi$, together with the additional factor $\sqrt v\le\sqrt d$; for the bounded source the corresponding factor is $2v\le2d$. We choose $d\le1$ such that $C_mK_1\sqrt d\le1/2$ and such that $[u_0,u_0+d]$ lies in the preceding interval. Then \eqref{ch22:eq:window-absorption} implies that $Z_m(d)\le2C_m(K_{m-1}+B_md)$, and hence a uniform bound on $D_a^mA_a$ at time $u_0+d$.

\emph{Step 4: the whole interval.} For a given finite $m\ge2$ we choose times $s/2=s_1<s_2<\cdots<s_m=s$. At stage $j\ge2$ we take $d_j>0$ less than $s_j-s_{j-1}$ and satisfying the absorption condition of Step 3 for order $j$. For any $t\in[s_j,T_R]$ we apply Step 3 with $u_0=t-d_j\ge s_{j-1}$ and evaluate at $v=d_j$. This gives one bound $K_j$ for all such $t$. Since there are finitely many orders, the restrictions $a\le a_{j,R,s}$ have a positive minimum, and the constants are finite. This proves the first assertion. On a restarted time interval, the same proof starts from the given chart and the given $C_a^1$ bound on the preceding interval instead of \eqref{ch22:eq:bootstrap-base}. Inspection of the choices shows the stated dependence of the constant.

\emph{Step 5: limits at a positive time.} Let $A_{a_k}(s)$ satisfy $\|A_{a_k}(s)-S_{a_k}b\|_{C^1_{a_k}}\to0$. The first assertion implies that the arrays $A_{a_k}(s)$ satisfy the hypotheses of \cref{ch22:lem:fixed-time-compactness}, with bounds $K_m=C_{m,L,R,s,T_R}$. By part (1) of that lemma, a subsequence converges, together with all its difference arrays, to a smooth field with these bounds. This field is $b$, since the arrays converge to $S_{a_k}b$. Hence every limit belongs to the set $\mathscr K$ of part (2) of that lemma, which is compact in $C^3$ and consists of smooth connections, and so does the $C^3$ closure of the limits.

\emph{Step 6: continuation and loops.} We apply \cref{ch21:thm:continuum-atlas} with $r=3$ to this compact set and a fixed horizon. Its open neighborhood contains every smooth connection sufficiently close to the compact set in $C^3$. Indeed, for each point of the compact set we choose a $C^3$ ball whose doubled radius lies in the neighborhood, take a finite subcover, and use the minimum of the finitely many radii. \Cref{ch22:thm:sampled-smooth-stability}(4), applied on the finitely many time intervals, yields link error $O(a^2)$ for the Wilson flow started from $\exp(aS_ab)$, including the restarts with the sampled gauge transformations. The Wilson flow and its damped representatives have the same traces of holonomies around closed paths. Since a closed lattice path of length at most $\ell$ has at most $\ell/a$ links, unitary telescoping turns the link error $O(a^2)$ into an error $O(\ell a)$ for the holonomy. By \cref{ch21:lem:local-matrix-gauge-and-loops}, the product of the exponentials $e^{ab_i}$ along the path differs from the smooth parallel transport along the same path by an error of the same order. Finally, \eqref{ch22:eq:smooth-path-area} bounds the difference between the smooth transport along the lattice path and along the continuum loop. This proves the assertion on loops.

\emph{Step 7: later restarts.} Suppose that lattice differences of $A$ of order up to $m$ are bounded and that $k$ is a fixed smooth periodic gauge transformation. Then
\[
 Y_i(x)=k(x)e^{aA_i(x)}k(x+ae_i)^{-1}=I+O(a),
\]
and every difference of fixed order of $Y-I$ keeps this factor $a$. To verify this, we split $Y-I$ into $k(x)(e^{aA_i(x)}-I)k(x+ae_i)^{-1}$ and $k(x)k(x+ae_i)^{-1}-I$. We handle the first part with the convergent exponential series and the exact product rule, and the second with $k(x+ae_i)-k(x)=\int_0^a\partial_ik(x+re_i)\,dr$. Both give $a$ times a polynomial in the given bounds and in smooth norms of $k$. In the analytic composition $a^{-1}\Log Y$, a term with $j\ge1$ differentiated factors carries $a^{j-1}$, and the value is $a^{-1}O(a)$. The bounds for the composition are therefore uniform in the mesh, and such a gauge transformation preserves the bounds on lower differences. On each restarted interval, a given uniform $C^1_a$ bound in the common gauge restarts the induction of Step 2, and waiting intervals before each given later time give every given finite order. At a restart time we use a preceding interval and the bound for the composition just proved to transfer the bounds on the differences. This proves the last assertion.
\end{proof}

The next lemma is the space-time version of \cref{ch22:lem:fixed-time-compactness}, together with the passage to the limit in the Wilson equation.

\begin{lemma}\label{ch22:lem:array-compactness}
Let $a_k\downarrow0$, and let $J\subset(0,\infty)$ be a compact interval. Let $B_{a_k}$ be time-dependent link fields on $J$ such that, for every $m$, all differences of order at most $m$ of $B_{a_k}$ and their time derivatives are bounded on $J$ uniformly in $k$. We interpolate each difference array separately by the cardinal interpolation of \cref{ch13:lem:cardinal-columns}. Then every subsequence has a further subsequence along which the interpolated spatial difference arrays converge, uniformly on $J\times\Torus$ at every fixed order, to the corresponding derivatives of one field $B$ that is smooth in space for each time; by a diagonal argument the same holds for countably many intervals simultaneously. If, in addition, each $B_{a_k}$ is a damped representative of the Wilson flow on $J$, that is, solves $\partial_tB=\Delta_aB+\mathcal N_a(B,B)+\mathscr C_a(B)$ in the smaller chart, then the limit $B$ solves the DeTurck equation $\partial_tB=\Delta B+\mathcal N_0(B,B)+\mathscr N_3(B)$ on $J$. The same holds for the mild form of the equation with a fixed lower integration endpoint in $J$.
\end{lemma}

The passage to the limit in the equation uses three properties of the Wilson equation. Its quadratic part is a fixed finite sum of translated brackets containing one difference (\cref{ch21:lem:wilson-local-algebra}). The remainder $\mathscr C_a$ has local Lipschitz bounds that are uniform on bounded sets (\eqref{ch22:eq:cubic-variation-bounds}). Finally, $\mathscr C_a$ is consistent, uniformly on bounded families of smooth fields (\cref{ch22:rem:full-smooth-coefficients}). The same proof applies to any equation with these three properties.

\begin{proof}
We obtain the spatial modulus of continuity of each interpolated difference array from the bound on the next difference, as in the proof of \cref{ch22:lem:fixed-time-compactness}(1). The bounds on the time derivatives give a uniform Lipschitz modulus in time. Using finite nets in space and time, successive subsequences of the bounded finite-dimensional values at their points, and a diagonal argument, we obtain uniform convergence on $J\times\Torus$, first for one array and then for the countable list of orders and positive intervals. As in the proof of \cref{ch22:lem:fixed-time-compactness}(1), summation by parts against smooth test functions, mollification, and the fundamental theorem of calculus identify the limits with the corresponding classical derivatives.

For the nonlinear terms, every summand of $\mathcal N_a$ involves finitely many translations and one difference, and these converge to the corresponding untranslated value and derivative. For the analytic remainder, the uniform bound on $B_a$ on $J$ implies that the analytic composition converges uniformly on the smaller chart. Its local Lipschitz constants are bounded by \eqref{ch22:eq:cubic-variation-bounds}, and its values on the sample of the smooth limit converge to $S_a\mathscr N_3(B)$ by \cref{ch22:rem:full-smooth-coefficients}. Subtracting the value at the sample, we obtain the convergence at $B_a$ itself. The same reasoning applies after any fixed difference for which bounds are given. The lattice Laplacian is a sum of second differences and converges to $\Delta B$. Integrating the differential equations in time, and using uniform convergence to pass every term through the integral, we obtain the limiting equation.

For the mild form, the heat semigroup applied to a sampled smooth family converges by the explicit bounds for general smooth inputs in \cref{ch13:lem:fixed-prefix-heat}. For a convergent array, we first replace it by the sample of its smooth limit; the replacement error is controlled by contraction. For a first difference of the output, we either commute it onto a convergent difference of the source, or use the integrable heat bound of \cref{ch22:lem:heat-calculus}. These arguments pass each term of the mild equation with a positive lower endpoint to the limit.
\end{proof}

\section{Continuation and stability for bounded flow data}\label{ch22:sec:bounded-data}

We now apply smoothing and compactness to bounded flow data. After a short positive time $u$, \cref{ch22:thm:positive-window-bootstrap} bounds all lattice differences of the solution, and \cref{ch22:lem:fixed-time-compactness} shows that the solutions at time $u$ are uniformly close to samples of a compact set $\mathscr K$ of smooth connections. This compact set depends only on the bound $R$ on the flow data, not on any convergence of the initial potentials. Part (4) of \cref{ch22:lem:physical-volterra} then provides finitely many continuations, chosen before the initial potential. Along them we compare every solution with a selected smooth DeTurck solution, and two solutions with each other.

\begin{lemma}\label{ch22:lem:bounded-input-continuation}
Fix $L,T_0,R>0$, $1/2<\alpha<2/3$, and $0<\tau\le T<\infty$. Let $T_R$ be the local existence time of \cref{ch21:thm:enhanced-local-flow} for flow data of norm at most $R$, replaced by $\min(T_R,T_0)$, and choose $0<u<\min(T_R,T_0,\tau)/4$. There are $a_*,K,C,\delta>0$ and finitely many continuations as in \cref{ch21:thm:continuum-atlas}, all chosen after these data, with the following properties. For every mesh $a=L/n\le a_*$ and every lattice initial potential whose flow data satisfy $\|(x_a,y_a)\|_{\mathrm{fl},a}\le R$ on $[0,T_0]$, the Wilson flow on $[u,T]$ has damped representatives, restarted at the times of one of these continuations with its sampled gauge transformations, whose $C_a^1$ norms are at most $K$. If two such initial potentials on the same lattice, compared without any gauge transformation, satisfy
\[
 d_a=\Xnorm{\alpha}{a}(x_a-x'_a)+\Ynorm{\alpha}{a}(y_a-y'_a)\le\delta,
\]
with both norms taken on $[0,T_0]$ and including all first differences and translated components, then the two flows can use the same continuation with the same sampled gauge transformations, and on each of its time intervals
\[
 \sup_t\|B_a(t)-B'_a(t)\|_{C_a^1}\le C\,d_a .
\]
Each representative is gauge equivalent to the Wilson flow $\Psi^{(n)}_t$. The constants and $a_*$ depend only on $L,T_0,R,\alpha,\tau,T,u$, and the chart. In particular they do not depend on higher derivatives of the initial potentials, nor on any finite approximation from which these potentials are constructed. Only the finitely many selected smooth DeTurck solutions need bounds on higher derivatives.
\end{lemma}

\begin{proof}
\emph{Step 1: bounds at time $u$.} By the individual bounds and the bound on differences in \cref{ch21:thm:enhanced-local-flow}, we have
\[
 \|A_a(u)-A'_a(u)\|_{C_a^1}\le L_ud_a,\qquad \sup_{u/2\le t\le2u}\|A_a(t)\|_{C_a^1}\le K_1,
\]
and the same individual bound holds for the second initial potential. \Cref{ch22:thm:positive-window-bootstrap}, applied with a preceding interval after a positive waiting time, yields for every fixed $m$ a bound $K_m$ on all differences of order $m$ at time $u$, for all sufficiently small meshes. The restriction on the mesh may depend on $m$; along every sequence $a_j\to0$ it is eventually satisfied at each fixed order.

\emph{Step 2: compactness.} Let $\mathscr K$ be the set of smooth connections $b$ with $\|\partial^\nu b\|_\infty\le K_{|\nu|}$ for all $\nu$. By \cref{ch22:lem:fixed-time-compactness}(2), $\mathscr K$ is compact in $C^3$ and contains $0$; by part (1) of that lemma, it contains every possible limit of the endpoints $A_a(u)$. Applying part (3) of that lemma to the set $\mathcal F_a$ of all endpoints $A_a(u)$ of initial potentials with flow data bounded by $R$, we obtain
\[
 \sup\inf_{b\in\mathscr K}\|A_a(u)-S_ab\|_{C_a^1}\longrightarrow0\qquad(a\to0),
\]
where the supremum is over all such initial potentials.

\emph{Step 3: choice of the continuations.} We apply part (4) of \cref{ch22:lem:physical-volterra} to $\mathscr K$ with horizon $T-u$. Its neighborhood radius $\eta_{\mathscr K}$, its restriction $a\le a_{\mathscr K}$, its uniform bound, and its finitely many continuations are fixed before we choose either initial potential. We decrease $a_*$ until every endpoint $A_a(u)$ lies within $\eta_{\mathscr K}/4$ of $S_ab_0$ for some $b_0\in\mathscr K$, and we choose $\delta\le\eta_{\mathscr K}/(4\max(1,L_u))$. If $d_a\le\delta$, then $A'_a(u)$ lies within $\eta_{\mathscr K}/4+L_u\delta\le\eta_{\mathscr K}/2$ of the same $S_ab_0$. Thus both endpoints lie in the neighborhood of one common element of $\mathscr K$.

\emph{Step 4: conclusion.} The paired part of \cref{ch22:lem:physical-volterra}(4) propagates the initial difference $L_ud_a$ at time $u$ through the finite continuation, using the same sampled gauge transformations for both flows. Its individual part bounds the representative of every initial potential, whether or not it is paired with another. All representatives are gauge equivalent to the Wilson flow by \cref{ch21:lem:wilson-local-algebra}. Since the two compared equations are exact lattice equations, their difference has no consistency residual. This proves the asserted bounds and their dependence.
\end{proof}

For matrices, we must also compare the gauge transformations used to define the representatives. On the early interval the damping gauge transformation solves $\partial_tk=\lambda_ak$ with an anti-Hermitian generator. Since such equations have unitary propagators, the difference of two solutions is bounded by the integral of the difference of the generators, without any exponential of the size of the generators. By the estimates of \cref{ch21:lem:local-matrix-gauge-and-loops}, the difference of the generators has an integrable singularity at time zero.

\begin{theorem}\label{ch22:thm:root-matrix-modulus}
Fix $L,T_0,R>0$, $1/2<\alpha<2/3$, $0<t_-\le t_+\le T<\infty$, and $\mathfrak l_1,\ldots,\mathfrak l_b>0$. For each mesh $a=L/N$, let $\ell_{1,a},\ldots,\ell_{b,a}$ be closed paths in $\Lambda_N$ with given basepoints and with physical lengths $aN_{\ell_{i,a}}\le\mathfrak l_i$, where $N_\ell$ is the number of links of $\ell$. Let $A_0,A'_0$ be lattice initial potentials on $\Lambda_N$ whose flow data $(x,y)$, $(x',y')$ satisfy $\|(x,y)\|_{\mathrm{fl},a},\|(x',y')\|_{\mathrm{fl},a}\le R$ on $[0,T_0]$, put $U=e^{aA_0}$ and $U'=e^{aA'_0}$, and let $d_a=\Xnorm{\alpha}{a}(x-x')+\Ynorm{\alpha}{a}(y-y')$, with both norms on $[0,T_0]$. Then
\[
 \sup_{t_-\le t\le t_+}\max_i\bigl\|\Hol_{\ell_{i,a}}\Psi_t^{(N)}U-\Hol_{\ell_{i,a}}\Psi_t^{(N)}U'\bigr\|_{\rm op}\le C\,d_a .
\]
The holonomies are compared as matrices: no gauge transformation is applied to either configuration, and no conjugation at the basepoints is optimized. The constant depends only on $L,T_0,R,\alpha,t_\pm,T$, the lengths $\mathfrak l_i$, the chart, and the finitely many smooth DeTurck solutions selected in the proof. It holds for every mesh $a=L/N$ with $N\ge4$, and it does not depend on the position or shape of the paths beyond their lengths, nor on higher derivatives of the initial potentials.

Let $h_R=\min(T_R,T_0)$, where $T_R$ is the local existence time of \cref{ch21:thm:enhanced-local-flow}. After decreasing the mesh bound $a_R$ of that theorem if necessary, the following holds for $a\le a_R$ and $0\le s\le h_R$. The damped representatives $A,A'$ and their damping gauge transformations $k,k'$ with initial value $I$ satisfy, at every vertex,
\[
 \|D_a(A-A')(s)\|_\infty\le C_Rd_a\bigl\{v_a(s)^{-(\alpha+1)/2}+v_a(s)^{-\alpha}+v_a(s)^{\kappa-1/2}\bigr\},
\]
\[
 \|k(s)-k'(s)\|_\infty\le C\int_0^s\|D_a(A-A')(v)\|_\infty\,dv\le C_Rd_a .
\]
For $a\le a_*$ and $d_a\le\delta$, where $a_*$ and $\delta$ are the constants of \cref{ch22:lem:bounded-input-continuation} with $\tau=t_-$, both flows can use the same continuation and the same sampled gauge transformations on the later intervals. The matrices are always expressed in the gauges of the initial configurations. For other pairs and meshes, the matrix bound follows from the diameter bound for unitary matrices or from the finite-dimensional Wilson flow, as in the proof.
\end{theorem}

\begin{proof}
\emph{Step 1: the early interval.} Fix $u<\min(T_R,T_0,t_-)/4$. Since the flow data are bounded by $R$ only on $[0,T_0]$, we apply \cref{ch21:thm:enhanced-local-flow} on $[0,h_R]$. Adding the bound on the difference of the remainders in \cref{ch21:thm:enhanced-local-flow} to the differences of the linear heat evolutions and of the quadratic Picard terms, we obtain exactly the three powers in the bound for $D_a(A-A')$. This bound is also stated in \cref{ch21:lem:local-matrix-gauge-and-loops}. By the formula for the generator in that lemma, the damping generator in physical units is the signed lattice divergence of the potential, which gives $\|\lambda_a-\lambda'_a\|_\infty\le C\|D_a(A-A')\|_\infty$. The damping gauge transformations solve $\dot k=\lambda_ak$ and $\dot k'=\lambda'_ak'$ with $k(0)=k'(0)=I$. Since the generators are anti-Hermitian, the propagators are unitary, and variation of constants gives, at every vertex,
\begin{equation}\label{ch22:eq:root-gauge-Duhamel}
 \|k(s)-k'(s)\|_\infty\le\int_0^s\|\lambda_a(v)-\lambda'_a(v)\|_\infty\,dv .
\end{equation}
Indeed, $\partial_s(k^{-1}k')=k^{-1}(\lambda'_a-\lambda_a)k'$, and $\|k'-k\|=\|k^{-1}k'-I\|$. All three powers in the bound for $D_a(A-A')$ are integrable uniformly in the mesh, since $(\alpha+1)/2<1$, $\alpha<1$, and $1/2-\kappa<1$; for $0<p<1$ we have $\int_0^{h_R}(v+a^2)^{-p}\,dv\le h_R^{1-p}/(1-p)$. This proves the estimate for the gauge transformations on the early interval $[0,h_R]$. The representatives remain in the chart, since \cref{ch21:thm:enhanced-local-flow}, applied on $[0,h_R]$, bounds the contribution of the remainder to the link angles by $C_Ra(h_R+a^2)^\kappa$.

\emph{Step 2: later intervals and the composed gauge transformations.} We apply \cref{ch22:lem:bounded-input-continuation} at time $u$. If $d_a\le\delta$, the paired estimate implies that $\sup\|B_a-B'_a\|_{C_a^1}\le Cd_a$ on every later time interval. Let $g,g'$ be the composed gauge transformations, from the initial configurations to the current damped representatives. At time $u$ their difference is $O(d_a)$ by Step 1. On a time interval $I_i$ of the continuation, $g=k_ig_i$, where $g_i$ is the value at the start of $I_i$ and $k_i$ solves the damping equation with initial value $I$. The generators of $k_i$ and $k'_i$ differ by at most a constant times the $C_a^1$ difference of the representatives. The inhomogeneous version of \eqref{ch22:eq:root-gauge-Duhamel} therefore carries the incoming difference $\|g_i-g'_i\|$ with coefficient one and adds at most $C|I_i|d_a$. At a restart both composed gauge transformations are multiplied on the left by the same fixed unitary gauge transformation, which does not change the norm of their difference. By induction over the finitely many intervals, we obtain $\sup\|g-g'\|_\infty\le Cd_a$ through time $T$, including the possibly different damping gauge transformations of the two flows.

\emph{Step 3: the matrices.} On a common time interval, the exponential $e^{aB_{a,e}}$ of each link $e$ changes by at most $Ca\|B_a-B'_a\|_\infty$, and unitary telescoping along a path with at most $\mathfrak l_i/a$ links gives
\[
 \|H_i(B_a)-H_i(B'_a)\|_{\rm op}\le C\mathfrak l_i\|B_a-B'_a\|_\infty,
\]
where $H_i(B_a)$ is the holonomy of $e^{aB_a}$ around $\ell_{i,a}$. The holonomy of the Wilson flow is $g(x_0)^{-1}H_i(B_a)g(x_0)$, where $x_0$ is the basepoint, and undoing the composed gauge transformation at $x_0$ adds at most $2\|g(x_0)-g'(x_0)\|_{\rm op}$. This proves the estimate for $d_a\le\delta$, in the gauge of the initial configurations. For $d_a>\delta$, the distance between the two matrices is at most two, and it suffices to take $C\ge2/\delta$.

\emph{Step 4: coarse meshes.} Only finitely many lattice sides have $a>a_*$. On each of them the Wilson vector field is smooth on the compact manifold $\SU^{\Links N}$, and its solution map over a finite time is Lipschitz. To see this, we subtract the two integral equations, apply the integral form of Gronwall's inequality, and concatenate up to time $4T/a^2$. At $t=0$ the first weighted norm implies that $\|A_0-A'_0\|_\infty\le a^{-\alpha}d_a$. Then the initial links differ by at most $Ca^{1-\alpha}d_a$. Telescoping after the finite-dimensional flow, with $N_{\ell_{i,a}}\le\mathfrak l_i/a$, gives a finite constant on each such side, and we take the maximum over these finitely many sides. This proves the estimate for all meshes. The assertions about the early damped representatives concern the interval $[0,h_R]$ and the mesh threshold of \cref{ch21:thm:enhanced-local-flow}, as stated, and the common continuation is used only when $a\le a_*$ and $d_a\le\delta$.
\end{proof}

\begin{corollary}\label{ch22:cor:bounded-input-trace-stability}
Fix $L,T_0,R>0$, $1/2<\alpha<2/3$, $0<\tau\le T<\infty$, lengths $\mathfrak l_1,\ldots,\mathfrak l_b>0$, and characters $\chi_1,\ldots,\chi_b$ of finite-dimensional representations of $\SU$. Let $T_R$ be the local existence time of \cref{ch21:thm:enhanced-local-flow}, replaced by $\min(T_R,T_0)$, and choose
\[
 0<u<\tfrac14\min\{T_R,T_0,\tau\}.
\]
There are $a_*>0$ and $C<\infty$, chosen after these data, such that the following holds for every mesh $a=L/n\le a_*$. Let $(x_a,y_a)$ and $(x'_a,y'_a)$ be the flow data of two lattice initial potentials $A_a(0),A'_a(0)$ on the same lattice, with $\|(x_a,y_a)\|_{\mathrm{fl},a},\|(x'_a,y'_a)\|_{\mathrm{fl},a}\le R$ on $[0,T_0]$. Write
\[
 d_a=\Xnorm{\alpha}{a}(x_a-x'_a)+\Ynorm{\alpha}{a}(y_a-y'_a),
\]
with both norms on $[0,T_0]$ and including all first differences, and put $U_a=e^{aA_a(0)}$, $U'_a=e^{aA'_a(0)}$. Then for every choice of closed lattice paths $\ell_{r,a}$ with $aN_{\ell_{r,a}}\le\mathfrak l_r$ and every choice of times $t_r\in[\tau,T]$,
\begin{equation}\label{ch22:eq:bounded-enhancement-trace-stability}
 \Bigl(\sum_{r=1}^b\bigl|\chi_r\bigl(\Hol_{\ell_{r,a}}\Psi_{t_r}^{(n)}U_a\bigr)-\chi_r\bigl(\Hol_{\ell_{r,a}}\Psi_{t_r}^{(n)}U'_a\bigr)\bigr|^2\Bigr)^{1/2}\le C\,d_a .
\end{equation}
The threshold and the constant depend only on the displayed data, the chart, and the finitely many smooth DeTurck solutions selected in the proof. They do not depend on the position or shape of the paths beyond their lengths, nor on higher derivatives of the initial potentials or on any finite approximation from which they are constructed. No convergence of the flow data as the mesh varies is assumed, and there is no additive error in the mesh. For normalized fundamental traces, take $\chi_r(V)=(1/2)\tr V$.
\end{corollary}

\begin{proof}
We apply \cref{ch22:thm:root-matrix-modulus} with the given lengths and with $t_-=\tau$, $t_+=T$. Every character $\chi$ of a finite-dimensional representation of $\SU$ is a polynomial $p_\chi$ in $(1/2)\tr V$. Indeed, on the diagonal matrices $\mathrm{diag}(e^{i\theta},e^{-i\theta})$ the character is $\sum_km_ke^{ik\theta}$ with integer weights $k$ and multiplicities $m_k=m_{-k}$, which is a combination of the functions $\cos(k\theta)$. The recurrence for $\cos(k\theta)$ expresses these as polynomials in $\cos\theta=(1/2)\tr V$. Then $\sup_{[-1,1]}|p'_\chi|$ bounds the Lipschitz constant of $\chi$ as a function of the normalized trace, and the normalized trace is Lipschitz in the matrix norm. Summing the finitely many bounds in Euclidean norm, we obtain \eqref{ch22:eq:bounded-enhancement-trace-stability}.
\end{proof}

\section{Parameter derivatives in a fixed initial gauge}\label{ch22:sec:parameters}

In the weak-coupling analysis of \cref{ch30:chapter,ch31:chapter,ch32:chapter}, the initial potential depends on finitely many real parameters, and we need two parameter derivatives of the flowed holonomy matrices, uniformly in the mesh. We first treat a single time interval on which the representative is bounded in $C^1_a$, and then the singular initial interval and the continuation.

\begin{lemma}\label{ch22:lem:patch-variations}
Assume the hypothesis of \cref{ch22:lem:physical-volterra}(1) for every value of a finite-dimensional real parameter, and suppose that the initial field depends twice continuously differentiably on the parameter. For unit directions $v,w$ write $V_v=\partial_vB_a$ and $W_{vw}=\partial_v\partial_wB_a$. If the initial $C_a^1$ norms of $V_v$ and $W_{vw}$ are bounded by $b_1$ and $b_2$, then
\begin{equation}\label{ch22:eq:patch-C2-bounds}
 \sup_{t\le h}\|V_v(t)\|_{C_a^1}\le C_{L,h,K}\,b_1,\qquad
 \sup_{t\le h}\|W_{vw}(t)\|_{C_a^1}\le C_{L,h,K}(b_2+b_1^2).
\end{equation}
These estimates persist through finitely many restarts with fixed sampled smooth gauge transformations. After positive waiting times they also give bounds on every given fixed order of spatial differences of $B_a$, $V_v$, and $W_{vw}$. The corresponding assertions hold for smooth continuum solutions on the time intervals of a continuation as in \cref{ch21:thm:continuum-atlas}.
\end{lemma}

\begin{proof}
\emph{Step 1: differentiability.} At each fixed mesh, the initial fields and the finite-dimensional analytic vector field have two continuous derivatives. Difference quotients in the integral equation converge to the solutions of the differentiated linear integral equations. Indeed, Taylor's integral formula for the vector field leaves a remainder that tends to zero uniformly on compact sets of parameters and times, and the linear Volterra inverse of \cref{ch22:lem:physical-volterra}(1) bounds the effect of this remainder. Applying this first to the fields and then to their first derivatives, we obtain the differentiability. The uniform bounds below do not depend on the fixed mesh.

\emph{Step 2: the equations.} The derivatives satisfy
\begin{equation}\label{ch22:eq:patch-variation-equations}
 \begin{split}
 \partial_tV_v&=\Delta_aV_v+\mathscr B_a(B_a)V_v,\\
 \partial_tW_{vw}&=\Delta_aW_{vw}+\mathscr B_a(B_a)W_{vw}+f_{vw},\\
 f_{vw}&=\mathcal N_a(V_v,V_w)+\mathcal N_a(V_w,V_v)+D^2\mathscr C_a(B_a)[V_v,V_w].
 \end{split}
\end{equation}
The Volterra estimate \eqref{ch22:eq:physical-volterra-bound} implies the first bound in \eqref{ch22:eq:patch-C2-bounds}. By the bound on $\mathcal N_a$ and \eqref{ch22:eq:cubic-variation-bounds}, we have $\|f_{vw}\|_\infty\le C_K\|V_v\|_{C_a^1}\|V_w\|_{C_a^1}$, and applying the Volterra estimate to the inhomogeneous second equation gives the second bound. Note that the second variation satisfies an inhomogeneous equation, and the forcing $f_{vw}$ must be kept.

\emph{Step 3: restarts.} For a fixed smooth gauge transformation $k$, the map $\mathscr G_{a,k}(B)_i(x)=a^{-1}\Log(k(x)e^{aB_i(x)}k(x+ae_i)^{-1})$ satisfies, on a bounded set of the norm $C_a^1$,
\begin{equation}\label{ch22:eq:handoff-C2}
 \|D^j\mathscr G_{a,k}(B)[Z_1,\ldots,Z_j]\|_{C_a^1}\le C_{k,K}\prod_{i=1}^j\|Z_i\|_{C_a^1},\qquad j=1,2,
\end{equation}
where $D$ differentiates in the field. The case $j=1$ is the Lipschitz bound of \cref{ch21:lem:local-matrix-gauge-and-loops}; we check the case $j=2$ directly. For $Y=k(x)e^{aB_i(x)}k(x+ae_i)^{-1}$ we have $Y-I=O_K(a)$, and the $j$th field derivative of $Y$ has a factor $a^j$ for $j=1,2$. By the exact product rule, the given $C_a^1$ norms, and the bounded smooth differences of $k$, a further spatial difference keeps these factors. Since the derivatives of $\Log$ are bounded near $I$, a differentiated term in $a^{-1}\Log Y$ keeps at least one factor $a$ to compensate the factor $a^{-1}$, also after one spatial difference. Terms with more differentiated factors carry further nonnegative powers of $a$. This proves \eqref{ch22:eq:handoff-C2}, using only fixed smooth norms of $k$ and a margin of the chart. Counting factors in the same way, with three field arguments, we bound $D^3\mathscr G_{a,k}$ on this set: it has the factor $a^3$ before the division by $a$, and products of derivatives of the logarithm have at least the same total number of field arguments; one spatial difference again keeps these factors. Hence the first two field derivatives in \eqref{ch22:eq:handoff-C2} are locally Lipschitz on this set, with uniform constants, which we use below to subtract second derivatives at restarts. The chain rule at a restart gives
\[
 V_v^+=D\mathscr G_{a,k}(B)V_v,\qquad
 W_{vw}^+=D\mathscr G_{a,k}(B)W_{vw}+D^2\mathscr G_{a,k}(B)[V_v,V_w].
\]
These bounds and \eqref{ch22:eq:patch-C2-bounds} can be composed finitely many times. Since the gauge transformations $k$ are fixed, no parameter dependence of a gauge choice is differentiated in these formulas.

\emph{Step 4: higher differences.} We apply \cref{ch22:thm:positive-window-bootstrap} to $B_a$, whose $C_a^1$ bound is given. After $m-1$ differences of the first equation in \eqref{ch22:eq:patch-variation-equations}, computed with the product rules \eqref{ch22:eq:shifted-product}, the only unknown term of highest order is bounded by $C_K\|D_a^mV_v\|_\infty$. The term containing $D_a^mB_a$ has the companion $V_v$, whose value is already bounded, and it belongs to the known forcing. Every other term contains only lower differences of $V_v$ and bounded differences of $B_a$. The field derivative of the remainder involves no difference of order larger than $m-1$ and no negative power of the mesh. This estimate has the form of \eqref{ch22:eq:highest-difference}, with a known bounded forcing. As in \eqref{ch22:eq:window-absorption}, the weighted quantity $\sup_v\sqrt v\|D^m_aV_v(u_0+v)\|_\infty$ and the integral $\int_0^v(v-r)^{-1/2}r^{-1/2}\,dr=\pi$ then bound $D_a^mV_v$ after a positive waiting time. In the second equation the unknown term of highest order is bounded by $C_K\|D_a^mW_{vw}\|_\infty$. Its additional forcing involves differences of $V_v$ and $V_w$ of order at most $m$, which are already bounded by the argument for the first derivatives, and the same absorption gives order $m$ for $W_{vw}$. Finitely many successive waiting intervals give any given finite list of orders, and the argument for restarts extends to these orders by the exact product rule.

\emph{Step 5: continuum solutions.} For smooth continuum solutions on the time intervals of a continuation, the same proof applies, with the ordinary product rule and the continuum heat estimates in Step~1 of the proof of \cref{ch21:thm:continuum-atlas}, on a fixed physical horizon subdivided if necessary. Starting from a smooth finite-dimensional family of initial data, we take difference quotients of the continuum mild equation. The same Volterra inverse and Taylor's integral remainder give their convergence, first at order one and then at order two. If bounds through a fixed order are needed up to the initial time, they hold for the smooth family at the initial time. We then apply the product rule one order below the highest desired derivative and the same Volterra estimate; the highest term is linear, with a bounded undifferentiated companion. Induction gives the required mixed bounds in space and in the parameters, down to the initial time of each such smooth solution.
\end{proof}

\begin{theorem}\label{ch22:thm:real-flow-variations}
Fix $L>0$, $1/2<\alpha<2/3$, $T_0>0$, a finite horizon $T>0$, and $t_*\in(0,T]$, and consider the holonomies around the three coordinate cycles of $\Torus$, based at a fixed vertex $x_0$, at times in $[t_*,T]$. Let $U_0\Subset U_1\subset\R^d$ be bounded parameter domains, covered by finitely many smooth input charts with fixed positive margins; changes between these charts act on the initial potentials by gauge transformations equal to the identity at the basepoint. For each mesh $a=L/n$, let $u\mapsto\mathcal E_a(u)=(x_a(u),y_a(u))$ be the flow data of a lattice initial potential $A_{0,a}(u)$, twice continuously differentiable on $U_1$, with
\[
 \sup_{a,u\in U_1}\sum_{r=0}^2\|D_u^r\mathcal E_a(u)\|_{\mathrm{fl},a}\le R_2<\infty,
\]
where the norms are taken on $[0,T_0]$ and contain both components and all their first physical differences, and the parameter derivatives are measured in a fixed Euclidean operator norm. For every $u$, start the damping gauge transformation at $I$, in the gauge of the initial configuration $e^{aA_{0,a}(u)}$. Let $T_{R_2}$ be the local existence time of \cref{ch21:thm:enhanced-local-flow} for the bound $R_2$, replaced by $\min(T_{R_2},T_0)$.
\begin{enumerate}
\item There is $a_*>0$, chosen after the displayed data and below the restrictions on the mesh in \cref{ch21:thm:enhanced-local-flow}, such that the following holds for every mesh $a\le a_*$. On the early interval $[0,T_{R_2}]$, the remainder $r_a(u)$ and the damped representative $A_a(u,t)$ satisfy, for $r=1,2$,
\[
 \sup_{a\le a_*,\,u\in U_0}\|D_u^rr_a(u)\|_{\mathsf R_a}\le C_{R_2},
\]
\[
 \|D_u^rD_aA_a(u,t)\|_\infty\le C_{R_2}\bigl\{(t+a^2)^{-(\alpha+1)/2}+(t+a^2)^{-\alpha}+(t+a^2)^{\kappa-1/2}\bigr\}.
\]
All three powers of $t+a^2$ are integrable at zero, uniformly in the mesh. The first and second parameter derivatives of the damping gauge transformation are bounded uniformly at every vertex on this interval. The representatives remain in the chart, by the bound
\[
 a\sup_{t\le T_{R_2}}\|A_a(t)\|_\infty\le C_{R_2}\bigl\{a^{1-\alpha}+a^{2-2\alpha}+a(T_{R_2}+a^2)^\kappa\bigr\}\longrightarrow0 .
\]
\item At a positive restart time, the solutions are smoothed by \cref{ch22:thm:positive-window-bootstrap}, and the continuations of \cref{ch21:thm:continuum-atlas} are used on a neighborhood of the compact closure of their possible limits; on each restart, the same fixed sampled gauge transformation is applied to all parameters in a neighborhood. The first and second parameter derivatives of the resulting based holonomy matrices of the three coordinate cycles on $[t_*,T]$, expressed in the gauge of the initial configuration, are bounded by a constant $C_{R_2,U_0,U_1,t_*,T}$ uniformly in the mesh. These matrices therefore have a uniform $C^{1,1}$ bound on smaller convex parameter charts. The conjugation at the basepoint by all damping and restart gauge transformations is included; this is a statement about matrices, not only about their traces.
\item Let $f(u)$, $u\in U_1$, be a fixed compact family in a common fixed finite-dimensional span of smooth cardinal interpolants on fixed input meshes, with coefficients twice continuously differentiable in $u$, and let $A_{0,a}(u)=S_af(u)$. Then the matrices of (2) converge, uniformly in $u\in U_0$ and $t\in[t_*,T]$, to the holonomy matrices, based at $x_0$, of the solution of $\partial_tA_i=\sum_jD_jF_{ji}$ with initial value $f(u)$; the proof shows that their first two parameter derivatives converge as well. On corresponding intervals of the lattice and continuum continuations, the damping generators converge uniformly away from the initial time and in $L^1$ down to the left endpoint. The composed damping and restart gauge transformations, with initial value $I$, converge at the basepoint. The same conclusions hold when the coefficients in this same fixed span depend on $a$ and converge, together with their first two parameter derivatives, uniformly on compact subsets of $U_1$. No rate that is uniform over growing families is asserted.
\end{enumerate}
The constants in (1) and (2) depend only on $d$, $U_0$, $U_1$, and the margins of the input charts, on $R_2$, $L$, $\alpha$, $T_0$, $t_*$, $T$, and on the chart and the margins of the continuations. The bounds for the based holonomy matrices in (2) hold for every mesh $a=L/n$, $n\ge4$. The assertions about logarithmic representatives and their damping gauge transformations hold for $a\le a_*$; finitely many additional meshes can be included when the corresponding representatives remain in the fixed smaller chart. The constants in (3) may also depend on the fixed family. The derivatives are real derivatives of the Wilson flow; neither a complex continuation of the flow nor a derivative of a Borel selection is involved.
\end{theorem}

We outline the proof. On the early interval, where the flow data are singular, we differentiate the fixed-point equation for the remainder $r=A-x-y$ of \cref{ch21:thm:enhanced-local-flow} twice in the parameters. The second derivative of the quadratic term contains products of two differentiated linear heat evolutions, whose singularity $v_a^{-\alpha-1/2}$ is not integrable. These products cancel against the corresponding products in the definition of $r$, and the remaining terms have the integrable singularity $v_a^{-3\alpha/2}$. We control the parameter derivatives of the damping gauge transformation by unitary variation of constants. After a positive time, the solutions are smooth uniformly in the mesh, and we continue them by comparison with finitely many selected smooth DeTurck solutions, as in \cref{ch22:lem:bounded-input-continuation}. Along this continuation, \cref{ch22:lem:patch-variations} controls the parameter derivatives. Finally we return to the gauge of the initial configuration by conjugating with the composed gauge transformation at the basepoint, and differentiate this conjugation as well. For a fixed smooth family, the consistency results of \cref{ch22:sec:fixed-interpolants,ch22:sec:smooth-data}, differentiated twice in the parameters, identify the limit.

\begin{proof}
\emph{Step 0: setup.} We work first in one of the finitely many input charts. Since changes between these charts are gauge transformations equal to the identity at the basepoint, they do not change the gauge in which the matrices are expressed. We choose an intermediate parameter domain $V$ with $\overline U_0\subset V\Subset U_1$. We take all difference quotients inside $U_1$ and first establish all bounds on $V$; the minimal parameter margin and the constants of the charts and of the conversion of Euclidean norms enter the final constant. In formulas involving directions, $v,w$ have Euclidean norm at most one. Set
\[
 h_0=T_{R_2},\qquad p=\tfrac32\alpha<1 ,
\]
and recall $\beta=\alpha-1/2$, $\kappa=1-3\alpha/2=1-p$, and $v_a(t)=t+a^2$. Using the contraction proof of \cref{ch21:thm:enhanced-local-flow}, we may decrease the local existence time while restricting the horizon of the flow data. All weighted norms and all the gains of the contraction then only decrease, and none of the bounds on the early remainder becomes larger. We choose $h_0$ small enough for the contractions below, and take $a^2\le h_0$ and $a\le1$. All heat integrals in the early argument have physical horizon $h_0$.

\emph{Step 1: the differentiated equation on the early interval.} We write $x=x_a(u)$, $y=y_a(u)$, and $A=x+y+r$, and let
\[
 (\mathcal T_af)(t)=\int_0^tP_{t-s}^af(s)\,ds,
 \qquad
 F_a((x,y),r)=\mathcal T_a\bigl\{\mathcal N_a(A,A)-\mathcal N_a(x,x)+\mathscr C_a(A)\bigr\}.
\]
The remainder satisfies the fixed-point equation $r=F_a((x,y),r)$ exactly, with no term of the vector field truncated. By \cref{ch21:thm:enhanced-local-flow}, $r$ lies in a ball of fixed radius $D=D(R_2)$ in the norm $\mathsf R_a$. Using the estimates of the local contraction on a slightly larger fixed ball, we obtain
\begin{equation}\label{ch22:eq:early-A-profiles}
 \|A(t)\|_\infty\le C_{R_2,D}v_a(t)^{-\alpha/2},\qquad
 \|D_aA(t)\|_\infty\le C_{R_2,D}v_a(t)^{-(\alpha+1)/2}.
\end{equation}
Indeed, the exponents $\beta,\alpha$ of $y$ are smaller than the corresponding exponents $\alpha/2,(\alpha+1)/2$ of $x$, the remainder has exponents $\kappa,\kappa-1/2$, and $v_a\le2$. The derivative in the remainder variable is
\[
 \mathsf L_a\rho=D_rF_a((x,y),r)\rho=\mathcal T_a\{\mathscr B_a(A)\rho\}.
\]
If $\|\rho\|_{\mathsf R_a}\le1$, its source is bounded by
\[
 C_{R_2,D}\bigl\{v_a^{\kappa-(\alpha+1)/2}+v_a^{\kappa-\alpha}\bigr\};
\]
the first term comes from the two ordered quadratic products and the second from $D\mathscr C_a(A)\rho$. Both exponents exceed $-1$. Bounding the value of the convolution and one difference of the heat semigroup, and then applying \eqref{ch22:eq:beta-bound}, we obtain
\begin{equation}\label{ch22:eq:variation-inverse}
 \|\mathsf L_a\|_{\mathsf R_a\to\mathsf R_a}\le C_{R_2,D}\bigl\{(h_0+a^2)^{(1-\alpha)/2}+(h_0+a^2)^{1-\alpha}\bigr\}\le\tfrac12,
 \qquad
 \|(I-\mathsf L_a)^{-1}\|\le2 .
\end{equation}
We choose $h_0$, and then the restriction $a\le a_*$ on the mesh, so that this holds on the slightly larger ball. The inverse is given by the norm-convergent Neumann series, and it acts on the whole Volterra integral.

For a direction $(\xi,\eta)$ in the flow data, the derivative of the source with $r$ fixed is
\begin{equation}\label{ch22:eq:variation-input-source}
 \begin{split}
 J_a(\xi,\eta)={}&\mathcal N_a(x,\eta)+\mathcal N_a(\eta,x)\\
 &+\mathcal N_a(y+r,\xi+\eta)+\mathcal N_a(\xi+\eta,y+r)+D\mathscr C_a(A)(\xi+\eta);
 \end{split}
\end{equation}
the products $\mathcal N_a(x,\xi)$ and $\mathcal N_a(\xi,x)$ cancel against the derivative of $\mathcal N_a(x,x)$. If $b=\|\xi\|_{\mathsf X_\alpha^a}+\|\eta\|_{\mathsf Y_\alpha^a}$, then
\begin{equation}\label{ch22:eq:variation-source-integrable}
 \|J_a(\xi,\eta)(t)\|_\infty\le C_{R_2,D}\,b\,v_a(t)^{-p},\qquad
 \|\mathcal T_aJ_a(\xi,\eta)\|_{\mathsf R_a}\le C_{R_2,D}\,b .
\end{equation}
To verify the time exponents, recall that $\|\mathcal N_a(u,v)\|_\infty\le C\|u\|_\infty\|D_av\|_\infty$. The products of one factor $x$ or $\xi$ with one factor $y$ or $\eta$ have worst exponents $-\alpha/2-\alpha=-p$ and $-\beta-(\alpha+1)/2=-p$. Two factors of the type $y,\eta$ give the exponent $1/2-2\alpha$. A remainder factor against a factor of type $x,\xi$ gives the same exponent $1/2-2\alpha$, and against a factor of type $y,\eta$ the exponent $\kappa-\alpha$. All of these are at least $-p$ for $\alpha<2/3$. Finally, \eqref{ch22:eq:cubic-variation-bounds} bounds the last term by $C\|A\|_\infty^2\|\xi+\eta\|_\infty$, again with exponent $-p$. Since $\kappa=1-p$, the convolutions have exactly the powers $v_a^{\kappa}$ and $v_a^{\kappa-1/2}$ of the norm $\mathsf R_a$.

For fixed $a$, the initial value $A_0(u)=x_a(u,0)$ is twice continuously differentiable in $u$. The differential equation in the chart, or difference quotients of its contracting integral equation, allow us to differentiate $r=F_a((x,y),r)$ twice. To justify the second route, we subtract two fixed-point identities and integrate the derivative in the field along the segment joining them. The difference of the remainders is then obtained by applying an inverse of norm at most two to the difference in the flow data. By Taylor's integral remainder and \eqref{ch22:eq:variation-source-integrable}, the first difference quotient converges. Repeating this with the first differentiated equation, and using the second field derivatives of the analytic vector field, we obtain the convergence of the second difference quotient. This justifies the differentiation before we derive the uniform bounds below.

We write $\xi_v=\partial_vx$, $\eta_v=\partial_vy$, $\rho_v=\partial_vr$, and $Z_v=\partial_vA$. The first derivative satisfies
\begin{equation}\label{ch22:eq:first-enhanced-variation}
 (I-\mathsf L_a)\rho_v=\mathcal T_aJ_a(\xi_v,\eta_v),\qquad Z_v=\xi_v+\eta_v+\rho_v .
\end{equation}
By hypothesis, $b\le R_2$ here, and \eqref{ch22:eq:variation-inverse} and \eqref{ch22:eq:variation-source-integrable} imply that $\|\rho_v\|_{\mathsf R_a}\le C_{R_2}$. The second derivative satisfies, with all inhomogeneous terms,
\begin{equation}\label{ch22:eq:second-enhanced-variation}
 \begin{split}
 (I-\mathsf L_a)\rho_{vw}&=\mathcal T_a\{J_a(\xi_{vw},\eta_{vw})+K_{vw}\},\\
 K_{vw}&=\mathcal N_a(Z_v,Z_w)+\mathcal N_a(Z_w,Z_v)-\mathcal N_a(\xi_v,\xi_w)-\mathcal N_a(\xi_w,\xi_v)\\
 &\hspace{12mm}+D^2\mathscr C_a(A)[Z_v,Z_w].
 \end{split}
\end{equation}
The two subtracted products of differentiated linear heat evolutions must be kept: bounding the two unsubtracted products separately would produce the exponent $-\alpha-1/2$, which is not integrable for $\alpha>1/2$. We write $Z_v=\xi_v+\delta_v$ with $\delta_v=\eta_v+\rho_v$. Each ordered quadratic difference in $K_{vw}$ then contains at least one factor $\delta$; for instance,
\[
 \mathcal N_a(Z_v,Z_w)-\mathcal N_a(\xi_v,\xi_w)=\mathcal N_a(\xi_v,\delta_w)+\mathcal N_a(\delta_v,\xi_w)+\mathcal N_a(\delta_v,\delta_w).
\]
The part $\eta$ of $\delta$ has the exponents of the quadratic Picard term, and the part $\rho$ has the exponents of the remainder, which were bounded above. By the exponent calculation for \eqref{ch22:eq:variation-source-integrable}, the sum of these terms is bounded by $C_{R_2}v_a^{-p}$. For the last term we use $\|D^2\mathscr C_a(A)[Z_v,Z_w]\|_\infty\le C\|A\|_\infty\|Z_v\|_\infty\|Z_w\|_\infty$; each factor has the value bound $Cv_a^{-\alpha/2}$, which again gives the exponent $-p$. In total, the second forcing has, before inversion, $\mathsf R_a$ norm at most $C_{R_2}$, and by \eqref{ch22:eq:variation-inverse} we have $\|\rho_{vw}\|_{\mathsf R_a}\le C_{R_2}$. These directional estimates give the asserted bounds on both parameter derivatives in Euclidean operator norm, with all directions and all first physical differences included.

Adding the differentiated flow data to these two estimates for the remainder, we find, for $r=1,2$,
\begin{equation}\label{ch22:eq:integrable-variation-profile}
 \|D_u^rD_aA(u,t)\|_\infty\le C_{R_2}\bigl\{v_a(t)^{-(\alpha+1)/2}+v_a(t)^{-\alpha}+v_a(t)^{\kappa-1/2}\bigr\}.
\end{equation}
The same bound, with a possibly larger $C_{R_2}$, holds for $r=0$. All three negative exponents are smaller than one in absolute value. In particular, the integrals of the right side over $[0,\epsilon]$ are at most
\begin{equation}\label{ch22:eq:early-generator-modulus}
 C_{R_2}\,\omega(\epsilon),\qquad \omega(\epsilon)=\epsilon^{(1-\alpha)/2}+\epsilon^{1-\alpha}+\epsilon^{\kappa+1/2},
\end{equation}
uniformly in $a$, for $0<\epsilon\le h_0$. Finally, the representatives remain in the chart because
\[
 a\sup_{t\le h_0}\|A(t)\|_\infty\le C_{R_2}\bigl\{a^{1-\alpha}+a^{2-2\alpha}+a(h_0+a^2)^\kappa\bigr\}<r_* ;
\]
In the last term we used $\sup_{0\le t\le h_0}\|r(t)\|_\infty\le C_{R_2}(h_0+a^2)^\kappa$, because the upper bound $C_{R_2}(t+a^2)^\kappa$ is increasing in $t$. The differentiated mild solution is therefore, for every parameter, the damped representative of the Wilson flow.

\emph{Step 2: the damping gauge transformation on the early interval.} The generator in physical units is linear in the potential:
\begin{equation}\label{ch22:eq:linear-divergence-generator}
 \lambda_a=a^{-2}\phi(aA)=-\sum_iD_{a,i}^-A_i,\qquad \partial_tk_a=\lambda_ak_a,\qquad k_a(0)=I .
\end{equation}
It is anti-Hermitian. Its parameter derivatives of order zero, one, and two are bounded in $L^1([0,h_0];\ell^\infty)$ by \eqref{ch22:eq:integrable-variation-profile}, and their integrals over $[0,\epsilon]$ are bounded by \eqref{ch22:eq:early-generator-modulus}. At any vertex write $l_v=\partial_vk_a$ and $m_{vw}=\partial_v\partial_wk_a$. Direct differentiation gives
\begin{equation}\label{ch22:eq:gauge-two-variations}
 \begin{aligned}
 \partial_tl_v&=\lambda_al_v+(\partial_v\lambda_a)k_a,\qquad l_v(0)=0,\\
 \partial_tm_{vw}&=\lambda_am_{vw}+(\partial_v\lambda_a)l_w+(\partial_w\lambda_a)l_v+(\partial_{vw}\lambda_a)k_a,\qquad m_{vw}(0)=0.
 \end{aligned}
\end{equation}
The homogeneous propagator is unitary. If $B_j=\int_0^{h_0}\|D_u^j\lambda_a\|_\infty\,dt$ for $j=1,2$, variation of constants gives
\[
 \sup_t\|l_v(t)\|_\infty\le B_1,\qquad \sup_t\|m_{vw}(t)\|_\infty\le B_2+2B_1^2 .
\]
These bounds hold at every vertex, uniformly in the mesh, with no exponential of the size of $\lambda_a$, and they include the two products of first derivatives in the second equation. Differentiating $k_a^{-1}k_a=I$, we also bound both derivatives of $k_a^{-1}$. This completes the proof of (1).

\emph{Step 3: bounds on later intervals.} Fix $0<s<\min(h_0/2,t_*/2)$, which leaves room for a positive waiting time before $s$. By the early estimates we have uniform $C_a^1$ bounds on $A$, $Z_v$, and $Z_{vw}$ on $[s/2,h_0]$. We apply \cref{ch22:thm:positive-window-bootstrap} to $A$, and then \cref{ch22:lem:patch-variations} on intervals after positive waiting times inside the early interval. At time $s$ these give bounds on every given fixed order of differences of the three fields, with constants depending on that order, on $L,R_2,s$, and on the parameter data.

Next, we justify the use of finitely many selected smooth DeTurck solutions, although we have not assumed that the flow data converge as the mesh varies. Let $\mathscr K$ be the set of smooth connections whose derivatives of every order satisfy the bounds just obtained for $A_a(s,u)$; it depends only on $L,R_2,s$. By \cref{ch22:lem:fixed-time-compactness}, it is compact in $C^3$, it contains every limit of a sequence $A_{a_j}(s,u_j)$ with $a_j\to0$, and
\begin{equation}\label{ch22:eq:endpoint-near-smooth-compact}
 \sup_u\inf_{b\in\mathscr K}\|A_a(s,u)-S_ab\|_{C_a^1}\longrightarrow0\qquad(a\to0).
\end{equation}
Only the spatial bounds at time $s$ are needed here.

We apply part (4) of \cref{ch22:lem:physical-volterra} to $\mathscr K$ with horizon $T-s$. It provides $\eta_{\mathscr K}>0$ and finitely many continuations, built from the DeTurck solutions of \cref{ch21:thm:continuum-atlas} with $r=3$, whose needed $C^5$ norms are finite. It also provides one restriction $a\le a_{\mathscr K}$ and one $C_a^1$ bound for all comparisons with lattice fields within $\eta_{\mathscr K}$ of the sample of an element of $\mathscr K$. Then \eqref{ch22:eq:endpoint-near-smooth-compact} implies that for every sufficiently small mesh and every $u$ there exists $b\in\mathscr K$ with $\|A_a(s,u)-S_ab\|_{C_a^1}\le\eta_{\mathscr K}/4$. By the early bound on the first parameter derivative, we have
\[
 \|A_a(s,u')-A_a(s,u)\|_{C_a^1}\le C_{R_2,s}|u'-u|
\]
on every segment in $V$. Hence, for $|u'-u|$ smaller than the input margin and smaller than $\eta_{\mathscr K}/(4C_{R_2,s})$, the field $A_a(s,u')$ lies within $\eta_{\mathscr K}/2$ of the same $S_ab$. Then all parameters in this neighborhood of $u$ can use the same continuation, with the same fixed sampled gauge transformations. Then the individual estimate \eqref{ch22:eq:reference-C1-stability} gives the $C_a^1$ bound for the representatives through time $T$. This estimate applies to an incoming small discrepancy in $C^1_a$; it does not require a link error of order $a^2$.

The two initial parameter derivatives at time $s$ already have uniform $C_a^1$ bounds. Applying \eqref{ch22:eq:patch-C2-bounds} and \eqref{ch22:eq:handoff-C2} along this finite continuation, we obtain one uniform $C_a^1$ bound for the first and second parameter derivatives on every time interval, including its endpoints. Only after the $C_a^1$ bound for the representative has been obtained in this way do we apply the last part of \cref{ch22:thm:positive-window-bootstrap}. Together with the last part of \cref{ch22:lem:patch-variations}, it gives further spatial orders at every given positive waiting time.

\emph{Step 4: composed gauge transformations and matrices.} On a later time interval $I_j$, let $g_j(t)$ be the damping gauge transformation with initial value $I$ at the start of $I_j$. By \eqref{ch22:eq:linear-divergence-generator} and the $C_a^1$ bounds just proved, its generator and the first two parameter derivatives of the generator are bounded. Then the equations \eqref{ch22:eq:gauge-two-variations} bound the first two parameter derivatives of $g_j$ on $I_j$. We keep track of the whole gauge transformation at every vertex, and not only of its value modulo a conjugation at the basepoint. If $Q_j$ is the composed gauge transformation at the start of $I_j$, then
\begin{equation}\label{ch22:eq:accumulated-root-gauge}
 Q(t)=g_j(t)Q_j,\qquad Q_{j+1}=k_j\,g_j(h_j)Q_j,\qquad Q_0=k_a(s),
\end{equation}
where $h_j$ is the length of $I_j$ and $k_j$ is the fixed sampled gauge transformation applied at its end. The order of these products follows from $(U^k)^l=U^{lk}$. Since all factors are unitary, the $k_j$ do not depend on the parameter, and there are finitely many of them, the first and second product rules bound $D_uQ$ and $D_u^2Q$ at every vertex. This includes the early damping gauge transformation with its initial value $I$.

Let $H_a^{\rm rep}(t,u)$ be the holonomy of one of the coordinate cycles in the current damped representative. If the cycle has $N$ links and $aN\le\ell$, differentiating a single exponential gives
\[
 \|\partial_ve^{aA_e}\|_{\rm op}\le Ca\|Z_v\|_\infty,\qquad
 \|\partial_{vw}e^{aA_e}\|_{\rm op}\le Ca\|Z_{vw}\|_\infty+Ca^2\|Z_v\|_\infty\|Z_w\|_\infty ;
\]
these follow by integrating the derivative of the exponential once and twice along its unitary factors. An inverse factor satisfies bounds of the same type, by differentiating the identity for the inverse. The product rule over the links of the cycle gives
\begin{equation}\label{ch22:eq:matrix-product-variations}
 \begin{split}
 \|\partial_vH_a^{\rm rep}\|_{\rm op}&\le C\ell\|Z_v\|_\infty,\\
 \|\partial_{vw}H_a^{\rm rep}\|_{\rm op}&\le C\ell\|Z_{vw}\|_\infty+C(\ell a+\ell^2)\|Z_v\|_\infty\|Z_w\|_\infty .
 \end{split}
\end{equation}
The term $\ell a$ counts the $N$ second derivatives of a single factor, and the term $\ell^2$ counts the at most $N(N-1)$ products of two first derivatives. Since every observation time is later than $s$, the fields in these estimates are uniformly bounded by Step 3. At the basepoint $x_0$, the holonomy matrix of the Wilson flow in the gauge of the initial configuration is
\begin{equation}\label{ch22:eq:matrix-in-initial-frame}
 H_a(t,u)=Q(t,x_0)^{-1}H_a^{\rm rep}(t,u)\,Q(t,x_0).
\end{equation}
Its two derivatives include the derivatives of both factors $Q(t,x_0)^{\pm1}$. By the bounds for $Q$ and $Q^{-1}$ and \eqref{ch22:eq:matrix-product-variations}, all these terms are bounded uniformly. At a restart time both representations describe the same holonomy matrix of the Wilson flow, so their parameter derivatives agree there. The choice of a reference neighborhood was used only to prove a bound for the map $u\mapsto H_a(t,u)$, which is defined independently of this choice. The choice is constant on the parameter neighborhood where the derivatives were computed, and we take no derivative of it. Taking the maximum over the finitely many possible continuations, we obtain the uniform bounds on the first and second derivatives on $U_0$. On a smaller convex chart, the fundamental theorem of calculus along segments and the bound on the second derivative imply that $\|DH_a(u)-DH_a(u')\|\le C|u-u'|$. Together with $\|H_a\|_{\rm op}=1$, this is the uniform $C^{1,1}$ bound in (2).

\emph{Step 5: smooth families, consistency of the fields.} Let $f(u)$ be a family in the common fixed finite-dimensional span of interpolants as in (3). On $\overline V\Subset U_1$, its finitely many coefficients and their first two parameter derivatives are bounded. Consequently its spatial derivatives of every fixed order, and its mixed derivatives with up to two parameter derivatives, have uniform finite bounds there. These bounds also hold uniformly for all sufficiently small $a$ when the coefficients depend on $a$ and converge through order two uniformly on compact subsets of $U_1$. \Cref{ch22:lem:fixed-prefix-coefficients} and \cref{ch13:lem:fixed-prefix-heat} apply to $f$, to its parameter derivatives, and to their ordered products. On meshes that do not refine the fixed input lattices, we use the general smooth-input bounds of \cref{ch13:lem:fixed-prefix-heat} in place of its bounds for interpolants. The proof of \cref{ch22:lem:fixed-prefix-coefficients} uses only these bounds and the fixed smooth norms of the inputs, so its conclusions hold on those meshes as well. In particular, the quadratic Picard term satisfies the exact identities
\[
 \begin{split}
 \partial_vy_a&=\mathcal Q_a(\partial_vx_a,x_a)+\mathcal Q_a(x_a,\partial_vx_a),\\
 \partial_{vw}y_a&=\mathcal Q_a(\partial_{vw}x_a,x_a)+\mathcal Q_a(x_a,\partial_{vw}x_a)
 +\mathcal Q_a(\partial_vx_a,\partial_wx_a)+\mathcal Q_a(\partial_wx_a,\partial_vx_a).
 \end{split}
\]
Hence the bounds on the flow data through two parameter derivatives, and the consistency of both components of the flow data, hold for this family, with a constant $R_2$ depending on the family. All heat comparisons are on the same fixed physical horizon. This also covers coefficients that converge as described.

\Cref{ch21:thm:continuum-atlas} with $r=3$ applies to the compact family of smooth initial data, and on each of its continuations the gauge transformations do not depend on $u$. For assertion (3), decrease the early time $h_0$ so that $[0,h_0]$ lies strictly before the first restart of every one of these finitely many continuations, and reduce the mesh threshold to preserve $a^2\le h_0$. On this interval the lattice continuation and the early damped representative coincide by uniqueness for their finite-dimensional equation; the continuum continuation is the unrestarted DeTurck solution from $f(u)$. On subsequent intervals we use the damping generators in the corresponding continued gauges on both lattices. By the continuum part of \cref{ch22:lem:patch-variations}, the DeTurck solutions $b_j(u)$ on the time intervals have two parameter derivatives, with all the spatial bounds needed below. The bounds of the smooth initial family and the finitely many fixed gauge transformations give these bounds also at the left endpoints of the intervals. This verifies the regularity needed to differentiate the residual of the sampled smooth solution, without deducing it from the Lipschitz statement of \cref{ch21:thm:continuum-atlas} alone.

Let $B_a$ be the lattice representative and $b_a=S_ab$ the sample of the selected DeTurck solution on a common time interval. Expanding the vector field, we obtain for $r=0,1,2$
\begin{equation}\label{ch22:eq:twice-differentiated-residual}
 \sup_{u,t}\bigl\|D_u^r\bigl\{\partial_tb_a-\Delta_ab_a-\mathcal N_a(b_a,b_a)-\mathscr C_a(b_a)\bigr\}\bigr\|_\infty\le Ca .
\end{equation}
This follows by differentiating the finite analytic expression and its Taylor remainder with respect to $u$. The integral remainder is bounded by the corresponding mixed spatial and parameter derivatives of the fixed smooth family. The linear part is central-difference consistency, the quadratic part is the calculation for $\mathcal N_a$ in \cref{ch22:lem:fixed-prefix-coefficients}, and the remaining terms form the analytic remainder treated in \cref{ch22:rem:full-smooth-coefficients}. The first physical difference of the residual is consistent as well, since the smooth spatial derivatives of one more order are bounded.

We now prove stability of the derivatives. For the value we use \eqref{ch22:eq:reference-C1-stability}. Recall that $\mathscr B_a(B)V$ is the linearization, and let $f_a(B;V,W)$ be defined by the last line of \eqref{ch22:eq:patch-variation-equations}, with $V,W$ as the two first-derivative arguments. On a common bounded set of the norm $C_a^1$, the displayed products and \eqref{ch22:eq:cubic-variation-bounds} imply
\[
 \|(\mathscr B_a(B)-\mathscr B_a(C))V\|_\infty\le C_K\|B-C\|_{C_a^1}\|V\|_{C_a^1},
\]
and the difference of $f_a$ at two triples is at most
\[
 C_K\bigl(\|B-C\|_{C_a^1}\|V\|_{C_a^1}\|W\|_{C_a^1}+\|V-V'\|_{C_a^1}\|W\|_{C_a^1}+\|V'\|_{C_a^1}\|W-W'\|_{C_a^1}\bigr)
\]
when the remaining fields are bounded by $K$. For the remainder, this uses the bound on the third derivative in \eqref{ch22:eq:cubic-variation-bounds}. We subtract the equations for the first derivatives, keep the linear operator at $B_a$, and place the difference of the coefficients and the differentiated residual in the forcing. By the Volterra inverse of \cref{ch22:lem:physical-volterra}(1), the $C_a^1$ difference of the first derivatives is at most $C$ times the initial difference plus $C(a+\sup\|B_a-b_a\|_{C_a^1})$. We subtract the equations for the second derivatives in the same way. By the bound for $f_a$, the additional forcing is at most a constant times the errors of the fields and of the first derivatives already controlled, plus the second differentiated residual. Applying the Volterra inverse again, with the same fixed multiplicative constant on the incoming second-derivative error, we obtain the convergence of this difference as well. At a fixed sampled gauge transformation, the consistency error and its first two parameter derivatives are $O(a)$ in $C_a^1$. To see this, we expand $k(x+ae_i)$ to first order in the formula for $\mathscr G_{a,k}$ and differentiate twice in the bounded smooth family. The remainder of second order, before division by $a$, is $O(a^2)$, and one spatial difference uses one more smooth derivative. Together with \eqref{ch22:eq:handoff-C2}, this propagates the three error bounds across the finite continuation.

For initial values that are exact samples, the three initial errors vanish. For converging finite coefficients they are $O(\delta_a)$ with $\delta_a\to0$, in all needed fixed spatial norms. The preceding argument then gives, on every common time interval,
\begin{equation}\label{ch22:eq:C2-smooth-family-convergence}
 \sup_{u,t}\|D_u^r(B_a-S_ab)\|_{C_a^1}\le C(a+\delta_a),\qquad r=0,1,2 .
\end{equation}
For $r=0$, the sharper link consistency of \cref{ch22:thm:sampled-smooth-stability} is also available, since its hypothesis of an initial link error $O(a^2)$ holds at every restart from an exact sample. The estimate in $C^1_a$ above is used for the parameter derivatives and for the generators.

\emph{Step 6: smooth families, generators, gauge transformations, and matrices.} We verify the convergence of the generators in $L^1$ on the early interval directly from the weighted estimates, without a uniform unweighted estimate at time zero. On each continuation interval, let $\lambda_a$ and $\lambda=-\sum_i\partial_ib_i$ be the generators of its matched lattice and continuum representatives, with the sign fixed by \eqref{ch22:eq:linear-divergence-generator}. By the choice of $h_0$ in Step~5, these are the original early generators on $[0,h_0]$. On every interval $[\epsilon,h_0]$, by the consistency of the values and first differences, we have
\[
 \sup_u\|D_u^r\lambda_a-S_aD_u^r\lambda\|_\infty\longrightarrow0,\qquad r=0,1,2 .
\]
By \eqref{ch22:eq:early-generator-modulus}, the integral of each lattice term over $[0,\epsilon]$ is at most $C_{R_2}\omega(\epsilon)$. The limiting continuum bound has the same property, by the limit of the same estimates at positive times or by the stronger smooth bounds of the fixed family. Taking first $a\to0$ at fixed $\epsilon$ and then $\epsilon\downarrow0$, we obtain
\begin{equation}\label{ch22:eq:L1-generator-convergence}
 \sup_u\int_0^{h_0}\|D_u^r\lambda_a-S_aD_u^r\lambda\|_\infty\,dt\longrightarrow0,\qquad r=0,1,2 .
\end{equation}
On later time intervals the generators and their two parameter derivatives are bounded by the $C_a^1$ estimates of Step 3, and \eqref{ch22:eq:C2-smooth-family-convergence} implies the analogous convergence in $L^1$ on each whole interval.

On each continuation interval, reset time to zero at its left endpoint and let $k$ solve $\partial_tk=\lambda k$ with $k(0)=I$ in the continuum; define $k_a$ on the matching lattice interval in the same way. Then $\partial_t(k^{-1})=k^{-1}\sum_i\partial_ib_i$, and $k^{-1}$ is the gauge transformation that undoes the damping in \cref{ch21:thm:continuum-atlas}, with the convention used there. At every vertex, unitary variation of constants gives
\begin{equation}\label{ch22:eq:root-ODE-consistency}
 \sup_{t,u}\|k_a(t,u)-S_ak(t,u)\|_{\rm op}\le\sup_u\int\|\lambda_a-S_a\lambda\|_\infty\,dt\longrightarrow0 .
\end{equation}
For the first derivative we use its integral formula from \eqref{ch22:eq:gauge-two-variations}. Its homogeneous propagators $k_a(t)k_a(r)^{-1}$ converge uniformly by \eqref{ch22:eq:root-ODE-consistency}, its source generators converge in $L^1$ by \eqref{ch22:eq:L1-generator-convergence}, and $k_a$ converges uniformly. Subtracting the two integrals, we bound the difference by the $L^1$ error of the generators plus a uniform error of the factors times a bounded $L^1$ norm, which proves the convergence of the first derivative. For the second derivative, the two additional sources are $(\partial_v\lambda_a)l_w$ and $(\partial_w\lambda_a)l_v$. Since the first derivatives just treated converge uniformly and the generators converge in $L^1$, the same subtraction proves the convergence of the second derivative; the term $(\partial_{vw}\lambda_a)k_a$ is handled by its own $L^1$ convergence. Since the fixed sampled gauge transformation at a restart has the same value at the basepoint as its continuum counterpart, the finite products \eqref{ch22:eq:accumulated-root-gauge} converge at the basepoint, together with their first two parameter derivatives.

On each of the three coordinate cycles, the physical path is the same coordinate circle, of length $L$ and with the same basepoint, for every mesh. Using the estimate for smooth edge transport in \cref{ch21:lem:local-matrix-gauge-and-loops} and unitary telescoping, we compare the product of the exponentials of the sampled selected DeTurck solution with its smooth holonomy. To include derivatives, we regard this product as the parallel transport, along the same coordinate circle, for a piecewise constant coefficient. This coefficient and its two parameter derivatives differ from the corresponding smooth coefficients by $O(a)$, using one smooth spatial derivative. Differentiating the one-dimensional transport equation once and twice, we find the same linear and quadratic forcing structure as in \eqref{ch22:eq:gauge-two-variations}, now over the fixed interval of arclength $L$. By unitary variation of constants and subtraction, the products and their two parameter derivatives converge at rate $O(a)$. The errors between the lattice fields and the samples in \eqref{ch22:eq:C2-smooth-family-convergence} add $O(a+\delta_a)$, by the same transport argument or by \eqref{ch22:eq:matrix-product-variations} and its version for differences. Finally we undo the gauge transformations at the basepoint by \eqref{ch22:eq:matrix-in-initial-frame}. The convergence at the basepoint proved above identifies the holonomy matrices of the Wilson flow with the holonomy matrices of the covariant continuum flow, in the gauge of the initial configuration, uniformly over the compact smooth family. This proves (3).

\emph{Step 7: dependence of the constants and coarse meshes.} All restrictions on the mesh and all constants in Steps 5 and 6 may depend on the fixed smooth family and on the displayed bounds. All bounds in Steps 1--4 used only $R_2$, the parameter domains, the waiting times, the horizon, the torus, and the margins of the finitely many continuations. For the finitely many meshes with $a>a_*$, the initial fields and their two parameter derivatives are bounded by the weighted norm at time zero, since these meshes are bounded below. Since the Wilson vector field and its first two derivatives are bounded on the corresponding compact products of copies of $\SU$, the real integral equations for the derivatives give finite uniform bounds on the fixed horizon. This gives the bounds for the based holonomy matrices on these meshes, and we take a maximum over this finite set. For any additional meshes on which the damped representatives remain in the fixed smaller chart, the positive chart margin also gives bounds for their logarithms and for the equations of their gauge transformations.
\end{proof}

\section{Flows with the modified plaquette potential}\label{ch22:sec:modified}

We now treat the flows of the plaquette potential $q+cq^2$ with $0\le c\le C_0$, which are used in \cref{ch26:chapter} to show that the limit does not depend on the choice of smoothing within this family. As in \cref{ch21:thm:common-enhancement-alternative-flow}, let
\[
 \mathcal A_c(U)=\sum_{p\in\Faces N}\bigl\{q(U_p)+c\,q(U_p)^2\bigr\},\qquad \Psi_t^{(N,c)}=\Phi^{\mathcal A_c}_{4t/a^2},\qquad a=L/N,
\]
where $\Phi^{\mathcal A_c}$ is the flow of the vector field $-\nabla\mathcal A_c$ for the product metric; thus $\Psi^{(N,0)}=\Psi^{(N)}$. By \cref{ch21:lem:quartic-plaquette-force}, the damped representatives of this flow solve
\[
 \partial_tA=\Delta_aA+\mathcal N_a(A,A)+F_a(A)+E_{a,c}(A)
\]
in a smaller chart, where $F_a(A)=a^{-3}R_3(aA)=\mathscr C_a(A)$ is the cubic-and-higher remainder and $E_{a,c}$ is the additional analytic term coming from $cq^2$. Since the linear and quadratic parts are the same as for the Wilson flow, the flow data are unchanged. The additional term satisfies the bounds on field derivatives \eqref{ch21:eq:quartic-field-jets}, the bounds on differences \eqref{ch21:eq:quartic-shifted-jets}, and the stronger bound \eqref{ch21:eq:quartic-curvature-gain}, which makes it $O(a^3)$ on bounded sets of the norm $C_a^1$. Only bounded $c\ge0$ is considered.

\begin{lemma}\label{ch22:lem:alternative-smooth-reference}
Fix $L>0$, $0\le C_0<\infty$, and a smaller chart.
\begin{enumerate}
\item For flow data bounded by $R$, the solutions of \cref{ch21:thm:common-enhancement-alternative-flow} have bounds on every fixed order of physical differences on every interval after a positive waiting time, uniformly in $a$ and $c\in[0,C_0]$. The same holds on any restarted time interval for which a uniform $C_a^1$ bound is given, with the dependence stated in \cref{ch22:thm:positive-window-bootstrap} and an additional dependence on $C_0$.
\item Let $b$ be a fixed smooth periodic DeTurck solution on $[0,h]$ whose spatial derivatives through order five are bounded by $K_b$. There are $\eta_b,a_b>0$ and $K_b'<\infty$, depending only on $L$, $h$, $K_b$, $C_0$, and the chart, such that, whenever
\[
 \|B_a(0)-S_ab(0)\|_{C_a^1}\le\eta\le\eta_b,\qquad a\le a_b,
\]
the damped flow for $\mathcal A_c$ exists in the chart through time $h$ and
\begin{equation}\label{ch22:eq:alternative-reference-bound}
 \sup_{t\le h}\|B_a(t)-S_ab(t)\|_{C_a^1}\le K_b'(\eta+a),\qquad \sup_{t\le h}\|B_a(t)\|_{C_a^1}\le K_b' .
\end{equation}
This holds uniformly for $c\in[0,C_0]$, and also on each time interval of a fixed continuation as in \cref{ch21:thm:continuum-atlas}, with its fixed sampled gauge transformations at the restarts. In particular, every sufficiently small initial discrepancy in $C_a^1$ is allowed.
\end{enumerate}
The constants are deterministic and do not depend on the mesh below the thresholds.
\end{lemma}

\begin{proof}
\emph{Part (1).} The local solution of \cref{ch21:thm:common-enhancement-alternative-flow} gives the initial $C_a^1$ bound after a positive waiting time. Suppose that differences through order $m-1$ have been bounded by $K_1,\ldots,K_{m-1}$ on a preceding interval. By the product rules \eqref{ch22:eq:shifted-product}, we have
\[
 \|D_a^{m-1}\mathcal N_a(B,B)\|_\infty\le P_m(K_1,\ldots,K_{m-1})+C_mK_1\|D_a^mB\|_\infty ,
\]
since the only factor of order $m$ occurs when all additional differences fall on the factor that already carries a difference, and its companion is a bounded value of $B$. By the composition rule of \cref{ch21:lem:wilson-local-algebra} and by \eqref{ch21:eq:quartic-shifted-jets}, both analytic terms $F_a$ and $E_{a,c}$ contribute only a bounded function of $K_1,\ldots,K_{m-1}$. Indeed, their arguments carry no difference to begin with, and all their powers of the mesh are nonnegative. We start the mild equation at the left endpoint $u_0$ of the preceding interval, commute $m-1$ differences onto the initial value and onto the source, and place one difference on the heat semigroup. For $Z_m(d)=\sup_{0<v\le d}\sqrt v\|D_a^mB(u_0+v)\|_\infty$, using the bound for one difference of the heat semigroup, we obtain
\[
 Z_m(d)\le C_mK_{m-1}+C_mP_m\,d+C_mK_1\sqrt d\,Z_m(d),
\]
where for the highest term we used $\int_0^v(v-r)^{-1/2}r^{-1/2}\,dr=\pi$. At fixed mesh, $Z_m(d)$ is finite before the absorption. We choose $d$ so that the last coefficient is at most $1/2$, and cover the smaller interval by intervals of this length. By induction, every fixed order is bounded, with uniform constants of the stated dependence.

\emph{Part (2).} Let $b_a=S_ab$, and define
\[
 e_{a,c}=\partial_tb_a-\Delta_ab_a-\mathcal N_a(b_a,b_a)-F_a(b_a)-E_{a,c}(b_a).
\]
The residual of \cref{ch22:thm:sampled-smooth-stability}(1) bounds the residual for the Wilson flow in physical units by $K_{K_b}a$, after dividing the dimensionless residual $O(a^4)$ of the link logarithms by $a^3$. By \eqref{ch21:eq:quartic-curvature-gain}, the additional term is at most $K_{K_b,C_0}a^3$. Hence $\sup_t\|e_{a,c}\|_\infty\le Ka$, and no difference of this residual will be needed. Let $Z=B_a-b_a$, and stop at the first time at which $\|Z\|_{C_a^1}=1$. Apart from $-e_{a,c}$, the source of order zero in the equation for $Z$ is
\[
 \mathcal N_a(b_a,Z)+\mathcal N_a(Z,b_a)+\mathcal N_a(Z,Z)+(F_a+E_{a,c})(b_a+Z)-(F_a+E_{a,c})(b_a).
\]
By the bound on $\mathcal N_a$ and the bounds on the cubic field derivatives, its supremum norm is at most $K_{K_b,C_0}\|Z\|_{C_a^1}$ on this interval. The stopped comparison with the smooth DeTurck solution $b$ and the induction over restarts in the proof of \cref{ch22:lem:physical-volterra} apply with this larger local Lipschitz constant and the residual just bounded. They prove \eqref{ch22:eq:alternative-reference-bound}, remove the stopping condition, and give the assertion for continuations, with the additional dependence on $C_0$.
\end{proof}

\begin{lemma}\label{ch22:lem:alternative-uniform-handoff}
Fix $L>0$, $1/2<\alpha<2/3$, $0\le R,C_0<\infty$, $0<t_*\le T<\infty$, and $0\le\ell<\infty$. There is a deterministic function $\omega(a)$ with $\omega(a)\to0$ as $a\downarrow0$ with the following property. Let $A_{0,a}$ be a lattice initial potential whose flow data on the common early interval $[0,T_{R,C_0}]$ of \cref{ch21:thm:common-enhancement-alternative-flow} have norm at most $R$, and let $U_a^c(t)=\Psi_t^{(N,c)}(e^{aA_{0,a}})$. Then, for every sufficiently small mesh,
\begin{equation}\label{ch22:eq:alternative-uniform-loops}
 \sup_{0\le c\le C_0}\ \sup_{t_*\le t\le T}\ \sup_{\substack{\ell_a\text{ closed path}\\ aN_{\ell_a}\le\ell}}
 \bigl|\tfrac12\tr\Hol_{\ell_a}U_a^c(t)-\tfrac12\tr\Hol_{\ell_a}U_a^0(t)\bigr|\le\omega(a).
\end{equation}
The same holds for any fixed finite collection of characters of finite-dimensional representations of $\SU$. No approximation or area hypothesis on the closed paths is needed, since paths in the same lattice are compared. The function $\omega$ may depend on the displayed data, on the representations, and on the chart; no rate is asserted.
\end{lemma}

\begin{proof}
Fix $0<s<\min(t_*,T_{R,C_0})$ such that there is a positive waiting time before $s$. The early comparison \eqref{ch21:eq:quartic-early-comparison}, evaluated at time $s$, gives
\[
 \sup_c\|A_a^c(s)-A_a^0(s)\|_{C_a^1}\longrightarrow0
\]
uniformly over the initial potentials considered. We prove the remaining uniform assertion by contradiction, which avoids the need for a single smooth continuation that is uniform over arbitrary families with bounds of finite order. Suppose that the assertion fails. Then there exist meshes $a_j\downarrow0$, initial potentials with flow data bounded by $R$, parameters $c_j$, closed paths, and times that exhibit a fixed positive discrepancy. On a fixed interval before $s$, all fixed differences of the Wilson fields $A_{a_j}^0$ are bounded by \cref{ch22:thm:positive-window-bootstrap}.

By \cref{ch22:lem:fixed-time-compactness}, applied at time $s$, there exist a subsequence and a smooth periodic $b_s$ such that
\[
 \|A_{a_j}^0(s)-S_{a_j}b_s\|_{C_{a_j}^1}\longrightarrow0 .
\]
Only the spatial bounds at time $s$ are needed here. (Since the time derivatives of all differences are bounded by the equation and the bounds on the next two differences, \cref{ch22:lem:array-compactness} would give convergence on the whole interval before $s$ as well.)

We use the continuation of \cref{ch21:thm:continuum-atlas} for the single initial value $b_s$, with $r\ge5$, through the horizon $T-s$. Its finitely many DeTurck solutions have finite smooth bounds, and its gauge transformations are fixed and smooth. The endpoints at time $s$ of the Wilson flow and of the flows for $\mathcal A_c$ approach the sample of $b_s$ in $C_a^1$, the latter uniformly in $c$. We apply \cref{ch22:lem:alternative-smooth-reference} on each time interval of the continuation (for $c=0$ this is also \cref{ch22:lem:physical-volterra}). In the gauges of the continuation, both flows approach the sample of the same selected DeTurck solution uniformly in $C_a^1$ on the finite continuation, with error $K(\eta_j+a_j)$, where $\eta_j\to0$, uniformly over $c\in[0,C_0]$.

For anti-Hermitian $X,Y$, the integral formula for the derivative of the exponential implies that $\|e^{aX}-e^{aY}\|\le Ka|X-Y|$. We telescope over the $N_{\ell_a}\le\ell/a$ unitary factors of a closed path, including the inverse factors. The matrix error is then at most $K\ell\|B_a-S_ab\|_\infty$, where $b$ is the selected DeTurck solution at the given time. Since a conjugation at the basepoint does not change the character, each of the two character values approaches the character of the product of the exponentials $e^{aS_ab}$ along the same path, uniformly in the path and in the time. For a fixed representation, the same calculation in its unitary matrices involves in addition the norm of the corresponding representation of $\su$ and its dimension. This contradicts the fixed positive discrepancy. The supremum of the bounded left side of \eqref{ch22:eq:alternative-uniform-loops} over the initial potentials considered defines a function of $a$ that tends to zero, which proves the lemma.
\end{proof}

\part{Fluctuation estimates and Wilson-loop convergence}\label{part:stochastic}
\chapter{Concentration of reconstruction fluctuations}\label{ch23:chapter}

This section and the next control the heat evolution of the reconstructed field and its quadratic Picard term under the conditioned Wilson measure. Recall from \cref{s3:stochastic} that the field on the finest lattice is reconstructed from the coarse field one renormalization group step at a time, from coarse to fine, by adding the normalized fluctuation variables of each step. At the step from mesh $a_{j-1}$ to mesh $a_j$, the heat evolution $x_j$ of the reconstructed field changes by $d_j=x_j-x_{j-1}$. In \cref{ch23:lem:four-piece-increment}, we write $d_j$ exactly as a sum of four terms:
\begin{itemize}
\item the linear fluctuation $s_j$, a linear function of the newly integrated fluctuation variables after subtraction of their conditional mean;
\item the heat evolution $z_j$ of the conditionally centered nonlinear reconstruction residual;
\item an interpolation defect $r_j$, which compares the linearized reconstruction of the coarser field with the direct interpolation of that field;
\item a predictable term $u_j$, which contains the nonlinear part of the zero-fluctuation reconstruction and the conditional mean correction, that is, the conditional mean of the difference between the reconstructed field and its zero-fluctuation reconstruction.
\end{itemize}
The quadratic Picard term $y_j=\mathcal Q_\delta(x_j,x_j)$ then changes by the two mixed terms $\mathcal Q_\delta(x_{j-1},d_j)$, $\mathcal Q_\delta(d_j,x_{j-1})$, and by the sixteen ordered products of the four terms.

This section proves the estimates that involve the newly integrated fluctuation variables. \Cref{ch23:thm:fresh-and-mixed-rows} bounds the linear fluctuation $s_j$ and the mixed Duhamel terms of $s_j$ with a predictable background field, in either order; the backgrounds of interest are $x_{j-1}$ and $r_j$. \Cref{ch23:thm:centered-residual} bounds $z_j$ and its mixed terms with $x_{j-1}$. \Cref{ch23:thm:fresh-square} bounds the quadratic Duhamel term $\mathcal Q_\delta(s_j,s_j)$ and, separately, its conditional mean, which is not zero. The terms built only from $r_j$ and $u_j$ are treated in \cref{ch24:chapter}. \Cref{ch25:chapter} assembles the estimates of both sections into bounds on the linear and quadratic flow data of the reconstructed field, and the coefficient bounds proved here are also used in \cref{ch26:chapter,ch30:chapter}.

At mesh $a=a_j$, the linear fluctuation has size $g_3a^{\alpha-1/2}\sqrt{\log(2+L/a)}$ in the norm $\Xnorm{\alpha}{\delta}$, and the heat evolution of the nonlinear reconstruction residual has size $g_3^2a^\alpha\log(2+L/a)+g_3^3a^{1/2}p_j^3$, where $p_j$ is the common fluctuation cutoff radius of the step. The centered part of $\mathcal Q_\delta(s_j,s_j)$ has size $g_3^2a^{2\alpha-1}\log(2+L/a)$ in the norm $\Ynorm{\alpha}{\delta}$, and its conditional mean is at most $Cg_3^2\norm{\theta_{j-1}}_\infty$, where $\theta_{j-1}$ is the logarithm of the coarser reconstructed field. Since $1/2<\alpha<2/3$ and $p_j$ grows only logarithmically, the first three rates are summable over the geometric sequence of meshes. The mean is summable because the coarser fields are bounded by a summable deterministic sequence; see \eqref{ch23:eq:coarser-field-bound}.

\paragraph{Heuristics.}
At times $t$ of order $a^2$, a linear reconstruction fluctuation is a lattice potential of size $g_j/a=g_3a^{-1/2}$, where $g_j^2=g_3^2a$ is the coupling at mesh $a$; multiplying by the weight $a^\alpha$ of $\Xnorm{\alpha}{\delta}$ gives $g_3a^{\alpha-1/2}$. A quadratic reconstruction fluctuation has the coefficient $g_j^2/a=g_3^2$, and the weight $a^\eta$ of the corresponding heat norm gives $g_3^2a^\eta$. The source of the quadratic Duhamel term contains one lattice derivative, and for the linear fluctuation it has size $g_3^2a^{-2}$. Integration over a time interval of length $a^2$ and the weight $a^{2\alpha-1}$ of $\Ynorm{\alpha}{\delta}$ give $g_3^2a^{2\alpha-1}$. The maximum over space and time contributes a factor $\sqrt{\log(2+L/a)}$ for linear forms in the fluctuation variables and $\log(2+L/a)$ for quadratic forms. Scaling alone does not give the long-time bounds. They come from the spatial averaging of the heat kernel, and their proof keeps track of the physical volume of each lattice cell.

\paragraph{Inputs and two points that need care.}
The probabilistic input is the conditional fluctuation kernel of \cref{ch10:thm:complete-white-law}: given the coarser field, the normalized fluctuation variables of one renormalization group step have the density $Z^{-1}\one_{\Omega}e^{-V}$ on a product $\Omega$ of three-dimensional balls, with $D_w^2V\ge I/2$. By the logarithmic Sobolev inequality of \cref{ch02:thm:reflecting-concentration}, linear and quadratic functions of these variables concentrate, with constants independent of the dimension. We also use the bounds on conditional means and covariances of \cref{ch10:thm:actual-means-and-scores}, and the reconstruction maps $\RepMap$ of \cref{ch12:thm:replacement-family}, with their disintegration (\cref{ch12:lem:backward-law}) and uniform bounds on their absolute Taylor coefficients. The deterministic inputs are the cardinal interpolation and the chaining lemma of \cref{ch13:lem:cardinal-columns,ch13:lem:coefficient-metric-chaining}, the cancellation estimate of \cref{ch14:lem:signed-physical-columns}, the covariance estimate of \cref{ch14:thm:quadratic-ancestor-return}, and the quadratic coefficient of the damped Wilson flow and its Duhamel estimates from \cref{ch21:lem:wilson-local-algebra,ch21:def:two-grade-datum,ch21:lem:ordered-duhamel-products}.

Two points need care. First, the normalized fluctuation variables are neither Gaussian nor independent, and their conditional mean is not zero when the coarser field is not the identity. We subtract the conditional mean under the conditional fluctuation kernel itself, and we keep the nonzero mean of every quadratic term. Second, all fields are interpolated to the finest lattice, of mesh $\delta$, while their randomness lives at the much coarser mesh $a$. To obtain the factor $a^{3/2}$ in the operator bounds, and logarithms of $L/a$ rather than of $L/\delta$ in the maximal inequalities, we keep the cell volume of each coefficient on its own lattice and cover space and time at the scale $a$.

We separate the heat evolution of rough initial data from its quadratic Picard term as Cao and Chatterjee do for the Yang--Mills heat flow with random initial data in \cite[Definition~2.8 and Theorem~2.10]{CCHeat2022v4}; their treatment follows the approach of Bourgain \cite{Bourgain1996} and Da Prato and Debussche \cite{DaPratoDebussche2003}. The first nonlinear correction of Cao and Chatterjee also contains a cubic term, and their random-data theorem treats a class of initial data that includes Gaussian free fields; here the estimates are proved from the conditional fluctuation kernels. The concentration inequalities use the convexity methods of Gross \cite{Gross1975} and Bakry and \'Emery \cite{BakryEmery1985}, in the form proved in \cref{ch02:thm:reflecting-concentration}. The quadratic tail bound is of Hanson--Wright type \cite{HansonWright1971}; for dependent coordinates satisfying a concentration inequality, compare Adamczak \cite[Theorem~2.5]{Adamczak2015}. The maximal inequalities use elementary chaining in the sense of Dudley \cite{Dudley1967} (see also \cite{Dirksen2015}), in the form of \cref{ch13:lem:coefficient-metric-chaining}.

\section{Setting and the exact decomposition of an increment}\label{ch23:sec:setup}

\paragraph{The hierarchy.}
Throughout this section we fix $L>0$, $\gamma=g_3^2L>0$, an odd integer $M\ge3$, and an integer $J\ge1$ for which the constructions of \cref{ch10:thm:complete-white-law,ch12:thm:replacement-family} apply, and we set $B=M^J$. We fix a coarse side $n\in4\N$ large enough that $t_1=\sqrt{\gamma/(Mn)}\le g_*$ and the common domain and smallness conditions below hold. For $K\ge0$ we set $N=nB^K$ and
\[
 a_j=(L/n)B^{-j},\qquad g_j=g_3\sqrt{a_j}\qquad(0\le j\le K),\qquad \delta=a_K,
\]
so that $g_j^2=\gamma/(nB^j)$ is the lattice coupling at mesh $a_j$. The $j$th renormalization group step from the coarse side maps the lattice of mesh $a_j$ to the lattice of mesh $a_{j-1}=Ba_j$; it consists of $J$ averaging steps, and its intermediate scales have couplings $g_{j,i}$, $0\le i\le J-1$, whose ratios to $g_j$ lie in an interval depending only on $M$ and $J$. The largest of them is
\[
 t_j=M^{(J-1)/2}g_j,\qquad t_j^2=\frac{\gamma}{Mm_j},\qquad m_j=nB^{j-1}.
\]
Here $m_j\ge4$ is the side of the coarser lattice of the step. The zero-fluctuation reconstruction at this step is built from a classical background field whose effective classical action has been obtained by $\mathfrak d_j=J(K-j)$ preceding averaging steps, counted from the finest lattice.

\paragraph{The measure and the filtration.}
All reconstruction variables and the fine configuration are coupled as in \cref{ch12:rem:joint-haar-realization}. We use the same symbol for the conditioned measure and this joint law; its fine-configuration marginal is the conditioned Wilson measure.
We use the conditioned Wilson measure
\[
 \nu_K=\mu_{N,\gamma}(\,\cdot\mid S_{N,n,\gamma})
\]
and the reconstruction maps $\RepMap$ of \cref{ch12:thm:replacement-family}. Let $\theta_0$ be the logarithm of the coarsest configuration in the gauge chosen there, and let $w_j$ be the normalized fluctuation variables of the $j$th renormalization group step from the coarse side. We write $\theta_j=a_jA_j$ for the link logarithm of the field reconstructed at mesh $a_j$, so that $A_j$ is the corresponding lattice potential. Let $\mathscr R_j(\theta,w)$ be the logarithmic form of the reconstruction map at step $j$; thus $\theta_j=\mathscr R_j(\theta_{j-1},w_j)$, and $\mathscr R_j(\theta,w)=\widehat\Phi_{\mathfrak d_j,j}(\theta,(g_{j,i}w_i)_i)$ in the notation of \cref{ch14:chapter}. Let $\mathcal F_j$ be the $\sigma$-algebra generated by the coarsest configuration and by $w_1,\dots,w_j$. All conditional statements below hold for every value of $\theta_{j-1}$ that occurs on the small-field event, and \emph{uniformly in $\theta_{j-1}$} refers to these values.

Each scalar fluctuation coordinate $\lambda$ of the $j$th step is attached to a lattice location on one of its intermediate scales. We write $a_\lambda$ for the mesh of that lattice, $v_\lambda=a_\lambda^3$ for its cell volume, and $g_\lambda=g_3\sqrt{a_\lambda}$ for its coupling. Then $C_J^{-1}a_j^3\le v_\lambda\le C_Ja_j^3$, and the ratios $g_\lambda/g_j$ are bounded above and below by constants depending only on $M$ and $J$. The fluctuation cutoff domain of the step is
\[
 \Omega_j=\prod_{i,e}\{w_{i,e}\in\R^3:\abs{w_{i,e}}\le p_{j,i}\},\qquad p_{j,i}=p_j=A_{\mathrm w}\log(1/t_j)\ge1\quad\text{for every }i,
\]
as prescribed by \cref{ch01:def:selected-law}. The same radius is used at every intermediate scale of this RG step; estimates for products with unequal radii are auxiliary bounds, not a change in this conditional law.

\paragraph{Common domains.}
We assume that all integrated couplings lie below the common upper bound $g_*$ of \cref{ch10:thm:complete-white-law,ch10:thm:actual-means-and-scores,ch12:lem:backward-law,ch14:thm:quadratic-ancestor-return}; in particular, $t_j\le g_*$ for every $j$. We also assume that the coarser fields lie in the small-link domain $\SmallChart{r}$, the target set of \cref{ch10:thm:complete-white-law}, and that the reconstruction is evaluated in the larger analytic domain of \cref{ch12:thm:replacement-family}, with the fixed positive distances between its nested domains. These choices are made before $K$, $j$, or any sample, and they do not change with $K$ or $j$.

For a coarser field $\theta$ and a number $\mathfrak d\ge0$ of preceding averaging steps, we write $\mu_{\mathfrak d,\theta}$ for the conditional fluctuation kernel of \cref{ch10:thm:complete-white-law} on $\Omega_j$. For coarser fields in the small-link domain, $\mu_{\mathfrak d,\theta}(dw)=k(e^\theta,dw)$ in the notation of \eqref{ch01:eq:complete-white-kernel}, for a step preceded by $\mathfrak d$ averaging steps. Let $\E_\theta$, $\Prob_\theta$, and $\Cov_\theta$ denote expectation, probability, and covariance under this kernel. We write
\[
 m_\theta=\E_\theta w_j,\qquad \zeta_j=w_j-m_\theta,
\]
and $\Sigma_\theta$ for the conditional fluctuation covariance of $w_j$. (This $\Sigma_\theta$ is unrelated to the normal covariance of \eqref{ch01:eq:normal-covariance}.)

\paragraph{Norms and adjoints.}
We fix a finite horizon $T>0$ for all heat estimates. Coefficient arrays indexed by fluctuation coordinates carry the counting norm, which sums over every scalar coordinate of every intermediate scale; we write $\norm{l}_2$ or $\norm{l}_{\ell^2(w)}$ for it, and the transpose ${}^{\mathsf T}$ is taken with respect to the counting inner product. Fields on a lattice of mesh $b$ carry the physical norms
\[
 \norm{f}_{L^2_b}=\Bigl(b^3\sum_x\abs{f(x)}^2\Bigr)^{1/2},\qquad \norm{f}_{L^1_b}=b^3\sum_x\abs{f(x)},
\]
and the adjoint $W^*$ of a map $W:\ell^2(w)\to L^2_\delta$ is taken with respect to $L^2_\delta$, so that matrix products with $W^*$ contain the factor $\delta^3$. The covariance matrix of the linear reconstruction coefficient is the counting matrix
\[
 \mathsf Z_\theta=E_\theta\Sigma_\theta E_\theta^{\mathsf T},
\]
where $E_\theta$ is defined in \cref{ch23:lem:four-piece-increment}; the corresponding physical operator is $a^3\mathsf Z_\theta$. We always use the counting matrix $\mathsf Z_\theta$ between counting rows. The heat semigroup $P_t^\delta=e^{t\Delta_\delta}$, the cardinal interpolation $I_b=I_{b\to\delta}$ from mesh $b$ to mesh $\delta$, the differences $D_\delta$, and the norms $\Xnorm{\alpha}{\delta}$, $\Ynorm{\alpha}{\delta}$, $\Hnorm{\sigma}{\delta}$, and $\Vnorm{\sigma}{\delta}$ are those of \cref{ch01:def:enhancement}, with $v_\delta(t)=t+\delta^2$; here $D_\delta$ includes every componentwise difference and every translation required by the quadratic coefficient of \cref{ch21:lem:wilson-local-algebra}. For $0<\eta<3/2$ we also write
\[
 \Hnorm{\eta}{\delta}(f)=\Xnorm{\eta}{\delta}(P_\cdot^\delta f)
 =\sup_{0\le t\le T}\bigl\{(t+\delta^2)^{\eta/2}\norm{P_t^\delta f}_\infty+(t+\delta^2)^{(\eta+1)/2}\norm{D_\delta P_t^\delta f}_\infty\bigr\};
\]
for $0<\eta<1-\alpha$ this is the norm of \cref{ch01:def:enhancement}. Finally,
\[
 \mathcal Q_\delta(u,v)(t)=\int_0^tP_{t-s}^\delta\mathcal N_\delta(u(s),v(s))\,ds,\qquad
 \mathcal B_\delta(u,v)=\mathcal Q_\delta(u,v)+\mathcal Q_\delta(v,u),
\]
where $\mathcal N_\delta$ is the ordered quadratic coefficient of the damped Wilson flow on the lattice of mesh $\delta$; it is not symmetric, and we always keep the order of its arguments.

\paragraph{Constants.}
Unless stated otherwise, constants $C$, $C_J$, and $C_{J,q}$ depend only on $L$, $T$, $M$, $J$, the fixed analytic domains and the distances between them, the bounds on the absolute Taylor coefficients of the reconstruction maps, the interpolation function of the cardinal interpolation, the exponents, and the indicated derivative orders. They do not depend on the lattice side, on $K$, on the number of preceding averaging steps, on the coarser field, on the coupling below $g_*$, or on the refinement ratio $a/\delta$. The constants of maximal inequalities proved with the fluctuation cutoff (\cref{ch23:lem:input-maxima}) may in addition depend on the fixed $\gamma$, $n$, and the prescription of the cutoff radii; the covering and chaining bounds of \cref{ch23:lem:coefficient-cover,ch23:lem:coefficient-chaining} have no such dependence. Among the constants of this section, only the bound $C_{\mathrm{CP}}$ on finitely many derivatives of the zero-fluctuation reconstruction (see the proof of \cref{ch23:lem:four-piece-increment}) is chosen before $J$; all other bounds are fixed-$J$ bounds. All estimates concern the whole torus.

\subsection{The conditional law and the Taylor coefficients}

The first lemma identifies the conditional law of the fluctuation variables of one step and records the coefficient bounds used in all later estimates. Its proof mostly verifies the hypotheses of earlier results; the new ingredient is the passage from absolute coefficient bounds on a larger domain to derivative bounds, without loss in the volume-normalized column sums.

\begin{lemma}\label{ch23:lem:kernel-reserve}
Assume the setting of \cref{ch23:sec:setup}. For every $K\ge0$ and $1\le j\le K$, the conditional law of $w_j$ given $\mathcal F_{j-1}$ is the normalized density $Z_{j,\theta}^{-1}e^{-V_{j,\theta}(w)}\,dw$ on $\Omega_j$, where $\theta=\theta_{j-1}$, the potential $V_{j,\theta}$ is smooth on a neighborhood of the closed product $\Omega_j$, and
\[
 D_w^2V_{j,\theta}\ge\tfrac12I\qquad\text{on }\Omega_j.
\]
This density and the normalized fluctuation coordinates are the same before and after the change to the reconstruction maps $\RepMap$ at a fixed coarser field. For each base point $w_*=0$ or $w_*=m_\theta$, the normalized tensors $g_j^{-1}D_w\mathscr R_j(\theta,w_*)$ and $(2g_j^2)^{-1}D_w^2\mathscr R_j(\theta,w_*)$ have uniformly bounded absolute output row sums and volume-normalized input column sums for every choice of fixed input, on common nested domains in the unscaled coarser field and the coupling-scaled fluctuation inputs $q_{j,i}=g_{j,i}w_i$. On a smaller domain these bounds extend to every fixed-order mixed derivative in the unscaled coarser field and the $q$ coordinates, with a constant depending on the order. These assertions are uniform in the lattice side and in the number of preceding averaging steps, at fixed $M$, $J$, and domains.
\end{lemma}

\begin{proof}
At step $j$, the coarser lattice has side $m_j=nB^{j-1}\ge4$, the number of preceding averaging steps is $\mathfrak d_j=J(K-j)$, and $t_j^2=\gamma/(Mm_j)$. By \cref{ch12:lem:backward-law}, the coarser field lies in the small-link domain $\SmallChart{r}$. At every intermediate scale the cutoff radius is exactly $p_j=A_{\mathrm w}\log(1/t_j)$. The common upper bound $g_*$ includes the smallness conditions of \cref{ch10:thm:complete-white-law,ch10:thm:actual-means-and-scores}. With $p=p_j$ and $t=t_j$, we have in particular
\begin{equation}\label{ch23:eq:implemented-gates}
 Ctp<1,\qquad
 \frac{C[tp+t^2(1+E_*)]}{(1-Ctp)^3}\le\frac12,
 \qquad tp^3\le c_* .
\end{equation}
Here $E_*$ is the upper bound on the weighted analytic coefficient norm of the effective interaction in \cref{ch10:thm:complete-white-law}, and $C$ and $c_*$ are constants of that theorem and of \cref{ch10:thm:actual-means-and-scores}. Since $p(t)=A_{\mathrm w}\log(1/t)$ and $t[\log(1/t)]^k\to0$ as $t\to0$ for each fixed $k$, we may choose $g_*$ to satisfy \eqref{ch23:eq:implemented-gates} before $K$, $j$, or any sample is chosen. The domain conditions on the product $\Omega_j$, and the positive distances from the analytic images to the boundaries of their domains, are the common-domain hypotheses preserved in \cref{ch12:thm:replacement-family}.

All hypotheses of \cref{ch10:thm:complete-white-law} hold at this coarser side, number of averaging steps, coarser field, and product $\Omega_j$. That theorem gives the potential, its smooth extension to a neighborhood, and the lower bound $I/2$ on its Hessian; the integration domain is $\Omega_j$ itself, not a larger enclosing product domain. By the last sentence of part~(1) of \cref{ch10:thm:complete-white-law} and by \cref{ch12:lem:backward-law}, this law is the conditional law of $w_j$ under $\nu_K$, since the factors that depend only on the coarser field cancel. By \cref{ch12:thm:representative-prefixes}, the reconstruction maps preserve, at this coarser field, the normalized fluctuation coordinates, the balls, the action, the Haar disintegration density, the triangular determinant, the input effective interaction produced by the finer-scale integrations, the normalizer, and the conditional fluctuation kernel. Two equal positive normalized densities have potentials that differ by a constant depending only on the coarser field. Fixing that constant, we obtain the same $V_{j,\theta}$, and hence the same Hessian, after the change of representatives. In particular, we never transport a Hessian through a nonlinear change of the fluctuation variables. The auxiliary integral of \cref{ch11:thm:deep-buffer-law} over larger domains does not enter, because the coarser field lies in $\SmallChart{r}$.

For the analytic assertion, we use the norm of \cref{ch12:thm:replacement-family} on the absolute joint Taylor coefficients, including its volume-normalized column sums, rather than a bound on the values of a holomorphic map. The products of coarser fields and coupling-scaled inputs occurring here lie in the inner domain $\mathscr D_{\mathrm{in}}$ of that theorem, at a positive distance from its boundary, and the absolute coefficient norm is bounded uniformly on $\mathscr D_{\mathrm{in}}$. We choose an evaluation polydisc and a larger polydisc,
\[
 \mathscr P_-\Subset\mathscr P_+\Subset\mathscr D_{\mathrm{in}},
 \qquad \eta_\lambda=\operatorname{rad}_\lambda(\mathscr P_+)-\operatorname{rad}_\lambda(\mathscr P_-)>0.
\]
They may be centered at any point of evaluation, with gaps bounded below by fixed fractions of the distance to the boundary of $\mathscr D_{\mathrm{in}}$; inscribing coordinate polydiscs in the product balls needs only a fixed change of color coordinates. The nested domains of \cref{ch12:thm:replacement-family} give these gaps uniformly, and nothing depends on a modulus of convergence or on the size of the lattice. The coupling-scaled images $(g_{j,i}w_i)_i$ of every point of $\Omega_j$, of the point $w=0$, and of the conditional mean $m_\theta$ lie in such an evaluation polydisc, because the mean of a probability measure on a ball lies in that ball.

Differentiating the absolute joint series term by term and evaluating it on $\mathscr P_-$ introduces the factorial of the derivative order and inverse powers of the gaps. These operations preserve the column sum with a fixed input, because all other inputs, including the output, are already summed in that column sum. Equivalently, one may apply the Cauchy integral formula on $\mathscr P_+$ to the coefficients, in these finite-dimensional row and column norms. We obtain uniform bounds for the first, second, and every fixed higher derivative. A derivative in a fluctuation variable of intermediate scale $i$ introduces the factor $g_{j,i}$, and the ratios $g_{j,i}/g_j$ and the ratios of cell volumes are bounded by constants depending only on $M$ and $J$. Dividing the first and second derivatives in $w$ by $g_j$ and $2g_j^2$, respectively, gives the normalized tensors asserted in this lemma, including their volume-normalized column sums. These are the tensors used in the two Taylor expansions of \cref{ch23:lem:four-piece-increment} below. All constants in this argument are fixed-$J$ constants; the constant $C_{\mathrm{CP}}$ chosen before $J$ is not enlarged.
\end{proof}

\subsection{The exact decomposition}

\Cref{ch23:tab:four-terms} lists the four terms of the increment of the heat evolution; their formulas are in the next lemma.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llll@{}}
\toprule
Term & Field before heat evolution $P_\cdot^\delta$ & Conditional mean & Treated in\\
\midrule
$s_j$ & $I_{a_j}(g_j/a_j)E_\theta\zeta_j$, linear in $\zeta_j$ & zero & \cref{ch23:thm:fresh-and-mixed-rows}\\
$z_j$ & $I_{a_j}Z_j$, nonlinear in $\zeta_j$ & zero & \cref{ch23:thm:centered-residual}\\
$r_j$ & $H^{-1}(I_{a_j}\mathsf P_j-I_H\mathsf E_H)\theta_{j-1}$ & predictable & \cref{ch24:lem:signed-heat-defect}\\
$u_j$ & $I_{a_j}U_j^0$, nonlinear classical part plus mean & predictable & \cref{ch24:thm:full-smoother-return}\\
\bottomrule
\end{tabular}
\caption{The four terms of the increment $d_j=x_j-x_{j-1}$ in \cref{ch23:lem:four-piece-increment}.}
\label{ch23:tab:four-terms}
\end{table}

The classical part uses the zero-fluctuation reconstruction $C_j=a_j^{-1}\mathscr R_j(\theta_{j-1},0)$, which is a minimizing reconstruction and not a conditional mean. Its linearization $\mathsf P_j$ maps a lattice potential on the coarser lattice, of mesh $H=a_{j-1}$, to a lattice potential on the lattice of mesh $a_j$. The interpolation defect compares this linearization, interpolated from mesh $a_j$, with the coarser field interpolated directly from its own lattice; the two interpolations are applied on their own lattices before they are subtracted. In the notation of \cref{ch25:lem:ordered-product-inventory}, $C_j=a_j^{-1}\widehat P_j(\theta_{j-1})$ and $\mathsf P_j=B\widehat L_j$, so the linearized reconstruction is $H^{-1}\mathsf P_j\theta_{j-1}=a_j^{-1}\widehat L_j\theta_{j-1}$.

\begin{lemma}\label{ch23:lem:four-piece-increment}
Assume the setting of \cref{ch23:sec:setup}, and fix $K\ge0$.
\begin{enumerate}
\item For every $1\le j\le K$, conditional on $\mathcal F_{j-1}$, the law of $w_j$ is the conditional fluctuation kernel $\mu_{\mathfrak d_j,\theta_{j-1}}$ on the product $\Omega_j$, with $\mathfrak d_j=J(K-j)$, including all Haar disintegration densities, determinants, input effective interactions, and indicators. For this fixed coupling and coarse side, $p_j\le C_\gamma(1+j)$. Every estimate below for a single kernel holds uniformly for any number $\mathfrak d\ge0$ of preceding averaging steps, on the same domains; the conditioned Wilson measure uses $\mathfrak d=\mathfrak d_j$.
\item Write the Taylor expansion of the reconstruction at the conditional mean as
\begin{equation}\label{ch23:eq:taylor-at-mean}
 \mathscr R_j(\theta,m_\theta+\zeta)
 =\mathscr R_j(\theta,m_\theta)+g_jE_\theta\zeta+g_j^2\mathsf B_\theta(\zeta,\zeta)+R_\theta(\zeta),
\end{equation}
where the ratios of the intermediate couplings to $g_j$ are included in $E_\theta$ and $\mathsf B_\theta$. Let $C_j=a_j^{-1}\mathscr R_j(\theta_{j-1},0)$ and $m_j^{\mathrm{ph}}=\E(A_j-C_j\mid\mathcal F_{j-1})$. With $H=a_{j-1}=Ba_j$, the zero-fluctuation reconstruction has the exact expansion
\begin{equation}\label{ch23:eq:center-expansion}
 C_j(\theta)=H^{-1}\bigl\{\mathsf P_j\theta+\overline{\mathsf Q}_j(\theta,\theta)+\overline{\mathsf R}_j(\theta)\bigr\},
\end{equation}
where $\mathsf P_j$ is linear, $\overline{\mathsf Q}_j$ is quadratic, and $\overline{\mathsf R}_j$ is the remainder. Let $\mathsf E_H$ be the identity map of arrays on the lattice of mesh $H$, and set
\begin{equation}\label{ch23:eq:four-terms}
 \begin{split}
 x_j&=P_\cdot^\delta I_{a_j}A_j,\qquad d_j=x_j-x_{j-1},\\
 s_j&=(g_j/a_j)P_\cdot^\delta I_{a_j}E_\theta\zeta_j,\\
 Z_j&=A_j-\E(A_j\mid\mathcal F_{j-1})-(g_j/a_j)E_\theta\zeta_j,\qquad
 z_j=P_\cdot^\delta I_{a_j}Z_j,\\
 r_j&=H^{-1}P_\cdot^\delta(I_{a_j}\mathsf P_j-I_H\mathsf E_H)\theta_{j-1},\\
 U_j^0&=H^{-1}\bigl\{\overline{\mathsf Q}_j(\theta_{j-1},\theta_{j-1})+\overline{\mathsf R}_j(\theta_{j-1})\bigr\}+m_j^{\mathrm{ph}},\qquad
 u_j=P_\cdot^\delta I_{a_j}U_j^0,
 \end{split}
\end{equation}
with $\theta=\theta_{j-1}$ in $E_\theta$. Then
\begin{equation}\label{ch23:eq:four-term-identity}
 d_j=s_j+z_j+r_j+u_j.
\end{equation}
The terms $s_j$ and $z_j$ have conditional mean zero given $\mathcal F_{j-1}$, while $r_j$ and $u_j$ are $\mathcal F_{j-1}$-measurable; neither of the latter is recentered. With $y_j=\mathcal Q_\delta(x_j,x_j)$, for every $1\le k\le l\le K$,
\begin{equation}\label{ch23:eq:quadratic-telescope}
 y_l-y_{k-1}=\sum_{j=k}^l\bigl\{\mathcal B_\delta(x_{j-1},d_j)+\mathcal Q_\delta(d_j,d_j)\bigr\}.
\end{equation}
Inserting \eqref{ch23:eq:four-term-identity} expresses the right side through the four mixed terms $\mathcal B_\delta(x_{j-1},v)$, $v\in\{s_j,z_j,r_j,u_j\}$, and the sixteen ordered products $\mathcal Q_\delta(v,v')$, $v,v'\in\{s_j,z_j,r_j,u_j\}$; equivalently, through the nine ordered products of $s_j$, $z_j$, and $r_j+u_j$. All these identities are finite and exact, uniformly in $K$, $\mathfrak d_j$, and $\theta_{j-1}$.
\item There is also an expansion at $w=0$. Set
\[
 E_\theta^{(0)}=g_j^{-1}D_w\mathscr R_j(\theta,0),\qquad
 \mathsf B_\theta^{(0)}=(2g_j^2)^{-1}D_w^2\mathscr R_j(\theta,0),
\]
define $s_j^{(0)}$ as $s_j$ with $E_\theta$ replaced by $E_\theta^{(0)}$, and define $Z_j^{(0)}$ and $z_j^{(0)}$ by the same centered subtraction. Then \eqref{ch23:eq:four-term-identity} and \eqref{ch23:eq:quadratic-telescope} hold with $s_j^{(0)}$, $z_j^{(0)}$ in place of $s_j$, $z_j$, and with $r_j$, $u_j$ unchanged. Define $\widetilde R_\theta$ by
\begin{equation}\label{ch23:eq:taylor-at-zero}
 \mathscr R_j(\theta,m_\theta+\zeta)-\mathscr R_j(\theta,m_\theta)
 =g_jE_\theta^{(0)}\zeta+g_j^2\mathsf B_\theta^{(0)}(\zeta,\zeta)+\widetilde R_\theta(\zeta).
\end{equation}
Then $\norm{\widetilde R_\theta}_\infty\le C_Jg_j^3p_j^3$ on $\Omega_j$. \Cref{ch23:thm:fresh-and-mixed-rows,ch23:thm:centered-residual,ch23:thm:fresh-square} hold for either expansion, with $E_\theta$, $\mathsf B_\theta$, $R_\theta$ replaced consistently by $E_\theta^{(0)}$, $\mathsf B_\theta^{(0)}$, $\widetilde R_\theta$ in the second. This is a second decomposition of the same sample, under the same law.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof consists of exact computations, apart from two estimates: the deterministic bound on the coarser fields in Step 2, which is used throughout the section, and the bound on $\widetilde R_\theta$ in Step 7.

\paragraph{Step 1: the conditional law.}
The disintegration of \cref{ch12:lem:backward-law} applies with coarse mesh $L/n$, total number $K$ of renormalization group steps, and the reconstruction maps $\RepMap$, whose gauge transformations depend only on the coarser field. Every restriction imposed by the small-field event at coarser scales is measurable with respect to the coarser field and therefore cancels in the normalized conditional law of the finer variables. This proves the assertion about the law of $w_j$ given $\mathcal F_{j-1}$, which is a statement about the joint law of all variables under $\nu_K$. Every cutoff radius in this step equals $p_j=A_{\mathrm w}\log(1/t_j)$. Since $t_j=M^{(J-1)/2}g_3\sqrt{L/n}\,B^{-j/2}$, this common radius satisfies $p_j\le C_{\gamma,n,M,J}(1+j)$.

\paragraph{Step 2: a deterministic bound on the coarser fields.}
Let $C_{\mathrm{rec},J}$ be the fixed-$J$ bound on the absolute row sums of the derivative of one reconstruction step in the coupling-scaled inputs. Step~1 of the proof of \cref{ch14:lem:backward-caps-and-means} verifies the linear amplitude hypothesis of \cref{ch12:lem:backward-law}, using the zero-fluctuation value bound and the free-input derivative bound of \cref{ch12:thm:replacement-family}. Hence
\[
 \norm{\theta_j}_\infty\le a_{\mathrm{cap}}\norm{\theta_{j-1}}_\infty+C_{\mathrm{rec},J}t_jp_j,
 \qquad a_{\mathrm{cap}}=C_{\mathrm{CP}}/B,\qquad a_{\mathrm{cap}}\sqrt B<1.
\]
Here $C_{\mathrm{CP}}$ bounds finitely many derivatives of the zero-fluctuation reconstruction and is chosen before $J$. We iterate this recursion, using $p_i\le p_j$ for $i\le j$ and $t_i=M^{(J-1)/2}g_3\sqrt{a_j}\,B^{(j-i)/2}$, and obtain
\begin{equation}\label{ch23:eq:coarser-field-bound}
 \norm{\theta_j}_\infty\le ra_{\mathrm{cap}}^j
 +M^{(J-1)/2}C_{\mathrm{rec},J}g_3\sqrt{a_j}\,p_j\sum_{h=0}^{j-1}(a_{\mathrm{cap}}\sqrt B)^h
 \le ra_{\mathrm{cap}}^j+C_{\mathrm{cap},J}g_3\sqrt{a_j}\,p_j,
\end{equation}
where $r$ is the radius of $\SmallChart{r}$ and $C_{\mathrm{cap},J}\ge M^{(J-1)/2}C_{\mathrm{rec},J}/(1-a_{\mathrm{cap}}\sqrt B)$ is a separate constant. A constant $C_J$ in a deterministic bound on the coarser fields below may include $C_{\mathrm{cap},J}$; it is never used to enlarge $C_{\mathrm{CP}}$ or to change $J$. The conditional fluctuation kernel and the coefficient bounds used in the Taylor expansions below are verified in \cref{ch23:lem:kernel-reserve}.

\paragraph{Step 3: the expansion at the conditional mean.}
By convexity, the product of balls contains the coordinatewise mean $m_\theta$ and the segment $m_\theta+v\zeta$, $0\le v\le1$. We repeat the Taylor argument of \cref{ch10:thm:actual-means-and-scores}(5) for the replacement reconstruction $\mathscr R_j$, using the derivative bounds on the common domain supplied by \cref{ch23:lem:kernel-reserve}, including the ratios between intermediate scales. The conditional law is unchanged, but the reconstruction function need not be the one appearing in that theorem. With
\[
 E_\theta=g_j^{-1}D_w\mathscr R_j(\theta,m_\theta),\qquad
 \mathsf B_\theta=(2g_j^2)^{-1}D_w^2\mathscr R_j(\theta,m_\theta),
\]
Taylor's formula gives \eqref{ch23:eq:taylor-at-mean} exactly, with
\begin{equation}\label{ch23:eq:taylor-remainder}
 R_\theta(\zeta)=\frac12\int_0^1(1-v)^2D_w^3\mathscr R_j(\theta,m_\theta+v\zeta)[\zeta,\zeta,\zeta]\,dv,
 \qquad \norm{R_\theta}_\infty\le C_Jg_j^3p_j^3.
\end{equation}
The derivatives here are taken in the normalized fluctuation variables. Writing an increment of the coupling-scaled input $q_{j,i}$ as $g_{j,i}w_i$ contributes its own factor $g_{j,i}$ at each input, and all ratios $g_{j,i}/g_j$ lie in an interval depending only on $M$ and $J$. This accounts for the normalization of both tensors.

\paragraph{Step 4: the expansion of the zero-fluctuation reconstruction.}
We define $\overline{\mathsf A}_j(\theta)=B\mathscr R_j(\theta,0)$, $\mathsf P_j=D\overline{\mathsf A}_j(0)$, and $\overline{\mathsf Q}_j=D^2\overline{\mathsf A}_j(0)/2$, and let $\overline{\mathsf R}_j$ be what remains after subtracting these two terms from $\overline{\mathsf A}_j$. We have $\overline{\mathsf A}_j(0)=0$, because the zero-fluctuation reconstruction of the identity is the identity. Since $Ba_j=H$, we have $a_j^{-1}\mathscr R_j(\theta,0)=H^{-1}\overline{\mathsf A}_j(\theta)$, which is \eqref{ch23:eq:center-expansion}.

\paragraph{Step 5: the four terms.}
By the definitions of $C_j$, $m_j^{\mathrm{ph}}$, and $Z_j$,
\[
 A_j=C_j+m_j^{\mathrm{ph}}+(g_j/a_j)E_\theta\zeta_j+Z_j.
\]
We apply $I_{a_j}$ to this identity, subtract $I_HA_{j-1}=H^{-1}I_H\mathsf E_H\theta_{j-1}$, and apply $P_t^\delta$. By \eqref{ch23:eq:center-expansion}, the linear part of $C_j$ and the coarser field combine to $H^{-1}P_t^\delta(I_{a_j}\mathsf P_j-I_H\mathsf E_H)\theta_{j-1}=r_j(t)$. The remaining predictable terms are $u_j$, which proves \eqref{ch23:eq:four-term-identity}. Since $\E_\theta\zeta_j=0$, the definitions imply that $\E_\theta s_j=\E_\theta z_j=0$, while $r_j$ and $u_j$ depend only on $\theta_{j-1}$. The conditional mean correction $m_j^{\mathrm{ph}}$, which is in general not zero, has not been removed.

\paragraph{Step 6: the quadratic telescope.}
For any bilinear map $\mathcal Q$ and any $x$, $d$,
\[
 \mathcal Q(x+d,x+d)-\mathcal Q(x,x)=\mathcal Q(x,d)+\mathcal Q(d,x)+\mathcal Q(d,d).
\]
We apply this identity to $\mathcal Q_\delta$ on the lattice of mesh $\delta$, with $x=x_{j-1}$ and $d=d_j$, and sum from $j=k$ to $j=l$. This is \eqref{ch23:eq:quadratic-telescope}. Inserting $d_j=\sum_{v\in\{s_j,z_j,r_j,u_j\}}v$, we obtain $\mathcal B_\delta(x_{j-1},d_j)=\sum_v\mathcal B_\delta(x_{j-1},v)$ and $\mathcal Q_\delta(d_j,d_j)=\sum_{v,v'}\mathcal Q_\delta(v,v')$, which are the four mixed terms and the sixteen ordered products. Combining $r_j+u_j$ gives the nine ordered products.

\paragraph{Step 7: the expansion at zero.}
We derive the second expansion from an exact Taylor computation; we do not assume that $m_\theta=0$. At $w=0$ we have
\[
 \mathscr R_j(\theta,v)=\mathscr R_j(\theta,0)+g_jE_\theta^{(0)}v+g_j^2\mathsf B_\theta^{(0)}(v,v)+R_\theta^{(0)}(v).
\]
By \cref{ch23:lem:kernel-reserve}, the third directional derivative is bounded, and we obtain $\norm{R_\theta^{(0)}(v)}_\infty\le C_Jg_j^3\norm v_\infty^3$. One may also obtain this bound directly from the one-variable Cauchy formula for the bounded reconstruction along the line through $0$ and $v$, written in the coupling-scaled inputs $(g_{j,i}v_i)_i$; the radius available on that line is the distance to the boundary of the domain of these inputs divided by the supremum norm of the direction. By convexity, the segments from $0$ to the points used here lie in the product. We subtract the expansions at $v=m_\theta+\zeta$ and at $v=m_\theta$ and obtain
\[
 \widetilde R_\theta(\zeta)
 =g_j^2\bigl\{\mathsf B_\theta^{(0)}(m_\theta,\zeta)+\mathsf B_\theta^{(0)}(\zeta,m_\theta)\bigr\}
 +R_\theta^{(0)}(m_\theta+\zeta)-R_\theta^{(0)}(m_\theta).
\]
The bilinear form $\mathsf B_\theta^{(0)}$ is bounded in the supremum norm, by polarization of the same directional Taylor formula. Together with the bound $\norm{m_\theta}_\infty\le C_Jt_j\norm\theta_\infty$ of \cref{ch10:thm:actual-means-and-scores}, this bounds the first term by $C_Jg_j^2t_j\norm\theta_\infty p_j$. Since $\theta$ lies in a fixed ball, $t_j/g_j$ is fixed, and $p_j\ge1$, this is at most $C_Jg_j^3p_j^3$. The two remainders $R_\theta^{(0)}$ obey the same bound. We define $z_j^{(0)}$ by the centered subtraction; the algebra of Steps 5 and 6 then applies with $r_j$ and $u_j$ unchanged. The row and column bounds and the Cauchy argument below are made on the common coefficient domain of \cref{ch23:lem:kernel-reserve}, so they apply at either base point $w=m_\theta$ or $w=0$. This completes the proof.
\end{proof}

\begin{remark}\label{ch23:rem:base-point}
In this section $s_j$ and $z_j$ always denote the terms of the expansion \eqref{ch23:eq:taylor-at-mean} at the conditional mean, whose linear coefficient is $E_\theta=g_j^{-1}D_w\mathscr R_j(\theta,m_\theta)$; the terms of the expansion at $w=0$, with linear coefficient $E_\theta^{(0)}=g_j^{-1}D_w\mathscr R_j(\theta,0)$, are written $s_j^{(0)}$ and $z_j^{(0)}$. Both pairs use the same centered vector $\zeta_j=w_j-m_\theta$, and
\[
 s_j+z_j=s_j^{(0)}+z_j^{(0)}=P_\cdot^\delta I_{a_j}\bigl(A_j-\E(A_j\mid\mathcal F_{j-1})\bigr),
\]
so the decomposition \eqref{ch23:eq:four-term-identity} and the terms $r_j$ and $u_j$ are the same in both conventions. \Cref{ch25:chapter} uses the expansion at $w=0$: its terms $s_j$ and $z_j$ are the terms $s_j^{(0)}$ and $z_j^{(0)}$ of this section. By part (3) of \cref{ch23:lem:four-piece-increment}, \cref{ch23:thm:fresh-and-mixed-rows,ch23:thm:centered-residual,ch23:thm:fresh-square} hold for these terms as stated.
\end{remark}

\section{Deterministic estimates for heat kernels and coefficients}\label{ch23:sec:deterministic}

\paragraph{Standing conventions.}
In this section and the next, $a=a_j$ for some $1\le j\le K$, $H=Ba=a_{j-1}$, and $\delta=a_K$. Then $0<\delta\le a\le L/4$, and $a/\delta=B^{K-j}$ and $H/\delta=B^{K-j+1}$ are integers. We fix $1/2<\alpha<2/3$ and set
\[
 \beta=\alpha-1/2,\qquad p_\alpha=(\alpha+1)/2,\qquad \Lambda_a=\log(2+L/a),
\]
where $\Lambda_a$ is the logarithmic lattice-size factor, written $\Lambda_{a_j}=\ell_j$ in \cref{ch14:chapter}; it is unrelated to the normalization constant $\Lambda$. For $q>0$ and $0\le t\le T$, we also set
\begin{equation}\label{ch23:eq:convolution-profile}
 I_q^a(t)=\int_0^t(s+a^2)^{-p_\alpha}(t-s+a^2)^{-q}\,ds.
\end{equation}
For a heat path $B(t)=P_t^\delta b$ on the lattice of mesh $\delta$ we write
\begin{equation}\label{ch23:eq:background-radius}
 \mathsf R_a(B)=\sup_{0\le t\le T}\bigl\{(t+a^2)^{\alpha/2}\norm{B(t)}_\infty+(t+a^2)^{(\alpha+1)/2}\norm{D_\delta B(t)}_\infty\bigr\}
\end{equation}
for its radius at scale $a$; it is the norm $\Xnorm{\alpha}{\delta}(B)$ with $\delta^2$ replaced by $a^2$ in the weights.

Let $f(t,x)$ be a field on $[0,T]\times\Lat{N}$ whose components are linear functions of a vector of counting inputs, with deterministic coefficients. Its \emph{value row} at $(t,x)$ is the coefficient vector of a scalar component of $f(t,x)$, and its \emph{first-difference rows} are those of the components of $D_\delta f(t,x)$. For a field whose components are quadratic forms, rows are replaced by the symmetric coefficient matrices, measured in Hilbert--Schmidt and operator norm. Given exponents $(\kappa_0,\kappa_1)$, the \emph{weighted coefficient bound} of $f$ is
\[
 \sup_{0\le t\le T}\sup_x\max\bigl\{(t+\delta^2)^{\kappa_0}\norm{\text{value row}},\ (t+\delta^2)^{\kappa_1}\norm{\text{first-difference row}}\bigr\}.
\]
We use $(\kappa_0,\kappa_1)=(\eta/2,(\eta+1)/2)$ for the norms $\Xnorm{\eta}{\delta}$ and $\Hnorm{\eta}{\delta}$, and $(\kappa_0,\kappa_1)=(\beta,\alpha)$ for the norm $\Ynorm{\alpha}{\delta}$. A bound by $S$ for the weighted coefficient bound means that every scalar component of the weighted value and first difference, evaluated at a fixed point $(t,x)$, is a linear (or quadratic) form in the inputs with coefficient norm at most $S$.

\subsection{The periodic heat kernel}

We write $P_t^\delta f(x)=\delta^3\sum_yp_t^\delta(x,y)f(y)$, so that $p_t^\delta(x,\cdot)$ is the heat kernel relative to the physical measure $\delta^3\sum_y$, and we let $\norm\cdot_1$, $\norm\cdot_2$ be the norms of $L^1_\delta$ and $L^2_\delta$.

\begin{lemma}\label{ch23:lem:physical-heat}
For every fixed integer $q\ge0$ and $0\le t\le T$,
\begin{align*}
 \norm{D_\delta^qp_t^\delta(x,\cdot)}_1&\le C_q(t+\delta^2)^{-q/2},\\
 \norm{D_\delta^qp_t^\delta(x,\cdot)}_2&\le C_q(t+\delta^2)^{-3/4-q/2},\\
 \norm{D_\delta^qp_t^\delta(x,\cdot)}_\infty&\le C_q(t+\delta^2)^{-(3+q)/2}.
\end{align*}
The kernel is nonnegative and has physical mass one. Fixed translations and adjoint differences obey the same estimates, with the same dependence of the constants.
\end{lemma}

\begin{proof}
We write $\Delta_\delta=\delta^{-2}\sum_i(T_i+T_i^{-1}-2)$, where $T_i$ is the translation by $\delta e_i$. The exponential series of the positive part $\delta^{-2}\sum_i(T_i+T_i^{-1})$, multiplied by $e^{-6t/\delta^2}$, is a convolution with nonnegative coefficients whose sum is one. At $t=0$ its density is $\delta^{-3}\one_{x=y}$. For $t\le\delta^2$, contraction and the finite difference stencil give the three bounds, since $(t+\delta^2)\asymp\delta^2$ there.

We give the details for the $L^1$ bound on differences at longer times. On $\Z$, at dimensionless time $v=t/\delta^2\ge1$, the Fourier multiplier of the $q$th unscaled forward difference of the random walk kernel is
\[
 f_{v,q}(\xi)=(e^{i\xi}-1)^qe^{-4v\sin^2(\xi/2)},\qquad -\pi\le\xi\le\pi.
\]
Backward differences change only a factor of modulus one. Since $\sin^2(\xi/2)\ge c\xi^2$ on this interval, bounding each derivative of a factor and substituting $z=\sqrt v\,\xi$, we find
\[
 \int\abs{f_{v,q}}^2\,d\xi\le C_qv^{-q-1/2},\qquad
 \int\abs{\partial_\xi f_{v,q}}^2\,d\xi\le C_qv^{-q+1/2}.
\]
For $q=0$ only the derivative of the exponential occurs in the second integral, and its size is $Cv\abs\xi e^{-cv\xi^2}$; for $q\ge1$ the other term is $C_q\abs\xi^{q-1}e^{-cv\xi^2}$, and both integrals have the displayed powers. By Parseval's identity, the difference kernel $h_{v,q}(m)$ satisfies
\[
 \sum_m(1+m^2/v)\abs{h_{v,q}(m)}^2\le C_qv^{-q-1/2}.
\]
Using the Cauchy--Schwarz inequality with weights $1+m^2/v$, together with $\sum_m(1+m^2/v)^{-1}\le C\sqrt v$, we obtain $\sum_m\abs{h_{v,q}(m)}\le C_qv^{-q/2}$. Taking products over the three coordinates, we obtain this bound for every difference in several directions on $\Z^3$. Periodization does not increase the absolute sum, and rescaling each difference by $\delta^{-1}$ gives the physical $L^1$ estimate.

The remaining estimates on the finite torus follow from the finite Fourier sum. Frequencies $k$ in the principal cube satisfy $\omega_\delta(k)=4\delta^{-2}\sum_i\sin^2(\pi\delta k_i/L)\ge c\abs k^2/L^2$, and the multiplier of a difference of order $q$ is bounded by $C_q(\abs k/L)^q$. Grouping the integer frequencies in unit shells $m\le\abs k<m+1$, each of which contains at most $C(m+1)^2$ points, and comparing the decreasing Gaussian tails with integrals after splitting at $m=L/\sqrt t$, we obtain
\[
 L^{-3}\sum_k(\abs k/L)^qe^{-ct\abs k^2/L^2}\le C_qt^{-(3+q)/2}+\one_{q=0}L^{-3}.
\]
This bounds the absolute Fourier sum, and hence the $L^\infty$ norm. Parseval's identity with order $2q$ and time $2t$ gives the square of the $L^2$ bound. When $q=0$, the constant Fourier mode contributes $L^{-3}$ to that square; since $t\le T$, it is absorbed into the stated estimate with a constant depending on $T/L^2$. Differences annihilate the constant mode when $q>0$.
\end{proof}

\subsection{Coefficient tensors}

\begin{lemma}\label{ch23:lem:pair-schur}
Suppose a tensor $b_{y;\lambda\mu}$, with $y$ on the lattice of mesh $a$ and $\lambda,\mu$ fluctuation coordinates of cell volumes $v_\lambda,v_\mu$, satisfies
\[
 \sup_y\sum_{\lambda,\mu}\abs{b_{y;\lambda\mu}}\le C_J,
 \qquad
 \sup_\lambda\frac{a^3}{v_\lambda}\sum_{y,\mu}\abs{b_{y;\lambda\mu}}\le C_J,
 \qquad v_\lambda/a^3\le C_J,
\]
and the same column estimate with the roles of the two inputs interchanged. Set $F_t=P_t^\delta I_ab$, regarding the ordered pair $(\lambda,\mu)$ as one counting input. Then, for every fixed integer $q\ge0$,
\begin{gather*}
 \norm{D_\delta^qF_t}_{\ell^2(\lambda,\mu)\to L_\delta^2}\le C_{J,q}a^{3/2}(t+a^2)^{-q/2},\\
 \sup_x\norm{D_\delta^qF_t(x,\cdot,\cdot)}_2\le C_{J,q}a^{3/2}(t+a^2)^{-3/4-q/2}.
\end{gather*}
Symmetrizing a scalar coefficient matrix increases neither its Hilbert--Schmidt norm nor the displayed bound for its operator norm. The same heat argument, for one input, applies to $E_\theta$.
\end{lemma}

\begin{proof}
By the column hypothesis and $v_\lambda/a^3\le C_J$, we have
\[
 \sup_{\lambda,\mu}\sum_y\abs{b_{y;\lambda\mu}}\le\sup_\lambda\sum_{y,\mu'}\abs{b_{y;\lambda\mu'}}\le C_J.
\]
In other words, the column of a pair is bounded, because the column sum with one input fixed already sums over the other input. For any array $h$ indexed by pairs, the Cauchy--Schwarz inequality with weights $\abs{b_{y;\lambda\mu}}$ implies that
\[
 \sum_y\Bigl\lvert\sum_{\lambda,\mu}b_{y;\lambda\mu}h_{\lambda\mu}\Bigr\rvert^2
 \le\Bigl(\sup_y\sum_{\lambda,\mu}\abs{b_{y;\lambda\mu}}\Bigr)\Bigl(\sup_{\lambda,\mu}\sum_y\abs{b_{y;\lambda\mu}}\Bigr)\sum_{\lambda,\mu}\abs{h_{\lambda\mu}}^2.
\]
Multiplying by $a^3$, we obtain the physical operator factor $a^{3/2}$. By \cref{ch13:lem:cardinal-columns}, the cardinal weights are nonnegative, their row sums are one, and their column sums, weighted by the output cell volume, are $a^3$. By Jensen's inequality, $I_a:L_a^2\to L_\delta^2$ has norm at most one. The absolute rows and columns of its differences are bounded by $C_qa^{-q}$ times those of $I_a$, because each column is a smooth bump at scale $a$.

For $t\le a^2$, we commute the differences through the heat semigroup. The absolute row is then $C_{J,q}a^{-q}$, the absolute column, weighted by the output cell volume, is $C_{J,q}a^{3-q}$, and the heat semigroup preserves these bounds. By the Schur test, we have the operator bound. The counting $\ell^2$ norm of a row is at most its absolute row sum, which gives the pointwise bound in this range. For $t\ge a^2$, we put all differences on the heat kernel. Its $L^1$ estimate in \cref{ch23:lem:physical-heat} and the Schur test imply the operator bound, and its physical $L^2$ row, composed with the undifferentiated operator, gives the pointwise bound. The bounds of the two ranges agree at $t=a^2$ up to fixed constants. This proves the estimates for all orders, with no factor counting output sites.

For scalar coefficients, the counting norm of the vector indexed by ordered pairs is the Hilbert--Schmidt norm of the corresponding matrix. The orthogonal projection $A\mapsto(A+A^{\mathsf T})/2$ does not increase that norm, and the operator norm is at most the Hilbert--Schmidt norm. This proves the last assertion.
\end{proof}

\subsection{Mixed Duhamel terms with a background field}

The next lemma bounds the coefficients of the mixed Duhamel terms $\mathcal Q_\delta(B,F)$ and $\mathcal Q_\delta(F,B)$, where $B$ is a background heat path, fixed after conditioning, and $F$ is linear in the counting inputs. Both orders are treated, and for each the proof must decide where to put the difference contained in $\mathcal N_\delta$. \Cref{ch23:tab:placement} summarizes the choice, with $u=t-s$. Two differences of the background suffice for these row bounds; the four differences assumed in the lemma are used only for the covering bounds of \cref{ch23:lem:coefficient-cover}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llp{0.52\textwidth}@{}}
\toprule
Range & Source difference on & Placement\\
\midrule
$u\ge a^2$ & $B$ & keep it on $B$; use the $L^2_\delta$ row of the outer heat kernel\\
$u\ge a^2$, $s\le u$ & $F_s$ & move it to the outer heat kernel by summation by parts\\
$s\ge u\ge a^2$ & $F_s$ & keep it on $F_s$\\
$u<a^2$ & either & put all output differences on the source; contract by the heat semigroup\\
\bottomrule
\end{tabular}
\caption{Placement of differences in the proof of \cref{ch23:lem:marked-calculus}.}
\label{ch23:tab:placement}
\end{table}

\begin{lemma}\label{ch23:lem:marked-calculus}
Assume the standing conventions of \cref{ch23:sec:deterministic}, and put $S=s+a^2$ and $U=t-s+a^2$. Suppose a coefficient map $F_s$, from a space of counting inputs to fields on the lattice of mesh $\delta$, satisfies
\[
 \norm{D_\delta^qF_s}_{2\to L_\delta^2}\le C_qhS^{-q/2},\qquad
 \sup_x\norm{D_\delta^qF_s(x,\cdot)}_2\le C_qhS^{-3/4-q/2}
\]
for all fixed orders $q$ required below, and that $B(s)=P_s^\delta b^\delta$ satisfies
\begin{equation}\label{ch23:eq:background-differences}
 \norm{D_\delta^qB(s)}_\infty\le C_qR(s+a^2)^{-(\alpha+q)/2},\qquad 0\le q\le4.
\end{equation}
The constants $C_q$ are fixed, and $B$ is fixed after conditioning. The constants in this lemma may depend on the prescribed constants $C_q$ in the hypotheses on $F_s$ and $B$, in addition to the standing deterministic data. The hypothesis \eqref{ch23:eq:background-differences} holds for $B(s)=P_s^\delta I_Hb$ with $R=\mathsf R_a(B)$ and $C_q$ depending only on $q$, $M$, $J$, $\alpha$, $T/L^2$, and the interpolation function. For either order $\mathcal Q_\delta(B,F)$ or $\mathcal Q_\delta(F,B)$, the coefficient rows of the mixed Duhamel term after $r=0,1$ output differences are bounded by
\[
 C_JRh\,I_{3/4+r/2}^a(t),
\]
and its weighted coefficient bound for $\Ynorm{\alpha}{\delta}$ is at most $C_JRh\,a^{\alpha-3/2}$. These assertions hold with an ordered pair as the counting input, as well as with a single input.
\end{lemma}

\begin{proof}
Steps 3 and 4 are summarized in \cref{ch23:tab:placement}.

\paragraph{Step 1: backgrounds interpolated from mesh $H$.}
We first verify \eqref{ch23:eq:background-differences} for $B(s)=P_s^\delta I_Hb$ and $R=\mathsf R_a(B)$; the radius then controls all higher differences. At $s=0$, since $I_H$ reproduces the values of $b$ at the sites of the lattice of mesh $H$, we have $\norm b_\infty\le\norm{I_Hb}_\infty\le Ra^{-\alpha}$. For $s\le a^2$, by the bound on differences of the cardinal interpolation and heat contraction, we have $\norm{D_\delta^qB(s)}_\infty\le C_qRH^{-q}a^{-\alpha}\le C_{q,B}R(s+a^2)^{-(\alpha+q)/2}$. For $s\ge a^2$, we write $B(s)=P_{s/2}^\delta B(s/2)$ and apply the $L^1$ bound of \cref{ch23:lem:physical-heat} to the differences of $P_{s/2}^\delta$, using $\norm{B(s/2)}_\infty\le R(s/2+a^2)^{-\alpha/2}$. This proves the same bound for every fixed $q$. The constant depends on $B=H/a$ and $q$, but not on $b$ or $R$. For a general background, the bounds \eqref{ch23:eq:background-differences} are hypotheses. The row estimates below use only $0\le q\le2$.

\paragraph{Step 2: the quadratic coefficient.}
We use the expression of the quadratic coefficient in \cref{ch21:lem:wilson-local-algebra}, on the periodic lattice of side $L/\delta=nB^K\ge4$ and with physical difference scale $\delta$. That lemma writes the quadratic coefficient of the damped Wilson flow as a fixed finite sum of terms $c[T_1u_i,T_2D_\delta^\pm v_j]$, with fixed translations $T_1,T_2$. We keep this order, these coefficients, and these translations in every Duhamel term of this section, including those in the estimates for the residual, for the square, and for the mean. Since this coefficient is a quadratic polynomial, no bound on the amplitude of the fields is needed to evaluate it. Subtracting $[f,g]$ from $[Tf,Tg]$ and dividing by $\delta$ gives the product rule
\[
 D^+[f,g]=[D^+f,Tg]+[f,D^+g],
\]
and the backward rule follows by replacing $T$ by $T^{-1}$. By this rule, a difference on $F$ can be moved onto the whole bracket and onto $B$, with the translated arguments kept. Summation by parts moves a difference of the whole bracket to the outer heat kernel. All translations are isometries of $L^2_\delta$ and of the supremum norm.

\paragraph{Step 3: the range $u=t-s\ge a^2$.}
A source term whose difference falls on $B$ has coefficient row at most
\[
 C_JRh\,S^{-p_\alpha}u^{-3/4-r/2},
\]
by the $L^2_\delta$ bound of \cref{ch23:lem:physical-heat} on the differentiated outer heat kernel and the operator bound on $F_s$. If the difference of the source falls on $F_s$ and $s\le u$, summation by parts gives a term of this form and a term bounded by
\[
 C_JRh\,S^{-\alpha/2}u^{-5/4-r/2}\le C_JRh\,S^{-p_\alpha}U^{-3/4-r/2},
\]
since $S\le U$ and $u\asymp U$. If $s\ge u\ge a^2$, we leave the difference on $F_s$; its operator bound gives the factor $S^{-1/2}$, and the same bound follows. For the order $\mathcal Q_\delta(F,B)$ the difference of the source falls on $B$, and the first case applies; for the order $\mathcal Q_\delta(B,F)$ the second and third cases apply.

\paragraph{Step 4: the range $u<a^2$.}
We put every output difference on the source and contract by the heat semigroup. At output order one, the products have the distributions of differences $BD^2F$, $(DB)DF$, and $(D^2B)F$, with their fixed translations; at output order zero the total order is one. Each coefficient row is bounded by
\[
 C_JRh\,S^{-p_\alpha-3/4-r/2}\le C_JRh\,S^{-p_\alpha}U^{-3/4-r/2},
\]
because $U\le2a^2\le2S$. The color brackets contribute a constant factor. Integrating the rows of Steps 3 and 4 in $s$, we obtain the bounds by $C_JRh\,I_{3/4+r/2}^a(t)$.

\paragraph{Step 5: the convolution integrals.}
Set $e=a^2$ and $p=p_\alpha<1$. For $t\le e$, direct integration bounds $I_q^a(t)$ by $te^{-p-q}$. For $t\ge e$ we split at $t/2$. On the early half, $t-s+e\asymp t+e$ and $\int_0^{t/2}(s+e)^{-p}\,ds\le C_p(t+e)^{1-p}$. On the late half, $s+e\asymp t+e$, and integrating the other factor yields $C(t+e)^{1/4}$ for $q=3/4$ and $Ca^{-1/2}$ for $q=5/4$. In both regimes we obtain
\begin{equation}\label{ch23:eq:profile-bounds}
 I_{3/4}^a(t)\le C_\alpha(t+a^2)^{1/4-p_\alpha},\qquad
 I_{5/4}^a(t)\le C_\alpha a^{-1/2}(t+a^2)^{-p_\alpha}.
\end{equation}
Multiplying by $(t+\delta^2)^\beta$ and $(t+\delta^2)^\alpha$, respectively, gives at most the same expressions with $\delta^2$ replaced by $a^2$. The remaining powers of $t+a^2$ are $\alpha/2-3/4$ and $(\alpha-1)/2$, which are both negative. Evaluating at $t+a^2=a^2$ bounds both weighted rows by $C_\alpha a^{\alpha-3/2}$. This proves the final assertion, with all input factors contained in $h$.
\end{proof}

\subsection{Covering numbers of coefficient rows}

\begin{lemma}\label{ch23:lem:coefficient-cover}
Assume the standing conventions of \cref{ch23:sec:deterministic}. Let $B(t)=P_t^\delta b^\delta$ be $\mathcal F_{j-1}$-measurable and satisfy
\[
 \norm{D_\delta^qB(t)}_\infty\le C_qR(t+a^2)^{-(\alpha+q)/2},\qquad 0\le q\le4,
\]
where $R$ is $\mathcal F_{j-1}$-measurable and the $C_q$ are fixed constants. Put $F_t=(g_j/a)P_t^\delta I_aE_\theta$, for either expansion of \cref{ch23:lem:four-piece-increment}. For either order of the mixed Duhamel term of $B$ and $F$, let $l_r(t,x)$ be a scalar coefficient row after $r$ output differences, $r=0,1$. Set
\[
 S=g_3Ra^\beta,\qquad
 A_r(t,x)=S^{-1}(t+\delta^2)^{\kappa_r}l_r(t,x),\qquad \kappa_0=\beta,\quad\kappa_1=\alpha.
\]
If $R=0$, all these rows vanish, and we define their normalized versions to be zero. Otherwise the distance
\[
 d((r,t,x),(r',s,y))=\norm{A_r(t,x)-A_{r'}(s,y)}_2,
\]
on the index set that includes the finite list of scalar components and differences, has diameter bounded by a fixed constant, and its covering numbers satisfy
\begin{equation}\label{ch23:eq:normalized-cover}
 N(v)\le C(1+L/a)^Pv^{-Q},\qquad 0<v\le1.
\end{equation}
The same holds for the rows normalized pointwise, $l_r(t,x)/(g_3Ra\,I_{3/4+r/2}^a(t))$, extended continuously to $t=0$. The constants depend only on the deterministic data and on $C_0,\dots,C_4$; they do not depend on the fluctuation cutoff, the coupling, the coarser field, the number of preceding averaging steps, or $a/\delta$.
\end{lemma}

\begin{proof}
After conditioning, all rows are deterministic. By \cref{ch23:lem:kernel-reserve,ch13:lem:cardinal-columns}, for every fixed order needed,
\[
 \sup_x\norm{D_\delta^qF_t(x,\cdot)}_2\le C_{J,q}g_3a(t+a^2)^{-3/4-q/2}\le C_{J,q}g_3a^{-1/2-q}.
\]
Each of the two ordered sources, denoted $G_t$, is the quadratic coefficient applied to $B(t)$ and $F_t$ in that order. By the product rule of \cref{ch21:lem:wilson-local-algebra} and the four assumed differences of the background, we have
\begin{equation}\label{ch23:eq:cover-source-derivatives}
 \sup_x\norm{D_\delta^qG_t(x,\cdot)}_2\le C_JRg_3a^{-\alpha-3/2-q},\qquad 0\le q\le3.
\end{equation}
Order four suffices, because at most $q+1$ differences fall on either argument. The heat equations for $B$ and $F$ imply that, for $r=0,1$,
\[
 \sup_x\norm{D_\delta^r\partial_tG_t(x,\cdot)}_2\le C_JRg_3a^{-\alpha-7/2-r}.
\]
Indeed, a time derivative replaces one factor by a sum of its second differences; together with the difference of the source and the $r$ output differences, the largest order on the background is $r+3\le4$.

For $l_r(t)=\int_0^tP_{t-s}^\delta D_\delta^rG_s\,ds$, positivity and contraction of the heat semigroup also hold for rows in counting $\ell^2$, by the triangle inequality. Thus
\[
 \sup_{t,x}\norm{D_\delta^hl_r(t,x)}_2\le C_JTRg_3a^{-\alpha-3/2-r-h}\quad(h=0,1),\qquad
 \partial_tl_r(t)=D_\delta^rG_t+\Delta_\delta l_r(t).
\]
Commuting the Laplacian onto $G_s$ in the last integral bounds the time derivative by $C_JRg_3[a^{-\alpha-3/2-r}+Ta^{-\alpha-7/2-r}]$; the largest order of the source here is $r+2\le3$, which is covered by \eqref{ch23:eq:cover-source-derivatives}.

Let $\ell_*=1+L+\sqrt T$ and $\epsilon=a/\ell_*<1$. Since $a\le L/4$, every power of $a$ in these polynomial estimates may be replaced by the same power of $\epsilon$, with a constant factor depending only on $L$ and $T$. After division by $S=Rg_3a^{\alpha-1/2}$, the unweighted row, one spatial difference, and one time derivative are bounded by $C\epsilon^{-4}$, $C\epsilon^{-5}$, and $C\epsilon^{-6}$, respectively. For example, the spatial exponent is $2\alpha+2+r<5$, and the time exponent is $2\alpha+3+r<6$. By \cref{ch23:lem:marked-calculus}, the weighted row itself is bounded uniformly.

The weights have powers less than one. For $0<k<1$ and $h\ge0$ we have $(z+h)^k-z^k\le h^k$ for $z\ge0$, since the left side decreases in $z$. This gives $\abs{(t+\delta^2)^k-(s+\delta^2)^k}\le\abs{t-s}^k$, with no constant depending on $\delta$. Applying this with $k=\beta$ and $k=\alpha$, and using a shortest lattice path on the torus for the spatial difference, we obtain
\begin{equation}\label{ch23:eq:normalized-modulus}
 \norm{A_r(t,x)-A_r(s,y)}_2\le C\epsilon^{-8}\{\dist(x,y)+\abs{t-s}^\beta\}.
\end{equation}
Here $\abs{t-s}$ and $\abs{t-s}^\alpha$ are bounded by fixed multiples, depending on $T$, of $\abs{t-s}^\beta$, and the exponent eight is a common bound for the preceding exponents. The triangle inequality and $\sup\norm{A_r}_2\le C$ bound the diameter, also between different members of the finite list of components.

We also check the second normalization, which avoids a division by $t$ at the initial time. We write
\[
 l_r(t)=tU_r(t),\qquad U_r(t)=\int_0^1P_{(1-v)t}^\delta D_\delta^rG_{vt}\,dv,
\]
and $I_q^a(t)=tJ_q(t)$ with
\[
 J_q(t)=\int_0^1(vt+a^2)^{-p_\alpha}((1-v)t+a^2)^{-q}\,dv.
\]
This positive function has a lower bound depending only on $L$, $T$, $\alpha$, and $q$, because $t+a^2\le T+(L/4)^2$. Differentiating its integrand shows that $\abs{J_q'(t)}\le C_\alpha a^{-2}J_q(t)$. By the formula for $U_r$ and the heat equations, $\partial_tU_r$ is the integral over $v\in[0,1]$ of
\[
 (1-v)P_{(1-v)t}^\delta\Delta_\delta D_\delta^rG_{vt}+vP_{(1-v)t}^\delta D_\delta^r\partial_sG_s|_{s=vt}.
\]
The bounds on the source control it by $CRg_3a^{-\alpha-7/2-r}$, and one spatial difference of $U_r$ is bounded by $CRg_3a^{-\alpha-5/2-r}$. By the row bounds of \cref{ch23:lem:marked-calculus}, $U_r/(g_3RaJ_{3/4+r/2})$ is bounded uniformly. By the quotient rule, its moduli in time and space are bounded by fixed multiples of $\epsilon^{-8}$. For example, the largest factor in the time derivative of the numerator is $a^{-\alpha-9/2-r}$, with exponent below seven, and the derivative of $J_q$ contributes only $a^{-2}$ times the already bounded quotient. The formula defines the continuous value at $t=0$, and the pointwise normalized rows obey the modulus \eqref{ch23:eq:normalized-modulus} as well.

For $0<v\le1$ we choose the spatial step $cv\epsilon^8$ and the time step $(cv\epsilon^8)^{1/\beta}$, where $c>0$ depends only on the constant in the modulus. We choose nearest lattice sites when the spatial step is at least $\delta$, and all lattice sites otherwise. Their number is at most $C(1+L/(v\epsilon^8))^3$, and the time net has at most $C(1+T/(v\epsilon^8)^{1/\beta})$ points. Both nets are deterministic, independent of the fluctuation variables and of the amplitude of the background. Multiplying these counts by each other and by the number of components and orders proves \eqref{ch23:eq:normalized-cover}, for example with $P=\lceil24+8/\beta\rceil$ and $Q=\lceil3+1/\beta\rceil$. All constants have the stated independence, because only coefficient norms have been used and neither a sample nor the cutoff radius entered.
\end{proof}

\section{Concentration and maximal inequalities}\label{ch23:sec:maxima}

We now combine the deterministic estimates with concentration under the conditional fluctuation kernel. We control a supremum over space and time in two ways. The first uses the covering bound of \cref{ch23:lem:coefficient-cover} and chaining; its constants do not depend on the fluctuation cutoff or on the coupling, and it applies to mixed Duhamel terms with general backgrounds (\cref{ch23:lem:coefficient-chaining}). The second uses the fluctuation cutoff to bound moduli of continuity of the realized fields, followed by a union bound over a finite net with spatial and time steps $ca^{30}$, whose logarithmic cardinality is bounded by $C\log(2+L/a)$ (\cref{ch23:lem:input-maxima}); its constants may depend on the fixed coupling and coarse side.

\begin{lemma}\label{ch23:lem:coefficient-chaining}
Assume the standing conventions of \cref{ch23:sec:deterministic}, and fix $\theta=\theta_{j-1}$ and $\mathfrak d\ge0$. Let $(X_i)_{i\in\mathcal T}$ be a family of linear evaluations $X_i=l_i\zeta$, where $\zeta=w-\E_\theta w$ under $\mu_{\mathfrak d,\theta}$, indexed by a finite list of components, the output sites, and the times in $[0,T]$, with coefficients continuous in time at each site. Suppose that $\sup_i\norm{l_i}_2\le C_0S$, and that the distance $\norm{l_i-l_{i'}}_2/S$ on $\mathcal T$ satisfies the covering bound \eqref{ch23:eq:normalized-cover}. Then, for every $u\ge0$ and $1\le p<\infty$,
\[
 \Prob_\theta\Bigl\{\sup_i\abs{X_i}>CS\sqrt{\Lambda_a+u}\Bigr\}\le Ce^{-u},
 \qquad
 \Bigl\|\sup_i\abs{X_i}\Bigr\|_{L^p(\mu_{\mathfrak d,\theta})}\le CS(\sqrt{\Lambda_a}+\sqrt p).
\]
The constants depend only on the lower bound $1/2$ for the Hessian and on the constants $C_0$, $C$, $P$, $Q$ in the covering bound; in particular, they do not depend on the fluctuation cutoff.
\end{lemma}

\begin{proof}
By \cref{ch23:lem:kernel-reserve,ch02:thm:reflecting-concentration}, for each coefficient row $l$, we have $\log\E_\theta e^{zl\zeta}\le z^2\norm l_2^2$ for $z\in\R$, and the exponential Markov inequality shows that $l\zeta$ satisfies $\Prob_\theta\{\abs{l\zeta}>2\norm l_2\sqrt u\}\le2e^{-u}$; the same holds for every difference of two rows. We apply \cref{ch13:lem:coefficient-metric-chaining} with the distance $\norm{l_i-l_{i'}}_2/S$, $s=CS$, $b=0$, diameter at most $2C_0$, $A=C(1+L/a)^P$, and entropy exponent $Q$. At a fixed reference index, the evaluation has coefficient norm at most $C_0S$. By the Cauchy--Schwarz inequality in the finite-dimensional space of $\zeta$, limits of rows in this distance correspond to limits of the evaluations. Because the coefficients are continuous in time and the lattice is finite, the supremum is determined by a countable dense set. Since $\log(2A)+Q\le C\Lambda_a$, the tail and moment bounds of \cref{ch13:lem:coefficient-metric-chaining} imply the assertions, with the explicit factor $\sqrt p$. If $S=0$, all rows vanish.
\end{proof}

\begin{lemma}\label{ch23:lem:input-maxima}
Assume the standing conventions of \cref{ch23:sec:deterministic}. Fix $\theta=\theta_{j-1}$ and the conditional fluctuation kernel of \cref{ch23:lem:kernel-reserve}, and let $\zeta=w_j-m_\theta$.
\begin{enumerate}
\item A linear evaluation $l\zeta$ with $\norm l_2\le S$ satisfies $\Prob_\theta\{\abs{l\zeta}>CS\sqrt v\}\le2e^{-v}$ for $v>0$.
\item A quadratic evaluation $\zeta^{\mathsf T}A\zeta-\E_\theta\zeta^{\mathsf T}A\zeta$, with $A$ symmetric and $\norm A_{\mathrm{HS}}\vee\norm A_{\mathrm{op}}\le S$, satisfies
\[
 \Prob_\theta\bigl\{\abs{\zeta^{\mathsf T}A\zeta-\E_\theta\zeta^{\mathsf T}A\zeta}>C(\norm A_{\mathrm{HS}}\sqrt v+\norm A_{\mathrm{op}}v)\bigr\}\le2e^{-v},\qquad v>0;
\]
in particular, the threshold $CS(1+v)$ suffices.
\item Consider the following fields, all centered under $\mu_{\mathfrak d_j,\theta}$: the heat fields $P_\cdot^\delta I_af$ of arrays $f$ on the lattice of mesh $a$ whose entries are linear or quadratic in $\zeta$, measured in $\Hnorm{\eta}{\delta}$ for some $0<\eta<3/2$; the mixed Duhamel terms of $s_j$, or of the quadratic part of $z_j$, with a background $P_\cdot^\delta I_Hb$ fixed after conditioning, measured in $\Ynorm{\alpha}{\delta}$; and the quadratic Duhamel term $\mathcal Q_\delta(s_j,s_j)-\E_\theta\mathcal Q_\delta(s_j,s_j)$, measured in $\Ynorm{\alpha}{\delta}$. Suppose $S$ bounds the weighted coefficient bound of the field and, for heat fields, also $a^\eta$ times the coefficient norms of the entries of $f$. For a mixed Duhamel term let $R\ge\mathsf R_a(P_\cdot^\delta I_Hb)$. In the mixed linear, mixed quadratic, and self-quadratic Duhamel cases, respectively, also require $S\ge Rg_3a^{\alpha-1/2}$, $S\ge Rg_3^2a^\alpha$, and $S\ge g_3^2a^{2\alpha-1}$. These additional lower bounds are not imposed on heat fields. Then the norm of the field exceeds $CS\sqrt{\Lambda_a+u}$ in the linear case, and $CS(\Lambda_a+u)$ in the quadratic case, with probability at most $Ce^{-u}$, for every $u\ge0$; the corresponding moment bounds hold for every $1\le p<\infty$.
\end{enumerate}
The constants in (1) and (2) depend only on the lower bound $1/2$ for the Hessian. The constants in (3) may in addition depend on the fixed $\gamma$, $n$, and the prescription of the cutoff radii, as stated in \cref{ch23:sec:setup}.
\end{lemma}

\begin{proof}
The proof of (3) uses the fluctuation cutoff to bound the moduli of continuity of the realized fields. The short times $t\le a^2$, for heat fields, and $t\le\min(a^2,a^8)$, for Duhamel terms, are treated without a time net. On the remaining times, crude bounds by a fixed power of $a^{-1}$ suffice, because the net then has polynomially many points in $1/a$ and only the logarithm of its size enters.

\paragraph{Step 1: pointwise tails.}
By \cref{ch23:lem:kernel-reserve}, the potential is smooth on a neighborhood of the closed product $\Omega_j$ and $D_w^2V\ge m_*I$ with $m_*=1/2$. The domain is a finite product of Euclidean balls, with the reflecting boundary condition. These are the hypotheses of \cref{ch02:thm:reflecting-concentration}, applied to the potential itself, including its determinant and Haar disintegration terms. For a linear row $l$, that theorem implies that $\log\E_\theta e^{zl\zeta}\le z^2\norm l_2^2/(2m_*)$, and optimizing Markov's inequality in $z$, we obtain the two-sided sub-Gaussian tail (1). For a symmetric matrix $A$, we write $a_2=\norm A_{\mathrm{HS}}$ and $a_\infty=\norm A_{\mathrm{op}}$. By the same theorem, we have $\log\E_\theta e^{z(\zeta^{\mathsf T}A\zeta-\E_\theta\zeta^{\mathsf T}A\zeta)}\le8z^2a_2^2/m_*^2$ for $\abs z\le m_*/(4a_\infty)$. Chernoff's inequality, applied with both signs and $z=\min(c_1\sqrt v/a_2,c_2/a_\infty)$, gives (2). Vanishing norms are treated by continuity. Throughout, $\zeta$ is centered at the conditional mean $m_\theta$ under the same kernel.

\paragraph{Step 2: consequences of the cutoff.}
We now prove (3) by a finite net, including the endpoints of the time interval; this avoids any entropy at the scale $\delta$. On $\Omega_j$ we have $\norm\zeta_\infty\le C_Jp_j$, and, at fixed $\gamma$ and $n$, $p_j\le C_{\gamma,n}[1+\log(2+L/a)]$. In particular, $p_j^k\le C_{\gamma,n,k}a^{-1}$ for every fixed $k$ when $a\le\min(1,\sqrt T)$. The bounded remaining range of $a$ is absorbed by enlarging the constants, which then depend on $L$, $T$, $\gamma$, and $n$.

\paragraph{Step 3: continuous extensions.}
We estimate the deterministic moduli through continuous extensions in space, starting from the smooth periodic cardinal interpolant on the torus. The exponential of the positive shift part defining $P_t^\delta$ acts on its translates for every real $x$, not only at lattice sites; this defines a smooth function whose restriction to the lattice is the discrete heat evolution. Continuous spatial derivatives commute with this convolution. Further,
\[
 \norm{\Delta_\delta f}_{C^q}\le C\norm f_{C^{q+2}},
\]
by the second-order Taylor formula with integral remainder for each symmetric difference. Thus a time derivative costs two derivatives of the smooth data, never a factor $\delta^{-2}$. The same extension applies to translated brackets and to their Duhamel integrals.

\paragraph{Step 4: unweighted bounds on the cutoff.}
Let the background $P_\cdot^\delta I_Hb$ have radius at most $R$, and fix an order $q$ of continuous spatial derivatives and an order $k$ of time derivatives. On $\Omega_j$, the supremum of $D^q\partial_t^k$ of each field or source satisfies the following bounds:
\[
 \begin{array}{l|l}
 \text{field or source}&\text{bound}\\ \hline
 (g_j/a)P_t^\delta I_aE_\theta\zeta&C_{J,q,k}g_3p_ja^{-1/2-q-2k}\\
 P_t^\delta I_a\mathsf B_\theta(\zeta,\zeta)&C_{J,q,k}p_j^2a^{-q-2k}\\
 \mathcal N_\delta(B,s_j),\ \mathcal N_\delta(s_j,B)&C_{J,q,k}Rg_3p_ja^{-\alpha-3/2-q-2k}\\
 \mathcal N_\delta(B,g_3^2P^\delta I_a\mathsf B_\theta(\zeta,\zeta)),\ \text{and the reversed order}&C_{J,q,k}Rg_3^2p_j^2a^{-\alpha-1-q-2k}\\
 \mathcal N_\delta(s_j,s_j)&C_{J,q,k}g_3^2p_j^2a^{-2-q-2k}
 \end{array}
\]
To verify these entries, note that the absolute row bounds give $C_Jp_j$ for $E_\theta\zeta$ and $C_Jp_j^2$ for $\mathsf B_\theta(\zeta,\zeta)$. A spatial derivative of their cardinal interpolants costs $C_qa^{-q}$, and the heat semigroup contracts every continuous derivative. By its initial value and the heat equation, the background is bounded by $C_{J,q,k}Ra^{-\alpha-q-2k}$. Using the quadratic coefficient of \cref{ch21:lem:wilson-local-algebra}, we multiply the two factors in each bracket and distribute its difference; this gives the last three entries. By the product rule for differences, the same bounds hold for differences of these smooth extensions. A time derivative is the sum of the terms with one factor differentiated, and it satisfies the listed bound. Centering at the conditional mean doubles these bounds. For a Duhamel field, spatial derivatives are bounded by $T$ times the corresponding bound on the source, and its first time derivative is the source plus $\Delta_\delta$ of the Duhamel field.

\paragraph{Step 5: heat fields.}
For a heat field measured with exponent $0<\eta<3/2$, we treat the times $0\le t\le a^2$ without a time net. By heat contraction and the bound on differences of the cardinal interpolation, we have
\[
 \sup_{t\le a^2}\bigl\{(t+\delta^2)^{\eta/2}\norm{P_t^\delta I_af}_\infty+(t+\delta^2)^{(\eta+1)/2}\norm{D_\delta P_t^\delta I_af}_\infty\bigr\}\le C_\eta a^\eta\max_y\abs{f(y)}.
\]
The maximum on the right is over at most $C_J(L/a)^3$ scalar entries, and we take a union bound over the tails of (1) or (2) at these entries. For $t\ge a^2$, the weights and their first time derivatives are bounded by fixed powers of $a^{-1}$. The following coefficient argument treats arbitrary admissible $S$, including for the special heat fields listed in the table. Let $d_w$ be the number of scalar fluctuation coordinates of the step. Since there are $J$ intermediate scales with fixed ratios of meshes, $d_w\le C_J(L/a)^3$. On the cutoff domain, we have $\norm\zeta_2\le C_Jp_j\sqrt{d_w}$, and the assumed bounds on the coefficients of the entries of $f$ give
\[
 \max_y\abs{f_y}\le C_JSa^{-\eta}\times
 \begin{cases}
 p_j\sqrt{d_w}&\text{for centered linear forms},\\
 p_j^2d_w&\text{for centered quadratic forms};
 \end{cases}
\]
in the quadratic case we apply the bound on the operator norm both to the value of the form and to its expectation. By the bounds on the cardinal interpolation, heat contraction, and the continuous extension of Step 3, we have
\[
 \norm{D^q\partial_t^kP_t^\delta I_af}_\infty\le C_{J,q,k}a^{-q-2k}\max_y\abs{f_y}.
\]
For $t\ge a^2$, the weighted value and first-difference components and their first spatial and time derivatives are bounded, after division by $S$, by a fixed power of $a^{-1}$, independently of $a/\delta$. By the bounds of Step 2 on $p_j$, and since $d_w\le Ca^{-3}$, the exponent $30$ suffices. If $S=0$, the coefficients of the entries of $f$ vanish, and so does the field.

\paragraph{Step 6: Duhamel fields.}
For a Duhamel term, we set $t_0=\min(T,a^2,a^8)$. If $t\le t_0\le a^2$, its weighted value and first difference, divided by $S$, are bounded by $Cp_j^kt/a^2$, with $k=1$ for a mixed linear term and $k=2$ for a quadratic term. Indeed, the last three source bounds of the table, multiplied by $ta^{2\alpha-1}$ and $ta^{2\alpha}$ at output orders zero and one, respectively, give this ratio for the natural scales $Rg_3a^{\alpha-1/2}$, $Rg_3^2a^\alpha$, and $g_3^2a^{2\alpha-1}$, respectively. The additional lower bounds on $S$ make the same bounds valid after division by $S$. If $R=0$, each mixed field vanishes. Since $p_j^k t_0/a^2\le p_j^k\min(1,a^6)$ is bounded at fixed coupling, using Step~2 also on the bounded coarse-mesh range, this is a deterministic contribution $CS$. If $t_0<T$, then $t_0^{-1}=\max(a^{-2},a^{-8})\le\max\{1,(L/4)^6\}a^{-8}$. Thus on $t\ge t_0$ a differentiated weight costs at most $Ca^{-8}$, with the allowed dependence on $L$. The table and the formula for the time derivative of a Duhamel term again bound the first moduli in space and time by $CSa^{-30}$. The largest unweighted exponent of a source, after division by its scale, is less than $6$; together with the factor $a^{-8}$ from the weight and the growth of the cutoff, the total exponent stays below $30$. If $t_0=T$, the deterministic bound covers the whole interval.

\paragraph{Step 7: the net.}
We choose spatial and time steps $ca^{30}$, with $c$ small depending on the constant in the modulus. A net of the torus and of the time interval then has at most
\[
 C(1+La^{-30})^3(1+Ta^{-30})
\]
points, and the error in each normalized weighted component is at most one. When a step of the spatial net exceeds $\delta$, we choose nearest lattice sites, and otherwise all lattice sites; the displayed count bounds either choice. The continuous extension is used only to bound the modulus between these sites, and all probability estimates are evaluated on the lattice. The logarithm of this count, and of the count of the short-time entries in Step 5, is at most $C\Lambda_a$, independently of $a/\delta$. We apply the finite-family clause of \cref{ch13:lem:coefficient-metric-chaining} with $s=CS$ and $b=0$ for a linear field, and with $s=CS$ and $b=CS$ for a quadratic field, using the tails of Step 1. The deterministic error from interpolation and from short times is $e\le CS$, and the logarithmic count is $C\Lambda_a$, with the dependence on the fixed $\gamma$ and $n$ stated above. This proves the maximal tails and all their moments.
\end{proof}

\section{The linear fluctuation and the mixed Duhamel terms}\label{ch23:sec:linear}

We now prove the estimates for the linear fluctuation $s_j$ and its mixed Duhamel terms with a predictable background. The background $x_{j-1}$, the heat evolution of the coarser field interpolated from mesh $H$, is covered by part (3) of the next theorem. The interpolation defect $r_j$, a predictable heat path on the finest lattice, is covered by parts (4) and (5). For the general class of part (4), we assume bounds on four differences of the background at scale $a$. These are needed for the covering bound of \cref{ch23:lem:coefficient-cover}, and a bound on the value and the first difference alone does not give them uniformly at small times.

\begin{theorem}\label{ch23:thm:fresh-and-mixed-rows}
Assume the setting of \cref{ch23:sec:setup} and the standing conventions of \cref{ch23:sec:deterministic}, and put $W_\theta(t)=P_t^\delta I_aE_\theta$, with $\theta=\theta_{j-1}$.
\begin{enumerate}
\item For every fixed integer $r\ge0$, the coefficient rows and the operator of $W_\theta$ satisfy
\begin{gather*}
 \sup_x\norm{D_\delta^rW_\theta(t,x,\cdot)}_{\ell^2(w)}\le C_{J,r}a^{3/2}(t+a^2)^{-3/4-r/2},\\
 \norm{D_\delta^rW_\theta(t)}_{\ell^2(w)\to L_\delta^2}\le C_{J,r}a^{3/2}(t+a^2)^{-r/2}.
\end{gather*}
Each fluctuation coordinate enters with its own cell volume $v_\lambda$, which is comparable to $a^3$ up to a factor depending only on $M$ and $J$. For the same scalar output component, times $s,t\in[0,T]$ with $\tau=\min(s,t)$, and output sites $x,y$, the difference of the coefficient rows at $(t,x)$ and at $(s,y)$ is bounded in $\ell^2(w)$ by
\[
 C_{J,r}a^{3/2}(\tau+a^2)^{-3/4-r/2}\min\Bigl\{1,\frac{\dist(x,y)}{\sqrt{\tau+a^2}}+\frac{\abs{t-s}}{\tau+a^2}\Bigr\}.
\]
\item For every $1\le p<\infty$, uniformly in $\theta_{j-1}$,
\[
 \bigl\|\Xnorm{\alpha}{\delta}(s_j)\bigr\|_{L^p(\mu_{\mathfrak d_j,\theta})}\le C_Jg_3a^\beta(\sqrt{\Lambda_a}+\sqrt p),
\]
with $C_J$ independent of $p$.
\item Let $B_j(t)=P_t^\delta I_Hb$ be an $\mathcal F_{j-1}$-measurable heat evolution of an array $b$ interpolated from the lattice of mesh $H$, and let $\mathsf R_j(B_j)=\mathsf R_a(B_j)$ be its radius \eqref{ch23:eq:background-radius}. For each fixed $r\ge2$,
\[
 \norm{D_\delta^rB_j(t)}_\infty\le C_{r,B}\,\mathsf R_j(B_j)(t+a^2)^{-(\alpha+r)/2},
\]
where $C_{r,B}$ depends only on $r$, $M$, $J$, $\alpha$, $T/L^2$, and the interpolation function, and not on $b$ or its radius. For each of the two orders $\mathcal M_j=\mathcal Q_\delta(B_j,s_j)$ and $\mathcal M_j=\mathcal Q_\delta(s_j,B_j)$, the value rows and first-difference rows of the coefficients are bounded by
\[
 C_Jg_3\mathsf R_j(B_j)a\,I_{3/4}^a(t)\qquad\text{and}\qquad C_Jg_3\mathsf R_j(B_j)a\,I_{5/4}^a(t),
\]
respectively. Each order has conditional mean zero given $\mathcal F_{j-1}$. For every $u\ge0$, on the event $\{\mathsf R_j(B_j)\le R\}$,
\[
 \Prob\Bigl\{\Ynorm{\alpha}{\delta}(\mathcal M_j)>C_Jg_3Ra^\beta\sqrt{\Lambda_a+u}\Bigm|\mathcal F_{j-1}\Bigr\}\le Ce^{-u}.
\]
The sum $\mathcal B_\delta(B_j,s_j)$ of the two orders satisfies the same estimate with a larger $C_J$.
\item The two mixed-term coefficient row bounds, conditional mean-zero assertions, and conditional maximal inequalities of (3) also hold for an $\mathcal F_{j-1}$-measurable heat path $B_j(t)=P_t^\delta b_j^\delta$ on the lattice of mesh $\delta$, provided an $\mathcal F_{j-1}$-measurable radius $R_j^\sharp$ satisfies
\[
 \norm{D_\delta^qB_j(t)}_\infty\le C_qR_j^\sharp(t+a^2)^{-(\alpha+q)/2}\qquad(0\le t\le T,\ 0\le q\le4),
\]
with fixed constants $C_0,\dots,C_4$; the heat equation then supplies the increments in time. For this class we replace $\mathsf R_j(B_j)$ by $R_j^\sharp$ in both row bounds and in the conditional tail. The normalized coefficient distances of \cref{ch23:lem:coefficient-cover} have diameter bounded by a fixed constant and covering numbers $N(v)\le C(1+L/a)^Pv^{-Q}$, $0<v\le1$, with $P$, $Q$, $C$ independent of $a/\delta$, the lattice side, the number of averaging steps, $\theta_{j-1}$, and the coupling. The covering is at scale $a$; no maximum over all sites of the finest lattice is used.
\item The interpolation defect
\[
 B_j(t)=H^{-1}P_t^\delta(I_a\mathsf P_j-I_H\mathsf E_H)\theta_{j-1}=r_j(t)
\]
belongs to the class of (4), with $R_j^\sharp=C_J\norm{\theta_{j-1}}_\infty H^{\alpha-1}$. If $\norm{\theta_{j-1}}_\infty\le\bar b_{j-1}$ on the small-field event, for a deterministic $\bar b_{j-1}$, then for every $1\le p<\infty$,
\[
 \bigl\|\Ynorm{\alpha}{\delta}(\mathcal Q_\delta(s_j,r_j))\bigr\|_{L^p(\nu_K)}+\bigl\|\Ynorm{\alpha}{\delta}(\mathcal Q_\delta(r_j,s_j))\bigr\|_{L^p(\nu_K)}
 \le C_{J,p}g_3a^\beta(\sqrt{\Lambda_a}+\sqrt p)\,\bar b_{j-1}H^{\alpha-1}.
\]
\end{enumerate}
All assertions hold for either expansion of \cref{ch23:lem:four-piece-increment}, with the conditionally centered vector $\zeta_j$ in both. The constants in the coefficient bounds depend only on $L$, $T$, $M$, $J$, the analytic domains, the column bounds, $\alpha$, and $r$; they do not depend on $K$, $j$, $\mathfrak d_j$, $a/\delta$, the dimension, the coupling, or $\theta_{j-1}$. The constants in the conditional maximal inequalities may in addition depend on the fixed coupling, the coarse side, and the prescription of the cutoff radii. In part~(4), the constants in the coefficient bounds, conditional maximal inequalities, and normalized diameter and covering bounds may additionally depend on the prescribed constants $C_0,\ldots,C_4$, held fixed as the lattice parameters and the coupling vary. No bound on the expectation of a background radius is assumed or proved.
\end{theorem}

\begin{proof}
We first prove the deterministic assertions, then the probability estimates, and then the application to $r_j$.

\paragraph{Step 1: coefficient rows.}
By \cref{ch23:lem:kernel-reserve}, the first tensor of the reconstruction maps has bounded absolute rows and volume-normalized column sums. Each fluctuation coordinate has the volume $v_\lambda=a_\lambda^3$ of the lattice of its intermediate scale, and the finite ratios between intermediate scales imply that $C_J^{-1}a^3\le v_\lambda\le C_Ja^3$; there is no comparison with $\delta^3$. The paragraph ``Row sums and volume-normalized column sums'' in the proof of \cref{ch13:lem:cardinal-columns} establishes the numerical row and operator bounds without exponential column decay. That argument therefore applies with input mesh $a$ and output mesh $\delta$ and yields the two bounds of (1) for every fixed order $r$.

\paragraph{Step 2: increments of the rows.}
Fix $r$. A shortest coordinate path on the torus from $x$ to $y$ and the bound on rows of order $r+1$ bound the spatial increment by $C_{J,r}\dist(x,y)a^{3/2}(t+a^2)^{-5/4-r/2}$; the triangle inequality gives twice the bound of order $r$ instead. For the time increment, we integrate $\partial_tD_\delta^rW_\theta=\Delta_\delta D_\delta^rW_\theta$ from $\min(s,t)$ to $\max(s,t)$ and use the bound of order $r+2$. Combining these linear increment bounds with twice the bound on values, we obtain the stated minimum. The coordinate path has length at most $\sqrt3$ times the distance on the torus, which is absorbed into $C_{J,r}$.

\paragraph{Step 3: the linear fluctuation.}
Since $g_j/a=g_3a^{-1/2}$ and $\delta\le a$, the weighted coefficient bound of $s_j$ for $\Xnorm{\alpha}{\delta}$ is at most the supremum over $t$ of
\[
 (t+\delta^2)^{\alpha/2}g_3a^{-1/2}a^{3/2}(t+a^2)^{-3/4}\quad\text{and}\quad
 (t+\delta^2)^{(\alpha+1)/2}g_3a^{-1/2}a^{3/2}(t+a^2)^{-5/4}.
\]
Both are bounded by $C_Jg_3a(t+a^2)^{\alpha/2-3/4}\le C_Jg_3a^{\alpha-1/2}$, because $\alpha<3/2$. At a fixed coarser field, these evaluations are linear in $\zeta_j$, and their conditional mean is zero. The entries of the initial array $(g_j/a)E_\theta\zeta_j$ have coefficient norms at most $C_Jg_3a^{-1/2}$, and $a^\alpha$ times these norms is at most $C_Jg_3a^\beta$. The conditional fluctuation kernel and its Hessian bound $1/2$ are verified in \cref{ch23:lem:kernel-reserve}. By \cref{ch23:lem:input-maxima}, with $S=C_Jg_3a^\beta$, we have
\[
 \Prob_\theta\bigl\{\Xnorm{\alpha}{\delta}(s_j)>C_Jg_3a^\beta\sqrt{\Lambda_a+u}\bigr\}\le Ce^{-u}.
\]
Integrating this tail, we obtain the moment bound of (2). In detail, $\sqrt{\Lambda_a+u}\le\sqrt{\Lambda_a}+\sqrt u$, and the positive part of the normalized norm beyond $\sqrt{\Lambda_a}$ has a tail bounded by $Ce^{-cv^2}$ at level $v$. Its $p$th moment is at most $(C\sqrt p)^p$: in the integral $p\int_0^\infty v^{p-1}e^{-cv^2}\,dv$, we bound $v^{p-1}e^{-cv^2/2}$ by its maximum and integrate $e^{-cv^2/2}$. The constants of \cref{ch23:lem:input-maxima} do not depend on $p$, so $C_J$ does not depend on $p$.

\paragraph{Step 4: rows of the mixed terms.}
The bound on higher differences of $B_j=P_\cdot^\delta I_Hb$ was proved in Step 1 of the proof of \cref{ch23:lem:marked-calculus}, from the values of the interpolation at the sites of the lattice of mesh $H$ at time zero and from the splitting of the heat semigroup at later times. Its constant $C_{r,B}$ depends only on $r$, $M$, $J$, $\alpha$, $T/L^2$, and the interpolation function, and not on the array $b$ or its radius. We apply \cref{ch23:lem:marked-calculus} with $F_s=(g_j/a)W_\theta(s)$ and $h=(g_j/a)a^{3/2}=g_3a$; by (1), $F_s$ satisfies its hypotheses. For each order separately, we obtain the value rows $C_Jg_3\mathsf R_j(B_j)a\,I_{3/4}^a(t)$ and the first-difference rows $C_Jg_3\mathsf R_j(B_j)a\,I_{5/4}^a(t)$. The two orders are linear functions of $\zeta_j$ with $\mathcal F_{j-1}$-measurable coefficients. Each therefore has conditional mean zero as a field in space and time, and no covariance needs to be computed.

\paragraph{Step 5: conditional maxima of the mixed terms.}
By \cref{ch23:lem:marked-calculus}, the weighted coefficient bound of each order is $C_Jg_3\mathsf R_j(B_j)a^\beta$. We fix a coarser field in the measurable event $\{\mathsf R_j(B_j)\le R\}$. The four differences of the background were just proved, and \cref{ch23:lem:coefficient-cover,ch23:lem:coefficient-chaining} yield the conditional tail of (3) for each order. A union bound for the two tails and the triangle inequality for the sum give the assertion for $\mathcal B_\delta(B_j,s_j)$; the factor two is absorbed into $C_J$ and $C$. If $R=0$, then on this event $\mathsf R_j(B_j)=0$ and $I_Hb=B_j(0)=0$; since the interpolation reproduces $b$ at the sites of the lattice of mesh $H$, we have $b=0$, and both terms vanish identically.

\paragraph{Step 6: general backgrounds.}
For the class of (4), we condition on $\mathcal F_{j-1}$ and use the radius $R_j^\sharp$ and the four assumed difference bounds. These are the hypotheses of \cref{ch23:lem:marked-calculus,ch23:lem:coefficient-cover}. The former implies both row bounds and the common weighted bound $C_Jg_3R_j^\sharp a^\beta$; its proof treats the difference in either argument. The latter implies the bounded diameter and the covering bound \eqref{ch23:eq:normalized-cover}, independently of the cutoff and of the coupling; the heat equation gives the increments in time used there, with at most four differences of the background. Each term is linear in the conditionally centered $\zeta_j$ and has conditional mean zero. On $\{R_j^\sharp\le R\}$, \cref{ch23:lem:coefficient-chaining} implies the conditional maximum and its moments. If the radius vanishes, the bound on the background of order zero shows that both terms vanish. Every conditional event is measurable: the reconstruction and its coefficients are Borel, the lattice is finite, and suprema over continuous time are determined by rational times.

\paragraph{Step 7: the interpolation defect.}
We verify that $r_j$ belongs to the class of (4), keeping the two lattices on which it is defined. Here $a=a_j$, $H=Ba$, and $\delta=a_K$, so
\[
 \delta=a/m,\qquad m=B^{K-j}\in\N,\qquad H/\delta=B^{K-j+1}\in\N.
\]
We apply \cref{ch14:lem:signed-physical-columns} with coarse mesh $H$, fine mesh $a$, $\mathfrak d_j$ preceding averaging steps, horizon $T$, and the integer refinements just displayed. By the expansion \eqref{ch23:eq:center-expansion}, its fine reconstruction of a lattice potential $v$ on the coarser lattice is $\mathsf P_jv$, and its coarse embedding is $\mathsf E_Hv$. It follows that its difference operator is $I_a\mathsf P_j-I_H\mathsf E_H$, and with $v=\theta_{j-1}/H$ its heat evolution is $r_j$. By that lemma, for every fixed integer $q$, we have
\[
 \norm{D_\delta^qr_j(t)}_\infty\le C_{J,q}\frac{\norm{\theta_{j-1}}_\infty}{H}(t+H^2)^{-q/2}\frac{H}{\sqrt{t+H^2}}.
\]
For $z=t/H^2$, $0<\alpha<1$, and $B\ge1$ we have
\[
 (z+B^{-2})^{(\alpha+q)/2}(1+z)^{-(q+1)/2}\le(1+z)^{(\alpha-1)/2}\le1.
\]
Multiplying the bound on $\norm{D_\delta^qr_j(t)}_\infty$ by $(t+a^2)^{(\alpha+q)/2}=H^{\alpha+q}(z+B^{-2})^{(\alpha+q)/2}$, we obtain
\[
 (t+a^2)^{(\alpha+q)/2}\norm{D_\delta^qr_j(t)}_\infty\le C_{J,q}\norm{\theta_{j-1}}_\infty H^{\alpha-1}.
\]
Choosing $C_J$ large enough for $q=0,1,2,3,4$, we obtain the radius $R_j^\sharp=C_J\norm{\theta_{j-1}}_\infty H^{\alpha-1}$.

\paragraph{Step 8: moments under the conditioned Wilson measure.}
For either order separately, the conditional moment bound of (4) implies that
\[
 \Bigl(\E\bigl[\Ynorm{\alpha}{\delta}(\mathcal Q_\delta(s_j,r_j))^p\bigm|\mathcal F_{j-1}\bigr]\Bigr)^{1/p}\le C_Jg_3a^\beta(\sqrt{\Lambda_a}+\sqrt p)\norm{\theta_{j-1}}_\infty H^{\alpha-1},
\]
and the same inequality holds with the two arguments interchanged, by the separate row computation for that order. We replace $\norm{\theta_{j-1}}_\infty$ by $\bar b_{j-1}$, raise to the power $p$, and integrate over the law of $\theta_{j-1}$ under $\nu_K$. By the tower property, we obtain both $L^p(\nu_K)$ bounds, and adding them gives (5) after changing $C_{J,p}$.

\paragraph{Step 9: the expansion at zero.}
By \cref{ch23:lem:kernel-reserve}, we have the same rows and columns for $E_\theta^{(0)}$. Replacing $E_\theta$ by $E_\theta^{(0)}$ in the Schur, mixed-term, covering, and concentration arguments proves all assertions for the second expansion. The centered vector $\zeta_j$, its domain, and its law are the same in both cases.
\end{proof}

\section{The conditionally centered nonlinear residual}\label{ch23:sec:residual}

The conditionally centered nonlinear reconstruction residual $Z_j$ is the reconstructed field after subtraction of its conditional mean and of the linear term; it is not a quadratic approximation. Its quadratic part is a centered quadratic form in $\zeta_j$, to which the quadratic concentration of \cref{ch23:lem:input-maxima} applies, and the rest is bounded deterministically on the cutoff domain.

\begin{theorem}\label{ch23:thm:centered-residual}
Assume the setting of \cref{ch23:sec:setup} and the standing conventions of \cref{ch23:sec:deterministic}, and put $a=a_j$, $\theta=\theta_{j-1}$, and $\zeta=w_j-m_\theta$. Let $p_j\ge1$ bound the cutoff radii of this step, so that $\norm\zeta_\infty\le2C_Jp_j$.
\begin{enumerate}
\item The initial residual is
\[
 Z_j=g_3^2\bigl\{\mathsf B_\theta(\zeta,\zeta)-\E_\theta\mathsf B_\theta(\zeta,\zeta)\bigr\}+a^{-1}\bigl\{R_\theta(\zeta)-\E_\theta R_\theta(\zeta)\bigr\},
\]
and $\norm{a^{-1}(R_\theta-\E_\theta R_\theta)}_\infty\le C_Jg_3^3a^{1/2}p_j^3$.
\item The coefficients $b_{y;\lambda\mu}$ of $\mathsf B_\theta$ satisfy
\[
 \sup_y\sum_{\lambda,\mu}\abs{b_{y;\lambda\mu}}\le C_J,\qquad
 \sup_\lambda\frac{a^3}{v_\lambda}\sum_{y,\mu}\abs{b_{y;\lambda\mu}}\le C_J
\]
for either fixed input, where $v_\lambda$ is the cell volume of the coordinate $\lambda$ and $v_\lambda/a^3\le C_J$. Consequently
\[
 \norm{\mathsf B_\theta}_{\ell^2(\text{ordered pairs})\to L_a^2}\le C_Ja^{3/2}.
\]
For each scalar component and every fixed $r\ge0$, the symmetric coefficient matrix $\mathsf A_{t,x}^{(r)}$ of $D_\delta^rP_t^\delta I_a\mathsf B_\theta(\zeta,\zeta)$ at $x$ satisfies
\[
 \norm{\mathsf A_{t,x}^{(r)}}_{\mathrm{HS}}\vee\norm{\mathsf A_{t,x}^{(r)}}_{\mathrm{op}}\le C_{J,r}a^{3/2}(t+a^2)^{-3/4-r/2}.
\]
Centering changes only the constant term of the quadratic form, not this matrix.
\item For $0<\sigma<1-\alpha$ and every $u\ge0$,
\[
 \Prob_\theta\Bigl\{\Hnorm{\sigma}{\delta}\bigl(I_a[\mathsf B_\theta(\zeta,\zeta)-\E_\theta\mathsf B_\theta(\zeta,\zeta)]\bigr)>C_Ja^\sigma(\Lambda_a+u)\Bigr\}\le Ce^{-u},
\]
and the same bound holds for $\Hnorm{\alpha}{\delta}=\Xnorm{\alpha}{\delta}(P_\cdot^\delta\,\cdot\,)$ with $a^\alpha$ in place of $a^\sigma$. In particular, for every fixed $1\le p<\infty$, both conditionally at every $\theta_{j-1}$ and under $\nu_K$,
\begin{align*}
 \norm{\Hnorm{\sigma}{\delta}(I_aZ_j)}_p&\le C_{p,J}\bigl\{g_3^2a^\sigma(1+j)+g_3^3a^{1/2}p_j^3\bigr\},\\
 \norm{\Xnorm{\alpha}{\delta}(z_j)}_p&\le C_{p,J}\bigl\{g_3^2a^\alpha(1+j)+g_3^3a^{1/2}p_j^3\bigr\}.
\end{align*}
\item Let $B_j=x_{j-1}$, with radius $\mathsf R_j=\mathsf R_a(x_{j-1})$ as in \cref{ch23:thm:fresh-and-mixed-rows}. Each of $\mathcal Q_\delta(B_j,z_j)$ and $\mathcal Q_\delta(z_j,B_j)$ has conditional mean zero given $\mathcal F_{j-1}$. Its part that is quadratic in $\zeta$ has weighted coefficient bound, in Hilbert--Schmidt and operator norm for $\Ynorm{\alpha}{\delta}$, at most $C_J\mathsf R_jg_3^2a^\alpha$, and its remaining centered part has $\Ynorm{\alpha}{\delta}$ norm at most $C_J\mathsf R_jg_3^3a^{1/2}p_j^3$. In particular, on $\{\mathsf R_j\le R\}$, each order and their sum satisfy
\[
 \Prob\Bigl\{\Ynorm{\alpha}{\delta}(\mathcal B_\delta(B_j,z_j))>C_JR\bigl[g_3^2a^\alpha(\Lambda_a+u)+g_3^3a^{1/2}p_j^3\bigr]\Bigm|\mathcal F_{j-1}\Bigr\}\le Ce^{-u}.
\]
\end{enumerate}
The constants in the coefficient bounds have the dependence stated in \cref{ch23:thm:fresh-and-mixed-rows}; the constants in the maximal and $L^p$ bounds may in addition depend on the fixed $\gamma$, $n$, $p$, and $\sigma$. All constants are uniform in $K\ge j$, in the number of preceding averaging steps, in $\theta_{j-1}$, in the dimension, and in $a/\delta$. Here $p_j\le C_\gamma(1+j)$, and the factor $1+j$ absorbs $\Lambda_a$ at the fixed coarse side $n$; this does not give uniformity as $n\to\infty$. All norms include the first-difference component at short times. Both expansions of \cref{ch23:lem:four-piece-increment} are allowed.
\end{theorem}

\begin{proof}
The proof has five steps: the exact form of $Z_j$, the coefficient bounds, the maximal inequality for the quadratic part, the remainder and the moments, and the two mixed terms.

\paragraph{Step 1: the exact residual.}
We take the conditional expectation of the Taylor expansion \eqref{ch23:eq:taylor-at-mean}; its linear term has expectation zero. Subtracting this conditional expectation, then the linear term, and dividing by $a$, we obtain
\[
 Z_j=\frac{g_j^2}{a}\bigl(\mathsf B_\theta(\zeta,\zeta)-\E_\theta\mathsf B_\theta(\zeta,\zeta)\bigr)+\frac1a\bigl(R_\theta(\zeta)-\E_\theta R_\theta(\zeta)\bigr).
\]
Since $g_j^2/a=g_3^2$, this is the identity of (1). By \eqref{ch23:eq:taylor-remainder} and $\norm\zeta_\infty\le2C_Jp_j$, the centered remainder is at most $2C_Jg_j^3p_j^3/a=C_Jg_3^3a^{1/2}p_j^3$.

\paragraph{Step 2: coefficient bounds.}
We apply the row and column bounds of \cref{ch23:lem:kernel-reserve} to the scalar coefficients of $\mathsf B_\theta$. A fluctuation coordinate on its intermediate lattice contributes its own volume $v_\lambda$, and converting the output volume to $a^3$, we obtain the two bounds of (2); the same holds with $\mu$ as the fixed input. The normalization by $g_j^2$ introduces only the fixed ratios of intermediate couplings, and the coefficients do not depend on the realized value of $w_j$. \Cref{ch23:lem:pair-schur} now implies the operator bound for pairs and the bounds on the matrices $\mathsf A_{t,x}^{(r)}$. The symmetric coefficient matrix represents the same quadratic polynomial, and subtracting the conditional mean changes only its constant term.

\paragraph{Step 3: the maximal inequality for the quadratic part.}
Let $f_y=\mathsf B_\theta(\zeta,\zeta)_y-\E_\theta\mathsf B_\theta(\zeta,\zeta)_y$. We first treat short times explicitly, including the first difference. For every $0<\eta<3/2$, by heat contraction and the bound on differences of the cardinal interpolation, we have
\begin{align*}
 \sup_{0\le t\le a^2}(t+\delta^2)^{\eta/2}\norm{P_t^\delta I_af}_\infty&\le C_\eta a^\eta\max_y\abs{f_y},\\
 \sup_{0\le t\le a^2}(t+\delta^2)^{(\eta+1)/2}\norm{D_\delta P_t^\delta I_af}_\infty&\le C_\eta a^\eta\max_y\abs{f_y}.
\end{align*}
In the second line, we commute $D_\delta$ with the heat semigroup and use $\norm{D_\delta I_af}_\infty\le Ca^{-1}\max_y\abs{f_y}$. There are only $C(L/a)^3$ scalar entries on the right, and the matrix of each entry has Hilbert--Schmidt and operator norm at most $C_J$, by its absolute row. For $t\ge a^2$, by (2), the weighted coefficient matrices have norms at most
\[
 C_{J,q}a^{3/2}(t+a^2)^{(\eta-3/2)/2}\le C_{J,q}a^\eta,\qquad q=0,1,
\]
where the weight is $(t+\delta^2)^{\eta/2}$ for the value and $(t+\delta^2)^{(\eta+1)/2}$ for the difference. This proves the bound $C_Ja^\eta$ for the weighted coefficient bound, including its first-difference component. By the Hessian bound verified in \cref{ch23:lem:kernel-reserve}, the quadratic part of \cref{ch23:lem:input-maxima} applies; taking its union over short-time entries and its net at scale $a$, we obtain
\[
 \Prob_\theta\bigl\{\Hnorm{\eta}{\delta}(I_af)>C_Ja^\eta(\Lambda_a+u)\bigr\}\le Ce^{-u}.
\]
We take $\eta=\sigma$ for the first bound of (3), and $\eta=\alpha$ for the second; in the latter case $\Hnorm{\alpha}{\delta}(I_af)$ is the same heat expression $\Xnorm{\alpha}{\delta}(P_\cdot^\delta I_af)$. No restriction on $\eta$ coming from products is needed for this heat estimate; only the later products require $\alpha+\sigma<1$.

\paragraph{Step 4: the remainder and the moments.}
Let $e=a^{-1}(R_\theta-\E_\theta R_\theta)$ and $\epsilon_j=C_Jg_3^3a^{1/2}p_j^3$. By the bounds on the cardinal interpolation and on the heat kernel, we have
\[
 \norm{P_t^\delta I_ae}_\infty\le\epsilon_j,\qquad
 \norm{D_\delta P_t^\delta I_ae}_\infty\le C_J\epsilon_j(t+a^2)^{-1/2}.
\]
In particular, both $\Hnorm{\sigma}{\delta}(I_ae)$ and $\Hnorm{\alpha}{\delta}(I_ae)$ are at most $C_{J,T,L,\alpha,\sigma}\epsilon_j$. For example, the difference component is bounded by $C\epsilon_j(t+a^2)^{\eta/2}$ after multiplication by its weight, for either $\eta=\sigma$ or $\eta=\alpha$, and the horizon and $a\le L/4$ bound the last factor. Integrating the quadratic tail of Step 3, we obtain the conditional moment bound $C_{p,J}a^\eta(\Lambda_a+p+1)$. Since $\Lambda_{a_j}\le C_{n,B}(1+j)$, combining this with the deterministic bound on the remainder, we find the two conditional $L^p$ bounds of (3). For fixed $p$, we raise these conditional bounds to the power $p$ and integrate over the law of $\mathcal F_{j-1}$ under $\nu_K$; the tower property gives the same bounds under $\nu_K$. This changes neither the law of the coarsest configuration nor the conditional kernels of the finer variables.

\paragraph{Step 5: the mixed terms.}
We first treat the quadratic part. Let $V_s=P_s^\delta I_a\mathsf B_\theta(\zeta,\zeta)$, regarded as a coefficient map from ordered pairs of fluctuation coordinates; its rows and operator norm are bounded by \cref{ch23:lem:pair-schur}. We apply \cref{ch23:lem:marked-calculus} with $F_s=g_3^2V_s$ and $h=g_3^2a^{3/2}$; the background $x_{j-1}=P_\cdot^\delta I_HA_{j-1}$ satisfies its hypotheses with $R=\mathsf R_j$. The unweighted value rows and first-difference rows of either order are
\[
 C_J\mathsf R_jg_3^2a^{3/2}I_{3/4}^a(t)\qquad\text{and}\qquad C_J\mathsf R_jg_3^2a^{3/2}I_{5/4}^a(t),
\]
respectively, and after weighting they are at most $C_J\mathsf R_jg_3^2a^\alpha$. Rows indexed by pairs have the Hilbert--Schmidt norms of the corresponding matrices, and symmetrization gives the same bound for the operator norm. Centering the quadratic polynomial at its conditional expectation centers the Duhamel term, because, with the background fixed, the term is a fixed linear function of its initial input.

We prove the bound for the remaining part directly. Let $V_s^e=P_s^\delta I_ae$. By the bounds of Step 4 and the radius of the background, we have, in either order,
\[
 \norm{\mathcal N_\delta(B_j(s),V_s^e)}_\infty+\norm{\mathcal N_\delta(V_s^e,B_j(s))}_\infty\le C_J\mathsf R_j\epsilon_j(s+a^2)^{-p_\alpha}.
\]
For the value of a Duhamel term, contraction and integration give $C\mathsf R_j\epsilon_j(t+\delta^2)^{1-p_\alpha}$. For its first difference, we put the difference on the outer heat kernel and use \cref{ch23:lem:physical-heat}; this gives the bound
\[
 C_J\mathsf R_j\epsilon_j\int_0^t(t-s+\delta^2)^{-1/2}(s+a^2)^{-p_\alpha}\,ds\le C_J\mathsf R_j\epsilon_j(t+\delta^2)^{1/2-p_\alpha}.
\]
To check the last inequality, we replace $s+a^2$ by $s+\delta^2$ and split the integral at $t/2$; both exponents are below one, and for $t\le\delta^2$ the length of the interval suffices. The weights of $\Ynorm{\alpha}{\delta}$ for the value and the difference leave the same nonnegative power $(t+\delta^2)^{\alpha/2}$. This proves the bound $C_J\mathsf R_j\epsilon_j$ for the $\Ynorm{\alpha}{\delta}$ norm. The same bound follows from \cref{ch21:lem:ordered-duhamel-products} applied on the lattice of mesh $\delta=L/(nB^K)$, with first argument the heat path $B_j$, bounded in $\Xnorm{\alpha}{\delta}$, and second argument the heat evolution of $I_ae$, bounded in $\Hnorm{\sigma}{\delta}$: there $\Xnorm{\alpha}{\delta}(B_j)\le\mathsf R_j$, $\Hnorm{\sigma}{\delta}(I_ae)\le C\epsilon_j$ by Step 4, $\alpha+\sigma<1$, and $T$ is fixed. No hypothesis $\delta\le1$ is needed there: when $\delta>1$, the clause of that lemma for coarse meshes applies to the finitely many integers $4\le nB^K<L$ at this fixed $L$, and the maximum of its constants over these meshes is an allowed constant.

Conditional on $\mathcal F_{j-1}$, the map from $Z_j$ to either Duhamel term is linear, and $\E(Z_j\mid\mathcal F_{j-1})=0$. Hence the term, including the remaining part, has conditional mean zero. On $\{\mathsf R_j\le R\}$, the quadratic part of \cref{ch23:lem:input-maxima} implies the threshold $Rg_3^2a^\alpha(\Lambda_a+u)$, and the deterministic bound just proved yields the threshold $Rg_3^3a^{1/2}p_j^3$. A union bound over the two orders gives the estimate for each order and for their sum.

Finally, for the expansion at zero, \cref{ch23:lem:kernel-reserve} provides the second tensor $\mathsf B_\theta^{(0)}$ with the same column bounds, and the remainder $\widetilde R_\theta$ of \cref{ch23:lem:four-piece-increment} has, after centering, the same deterministic bound. The Schur and mixed-term arguments then apply to this second decomposition.
\end{proof}

\section{The quadratic Duhamel term of the linear fluctuation}\label{ch23:sec:square}

The last estimate of this section concerns $\mathcal Q_\delta(s_j,s_j)$. Its centered part is a quadratic form in $\zeta_j$, and its conditional mean is in general not zero. The mean vanishes when the coarser field is the identity, by the invariance of the conditional law under global color rotations; at a nonzero coarser field we bound it by comparing the covariance of the linear reconstruction term with its value at the identity.

\begin{theorem}\label{ch23:thm:fresh-square}
Assume the setting of \cref{ch23:sec:setup} and the standing conventions of \cref{ch23:sec:deterministic}, and put $a=a_j$ and $r_\theta=\norm{\theta_{j-1}}_\infty$. Either expansion of \cref{ch23:lem:four-piece-increment} may be used.
\begin{enumerate}
\item For each translated bracket in the quadratic coefficient $\mathcal N_\delta$, and for their sum, the matrix $\mathsf C_{s,x}^{(r)}$ of the quadratic form $D_\delta^r\mathcal N_\delta(s_j(s),s_j(s))(x)$ in $\zeta_j$ satisfies
\[
 \norm{\mathsf C_{s,x}^{(r)}}_{\mathrm{HS}}\vee\norm{\mathsf C_{s,x}^{(r)}}_{\mathrm{op}}\le C_Jg_3^2a^2(s+a^2)^{-2-r/2},\qquad r=0,1.
\]
The corresponding matrices $\mathsf A_{t,x}^{(r)}$ of $D_\delta^r\mathcal Q_\delta(s_j,s_j)(t,x)$ satisfy
\[
 \norm{\mathsf A_{t,x}^{(r)}}_{\mathrm{HS}}\vee\norm{\mathsf A_{t,x}^{(r)}}_{\mathrm{op}}\le C_Jg_3^2\frac{t}{t+a^2}\,a^{3/2}(t+a^2)^{-3/4-r/2},\qquad r=0,1,
\]
and hence the weighted coefficient bound of $\mathcal Q_\delta(s_j,s_j)$ for $\Ynorm{\alpha}{\delta}$ is $C_Jg_3^2a^{2\alpha-1}$. These coefficients keep the physical factor $\delta^3$ of the heat semigroup and the meshes of the input coordinates; no factor $(a/\delta)^{3/2}$ is lost. Every further fixed difference in space or time needed for the covering at scale $a$ is bounded by a fixed power of $a^{-1}$, with a constant depending on its order, and with the same factor $g_3^2$.
\item Regard the normalized first derivative of the reconstruction as a jointly analytic function of the unscaled coarser field and the coupling-scaled fluctuation inputs $q_{j,i}=g_{j,i}w_i$, before its base point in these inputs is evaluated at the conditional mean. Choose an inner polydisc whose gaps from the fixed larger polydisc are $\eta_\lambda>0$ in each coordinate, and evaluate the bounds of (1) on the larger polydisc. For every finite multi-index $\mathbf k$, the bounds of (1) for the source and Duhamel coefficients hold for the derivatives $\partial^{\mathbf k}$, with the additional factor $\mathbf k!\prod_\lambda\eta_\lambda^{-k_\lambda}$. If an input coordinate on mesh $a_\lambda$ is written instead as a lattice potential, or as a normalized fluctuation variable of coupling $g_\lambda$, it contributes the factor $a_\lambda^{k_\lambda}$, or $g_\lambda^{k_\lambda}$, respectively, and each difference at the location of that input may cost $2/a_\lambda$. Coordinates of the coarser field use the mesh $H$, the $q$ coordinates use the mesh of their intermediate scale, and none uses $\delta$. These derivatives are taken with the conditional centering held fixed; they are not derivatives of $m_\theta$ or of the conditional law.
\item Let $\Sigma_\theta$ be the conditional fluctuation covariance of $w_j$ and $\mathsf Z_\theta=E_\theta\Sigma_\theta E_\theta^{\mathsf T}$. Then $\norm{\mathsf Z_\theta-\mathsf Z_0}_{\mathrm{op}}\le C_Jr_\theta$, and $\mathsf Z_0$ is proportional to the identity in the color indices. The conditional mean of the Duhamel term satisfies
\begin{align*}
 \norm{\E_\theta\mathcal Q_\delta(s_j,s_j)(t)}_\infty&\le C_Jg_3^2r_\theta\frac{t}{t+a^2},\\
 \norm{D_\delta\E_\theta\mathcal Q_\delta(s_j,s_j)(t)}_\infty&\le C_Jg_3^2r_\theta(t+a^2)^{-1/2}\min(1,t/a^2),\\
 \Ynorm{\alpha}{\delta}(\E_\theta\mathcal Q_\delta(s_j,s_j))&\le C_{J,T,\alpha}g_3^2r_\theta.
\end{align*}
These means vanish when the coarser field is the identity, and they are kept when it is not.
\item For every $u\ge0$,
\[
 \Prob_\theta\Bigl\{\Ynorm{\alpha}{\delta}\bigl(\mathcal Q_\delta(s_j,s_j)-\E_\theta\mathcal Q_\delta(s_j,s_j)\bigr)>C_Jg_3^2a^{2\alpha-1}[\log(2+L/a)+u]\Bigr\}\le Ce^{-u}.
\]
\item Let $b_0=\rho_0$ and $b_i=\rho_0a_{\mathrm{cap}}^{\,i}+C_Jg_3\sqrt{a_i}\,p_i$ for $i\ge1$ be the deterministic bounds on $\norm{\theta_i}_\infty$ on the small-field event, as in \cref{ch14:thm:quadratic-ancestor-return}, with $a_{\mathrm{cap}}\sqrt B<1$. Then
\[
 \sup_{K\ge j}\E_{\nu_K}\Ynorm{\alpha}{\delta}(\mathcal Q_\delta(s_j,s_j))\le C_Jg_3^2\bigl\{a_j^{2\alpha-1}(1+j)+b_{j-1}\bigr\}.
\]
The right sides are summable over $j$, with tails that vanish uniformly in $K$, and each fixed higher moment satisfies the analogous bound.
\end{enumerate}
The constants in the coefficient and mean bounds depend only on $L$, $T$, $M$, $J$, $\alpha$, and the fixed analytic, covariance, and column bounds; they do not depend on the coupling, $\theta_{j-1}$, $K$, $j$, the number of preceding averaging steps, or $a/\delta$. The constants in the maximal inequalities may in addition depend on the fixed coupling, the coarse side, and the prescription of the cutoff radii.
\end{theorem}

The long-time bound in (1) is the main analytic point. Integrating the bound on the source alone would lose the averaging of the outer heat kernel over the cells of the input lattice. Instead, for $u=t-s\ge a^2$, we factor the coefficient matrix through physical space,
\[
 \ell^2(w)\xrightarrow{\ D_\delta W_s\ }L^2_\delta\xrightarrow{\ M_{D_\delta^rp_u^\delta(x,\cdot)}\ }L^2_\delta\xrightarrow{\ W_s^*\ }\ell^2(w),
\]
where $M_k$ denotes multiplication by $k$ and $W_s^*$ is the adjoint with respect to $L^2_\delta$. In the computation of the mean, on the other hand, the covariance enters as the counting matrix $\mathsf Z_\theta$ between counting rows.

\begin{proof}
The proof has eight steps: the source matrices, the Duhamel matrices for long and short times, their weighted bounds, higher differences, derivatives in unscaled coordinates, the conditional mean, and the maximal and summability claims.

\paragraph{Step 1: the source matrices.}
We use the quadratic coefficient of \cref{ch21:lem:wilson-local-algebra} on the same periodic lattice of side $nB^K\ge4$ and mesh $\delta$ as in \cref{ch23:lem:marked-calculus}. Set $\lambda=g_j/a=g_3a^{-1/2}$ and $W_s=P_s^\delta I_aE_\theta$. For one scalar color component of one translated bracket of the ordered source, the coefficient matrix is a fixed finite sum of rank-one matrices
\[
 \lambda^2\,l_s\otimes m_s,
\]
where $l_s$ is a translated value row of $W_s$ and $m_s$ is a translated first-difference row of $W_s$.
The color coefficients are the structure constants of $\su$, which correspond to the cross product on $\R^3$. The counting Hilbert--Schmidt norm of $l\otimes m$ is $\norm l_2\norm m_2$. At output order $r=0,1$, the product rule distributes a total of $r+1$ differences over the two rows. By \cref{ch23:thm:fresh-and-mixed-rows}(1), at each $(s,x)$,
\[
 \norm{\mathsf C_{s,x}^{(r)}}_{\mathrm{HS}}\le C_J\lambda^2a^3(s+a^2)^{-3/2-(r+1)/2}=C_Jg_3^2a^2(s+a^2)^{-2-r/2}.
\]
Symmetrization gives the same quadratic polynomial and does not increase this bound, and the operator norm is at most the Hilbert--Schmidt norm. This proves the first bound of (1) for each translated bracket and, by the triangle inequality, for the ordered source, which is their finite sum.

\paragraph{Step 2: long times.}
Let $u=t-s\ge a^2$, and fix one translated scalar summand. After $r$ output differences on the heat kernel, its coefficient for the outer heat semigroup has the form
\[
 \lambda^2W_s^*M_{D_\delta^rp_u^\delta(x,\cdot)}D_\delta W_s,
\]
with the fixed translations and color projections inserted in their places. For a multiplier $k$, expanding in an orthonormal basis of $\ell^2(w)$, we find
\[
 \norm{M_kD_\delta W_s}_{\mathrm{HS}}^2=\delta^3\sum_y\abs{k(y)}^2\norm{D_\delta W_s(y,\cdot)}_2^2.
\]
Translations and color projections change only the constant. The ideal inequality $\norm{AB}_{\mathrm{HS}}\le\norm A_{\mathrm{op}}\norm B_{\mathrm{HS}}$, obtained by summing $\norm{ABe_i}^2\le\norm A_{\mathrm{op}}^2\norm{Be_i}^2$ over the basis, implies that
\begin{align*}
 \norm{\lambda^2W_s^*M_{D_\delta^rp_u^\delta}D_\delta W_s}_{\mathrm{HS}}
 &\le C_J\lambda^2a^{3/2}\,a^{3/2}(s+a^2)^{-5/4}u^{-3/4-r/2}\\
 &=C_Jg_3^2a^2(s+a^2)^{-5/4}u^{-3/4-r/2}.
\end{align*}
Here we used the operator norm of $W_s$ from \cref{ch23:thm:fresh-and-mixed-rows}(1) and the $L^2_\delta$ bound on the heat kernel from \cref{ch23:lem:physical-heat}. The factor $\delta^3$ is part of the identity, and therefore neither a counting norm over the output lattice nor a factor $(a/\delta)^{3/2}$ occurs.

\paragraph{Step 3: short times.}
For $0\le u<a^2$, we commute the output differences onto the source and use heat contraction on the matrix-valued field. By the bound of Step 1, we have
\[
 \norm{\mathsf A_{u,s,x}^{(r)}}_{\mathrm{HS}}\vee\norm{\mathsf A_{u,s,x}^{(r)}}_{\mathrm{op}}\le C_Jg_3^2a^2(s+a^2)^{-2-r/2},
\]
where $\mathsf A_{u,s,x}^{(r)}$ is the matrix of the integrand at time $s$. The differences of the smooth cardinal interpolation up to order two justify this bound also at $s=0$.

\paragraph{Step 4: integration in time and weights.}
For $t\le2a^2$, the source bound and contraction give $C_Jg_3^2ta^{-2-r}$, which is at most a fixed multiple of the claimed bound and retains its factor $t/(t+a^2)$. For $t\ge2a^2$, we split the integral at $s=t/2$. On the early half, $u\ge t/2\ge a^2$, and
\[
 a^2\int_0^{t/2}(s+a^2)^{-5/4}u^{-3/4-r/2}\,ds\le Ca^{3/2}t^{-3/4-r/2},
\]
because $\int_0^\infty(s+a^2)^{-5/4}\,ds=4a^{-1/2}$. On the part of the late half with $u\ge a^2$, the bound is
\[
 Ca^2t^{-5/4}\int_{a^2}^{t/2}u^{-3/4-r/2}\,du.
\]
For $r=0$ this is at most $Ca^2t^{-1}$, which is at most $Ca^{3/2}t^{-3/4}$ since $a^2\le t$; for $r=1$ the integral is at most $Ca^{-1/2}$, and the bound is $Ca^{3/2}t^{-5/4}$. The final interval $u<a^2$ contributes at most $Ca^4t^{-2-r/2}$, which is at most $Ca^{3/2}t^{-3/4-r/2}$ for the same reason. Multiplying by $g_3^2$, and noting that $t/(t+a^2)$ lies between $1/2$ and $1$ in this range, we obtain the bound of (1) at all times.

For either component of $\Ynorm{\alpha}{\delta}$, replacing the weight $t+\delta^2$ by the larger $t+a^2$ leaves the power $(t+a^2)^{\alpha-5/4}$ in that bound, and this exponent is negative. The supremum is therefore at most $C_Jg_3^2a^{3/2}(a^2)^{\alpha-5/4}=C_Jg_3^2a^{2\alpha-1}$. The factor $t/(t+a^2)$ remains in the unweighted bound; in particular the Duhamel term vanishes at $t=0$.

\paragraph{Step 5: higher differences.}
Every further fixed spatial difference follows by distributing differences in the finite translated products and on the rows of the heat-smoothed interpolation kernel. For a polynomial bound, it suffices to put all outer differences on the smooth source. If the total spatial order is $q$ and the time order is $k$, the source coefficients are bounded in Hilbert--Schmidt norm by $C_{J,q,k}g_3^2a^{-2-q-2k}$ on $[0,T]$. The Duhamel coefficients are bounded by $T$ times this bound at time order zero, and their time derivative is the source plus the discrete Laplacian of the Duhamel term. This proves the bounds by fixed powers of $a^{-1}$, with the factor $g_3^2$.

\paragraph{Step 6: derivatives in the unscaled coordinates.}
We use the bounds on the absolute joint Taylor coefficients verified in \cref{ch23:lem:kernel-reserve}, and we choose the evaluation and larger polydiscs there, with the displayed gaps. Before the conditional mean is substituted, we regard $E$ as a function of the unscaled coarser field and of the base point $q$ in the coupling-scaled fluctuation inputs. The scalar quadratic coefficient matrices above are holomorphic functions of these variables: they use bilinear transposes, and neither complex conjugation nor a conditional covariance. Repeating the absolute row, Schur, and heat arguments with the coefficient bounds valid on the larger polydisc, we find that the bounds of (1) hold there. For a finite multi-index $\mathbf k$, we iterate the Cauchy integral formula on circles of radii $\eta_\lambda$ about the evaluation point. For a matrix $A(q)$ in finite dimensions, this gives
\[
 \partial^{\mathbf k}A(q)=\frac{\mathbf k!}{(2\pi i)^{\abs{\supp\mathbf k}}}\int\cdots\int\frac{A(q+z)\prod_{\lambda\in\supp\mathbf k}dz_\lambda}{\prod_{\lambda\in\supp\mathbf k}z_\lambda^{k_\lambda+1}}.
\]
This identity follows by expanding the power series on slightly smaller circles, integrating term by term, and noting that a nonconstant Fourier monomial integrates to zero over a circle; one then increases the circles to the chosen radii. By the triangle inequality in Hilbert--Schmidt or operator norm, the integral is at most the bound on the larger polydisc times $\mathbf k!\prod_\lambda\eta_\lambda^{-k_\lambda}$, and the constants of the heat estimates are unaffected. If the input coordinate is $q_\lambda=a_\lambda A_\lambda$ or $q_\lambda=g_\lambda w_\lambda$, the chain rule gives the factor $a_\lambda^{k_\lambda}$ or $g_\lambda^{k_\lambda}$. For an array at an input location on mesh $a_\lambda$, the bound $\norm{D_{a_\lambda}f}\le2a_\lambda^{-1}\norm f$ gives the possible cost of a difference. Coordinates of the coarser field and the $q$ coordinates keep their own meshes. Only after the differentiation do we evaluate at the real base point given by the conditional mean; this base point and the conditional law are held fixed throughout.

\paragraph{Step 7: the conditional mean.}
We first treat the expansion at the conditional mean. We repeat the single-kernel calculation in Step~1 of the proof of \cref{ch14:thm:quadratic-ancestor-return}, leading to \eqref{ch14:eq:covariance-response}, for the replacement reconstruction of \cref{ch23:lem:kernel-reserve}, tracking uniformity below $g_*$. The unchanged conditional kernel satisfies
\[
 \norm{\Sigma_\theta}_{\mathrm{op}}\le2,\qquad
 \norm{\Sigma_\theta-\Sigma_0}_{\mathrm{op}}\le C_Jt_jp_j^3r_\theta,\qquad
 \norm{m_\theta}_\infty\le C_Jt_jr_\theta
\]
by \cref{ch10:thm:actual-means-and-scores}. The coarse-field segment and the coupling-scaled mean segment lie in the fixed evaluation product. The latter has length at most $C_Jg_jt_jr_\theta$, and the mean at zero coarse field is zero. The normalized joint coefficient bounds of \cref{ch23:lem:kernel-reserve} and Schur's test therefore give $\norm{E_\theta}_{\mathrm{op}}+\norm{E_0}_{\mathrm{op}}\le C_J$ and $\norm{E_\theta-E_0}_{\mathrm{op}}\le C_Jr_\theta$, with constants uniform below $g_*$. The ratios of intermediate couplings and cell volumes contribute only fixed $M,J$ factors. The identity
\[
 \begin{split}
 E_\theta\Sigma_\theta E_\theta^{\mathsf T}-E_0\Sigma_0E_0^{\mathsf T}
 ={}&(E_\theta-E_0)\Sigma_\theta E_\theta^{\mathsf T}
       +E_0(\Sigma_\theta-\Sigma_0)E_\theta^{\mathsf T}\\
    &+E_0\Sigma_0(E_\theta-E_0)^{\mathsf T}
 \end{split}
\]
then gives
\[
 \norm{\mathsf Z_\theta-\mathsf Z_0}_{\mathrm{op}}=\norm{E_\theta\Sigma_\theta E_\theta^{\mathsf T}-E_0\Sigma_0E_0^{\mathsf T}}_{\mathrm{op}}\le C_Jr_\theta(1+t_jp_j^3)\le C_Jr_\theta,
\]
because the common upper bound on the couplings bounds $t_jp_j^3$, by \eqref{ch23:eq:implemented-gates}. The conditional covariance $\Sigma_\theta$ itself is that of the unchanged kernel in \cref{ch10:thm:actual-means-and-scores}. The reference $\mathsf Z_0$ is built from the conditional law at the zero coarser field. The blocks of its covariance in the color indices are scalar, and so is the linear coefficient at the zero coarser field. Hence $\mathsf Z_0$ is proportional to the identity in the color indices, with all its spatial correlations kept.

Here $\mathsf Z_\theta$ is the counting matrix of \cref{ch23:sec:setup}, and its operator norm is the counting operator norm. The physical operator $a^3\mathsf Z_\theta$ is not inserted between counting rows, and the adjoint in the factorization of Step 2 is a different object.

Let $V_s=P_s^\delta I_a$ be the heat evolution of the cardinal interpolation with identity input. For one bracket and one color component, the expected source is the contraction of two rows of $V_s$ against $\lambda^2\mathsf Z_\theta$. The contraction against $\mathsf Z_0$ vanishes: its two color indices enter through $\delta_{bc}$, while the bracket coefficient $\epsilon_{bcd}$ is antisymmetric in $b$ and $c$. This holds for every translation and difference in the quadratic coefficient. Equivalently, the expected vector is fixed by every adjoint color rotation, and such a vector is zero. We subtract this vanishing contraction and use the operator norm of $\mathsf Z_\theta-\mathsf Z_0$ between the rows of $V_s$. By \cref{ch13:lem:cardinal-columns} with identity input, or by the Schur argument of \cref{ch23:lem:pair-schur},
\[
 \norm{\E_\theta D_\delta^r\mathcal N_\delta(s_j(s),s_j(s))}_\infty\le C_Jg_3^2r_\theta a^2(s+a^2)^{-2-r/2},\qquad r=0,1.
\]

For the value, heat contraction and the exact integral
\[
 a^2\int_0^t(s+a^2)^{-2}\,ds=\frac{t}{t+a^2}
\]
give the first bound of (3). For the first difference at $t\le a^2$, the differentiated source integrates to $C_Jg_3^2r_\theta ta^{-3}$, which is at most $C_Jg_3^2r_\theta(t+a^2)^{-1/2}(t/a^2)$. For $t\ge a^2$, we split at $s=t/2$. On the early half, we put the difference on the outer heat kernel and use its $L^1$ bound; the contribution is at most
\[
 C_Jg_3^2r_\theta t^{-1/2}a^2\int_0^{t/2}(s+a^2)^{-2}\,ds\le C_Jg_3^2r_\theta t^{-1/2}.
\]
On the late half, we put the difference on the source and contract by the heat semigroup, which gives $C_Jg_3^2r_\theta a^2t(t+a^2)^{-5/2}\le C_Jg_3^2r_\theta t^{-1/2}$. This proves the second bound of (3) in both regimes. The weight of the value has the positive exponent $\beta$, and the weight of the difference leaves the bounded power $(t+a^2)^{\alpha-1/2}$; the fixed horizon and $a\le L/4$ then give the bound on $\Ynorm{\alpha}{\delta}$ of the mean.

For the expansion at zero, the same covariance comparison follows from \cref{ch23:lem:kernel-reserve}: we integrate the derivative of $E_\theta^{(0)}$ in the coarser field along the segment to the zero coarser field, and use the bound on $\Sigma_\theta-\Sigma_0$ of \cref{ch10:thm:actual-means-and-scores}. At the zero coarser field, $m_0=0$, which implies that the reference covariance and the reference linear tensor are the same for both expansions. The contraction above then implies the same bounds on the mean.

\paragraph{Step 8: maxima and summability.}
At a fixed coarser field, the Duhamel term is a quadratic polynomial in the centered vector $\zeta_j$. Its matrices are bounded in (1), and its conditional mean in (3). By the Hessian bound verified in \cref{ch23:lem:kernel-reserve}, \cref{ch23:lem:input-maxima} applies with $S=C_Jg_3^2a^{2\alpha-1}$; its proof uses the Duhamel factor at very short times and the polynomial bounds of Step 5 afterwards, and it covers both the value and the first-difference components. We obtain the centered tail (4), with $\Lambda_a=\log(2+L/a)$.

For each fixed $p\ge1$, integrating this conditional tail and adding the bound on the mean, we obtain
\[
 \Bigl(\E_\theta\Ynorm{\alpha}{\delta}(\mathcal Q_\delta(s_j,s_j))^p\Bigr)^{1/p}\le C_{p,J}g_3^2\bigl\{a_j^{2\alpha-1}(\Lambda_{a_j}+p+1)+r_\theta\bigr\}.
\]
The deterministic bound \eqref{ch23:eq:coarser-field-bound}, from \cref{ch12:lem:backward-law}, with $C_J\ge C_{\mathrm{cap},J}$ and with the bound on the coarsest field denoted by $\rho_0$, implies that $r_\theta\le b_{j-1}$ on the small-field event; this is the bound used in \cref{ch14:thm:quadratic-ancestor-return}. We integrate the conditional bound on the $p$th moment over the law of $\theta_{j-1}$ under $\nu_K$ and use $\Lambda_{a_j}\le C_{n,B}(1+j)$. For $p=1$, we obtain the bound of (5), and the same computation gives its versions for fixed higher moments.

Finally, if $c>0$ and $q\ge0$, then, since $a_{m+h}=a_mB^{-h}$ and $1+m+h\le(1+m)(1+h)$,
\[
 \sum_{j\ge m}a_j^c(1+j)^q\le a_m^c(1+m)^q\sum_{h\ge0}B^{-ch}(1+h)^q<\infty.
\]
The last series converges because geometric decay eventually dominates the polynomial factor, and the right side tends to zero as $m\to\infty$. We apply this with $c=2\alpha-1>0$ and $c=1/2$, and we sum the geometric sequence $\rho_0a_{\mathrm{cap}}^{j-1}$ separately; the condition $a_{\mathrm{cap}}\sqrt B<1$ implies $a_{\mathrm{cap}}<1$. Since $p_j\le C_\gamma(1+j)$, every tail is summable, uniformly in $K$. The deterministic majorants do not depend on $K$ or on the coarser field, and therefore the convergence over short scales is uniform in the number of steps, at fixed coupling and coarse side.
\end{proof}

\begin{remark}\label{ch23:rem:centering-scope}
The mixed terms with one conditionally centered input have conditional mean zero. The centered part of the contribution $\mathcal Q_\delta(s_j,s_j)$ to the quadratic Picard term is summable because $2\alpha-1>0$; its mean is summable because $\norm{\theta_{j-1}}_\infty\le b_{j-1}$.
\end{remark}

\chapter{Conditional means and propagated fluctuations}\label{ch24:chapter}

This section completes the estimates of \cref{ch23:chapter} on the heat evolution of the reconstructed field and its quadratic Picard term under the conditioned Wilson measure. Recall the decomposition of \cref{ch23:lem:four-piece-increment},
\[
 x_j-x_{j-1}=s_j+z_j+r_j+u_j,
\]
where $s_j$ is the centered linear fluctuation term, $z_j$ the centered nonlinear heat term, $r_j$ the interpolation defect, and $u_j$ the predictable term. The latter is $u_j=P_\cdot^\delta I_{a_j}[U_j^{\mathrm{cl}}+m_j^{\mathrm{ph}}]$, the heat evolution of the sum of the nonlinear part $U_j^{\mathrm{cl}}$ of the zero-fluctuation reconstruction and the conditional mean correction $m_j^{\mathrm{ph}}$. \Cref{ch23:chapter} proved the fluctuation estimates for $s_j$ and $z_j$; \cref{ch25:chapter} combines them with the estimates proved here to bound all ordered products. Here we treat the terms built only from $r_j$ and $u_j$. For the quadratic Picard term, these are $\mathcal B_\delta(x_{j-1},r_j)$ and $\mathcal Q_\delta(r_j,r_j)$. The products involving $u_j$ are handled in \cref{ch25:chapter} by the bilinear estimate of \cref{ch21:lem:ordered-duhamel-products}, once $u_j$ is bounded in the heat norm $\Hnorm{\sigma}{\delta}$ of its initial field; we prove that bound here.

\paragraph{Three ordered terms.}
Let $H=a_{j-1}$ and $a=a_j$. The coarser field enters both $x_{j-1}$ and $r_j$ linearly: with
\[
 \mathsf U=P_\cdot^\delta I_a\mathsf P_j/H,\qquad \mathsf V=P_\cdot^\delta(I_a\mathsf P_j-I_H\mathsf E_H)/H,
\]
we have $x_{j-1}=(\mathsf U-\mathsf V)\theta_{j-1}$ and $r_j=\mathsf V\theta_{j-1}$. For any bilinear map $\mathcal N$,
\begin{align*}
 \mathcal N(U-V,V)+\mathcal N(V,U-V)&=\mathcal N(U,V)+\mathcal N(V,U)-2\mathcal N(V,V),\\
 \mathcal N(U,U)-\mathcal N(U-V,U-V)&=\mathcal N(U,V)+\mathcal N(V,U)-\mathcal N(V,V).
\end{align*}
Applying these identities with $U=\mathsf U\theta_{j-1}$ and $V=\mathsf V\theta_{j-1}$, we obtain $\mathcal B_\delta(x_{j-1},r_j)=\mathscr T^{UV}+\mathscr T^{VU}-2\mathscr T^{VV}$ and $\mathcal Q_\delta(r_j,r_j)=\mathscr T^{VV}$, where $\mathscr T^{UV}$, $\mathscr T^{VU}$, and $\mathscr T^{VV}$ are the quadratic Duhamel terms of the ordered pairs $(\mathsf U\theta_{j-1},\mathsf V\theta_{j-1})$, $(\mathsf V\theta_{j-1},\mathsf U\theta_{j-1})$, and $(\mathsf V\theta_{j-1},\mathsf V\theta_{j-1})$. Since $\mathcal N_\delta$ is not symmetric, the three terms are estimated separately; a bound on their sum would not bound the summands.

\paragraph{Propagation through coarser scales.}
The coarser field $\theta_{j-1}$ depends on the fluctuation variables of all coarser steps. We propagate both inputs back through the linearized reconstructions $\mathsf L_{i+1},\dots,\mathsf L_{j-1}$ and telescope over the coarser scales $i$; each step of the telescope contributes a conditionally centered term $Z^\omega_{j,i}$ and a conditional drift $e^\omega_{j,i}$ (see \eqref{ch24:eq:ordered-telescope}). \Cref{ch24:thm:ancestor-gram-rows} bounds the coefficients and the drifts, \cref{ch24:thm:ordered-rough-return} bounds and sums the centered terms, and \cref{ch24:thm:full-smoother-return} controls the predictable term.

\paragraph{The scaling.}
The maps between lattices are
\[
 G\xrightarrow{\ \mathsf L_{j-1}\cdots\mathsf L_{i+1}\ }H\xrightarrow{\ \mathsf P_j\ }a\xrightarrow{\ I_a\ }\delta
 \qquad\text{and}\qquad
 H\xrightarrow{\ I_H\ }\delta,
\]
where $G=a_i$ and each arrow is labeled by its map and points to the mesh of its target. The interpolation defect is the difference of the two branches out of $H$. Each column of this difference with a fixed input on the lattice of mesh $H$ has total mass zero (\cref{ch24:lem:signed-heat-defect}); after heat evolution for time $s$ this gives the factor $d_H(s)=H(s+H^2)^{-1/2}$. The cancellation must be used at the scale $H$, before the earlier maps are composed: a first moment measured at the scale $G$ would give the wrong length. Each linearization $\mathsf L_i$ has absolute row sums and volume-normalized column sums at most $a_{\mathrm{cap}}=C_{\mathrm{CP}}/B$. Dividing by the mesh $H$ of the coarser lattice, we obtain the contraction
\[
 \frac{a_{\mathrm{cap}}^{2(j-1-i)}}{H}=\frac{\qanc^{\,j-1-i}}{G},\qquad \qanc=Ba_{\mathrm{cap}}^2<1,
\]
for a quadratic term propagated from scale $i$. Finally, the Schur bound in counting norms gives a factor $(G/\delta)^{3/2}$, which cancels against the factor $\delta^{3/2}$ of the $\ell^2$ row of the heat kernel on the finest lattice.

\paragraph{Inputs and constants.}
We use the setting and notation of \cref{ch23:sec:setup,ch23:sec:deterministic}, including the conditioned Wilson measure $\nu_K$, the filtration $\mathcal F_j$, the normalized fluctuation variables $w_j$, the norms $\Xnorm{\alpha}{\delta}$, $\Ynorm{\alpha}{\delta}$, $\Hnorm{\sigma}{\delta}$, and $\Vnorm{\sigma}{\delta}$ of \cref{ch01:def:enhancement}, and the four terms of \cref{ch23:lem:four-piece-increment}. Throughout, $1/2<\alpha<2/3$, $\beta=\alpha-1/2$, $0<\sigma<1-\alpha$, and the horizon $T$ is fixed. All heat kernels keep their constant mode, and all estimates concern the whole torus. The inputs are the conditional fluctuation kernel and the bounds on conditional means and covariances of \cref{ch10:thm:complete-white-law,ch10:thm:actual-means-and-scores}; the reconstruction maps and the bounds on their absolute Taylor coefficients of \cref{ch12:thm:replacement-family,ch12:thm:representative-prefixes}; the derivatives of the zero-fluctuation reconstruction and the bounds on reconstructions of \cref{ch14:lem:signed-physical-columns,ch14:lem:backward-caps-and-means,ch14:thm:quadratic-ancestor-return}; the interpolation and heat estimates of \cref{ch13:lem:cardinal-columns,ch13:lem:heat-and-chaining,ch13:lem:coefficient-metric-chaining}; the quadratic coefficient of \cref{ch21:lem:wilson-local-algebra}; and the concentration inequalities of \cref{ch02:thm:reflecting-concentration}. The results are used in \cref{ch25:chapter}, which assembles the bounds on the linear and quadratic flow data, and in \cref{ch26:chapter,ch30:chapter}.

We summarize the dependence of the constants in \cref{ch24:tab:constants}. The bounds on coefficients and on conditional means hold uniformly in the coupling below the common upper bound $g_*$. The maximal inequalities and the summations use the bound $b_i/g_i\le C_\gamma(1+i)$ on the coarser fields, which holds only at fixed positive coupling.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}p{0.47\textwidth}p{0.47\textwidth}@{}}
\toprule
Estimate & Constants may depend on\\
\midrule
Unweighted coefficients and derivatives in $w$ (\cref{ch24:lem:signed-heat-defect}; \cref{ch24:thm:ancestor-gram-rows,ch24:thm:full-smoother-return}, time-dependent rows) & $L$, $T$, $M$, $J$, the interpolation function, the analytic domains and column bounds, and the orders of differences\\
Pointwise conditional means and drifts, unweighted (\cref{ch24:lem:quadratic-mean,ch24:lem:conditional-kernel}) & the analytic domains and coefficient bounds, $M$, $J$, and the common upper bound $g_*$\\
Weighted coefficients and drifts in $\Ynorm{\alpha}{\delta}$ (\cref{ch24:thm:ancestor-gram-rows}) & in addition $\alpha$ and the coarse mesh $a_0=L/n$\\
Drifts in $\Vnorm{\sigma}{\delta}$ (\cref{ch24:thm:full-smoother-return}) & in addition $\sigma$; not on $a_0$\\
Maximal inequalities, moments, and summations (\cref{ch24:thm:ordered-rough-return,ch24:thm:full-smoother-return}) & in addition the fixed $\gamma$, $n$, $\rho_0$, the moment, the exponents, and the prescription of the cutoff radii\\
\bottomrule
\end{tabular}
\caption{Dependence of constants in \cref{ch24:chapter}. No constant depends on $K$, on the scale indices $i$ and $j$, on the number of preceding averaging steps, on $a/\delta$, or on the values of the coarser fields.}
\label{ch24:tab:constants}
\end{table}

The tools are standard: the weighted Schur test, cancellation for convolution with a signed kernel of mass zero, the logarithmic Sobolev inequality (Gross \cite{Gross1975}; Bakry and \'Emery \cite{BakryEmery1985}) and the covariance representation of Helffer and Sj\"ostrand \cite{HelfferSjostrand1994} in the forms proved in \cref{ch02:thm:reflecting-concentration}, the derivative formula for normalized expectations, and union bounds over finite nets. As in \cref{ch23:chapter}, we control a heat evolution together with its quadratic Picard term following Cao and Chatterjee \cite[Section~2.1]{CCHeat2022v4}; here the estimates are proved from the conditional fluctuation kernels.

\section{Volume-normalized column sums and the interpolation defect}\label{ch24:sec:defect}

We use the following norms for matrices between arrays on lattices. Each index $u$ of such an array has a location and a cell volume $v_u$: the cube of the mesh of its lattice. For a matrix $\mathsf A$ with entries $\mathsf A_{yu}$ we set
\[
 \mathsf R(\mathsf A)=\sup_y\sum_u\abs{\mathsf A_{yu}},\qquad
 \mathsf C(\mathsf A)=\sup_u\frac{v_{\mathrm{out}}}{v_{\mathrm{in}}}\sum_y\abs{\mathsf A_{yu}},
\]
the absolute row sum and the volume-normalized column sum, where $v_{\mathrm{in}}$ and $v_{\mathrm{out}}$ are the cell volumes of the input and output lattices. All sums include the finitely many direction and color indices.

\begin{lemma}\label{ch24:lem:signed-heat-defect}
Assume the setting of \cref{ch23:sec:setup}.
\begin{enumerate}
\item The norms $\mathsf R$ and $\mathsf C$ are submultiplicative under composition. For a block with fixed input and output volumes,
\[
 \norm{\mathsf A}_{\ell^2_{\mathrm{count}}\to\ell^2_{\mathrm{count}}}\le\sqrt{\mathsf R(\mathsf A)\mathsf C(\mathsf A)v_{\mathrm{in}}/v_{\mathrm{out}}}.
\]
For several types of input or output indices, the column ratio in each summand is replaced by $v_{\mathrm{out}}(y)/v_{\mathrm{in}}(u)$. The operator norm from $\ell^2(v_{\mathrm{in}})$ to $\ell^2(v_{\mathrm{out}})$, the $\ell^2$ spaces weighted by the cell volumes, is then at most $\sqrt{\mathsf R\mathsf C}$, and counting norms use the corresponding conversions of volumes for each block. The ratios of volumes within one renormalization group step cost only $C_J$. For a pointwise product $c_{y;u,v}=\mathsf A_{yu}\mathsf B_{yv}$ of two matrices, the absolute row sum is at most $\mathsf R(\mathsf A)\mathsf R(\mathsf B)$, and the two column sums with a fixed input are at most $\mathsf C(\mathsf A)\mathsf R(\mathsf B)$ and $\mathsf R(\mathsf A)\mathsf C(\mathsf B)$.
\item Let $a=a_j$, $H=a_{j-1}=Ba$, $\delta=a_K$, and put
\[
 \mathsf D_j=I_a\mathsf P_j-I_H\mathsf E_H,\qquad d_H(s)=H(s+H^2)^{-1/2}.
\]
Each column of $\mathsf D_j$ with a fixed input $u$ on the lattice of mesh $H$ has total physical mass zero, separately in every output direction and color, and first absolute moment at most $CH^4$ about the location of $u$:
\[
 \delta^3\sum_y(\mathsf D_j)_{yu}=0,\qquad
 \delta^3\sum_y\dist(y,u)\abs{(\mathsf D_j)_{yu}}\le CH^4.
\]
The matrix $\mathsf D_j$ and the matrix $I_a\abs{\mathsf P_j}+I_H\abs{\mathsf E_H}$ of absolute values have bounded absolute row sums and volume-normalized column sums. For every $s\in[0,T]$ and $r=0,1,2$,
\begin{align*}
 (\mathsf R+\mathsf C)(D_\delta^rP_s^\delta\mathsf D_j)&\le C_r(s+H^2)^{-r/2}d_H(s),\\
 (\mathsf R+\mathsf C)(D_\delta^rP_s^\delta I_a\mathsf P_j)&\le C_r(s+H^2)^{-r/2}.
\end{align*}
The cancellation is used for each column with input on the lattice of mesh $H$, before any earlier linearization is composed.
\item Let $\mathsf L_i=D_\theta\mathscr R_i(0,0)$ be the linearization at the zero field of the zero-fluctuation reconstruction of step $i$, acting on link logarithms, with $\mathsf R(\mathsf L_i),\mathsf C(\mathsf L_i)\le a_{\mathrm{cap}}=C_{\mathrm{CP}}/B$ and $\qanc=Ba_{\mathrm{cap}}^2<1$. For $0\le i\le j-1$ set $m=j-1-i$, $G=a_i=B^mH$, $\mathsf T_{ji}=\mathsf L_{j-1}\cdots\mathsf L_{i+1}$ (the identity if $i=j-1$), and
\[
 \mathsf U_s=P_s^\delta I_a\mathsf P_j\mathsf T_{ji}/H,\qquad
 \mathsf V_s=P_s^\delta\mathsf D_j\mathsf T_{ji}/H,\qquad
 \mathfrak A_{ji}=C_{\mathrm{CP}}^{\,m}/G.
\]
If $\norm{\theta_i}_\infty\le b_i$, then for $r=0,1,2$,
\[
 \norm{D_\delta^r\mathsf U_s\theta_i}_\infty\le C_r\mathfrak A_{ji}b_i(s+H^2)^{-r/2},\qquad
 \norm{D_\delta^r\mathsf V_s\theta_i}_\infty\le C_r\mathfrak A_{ji}b_i(s+H^2)^{-r/2}d_H(s).
\]
For $i\ge1$, the derivatives in $w_i$ of $\mathsf U_s\theta_i$ and $\mathsf V_s\theta_i$, where $\theta_i=\mathscr R_i(\theta_{i-1},w_i)$ is differentiated at the given point $w_i$ of $\Omega_i$, have absolute row sums and volume-normalized column sums bounded by the same expressions with $b_i$ replaced by $g_i$. In bounds on derivatives, $b_i$ may be any deterministic bound on $\norm{\theta_i(w)}_\infty$ valid for every $w\in\Omega_i$ at the fixed coarser field $\theta_{i-1}$; a bound sharper than the global one may be used when it holds on that whole set. A derivative in the dimensionless input $\theta_i$ removes a factor $b_i$; for an input written as a lattice potential, $\theta_i=Gv_i$, the derivative in $v_i$ acquires the factor $G$; and a derivative in a normalized fluctuation coordinate $w_{i,\lambda}$ acquires its own coupling $g_{i,\lambda}$. These conversions use the mesh of the input, never $\delta$.
\item Let $\mathscr S_s$ be any one of the three ordered sources
\[
 \mathcal N_\delta(\mathsf U_s\theta_i,\mathsf V_s\theta_i),\qquad
 \mathcal N_\delta(\mathsf V_s\theta_i,\mathsf U_s\theta_i),\qquad
 \mathcal N_\delta(\mathsf V_s\theta_i,\mathsf V_s\theta_i),
\]
or their linear combinations with coefficients $1,1,-1$ or $1,1,-2$. Then
\[
 (\mathsf R+\mathsf C)(D_{w_i}D_\delta\mathscr S_s)\le C_JC_{\mathrm{CP}}^{\,2m}g_ib_iG^{-2}(s+H^2)^{-1}d_H(s).
\]
\end{enumerate}
The constants depend on $L$, $T$, $M$, $J$, the interpolation function, the analytic domains and column bounds, and the order of differences; they do not depend on $K$, $j$, $i$, the number of preceding averaging steps, $a/\delta$, the coupling, or the coarser field. These are estimates on the whole torus.
\end{lemma}

\begin{proof}
Constants $C_J$ may absorb the number of coordinate types and their volume ratios within one renormalization group step, but never a ratio between the mesh $G$ of a coarser scale and the finest mesh. The horizon in every heat estimate of this section is the fixed $T$. The refinement hypotheses of the cardinal interpolation and of \cref{ch14:lem:signed-physical-columns} hold because
\begin{equation}\label{ch24:eq:integer-refinements}
 \frac{a_j}{\delta}=B^{K-j}\in\N,\qquad \frac{a_{j-1}}{\delta}=B^{K-j+1}\in\N.
\end{equation}
Every order of differences used below is a nonnegative integer. The coarse side $n\ge4$ and all finer sides $nB^l$ satisfy the hypotheses on lattice sides of the heat and interpolation estimates, including meshes larger than one.

\paragraph{Step 1: the matrix norms.}
We write $v_z$ for the cell volume of an intermediate index $z$. By finite summation, we have
\[
 \sum_u\abs{(\mathsf A\mathsf B)_{yu}}\le\sum_z\abs{\mathsf A_{yz}}\sum_u\abs{\mathsf B_{zu}},
\]
and
\[
 \frac1{v_u}\sum_yv_y\abs{(\mathsf A\mathsf B)_{yu}}\le\sum_z\frac{v_z}{v_u}\abs{\mathsf B_{zu}}\Bigl(\frac1{v_z}\sum_yv_y\abs{\mathsf A_{yz}}\Bigr).
\]
Taking suprema gives both composition inequalities. For an array $f$, the Cauchy--Schwarz inequality with weights $\abs{\mathsf A_{yu}}$ implies that
\[
 \sum_yv_y\abs{(\mathsf Af)_y}^2\le\mathsf R(\mathsf A)\sum_u\abs{f_u}^2\sum_yv_y\abs{\mathsf A_{yu}}\le\mathsf R(\mathsf A)\mathsf C(\mathsf A)\sum_uv_u\abs{f_u}^2.
\]
For fixed input and output volumes, replacing both weighted norms by counting norms introduces exactly the factor $(v_{\mathrm{in}}/v_{\mathrm{out}})^{1/2}$. The same computation gives the assertion for several types of indices. For $c_{y;u,v}=\mathsf A_{yu}\mathsf B_{yv}$, summing first over $u$ and $v$ gives the row bound. Fixing $u$ and summing first over $v$, we obtain
\[
 \sup_u\frac{v_{\mathrm{out}}}{v_{\mathrm{in}}}\sum_{y,v}\abs{\mathsf A_{yu}\mathsf B_{yv}}\le\mathsf C(\mathsf A)\mathsf R(\mathsf B),
\]
and fixing $v$ gives the other column bound. The same computation applies to two different types of input indices with their volumes. Fixed translations of either output index are permutations of the output indices, so the proof applies to them with the same norms. A color bracket costs only the norm of a fixed bilinear map on $\R^3$.

\paragraph{Step 2: zero mass of the defect.}
We apply \cref{ch14:lem:signed-physical-columns} with coarse mesh $H$ and fine mesh $a=H/B$; its linear reconstruction is $\mathsf P_j$ of \cref{ch23:lem:four-piece-increment}. The two interpolations are applied on their own lattices. By \cref{ch13:lem:cardinal-columns}, after interpolation a column with input on the lattice of mesh $a$ has total physical mass $a^3$, and a column with input on the lattice of mesh $H$ has mass $H^3$. The identity for the total mass of the columns of $\mathsf P_j$ in \cref{ch14:lem:signed-physical-columns} implies that
\[
 \delta^3\sum_y(I_a\mathsf P_j-I_H\mathsf E_H)_{yu}=0
\]
in every output component, without summing over colors or directions. For an index $z$ on the lattice of mesh $a$, we use the triangle inequality $\dist(y,u)\le\dist(y,z)+\dist(z,u)$ and the first moment of the column of the cardinal interpolation matrix at $z$ to obtain
\[
 \delta^3\sum_y\dist(y,u)\abs{(I_a\mathsf P_j)_{yu}}\le C\sum_za^3\{a+\dist(z,u)\}\abs{(\mathsf P_j)_{zu}}\le CH^4.
\]
The term $I_H\mathsf E_H$ has the same bound, and periodic distances may be used in each triangle inequality. The rows and volume-normalized columns of \cref{ch14:lem:signed-physical-columns}, together with Step 1, also bound $I_a\abs{\mathsf P_j}+I_H\abs{\mathsf E_H}$.

\paragraph{Step 3: heat evolution of the defect.}
The estimate on the finest lattice in \cref{ch14:lem:signed-physical-columns} gives the bound on the absolute rows of $D_\delta^rP_s^\delta\mathsf D_j$. We give a separate argument for the columns. For $s\le H^2$ we commute every difference through the heat semigroup and apply it to the smooth columns of the cardinal interpolation matrix. Their $r$th differences have volume-normalized column sums at most $C_{J,r}H^{-r}$, since $a=H/B$ with $B$ fixed, and the heat semigroup does not increase absolute column sums. For $s\ge H^2$ we subtract the heat kernel at the location of the input $u$, which is allowed by the zero mass of the column:
\[
 (D_\delta^rP_s^\delta\mathsf D_j)_{yu}=\delta^3\sum_z\bigl\{D_\delta^rp_s^\delta(y,z)-D_\delta^rp_s^\delta(y,u)\bigr\}(\mathsf D_j)_{zu}.
\]
Using a shortest coordinate path from $z$ to $u$, the telescoping identity along it, and \cref{ch13:lem:heat-and-chaining}, we obtain
\[
 \delta^3\sum_y\abs{D_\delta^rp_s^\delta(y,z)-D_\delta^rp_s^\delta(y,u)}\le C_r\dist(z,u)(s+\delta^2)^{-(r+1)/2};
\]
the coordinate path has length at most $\sqrt3\dist(z,u)$ on the torus. Dividing the resulting column bound by the input volume $H^3$ and using the first moment of Step 2, we obtain $C_rHs^{-(r+1)/2}$, which is comparable to $(s+H^2)^{-r/2}d_H(s)$ in this range. For $r=2$ the proof uses at most three differences of the heat kernel.

For $I_a\mathsf P_j$ we use differences of the cardinal interpolation for $s\le H^2$, and differences of the heat kernel for $s\ge H^2$, without subtraction; this proves both of its bounds. Thus the cancellation is used at the scale $H$; a first moment about a location at the scale $G$ would not suffice.

\paragraph{Step 4: derivatives of the reconstruction at an arbitrary point.}
The coefficient bounds come from \cref{ch12:thm:replacement-family}, not from the heat estimate of \cref{ch13:lem:cardinal-columns}. We write $\mathscr D_{\mathrm{in}}\Subset\mathscr D_{\mathrm{mid}}\Subset\mathscr D_{\mathrm{out}}$ for its nested analytic domains, with fixed positive gaps between their radii. The products of coarser fields and free coordinates in \cref{ch23:lem:four-piece-increment} lie in $\mathscr D_{\mathrm{in}}$ at a fixed positive distance from its boundary, uniformly in the side of the coarser lattice and in the number of preceding averaging steps. On that domain the reconstruction has a bounded absolute coefficient norm, including every volume-normalized column sum with a fixed input. Differentiating its majorant series on a smaller domain, we obtain bounds on the first and second derivatives in the free coordinates and on the fixed mixed derivatives used below. Indeed, a derivative of order $k$ of a monomial of degree $l$ multiplies its majorant by at most $l^k$ times a fixed inverse power of the radius. Since the ratio $\eta$ of the radii is less than one, $\sup_{l\ge k}l^k\eta^{l-k}$ is finite. The same argument with a fixed input gives the column bounds, without summing over a new output volume. These are absolute coefficient bounds, not bounds on values of a holomorphic map.

The coupling-scaled fluctuation inputs are $q_{i,\lambda}=g_{i,\lambda}w_{i,\lambda}$, and the ratios $g_{i,\lambda}/g_i$ lie in a fixed interval determined by $M$ and $J$. The chain rule supplies one such coupling for every derivative in $w$. The resulting coefficients satisfy the hypotheses of \cref{ch13:lem:cardinal-columns}: a fixed number of types of coordinates, bounded rows and volume-normalized columns, and exponential decay in their own units. In particular, for the normalized derivative of the reconstruction,
\begin{equation}\label{ch24:eq:white-jacobian}
 W_i(w)=D_{w_i}\mathscr R_i(\theta_{i-1},w),\qquad \mathsf R(W_i)+\mathsf C(W_i)\le C_Jg_i.
\end{equation}
Here the coarser field is fixed, and the coefficient is evaluated on the whole cutoff domain $\Omega_i$, within the domain of \cref{ch23:lem:four-piece-increment}, not only at $w=0$. Equivalently, \cref{ch13:lem:cardinal-columns} applies to $g_i^{-1}W_i$, with the ratios of intermediate couplings included. Its fixed mixed derivatives satisfy the same bounds, with the coupling factors of their inputs. The same conclusion can be reached from the mean. The segment from the conditional mean $\E w$ to a point $w$ of the product lies in the product by convexity. Along it, Taylor's formula for the first derivative involves the second derivative in $w$, whose normalized absolute rows and columns are bounded by the same coefficient norm. Since $\norm{w-\E w}_\infty\le2p_i$, its contribution to either norm is at most $C_Jg_i^2p_i$; the first derivative at the mean has either norm at most $C_Jg_i$; and $g_ip_i$ is bounded by the smallness conditions of \cref{ch23:lem:kernel-reserve}.

\paragraph{Step 5: the zero-fluctuation reconstruction and composition.}
By the bounds on the derivatives of the zero-fluctuation reconstruction in \cref{ch14:lem:signed-physical-columns}, with the constant $C_{\mathrm{CP}}$ chosen before $J$, we have
\begin{equation}\label{ch24:eq:center-jet-bounds}
 \begin{split}
 \norm{\mathscr R_i(\phi,0)}_\infty&\le a_{\mathrm{cap}}\norm\phi_\infty,\\
 \norm{\mathscr R_i(\phi,0)-\mathsf L_i\phi}_\infty&\le Ca_{\mathrm{cap}}\norm\phi_\infty^2.
 \end{split}
\end{equation}
The first line follows by integrating the first derivative along $s\phi$, $0\le s\le1$, and the second from Taylor's formula with integral remainder and the second derivative in the coarser field. Both use the constant chosen before $J$; it is not enlarged after $J$ is fixed.

By composition, we have $\mathsf R(\mathsf T_{ji}),\mathsf C(\mathsf T_{ji})\le a_{\mathrm{cap}}^m$. The division is by the mesh $H$ of the coarser lattice of step $j$. Thus
\begin{equation}\label{ch24:eq:normalization}
 \frac{a_{\mathrm{cap}}^m}{H}=\frac{C_{\mathrm{CP}}^{\,m}}{G}=\mathfrak A_{ji},\qquad
 \mathfrak A_{ji}^2H=\frac{\qanc^{\,m}}{G}=K_{ji}.
\end{equation}
The bounds of (3) follow from those of Step 3. Replacing the rightmost input by $W_i$, we obtain the bounds on rows and columns of derivatives in $w_i$. At a fixed coarser field, a smaller bound $b_i$ is allowed only if it bounds $\theta_i(w)$ at every point $w$ of $\Omega_i$. Differentiating in a dimensionless input removes its bound $b_i$, the substitution $\theta_i=Gv_i$ multiplies that derivative by $G$, and for a fluctuation coordinate the chain rule supplies its own $g_{i,\lambda}$.

\paragraph{Step 6: one more difference of the source.}
By \cref{ch21:lem:wilson-local-algebra}, it suffices to consider one translated summand $[T_\xi f,T_\zeta D_k^\pm h]$, with $(f,h)$ equal to $(\mathsf U_s\theta_i,\mathsf V_s\theta_i)$, $(\mathsf V_s\theta_i,\mathsf U_s\theta_i)$, or $(\mathsf V_s\theta_i,\mathsf V_s\theta_i)$. For a forward difference $D_l$, the product rule is
\[
 D_l[T_\xi f,T_\zeta D_k^\pm h]=[T_\xi D_lf,T_{\zeta+\delta e_l}D_k^\pm h]+[T_\xi f,T_\zeta D_lD_k^\pm h].
\]
Its derivative in $w_i$ has four terms, obtained by differentiating either argument of either bracket; their orders of differences are $(1,1)$, $(1,1)$, $(0,2)$, and $(0,2)$. A backward difference is a translated forward difference up to sign, so the same four bounds apply to it. In every term one factor is the deterministic defect or the derivative in $w_i$ of the defect. Multiplying the corresponding bounds of (3), we find
\[
 C_J\mathfrak A_{ji}^2g_ib_i(s+H^2)^{-1}d_H(s).
\]
For the row we use the row of the differentiated factor and the supremum of the other factor; for the column we use the volume-normalized column of that factor and the same supremum. For $\mathscr S_s=\mathcal N_\delta(\mathsf V_s\theta_i,\mathsf V_s\theta_i)$ there may be two factors $d_H(s)$; since $d_H(s)\le1$, we may discard one. The two signed combinations cost at most the sum of the absolute values of their coefficients. Summing over the fixed list of summands proves (4), with the stated dependence of the constants.
\end{proof}

\section{Time-dependent coefficients and conditional drifts}\label{ch24:sec:drifts}

This section bounds the coefficients of the ordered quadratic terms propagated from scale $i$, and the conditional drifts in the telescope over scales. We first record an elementary summation, then the properties of the conditional fluctuation kernel that we need, with constants uniform in the coupling, and a bound on conditional means of quadratic functions of the reconstructed field. The main estimate is \cref{ch24:thm:ancestor-gram-rows}.

\subsection{An elementary summation}

We write $\lambda_q=-\log\qanc/\log B>0$, so that $\qanc=B^{-\lambda_q}$, and recall that $a_i=a_0B^{-i}$ with $a_0=L/n$.

\begin{lemma}\label{ch24:lem:geometric-convolution}
Let $r>0$ and $d\ge0$.
\begin{enumerate}
\item For every $0<\zeta<\min(r,\lambda_q)$ there exists $C$, depending only on $r$, $\zeta$, $\lambda_q$, $B$, and $a_0$, such that for all $j\ge1$,
\[
 \sum_{i=0}^{j-1}\qanc^{\,j-1-i}a_i^r\le Ca_{j-1}^\zeta.
\]
\item For every $0<\eta<\min(r,\lambda_q)$ there exists $C$, depending only on $r$, $d$, $\eta$, $\lambda_q$, $B$, and $a_0$, such that for all $k\ge1$,
\[
 \sum_{j\ge k}(1+j)^d\sum_{i=0}^{j-1}\qanc^{\,j-1-i}a_i^r\le Ca_k^\eta.
\]
In particular, the left side is finite and tends to zero as $k\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $0<\zeta<\min(r,\lambda_q)$ and $m=j-1-i$. Since $j-1=m+i$,
\[
 \qanc^{\,m}a_i^r=a_0^rB^{-\lambda_qm-ri}=a_0^rB^{-\zeta(j-1)}B^{-(\lambda_q-\zeta)m-(r-\zeta)i}.
\]
The two remaining exponents are positive, so the sum over $0\le i\le j-1$ of the last factor is at most $\sum_{m,i\ge0}B^{-(\lambda_q-\zeta)m-(r-\zeta)i}<\infty$. This gives (1), since $B^{-\zeta(j-1)}=(a_{j-1}/a_0)^\zeta$. For (2) we choose $\zeta$ strictly between $\eta$ and $\min(r,\lambda_q)$ and apply (1). Since $\zeta-\eta>0$, the polynomial factor is absorbed: $(1+j)^dB^{-\zeta(j-1)}\le C_{d,\zeta-\eta}B^{-\eta(j-1)}$, and summing over $j\ge k$ gives at most $CB^{-\eta k}=C(a_k/a_0)^\eta$. Polynomial factors in $i$ or $m$ are bounded by $(1+j)^d$, since $i,m\le j$.
\end{proof}

\subsection{The conditional fluctuation kernel}

The next lemma collects the properties of the conditional law of $w_i$ given $\mathcal F_{i-1}$ that we use. In the notation of the lemma, $\mu_{\mathfrak d_i,\phi}=k_{\mathfrak d_i}(e^\phi,dw)$ is the conditional fluctuation kernel of \eqref{ch01:eq:complete-white-kernel} after $\mathfrak d_i$ preceding averaging steps, and its mean $\mu_\phi=m_\phi$ is the conditional mean of \cref{ch23:sec:setup}. For the small-field event of \cref{ch01:def:selected-law}, all cutoff radii of one renormalization group step are equal, $p_i=A_{\mathrm w}\log(1/t_i)\ge1$. This is the case treated here; it is a special case of the prescription allowed in \cref{ch23:sec:setup}. The point of the lemma is that its constants do not depend on the coupling below the common upper bound $g_*$.

\begin{lemma}\label{ch24:lem:conditional-kernel}
Assume the setting of \cref{ch23:sec:setup}, with the equal-radius prescription of the preceding paragraph. Fix $K\ge1$ and $1\le i\le K$, and let $\phi=\theta_{i-1}$.
\begin{enumerate}
\item The conditional law of $w_i$ given $\mathcal F_{i-1}$ is the conditional fluctuation kernel $\mu_{\mathfrak d_i,\phi}$, $\mathfrak d_i=J(K-i)$, with density $Z_\phi^{-1}\one_{\Omega_i}e^{-V_{\mathfrak d_i,\phi}}$, and, uniformly in $K$, $i$, $\mathfrak d_i$, $\phi$, and the coupling below $g_*$,
\begin{equation}\label{ch24:eq:complete-kernel-gates}
 1-Ct_ip_i>0,\qquad
 \frac{C[t_ip_i+t_i^2(1+E_*)]}{(1-Ct_ip_i)^3}\le\frac12,
 \qquad t_ip_i^3\le\varepsilon_{\mathrm{sc}},
\end{equation}
where $E_*$ is the fixed upper bound on the weighted analytic coefficient norm of the effective interaction in \cref{ch10:thm:complete-white-law}, and $\varepsilon_{\mathrm{sc}}$ is fixed by the construction. The same holds at every point $u\phi$, $0\le u\le1$, of the segment from the zero field to $\phi$, with the same product $\Omega_i$.
\item The potential is $C^2$ on a neighborhood of the closed product $\Omega_i$, and
\begin{equation}\label{ch24:eq:actual-product-hessian}
 D_w^2V_{\mathfrak d_i,\phi}\ge\tfrac12I\quad\text{on }\Omega_i.
\end{equation}
In particular, the conditional fluctuation covariance $\Sigma_\phi$ of $w_i$ satisfies $\norm{\Sigma_\phi}_{\mathrm{op}}\le2$, and every real function $F$ on $\Omega_i$ that is Lipschitz for the Euclidean distance satisfies
\begin{equation}\label{ch24:eq:actual-kernel-concentration}
 \log\E_\phi e^{z(F-\E_\phi F)}\le z^2\Lip(F)^2\qquad(z\in\R).
\end{equation}
\item Let $\mu_\phi=\E_\phi w_i$. Then
\begin{equation}\label{ch24:eq:uniform-white-covariance}
 \norm{\mu_\phi}_\infty\le C_Jt_i\norm\phi_\infty,\qquad \mu_0=0,\qquad
 \norm{\Sigma_\phi-\Sigma_0}_{\mathrm{op}}\le C_Jt_ip_i^3\norm\phi_\infty,\qquad \norm{\Sigma_\phi}_{\mathrm{op}}\le2.
\end{equation}
\item Let $E_\phi=g_i^{-1}D_w\mathscr R_i(\phi,\mu_\phi)$ and $\mathsf Z_\phi=E_\phi\Sigma_\phi E_\phi^{\mathsf T}$. Then
\begin{equation}\label{ch24:eq:uniform-linear-coefficient}
 \norm{E_\phi}_{\mathrm{op}}+\norm{E_0}_{\mathrm{op}}\le C_J,\qquad \norm{E_\phi-E_0}_{\mathrm{op}}\le C_J\norm\phi_\infty,
\end{equation}
and
\begin{equation}\label{ch24:eq:uniform-reconstructed-covariance}
 \norm{\mathsf Z_\phi-\mathsf Z_0}_{\mathrm{op}}\le C_J(1+t_ip_i^3)\norm\phi_\infty\le C_J\norm\phi_\infty.
\end{equation}
\end{enumerate}
The constants depend only on the fixed analytic domains and coefficient bounds, $M$, $J$, and the common upper bound $g_*$; they do not depend on the coupling below $g_*$, on the lattice side, on $K$, $i$, $\mathfrak d_i$, or on $\phi$.
\end{lemma}

\begin{proof}
For fixed $K$ and $i$, \cref{ch23:lem:four-piece-increment} identifies the conditional law of $w_i$ given $\mathcal F_{i-1}$ with the conditional fluctuation kernel at the coarser field $\phi$, with $\mathfrak d_i=J(K-i)$ preceding averaging steps. The side of the coarser lattice of the step is $nB^{i-1}\ge4$, the coarser field lies in $\SmallChart{r}$, and the coupling-scaled fluctuation inputs $q_{i,\lambda}=g_{i,\lambda}w_{i,\lambda}$ of every point of $\Omega_i$ lie in the common analytic domain, as checked in the proof of \cref{ch23:lem:kernel-reserve}. The domain conditions there include those on every intermediate classical background field, on the block averaging constraint, and on the Haar disintegration density, and the condition that the reconstruction of every point of the product lies in $\SatChart{r}$. These are the common domains of \cref{ch23:lem:four-piece-increment}, and \cref{ch12:thm:replacement-family,ch12:thm:representative-prefixes} preserve them. In particular, the change to the reconstruction maps preserves each ball of fluctuation coordinates, the free logarithmic coordinates, the Haar disintegration density, the triangular determinant, the inherited normalization constant, and the normalizer, and hence the normalized kernel.

The hypotheses of \cref{ch10:thm:complete-white-law} hold on this product. Let $t_i=M^{(J-1)/2}g_i$; the radii are $p_i=A_{\mathrm w}\log(1/t_i)\ge1$, and the ratios of intermediate couplings are included in the reconstruction map. The common upper bound $g_*$ of \cref{ch23:lem:four-piece-increment} is also the reduced bound of \cref{ch10:thm:actual-means-and-scores}. Hence \eqref{ch24:eq:complete-kernel-gates} holds uniformly in $K$, $i$, $\mathfrak d_i$, $\phi$, and the coupling below $g_*$. The last condition is uniform in the coupling: since $t[A_{\mathrm w}\log(1/t)]^3\to0$ as $t\downarrow0$, the reduced bound controls it on the whole interval of couplings. Every point $u\phi$ of the segment lies in $\SmallChart{r}$ and satisfies the same product and domain conditions, so the theorem on means and covariances also applies along the segment.

We write the density as $Z_\phi^{-1}\one_{\Omega_i}e^{-V_{\mathfrak d_i,\phi}}\,dw$. By \cref{ch10:thm:complete-white-law}, the potential is smooth on an open neighborhood of the closed product, and \eqref{ch24:eq:actual-product-hessian} holds. The restrictions imposed at coarser scales depend only on the coarser field and cancel in this normalized conditional law, by the same theorem. The product is a finite product of convex balls in $\R^3$, the potential is $C^2$ on its neighborhood, and the Hessian bound holds on the whole product. These are the hypotheses of \cref{ch02:thm:reflecting-concentration}, with $m=1/2$, and that theorem implies that $\norm{\Sigma_\phi}_{\mathrm{op}}\le2$ and \eqref{ch24:eq:actual-kernel-concentration}. All later uses of conditional concentration in this section are for this kernel, so their constants do not depend on the dimension, the number of averaging steps, or the coupling.

By \cref{ch10:thm:actual-means-and-scores}, which applies by the preceding checks and the preservation of the kernel, we have \eqref{ch24:eq:uniform-white-covariance}. To bound the linear coefficient of the reconstruction map, we write the map as a function $\widehat F_i(\phi,q)$ of the coupling-scaled fluctuation inputs. Let $S_i=\operatorname{diag}(g_{i,\lambda}/g_i)$ and $q_\phi=(g_{i,\lambda}\mu_{\phi,\lambda})_\lambda$. Then
\[
 E_\phi=g_i^{-1}D_w\mathscr R_i(\phi,\mu_\phi)=D_q\widehat F_i(\phi,q_\phi)S_i,\qquad E_0=D_q\widehat F_i(0,0)S_i,
\]
and the norm of $S_i$ is bounded by the fixed ratio of intermediate couplings. The inner domain contains these points and the segments joining them: the conditional mean lies in the convex product, and $u\phi$ lies in the ball of coarser fields. The second derivatives in the free coordinates, and the mixed second derivatives in the coarser field and the free coordinates, have bounded absolute row sums and volume-normalized column sums. This follows from \cref{ch12:thm:replacement-family} and the computation with majorant series in Step 4 of the proof of \cref{ch24:lem:signed-heat-defect}. Integrating these derivatives along the two segments, we obtain
\[
 (\mathsf R+\mathsf C)(E_\phi-E_0)\le C_J(\norm\phi_\infty+\norm{q_\phi}_\infty)\le C_J(1+t_i^2)\norm\phi_\infty,
\]
where we used $\norm{q_\phi}_\infty\le t_i\norm{\mu_\phi}_\infty$. Converting the volumes of the fluctuation coordinates to the output volume uses only fixed ratios within one renormalization group step, so the weighted Schur bound of \cref{ch24:lem:signed-heat-defect}(1) implies \eqref{ch24:eq:uniform-linear-coefficient}. For $\mathsf Z_\phi=E_\phi\Sigma_\phi E_\phi^{\mathsf T}$ we expand
\begin{equation}\label{ch24:eq:reconstructed-covariance-expansion}
 \mathsf Z_\phi-\mathsf Z_0=(E_\phi-E_0)\Sigma_\phi E_\phi^{\mathsf T}+E_0(\Sigma_\phi-\Sigma_0)E_\phi^{\mathsf T}+E_0\Sigma_0(E_\phi^{\mathsf T}-E_0^{\mathsf T}).
\end{equation}
By \eqref{ch24:eq:uniform-white-covariance} and \eqref{ch24:eq:uniform-linear-coefficient}, the three terms are bounded by $C_J\norm\phi_\infty$, $C_Jt_ip_i^3\norm\phi_\infty$, and $C_J\norm\phi_\infty$, respectively, which gives \eqref{ch24:eq:uniform-reconstructed-covariance}. Every constant here comes from the common upper bound on the couplings and from the coefficient bounds of the reconstruction maps; none depends on the coupling. The covariance bound of \cref{ch14:thm:quadratic-ancestor-return}, whose constants may depend on the fixed coupling, is not used.
\end{proof}

\subsection{Conditional means of quadratic functions}

The next lemma bounds the conditional mean of a quadratic function of the reconstructed field without using any spatial decay of its coefficients. This allows us to apply it after heat evolution, which spreads the coefficients over the torus. We say that a quadratic form $Q$ on link logarithms, with values in arrays of $\su$-valued components, is equivariant if $Q(\Ad_hv,\Ad_hv)=\Ad_hQ(v,v)$ for every constant $h\in\SU$ acting on all color indices.

\begin{lemma}\label{ch24:lem:quadratic-mean}
Assume the setting of \cref{ch24:lem:conditional-kernel}. Let $Q$ be an equivariant quadratic form on link logarithms on the lattice of mesh $a_i$, fix one scalar output component of $Q(v,v)$, and let $k_Q$ be the absolute sum of the coefficients of that component over both inputs. Put $r=\norm\phi_\infty$ and $c=\mathscr R_i(\phi,0)$. Then
\begin{align}
 \abs{\E_\phi Q(\theta_i,\theta_i)-Q(c,c)}&\le C_Jk_Q(g_i^2r+g_i^3p_i^3),\label{ch24:eq:unweighted-quantum}\\
 \abs{Q(c,c)-Q(\mathsf L_i\phi,\mathsf L_i\phi)}&\le Ck_Qa_{\mathrm{cap}}^2r^3.\label{ch24:eq:unweighted-classical}
\end{align}
The constants depend only on the fixed coefficient bounds, $M$, $J$, and the common upper bound $g_*$; they do not depend on the coupling below $g_*$, the lattice side, $K$, $i$, or the number of preceding averaging steps.
\end{lemma}

\begin{proof}
The matrix $C_Q$ of the fixed scalar component has nuclear norm at most $k_Q$, since it is a sum of coordinate matrix units, each of nuclear norm one. Thus, for every matrix $C$,
\begin{equation}\label{ch24:eq:nuclear}
 \abs{Q:C}=\abs{\tr(C_QC)}\le k_Q\norm C_{\mathrm{op}}.
\end{equation}
This needs no spatial weight on $Q$.

Let $\mu=\E_\phi w_i$, $\xi=w_i-\mu$, and $v=\mathscr R_i(\phi,\mu)$. Using the bound on the mean in \eqref{ch24:eq:uniform-white-covariance}, the expansion \eqref{ch23:eq:taylor-at-mean} of \cref{ch23:lem:four-piece-increment}, and the bounds \eqref{ch24:eq:white-jacobian} on the derivatives of the reconstruction, we have
\begin{equation}\label{ch24:eq:mean-expansion}
 \begin{gathered}
 \theta_i=v+g_iE_\phi\xi+g_i^2\mathsf B_\phi(\xi,\xi)+R_\phi(\xi),\qquad \norm{R_\phi}_\infty\le C_Jg_i^3p_i^3,\\
 \norm{v-c}_\infty\le C_Jg_i\norm\mu_\infty\le C_Jg_it_ir\le C_Jg_i^2r,\qquad \norm v_\infty\le C_Jr.
 \end{gathered}
\end{equation}
The normalized coefficients of $E_\phi$ and of each output component of $\mathsf B_\phi$ have bounded absolute rows. By \eqref{ch24:eq:nuclear} and the bound $\norm{\Sigma_\phi}_{\mathrm{op}}\le2$, which follows from the Poincar\'e inequality, we obtain
\begin{equation}\label{ch24:eq:B-mean-bounded}
 \norm{\E_\phi\mathsf B_\phi(\xi,\xi)}_\infty\le2C_J.
\end{equation}
We do not need the quadratic mean to vanish at a nonzero coarser field.

We insert \eqref{ch24:eq:mean-expansion} into both arguments of $Q$. The terms linear in $\xi$ have mean zero, since $\xi$ is centered under the same law. The term with $g_iE_\phi\xi$ in both arguments has mean exactly $g_i^2Q:(E_\phi\Sigma_\phi E_\phi^{\mathsf T})$. By \eqref{ch24:eq:nuclear} and \eqref{ch24:eq:uniform-reconstructed-covariance}, it differs from $g_i^2Q:\mathsf Z_0$ by at most $C_Jk_Qg_i^2r$, uniformly in the coupling. The vector-valued contraction $Q:\mathsf Z_0$ vanishes. Indeed, $\mathsf Z_0$ is scalar in the color indices, so by equivariance the contraction is a vector fixed by all adjoint rotations; such a vector is zero, since a rotation through $\pi$ about an axis perpendicular to a nonzero vector changes its sign.

The two terms that pair $v$ with $g_i^2\E_\phi\mathsf B_\phi(\xi,\xi)$ are bounded by $C_Jk_Qg_i^2r$, by \eqref{ch24:eq:B-mean-bounded}. Replacing $Q(v,v)$ by $Q(c,c)$ costs at most $C_Jk_Qg_i^2r$, since the extra factor $r$ is bounded on the fixed chart. Every remaining term contains $R_\phi$, or one argument linear and one quadratic in $\xi$, or two arguments quadratic in $\xi$. On the cutoff domain $\abs\xi\le2p_i$ coordinatewise, so these terms are bounded by $C_Jk_Qg_i^3p_i^3$, $C_Jk_Qg_i^3p_i^3$, and $C_Jk_Qg_i^4p_i^4$, respectively; the last is absorbed into the first because $g_ip_i$ is bounded by \eqref{ch24:eq:complete-kernel-gates}. The factors $v$ and $g_ip_i$ in products with $R_\phi$ are bounded on the same domain. This proves \eqref{ch24:eq:unweighted-quantum}. For the classical error, by \eqref{ch24:eq:center-jet-bounds}, we have
\[
 \abs{Q(c,c)-Q(\mathsf L_i\phi,\mathsf L_i\phi)}\le k_Q(\norm c_\infty+\norm{\mathsf L_i\phi}_\infty)\norm{c-\mathsf L_i\phi}_\infty\le Ck_Qa_{\mathrm{cap}}^2r^3,
\]
which is \eqref{ch24:eq:unweighted-classical}. The only quantities involving the cutoff that were absorbed into constants are $g_ip_i$, $g_it_i/g_i^2=M^{(J-1)/2}$, and $t_ip_i^3$, all bounded by fixed data as checked in \cref{ch24:lem:conditional-kernel}.
\end{proof}

\subsection{Coefficients and drifts of the propagated terms}

For $\omega\in\{UV,VU,VV\}$ and $0\le i\le j-1$ we define the bilinear sources
\[
 S_s^{UV}(v,z)=\mathcal N_\delta(\mathsf U_sv,\mathsf V_sz),\qquad
 S_s^{VU}(v,z)=\mathcal N_\delta(\mathsf V_sv,\mathsf U_sz),\qquad
 S_s^{VV}(v,z)=\mathcal N_\delta(\mathsf V_sv,\mathsf V_sz),
\]
with $\mathsf U_s$, $\mathsf V_s$ as in \cref{ch24:lem:signed-heat-defect}(3), and the bilinear Duhamel terms
\[
 \mathscr T_{j,i}^\omega(v,z)(t)=\int_0^tP_{t-s}^\delta S_s^\omega(v,z)\,ds.
\]
Taking $z=v$ gives the quadratic terms of the introduction; each argument has a fixed place, and no symmetry of $\mathcal N_\delta$ is used. Both arguments are propagated through the same linearizations, so $\mathscr T_{j,i-1}^\omega(v,v)=\mathscr T_{j,i}^\omega(\mathsf L_iv,\mathsf L_iv)$. We write $\mathscr S_s$ for any of the sources $S_s^\omega(\theta_i,\theta_i)$.

\begin{theorem}\label{ch24:thm:ancestor-gram-rows}
Assume the setting of \cref{ch23:sec:setup} and the notation of \cref{ch24:lem:signed-heat-defect}, with $m=j-1-i$ and $G=a_i$. Set
\begin{gather*}
 K_{ji}=C_{\mathrm{CP}}^{\,2m}H/G^2=\qanc^{\,m}/G,\qquad
 \ell_H(t)=1+\log(1+t/H^2),\\
 J_H(t)=\int_0^t(t-s)^{-1/2}(s+H^2)^{-1}\,ds.
\end{gather*}
\begin{enumerate}
\item For $1\le i\le j-1$, the derivative $\mathsf F_s=D_{w_i}\mathscr S_s$ in $w_i$, at any point of $\Omega_i$, satisfies
\begin{gather*}
 (\mathsf R+\mathsf C)(\mathsf F_s)\le C_JK_{ji}g_ib_i(s+H^2)^{-1},\\
 \norm{\mathsf F_s}_{\ell^2(w_i)\to\ell^2(\delta)}\le C_JK_{ji}g_ib_i(s+H^2)^{-1}(G/\delta)^{3/2},
\end{gather*}
where both $\ell^2$ norms are counting norms. For $s\ge G^2$, the Euclidean norm of its value row improves to $C_JK_{ji}g_ib_iG^{3/2}s^{-7/4}$; no such improvement is asserted for its volume-normalized column sum.
\item The rows of the derivatives in $w_i$ of the Duhamel terms satisfy, for $0\le t\le G^2$,
\begin{align*}
 \sup_x\norm{D_{w_i}\mathscr T_{j,i}^\omega(t,x)}_2&\le C_JK_{ji}g_ib_i\log(1+t/H^2),\\
 \sup_x\norm{D_{w_i}D_\delta\mathscr T_{j,i}^\omega(t,x)}_2&\le C_JK_{ji}g_ib_iJ_H(t),
\end{align*}
and, for $t\ge G^2$ and $r=0,1$,
\[
 \sup_x\norm{D_{w_i}D_\delta^r\mathscr T_{j,i}^\omega(t,x)}_2\le C_JK_{ji}g_ib_iG^{3/2}t^{-3/4-r/2}\ell_H(T).
\]
At small times the displayed integrals, which vanish at $t=0$, are kept; in particular $J_H(t)\le C\min\{\sqrt t/H^2,(t+H^2)^{-1/2}\ell_H(t)\}$. The bounds on first differences use the outer heat kernel.
\item For a quadratic coefficient $c_{y;u,v}$, let $\mathsf R_2$ be the supremum over outputs of the absolute sum over both inputs, and, for a coefficient with input mesh $G$ and output mesh $h$,
\[
 \mathsf C_2(c)=\max\Bigl\{\sup_u\frac{h^3}{G^3}\sum_{y,v}\abs{c_{y;u,v}},\ \sup_v\frac{h^3}{G^3}\sum_{y,u}\abs{c_{y;u,v}}\Bigr\}
\]
the larger of its two volume-normalized column sums with a fixed input. Here $h=\delta$; for $\mathsf Q_{j,i}$ in \cref{ch24:thm:full-smoother-return}, before interpolation, $h=a_j$. For each $\omega$,
\begin{align*}
 (\mathsf R_2+\mathsf C_2)(\mathscr T_{j,i}^\omega(t))&\le CK_{ji}\log(1+t/H^2),\\
 (\mathsf R_2+\mathsf C_2)(D_\delta\mathscr T_{j,i}^\omega(t))&\le CK_{ji}J_H(t).
\end{align*}
With the weights of $\Ynorm{\alpha}{\delta}$, that is, after multiplying the first bound by $(t+\delta^2)^\beta$ and the second by $(t+\delta^2)^\alpha$, the supremum over $t\le T$ of these coefficient norms is therefore at most $C_{L,T,\alpha,a_0}(1+j)K_{ji}$; we call this the weighted coefficient bound. On the whole cutoff domain $\Omega_i$ we also have, for $r=0,1,2,3$,
\[
 \sup_{w_i,x}\norm{D_{w_i}D_\delta^r\mathscr T_{j,i}^\omega(t,x)}_2\le C_{J,r}C_{\mathrm{CP}}^{\,2m}g_ib_iG^{-2}\,tH^{-1-r},
\]
and, for $r=0,1$,
\[
 \sup_{w_i,x}\norm{D_{w_i}\partial_tD_\delta^r\mathscr T_{j,i}^\omega(t,x)}_2\le C_{J,r}C_{\mathrm{CP}}^{\,2m}g_ib_iG^{-2}(H^{-1-r}+tH^{-3-r}).
\]
These bounds keep the factor $g_ib_i$, for later use in coverings.
\item For $1\le i\le j-1$, define the conditional drift
\[
 e_{j,i}^\omega=\E\bigl[\mathscr T_{j,i}^\omega(\theta_i,\theta_i)\bigm|\mathcal F_{i-1}\bigr]-\mathscr T_{j,i-1}^\omega(\theta_{i-1},\theta_{i-1}).
\]
With the deterministic bounds $b_0=\rho_0$ and $b_i=\rho_0a_{\mathrm{cap}}^{\,i}+C_Jg_3\sqrt{a_i}\,p_i$, $i\ge1$, on $\norm{\theta_i}_\infty$,
\[
 \Ynorm{\alpha}{\delta}(e_{j,i}^\omega)\le C_J(1+j)\frac{\qanc^{\,j-1-i}}{a_i}\bigl\{a_{\mathrm{cap}}^2b_{i-1}^3+g_i^2b_{i-1}+g_i^3p_i^3\bigr\},
\]
and
\[
 \Ynorm{\alpha}{\delta}(\mathscr T_{j,0}^\omega(\theta_0,\theta_0))\le C\rho_0^2(1+j)\qanc^{\,j-1}/a_0.
\]
More precisely, for $\phi=\theta_{i-1}$ and $\theta_i^{\mathrm{cl}}=\mathscr R_i(\phi,0)$, write $e_{j,i}^\omega=e_{j,i}^{\omega,\mathrm{cl}}+e_{j,i}^{\omega,\mathrm q}$, where the linearization error and the fluctuation correction are
\begin{align*}
 e_{j,i}^{\omega,\mathrm{cl}}&=\mathscr T_{j,i}^\omega(\theta_i^{\mathrm{cl}},\theta_i^{\mathrm{cl}})-\mathscr T_{j,i-1}^\omega(\phi,\phi),\\
 e_{j,i}^{\omega,\mathrm q}&=\E\bigl[\mathscr T_{j,i}^\omega(\theta_i,\theta_i)\bigm|\mathcal F_{i-1}\bigr]-\mathscr T_{j,i}^\omega(\theta_i^{\mathrm{cl}},\theta_i^{\mathrm{cl}}).
\end{align*}
Then
\begin{align*}
 \Ynorm{\alpha}{\delta}(e_{j,i}^{\omega,\mathrm{cl}})&\le C_J(1+j)K_{ji}a_{\mathrm{cap}}^2\norm\phi_\infty^3,\\
 \Ynorm{\alpha}{\delta}(e_{j,i}^{\omega,\mathrm q})&\le C_J(1+j)K_{ji}(g_i^2\norm\phi_\infty+g_i^3p_i^3).
\end{align*}
Both deterministic majorants have summable tails in $j$, uniformly in $K$. When the coarser field is the identity, the vector-valued quadratic mean vanishes by the invariance of the conditional law under global color rotations; at a nonzero coarser field, the variation of the covariance, the nonlinear mean, and the classical Taylor error are all kept.
\end{enumerate}
The constants in the coefficient and mean bounds do not depend on the coupling, $K$, $j$, $i$, the number of preceding averaging steps, or $a/\delta$; they have the dependence of \cref{ch24:lem:signed-heat-defect}, with $\alpha$ added. The weighted coefficient bounds and the weighted bounds on drifts may in addition depend on the fixed coarse mesh $a_0=L/n$; this does not apply to the unweighted time-dependent rows. The constants in the summability statements may depend on the fixed $\gamma$, $n$, $\rho_0$, and the prescription of the cutoff radii.
\end{theorem}

\begin{proof}
We first prove the deterministic estimates on coefficients and on derivatives in $w_i$, and then the estimates on drifts, which use \cref{ch24:lem:conditional-kernel,ch24:lem:quadratic-mean}. Throughout, $K_{ji}$ is the exact value displayed in the statement.

\paragraph{Step 1: sources and late rows.}
Combining the bound on pointwise products in \cref{ch24:lem:signed-heat-defect}(1) with part (3) of that lemma without a derivative in $w_i$, and using \eqref{ch24:eq:normalization}, we find that the bilinear coefficient of the source satisfies
\begin{equation}\label{ch24:eq:source-coefficients}
 (\mathsf R_2+\mathsf C_2)(S_s^\omega)\le C\mathfrak A_{ji}^2(s+H^2)^{-1/2}d_H(s)=\frac{CK_{ji}}{s+H^2},
\end{equation}
One argument uses a volume-normalized column and the other a row; hence no factor of the output volume occurs. Differentiating the two arguments in $w_i$ instead, we obtain
\begin{equation}\label{ch24:eq:value-source-white}
 (\mathsf R+\mathsf C)(\mathsf F_s)\le\frac{C_JK_{ji}g_ib_i}{s+H^2}.
\end{equation}
The counting Schur bound of \cref{ch24:lem:signed-heat-defect}(1) then implies the operator bound of (1), with the factor $(G/\delta)^{3/2}$. For several types of fluctuation coordinates, the intermediate volumes are their own cell volumes, and replacing them by $G^3$ costs only $C_J$.

For $s\ge G^2$ we split the heat semigroup in either argument into two equal halves. The first half, applied to the derivative in $w_i$, has row and volume-normalized column at most $C_J\mathfrak A_{ji}g_i$; in the argument with the defect, both acquire the factor $d_H(s/2)\le\sqrt2d_H(s)$. The second half has counting row norm at most $C\delta^{3/2}s^{-3/4-r/2}$ after $r$ differences, by \cref{ch13:lem:heat-and-chaining}. The Schur bound for the first half implies that
\begin{equation}\label{ch24:eq:slot-gram}
 \begin{split}
 \sup_x\norm{D_{w_i}D_\delta^r\mathsf U_s\theta_i(x)}_2&\le C_{J,r}\mathfrak A_{ji}g_iG^{3/2}s^{-3/4-r/2},\\
 \sup_x\norm{D_{w_i}D_\delta^r\mathsf V_s\theta_i(x)}_2&\le C_{J,r}\mathfrak A_{ji}g_iG^{3/2}s^{-3/4-r/2}d_H(s)\qquad(r=0,1),
 \end{split}
\end{equation}
where we used $\delta^{3/2}(G/\delta)^{3/2}=G^{3/2}$. In a translated bracket, the derivative in $w_i$ falls either on the argument without a difference or on the argument with the difference. We use, respectively, the bound of \eqref{ch24:eq:slot-gram} with $r=0$ or $r=1$, and the complementary deterministic bound of \cref{ch24:lem:signed-heat-defect}(3) for the other argument. Every term keeps one factor $d_H$. Since $d_H(s)\le Hs^{-1/2}$ and $\mathfrak A_{ji}^2H=K_{ji}$, we find
\begin{equation}\label{ch24:eq:late-source-row}
 \sup_x\norm{\mathsf F_s(x,\cdot)}_2\le C_JK_{ji}g_ib_iG^{3/2}s^{-7/4}\qquad(s\ge G^2).
\end{equation}
For the order $VV$ we use $d_H(s)^2\le d_H(s)$. These bounds also hold on $G^2/2\le s\le G^2$ after increasing the constant: on that interval the absolute row in \eqref{ch24:eq:value-source-white} is bounded by the right side of \eqref{ch24:eq:late-source-row}. The heat semigroup conserves the mass of columns, so this argument gives no improvement at late times for the absolute column.

\paragraph{Step 2: the outer heat semigroup at small times.}
Let $\Lambda=C_JK_{ji}g_ib_i$. By heat contraction and \eqref{ch24:eq:value-source-white}, we have the value row $\Lambda\int_0^t(s+H^2)^{-1}\,ds=\Lambda\log(1+t/H^2)$ at every $t$. For the first difference we use the bound on the outer heat kernel
\[
 \norm{D_\delta P_r^\delta}_{\infty\to\infty}\le C(r+\delta^2)^{-1/2}\le Cr^{-1/2}\qquad(r>0),
\]
which gives $C\Lambda J_H(t)$, without differentiating the source; the singularity at $s=t$ is integrable. The substitution $z=\sqrt{t-s}$ yields
\begin{equation}\label{ch24:eq:J-formula}
 J_H(t)=\frac{2}{\sqrt{t+H^2}}\operatorname{artanh}\sqrt{\frac{t}{t+H^2}}.
\end{equation}
Bounding $(s+H^2)^{-1}$ by $H^{-2}$, we find $J_H(t)\le2\sqrt t/H^2$ at all $t$. For $t\ge H^2$, the identity $2\operatorname{artanh}z=\log((1+z)/(1-z))$ gives $J_H(t)\le C(t+H^2)^{-1/2}\ell_H(t)$; for $t\le H^2$ this bound also follows from $\sqrt t/H^2\le C/H$. This proves the stated minimum, including its vanishing at $t=0$.

\paragraph{Step 3: late times.}
For $2G^2\le t\le T$ we split the Duhamel integral at $t/2$. On the early half we use the counting operator bound of (1) for $\mathsf F_s$ and the counting row of the heat kernel,
\[
 \norm{D_\delta^rP_{t-s}^\delta(x,\cdot)}_2\le C_r\delta^{3/2}t^{-3/4-r/2},\qquad r=0,1;
\]
the integral is at most $C\Lambda G^{3/2}t^{-3/4-r/2}\log(1+t/H^2)$. On the late half we use \eqref{ch24:eq:late-source-row} and the $\ell^1$ row of $D_\delta^rP_{t-s}^\delta$; the integral is at most
\[
 C\Lambda G^{3/2}\int_{t/2}^t(t-s)^{-r/2}s^{-7/4}\,ds\le C\Lambda G^{3/2}t^{-3/4-r/2}.
\]
If $G^2\le t\le2G^2$, the bounds of Step 2 give the same result, since $t\asymp G^2$ and $J_H(t)\le Ct^{-1/2}\ell_H(T)$. Thus the late estimates of (2) hold from $t=G^2$ on. The constants for the fixed horizon may depend on $T/L^2$.

\paragraph{Step 4: quadratic coefficients and weights.}
The outer heat kernel has absolute row and volume-normalized column equal to one, and its first difference has both norms at most $C(t-s)^{-1/2}$. Applying these facts to \eqref{ch24:eq:source-coefficients}, we obtain the two coefficient bounds of (3), with the exact integral profiles. If $t\le H^2$, the weighted sum is at most
\[
 CK_{ji}\{H^{2\beta}t/H^2+H^{2\alpha}\sqrt t/H^2\}\le CK_{ji}H^{2\alpha-1}.
\]
If $t\ge H^2$, it is at most $C_{T,\alpha}K_{ji}\ell_H(T)$, because both powers of the weights are positive and $\delta\le H$. In the first regime we use $H\le a_0$. Since $H=a_0B^{-(j-1)}$,
\begin{equation}\label{ch24:eq:retained-mesh-log}
 \begin{split}
 \ell_H(T)&=1+\log\bigl(1+(T/a_0^2)B^{2(j-1)}\bigr)\\
 &\le1+\log(1+T/a_0^2)+2(j-1)\log B\\
 &\le C_{T,a_0,B}(1+j),
 \end{split}
\end{equation}
where we used $1+xB^{2(j-1)}\le(1+x)B^{2(j-1)}$ for $x=T/a_0^2$, since $B^{2(j-1)}\ge1$. The constant in the weighted coefficient bound may therefore depend on the fixed $a_0=L/n$. The unweighted bounds on time-dependent coefficients and the bounds on rows of derivatives in $w_i$ keep their stated dependence and their logarithmic profiles.

\paragraph{Step 5: crude bounds for coverings.}
For any fixed integer $r\ge0$ we commute the differences through the heat semigroup and apply them to the cardinal interpolations on their own lattices before smoothing. The arguments then satisfy
\[
 \norm{D_\delta^r\mathsf U_s\theta_i}_\infty+\norm{D_\delta^r\mathsf V_s\theta_i}_\infty\le C_{J,r}\mathfrak A_{ji}b_iH^{-r},
\]
and the rows of their derivatives in $w_i$ have the same bound with $b_i$ replaced by $g_i$. By the finite product rule, we have, for each fixed $r$,
\begin{equation}\label{ch24:eq:crude-source}
 \begin{split}
 \sup_{w_i,s,x}\abs{D_\delta^r\mathscr S_s(x)}&\le C_{J,r}\mathfrak A_{ji}^2b_i^2H^{-1-r},\\
 \sup_{w_i,s,x}\norm{D_{w_i}D_\delta^r\mathscr S_s(x)}_2&\le C_{J,r}\mathfrak A_{ji}^2g_ib_iH^{-1-r}.
 \end{split}
\end{equation}
Heat contraction and integration in time give the factor $t$ for the Duhamel term. For the time derivative we use the exact identity $\partial_t\mathscr T(t)=\mathscr S_t+\Delta_\delta\mathscr T(t)$ in finite dimensions. The Laplacian is a sum of three second differences, which are bounded by \eqref{ch24:eq:crude-source} with two more differences. This proves both crude bounds of (3), uniformly on $\Omega_i$, and avoids a bound of size $\delta^{-2}$ for the generator.

\paragraph{Step 6: the drifts.}
We apply \cref{ch24:lem:quadratic-mean} to each output component of $\mathscr T_{j,i}^\omega(t)$ and of its first difference. Their deterministic coefficients are fixed before conditioning, they are equivariant, and their absolute sums $k_Q$ are bounded by the unweighted bounds of (3). Conditional integration commutes with finite differences of outputs. With $\phi=\theta_{i-1}$ and $\mathscr T_{j,i-1}^\omega(\phi,\phi)=\mathscr T_{j,i}^\omega(\mathsf L_i\phi,\mathsf L_i\phi)$, the weighted coefficient bound of Step 4 implies that
\begin{equation}\label{ch24:eq:weighted-mean-mesh}
 \begin{split}
 \Ynorm{\alpha}{\delta}(e_{j,i}^{\omega,\mathrm{cl}})&\le C_{J,a_0}(1+j)K_{ji}a_{\mathrm{cap}}^2\norm\phi_\infty^3,\\
 \Ynorm{\alpha}{\delta}(e_{j,i}^{\omega,\mathrm q})&\le C_{J,a_0}(1+j)K_{ji}(g_i^2\norm\phi_\infty+g_i^3p_i^3).
 \end{split}
\end{equation}
Here $C_{J,a_0}$ has the deterministic dependence already listed, including $a_0$ from \eqref{ch24:eq:retained-mesh-log}; it does not depend on the coupling, $K$, $j$, $i$, the number of averaging steps, or $a/\delta$. In the weighted bounds on drifts in the statement, $C_J$ denotes this constant, while the constants of \eqref{ch24:eq:unweighted-quantum} and \eqref{ch24:eq:unweighted-classical} are unchanged. Adding the two bounds and using $\norm\phi_\infty\le b_{i-1}$, we obtain the bound on $e_{j,i}^\omega$.

The identity $\mathscr T_{j,i-1}^\omega(v,v)=\mathscr T_{j,i}^\omega(\mathsf L_iv,\mathsf L_iv)$ holds because $\mathsf T_{j,i-1}=\mathsf T_{ji}\mathsf L_i$ in both arguments. Substituting $\theta_0$, whose norm is at most $\rho_0$, into the weighted coefficient bound, we obtain the bound on the coarsest term, with the same dependence on $a_0$. When the coarser field is the identity, the conditional law at the zero field and the reconstruction are equivariant under global color rotations, so the vector-valued quadratic mean itself vanishes, and not only its contribution from the linear covariance.

\paragraph{Step 7: bounds on the coarser fields and summability.}
Integrating \eqref{ch24:eq:white-jacobian} from $w=0$ to $w_i$ along the segment in the convex product, and using \eqref{ch24:eq:center-jet-bounds}, we obtain
\[
 \norm{\theta_i}_\infty\le a_{\mathrm{cap}}\norm{\theta_{i-1}}_\infty+C_Jg_ip_i.
\]
Iterating, and using $g_{i-l}=B^{l/2}g_i$ and that the cutoff radii do not decrease with $i$, we obtain
\[
 \norm{\theta_i}_\infty\le\rho_0a_{\mathrm{cap}}^i+C_Jg_ip_i\sum_{l=0}^{i-1}(a_{\mathrm{cap}}\sqrt B)^l\le\rho_0a_{\mathrm{cap}}^i+C_Jg_3\sqrt{a_i}\,p_i,
\]
where the geometric series is included in the fixed $C_J$. For fixed $\gamma$ and $n$, we obtain
\begin{equation}\label{ch24:eq:coarse-caps}
 b_i\le C_\gamma(1+i)\sqrt{a_i},\qquad b_i/g_i\le C_\gamma(1+i),
\end{equation}
because $a_{\mathrm{cap}}^i=(a_i/a_0)^{\kapterm}$ with $\kapterm=-\log a_{\mathrm{cap}}/\log B>1/2$. In particular, the three contributions to the drifts, divided by $a_i$, satisfy
\begin{equation}\label{ch24:eq:mean-majorant}
 \frac{a_{\mathrm{cap}}^2b_{i-1}^3+g_i^2b_{i-1}+g_i^3p_i^3}{a_i}\le C_\gamma(1+i)^3a_i^{1/2}.
\end{equation}
For the first term we use $a_{i-1}=Ba_i$; the other two are exactly $g_3^2b_{i-1}$ and $g_3^3\sqrt{a_i}\,p_i^3$. The double series of majorants of the drifts is bounded by
\[
 C_\gamma\sum_{i\ge1}\sum_{m\ge0}(2+i+m)(1+i)^3\qanc^{\,m}a_i^{1/2},
\]
and by \cref{ch24:lem:geometric-convolution}(2), with $r=1/2$, its tail over $j=i+1+m\ge k$ is at most $Ca_k^\eta$ for some $\eta>0$, and tends to zero; truncation at any $K$ only decreases it. The majorant of the coarsest terms is summable because $\sum_j(1+j)\qanc^{\,j-1}<\infty$. This proves the summability statement. Only this summation uses the bound \eqref{ch24:eq:coarse-caps}, which holds at fixed coupling; the constants in the coefficient bounds and in the pointwise bounds on means are uniform in the coupling below $g_*$.
\end{proof}

\section{Maximal estimates and ultraviolet tails of the ordered terms}\label{ch24:sec:ordered}

We now bound the conditionally centered terms $Z^\omega_{j,i}$ of the telescope, sum the telescope, and obtain the bounds on $\mathcal Q_\delta(r_j,r_j)$ and $\mathcal B_\delta(x_{j-1},r_j)$. The maximal inequality uses a finite net in space and time at the scale $H$, whose size is a fixed power of $H^{-1}$, independent of $\delta$. It also uses the bound $b_i/g_i\le C_\gamma(1+i)$ of \eqref{ch24:eq:coarse-caps}, so it holds at fixed positive coupling.

\begin{theorem}\label{ch24:thm:ordered-rough-return}
Assume the setting of \cref{ch23:sec:setup} and the notation of \cref{ch24:thm:ancestor-gram-rows}, and fix $\gamma>0$, $L$, $n$, $T$, $M$, $J$, and the domains before any ultraviolet limit is taken. Put
\[
 Z_{j,i}^\omega=\mathscr T_{j,i}^\omega(\theta_i,\theta_i)-\E\bigl[\mathscr T_{j,i}^\omega(\theta_i,\theta_i)\bigm|\mathcal F_{i-1}\bigr],\qquad
 A_{ji}=K_{ji}g_ib_iG^{2\alpha-1}\ell_H(T).
\]
\begin{enumerate}
\item There exist $C_\gamma<\infty$ and a fixed finite exponent $c$ such that, for every $u\ge0$, every $1\le i\le j-1\le K-1$, and each $\omega$ separately,
\[
 \Prob\Bigl\{\Ynorm{\alpha}{\delta}(Z_{j,i}^\omega)>C_\gamma A_{ji}\sqrt{\log(2+L/H)+u}\Bigm|\mathcal F_{i-1}\Bigr\}\le Ce^{-u}.
\]
It follows that, for every fixed $0<p<\infty$,
\[
 \bigl\|\Ynorm{\alpha}{\delta}(Z_{j,i}^\omega)\bigr\|_{L^p(\cdot\mid\mathcal F_{i-1})}\le C_{\gamma,p}(1+j)^c\qanc^{\,j-1-i}g_ib_ia_i^{2\alpha-2}\bigl[\sqrt{\log(2+L/a_i)}+\sqrt p\bigr].
\]
The proof uses a net in physical space and time at the scale $H$, with at most a fixed power of $H^{-1}$ points, independently of $\delta/H$; a short initial interval of times is controlled by the factor $t$ of the Duhamel term. The proof uses $b_i/g_i\le C_\gamma(1+i)$, and no constant uniform in the coupling is asserted.
\item At $i=j-1$ we have $(\mathsf U-\mathsf V)\theta_{j-1}=x_{j-1}$ and $\mathsf V\theta_{j-1}=r_j$, and
\[
 \mathcal B_\delta(x_{j-1},r_j)=\mathscr T_{j,j-1}^{UV}+\mathscr T_{j,j-1}^{VU}-2\mathscr T_{j,j-1}^{VV},\qquad
 \mathcal Q_\delta(r_j,r_j)=\mathscr T_{j,j-1}^{VV},
\]
with $\theta_{j-1}$ in both arguments of each term on the right. For the full quadratic difference, $\mathcal Q_\delta(x_{j-1}+r_j,x_{j-1}+r_j)-\mathcal Q_\delta(x_{j-1},x_{j-1})=\mathscr T_{j,j-1}^{UV}+\mathscr T_{j,j-1}^{VU}-\mathscr T_{j,j-1}^{VV}$, so the coefficient of $\mathscr T^{VV}_{j,j-1}$ is $-1$.
\item For sufficiently large fixed $C_\gamma$ and $c$, let
\begin{multline*}
 W_j=C_\gamma(1+j)^c\Bigl\{\rho_0^2\qanc^{\,j-1}/a_0\\
 +\sum_{i=1}^{j-1}\qanc^{\,j-1-i}\Bigl[g_ib_ia_i^{2\alpha-2}\sqrt{\log(2+L/a_i)}+\frac{a_{\mathrm{cap}}^2b_{i-1}^3+g_i^2b_{i-1}+g_i^3p_i^3}{a_i}\Bigr]\Bigr\}.
\end{multline*}
For each $\omega$ separately, $\E_{\nu_K}\Ynorm{\alpha}{\delta}(\mathscr T_{j,j-1}^\omega(\theta_{j-1},\theta_{j-1}))\le W_j$, including the coarsest term and all drifts. In particular,
\[
 \E_{\nu_K}\Ynorm{\alpha}{\delta}(\mathcal Q_\delta(r_j,r_j))\le W_j,\qquad
 \E_{\nu_K}\Ynorm{\alpha}{\delta}(\mathcal B_\delta(x_{j-1},r_j))\le4W_j.
\]
For every $0<\eta<\min\{2\alpha-1,-\log\qanc/\log B\}$ there exists $C_{\gamma,\eta}$ such that $\sum_{j\ge k}W_j\le C_{\gamma,\eta}a_k^\eta$. By the triangle inequality, the same sum bounds the expected norms of all finite partial sums over $j\ge k$, uniformly in $K$.
\end{enumerate}
All constants may depend on the fixed coupling, the coarse side, the moment, the exponents, the horizon, and the fixed analytic and column bounds; they do not depend on $K$, on the number of preceding averaging steps, on $i$ and $j$, on $a/\delta$, or on the values of the coarser fields. These are estimates on the whole torus.
\end{theorem}

\begin{proof}
Throughout, we use the conditional law and the properties verified in \cref{ch24:lem:conditional-kernel}; see \eqref{ch24:eq:complete-kernel-gates}, \eqref{ch24:eq:actual-product-hessian}, and \eqref{ch24:eq:actual-kernel-concentration}. The proof has five steps: a pointwise Lipschitz bound, a deterministic net, concentration, the telescope, and the summation.

\paragraph{Step 1: the Lipschitz constant of one evaluation.}
Let $\Lambda=K_{ji}g_ib_i$. For $t\le H^2$, by the bounds of \cref{ch24:thm:ancestor-gram-rows}(2) for small times and $\delta\le H$, we have
\[
 (t+\delta^2)^\beta\Lambda\log(1+t/H^2)+(t+\delta^2)^\alpha\Lambda J_H(t)\le C\Lambda H^{2\beta}.
\]
For $H^2\le t\le G^2$, the two terms are at most $C\Lambda t^\beta\ell_H(T)$. For $t\ge G^2$, the late bounds, multiplied by their weights, are at most
\[
 C\Lambda G^{3/2}t^{\alpha-5/4}\ell_H(T)\le C\Lambda G^{2\alpha-1}\ell_H(T),
\]
since $\alpha<2/3<5/4$ and $t\ge G^2$. These three ranges show that every scalar weighted evaluation, of the value or of a first difference, is Lipschitz in $w_i$ with constant at most $C_JA_{ji}$ on the whole product $\Omega_i$. The sum of the two maxima bounds the norm $\Ynorm{\alpha}{\delta}$, at the cost of a factor two. Translations and the finite number of colors and directions cost a fixed factor.

\paragraph{Step 2: a deterministic net.}
This step uses the bound $b_i$ on the coarser fields rather than a distance between coefficient rows, so its constants depend on the fixed coupling. It suffices to consider $H\le\min(1,\sqrt T)$; the other levels form a finite set, independent of the number of remaining steps. By \eqref{ch24:eq:crude-source} and heat contraction, the uncentered Duhamel term and its first three differences satisfy
\begin{equation}\label{ch24:eq:sample-cover-bounds}
 \norm{D_\delta^r\mathscr T(t)}_\infty\le C_{J,r}\mathfrak A_{ji}^2b_i^2tH^{-1-r},\qquad 0\le r\le3,
\end{equation}
and the corresponding time derivatives for $r=0,1$ are bounded by $C_{J,r}\mathfrak A_{ji}^2b_i^2(H^{-1-r}+tH^{-3-r})$. These bounds are deterministic on the whole product $\Omega_i$. Conditional expectation preserves them, and centering costs a factor two.

For $0\le t\le H^6$, both weights are bounded by their values at $2H^2$, up to fixed powers of two. The centered weighted term on this interval is at most $C\mathfrak A_{ji}^2b_i^2H^{6+2\alpha-2}$, and its ratio to $A_{ji}$ is at most
\begin{equation}\label{ch24:eq:microscopic-cover-ratio}
 C\frac{b_i}{g_i}H^4(H/G)^{2\alpha-1}\ell_H(T)^{-1}\le C_\gamma(1+j)H^4,
\end{equation}
by \eqref{ch24:eq:coarse-caps}. The right side tends to zero geometrically in $j$, uniformly in $i$ and in $j-i$. For all sufficiently fine levels it is less than $1/8$, and enlarging the constant handles the finitely many other levels. This uses the factor $t$ of the Duhamel term, not a bound on a source at time zero.

On $[H^6,T]$ we consider the two scalar processes
\[
 (t+\delta^2)^\beta\bigl(\mathscr T-\E[\mathscr T\mid\mathcal F_{i-1}]\bigr)(t,x),\qquad
 (t+\delta^2)^\alpha D_\delta\bigl(\mathscr T-\E[\mathscr T\mid\mathcal F_{i-1}]\bigr)(t,x).
\]
Their Lipschitz constants in physical space follow from one more output difference in \eqref{ch24:eq:sample-cover-bounds}. For their time derivatives we use the bounds following that display and the product rule for the weights. Differentiating a weight costs no power of the mesh: for $\zeta=\beta$ or $\zeta=\alpha$,
\[
 t(t+\delta^2)^{\zeta-1}\le(t+\delta^2)^\zeta\le C_{T,\zeta}.
\]
Thus all these Lipschitz constants are bounded by $C_{T,J}\mathfrak A_{ji}^2b_i^2H^{-4}$. Dividing by $A_{ji}$, we obtain the bound
\[
 C_{T,J}\frac{b_i}{g_i}H^{-5}G^{-(2\alpha-1)}\le C_\gamma(1+j)H^{-5-(2\alpha-1)}\le C_\gamma H^{-7},
\]
after enlarging $C_\gamma$, since $2\alpha-1<1/3$ and $j=O(1+\abs{\log H})$ for the fixed sequence of lattices. After another fixed adjustment, these inequalities also hold on the finite set of coarse levels.

We choose a spacing $\varepsilon_H=c_\gamma H^{12}$ in physical space and time, with $c_\gamma>0$ small. If $\delta\ge\varepsilon_H$, we take every lattice site; there are at most $C_L\varepsilon_H^{-3}$ of them. If $\delta<\varepsilon_H$, we partition the torus into cubes of side between $\varepsilon_H/2$ and $\varepsilon_H$, and choose one lattice site in each occupied cube. Every lattice site can then be joined to its chosen site by a coordinate lattice path of length at most $C\varepsilon_H$. The bound on physical differences applies along these paths, although the net points need not form a lattice. We add a time net of spacing at most $\varepsilon_H$, including both endpoints. The total number of points is at most
\begin{equation}\label{ch24:eq:net-cardinality}
 C_{\gamma,L,T}(1+L/\varepsilon_H)^3(1+T/\varepsilon_H)\le C_{\gamma,L,T,a_0}H^{-48}.
\end{equation}
After the choice of $c_\gamma$, the error of interpolation for the centered weighted processes is at most $A_{ji}/8$, and so is the contribution of short times. The finite numbers of components are included in the constant.

\paragraph{Step 3: concentration and conditional moments.}
Consider an evaluation $F$ at a point of the net. The coarser field is fixed, the domain is the same finite product of balls, and $F$ is a smooth real function that is Lipschitz for the Euclidean distance on a neighborhood of the product. We may apply \eqref{ch24:eq:actual-kernel-concentration} with Lipschitz constant at most $C_JA_{ji}$; Chernoff's inequality with positive and negative $z$ then gives
\[
 \Prob\bigl\{\abs{F-\E[F\mid\mathcal F_{i-1}]}>zA_{ji}\bigm|\mathcal F_{i-1}\bigr\}\le2e^{-c_Jz^2}.
\]
We apply the finite-family clause of \cref{ch13:lem:coefficient-metric-chaining} with $s=C_JA_{ji}$, $b=0$, and deterministic error $e\le CA_{ji}$. The logarithm of the number of points is at most $C_\gamma\log(2+L/H)$, which implies the tail of (1). The moment clause yields all $p\ge1$, and for $0<p<1$ Jensen's inequality gives $\norm M_p\le\E M$. The moments in (1) then follow from deterministic comparisons between $H$, $G$, and $j$. By \eqref{ch24:eq:retained-mesh-log}, $\ell_H(T)\le C_{T,a_0,B}(1+j)$, and $\log(2+L/H)\le C(1+j)\log(2+L/G)$. Inserting $K_{ji}=\qanc^{\,j-1-i}/G$ and absorbing these polynomial factors, we obtain the moment bound of (1) with a fixed finite $c$ independent of $K$, $j$, and $i$. The constant $C_{\gamma,p}$ may absorb $C_{T,a_0,B}$, because $L$ and $n$ are fixed and $a_0=L/n$.

\paragraph{Step 4: the three orders and the telescope.}
At $i=j-1$ the product of linearizations is empty, and
\[
 (\mathsf U-\mathsf V)\theta_{j-1}=H^{-1}P_\cdot^\delta I_H\theta_{j-1}=x_{j-1},\qquad \mathsf V\theta_{j-1}=r_j.
\]
For any bilinear map $\mathcal N$,
\begin{align*}
 \mathcal N(U-V,V)+\mathcal N(V,U-V)&=\mathcal N(U,V)+\mathcal N(V,U)-2\mathcal N(V,V),\\
 \mathcal N(U,U)-\mathcal N(U-V,U-V)&=\mathcal N(U,V)+\mathcal N(V,U)-\mathcal N(V,V).
\end{align*}
Integrating against the same outer heat semigroup gives the identities of (2), including the coefficient $-1$ for the full difference.

For each order separately, we have the telescoping identity
\begin{equation}\label{ch24:eq:ordered-telescope}
 \mathscr T_{j,j-1}^\omega(\theta_{j-1},\theta_{j-1})=\mathscr T_{j,0}^\omega(\theta_0,\theta_0)+\sum_{i=1}^{j-1}\bigl(Z_{j,i}^\omega+e_{j,i}^\omega\bigr),
\end{equation}
since $Z_{j,i}^\omega+e_{j,i}^\omega=\mathscr T_{j,i}^\omega(\theta_i,\theta_i)-\mathscr T_{j,i-1}^\omega(\theta_{i-1},\theta_{i-1})$. Each summand uses the conditional expectation $\E_{\nu_K}[\,\cdot\mid\mathcal F_{i-1}]$. We take the norm and the expectation, and use the moment bound of (1) with $p=1$ and the bounds on drifts and on the coarsest term of \cref{ch24:thm:ancestor-gram-rows}(4). For sufficiently large fixed $C_\gamma$ and $c$, we obtain $W_j$ for each order. Here $C_\gamma$ includes the dependence on $a_0$ of the weighted bounds on drifts and on the coarsest term. By the identities of (2) and the triangle inequality, we then obtain the bounds $W_j$ and $4W_j$ for $\mathcal Q_\delta(r_j,r_j)$ and $\mathcal B_\delta(x_{j-1},r_j)$.

\paragraph{Step 5: the tail of the convolution.}
Let $r_*=2\alpha-1\in(0,1/3)$ and $\lambda_q=-\log\qanc/\log B>0$. By \eqref{ch24:eq:coarse-caps}, the centered summand of $W_j$ without the factor $\qanc^{\,m}$ is at most $C_\gamma(1+i)^da_i^{r_*}$ for a fixed finite $d$; here $\sqrt{\log(2+L/a_i)}\le C\sqrt{1+i}$. By \eqref{ch24:eq:mean-majorant}, the summand of the drifts is at most $C_\gamma(1+i)^3a_i^{1/2}$, and hence also satisfies this weaker bound, after adjusting a constant depending on $a_0$. The coarsest term is the term $i=0$, up to a constant depending on $a_0$. \Cref{ch24:lem:geometric-convolution}(2), with $r=r_*$ and the polynomial factor $(1+j)^{c+d}$, implies that
\[
 \sum_{j\ge k}W_j\le C_{\gamma,\eta}a_k^\eta
\]
for every $0<\eta<\min(r_*,\lambda_q)$. For any finite partial sum over $j\ge k$, the triangle inequality bounds its expectation by the corresponding part of this series, uniformly in $K$. At each finite $K$ the fields and their differences are continuous in $t$ and have finitely many spatial components, so their suprema are determined by a countable dense set of times and are measurable. This completes the proof, under the conditioned Wilson measure $\nu_K$.
\end{proof}

\section{The predictable term on the finest lattice}\label{ch24:sec:predictable}

The predictable term of \cref{ch23:lem:four-piece-increment} is $u_j=P_\cdot^\delta I_aU_j^0$, with
\[
 U_j^0=F_j+H^{-1}\overline{\mathsf R}_j(\theta_{j-1})+m_j^{\mathrm{ph}},\qquad F_j=H^{-1}\overline{\mathsf Q}_j(\theta_{j-1},\theta_{j-1}).
\]
In the notation of the introduction, $U_j^{\mathrm{cl}}=F_j+H^{-1}\overline{\mathsf R}_j(\theta_{j-1})$ and $U_j^0=U_j^{\mathrm{cl}}+m_j^{\mathrm{ph}}$. We bound $u_j$ in the norm $\Hnorm{\sigma}{\delta}$ of its initial field, which controls both the value and the first difference of the heat evolution. The quadratic part $F_j$ is treated by the same propagation and telescope as in \cref{ch24:sec:drifts,ch24:sec:ordered}, now on the lattice of mesh $a$ and without the outer Duhamel integral. The cubic part is bounded deterministically, and the conditional mean correction $m_j^{\mathrm{ph}}$ is bounded directly, with an extra factor of the coupling, from the derivative formula for normalized expectations.

\begin{theorem}\label{ch24:thm:full-smoother-return}
Assume the setting of \cref{ch23:sec:setup} and the notation of \cref{ch24:thm:ancestor-gram-rows}, and let $0<\sigma<1-\alpha$. For $0\le i\le j-1$ let
\[
 \mathsf Q_{j,i}(v,z)=H^{-1}\overline{\mathsf Q}_j(\mathsf T_{ji}v,\mathsf T_{ji}z),
\]
the quadratic coefficient of $F_j$ propagated from scale $i$, including the factor $1/H$, on the lattice of mesh $a=a_j$.
\begin{enumerate}
\item The absolute row sum and both volume-normalized column sums with a fixed input of $\mathsf Q_{j,i}$ satisfy $(\mathsf R_2+\mathsf C_2)(\mathsf Q_{j,i})\le CK_{ji}=C\qanc^{\,j-1-i}/a_i$. For $1\le i\le j-1$ and $G=a_i$, the derivative in $w_i$ after interpolation satisfies
\[
 \sup_x\norm{D_{w_i}P_t^\delta I_a\mathsf Q_{j,i}(\theta_i,\theta_i)(x)}_2\le C_JK_{ji}g_ib_i\min\bigl\{1,G^{3/2}(t+G^2)^{-3/4}\bigr\}.
\]
After multiplication by $(t+\delta^2)^{\sigma/2}$ its supremum is at most $C_{T,J}K_{ji}g_ib_iG^\sigma$, for every $0<\sigma<3/2$. For every fixed pair of nonnegative integers $r,v$, the crude bounds
\[
 \sup_{w_i,t,x}\norm{D_{w_i}\partial_t^vD_\delta^rP_t^\delta I_a\mathsf Q_{j,i}(\theta_i,\theta_i)(x)}_2\le C_{J,r,v}K_{ji}g_ib_ia^{-r-2v}
\]
hold. The constant mode of the heat kernel is kept.
\item For the conditionally centered term $Z_{j,i}^{\mathrm{st}}=\mathsf Q_{j,i}(\theta_i,\theta_i)-\E[\mathsf Q_{j,i}(\theta_i,\theta_i)\mid\mathcal F_{i-1}]$, the conditional logarithmic Sobolev inequality and a net at scale $a$ give, for every $1\le p<\infty$,
\[
 \bigl\|\Vnorm{\sigma}{\delta}(I_aZ_{j,i}^{\mathrm{st}})\bigr\|_{L^p(\cdot\mid\mathcal F_{i-1})}\le C_{\gamma,p,J}K_{ji}g_ib_iG^\sigma\bigl[\sqrt{\log(2+L/a)}+\sqrt p\bigr].
\]
\item For the conditional drift $e_{j,i}^{\mathrm{st}}=\E[\mathsf Q_{j,i}(\theta_i,\theta_i)\mid\mathcal F_{i-1}]-\mathsf Q_{j,i-1}(\theta_{i-1},\theta_{i-1})$ and for the coarsest term,
\begin{align*}
 \Vnorm{\sigma}{\delta}(I_ae_{j,i}^{\mathrm{st}})&\le C_{T,J}\frac{\qanc^{\,j-1-i}}{a_i}\bigl(a_{\mathrm{cap}}^2b_{i-1}^3+g_i^2b_{i-1}+g_i^3p_i^3\bigr),\\
 \Vnorm{\sigma}{\delta}(I_a\mathsf Q_{j,0}(\theta_0,\theta_0))&\le C_{T,J}\rho_0^2\qanc^{\,j-1}/a_0.
\end{align*}
All three contributions to the drift are present. The drift has the same exact splitting into linearization error and fluctuation correction as in \cref{ch24:thm:ancestor-gram-rows}(4), with the factor $(1+j)K_{ji}$ there replaced by $C_{T,J}K_{ji}$ in the bounds in $\Vnorm{\sigma}{\delta}$. In the bounds on derivatives in $w_i$, $b_i$ may be replaced by any bound valid on the whole set $\Omega_i$ at the fixed coarser field.
\item For every array $f$ on the lattice of mesh $\delta$, including the times $0\le t\le\delta^2$,
\[
 \Hnorm{\sigma}{\delta}(f)\le C_{L,T,\sigma}\Vnorm{\sigma}{\delta}(f),\qquad
 \Xnorm{\alpha}{\delta}(P_\cdot^\delta f)\le C_{L,T,\alpha,\sigma}\Hnorm{\sigma}{\delta}(f).
\]
\item The cubic and mean terms of $U_j^0$ satisfy $\norm{\overline{\mathsf R}_j/H}_\infty\le C_Jb_{j-1}^3/H$ and $\norm{m_j^{\mathrm{ph}}}_\infty\le C_Jg_3^2b_{j-1}$. For every $p\in[1,\infty)$ and every
\[
 0<\tau<\min\{\sigma,\tfrac12,-\log\qanc/\log B\},
\]
there exist a finite exponent $c$ and a constant $C_{\gamma,p,J,\tau}$ such that
\[
 \sup_{K\ge j}\Bigl\{\bigl\|\Hnorm{\sigma}{\delta}(I_aU_j^0)\bigr\|_{L^p(\nu_K)}+\bigl\|\Xnorm{\alpha}{\delta}(u_j)\bigr\|_{L^p(\nu_K)}\Bigr\}\le C_{\gamma,p,J,\tau}(1+j)^ca_{j-1}^\tau.
\]
In particular,
\[
 \sup_K\sum_{j=k}^K\E_{\nu_K}\Hnorm{\sigma}{\delta}(I_{a_j}U_j^0)\le C_{\gamma,J,\tau}(1+k)^ca_k^\tau,
\]
and $\Hnorm{\sigma}{\delta}(I_aU_j^0)\le C_{\gamma,J}(1+j)^c$ on the small-field event.
\end{enumerate}
The constants in the bounds on rows and means depend on $L$, $T$, $M$, $J$, and the fixed analytic and column bounds; they do not depend on the coupling, $K$, $i$, $j$, the number of preceding averaging steps, or $a/\delta$. The constants in the maximal and summed bounds may in addition depend on the fixed $\gamma$, $n$, $p$, $\sigma$, $\tau$, and the prescription of the cutoff radii. No maximal estimate on regions or uniform in the coupling is asserted.
\end{theorem}

\begin{proof}
All computations take place on the common lattice of mesh $\delta$, and all uses of conditional concentration are for the kernel of \cref{ch24:lem:conditional-kernel}. The conditional mean correction is identified below with the nonlinear mean of the reconstruction maps.

\paragraph{Step 1: the propagated quadratic coefficient.}
The quadratic Taylor coefficient of the zero-fluctuation reconstruction, in the normalization of \eqref{ch23:eq:center-expansion}, is
\[
 \overline{\mathsf Q}_j(v,z)=\frac B2D_\theta^2\mathscr R_j(0,0)[v,z],
\]
and its coefficient bounds are given by \cref{ch14:lem:signed-physical-columns}. Propagating both arguments through each $\mathsf L_i$, we obtain
\[
 \mathsf Q_{j,i}(v,z)=H^{-1}\overline{\mathsf Q}_j(\mathsf T_{ji}v,\mathsf T_{ji}z),\qquad
 \mathsf Q_{j,i-1}(v,z)=\mathsf Q_{j,i}(\mathsf L_iv,\mathsf L_iz).
\]
Here $\overline{\mathsf Q}_j$ is the symmetric bilinear Taylor coefficient just defined, while the sources of \cref{ch24:sec:drifts} keep their order. A row acquires the factor $a_{\mathrm{cap}}^2$ at each step. For a column with a fixed input, the argument with the fixed input uses the volume-normalized column of $\mathsf L_i$, and the other argument uses its row. The cell volume of the intermediate index then cancels, as in \cref{ch24:lem:signed-heat-defect}(1). Thus
\begin{equation}\label{ch24:eq:static-coefficient}
 (\mathsf R_2+\mathsf C_2)(\mathsf Q_{j,i})\le C\frac{a_{\mathrm{cap}}^{2m}}{H}=C\frac{\qanc^{\,m}}{G}=CK_{ji}.
\end{equation}
The same bound on the propagated coefficient, including its weighted version before heat evolution, is part of \cref{ch14:thm:quadratic-ancestor-return}. Interpolation from the lattice of mesh $a$ by $I_a$ preserves these column bounds, since each column of $I_a$ has physical mass exactly $a^3$.

\paragraph{Step 2: rows of derivatives and crude bounds.}
By \eqref{ch24:eq:white-jacobian}, at any point of $\Omega_i$, the derivative in $w_i$ of the two arguments has absolute row and volume-normalized column at most $C_JK_{ji}g_ib_i$. For $t\le G^2$, the absolute row controls the counting $\ell^2$ row. For $t\ge G^2$ we split the heat semigroup into two equal halves. For the first half, the Schur bound gives counting operator norm at most $C_JK_{ji}g_ib_i(G/\delta)^{3/2}$, and the second half has counting row norm at most $C\delta^{3/2}t^{-3/4}$. Their product is $C_JK_{ji}g_ib_iG^{3/2}t^{-3/4}$. The bounds for small and for late times give the profile with $t+G^2$ in (1), since this quantity is comparable to $G^2$ at small times and to $t$ at late times.

For $0<\sigma<3/2$, the weighted supremum follows by splitting at $G^2$. Below that time the weight is at most $CG^\sigma$, because $\delta\le G$. Above it the profile gives
\[
 CG^{3/2}t^{\sigma/2-3/4}\le CG^\sigma.
\]
For fixed $r$ and $v$ we commute all $r$ differences and the $v$ Laplacians through the heat semigroup and apply them to $I_a$ before smoothing. Using the bound on differences of order $r+2v$ of the cardinal interpolation and heat contraction, we obtain $C_{J,r,v}K_{ji}g_ib_ia^{-r-2v}$, which proves the crude bounds uniformly on $\Omega_i$.

\paragraph{Step 3: the centered term.}
We write $Z=Z_{j,i}^{\mathrm{st}}$ and $S_i=K_{ji}g_ib_iG^\sigma$. Since the interpolation is positive and preserves constants, heat contraction gives, for $0\le t\le a^2$,
\begin{equation}\label{ch24:eq:static-micro}
 \sup_{t\le a^2}(t+\delta^2)^{\sigma/2}\norm{P_t^\delta I_aZ}_\infty\le Ca^\sigma\max_y\abs{Z(y)},
\end{equation}
where the maximum is over the sites $y$ of the lattice of mesh $a$. Each scalar output $Z(y)$ is Lipschitz in $w_i$ with constant at most $C_JK_{ji}g_ib_i$. By the conditional logarithmic Sobolev inequality for these finitely many outputs and a union bound over at most $C(L/a)^3$ of them, we control \eqref{ch24:eq:static-micro} at the scale $C_JK_{ji}g_ib_ia^\sigma[\sqrt{\log(2+L/a)}+\sqrt u]$, which is at most the claimed scale since $a\le G$.

On $[a^2,T]$ the uncentered term has deterministic amplitude at most $CK_{ji}b_i^2$, and its interpolation and heat evolution have fixed derivatives in space and time bounded by $C_{J,r,v}K_{ji}b_i^2a^{-r-2v}$. For $a\le1$, the weighted process of values has Lipschitz constants in physical space and time at most $C_{T,J}K_{ji}b_i^2a^{-2}$. For the time derivative of the weight we use $(t+\delta^2)^{\sigma/2-1}\le C_{T,\sigma}a^{-2}$ on this interval. Centering costs a factor two. Dividing these constants by $S_i$, we find
\[
 C_{T,J}\frac{b_i}{g_i}a^{-2}G^{-\sigma}\le C_\gamma(1+i)a^{-2-\sigma}\le C_\gamma a^{-4},
\]
where we used \eqref{ch24:eq:coarse-caps}, $i\le j$, the fixed sequence of lattices, and $\sigma<1-\alpha<1/2$. A net in space and time of spacing $c_\gamma a^8$ therefore approximates every centered weighted value within $S_i/8$, and it has at most $C_{\gamma,L,T}a^{-32}$ points. To choose lattice sites when this spacing is smaller or larger than $\delta$, we use the two constructions of Step 2 of the proof of \cref{ch24:thm:ordered-rough-return}, with $H$ replaced by $a$ and the exponent $12$ by $8$. The lengths of coordinate paths and the count follow from the same partition into cubes. If $a^2>T$, the interval of small times covers all times, and the finitely many levels with $a>1$ are included in the constant.

By the bounds of Step 2, at each point of the net, the weighted evaluation is Lipschitz in $w_i$ with constant $C_JS_i$. We use the counts of entries on the lattice of mesh $a$ and of the net, and the deterministic errors of interpolation above. The finite-family clause of \cref{ch13:lem:coefficient-metric-chaining} then implies the tail and the moments of (2). This net uses $b_i/g_i$, so it holds at fixed coupling. All bounds on rows remain valid with a smaller bound $b_i$ that holds on the whole set $\Omega_i$.

\paragraph{Step 4: the drifts and the coarsest term.}
The telescoping identity is
\begin{equation}\label{ch24:eq:static-telescope}
 F_j=\mathsf Q_{j,0}(\theta_0,\theta_0)+\sum_{i=1}^{j-1}\bigl(Z_{j,i}^{\mathrm{st}}+e_{j,i}^{\mathrm{st}}\bigr).
\end{equation}
Before interpolation, each propagated coefficient belongs to the weighted class of \cref{ch14:thm:quadratic-ancestor-return}. By \eqref{ch24:eq:static-coefficient}, its coefficient norm, including $1/H$, is bounded by $CK_{ji}$; we use that theorem for its coefficient bound and its telescope. To obtain a constant uniform in the coupling, we instead apply \cref{ch24:lem:quadratic-mean} to each scalar output of $\mathsf Q_{j,i}$ on the lattice of mesh $a$, with $k_Q\le CK_{ji}$ and $\phi=\theta_{i-1}$. The propagated coefficients are equivariant under global color rotations, since the zero-fluctuation reconstruction and its linearizations are. The conditional law, the coefficient bounds, and the covariance are those of \cref{ch24:lem:conditional-kernel}, see \eqref{ch24:eq:complete-kernel-gates} and \eqref{ch24:eq:uniform-reconstructed-covariance}. We obtain
\begin{equation}\label{ch24:eq:uniform-static-mean}
 \norm{e_{j,i}^{\mathrm{st}}}_\infty\le C_JK_{ji}\bigl(a_{\mathrm{cap}}^2b_{i-1}^3+g_i^2b_{i-1}+g_i^3p_i^3\bigr).
\end{equation}
This bounds the whole drift with a constant uniform in the coupling, as in the computation of \cref{ch24:thm:ancestor-gram-rows}. Applying \eqref{ch24:eq:unweighted-quantum} and \eqref{ch24:eq:unweighted-classical} separately gives the splitting into linearization error and fluctuation correction, with all three contributions kept. The output is still on the lattice of mesh $a$ at this step. Using the contraction of the interpolation and of the heat semigroup, together with $\sup_{t\le T}(t+\delta^2)^{\sigma/2}\le C_{L,T,\sigma}$, we obtain the bounds in $\Vnorm{\sigma}{\delta}$ of (3). The coarsest term is bounded by substituting $\norm{\theta_0}_\infty\le\rho_0$ into \eqref{ch24:eq:static-coefficient} and applying the same contractions. These bounds do not contain the factor $1+j$ of \cref{ch24:thm:ancestor-gram-rows}.

\paragraph{Step 5: the first difference, including the smallest times.}
For every array $f$ on the lattice of mesh $\delta$ and $t\ge\delta^2$, we split the heat semigroup at $t/2$ and use \cref{ch13:lem:heat-and-chaining}:
\[
 \norm{D_\delta P_t^\delta f}_\infty\le C(t/2+\delta^2)^{-1/2}\norm{P_{t/2}^\delta f}_\infty\le C(t+\delta^2)^{-(\sigma+1)/2}\Vnorm{\sigma}{\delta}(f).
\]
For $0\le t\le\delta^2$, the value term at time zero gives $\norm f_\infty\le\delta^{-\sigma}\Vnorm{\sigma}{\delta}(f)$, and writing a difference as the difference of two contractions gives
\[
 \norm{D_\delta P_t^\delta f}_\infty\le2\delta^{-1}\norm f_\infty\le2\delta^{-\sigma-1}\Vnorm{\sigma}{\delta}(f).
\]
Multiplication by $(t+\delta^2)^{(\sigma+1)/2}$ makes this bound uniform also at $t=0$. Including the value term, we obtain $\Hnorm{\sigma}{\delta}\le C\Vnorm{\sigma}{\delta}$. Since $\alpha>\sigma$, the two components of $\Xnorm{\alpha}{\delta}(P_\cdot^\delta f)$ are those of $\Hnorm{\sigma}{\delta}(f)$ multiplied by $(t+\delta^2)^{(\alpha-\sigma)/2}$, which is at most $[T+(L/4)^2]^{(\alpha-\sigma)/2}$ on the lattices considered. This proves the second comparison of (4), with the stated dependence on $L$, $T$, $\alpha$, and $\sigma$. In particular, for a bounded array,
\begin{equation}\label{ch24:eq:bounded-smoother}
 \Hnorm{\sigma}{\delta}(f)\le C_{L,T,\sigma}\norm f_\infty.
\end{equation}

\paragraph{Step 6: the rate of the quadratic part.}
Applying the conditional and then the unconditional Minkowski inequality to \eqref{ch24:eq:static-telescope} for fixed $p\ge1$, we obtain, with
\[
 \upsilon_i=\frac{a_{\mathrm{cap}}^2b_{i-1}^3+g_i^2b_{i-1}+g_i^3p_i^3}{a_i},
\]
the bound
\begin{equation}\label{ch24:eq:static-rate-convolution}
 \begin{split}
 \norm{\Vnorm{\sigma}{\delta}(I_aF_j)}_{L^p(\nu_K)}
 &\le C_{\gamma,p,J}\Bigl\{\rho_0^2\qanc^{\,j-1}/a_0+\sum_{i=1}^{j-1}\qanc^{\,j-1-i}\upsilon_i\\
 &\qquad+\bigl\{\sqrt{\log(2+L/a)}+\sqrt p\bigr\}\sum_{i=1}^{j-1}\qanc^{\,j-1-i}g_ib_ia_i^{\sigma-1}\Bigr\}.
 \end{split}
\end{equation}
The factor in the last sum satisfies
\[
 g_ib_ia_i^{\sigma-1}\le C_J\bigl\{g_3\rho_0a_0^{-\kapterm}a_i^{\kapterm+\sigma-1/2}+g_3^2a_i^\sigma p_i\bigr\}\le C_\gamma(1+i)a_i^\sigma,
\]
since $\kapterm>1/2$, and $\upsilon_i$ is bounded by \eqref{ch24:eq:mean-majorant}, with rate $a_i^{1/2}$. Also $\log(2+L/a)\le C(1+j)$. For fixed $\tau<\min(\sigma,1/2,\lambda_q)$ we choose $\zeta$ strictly between $\tau$ and this minimum, and apply \cref{ch24:lem:geometric-convolution}(1) with $r=\sigma$ and with $r=1/2$. The polynomial factors in $i$ are bounded by powers of $1+j$, and the coarsest term is the term $i=0$. We obtain
\begin{equation}\label{ch24:eq:quadratic-smoother-rate}
 \sup_{K\ge j}\norm{\Hnorm{\sigma}{\delta}(I_aF_j)}_{L^p(\nu_K)}\le C_{\gamma,p,J,\tau}(1+j)^ca_{j-1}^\tau,
\end{equation}
where the comparison of Step 5 has replaced $\Vnorm{\sigma}{\delta}$ by $\Hnorm{\sigma}{\delta}$, so the first difference needs no further probability estimate.

\paragraph{Step 7: the cubic term and the conditional mean.}
The cubic bound follows from the Taylor remainder of the zero-fluctuation reconstruction in \cref{ch14:lem:signed-physical-columns}, normalized as in \eqref{ch23:eq:center-expansion}:
\[
 \norm{\overline{\mathsf R}_j/H}_\infty\le C_Jb_{j-1}^3/H\le C_\gamma(1+j)^3H^{1/2},
\]
where the last inequality is \eqref{ch24:eq:coarse-caps} on the coarser lattice. For the conditional mean correction, we take in \cref{ch14:lem:backward-caps-and-means} the coarse mesh $a_0=L/n$ and total number $K$ of renormalization group steps. Its numbers of preceding averaging steps are $J(K-j)$, its reconstruction maps are those used here, and its filtration is $\mathcal F_j$. Its lattice potentials and zero-fluctuation reconstructions are therefore
\[
 A_j=a_j^{-1}\theta_j,\qquad C_j=a_j^{-1}\mathscr R_j(\theta_{j-1},0),
\]
and its conditional mean correction $\E[A_j\mid\mathcal F_{j-1}]-C_j$ is $m_j^{\mathrm{ph}}$ of \cref{ch23:lem:four-piece-increment}. This identifies the conditional mean correction, including its conditional law.

We prove the uniform bound directly from the derivative formula for normalized expectations, so that no stochastic constant depending on the fixed coarse mesh enters this deterministic bound. Fix $\phi=\theta_{j-1}$, write $r_\phi=\norm\phi_\infty$, and set
\[
 \mathscr G_\phi(w)=\mathscr R_j(\phi,w)-\mathscr R_j(\phi,0).
\]
For $0\le u\le1$ let $\E_u$, $\Cov_u$ denote expectation and covariance under the conditional fluctuation kernel at $u\phi$. The segment of coarser fields and every point of the free coordinates remain in the same domain, as checked in \cref{ch24:lem:conditional-kernel}, and the product of balls does not change. The bound on the mixed derivative of the potential in \cref{ch10:thm:actual-means-and-scores} and the covariance inequality of \cref{ch10:thm:complete-white-law} apply. The majorant series of the joint Taylor coefficients used in \eqref{ch24:eq:white-jacobian} gives deterministic envelopes $a_{e,l}\ge0$ such that, on the whole product and the whole segment, $\abs{\partial_{w_l}\mathscr G_{u\phi,e}}\le a_{e,l}$ and $\sum_la_{e,l}\le C_Jt_j$. In particular $\sum_l\norm{\partial_{w_l}\mathscr G_{u\phi,e}}_{L^2}\le C_Jt_j$; this uses the absolute coefficient majorant, rather than an exchange of a supremum with a sum of $L^2$ norms. The bound on the mixed derivative of the potential is $\sup_l\norm{\partial_{w_l}\dot V_u}_{L^2}\le C_Jt_jr_\phi$, where $\dot V_u=\partial_uV_{u\phi}$. The covariance kernel decays exponentially and has a uniformly bounded sum at each index, in the units of the renormalization group step, because the number of fluctuation coordinates in each cell is bounded in terms of $J$. The covariance inequality then implies that
\begin{equation}\label{ch24:eq:mean-score-covariance}
 \abs{\Cov_u(\mathscr G_{u\phi,e},\dot V_u)}\le C_Jt_j^2r_\phi.
\end{equation}
To see that no volume factor appears, we sum the covariance kernel over its second index first, using the uniform bound on the mixed derivative there, and then sum the absolute row of derivatives at the fixed output $e$.

The expectation of $\partial_u\mathscr G_{u\phi,e}$ has the same bound. Indeed, its series of absolute joint Taylor coefficients has positive degree in the free coordinates, and one insertion of the coarser field costs $C_Jr_\phi$. We fix a radius $R_{\mathrm{free}}>0$ in the free coordinates from the nested domains, with the segment of coarser fields in its inner domain and a fixed positive margin above every cutoff domain. The differentiated coefficient sum at this radius is bounded by $C_Jr_\phi$, and $t_jp_j/R_{\mathrm{free}}\le\eta_*<1$, with a fixed margin. For the term of degree one we use the bound $\norm{\E_uw}_\infty\le C_Jt_jr_\phi$ of \cref{ch10:thm:actual-means-and-scores}; its expectation costs $C_Jt_j^2r_\phi^2$. For degree $k\ge2$ we put two factors in $L^2$ and bound the other $k-2$ by the cutoff $p_j$. The $L^2$ factors are bounded uniformly: the Poincar\'e inequality and the bound on the mean give $\E_u\abs{w_l}^2\le2+\abs{\E_uw_l}^2\le C_J$ for scalar coordinates. After division by the radius of its coefficients, the term of degree $k$ costs at most $C_Jt_j^2R_{\mathrm{free}}^{-2}\eta_*^{k-2}$ times its absolute coefficient mass at $R_{\mathrm{free}}$. Summing this mass, and using the fixed bound on $r_\phi$, we obtain
\begin{equation}\label{ch24:eq:mean-explicit-target-derivative}
 \abs{\E_u\partial_u\mathscr G_{u\phi,e}}\le C_Jt_j^2r_\phi.
\end{equation}
Repeated coordinates are handled by the same Cauchy--Schwarz inequality for two factors; no independence is used.

The derivative formula for normalized expectations of \cref{ch10:thm:actual-means-and-scores} implies that
\[
 \frac{d}{du}\E_u\mathscr G_{u\phi,e}=\E_u\partial_u\mathscr G_{u\phi,e}-\Cov_u(\mathscr G_{u\phi,e},\dot V_u).
\]
Its hypotheses hold because these maps and their derivatives are continuous on a neighborhood of the fixed compact product, so all difference quotients in finite dimensions are dominated there. At $u=0$, the conditional law at the zero coarser field and the reconstruction map are equivariant under global color rotations, so $\E_0\mathscr G_{0,e}=0$. Integrating \eqref{ch24:eq:mean-score-covariance} and \eqref{ch24:eq:mean-explicit-target-derivative}, we obtain the bound on the nonlinear mean of the reconstruction,
\begin{equation}\label{ch24:eq:uniform-reconstructed-mean}
 \norm{\E_\phi\mathscr R_j(\phi,w)-\mathscr R_j(\phi,0)}_\infty\le C_Jt_j^2\norm\phi_\infty.
\end{equation}
This is the bound of \cref{ch10:thm:actual-means-and-scores} on the mean of the reconstruction, proved here for the reconstruction maps of this section.

Dividing by the mesh $a_j$ of the reconstructed field keeps the factor of the intermediate scales:
\begin{equation}\label{ch24:eq:physical-mean}
 \norm{m_j^{\mathrm{ph}}}_\infty\le C_J\frac{t_j^2}{a_j}\norm{\theta_{j-1}}_\infty=C_JM^{J-1}g_3^2\norm{\theta_{j-1}}_\infty\le C_Jg_3^2b_{j-1},
\end{equation}
where the last $C_J$ absorbs only the fixed factor $M^{J-1}$. All constants in this pointwise bound on the mean are uniform in the lattice side, in the number of preceding averaging steps, and in the coupling below $g_*$. By this bound and \eqref{ch24:eq:coarse-caps}, we have $\norm{m_j^{\mathrm{ph}}}_\infty\le C_\gamma(1+j)H^{1/2}$.

\paragraph{Step 8: combination and summation.}
Contraction of the interpolation and \eqref{ch24:eq:bounded-smoother} bound the contributions of the cubic and mean terms to $\Hnorm{\sigma}{\delta}(I_aU_j^0)$ by $C_\gamma(1+j)^3H^{1/2}$, pathwise and hence in every $L^p$. Combining this with \eqref{ch24:eq:quadratic-smoother-rate}, and using $\tau<1/2$, we obtain the bound in $L^p$ of $\Hnorm{\sigma}{\delta}(I_aU_j^0)$ in (5). The comparison $\Xnorm{\alpha}{\delta}(P_\cdot^\delta f)\le C\Hnorm{\sigma}{\delta}(f)$ of (4) then implies the bound for $u_j$ under the same law. For the sum we use the bound with $p=1$ and
\[
 \sum_{j\ge k}(1+j)^ca_{j-1}^\tau\le B^\tau a_k^\tau(1+k)^c\sum_{l\ge0}(1+l)^cB^{-\tau l}\le C_{B,\tau,c}(1+k)^ca_k^\tau.
\]
The finite sum under $\nu_K$ is bounded by this deterministic infinite series, uniformly in $K$. Finally, by the deterministic bounds on the small-field event, we have
\[
 \norm{U_j^0}_\infty\le C_J\bigl\{b_{j-1}^2/H+b_{j-1}^3/H+g_3^2b_{j-1}\bigr\}\le C_\gamma(1+j)^3,
\]
and \eqref{ch24:eq:bounded-smoother} gives the pathwise bound of (5). Only the maximal inequalities and the summations use constants depending on the fixed $\gamma$ and $n$.
\end{proof}

\begin{remark}\label{ch24:rem:product-application}
These are the norms needed for the bilinear estimate of \cref{ch21:lem:ordered-duhamel-products}. If $x=P_\cdot^\delta f$, then $x$ and $u_j=P_\cdot^\delta I_aU_j^0$ are heat evolutions on the same lattice, $\alpha\in(1/2,2/3)$, and $\sigma\in(0,1-\alpha)$, so that lemma applies in both orders with the norm $\Hnorm{\sigma}{\delta}$ bounded in \cref{ch24:thm:full-smoother-return}. Its mesh is $\delta=L/(nB^K)$, with integer side $nB^K\ge4$. If $\delta\le1$ its clause for the heat semigroup applies, and if $\delta>1$ its clause for finitely many coarse sides applies, with a constant depending on the fixed $L$ and $T$.
\end{remark}

\chapter{Linear and quadratic flow data and convergence of Wilson loops}\label{ch25:chapter}

In this section we prove that the joint law of finitely many flowed Wilson loops under the Wilson measure $\mu_{N_K,\gamma}$ converges along the lattice sides $N_K=n_*B^K$, $B=M^J$, at fixed coupling $\gamma$, first for approximations with swept comparison area $O(a_K)$ (\cref{ch25:thm:original-loop-stitching}). The extension to the full admissible approximation class of \cref{s2:def:approx}, with swept area tending to zero, is proved in \cref{ch26:thm:matched-paths}. This is part~(1) of \cref{s2:thm:main} along the subsequences of \cref{s2:rem:ladders}. The passage to all lattice sides $nM^k$ and the construction of the continuum measure on the trajectory space are carried out in \cref{ch26:chapter}.

The proof has three steps.
\begin{enumerate}
\item \emph{Truncation.} Fix a coarse side $n$ and condition $\mu_{nB^K,\gamma}$ on the small-field event. Under the conditioned Wilson measure the fine field is obtained from the coarse field by a coarse-to-fine reconstruction, one RG step at a time. We compare the linear and quadratic flow data $(x,y)$ of the fine field with those of the finite-scale reconstruction from the first $q$ RG steps, interpolated to the fine lattice. The difference tends to zero in probability as $q\to\infty$, uniformly in $K$, and the norms of the flow data are tight (\cref{ch25:thm:finite-mesh-prefix-control}).
\item \emph{Comparison with smooth flows.} For fixed $q$ the finite-scale reconstruction is a random field on a fixed lattice, with compact support, and its law converges as $K\to\infty$ (\cref{ch12:thm:representative-prefixes}). Its smooth cardinal interpolant is a smooth initial datum, and the lattice Wilson flow started from it converges to the Yang--Mills heat flow (\cref{ch25:lem:fixed-smooth-prefix}). On bounded sets of flow data, flowed Wilson loops are Lipschitz functions of the flow data, with constants that do not depend on $q$ (\cref{ch22:cor:bounded-input-trace-stability}). We choose first a bound $R$ on the norm of the flow data, then a tolerance $\eta$, then $q$, and finally let $K\to\infty$. This gives convergence of the laws of flowed Wilson loops under the conditioned measure (\cref{ch25:thm:selected-loop-limit}).
\item \emph{Removal of the conditioning.} At a fixed lattice side, for a bounded function $F$ and an event $S$ with $\mu(S)>0$, $\left\lvert\E_{\mu(\cdot\mid S)}F-\E_\mu F\right\rvert\le2\norm F_\infty\mu(S^c)$ (\cref{ch02:lem:bounded-transfer}). By \cref{ch20:thm:literal-payment}, the small-field failure probability is bounded uniformly in $K$ by a quantity that tends to zero as the coarse side grows. We let first $K\to\infty$ at a fixed coarse side $n_r=n_*B^r$, and then $r\to\infty$.
\end{enumerate}

The main estimate behind the first step is \cref{ch25:lem:ordered-product-inventory}. Each increment $d_j$ of the linear heat evolution is split into four terms (\cref{ch23:lem:four-piece-increment}): the centered linear fluctuation term $s_j$, the centered nonlinear heat term $z_j$, the interpolation defect $r_j$, and the predictable term $u_j$. The increment of the quadratic Picard term consists of a cross term with the previous linear heat evolution and of the sixteen ordered products of these four terms. We bound the expected norm of each ordered product separately, keeping the conditional means of these products, which do not vanish. Since the bilinear Duhamel term is not symmetric, the two orders of each product are treated separately. The stochastic inputs are the estimates of \cref{ch23:chapter,ch24:chapter} for the conditional fluctuation kernel. The deterministic inputs are the ordered product inequality \cref{ch21:lem:ordered-duhamel-products} and the consistency and stability results of \cref{ch21:chapter,ch22:chapter}.

The strategy of separating a rough linear evolution from a smoother nonlinear part goes back to Bourgain \cite{Bourgain1996} and to Da Prato and Debussche \cite{DaPratoDebussche2003}. Cao and Chatterjee used probabilistic smoothing in this form for the Yang--Mills heat flow with random initial data \cite[Section~1.1]{CCHeat2022v4}. Here the quadratic Picard term is the ordered bilinear Duhamel term of the damped Wilson flow of \cref{ch21:chapter}, and the stochastic estimates concern the conditioned Wilson measure; no Gaussian hypothesis on the initial data is used. The lattice flow is the Wilson flow of L\"uscher \cite{Luscher2010WilsonFlow}, in the physical time normalization of \cref{s2:model}.

\Cref{ch26:chapter} uses \cref{ch25:thm:selected-loop-limit,ch25:thm:original-loop-stitching,ch25:thm:finite-mesh-prefix-control} and the approximation \cref{ch25:lem:probability-approximation} to construct the continuum measure, and \cref{ch25:lem:finite-ceiling-selected-chain} to work with the parameters chosen below an arbitrary finite bound on the coupling. \Cref{ch26:chapter,ch29:chapter} use \cref{ch25:lem:fixed-smooth-prefix} and the estimates of \cref{ch25:lem:finite-ceiling-finite-mesh-estimates}, which are uniform for couplings in a compact subinterval of $(0,\infty)$. \Cref{ch30:chapter} uses the bounds on the ordered products in \cref{ch25:lem:ordered-product-inventory}.

The stochastic truncation estimates are stated at a fixed coarse side and, except in \cref{ch25:lem:finite-ceiling-finite-mesh-estimates}, at a fixed coupling. The convergence results for observables concern finitely many Wilson loops. We do not construct a limit of the flow data themselves as random fields, nor a solution map of the flow for rough initial data, and we do not claim a rate of convergence.

\Cref{ch25:sec:setting} fixes the notation and states the two main theorems. \Cref{ch25:sec:deterministic} collects deterministic estimates, including the comparison with smooth flows. \Cref{ch25:sec:ordered} contains the four-term decomposition and the bounds on the ordered products, and \cref{ch25:sec:truncation} the truncation estimates. The two main theorems are proved in \cref{ch25:sec:conditioned,ch25:sec:unconditioning}. \Cref{ch25:sec:coupling} treats compact intervals of couplings and couplings below a finite bound.

\section{Setting and main results}\label{ch25:sec:setting}

\paragraph{Standing assumptions.}
Fix $L>0$, an odd integer $M\ge3$, and $0<\gamma_0\le1$, and let $J$, $B=M^J$, the tuple $\Theta$ of remaining parameters, $g_*$, and $n_{\min}$ be as in \cref{ch20:thm:common-parameters}; these are the parameters used in \cref{ch20:thm:literal-payment}. Fix $0<\gamma\le\gamma_0$, set $g_3^2=\gamma/L$, and fix a coarse side $n\in4\N$ with $n\ge n_{\min}$. For an integer $K\ge0$ we set
\[
 H=L/n,\qquad N=nB^K,\qquad a_j=HB^{-j}\quad(0\le j\le K),\qquad a=a_K,\qquad g_j=g_3\sqrt{a_j}.
\]
Thus $a_j$ is the mesh of the lattice of side $nB^j$, and $g_j^2=\gamma/(nB^j)$ is its lattice coupling. We work under the conditioned Wilson measure $\nu_{N,n,\gamma}=\mu_{N,\gamma}(\,\cdot\mid S_{N,n,\gamma})$ of \cref{ch01:def:selected-law}. All fields are defined on the whole torus. Tail indices $k,l,m$ are positive integers, and a sum whose upper limit is smaller than its lower limit is zero.

\paragraph{The coarse-to-fine reconstruction.}
Let $\RepMap$ be the family of reconstruction maps of \cref{ch12:thm:replacement-family}, and consider its coarse-to-fine disintegration of $\nu_{N,n,\gamma}$ (\cref{ch12:lem:backward-law}) at the classical depths $J(K-j)$:
\[
 \widehat\theta_j=\widehat\Phi_j(\widehat\theta_{j-1},g_{j,\cdot}w_j),\qquad
 A_j=\widehat\theta_j/a_j,\qquad
 \mathcal F_j=\sigma(\widehat\theta_0,w_1,\ldots,w_j),\qquad 1\le j\le K.
\]
Here $\widehat\theta_0$ is the link logarithm of the coarse field on $\Lat n$, in the Borel gauge of \cref{ch12:lem:backward-law}, so that $\norm{\widehat\theta_0}_\infty<r$, where $r$ is the radius of the small-link domain $\SmallChart r$. Further, $w_j$ is the vector of normalized fluctuation variables of the $j$th RG step counted from the coarse side, $g_{j,\cdot}$ are the couplings of the $J$ intermediate scales of this step, $\widehat\Phi_j$ is the logarithmic reconstruction map of the family $\RepMap$ for this step, $\widehat\theta_j$ is the link logarithm of the reconstructed field on the lattice of side $nB^j$, and $A_j$ is the corresponding lattice potential on the mesh $a_j$. In the notation of \cref{ch23:sec:setup}, $\widehat\Phi_j(\theta,g_{j,\cdot}w)=\mathscr R_j(\theta,w)$, at the depth $\mathfrak d_j=J(K-j)$. Conditionally on $\mathcal F_{j-1}$, the law of $w_j$ is the conditional fluctuation kernel \eqref{ch01:eq:complete-white-kernel} of the $j$th RG step at the coarser field $\widehat\theta_{j-1}$, including all action, Jacobian, determinant, and effective-interaction factors and the indicator of the fluctuation cutoff domain. This kernel is not Gaussian. All conditional expectations below refer to it, and we write $\bar w_j=\E(w_j\mid\mathcal F_{j-1})$; this is the conditional mean $m_{\widehat\theta_{j-1}}$ of \cref{ch23:sec:setup}.

Let $t_j=M^{(J-1)/2}g_j$ be the largest coupling of the intermediate scales of the $j$th RG step, and $p_j=A_{\mathrm w}\log(1/t_j)\ge1$ the corresponding fluctuation cutoff. Let $a_{\mathrm{cap}}$ be the contraction factor of the reconstruction amplitude bound of \cref{ch12:lem:backward-law}, which satisfies $a_{\mathrm{cap}}\sqrt B<1$, and set
\[
 \qanc=Ba_{\mathrm{cap}}^2<1,\qquad \lambda_{\mathrm{anc}}=-\log(\qanc)/\log B>0.
\]

\paragraph{Interpolation, heat semigroup, and norms.}
For meshes $a\le h$ with $h/a$ an integer, $I_{h\to a}$ is the cardinal interpolation from the lattice of mesh $h$ to the lattice of mesh $a$, recalled in \cref{ch25:sec:deterministic}; $I_{a\to a}$ is the identity. The lattice heat semigroup $\Heat ta=e^{t\Delta_a}$ acts componentwise and includes the constant mode. For an array $f$ on the lattice of mesh $a$ we write $P^a_\cdot f$ for the heat path $t\mapsto\Heat taf$. Let $\mathcal N_a$ be the ordered quadratic coefficient of the damped Wilson flow (\cref{ch21:lem:wilson-local-algebra}), and recall the bilinear Duhamel term and its polarization,
\[
 \Duhamel a(u,v)(t)=\int_0^t\Heat{t-s}a\,\mathcal N_a(u(s),v(s))\,ds,\qquad
 \Polarized a(u,v)=\Duhamel a(u,v)+\Duhamel a(v,u).
\]
The term $\Duhamel a$ is not symmetric. We fix a horizon $T<\infty$ and exponents
\[
 1/2<\alpha=\alpflow<2/3,\quad \beta=\betflow=\alpha-1/2,\quad 0<\sigma<1-\alpha,\quad 0<\tau<\min\{\sigma,1/2,\lambda_{\mathrm{anc}}\}.
\]
We use the norms of \cref{ch01:def:enhancement} on $[0,T]$: with $v_a(t)=t+a^2$,
\[
\begin{split}
 \Xnorm\alpha a(x)&=\sup_{0\le t\le T}\bigl\{v_a(t)^{\alpha/2}\norm{x(t)}_\infty+v_a(t)^{(\alpha+1)/2}\norm{D_ax(t)}_\infty\bigr\},\\
 \Ynorm\alpha a(y)&=\sup_{0\le t\le T}\bigl\{v_a(t)^{\beta}\norm{y(t)}_\infty+v_a(t)^{\alpha}\norm{D_ay(t)}_\infty\bigr\},\\
 \Hnorm\sigma a(f)&=\sup_{0\le t\le T}\bigl\{v_a(t)^{\sigma/2}\norm{\Heat taf}_\infty+v_a(t)^{(\sigma+1)/2}\norm{D_a\Heat taf}_\infty\bigr\},
\end{split}
\]
where $D_a$ runs over all physical forward and backward first differences, applied also to the translated components that occur in $\mathcal N_a$; $\Vnorm\sigma a(f)$ is the first term of $\Hnorm\sigma a(f)$. The linear and quadratic flow data of the reconstructed field at level $j$, on the fine mesh $a$, are
\[
 x_j=P^a_\cdot I_{a_j\to a}A_j,\qquad y_j=\Duhamel a(x_j,x_j),\qquad\text{and we set}\qquad d_j=x_j-x_{j-1}.
\]
Thus $x_K$ is the linear heat evolution of the fine field $A_K$, and $y_K$ is its quadratic Picard term. For $j<K$, the pair $(x_j,y_j)$ is the flow data of the finite-scale reconstruction $A_j$, interpolated to the fine mesh. The norm of a pair is $\norm{(x,y)}_{\mathrm{fl},a}=\Xnorm\alpha a(x)+\Ynorm\alpha a(y)$, as in \cref{ch21:def:two-grade-datum}.

By \cref{ch12:thm:representative-prefixes}, for each fixed $q$ the law of the array $A_q$ under $\nu_{nB^K,n,\gamma}$ converges weakly as $K\to\infty$, and these arrays take values in a fixed compact set. We denote the limit law by $\pi_q$.

\paragraph{Dependence of constants.}
Unless stated otherwise, the constants in the stochastic estimates of this section depend only on $L$, $n$, $\gamma$, $M$, $J$, $\Theta$, $T$, the exponents, and the moment orders. They do not depend on $K$, on the level $j$, on the classical depth $J(K-j)$, or on the ratio $a/a_j$. The letter $b<\infty$ denotes an exponent with the same dependence, which may increase finitely many times; in a displayed estimate we may replace finitely many such exponents by their maximum. This is the dependence described in item~(7) of \cref{ch01:conv:constants}. None of the stochastic estimates of this section is claimed to be uniform as $\gamma\to0$ or as $n\to\infty$.

\paragraph{Wilson loops.}
Let $\ell_1,\ldots,\ell_m$ be piecewise $C^1$ loops in $\Torus$, let $\chi_1,\ldots,\chi_m$ be characters of finite-dimensional representations of $\SU$, and let $t_1,\ldots,t_m>0$. For each $i$ let $(\ell_{i,K})_{K\ge0}$ be an admissible approximation of $\ell_i$ along the lattices $\Lat{nB^K}$ (\cref{s2:def:approx}) whose based homotopies to $\ell_i$ can be chosen with swept area, counted with multiplicity, of order $O(a_K)$. This stronger area bound is the hypothesis of the convergence theorems in this section; \cref{ch26:thm:matched-paths} later extends their conclusions to the full admissible class. Under $\nu_{nB^K,n,\gamma}$ we consider the vector $W_K=(W_{K,1},\ldots,W_{K,m})$ with
\[
 W_{K,i}=\chi_i\bigl(\Hol_{\ell_{i,K}}\Flowlat N_{t_i}U\bigr),\qquad N=nB^K.
\]
Each $W_{K,i}$ takes values in $\{w\in\C:\abs w\le\chi_i(\Id)\}$, where $\chi_i(\Id)$ is the dimension of the representation.

\paragraph{Main results.}
The first theorem gives convergence under the conditioned measure at a fixed coarse side; it is proved in \cref{ch25:sec:conditioned}.

\begin{theorem}\label{ch25:thm:selected-loop-limit}
Assume the standing assumptions, and let $W_K$ be as above. Then the law of $W_K$ under $\nu_K=\nu_{nB^K,n,\gamma}$ converges weakly as $K\to\infty$. The limit laws are consistent under finite unions of lists of loops and under coordinate projections. For each $q$ and each array $\vartheta$ on the lattice of side $nB^q$, let $G_q(\vartheta)=(\chi_i(\Hol_{\ell_i}\Flowcov_{t_i}[f]))_{i=1}^m$, where $f$ is the smooth cardinal interpolant of $\vartheta$, viewed as a smooth connection, and $\Flowcov_t[f]$ is the gauge orbit at time $t$ of the Yang--Mills heat flow started from $f$. Then the limit law of $W_K$ is the weak limit, as $q\to\infty$, of the laws $(G_q)_\#\pi_q$. The moment generating functions $\E_{\nu_K}\exp(\sum_iz_iW_{K,i})$ converge uniformly on every bounded subset of $\C^m$, and their cumulants of every finite order converge, the logarithms being taken on a fixed neighborhood of the origin on which none of these functions vanishes.
\end{theorem}

The second theorem removes the conditioning; it is proved in \cref{ch25:sec:unconditioning}. Here the coarse side varies along the sequence $n_r=n_*B^r$, while the fine lattice $\Lat{N_K}$, the configuration, and the observable stay the same.

\begin{theorem}\label{ch25:thm:original-loop-stitching}
Assume the standing assumptions, except that the coarse side is not fixed. Fix $n_*\in4\N$, put $n_r=n_*B^r$, $N_K=n_*B^K$, and $\nu_{K\mid r}=\nu_{N_K,n_r,\gamma}$ for $K\ge r$, and let $W_K$ be the vector of flowed Wilson loops on $\Lat{N_K}$ defined above, with $D=\max_i\chi_i(\Id)$. Let $C'$, $\bar c$, $C_{\mathrm w}$, and $a_{\mathrm w}$ be the constants of \cref{ch20:thm:literal-payment}, and set
\[
 F_\gamma(u)=C'u^3e^{-\bar cu/\gamma}+C_{\mathrm w}u^3e^{-a_{\mathrm w}\log^2\sqrt{Mu/\gamma}}.
\]
Then there exists $r_0$ such that, for all $r\ge r_0$ and all $K\ge r$,
\[
 e_{K\mid r}=\mu_{N_K,\gamma}(S_{N_K,n_r,\gamma}^c)\le F_\gamma(n_r),
\]
and $F_\gamma(n_r)\to0$ as $r\to\infty$. For $r\ge r_0$ let $Z_r^{\mathrm{sel}}(z)$ be the limit as $K\to\infty$ of $\E_{\nu_{K\mid r}}\exp(\sum_iz_iW_{K,i})$, which exists by \cref{ch25:thm:selected-loop-limit}. For every $R<\infty$ and all $r,r'\ge r_0$,
\[
 \sup_{\sum_i\abs{z_i}\le R}\abs{Z_r^{\mathrm{sel}}(z)-Z_{r'}^{\mathrm{sel}}(z)}\le2e^{DR}\bigl[F_\gamma(n_r)+F_\gamma(n_{r'})\bigr].
\]
There exists a probability measure $\rho$ on $\prod_i\{w\in\C:\abs w\le\chi_i(\Id)\}$ such that, as $K\to\infty$,
\[
 \Law_{\mu_{N_K,\gamma}}(W_{K,1},\ldots,W_{K,m})\Longrightarrow\rho,\qquad
 \E_{\mu_{N_K,\gamma}}e^{\sum_iz_iW_{K,i}}\longrightarrow\int e^{\sum_iz_iw_i}\,d\rho(w),
\]
and the second convergence is uniform on $\{\sum_i\abs{z_i}\le R\}$ for every $R<\infty$. These limits are consistent under taking subfamilies of the loops. The events $S_{N_K,n_r,\gamma}$ for different $r$ need not be nested.
\end{theorem}

\section{Deterministic estimates}\label{ch25:sec:deterministic}

This section collects the deterministic facts used below: elementary properties of the cardinal interpolation and of the lattice heat semigroup, a geometric summation, and the comparison of lattice and continuum flows for a fixed family of smooth initial data.

\paragraph{Cardinal interpolation.}
We recall the cardinal interpolation of \cref{ch13:lem:cardinal-columns}, explicitly enough to justify the elementary facts needed here. Let $b_*$ be the even nonnegative smooth function of that lemma, denoted $b$ there, which is supported in $[-1,1]$, positive on $(-1,1)$, and flat at $\pm1$, and set
\[
 \varphi(u)=\frac{b_*(u)}{\sum_{q\in\Z}b_*(u-q)},\qquad
 \varphi_3(u)=\prod_{i=1}^3\varphi(u_i).
\]
The denominator is positive, smooth, and one-periodic. Hence $\varphi(q)=\one_{q=0}$ for $q\in\Z$ and $\sum_q\varphi(u-q)=1$. In the notation of that lemma, $\varphi=\zeta$ and $\varphi_3=\zeta_3$. For an array $f$ on the lattice of mesh $h$, its periodized smooth interpolant is
\[
 f_h(x)=\sum_{v\in\Lat{L/h}}\varphi_3((x-v)/h)f(v),
\]
where the periodic images of $v$ are understood. The formula is applied separately to every directed-link and color component, at the location of that component. For $a\le h$ with $h/a$ an integer, $I_{h\to a}f$ is the restriction of $f_h$ to the lattice of mesh $a$. For an array $f$ on the lattice of mesh $a$, we write $J_af=f_a$ for its interpolant, which is the continuous interpolant $I_af$ of that lemma. At every point only a bounded number of the translates $\varphi_3((x-v)/h)$ are nonzero.

\begin{lemma}\label{ch25:lem:elementary-estimates}
Let $a\le h$ be meshes with $h/a$ an integer, let $f$ be an array on the lattice of the indicated mesh, and let $F$ be a smooth periodic field. Take $t\ge0$ and an integer $q\ge0$. Let $D_a^q$ be any product of $q$ physical forward or backward differences, possibly applied to translated components. Then
\begin{equation}\label{ch25:eq:cardinal-elementary}
 \norm{J_af}_\infty\le\norm f_\infty,\qquad
 \norm{D_a^qI_{h\to a}f}_\infty\le C_qh^{-q}\norm f_\infty,
\end{equation}
\begin{equation}\label{ch25:eq:cardinal-sampling}
 \norm{J_a(F|_a)-F}_\infty\le Ca\norm{\partial F}_\infty,
\end{equation}
\begin{equation}\label{ch25:eq:coarse-heat-short}
 \norm{\Heat ta I_{h\to a}f}_\infty\le\norm f_\infty,\qquad
 \norm{D_a\Heat ta I_{h\to a}f}_\infty\le Ch^{-1}\norm f_\infty,
\end{equation}
where $C_q$ and $C$ depend only on $q$ and $b_*$. Further, if $a_j=HB^{-j}$, $\delta>\delta'>0$, and $c\ge0$, then for every integer $k\ge0$,
\begin{equation}\label{ch25:eq:geometric-sums}
 \sum_{j\ge k}(1+j)^ca_j^\delta\le C_{B,c,\delta}(1+k)^ca_k^\delta\le C_{H,B,c,\delta,\delta'}a_k^{\delta'}.
\end{equation}
\end{lemma}

\begin{proof}
The first bound in \eqref{ch25:eq:cardinal-elementary} follows from nonnegativity of $\varphi_3$ and the partition of unity. For the second, a product of $q$ physical differences of $I_{h\to a}f$ is an average of the corresponding $q$th derivative of $f_h$ over $q$ segments. Each derivative of order $q$ of $\varphi_3((x-v)/h)$ is bounded by $C_qh^{-q}$, and only a bounded number of terms contribute at each point. This proves the bound, also for backward differences and translated components, with the same constant. For \eqref{ch25:eq:cardinal-sampling}, every lattice site $v$ that contributes to $J_a(F|_a)(x)$ lies within distance $Ca$ of $x$. Subtracting $F(x)$ inside the partition sum and integrating the derivative of $F$ along the segment from $x$ to $v$ gives the bound.

For \eqref{ch25:eq:coarse-heat-short}, we write $\Delta_a=a^{-2}\sum_i(T_i+T_i^{-1}-2\Id)$, where $T_i$ is the translation by $ae_i$. Then $e^{t\Delta_a}=e^{-6t/a^2}\exp(ta^{-2}\sum_i(T_i+T_i^{-1}))$ is a series in translations with nonnegative coefficients of total mass one, so $\Heat ta$ is a contraction in the supremum norm. Differences commute with $\Heat ta$. The two bounds then follow from \eqref{ch25:eq:cardinal-elementary}.

For the first inequality in \eqref{ch25:eq:geometric-sums}, set $j=k+i$ and use $1+k+i\le(1+k)(1+i)$ and $a_{k+i}=a_kB^{-i}$; the remaining series $\sum_{i\ge0}(1+i)^cB^{-i\delta}$ converges by the ratio test. The second inequality holds because $a_k^\delta=H^{\delta-\delta'}B^{-k(\delta-\delta')}a_k^{\delta'}$ and $\sup_k(1+k)^cB^{-k(\delta-\delta')}<\infty$.
\end{proof}

We use \eqref{ch25:eq:coarse-heat-short} only for a fixed finite-scale reconstruction or at times $t<h^2$; it does not transfer between meshes uniformly. Under the standing assumptions, $t_j=t_1B^{-(j-1)/2}$, so the cutoff $p_j=A_{\mathrm w}\log(1/t_j)$ is an affine function of $j$ with slope $A_{\mathrm w}(\log B)/2$. In particular
\begin{equation}\label{ch25:eq:cutoff-linear}
 p_j\le C_{L,n,\gamma,M,J,A_{\mathrm w}}(1+j).
\end{equation}

\paragraph{Smooth initial data.}
The next lemma compares the lattice objects with their continuum counterparts for a fixed compact family of smooth initial data. It is used for the finite-scale reconstructions, whose interpolants form such a family. The continuum counterpart of $\Duhamel a$ is the Duhamel term $\int_0^tP_{t-s}\mathcal N(u(s),v(s))\,ds$, where $P_t=e^{t\Delta}$ and $\mathcal N$ is obtained from the finite sum of shifted brackets defining $\mathcal N_a$ by replacing translations by the identity and physical differences by derivatives.

\begin{lemma}\label{ch25:lem:fixed-smooth-prefix}
Let $h=L/m$ for an integer $m\ge4$, let $M_h<\infty$ and $0<T<\infty$, and let $\mathscr F$ be the family of cardinal interpolants $f=\vartheta_h$ of arrays $\vartheta$ on the lattice of mesh $h$ with $\norm\vartheta_\infty\le M_h$. For meshes $a\le h$ with $h/a$ an integer, put
\[
 x_a=P^a_\cdot(f|_a),\qquad y_a=\Duhamel a(x_a,x_a),\qquad f\in\mathscr F,
\]
where $f|_a=I_{h\to a}\vartheta$ is the restriction of $f$ to the lattice of mesh $a$. Then, as $a\to0$, the four components of $(x_a,y_a)$, embedded as in \cref{ch21:def:two-grade-datum}, converge uniformly over $\mathscr F$ to the continuum heat path $P_\cdot f$, the continuum Duhamel term $\int_0^tP_{t-s}\mathcal N(P_sf,P_sf)\,ds$, and their spatial derivatives in the difference components. The norms $\norm{(x_a,y_a)}_{\mathrm{fl},a}$ are bounded by a constant depending only on $h$, $M_h$, $L$, $T$, $\alpha$, and $b_*$, and not on $a$.

Further, let $U_a$ be the configuration on the lattice of mesh $a$ with link variables $\exp(a f|_a)$. Fix finitely many characters $\chi_i$ of finite-dimensional representations of $\SU$, loops $\ell_i$, and closed lattice paths $\ell_{i,a}$, independent of time, whose physical lengths are bounded uniformly in $a$ and which admit based homotopies to the $\ell_i$, including connecting paths between base points, with swept areas counted with multiplicity tending to zero as $a\to0$. Then for every compact interval $[\tau,T']\subset(0,\infty)$,
\[
 \chi_i\bigl(\Hol_{\ell_{i,a}}\Flowlat{L/a}_tU_a\bigr)\longrightarrow\chi_i\bigl(\Hol_{\ell_i}\Flowcov_t[f]\bigr)\qquad(a\to0),
\]
uniformly in $t\in[\tau,T']$ and $f\in\mathscr F$, where $\Flowcov_t[f]$ is the Yang--Mills heat flow started from $f$. The map from $\vartheta$ to the path $t\mapsto\chi_i(\Hol_{\ell_i}\Flowcov_t[\vartheta_h])$ is continuous. The constants in these convergences may depend on $h$, $M_h$, and the smooth bounds on $\mathscr F$; no uniformity as $h\to0$ is asserted.
\end{lemma}

\begin{proof}
Since the cardinal basis is fixed, $\norm f_{C^k}\le C_{k,h}M_h$ for every $k$ and every $f\in\mathscr F$. Let $S_a$ denote sampling on the lattice of mesh $a$. By Taylor's formula, we have
\[
 \norm{\Delta_aS_aP_tf-S_a\Delta P_tf}_\infty\le Ca^2\norm f_{C^4},\qquad
 \norm{D_a^kS_aP_tf-S_a\partial^kP_tf}_\infty\le C_ka\norm f_{C^{k+1}},
\]
where we used that $P_t$ commutes with derivatives and contracts every $C^k$ norm. By variation of constants, we have
\[
 \Heat taS_af-S_aP_tf=\int_0^t\Heat{t-s}a(\Delta_aS_a-S_a\Delta)P_sf\,ds,
\]
so $\norm{\Heat taS_af-S_aP_tf}_\infty\le Cta^2\norm f_{C^4}$ by heat contraction. Commuting finitely many differences with $\Heat ta$ and using the second Taylor estimate, we obtain the same convergence, with error $O_{h,M_h}(a)$, for every fixed number of differences, uniformly over $\mathscr F$ and $t\in[0,T]$.

The ordered coefficient $\mathcal N_a$ of \cref{ch21:lem:wilson-local-algebra} is a fixed finite sum of shifted brackets with one physical difference. Its first difference is a sum of terms with $(1,1)$ or $(0,2)$ differences on the two factors. By the heat convergence just proved, the value and the first difference of $\mathcal N_a(x_a,x_a)$ agree with those of the continuum source $S_a\mathcal N(P_\cdot f,P_\cdot f)$ up to an error $O_{h,M_h}(a)$, uniformly. The same holds in each order of the two arguments. The error $y_a-S_ay$, where $y$ is the continuum Duhamel term, solves the lattice heat equation with zero initial value and with source equal to this source error plus the heat residual $(\Delta_aS_a-S_a\Delta)y$ of the smooth continuum output. By heat contraction, also for the equation after commuting one difference, the value and the first differences of $y_a$ converge, uniformly down to time zero. The bounds \eqref{ch25:eq:cardinal-elementary} and \eqref{ch25:eq:cardinal-sampling} then imply the convergence of the four embedded components. The same bounds on sources and derivatives, multiplied by the weights in the norms, bound $\norm{(x_a,y_a)}_{\mathrm{fl},a}$ uniformly in $a$.

For the Wilson flow we use the consistency of the flow, with all its nonlinear terms, for smooth initial data, namely \cref{ch22:lem:fixed-prefix-coefficients,ch22:thm:sampled-smooth-stability}; no quadratic truncation of the equation is used. The family $\mathscr F$ is compact in every fixed smooth norm. \Cref{ch21:thm:continuum-atlas} gives a finite reference family of local smooth continuum solutions that covers the flows started from $\mathscr F$ on a fixed time horizon. On each of these solutions, \cref{ch22:lem:physical-volterra} compares the lattice flow and the sampled smooth flow in values and first physical differences, in the same gauge frame. The consistency of smooth samples gives a residual of order $a$ for the potential, or $a^2$ for the link variables, including each of the finitely many sampled gauge transformations between the local solutions. We choose this finite family and the corresponding thresholds at the fixed $h$, before letting $a\to0$. Thus the lattice flow is uniformly close, on all local solutions, to the sampled smooth flow. Since transports are unitary, the error of the transport along a closed lattice path telescopes into a sum of edge errors; a path of physical length at most $\mathfrak l$ has at most $\mathfrak l/a$ edges, so the error in its character is $O(\mathfrak la)$.

It remains to compare the lattice paths with the continuum loops for the smooth continuum flow; for this only bounds on the smooth curvature are needed. Differentiating parallel transport along a smooth piece of a based homotopy $H(u,v)$ gives an integral of $F_A(H)(\partial_uH,\partial_vH)$, conjugated by unitary transports. Its norm is at most $C\norm{F_A}_\infty$ times the swept area of that piece, counted with multiplicity. Subdivision and smooth approximation in $C^1$ give the same bound for piecewise $C^1$ homotopies. The terms coming from moving base points are removed by the transport along the connecting paths. The transport along each edge of a lattice path, with the frozen sampled link variable, differs from the continuum parallel transport along that edge by $O(a^2)$, by the transport equation and a $C^1$ bound. Writing $A_a$ for the swept area of the homotopy at mesh $a$, counted with multiplicity, the total error in each character is therefore at most $C_{h,M_h}(a+A_a)$, uniformly in $t\in[\tau,T']$ and in $f\in\mathscr F$. Only characters are used, so conjugations at the base point cancel. Continuity with respect to $\vartheta$ follows, on the same finite family of local solutions, from the smooth dependence of the flow in \cref{ch21:thm:continuum-atlas} and the continuous dependence of the transport equation on the connection.
\end{proof}

\section{The four-term decomposition and the ordered bilinear terms}\label{ch25:sec:ordered}

Since $\Duhamel a$ is bilinear and $y_j=\Duhamel a(x_{j-1}+d_j,x_{j-1}+d_j)$, we have
\begin{equation}\label{ch25:eq:quadratic-increment}
 y_j-y_{j-1}=\Polarized a(x_{j-1},d_j)+\Duhamel a(d_j,d_j),\qquad 1\le j\le K.
\end{equation}
Summing over $j$ expresses the truncation error of the quadratic Picard term through the cross terms $\Polarized a(x_{j-1},d_j)$ and the quadratic increments $\Duhamel a(d_j,d_j)$; both sums are taken on the same fine mesh and with the same ordered operator $\Duhamel a$. The next lemma splits $d_j$ into four terms and bounds the expected norm of each of the sixteen ordered products $\Duhamel a(v_j,w_j)$. The centered linear fluctuation term $s_j$ is linear in the centered new fluctuations $w_j-\bar w_j$. The centered nonlinear heat term $z_j$ is the heat evolution of the rest of the conditionally centered part of $A_j$, which is nonlinear in $w_j$. The interpolation defect $r_j$ is the difference between the linearized reconstruction of the coarser field and the cardinal interpolation of that field; it is a deterministic function of $\widehat\theta_{j-1}$. The predictable term $u_j$ is the nonlinear part of the zero-fluctuation reconstruction plus the conditional mean correction. The cross terms are treated in \cref{ch25:sec:truncation}.

\begin{lemma}\label{ch25:lem:ordered-product-inventory}
Assume the standing assumptions of \cref{ch25:sec:setting}. For $1\le j\le K$ define
\[
 \widehat P_j(v)=\widehat\Phi_j(v,0),\qquad
 \widehat L_j=D\widehat P_j(0),\qquad
 \mathsf E_{j,v}=g_j^{-1}D_w\widehat\Phi_j(v,g_{j,\cdot}w)|_{w=0},
\]
and the following four heat paths on the mesh $a$:
\[
\begin{split}
 s_j&=\frac{g_j}{a_j}P_\cdot^a I_{a_j\to a}\mathsf E_{j,\widehat\theta_{j-1}}(w_j-\bar w_j),\\
 z_j&=P_\cdot^a I_{a_j\to a}\bigl(A_j-\E[A_j\mid\mathcal F_{j-1}]\bigr)-s_j,\\
 r_j&=P_\cdot^a\Bigl(I_{a_j\to a}\frac{\widehat L_j\widehat\theta_{j-1}}{a_j}-I_{a_{j-1}\to a}\frac{\widehat\theta_{j-1}}{a_{j-1}}\Bigr),\\
 u_j&=P_\cdot^a I_{a_j\to a}U_j^0,\qquad U_j^0=\E[A_j\mid\mathcal F_{j-1}]-\widehat L_j\widehat\theta_{j-1}/a_j.
\end{split}
\]
Then the following statements hold.
\begin{enumerate}
\item We have $d_j=s_j+z_j+r_j+u_j$. The paths $s_j$ and $z_j$ have zero conditional mean given $\mathcal F_{j-1}$, and $r_j$ and $u_j$ are $\mathcal F_{j-1}$-measurable. The difference defining $r_j$ involves the two input meshes $a_j$ and $a_{j-1}$.
\item For any two heat paths $v=P^a_\cdot v_0$ and $w=P^a_\cdot w_0$ on the mesh $a$, the two orders satisfy separately, without cancellation,
\[
 \Ynorm\alpha a(\Duhamel a(v,w))+\Ynorm\alpha a(\Duhamel a(w,v))\le C_{L,T,\alpha,\sigma,J,\Theta}\,\Xnorm\alpha a(v)\Hnorm\sigma a(w_0).
\]
The constant does not depend on $\gamma$, $n$, or $K$.
\item The reconstructed fields satisfy deterministic bounds $\norm{\widehat\theta_j}_\infty\le\bar b_j$, where $\bar b_0=r$ and
\[
 \bar b_j\le C\bigl[ra_{\mathrm{cap}}^{\,j}+g_3\sqrt{a_j}(p_j+1)\bigr],\qquad a_{\mathrm{cap}}\sqrt B<1\qquad(j\ge1).
\]
For every fixed $p\ge1$ define
\[
\begin{split}
 S_{p,j}&=C_pg_3a_j^\beta\bigl[\sqrt{\log(2+L/a_j)}+\sqrt p\bigr],\\
 Z^-_{p,j}&=C_p\bigl[g_3^2a_j^\sigma(1+j)+g_3^3a_j^{1/2}p_j^3\bigr],\\
 Z^+_{p,j}&=C_p\bigl[g_3^2a_j^\alpha(1+j)+g_3^3a_j^{1/2}p_j^3\bigr],\\
 R_j&=C\bar b_{j-1}a_{j-1}^{\alpha-1},\qquad U_{p,j}=C_{p,\tau}(1+j)^ba_j^\tau.
\end{split}
\]
Then $\norm{\Xnorm\alpha a(s_j)}_p\le S_{p,j}$, $\norm{\Hnorm\sigma a(z_j(0))}_p\le Z^-_{p,j}$, $\norm{\Xnorm\alpha a(z_j)}_p\le Z^+_{p,j}$, $\Xnorm\alpha a(r_j)\le R_j$ pathwise, and $\norm{\Hnorm\sigma a(I_{a_j\to a}U_j^0)}_p\le U_{p,j}$ and $\norm{\Xnorm\alpha a(u_j)}_p\le U_{p,j}$. The first three bounds also hold conditionally on $\mathcal F_{j-1}$, for every value of the coarser field. Further, $\mathcal U_j=\Hnorm\sigma a(I_{a_j\to a}U_j^0)$ satisfies $\mathcal U_j\le C(1+j)^b$ pathwise.
\item There is a nonnegative deterministic sequence $(W_j)$ with $\E\Ynorm\alpha a(\Duhamel a(r_j,r_j))\le W_j$ and such that $W_j\le C_\zeta(1+j)^ba_j^\zeta$ for every $0<\zeta<\min\{2\alpha-1,\lambda_{\mathrm{anc}}\}$.
\item Put $F_j=g_3^2[a_j^{2\alpha-1}(1+j)+\bar b_{j-1}]$. For $v,w\in\{s,z,r,u\}$, the expectation $\E\Ynorm\alpha a(\Duhamel a(v_j,w_j))$ is bounded by a constant times the entry in row $v$ and column $w$ of the following table:
\[
\begin{array}{c|cccc}
 &s&z&r&u\\\hline
 s&F_j&S_{2,j}Z^-_{2,j}&S_{1,j}R_j&S_{1,j}U_{1,j}\\
 z&S_{2,j}Z^-_{2,j}&Z^+_{2,j}Z^-_{2,j}&R_jZ^-_{1,j}&U_{1,j}Z^-_{1,j}\\
 r&R_jS_{1,j}&R_jZ^-_{1,j}&W_j&R_jU_{1,j}\\
 u&U_{1,j}S_{1,j}&U_{1,j}Z^-_{1,j}&R_jU_{1,j}&(1+j)^bU_{1,j}
\end{array}
\]
\item For every $0<\zeta_2<\min\{2\alpha-1,\tau\}$,
\[
 \sup_{K\ge j}\sum_{v,w\in\{s,z,r,u\}}\E_{\nu_{N,n,\gamma}}\Ynorm\alpha a(\Duhamel a(v_j,w_j))\le C_{\zeta_2}(1+j)^ba_j^{\zeta_2}.
\]
\end{enumerate}
The constants in (3)--(6) have the dependence stated in \cref{ch25:sec:setting}; the same holds in the remaining results of this section.
\end{lemma}

The lemma uses the expansion at $w=0$. By \cref{ch23:rem:base-point}, $s_j$ and $z_j=P_\cdot^aI_{a_j\to a}Z_j^{(0)}$ are the terms $s_j^{(0)}$ and $z_j^{(0)}$ of \cref{ch23:lem:four-piece-increment}, while $s_j+z_j$, $r_j$, and $u_j$ are the same as in the expansion at the conditional mean. In the notation of that lemma, $\widehat P_j(\theta)/a_j=C_j(\theta)$ is the zero-fluctuation reconstruction in physical units; the linearization $\widehat L_j$ of $\widehat P_j$ acts on link logarithms, and $\mathsf P_j=B\widehat L_j$ acts on lattice potentials, so that the linear part of $C_j$ is $a_j^{-1}\widehat L_j\theta=a_{j-1}^{-1}\mathsf P_j\theta$.

Three groups of entries in the table require different inputs. The entry $F_j$ for $\Duhamel a(s_j,s_j)$, which includes the conditional mean of this product at a nonzero coarser field, and the two entries $S_{1,j}R_j$ for $\Duhamel a(s_j,r_j)$ and $\Duhamel a(r_j,s_j)$ rely on the conditional concentration estimates of \cref{ch23:chapter}. The entry $W_j$ for $\Duhamel a(r_j,r_j)$ is a separate estimate from \cref{ch24:thm:ordered-rough-return}. The remaining twelve entries follow from the product inequality~(2) and the bounds in~(3), combined either with the Cauchy--Schwarz inequality or with conditioning on $\mathcal F_{j-1}$. All entries decay like positive powers of $a_j$; by \eqref{ch25:eq:factor-powers} below, $\bar b_{j-1}\le C(1+j)^ba_j^{1/2}$, $R_j$ and $S_{p,j}$ are $O((1+j)^ba_j^\beta)$, and $2\beta=2\alpha-1>0$.

\begin{proof}[Proof of \cref{ch25:lem:ordered-product-inventory}]
We first prove the decomposition and the bounds on the four factors, then the product inequality, then the table, and finally the summed bound~(6).

\paragraph{Step 1: the decomposition.}
The arrays $A_j$ are bounded at every finite $K$ by the amplitude bounds in~(3), so conditional expectation commutes with the fixed linear heat and cardinal maps. By the definition of $z_j$, we have
\[
 s_j+z_j=P_\cdot^aI_{a_j\to a}\bigl(A_j-\E[A_j\mid\mathcal F_{j-1}]\bigr).
\]
Adding $u_j$ replaces the conditional expectation by $\widehat L_j\widehat\theta_{j-1}/a_j$, and adding $r_j$ cancels this linearized reconstruction and subtracts $P_\cdot^aI_{a_{j-1}\to a}A_{j-1}=x_{j-1}$. This proves $d_j=s_j+z_j+r_j+u_j$. The vector $w_j-\bar w_j$ has conditional mean zero under the conditional fluctuation kernel, and the derivative $\mathsf E_{j,\widehat\theta_{j-1}}$ and the conditional mean of $A_j$ are $\mathcal F_{j-1}$-measurable. This gives the four assertions on conditional means and measurability.

\paragraph{Step 2: the linear fluctuation term and the centered nonlinear term.}
We use the convention of \cref{ch23:thm:fresh-and-mixed-rows,ch23:thm:centered-residual,ch23:thm:fresh-square} in which the reconstruction is Taylor expanded at $w=0$. The input mesh, coarser mesh, and common fine mesh of those theorems are $a_j$, $a_{j-1}=Ba_j$, and $a_K$, and the refinement ratios are the integers $B$ and $B^{K-j}$. The classical depth is $J(K-j)$, and the coarser dimensionless field is $\widehat\theta_{j-1}$. The parameter choice of \cref{ch20:thm:common-parameters} gives $t_1\le g_*$, where $g_*$ is the bound on the coupling under which the conditional fluctuation kernel is controlled (\cref{ch10:thm:complete-white-law}). Hence $t_j=t_1B^{-(j-1)/2}\le g_*$ for every $j\ge1$. The coarser fields that occur lie in the inner domain of the small-field event, and their reconstructions are evaluated on the fixed larger analytic domain. All conditional estimates below use the conditional fluctuation kernel on its fluctuation cutoff domain and its mean $\bar w_j$. The larger domain supplies bounds on coefficients only; no conditional law on a larger domain of coarser fields is used. Thus the terms of those theorems in the convention at $w=0$ are precisely $s_j$ and $z_j$. By the conditional estimates of the first two theorems, we obtain $S_{p,j}$, $Z^-_{p,j}$, and $Z^+_{p,j}$, and taking expectations of their conditional $p$th moments gives the same unconditional bounds. The amplitude bounds in \cref{ch23:thm:fresh-square} give the displayed $\bar b_j$, where $r$ is the radius of $\SmallChart r$.

\paragraph{Step 3: the interpolation defect.}
Let $H_j=a_{j-1}$ and $d_{H_j}(t)=H_j(t+H_j^2)^{-1/2}$. In the notation of \cref{ch24:lem:signed-heat-defect}, the linearized reconstruction in physical units is $B\widehat L_j$, since
\[
 \widehat L_j\widehat\theta_{j-1}/a_j=(B\widehat L_j)\widehat\theta_{j-1}/H_j.
\]
The difference of the two interpolations in that lemma is therefore the one in $r_j$. The bounds of that lemma on the rows of the heat-evolved difference and of its first differences imply
\[
 \norm{r_j(t)}_\infty\le C\bar b_{j-1}H_j^{-1}d_{H_j}(t),\qquad
 \norm{D_ar_j(t)}_\infty\le C\bar b_{j-1}H_j^{-1}(t+H_j^2)^{-1/2}d_{H_j}(t).
\]
Since $a\le H_j$ and $\alpha<1$, each of the two weighted terms in $\Xnorm\alpha a(r_j)$ is at most $C\bar b_{j-1}H_j^{\alpha-1}$: we replace $t+a^2$ by $t+H_j^2$ in the weights, and the remaining power $(t+H_j^2)^{(\alpha-1)/2}$ is largest at $t=0$. This proves the pathwise bound $R_j$.

\paragraph{Step 4: the predictable term.}
The field $U_j^0$ is the nonlinear part of the zero-fluctuation reconstruction, in physical units, plus the conditional mean correction under the conditional fluctuation kernel. It is the field of \cref{ch24:thm:full-smoother-return}. That theorem bounds the moments of $\Hnorm\sigma a(I_{a_j\to a}U_j^0)$, including the first differences at times $t\le a^2$, and of $\Xnorm\alpha a(u_j)$, and it gives the pathwise polynomial bound. Its moment bound has $H_j^\tau=a_{j-1}^\tau$ in place of $a_j^\tau$; the fixed factor $B^\tau$ is absorbed into $C_{p,\tau}$. This gives $U_{p,j}$ and the pathwise bound on $\mathcal U_j$.

\paragraph{Step 5: the product inequality.}
Statement~(2) is \cref{ch21:lem:ordered-duhamel-products}, with the two orders kept separately. Its hypotheses hold, since the side $N=nB^K\ge4$ is an integer, $a=L/N$, $1/2<\alpha<2/3$, and $0<\sigma<1-\alpha$. For $a\le1$ its heat-kernel proof applies. For $1<a\le L/4$ we use its clause for coarse meshes, which we check directly. \Cref{ch21:lem:wilson-local-algebra} gives the finite stencil of shifted brackets on every periodic lattice of side $N\ge4$. Its bilinear polynomial defines $\mathcal N_a$ on arbitrary arrays; this does not require the smallness of link logarithms needed for the nonlinear equation. A physical first difference has supremum operator norm at most $2/a$, translations are isometries, and $\mathcal N_a$ is a fixed finite sum of brackets with one difference. Together with heat contraction, these facts imply that
\[
 \norm{\Duhamel a(v,w)(t)}_\infty\le Cta^{-1}\norm{v_0}_\infty\norm{w_0}_\infty,\qquad
 \norm{D_a\Duhamel a(v,w)(t)}_\infty\le Cta^{-2}\norm{v_0}_\infty\norm{w_0}_\infty;
\]
for the second bound we commute the output difference with the outer heat semigroup and use the bound $2/a$ on the source. The reversed order has the same bound. Evaluating the input norms at $t=0$, we find $\norm{v_0}_\infty\le a^{-\alpha}\Xnorm\alpha a(v)$ and $\norm{w_0}_\infty\le a^{-\sigma}\Hnorm\sigma a(w_0)$. Since $a>1$, the sum of the two output norms is at most
\begin{equation}\label{ch25:eq:coarse-ordered-product}
 CT\bigl[(T+(L/4)^2)^\beta+(T+(L/4)^2)^\alpha\bigr]\Xnorm\alpha a(v)\Hnorm\sigma a(w_0).
\end{equation}
If $L\le4$ this case does not occur. For $a\le1$ the factor $(T+a^2)^{(\alpha-\sigma)/2}$ in \cref{ch21:lem:ordered-duhamel-products} is bounded by a constant depending only on $L$, $T$, $\alpha$, and $\sigma$, since $\alpha>\sigma$ and $a\le L/4$. Taking the larger of the two constants proves~(2) for every mesh that occurs, independently of the coupling, the coarse side, and $K$. In particular, if $x=P^a_\cdot f$ for an array $f$ on the mesh $a$, then $x$ and $u_j$ are heat paths on the same mesh, and~(2) applies to $\Duhamel a(x,u_j)$ and $\Duhamel a(u_j,x)$ with the norm $\Hnorm\sigma a(I_{a_j\to a}U_j^0)$ bounded in \cref{ch24:thm:full-smoother-return}.

\paragraph{Step 6: the sequence $W_j$.}
Let $W_j$ be the nonnegative deterministic bound of \cref{ch24:thm:ordered-rough-return}, with $\rho_0=r$ and with the amplitude bounds of that theorem replaced by $\bar b_i$. After enlarging its constant to account for this choice, both conclusions of that theorem remain valid:
\begin{equation}\label{ch25:eq:rough-two-responses}
 \E\Ynorm\alpha a(\Duhamel a(r_j,r_j))\le W_j,\qquad
 \E\Ynorm\alpha a(\Polarized a(x_{j-1},r_j))\le4W_j.
\end{equation}
The tail estimate of that theorem, for any $\zeta<\min(2\alpha-1,\lambda_{\mathrm{anc}})$, implies that $W_j\le\sum_{i\ge j}W_i\le C_\zeta a_j^\zeta$, which is stronger than~(4). Both quantities in \eqref{ch25:eq:rough-two-responses} include all contributions of the coarse field and all propagated conditional means.

\paragraph{Step 7: all products except those of $s_j$ and $r_j$.}
The bound on $\Duhamel a(s_j,s_j)$, including its conditional mean at a nonzero coarser field, is \cref{ch23:thm:fresh-square}; the expectation it gives is at most $CF_j$.

For $\Duhamel a(s_j,z_j)$ and $\Duhamel a(z_j,s_j)$ we put $s_j$ in the argument measured by $\Xnorm\alpha a$ and $z_j(0)$ in the argument measured by $\Hnorm\sigma a$, in~(2). By the Cauchy--Schwarz inequality under the same measure, we have
\[
 \E\bigl[\Xnorm\alpha a(s_j)\Hnorm\sigma a(z_j(0))\bigr]\le S_{2,j}Z^-_{2,j}.
\]
For $\Duhamel a(z_j,z_j)$ the same argument with $z_j$ in the $\Xnorm\alpha a$ argument gives $Z^+_{2,j}Z^-_{2,j}$.

For $\Duhamel a(z_j,r_j)$ and $\Duhamel a(r_j,z_j)$ we use the pathwise bound $R_j$ on $\Xnorm\alpha a(r_j)$ and the bound on $\Hnorm\sigma a(z_j(0))$; each expectation is at most $CR_jZ^-_{1,j}$, in either order, without any symmetry of $\Duhamel a$.

For $\Duhamel a(s_j,u_j)$ and $\Duhamel a(u_j,s_j)$, statement~(2) gives the bound $C\Xnorm\alpha a(s_j)\mathcal U_j$. Here $\mathcal U_j$ is $\mathcal F_{j-1}$-measurable, and the conditional first moment of $\Xnorm\alpha a(s_j)$ is at most $S_{1,j}$ for every value of the coarser field. Taking first the conditional expectation and then the expectation, we obtain $CS_{1,j}U_{1,j}$. For $\Duhamel a(z_j,u_j)$ and $\Duhamel a(u_j,z_j)$ we put $u_j$ in the $\Xnorm\alpha a$ argument and $z_j(0)$ in the $\Hnorm\sigma a$ argument; conditioning on $\mathcal F_{j-1}$ and using the conditional bound $Z^-_{1,j}$ gives $CU_{1,j}Z^-_{1,j}$. In these four products one factor is $\mathcal F_{j-1}$-measurable and the other has a conditional moment bound that is uniform in the coarser field; this is why their bounds are products of first moments.

For $\Duhamel a(r_j,u_j)$ and $\Duhamel a(u_j,r_j)$, statement~(2) gives $CR_j\mathcal U_j$, hence $CR_jU_{1,j}$ after taking expectations. For $\Duhamel a(u_j,u_j)$, the splitting of the heat semigroup in \cref{ch24:thm:full-smoother-return} gives $\Xnorm\alpha a(u_j)\le C\mathcal U_j$, so the product is at most $C\mathcal U_j^2$. By the pathwise bound on $\mathcal U_j$, we have
\[
 \E\,\mathcal U_j^2\le C(1+j)^b\,\E\,\mathcal U_j\le C(1+j)^bU_{1,j}.
\]
Finally, $\Duhamel a(r_j,r_j)$ is bounded by the first estimate in \eqref{ch25:eq:rough-two-responses}.

\paragraph{Step 8: the products of $s_j$ and $r_j$.}
For $\Duhamel a(s_j,r_j)$ and $\Duhamel a(r_j,s_j)$ we use the clause of \cref{ch23:thm:fresh-and-mixed-rows} on predictable heat backgrounds on the common fine mesh. To check its hypotheses, let $h=a_j$, $H_j=a_{j-1}=Bh$, $\delta=a_K$, $\theta=\widehat\theta_{j-1}$, and $\mathsf P_j=B\widehat L_j$, and let $\mathsf E_{H_j}$ be the identity map of arrays on the lattice of mesh $H_j$. Then the background in that clause is exactly
\begin{equation}\label{ch25:eq:marked-background-identification}
 r_j(t)=H_j^{-1}\Heat t\delta\bigl(I_{h\to\delta}\mathsf P_j-I_{H_j\to\delta}\mathsf E_{H_j}\bigr)\theta,
 \qquad R_j^\sharp=C_J\norm\theta_\infty H_j^{\alpha-1}.
\end{equation}
It is a predictable heat path on the whole torus, and both input meshes are kept. That clause gives, for each integer $0\le q\le4$ and every choice of differences and shifts,
\begin{equation}\label{ch25:eq:marked-background-envelopes}
 \norm{D_\delta^qr_j(t)}_\infty\le C_qR_j^\sharp(t+h^2)^{-(\alpha+q)/2},
\end{equation}
which are the hypotheses on higher differences in its class of backgrounds, including times $t<h^2$. The finitely many constants $C_q$ depend on the ratio $B$, the cardinal basis, the stencil, $L$, $T$, and the exponents, but not on the coarser field or on $\delta/h$. Since $r_j$ is a heat path, $\partial_tD_\delta^qr_j=\Delta_\delta D_\delta^qr_j$; the time increments of its values and of its first and second differences involve differences of order at most four, which are controlled by \eqref{ch25:eq:marked-background-envelopes}. The same clause gives a bounded diameter for the normalized coefficient metric and the covering bound $N(v)\le C(1+L/h)^Pv^{-Q}$, $0<v\le1$, independently of $\delta/h=B^{-(K-j)}$. Thus the conditional maximum is taken over a cover at the input mesh $h$.

In the expansion at $w=0$ used in that theorem, the linear coefficient is $\mathsf E_{j,\theta}$ and the centered vector is $w_j-\bar w_j$, so the theorem concerns the same $s_j$ and the same conditional fluctuation kernel as here. For each order separately let $V_j$ be the norm $\Ynorm\alpha\delta$ of the product. For each value of the coarser field, the theorem implies that
\[
 \Prob\Bigl\{V_j>Cg_3h^\beta R_j^\sharp\sqrt{\log(2+L/h)+u}\Bigm|\mathcal F_{j-1}\Bigr\}\le Ce^{-u},\qquad u\ge0.
\]
If $R_j^\sharp=0$, then $r_j=0$ and the product vanishes. Otherwise we integrate this tail. With $\Lambda_h=\log(2+L/h)$ and $A_j^\sharp=Cg_3h^\beta R_j^\sharp$, the layer-cake formula and the substitution $v=A_j^\sharp\sqrt{\Lambda_h+u}$ give
\[
 \E[V_j\mid\mathcal F_{j-1}]\le A_j^\sharp\sqrt{\Lambda_h}+\frac{CA_j^\sharp}{2}\int_0^\infty\frac{e^{-u}}{\sqrt{\Lambda_h+u}}\,du\le Cg_3h^\beta\bigl(\sqrt{\Lambda_h}+1\bigr)R_j^\sharp,
\]
where we used $\Lambda_h\ge\log2$. The amplitude bound gives $R_j^\sharp\le C_J\bar b_{j-1}H_j^{\alpha-1}\le CR_j$. By the tower property we obtain, separately for the two orders,
\begin{equation}\label{ch25:eq:marked-cells}
 \E\Ynorm\alpha a(\Duhamel a(s_j,r_j))\le CS_{1,j}R_j,\qquad
 \E\Ynorm\alpha a(\Duhamel a(r_j,s_j))\le CS_{1,j}R_j.
\end{equation}
No cancellation between the two orders is used. This completes the proof of~(5).

\paragraph{Step 9: summation.}
Let $\kappa_{\mathrm{cap}}=-\log a_{\mathrm{cap}}/\log B$, so that $\kappa_{\mathrm{cap}}>1/2$. For $j\ge2$, by the amplitude bounds, \eqref{ch25:eq:cutoff-linear}, and \eqref{ch25:eq:geometric-sums}, we have
\begin{equation}\label{ch25:eq:factor-powers}
 \begin{gathered}
 \bar b_{j-1}\le C(1+j)^ba_j^{1/2},\\
 R_j\le C(1+j)^ba_j^\beta,\qquad S_{p,j}\le C_p(1+j)^ba_j^\beta,\\
 Z^-_{p,j}\le C_p(1+j)^ba_j^\sigma,\qquad Z^+_{p,j}\le C_p(1+j)^ba_j^{1/2},\qquad
 U_{p,j}\le C_{p,\tau}(1+j)^ba_j^\tau.
 \end{gathered}
\end{equation}
In the first line, the contribution of the coarse field is $ra_{\mathrm{cap}}^{\,j-1}=r(a_{j-1}/H)^{\kappa_{\mathrm{cap}}}$, whose exponent is strictly larger than $1/2$. The first level $j=1$ is absorbed into a constant. In the bounds on $Z^\pm_{p,j}$ we used $\sigma<1-\alpha<1/2$ and $\alpha>1/2$. By \eqref{ch25:eq:factor-powers}, the slowest powers of $a_j$ in the sixteen entries of the table are
\[
\begin{array}{c|cccc}
 &s&z&r&u\\\hline
 s&2\beta&\beta+\sigma&2\beta&\beta+\tau\\
 z&\beta+\sigma&1/2+\sigma&\beta+\sigma&\tau+\sigma\\
 r&2\beta&\beta+\sigma&\zeta&\beta+\tau\\
 u&\beta+\tau&\tau+\sigma&\beta+\tau&\tau
\end{array}
\]
where we choose $\zeta$ strictly between $\zeta_2$ and $\min(2\beta,\lambda_{\mathrm{anc}})$; such a choice exists since $\zeta_2<2\beta$ and $\zeta_2<\tau<\lambda_{\mathrm{anc}}$. The term of $F_j$ that contains the conditional mean has power $1/2>2\beta$. Every displayed power exceeds $\zeta_2$. Absorbing the fixed powers of $H$ into the constant, we obtain~(6).
\end{proof}

\section{Truncation estimates}\label{ch25:sec:truncation}

We now bound the truncation error $(x_K-x_{k-1},y_K-y_{k-1})$. Its first component is the sum of the increments $d_j$, $k\le j\le K$, which we control by the factor bounds of \cref{ch25:lem:ordered-product-inventory}. By \eqref{ch25:eq:quadratic-increment}, its second component is the sum of the cross terms $\mathcal M_j=\Polarized a(x_{j-1},d_j)$ and of the quadratic increments $\Duhamel a(d_j,d_j)$. The quadratic increments are controlled by \cref{ch25:lem:ordered-product-inventory}(6). For the cross terms we use the splitting $\mathcal M_j=\mathcal M_j^s+\mathcal M_j^z+\mathcal M_j^r+\mathcal M_j^u$ with $\mathcal M_j^v=\Polarized a(x_{j-1},v_j)$. The terms $\mathcal M_j^s$ and $\mathcal M_j^z$ are conditionally centered fields with the predictable background $x_{j-1}$; we bound them by the conditional estimates of \cref{ch23:chapter}, in terms of a radius of the background at the input scale $a_j$. The bound on $\mathcal M_j^r$ is part of \eqref{ch25:eq:rough-two-responses}, and $\mathcal M_j^u$ is bounded by the product inequality and the Cauchy--Schwarz inequality. In every case we bound the first moments of the norms and sum them over $j$; the norms themselves are not centered.

\begin{theorem}\label{ch25:thm:all-prefix-first-grade}
Assume the standing assumptions, and use the notation of \cref{ch25:lem:ordered-product-inventory}. For every fixed $p\ge1$ and every $0<\zeta_1<\min\{\beta,\tau\}$,
\[
 \sup_{K\ge m\ge l\ge k}\Bigl\|\Xnorm\alpha{a_K}\Bigl(\sum_{j=l}^md_j\Bigr)\Bigr\|_p\le C_{p,\zeta_1}a_k^{\zeta_1},\qquad
 \sup_{K\ge0}\sup_{0\le j\le K}\norm{\Xnorm\alpha{a_K}(x_j)}_p\le C_p.
\]
For $1\le j\le K$ the radius of the background $x_{j-1}$ at the input scale,
\[
 \mathcal R_{j-1}=\sup_{0\le t\le T}\bigl\{(t+a_j^2)^{\alpha/2}\norm{x_{j-1}(t)}_\infty+(t+a_j^2)^{(\alpha+1)/2}\norm{D_{a_K}x_{j-1}(t)}_\infty\bigr\},
\]
satisfies $\sup_{K,j}\norm{\mathcal R_{j-1}}_p\le C_p$. With $\mathcal M_j^v=\Polarized{a_K}(x_{j-1},v_j)$ we have
\[
\begin{split}
 \sup_{K\ge m\ge l\ge k}\E\,\Ynorm\alpha{a_K}\Bigl(\sum_{j=l}^m\mathcal M_j^s\Bigr)&\le Cg_3\sum_{j\ge k}a_j^\beta\sqrt{1+j},\\
 \sup_{K\ge m\ge l\ge k}\E\,\Ynorm\alpha{a_K}\Bigl(\sum_{j=l}^m\mathcal M_j^z\Bigr)&\le C\sum_{j\ge k}\bigl[g_3^2a_j^\alpha(1+j)+g_3^3a_j^{1/2}p_j^3\bigr],\\
 \sup_{K\ge m\ge l\ge k}\E\,\Ynorm\alpha{a_K}\Bigl(\sum_{j=l}^m\mathcal M_j^r\Bigr)&\le4\sum_{j\ge k}W_j.
\end{split}
\]
All three right sides tend to zero as $k\to\infty$. The fields $\mathcal M_j^s$ and $\mathcal M_j^z$ have zero conditional mean given $\mathcal F_{j-1}$, while $\mathcal M_j^r$ includes all propagated conditional means. These statements include the level $j=K$, for which $I_{a_K\to a_K}$ is the identity.
\end{theorem}

\begin{proof}
Let $a=a_K$. By the triangle inequality for the path norm and Minkowski's inequality,
\[
 \norm{\Xnorm\alpha a(d_j)}_p\le S_{p,j}+Z^+_{p,j}+R_j+U_{p,j}.
\]
By \eqref{ch25:eq:factor-powers} and \eqref{ch25:eq:geometric-sums}, the sum of the right side over $j\ge k$ is at most $C_{p,\zeta_1}a_k^{\zeta_1}$ for every $\zeta_1<\min(\beta,\tau)$. This proves the first bound, uniformly over all partial sums and all $K$.

On the coarse lattice, of mesh $H=L/n$, we have $\norm{A_0}_\infty\le r/H$. By \eqref{ch25:eq:coarse-heat-short} and the bounded horizon,
\[
 \Xnorm\alpha a(x_0)\le(T+H^2)^{\alpha/2}r/H+C(T+H^2)^{(\alpha+1)/2}r/H^2.
\]
This bound is deterministic and independent of $K$. Adding the sum of the increments from level $1$ to level $j$ proves the uniform moment bound on $x_j$, including the case $K=j=0$.

For the radius $\mathcal R_{j-1}$, let $h=a_j$ and $H_j=Bh$. For $t\ge h^2$ we have $t+h^2\le2(t+a^2)$, so the two weighted terms in $\mathcal R_{j-1}$ are bounded by a fixed multiple of $\Xnorm\alpha a(x_{j-1})$. For $t<h^2$, \eqref{ch25:eq:coarse-heat-short} applied to $A_{j-1}$, an array on the mesh $H_j$ with $\norm{A_{j-1}}_\infty\le\bar b_{j-1}/H_j$, bounds the sum of the two terms by
\[
 C\bigl(h^\alpha+h^{\alpha+1}/H_j\bigr)\bar b_{j-1}/H_j\le C_B\bar b_{j-1}H_j^{\alpha-1}.
\]
This bound is deterministic, bounded uniformly in $j$, and decays at fine levels by \eqref{ch25:eq:factor-powers}; at the first level it uses only $\bar b_0=r$ and the fixed mesh $H$. Taking $p$th moments proves the bound on $\mathcal R_{j-1}$. At short times the weight is the one at the input scale $a_j$, not the one at the output mesh $a$.

For $\mathcal M_j^s$ note that the background $x_{j-1}$ is the heat path of a cardinal interpolation from the coarser mesh, so it satisfies the hypothesis on backgrounds of \cref{ch23:thm:fresh-and-mixed-rows}. The coarser mesh is $a_{j-1}=Ba_j$, the common fine mesh is $a_K$, an integer refinement of both input meshes, the input is $A_{j-1}$, the radius of the background is $\mathcal R_{j-1}$, and the horizon is $T$. The clause of that theorem on cardinal backgrounds from the coarser mesh gives the bounds on their higher differences with fixed geometric constants; the larger class of backgrounds is needed only for \eqref{ch25:eq:marked-background-identification}. The conditional kernel and the convention of Taylor expansion at $w=0$ are those matched in Step~2 of the proof of \cref{ch25:lem:ordered-product-inventory}. For each value of the coarser field we use $\mathcal R_{j-1}$ as the number $R$ in the conditional tail bound of that theorem. Integrating the tail in $u$, which is justified since $\int_0^\infty e^{-u}(1+\sqrt u)\,du<\infty$, we obtain
\[
 \E\bigl[\Ynorm\alpha a(\mathcal M_j^s)\bigm|\mathcal F_{j-1}\bigr]\le Cg_3\mathcal R_{j-1}a_j^\beta\bigl[\sqrt{\log(2+L/a_j)}+1\bigr].
\]
Using the bound on the first moment of $\mathcal R_{j-1}$ and $\log(2+L/a_j)\le C(1+j)$, we obtain the bound on each summand. The triangle inequality and expectation then sum it over $l\le j\le m$, and the sum is at most the sum over $j\ge k$.

The same background satisfies the hypotheses of \cref{ch23:thm:centered-residual}. Integrating its conditional tail, which has a quadratic part and a remainder, we obtain
\[
 \E\bigl[\Ynorm\alpha a(\mathcal M_j^z)\bigm|\mathcal F_{j-1}\bigr]\le C\mathcal R_{j-1}\bigl[g_3^2a_j^\alpha(1+j)+g_3^3a_j^{1/2}p_j^3\bigr].
\]
Taking expectations and using the moment bound on $\mathcal R_{j-1}$, we obtain the second bound. The fields $\mathcal M_j^s$ and $\mathcal M_j^z$ have zero conditional mean, since their backgrounds are predictable and $s_j(0)$ and $z_j(0)$ have zero conditional mean.

For $\mathcal M_j^r$ we use the second estimate in \eqref{ch25:eq:rough-two-responses}, which is a conclusion of \cref{ch24:thm:ordered-rough-return}; the triangle inequality gives $4\sum_{j\ge k}W_j$. All three right sides tend to zero as $k\to\infty$, by \eqref{ch25:eq:geometric-sums}, \eqref{ch25:eq:cutoff-linear}, and the summability of $W_j$ in \cref{ch24:thm:ordered-rough-return}. At the last level $I_{a_K\to a_K}$ is the identity, and none of these estimates omits that level.
\end{proof}

\begin{theorem}\label{ch25:thm:both-enhanced-tails}
Assume the standing assumptions, use the notation of \cref{ch25:lem:ordered-product-inventory}, and write $\mathcal M_j=\Polarized{a_K}(x_{j-1},d_j)$ and $\mathcal M_j^v=\Polarized{a_K}(x_{j-1},v_j)$ for $v\in\{s,z,r,u\}$. There exist $b\ge0$ and $C<\infty$ such that, for every $k\ge1$,
\[
 \sup_{K\ge m\ge l\ge k}\E_{\nu_{nB^K,n,\gamma}}\Ynorm\alpha{a_K}\Bigl(\sum_{j=l}^m\mathcal M_j^u\Bigr)\le C(1+k)^ba_k^\tau.
\]
Further, both
\[
 \sup_{K\ge m\ge l\ge k}\E\,\Ynorm\alpha{a_K}\Bigl(\sum_{j=l}^m\mathcal M_j\Bigr)\qquad\text{and}\qquad
 \sup_{K\ge m\ge l\ge k}\E\,\Ynorm\alpha{a_K}\Bigl(\sum_{j=l}^m\Duhamel{a_K}(d_j,d_j)\Bigr)
\]
tend to zero as $k\to\infty$. In particular, the sums $\sum_{j=l}^m\mathcal M_j$ and $\sum_{j=l}^m\Duhamel{a_K}(d_j,d_j)$ tend to zero in probability in the norm $\Ynorm\alpha{a_K}$, at every fixed threshold, uniformly over $K\ge m\ge l\ge k$. The constants have the dependence stated in \cref{ch25:sec:setting}, with the exponents added.
\end{theorem}

\begin{proof}
Let $a=a_K$, $X_j=\Xnorm\alpha a(x_{j-1})$, and $\mathcal U_j=\Hnorm\sigma a(I_{a_j\to a}U_j^0)$. The case $p=2$ of \cref{ch25:thm:all-prefix-first-grade} gives $\norm{X_j}_2\le C_2$, uniformly in $K$ and $j$. The case $p=2$ of \cref{ch24:thm:full-smoother-return}, applied under the same conditioned measure to the predictable term, which includes the contributions of the coarse field, the cubic part of the zero-fluctuation reconstruction, and the conditional mean correction, gives
\[
 \norm{\mathcal U_j}_2\le C(1+j)^ba_{j-1}^\tau\le C'(1+j)^ba_j^\tau,
\]
since $a_{j-1}=Ba_j$ with $B$ fixed. Neither input uses an estimate of \cref{ch30:chapter}.

We apply \cref{ch21:lem:ordered-duhamel-products} separately to $\Duhamel a(x_{j-1},u_j)$ and $\Duhamel a(u_j,x_{j-1})$; both arguments are heat paths on the mesh $a$, and the argument measured by $\Hnorm\sigma a$ has initial datum $I_{a_j\to a}U_j^0$. The factor $(T+a^2)^{(\alpha-\sigma)/2}$ in that lemma is bounded uniformly, since $a\le L/n$. By this inequality and the Cauchy--Schwarz inequality under the same measure, we have
\[
 \E\,\Ynorm\alpha a(\mathcal M_j^u)\le C\,\E(X_j\mathcal U_j)\le C\norm{X_j}_2\norm{\mathcal U_j}_2\le C(1+j)^ba_j^\tau.
\]
By the triangle inequality for the path norm and \eqref{ch25:eq:geometric-sums}, for every $K\ge m\ge l\ge k$,
\[
 \E\,\Ynorm\alpha a\Bigl(\sum_{j=l}^m\mathcal M_j^u\Bigr)\le C\sum_{j\ge k}(1+j)^ba_j^\tau\le C'(1+k)^ba_k^\tau.
\]
This proves the first assertion.

By \cref{ch25:lem:ordered-product-inventory}(1), $\mathcal M_j=\mathcal M_j^s+\mathcal M_j^z+\mathcal M_j^r+\mathcal M_j^u$. Combining the three bounds on first moments in \cref{ch25:thm:all-prefix-first-grade} with the bound just proved, we obtain a bound on the first moment of the sum of the $\mathcal M_j$ that tends to zero as $k\to\infty$. The means of $\mathcal M_j^r$ are included in $W_j$ by \cref{ch24:thm:ordered-rough-return}. At fixed coupling $p_j\le C(1+j)$ by \eqref{ch25:eq:cutoff-linear}, so all the sums of powers converge and their tails tend to zero, and the same holds for $\sum_jW_j$ by \cref{ch24:thm:ordered-rough-return}.

For the quadratic increments, let $0<\zeta_2<\min(2\alpha-1,\tau)$. By \cref{ch25:lem:ordered-product-inventory}(6), at every level the sum of the expected norms of the sixteen ordered products is at most $C_{\zeta_2}(1+j)^ba_j^{\zeta_2}$. We expand $\Duhamel a(d_j,d_j)$ by bilinearity, using $d_j=s_j+z_j+r_j+u_j$, apply the triangle inequality, and sum the geometric series \eqref{ch25:eq:geometric-sums}. This proves the last limit, with the bound $C_{\zeta_2}(1+k)^ba_k^{\zeta_2}$. Markov's inequality at a fixed positive threshold implies the two statements in probability. All these operations take place under the same conditioned measure and on the same fine mesh, including the level $j=K$.
\end{proof}

The next theorem combines the two previous results. Here the finite-scale reconstruction $A_j$ is extended to the fine mesh by cardinal interpolation, not by further reconstruction with zero fluctuations, and the quadratic operator is the same ordered $\Duhamel{a_K}$ for every $j$.

\begin{theorem}\label{ch25:thm:finite-mesh-prefix-control}
Assume the standing assumptions, with the norms taken on a fixed horizon $[0,T_0]$, $0<T_0<\infty$, and let $\nu_K=\nu_{nB^K,n,\gamma}$. Use the joint realization of \cref{ch12:rem:joint-haar-realization}, with fine-configuration marginal $\nu_K$. Let the arrays $A_j$, $0\le j\le K$, be those of its coarse-to-fine reconstruction, at the classical depths $J(K-j)$, and put
\[
 \mathcal E_{K,j}=(x_j,y_j),\qquad x_j=P_\cdot^{a_K}I_{a_j\to a_K}A_j,\qquad y_j=\Duhamel{a_K}(x_j,x_j),
\]
$d_j=x_j-x_{j-1}$ for $1\le j\le K$, and $\mathsf R_K=\norm{\mathcal E_{K,K}}_{\mathrm{fl},a_K}=\Xnorm\alpha{a_K}(x_K)+\Ynorm\alpha{a_K}(y_K)$, as in \cref{ch21:def:two-grade-datum}. Then, for $1\le k\le K$,
\begin{equation}\label{ch25:eq:exact-prefix-polarization}
 \mathcal E_{K,K}-\mathcal E_{K,k-1}=\Bigl(\sum_{j=k}^Kd_j,\ \sum_{j=k}^K\bigl\{\Polarized{a_K}(x_{j-1},d_j)+\Duhamel{a_K}(d_j,d_j)\bigr\}\Bigr).
\end{equation}
For every $\eta>0$,
\begin{equation}\label{ch25:eq:enhanced-prefix-error}
 \lim_{k\to\infty}\sup_{K\ge k}\nu_K\bigl\{\Xnorm\alpha{a_K}(x_K-x_{k-1})+\Ynorm\alpha{a_K}(y_K-y_{k-1})>\eta\bigr\}=0,
\end{equation}
and $\rho(R)=\sup_{K\ge0}\nu_K\{\mathsf R_K>R\}$ tends to zero as $R\to\infty$. All norms include the physical first differences and shifts. For each fixed $q$, the laws of the arrays $A_q$ converge, on a fixed compact set, to the law $\pi_q$ (\cref{ch12:thm:representative-prefixes}), and their smooth cardinal interpolants satisfy the uniform consistency and the deterministic norm bound of \cref{ch25:lem:fixed-smooth-prefix}. In this joint realization, the configuration $e^{a_KA_K}$ on $\Lat{nB^K}$ is gauge equivalent to $U$ on every sample. The constants and the rates of convergence in these statements are taken at fixed coarse side and fixed coupling, uniformly in $K$.
\end{theorem}

\begin{proof}
Summing \eqref{ch25:eq:quadratic-increment} over $k\le j\le K$ gives \eqref{ch25:eq:exact-prefix-polarization}. We apply \cref{ch25:thm:all-prefix-first-grade,ch25:thm:both-enhanced-tails} with $T=T_0$. The first component in \eqref{ch25:eq:enhanced-prefix-error} tends to zero by Markov's inequality and \cref{ch25:thm:all-prefix-first-grade}. For the second component we apply \cref{ch25:thm:both-enhanced-tails} separately to the two sums in \eqref{ch25:eq:exact-prefix-polarization}, with threshold $\eta/3$ for each of the three contributions, and use a union bound. This proves \eqref{ch25:eq:enhanced-prefix-error}.

For the tightness, let $\varepsilon>0$ and choose $k$ such that the probability in \eqref{ch25:eq:enhanced-prefix-error} with $\eta=1$ is less than $\varepsilon$ for all $K\ge k$. The array $A_{k-1}$ lies in a fixed compact set, and $x_{k-1}=P_\cdot^{a_K}(f|_{a_K})$, where $f$ is its cardinal interpolant. By \cref{ch25:lem:fixed-smooth-prefix}, $\norm{\mathcal E_{K,k-1}}_{\mathrm{fl},a_K}\le C_k$ for a deterministic $C_k$ that does not depend on $K$. By the triangle inequality, $\mathsf R_K\le C_k+1$ outside the exceptional event. The finitely many $K<k$ have bounded arrays, so their linear heat evolutions and quadratic Picard terms have a common finite bound. This proves that $\rho(R)\to0$. The fixed-scale convergence assertions are \cref{ch12:thm:representative-prefixes} applied to the family $\RepMap$ at the classical depths $J(K-j)$. For the samplewise comparison, use the joint realization of \cref{ch12:rem:joint-haar-realization}: take the terminal reconstructed configuration $U_K=e^{a_KA_K}$, an independent Haar fine-lattice gauge transformation $h$, and set $U=U_K^h$. Gauge invariance of $\nu_K$ and equality of the terminal orbit laws give $\Law(U)=\nu_K$. The block maps commute with gauge transformations, so all intermediate reconstructed fields are gauge equivalent to the corresponding block fields of this same $U$, through restrictions of $h$. Thus all joint gauge-invariant observables agree sample by sample in this realization; the reconstruction variables need not be functions of $U$.
\end{proof}

\section{Convergence under the conditioned measure}\label{ch25:sec:conditioned}

We first state an approximation lemma for laws, a version of the standard approximation theorem for weak convergence (compare \cite[Theorem~3.2]{Billingsley1999}). In that theorem the limit of the approximating laws is assumed to exist; here its existence is part of the conclusion, so we include the proof. For a metric space $E$ let $\mathscr L$ be the set of functions $f:E\to\R$ with $\norm f_\infty\le1$ and Lipschitz constant at most one, and let $d_{\mathrm{BL}}(\mu,\nu)=\sup_{f\in\mathscr L}\abs{\int f\,d\mu-\int f\,d\nu}$ be the bounded-Lipschitz distance between probability measures on $E$.

\begin{lemma}\label{ch25:lem:probability-approximation}
Let $(E,d)$ be a complete separable metric space. For each $K\ge0$ let $Z_K$ be an $E$-valued random variable with law $\mu_K$, and for $0\le k\le K$ let $Z_{K,k}$ be $E$-valued random variables defined on the same probability space as $Z_K$. Suppose that for each fixed $k$ the laws of $Z_{K,k}$ converge weakly as $K\to\infty$, that the union over $K\ge k$ of the supports of these laws has compact closure, that each $\mu_K$ has compact support, and that for every $\eta>0$
\[
 \lim_{k\to\infty}\sup_{K\ge k}\Prob\{d(Z_K,Z_{K,k})>\eta\}=0.
\]
Then $\mu_K$ converges weakly to a probability measure on $E$.
\end{lemma}

\begin{proof}
We show that $(\mu_K)$ is a Cauchy sequence for $d_{\mathrm{BL}}$ and is tight, and then identify the limit.

\paragraph{Step 1: the Cauchy property.}
For $f\in\mathscr L$ and $\eta>0$ we have
\[
 \abs{\E f(Z_K)-\E f(Z_{K,k})}\le\eta+2\Prob\{d(Z_K,Z_{K,k})>\eta\}.
\]
Fix $k$, and let $C_k$ be the compact closure of the union of the supports of the laws of $Z_{K,k}$, $K\ge k$. Given $\varepsilon>0$, let $x_1,\ldots,x_N$ be a finite $\varepsilon$-net of $C_k$. We group the functions $f\in\mathscr L$ according to the values $f(x_1),\ldots,f(x_N)$ rounded to multiples of $\varepsilon$. There are finitely many groups, and two functions in the same group differ by at most $3\varepsilon$ on $C_k$. Choosing one representative in each group and applying weak convergence to the finitely many representatives, we find that $\sup_{f\in\mathscr L}\abs{\E f(Z_{K,k})-\E f(Z_{K',k})}\le6\varepsilon+o(1)$ as $K,K'\to\infty$. Combining the two bounds and letting first $K,K'\to\infty$ with $k$ fixed, then $k\to\infty$, and then $\eta,\varepsilon\to0$, we obtain that $(\mu_K)$ is a Cauchy sequence for $d_{\mathrm{BL}}$.

\paragraph{Step 2: tightness.}
Fix $\varepsilon>0$, and choose increasing $k_h$ such that $\Prob\{d(Z_K,Z_{K,k_h})>2^{-h}\}\le\varepsilon2^{-h}$ for all $K\ge k_h$. Let $C_h$ be the compact closure of the union of the supports of the laws of $Z_{K,k_h}$, $K\ge k_h$, together with the supports of the finitely many $\mu_K$ with $K<k_h$. For $K\ge k_h$ we have $d(Z_K,C_h)\le2^{-h}$ unless $d(Z_K,Z_{K,k_h})>2^{-h}$, and for $K<k_h$ we have $Z_K\in C_h$ almost surely. By the union bound, the closed set
\[
 C_\varepsilon=\bigcap_{h\ge1}\{z:d(z,C_h)\le2^{-h}\}
\]
has $\mu_K$-mass at least $1-\varepsilon$ for every $K$. It is totally bounded: for a given tolerance, choose $h$ large and a finite net of the compact set $C_h$. Since $C_\varepsilon$ is closed in a complete space, it is compact. Hence $(\mu_K)$ is tight.

\paragraph{Step 3: the limit.}
By Prokhorov's theorem \cite{Prokhorov1956}, in the direction that holds on every metric space \cite[Theorem~5.1]{Billingsley1999}, every subsequence of $(\mu_K)$ has a further subsequence that converges weakly to a probability measure. By Step~1, $\int f\,d\mu_K$ converges for every $f\in\mathscr L$, so any two subsequential limits $\mu$ and $\mu'$ satisfy $\int f\,d\mu=\int f\,d\mu'$ for all bounded Lipschitz $f$. For a closed set $F$, the functions $\max(0,1-m\,d(\cdot,F))$ decrease to $\one_F$ as $m\to\infty$, so $\mu(F)=\mu'(F)$. Closed sets form a $\pi$-system generating the Borel $\sigma$-algebra, so $\mu=\mu'$. Since every subsequence has a further subsequence converging weakly to the same limit, the whole sequence converges weakly to it.
\end{proof}

\begin{proof}[Proof of \cref{ch25:thm:selected-loop-limit}]
We compare $W_K$ with the Wilson loops of the flow started from the finite-scale reconstruction from the first $q$ RG steps. By \cref{ch25:thm:finite-mesh-prefix-control} and the stability of flowed Wilson loops, this approximation is uniform in $K$. We then identify the limit law of the approximation at fixed $q$ and apply \cref{ch25:lem:probability-approximation}. We fix a horizon $T_0>0$ and use \cref{ch25:thm:finite-mesh-prefix-control} with it.

\paragraph{Step 1: comparison with finite-scale reconstructions.}
On the same probability space, let $W_K^{[q]}$ be the vector of the same characters of holonomies for the Wilson flow on $\Lat{nB^K}$ started from
\[
 U_K^{[q]}=\exp\bigl(a_KI_{a_q\to a_K}A_q\bigr),
\]
and let $D_{K,q}=\norm{\mathcal E_{K,K}-\mathcal E_{K,q}}_{\mathrm{fl},a_K}$. The Wilson flow commutes with lattice gauge transformations and characters of holonomies are gauge invariant. Since $e^{a_KA_K}$ is gauge equivalent to $U$ (\cref{ch25:thm:finite-mesh-prefix-control}), $W_K$ is also the vector of Wilson loops of the flow started from $e^{a_KA_K}=e^{a_Kx_K(0)}$, while $U_K^{[q]}=e^{a_Kx_q(0)}$. On the event $\{\mathsf R_K\le R,\ D_{K,q}\le\eta\le1\}$ both flow data $\mathcal E_{K,K}$ and $\mathcal E_{K,q}$ have norm at most $R+1$. By \cref{ch22:cor:bounded-input-trace-stability} there exist $a_*>0$ and $C_R$ such that $\abs{W_K-W_K^{[q]}}\le C_R\eta$ on this event whenever $a_K\le a_*$. These constants depend on $R$, the loops, the characters, the times, and the deterministic data of the flow, but not on $q$, on the higher derivatives of the finite-scale reconstruction, or on the coupling. Thus for $f\in\mathscr L$ the replacement error is at most
\begin{equation}\label{ch25:eq:observable-prefix-BL-bound}
 C_R\eta+2\rho(R)+2\nu_K\{D_{K,q}>\eta\}.
\end{equation}
We choose $R$ first, then $\eta$, and then $q$, increasing $q$ until $a_q\le a_*$; then $a_K\le a_*$ for all $K\ge q$. By \cref{ch25:thm:finite-mesh-prefix-control}, the last term in \eqref{ch25:eq:observable-prefix-BL-bound} tends to zero as $q\to\infty$, uniformly in $K\ge q$. In particular, for every $\eta'>0$, $\lim_{q\to\infty}\sup_{K\ge q}\nu_K\{\abs{W_K-W_K^{[q]}}>\eta'\}=0$.

\paragraph{Step 2: the limit at fixed $q$.}
Fix $q$. The vector $W_K^{[q]}$ is a function of the array $A_q$, which lies in a fixed compact set. By \cref{ch25:lem:fixed-smooth-prefix}, applied with $h=a_q$, these functions converge as $K\to\infty$, uniformly on that compact set, to the continuous map $G_q$ of the statement. By \cref{ch12:thm:representative-prefixes} the law of $A_q$ converges weakly to $\pi_q$. Together, these two facts imply that $\Law(W_K^{[q]})\Rightarrow(G_q)_\#\pi_q$. All the vectors $W_K$ and $W_K^{[q]}$ take values in the compact box $\prod_i\{w\in\C:\abs w\le\chi_i(\Id)\}$. We apply \cref{ch25:lem:probability-approximation} in this box, with $Z_K=W_K$ and $Z_{K,q}=W_K^{[q]}$; its hypotheses were verified in Step~1 and above. Hence the law of $W_K$ converges weakly. Applying the same argument to the union of two lists of loops proves the consistency under finite unions and projections. Taking $K\to\infty$ at fixed $q$ in the bound \eqref{ch25:eq:observable-prefix-BL-bound}, we find that the $d_{\mathrm{BL}}$-distance between the limit law of $W_K$ and $(G_q)_\#\pi_q$ is at most $C_R\eta+2\rho(R)+2\sup_{K\ge q}\nu_K\{D_{K,q}>\eta\}$. This tends to zero in the order $R$, $\eta$, $q$ chosen above, which identifies the limit law of $W_K$ as the limit of $(G_q)_\#\pi_q$.

\paragraph{Step 3: moment generating functions.}
Let $D\ge\max_i\chi_i(\Id)$. On the box, $\abs{\exp(z\cdot w)}\le e^{D\norm z_1}$, and on $\{\norm z_1\le Z\}$ the function $z\mapsto\exp(z\cdot w)$ is Lipschitz with constant at most $De^{DZ}$, uniformly in $w$. Weak convergence of the laws of $W_K$ implies convergence of the moment generating functions at each $z$. With the common Lipschitz constant and a finite net of $z$, we obtain uniform convergence on $\{\norm z_1\le Z\}$. On the ball where $e^{D\norm z_1}-1<1/2$, we have $\abs{\E\exp(z\cdot W_K)-1}\le e^{D\norm z_1}-1<1/2$, so the logarithm with value zero at the origin is defined and holomorphic. Cauchy's formula on a smaller ball gives the convergence of every finite logarithmic derivative, that is, of the cumulants.
\end{proof}

\section{Removal of the small-field conditioning}\label{ch25:sec:unconditioning}

\begin{proof}[Proof of \cref{ch25:thm:original-loop-stitching}]
We first bound the small-field failure probability, then compare conditioned and unconditioned expectations at the same fine lattice, and finally pass to the limit, first in $K$ and then in $r$.

\paragraph{Step 1: the failure probability.}
\Cref{ch20:thm:literal-payment} implies that, for every $u\in4\N$ with $u\ge n_{\min}$ and every $K'\ge0$, we have $\mu_{uB^{K'},\gamma}(S_{uB^{K'},u,\gamma}^c)\le F_\gamma(u)$, uniformly in $K'$. For fixed $\gamma>0$ both terms of $F_\gamma(u)$ tend to zero as $u\to\infty$. For the second term, with $v=\log u$, the exponent is $3v-(a_{\mathrm w}/4)(v+\log(M/\gamma))^2$, which tends to $-\infty$. Let $r_0$ be such that $n_r\ge n_{\min}$ and $F_\gamma(n_r)<1$ for $r\ge r_0$. For $r\ge r_0$ and $K\ge r$ the conditioned hierarchy with coarse side $n_r$ has $K-r$ RG steps and fine side $n_rB^{K-r}=n_*B^K=N_K$. Applying the bound with $u=n_r$ and $K'=K-r$, we obtain $e_{K\mid r}\le F_\gamma(n_r)$. This bounds the probability of the complement of the event that defines $\nu_{K\mid r}$, including its initial test and the tests at the end of each RG step.

\paragraph{Step 2: conditioning at a fixed fine lattice.}
For $K\ge r$, the observable $W_K=(W_{K,1},\ldots,W_{K,m})$ under $\nu_{K\mid r}$ is the same measurable function of the configuration on $\Lat{N_K}$ as under $\mu_{N_K,\gamma}$. \Cref{ch02:lem:bounded-transfer}, applied to the measure $\mu_{N_K,\gamma}$, the event $S_{N_K,n_r,\gamma}$, and this map, gives, for every bounded complex measurable $f$ on the range of $W_K$,
\begin{equation}\label{ch25:eq:same-cutoff-transfer}
 \bigl\lvert\E_{\mu_{N_K,\gamma}}f(W_K)-\E_{\nu_{K\mid r}}f(W_K)\bigr\rvert\le2\norm f_\infty e_{K\mid r}.
\end{equation}
The events for different $r$ need not be nested.

\paragraph{Step 3: the Cauchy property of the limits.}
We take $f(w)=\exp(\sum_iz_iw_i)$, so that $\norm f_\infty\le e^{DR}$ on $\{\sum_i\abs{z_i}\le R\}$. For $K\ge\max(r,r')$, we compare both conditioned expectations with the same unconditioned expectation in \eqref{ch25:eq:same-cutoff-transfer} and obtain
\[
 \sup_{\sum_i\abs{z_i}\le R}\bigl\lvert\E_{\nu_{K\mid r}}e^{\sum_iz_iW_{K,i}}-\E_{\nu_{K\mid r'}}e^{\sum_iz_iW_{K,i}}\bigr\rvert\le2e^{DR}\bigl(e_{K\mid r}+e_{K\mid r'}\bigr).
\]
At fixed $r$ and $r'$ the conditioned moment generating functions converge uniformly by \cref{ch25:thm:selected-loop-limit}, applied with coarse side $n_r$, respectively $n_{r'}$. Letting $K\to\infty$ and using Step~1, we obtain the estimate of the theorem for $Z_r^{\mathrm{sel}}$ and $Z_{r'}^{\mathrm{sel}}$. In particular these functions form a uniform Cauchy family on every ball as $r,r'\to\infty$.

\paragraph{Step 4: the limit law.}
We show that the laws of $W_K$ under $\mu_{N_K,\gamma}$ converge. For $r\ge r_0$ let $\rho_r$ be the weak limit of the laws of $W_K$ under $\nu_{K\mid r}$, which exists by \cref{ch25:thm:selected-loop-limit}. For $f\in\mathscr L$, by \eqref{ch25:eq:same-cutoff-transfer} and Step~1, we have $\abs{\E_{\mu_{N_K,\gamma}}f(W_K)-\E_{\nu_{K\mid r}}f(W_K)}\le2F_\gamma(n_r)$ for all $K\ge r$. Letting $K\to\infty$, we obtain
\[
 \limsup_{K,K'\to\infty}\bigl\lvert\E_{\mu_{N_K,\gamma}}f(W_K)-\E_{\mu_{N_{K'},\gamma}}f(W_{K'})\bigr\rvert\le4F_\gamma(n_r),
\]
and the right side tends to zero as $r\to\infty$. Hence $\E_{\mu_{N_K,\gamma}}f(W_K)$ converges for every bounded Lipschitz $f$. The vectors $W_K$ take values in the compact box $\prod_i\{w\in\C:\abs w\le\chi_i(\Id)\}$, so every subsequence of their laws has a weakly convergent further subsequence. All these subsequential limits agree on bounded Lipschitz functions, and therefore coincide, as in Step~3 of the proof of \cref{ch25:lem:probability-approximation}. Hence the laws of $W_K$ under $\mu_{N_K,\gamma}$ converge weakly to a unique probability measure $\rho$ on the box. Passing to the limit $K\to\infty$ in the bound above also gives $d_{\mathrm{BL}}(\rho,\rho_r)\le2F_\gamma(n_r)$.

\paragraph{Step 5: moment generating functions and consistency.}
Weak convergence to $\rho$ implies pointwise convergence of the unconditioned moment generating functions. Their common Lipschitz constant on $\{\sum_i\abs{z_i}\le R\}$ is at most $De^{DR}$, so the finite-net argument of the proof of \cref{ch25:thm:selected-loop-limit} gives uniform convergence on this set. Further, letting $K\to\infty$ in \eqref{ch25:eq:same-cutoff-transfer} at fixed $r$, we find
\[
 \sup_{\sum_i\abs{z_i}\le R}\Bigl\lvert\int e^{\sum_iz_iw_i}\,d\rho(w)-Z_r^{\mathrm{sel}}(z)\Bigr\rvert\le2e^{DR}F_\gamma(n_r),
\]
which shows how the error at a fixed coarse side disappears as $r\to\infty$. For a subfamily of the loops, the laws at each fixed $K$ are coordinate projections of the laws of the larger family. Coordinate projection is continuous on the compact box, so the weak limits have the same relation. This proves the consistency under taking subfamilies. Along the limit only the coarse side $n_r$ changes, within the single sequence $n_*B^r$.
\end{proof}

\section{Compact intervals of couplings and couplings below a finite bound}\label{ch25:sec:coupling}

The results above use the parameters of \cref{ch20:thm:common-parameters}, chosen for couplings $0<\gamma\le\gamma_0\le1$, and their constants depend on the fixed coupling. This section gives two extensions. The first concerns the parameters of \cref{ch20:thm:finite-ceiling-parameters}, chosen for couplings up to an arbitrary finite bound $\Gamma$, and shows that the truncation and tightness estimates hold uniformly for $\gamma$ in a compact interval $[\gamma_-,\gamma_+]\subset(0,\Gamma]$. This uniformity requires checking how each constant depends on the coupling; taking the supremum of constants obtained at fixed coupling would not suffice. The second extension states that all fixed-coupling results of this section hold for these parameters at every fixed $\gamma\le\Gamma$.

\begin{lemma}\label{ch25:lem:finite-ceiling-finite-mesh-estimates}
Fix $L>0$, an odd integer $M\ge3$, and $0<\Gamma<\infty$, and let $J$, $B=M^J$, $\Theta$, $g_*$, and $n_\Gamma$ be as in \cref{ch20:thm:finite-ceiling-parameters}. Fix a horizon $T_0>0$ and an interval $I=[\gamma_-,\gamma_+]\subset(0,\Gamma]$ with $\gamma_->0$, and fix exponents $1/2<\alpha<2/3$, $\beta=\alpha-1/2$, $0<\sigma<1-\alpha$, and $0<\tau<\min\{\sigma,1/2,\lambda_{\mathrm{anc}}\}$. There is a threshold $n_I\ge n_\Gamma$, which does not depend on $\gamma\in I$, such that the following holds for every coarse side $n\in4\N$ with $n\ge n_I$. Put $H=L/n$ and $a_j=HB^{-j}$. Under $\nu_{nB^k,n,\gamma}$ use the arrays $A_j=\widehat\theta_j/a_j$ of the coarse-to-fine reconstruction, and on the fine mesh $a=a_k$ set
\[
 x_j=P_\cdot^aI_{a_j\to a}A_j,\qquad y_j=\Duhamel a(x_j,x_j),\qquad
 d_{k,q}=\Xnorm\alpha a(x_k-x_q)+\Ynorm\alpha a(y_k-y_q),\quad 0\le q\le k,
\]
with norms on $[0,T_0]$ that include all first differences and shifts. Then every estimate of \cref{ch25:lem:ordered-product-inventory,ch25:thm:all-prefix-first-grade,ch25:thm:both-enhanced-tails} holds with constants that are uniform for $\gamma\in I$, and with the coupling factors displayed there. In particular, for each $\eta>0$ there exist $b<\infty$, $C_{I,\eta}<\infty$, $0<\xi<\tau$, and $\delta>0$ such that
\begin{equation}\label{ch25:eq:finite-ceiling-compact-tail}
 \sup_{\gamma\in I}\sup_{k\ge q}\nu_{nB^k,n,\gamma}\{d_{k,q}>\eta\}\le C_{I,\eta}\bigl[(1+q)^b(a_q^\delta+a_q^{\tau-\xi})+a_q^\xi\bigr],
\end{equation}
and the right side tends to zero as $q\to\infty$. Further, the norms of the flow data are tight uniformly in $\gamma\in I$:
\begin{equation}\label{ch25:eq:finite-ceiling-radius-tightness}
 \lim_{R\to\infty}\sup_{\gamma\in I,\,k\ge0}\nu_{nB^k,n,\gamma}\bigl\{\Xnorm\alpha{a_k}(x_k)+\Ynorm\alpha{a_k}(y_k)>R\bigr\}=0.
\end{equation}
All constants may depend on $I$, $L$, $n$, $M$, $J$, $\Theta$, $T_0$, the exponents, and the moment orders. They do not depend on $\gamma\in I$, $k$, the classical depth, or the ratio of the fine mesh to $a_j$. For a one-point interval $I=\{\gamma\}$ this gives the assertions at every fixed $\gamma\in(0,\Gamma]$.
\end{lemma}

\begin{proof}
We go through the inputs of \cref{ch25:lem:ordered-product-inventory,ch25:thm:all-prefix-first-grade,ch25:thm:both-enhanced-tails} and check that their constants, including the constants in the conditional maximal estimates, are uniform on $I$. Let $g_\pm=\sqrt{\gamma_\pm/L}$ and $\kappa=a_{\mathrm{cap}}\sqrt B<1$.

\paragraph{Step 1: cutoffs and amplitude bounds.}
The cutoffs in the definition of the small-field event differ from $p(t_j)=A_{\mathrm w}\log(1/t_j)$ by at most a fixed $c_J$. Let $p_{\max,j}$ be the largest of them in the $j$th RG step. We have
\begin{equation}\label{ch25:eq:finite-ceiling-cuts-caps}
 \begin{gathered}
 t_j^2=\frac{\gamma}{MnB^{j-1}},\qquad
 p(t_j)=\frac{A_{\mathrm w}}2\bigl[\log(Mn/\gamma)+(j-1)\log B\bigr],\qquad
 p_{\max,j}\le P_I(1+j),\\
 \frac{\bar b_j}{\sqrt{a_j}}\le C\bigl[rH^{-1/2}\kappa^j+g_+P_I(1+j)\bigr],\qquad
 \frac{\bar b_j}{g_j}\le C\bigl[r(g_-\sqrt H)^{-1}\kappa^j+P_I(1+j)\bigr].
 \end{gathered}
\end{equation}
Here the amplitude bounds are those of \cref{ch12:lem:backward-law,ch14:lem:backward-caps-and-means}; we used $ra_{\mathrm{cap}}^j/\sqrt{a_j}=rH^{-1/2}\kappa^j$, and the first level is included by enlarging $C$. For every fixed integer $v$ we have $p_{\max,j}^v\le C_{I,v}a_j^{-1}$, since $\sup_jHB^{-j}(1+j)^v<\infty$. None of these bounds requires $\gamma_+\le1$.

\paragraph{Step 2: hypotheses of the conditional estimates.}
The conditional fluctuation potential, the lower bound $\Id/2$ on its Hessian in $w$, the conditional means, the local bounds on derivatives of the conditional log-density, and the volume-normalized column sums are given by \cref{ch10:thm:complete-white-law,ch10:thm:actual-means-and-scores,ch12:thm:replacement-family,ch23:lem:kernel-reserve}. Their hypotheses are the fixed domains and finitely many smallness conditions on $t[p(t)+c_J]^v$, including \eqref{ch23:eq:implemented-gates}. We choose a small $t_*>0$ such that these conditions hold for $0<t\le t_*$. We require $n\ge\gamma_+/(Mt_*^2)$, so that $t_1^2=\gamma/(Mn)\le t_*^2$ for all $\gamma\in I$, together with the thresholds on the coarse side and on the levels in \cref{ch20:thm:finite-ceiling-parameters}; this defines $n_I$. Then every conditional fluctuation kernel at a finer level satisfies these hypotheses, for every value of the coarser field. Factors that depend only on coarser fields cancel in a normalized conditional kernel; no factor that depends on $w$ is dropped.

\paragraph{Step 3: uniform maximal constants.}
In \cref{ch23:lem:input-maxima} the deterministic moduli contain only the fixed coefficients, powers of $g_3$, and powers of $p_{\max,j}$. By Step~1 they give the same normalized modulus $C_Ia_j^{-30}$ in space and time as in the proof of that lemma. A physical net of spacing $c_Ia_j^{30}$ has at most $C_I(1+La_j^{-30})^3(1+T_0a_j^{-30})$ points, and the logarithm of this number is at most $C_I\log(2+L/a_j)$. The part with short times is estimated at the outputs on the mesh $a_j$ before this net is used. The conditional linear and quadratic concentration of \cref{ch02:thm:reflecting-concentration}, with the Hessian lower bound $1/2$, followed by a union bound and the deterministic modulus, gives maximal constants that are uniform on $I$. For the mixed linear Duhamel terms, \cref{ch23:lem:coefficient-cover,ch23:lem:coefficient-chaining} also give an alternative proof with constants independent of the coupling.

Let $\widetilde x_j=x_{j-1}+r_j$. The three ordered terms $\Duhamel a(\widetilde x_j,r_j)$, $\Duhamel a(r_j,\widetilde x_j)$, and $\Duhamel a(r_j,r_j)$ of \cref{ch24:thm:ordered-rough-return}, with their propagation through the coarser levels as in that theorem, are estimated separately there. The cross term satisfies $\Polarized a(x_{j-1},r_j)=\Duhamel a(\widetilde x_j,r_j)+\Duhamel a(r_j,\widetilde x_j)-2\Duhamel a(r_j,r_j)$, which explains the factor $4$ in \eqref{ch25:eq:rough-two-responses}. For each of these three terms the ratio of the contribution of short times to the scale of the estimate is at most $C_I(1+j)a_{j-1}^4$ (see \eqref{ch24:eq:microscopic-cover-ratio}). A single threshold on the level makes it small, and the finitely many coarser levels are handled by increasing $C_I$. The normalized modulus is $C_Ia_{j-1}^{-7}$, and a net of spacing $c_Ia_{j-1}^{12}$ has at most $C_Ia_{j-1}^{-48}$ points (see \eqref{ch24:eq:net-cardinality}). Conditional concentration, the union bound, and the modulus give the same conditional moments as in that theorem, now uniformly on $I$. In \cref{ch24:thm:full-smoother-return} the normalized modulus is $C_Ia_j^{-4}$, and a net of spacing $c_Ia_j^8$ has at most $C_Ia_j^{-32}$ points (see the estimates following \eqref{ch24:eq:static-micro}); this covers its centered terms. The estimates of \cref{ch24:lem:signed-heat-defect} and the coefficient estimates of \cref{ch24:thm:ancestor-gram-rows} are deterministic under the same amplitude bounds. Their conditional drifts keep the explicit terms
\[
 a_{\mathrm{cap}}^2\bar b_{i-1}^3+g_i^2\bar b_{i-1}+g_i^3p_{\max,i}^3.
\]
These arguments use $g_->0$ only to bound the inverse coupling in $\bar b_j/g_j$, and $g_+<\infty$ only in upper bounds.

\paragraph{Step 4: the factor bounds.}
By Steps~1--3, the four-term decomposition of \cref{ch23:lem:four-piece-increment} and \cref{ch23:thm:fresh-and-mixed-rows,ch23:thm:centered-residual,ch23:thm:fresh-square} give, in the notation of \cref{ch25:lem:ordered-product-inventory},
\[
\begin{split}
 S_{p,j}&\le C_{I,p}(1+j)^{1/2}a_j^\beta,\\
 Z^+_{p,j}&\le C_{I,p}(1+j)^3(a_j^\alpha+a_j^{1/2}),\\
 Z^-_{p,j}&\le C_{I,p}(1+j)^3(a_j^\sigma+a_j^{1/2}),\\
 R_j&\le C_I(1+j)a_j^\beta,\\
 U_{p,j}&\le C_{I,p}(1+j)^ba_j^\tau,\\
 \sum_{j\ge q}W_j&\le C_{I,\zeta}(1+q)^ba_q^\zeta\qquad(0<\zeta<\min(2\beta,\lambda_{\mathrm{anc}})).
\end{split}
\]
For the last line we insert \eqref{ch25:eq:finite-ceiling-cuts-caps} into the sum over earlier levels in \cref{ch24:thm:ordered-rough-return}, with factor $\qanc^{\,j-1-i}$, keeping the term from the coarse field. A convolution of two geometric sequences multiplied by polynomials decays with every exponent strictly below the smaller of the two exponents. Explicitly, if $\lambda=-\log\qanc/\log B$, $\varrho>\zeta$, and $\lambda>\zeta$, then
\[
 \frac{\qanc^{\,j-1-i}a_i^\varrho}{a_j^\zeta}=H^{\varrho-\zeta}B^\zeta B^{-(\lambda-\zeta)(j-1-i)}B^{-(\varrho-\zeta)i}.
\]
We bound the sum over $i$ by dropping the first geometric factor, which is at most one, and summing the second. The polynomial factors contribute at most $(1+j)^b$. The term from the coarse field is geometric by itself.

\paragraph{Step 5: the ordered products.}
With these factors, each of the sixteen ordered products is bounded by a constant, uniform on $I$, times the entry of the table in \cref{ch25:lem:ordered-product-inventory}(5). Indeed, the proof of that table uses only the product inequality, whose constant does not depend on the coupling, and the following inputs. For $(s,s)$ it uses \cref{ch23:thm:fresh-square}, including the conditional mean; for $(s,r)$ and $(r,s)$, the two ordered estimates with a predictable background from \cref{ch23:thm:fresh-and-mixed-rows}; for $(r,r)$, the separate estimate for $\Duhamel a(r_j,r_j)$ in \cref{ch24:thm:ordered-rough-return}; for $(u,u)$, the pathwise bound on $\mathcal U_j$ and one moment; and for the remaining products, conditional estimates, the deterministic bound on $r_j$, or the Cauchy--Schwarz inequality under the same measure. No product of first moments of unrelated quantities occurs. The hypotheses of all these inputs were verified above, without an upper bound $\gamma\le1$. Every entry is summable with a positive power of $a_j$, after an arbitrarily small loss in the exponent.

\paragraph{Step 6: the truncation error.}
By Minkowski's inequality applied to $d_j=s_j+z_j+r_j+u_j$, we obtain the bounds on partial sums of the increments of the linear heat evolution, and all fixed moments of $\Xnorm\alpha a(x_j)$, uniformly on $I$. The term of the coarse field is bounded deterministically by $C_{H,T_0,\alpha}r/H$. At the fixed order $p=2$ the factor bounds have constants uniform on $I$, and the constant of the product inequality does not depend on the coupling. Hence the proof of \cref{ch25:thm:both-enhanced-tails} gives its bounds on first moments uniformly on $I$: the cross terms with $s_j$ and $z_j$ are bounded by their conditional estimates times the moments of the background radius, the cross term with $r_j$ is bounded by $4W_j$, and the cross term with $u_j$ is bounded, by the Cauchy--Schwarz inequality, by $C_I(1+j)^ba_j^\tau$. By \eqref{ch25:eq:geometric-sums}, for every $v>0$,
\[
 \sum_{j\ge q}(1+j)^ba_j^v\le(1+q)^ba_q^v\sum_{h\ge0}(1+h)^bB^{-hv}<\infty.
\]
We apply this to every cross term and every ordered product, with $\delta>0$ smaller than all the positive exponents that occur, and with $\delta\le\tau$.

The identity
\[
 y_k-y_q=\sum_{j=q+1}^k\bigl\{\Polarized a(x_{j-1},d_j)+\Duhamel a(d_j,d_j)\bigr\}
\]
follows from \eqref{ch25:eq:quadratic-increment}. Together with $x_k-x_q=\sum_{j=q+1}^kd_j$ and Markov's inequality, it implies that $\sup_{\gamma\in I}\sup_{k\ge q}\nu_{nB^k,n,\gamma}\{d_{k,q}>\eta\}\le C_{I,\eta}(1+q)^ba_q^\delta$. Since $a_q\le H$, the right side of \eqref{ch25:eq:finite-ceiling-compact-tail} is at least a constant multiple of $(1+q)^ba_q^\delta$, for every choice of $0<\xi<\tau$. This proves \eqref{ch25:eq:finite-ceiling-compact-tail}.

\paragraph{Step 7: tightness.}
For fixed $q$ the array $A_q$ lies in a deterministic compact ball of a finite-dimensional space, uniformly for $\gamma\in I$, by \eqref{ch25:eq:finite-ceiling-cuts-caps}. By \cref{ch25:lem:fixed-smooth-prefix}, its flow data on every finer lattice have a deterministic norm bound $C_q$. We choose $q$ so that the probability in \eqref{ch25:eq:finite-ceiling-compact-tail} with $\eta=1$ is as small as desired, uniformly for $\gamma\in I$ and $k\ge q$. Outside this event the norm $\Xnorm\alpha{a_k}(x_k)+\Ynorm\alpha{a_k}(y_k)$ is at most $C_q+1$. The finitely many $k<q$ have bounded arrays and bounded norms, uniformly on $I$. This proves \eqref{ch25:eq:finite-ceiling-radius-tightness}.
\end{proof}

\begin{lemma}\label{ch25:lem:finite-ceiling-selected-chain}
Fix $L>0$, an odd integer $M\ge3$, and $0<\Gamma<\infty$, let $J$, $B=M^J$, $\Theta$, $g_*$, and $n_\Gamma$ be as in \cref{ch20:thm:finite-ceiling-parameters}, and fix $0<\gamma\le\Gamma$. Then \cref{ch25:lem:ordered-product-inventory,ch25:thm:all-prefix-first-grade,ch25:thm:both-enhanced-tails,ch25:lem:fixed-smooth-prefix,ch25:thm:finite-mesh-prefix-control,ch25:thm:selected-loop-limit,ch25:thm:original-loop-stitching} hold with these parameters in place of those of \cref{ch20:thm:common-parameters}, for coarse sides $n\in4\N$ with $n\ge n_\Gamma$ above finitely many further thresholds, which may depend on $\gamma$. They hold for the same conditional fluctuation kernels, conditional means, laws of finite-scale reconstructions, reconstruction maps, and configurations of the Wilson measure, and their constants have the dependence on the fixed coupling stated in \cref{ch25:sec:setting}. In \cref{ch25:thm:original-loop-stitching} the constants of $F_\gamma$ are those of \cref{ch20:thm:finite-ceiling-payment}. No bound on the norms of the flow data, and no rate of convergence, that is uniform over $\gamma\in(0,\Gamma]$ is asserted.
\end{lemma}

\begin{proof}
From \cref{ch20:thm:finite-ceiling-parameters,ch20:thm:finite-ceiling-payment} we use only the common smallness conditions and the bound on the small-field failure probability. At this fixed coupling, \cref{ch25:lem:finite-ceiling-finite-mesh-estimates} with $I=\{\gamma\}$ supplies the truncation, factor, and tightness estimates once $n\ge n_I$; this is one of the permitted further thresholds. The convergence of the laws of finite-scale reconstructions is \cref{ch12:thm:representative-prefixes}. The smallness condition at the first RG step is $t_1^2=\gamma/(Mn)\le g_*^2$, and $t_j=t_1B^{-(j-1)/2}$ for $j\ge1$. The local estimates on coefficients and means in \cref{ch23:lem:four-piece-increment,ch23:thm:fresh-and-mixed-rows,ch23:thm:centered-residual,ch23:thm:fresh-square,ch24:lem:signed-heat-defect,ch24:thm:ordered-rough-return,ch24:thm:full-smoother-return} use these conditions and the same product domains. Their summations over levels use only $p_j\le C_{\gamma,n,J}(1+j)$, which holds at fixed positive coupling. Thus the factor bounds of \cref{ch25:lem:ordered-product-inventory} and \cref{ch25:thm:all-prefix-first-grade,ch25:thm:both-enhanced-tails} keep their proofs and constants. \Cref{ch25:lem:fixed-smooth-prefix} is deterministic and does not involve the coupling. The proofs of \cref{ch25:thm:finite-mesh-prefix-control,ch25:thm:selected-loop-limit} use only these results, the convergence of the laws of finite-scale reconstructions, and deterministic flow estimates, which do not require a bound on the coupling. The proof of \cref{ch25:thm:original-loop-stitching} uses \cref{ch20:thm:finite-ceiling-payment} in place of \cref{ch20:thm:literal-payment}, at coarse sides $n_r$ tending to infinity; the bound \eqref{ch20:eq:finite-ceiling-absorbed} has the same form as the bound used there.
\end{proof}

\part{The continuum measure}\label{part:continuum}
\chapter{The continuum measure on gauge orbits}\label{ch26:chapter}

In this section we construct the continuum measure $\lambda_{L,\gamma,[n]_M}$ on the trajectory space $\OrbitSpace$ of \cref{s2:def:trajectories} and prove \cref{s2:thm:main}. The main result is \cref{ch26:thm:full-M-ladder}. Fix $L>0$, $\gamma>0$, an odd integer $M\ge3$, and $n\in4\N$. Along the full sequence of lattice sides $N_k=nM^k$, every finite vector of flowed Wilson loops, evaluated on admissible approximations of loops in the sense of \cref{s2:def:approx}, converges in law under the Wilson measure $\mu_{N_k,\gamma}$, jointly with the lattice energies at positive times. The limits are the joint laws of the corresponding continuum observables under one Borel probability measure on $\OrbitSpace$. This measure is the limit of the images of $\mu_{N_k,\gamma}$ under Borel maps $\pi_k$ that are invariant under all lattice gauge transformations. The energies of the trajectories $\pi_k(U)$ are tight at every positive time, and the measure depends only on $L$, $\gamma$, and the class $[n]_M$ of $n$ under the relation $nM^a=n'M^b$.

There are three inputs. The first is the convergence of the joint laws of flowed Wilson loops under the conditioned Wilson measures at a fixed coarse side, proved in \cref{ch25:chapter}, together with the description of these limits through continuum flows started from finite-scale reconstructions (\cref{ch25:thm:finite-mesh-prefix-control,ch25:thm:selected-loop-limit}). Combined with the bounds of \cref{ch20:chapter} on the small-field failure probability, these results give convergence of finite families of flowed loops under the Wilson measures (\cref{ch25:thm:original-loop-stitching}). The second is the deterministic theory of the Wilson flow and its comparison with the Yang--Mills heat flow, from \cref{ch21:chapter,ch22:chapter}. The third is the trajectory-space framework of Cao and Chatterjee \cite{CCState2023v4}: compactness modulo gauge, smoothing by the heat flow at positive times, and the Borel structure of the space of trajectories.

Convergence of finite families of flowed loops does not by itself produce a measure on $\OrbitSpace$. The determining coordinates $w_j$ of \cref{ch26:thm:wilson-borel-space} define a metric $\CoordMetric$ that determines Borel probability measures on $\OrbitSpace$, but the energy $X\mapsto E_L(X(t))$ is not known to be continuous for $\CoordMetric$ or for the Wilson topology. We therefore also use the topology of Cao and Chatterjee on trajectories of Sobolev connections modulo gauge. Compactness of trajectories comes from simultaneous bounds on their energies at the times $s_j=L^22^{-j}$. Energy at each positive time is continuous in the Sobolev trajectory topology because the heat flow regularizes weakly convergent data (\cref{ch26:lem:sobolev-positive-time-energy}), and this identifies the limits of the lattice energies. To realize the limit as a limit of the lattice measures themselves, we construct the maps $\pi_k$ explicitly, by a search over a countable family of smooth trajectories subject to one-sided energy bounds (\cref{ch26:thm:energy-constrained-matching}).

\Cref{ch26:sec:trajectory-space} collects the properties of $\OrbitSpace$ that we use, and \cref{ch26:sec:lattice-observables} the deterministic lattice estimates. \Cref{ch26:sec:conditioned,ch26:sec:measurable-maps,ch26:sec:unconditioning} prove joint convergence of energies and loops under the conditioned Wilson measures, construct the maps $\pi_K$, and remove the conditioning, for the parameters of \cref{ch20:thm:common-parameters}; \cref{ch26:sec:coupling-bound} extends this to couplings below an arbitrary fixed bound and treats general admissible approximations. \Cref{ch26:sec:refinement-sequences} states the resulting limit theorems along the sequences $N_K=n_*M^{JK}$, and \cref{ch26:sec:full-sequence} passes to the full sequence $nM^k$ and completes the proof of \cref{s2:thm:main}. The remaining parts of \cref{s2:thm:further} are proved in \cref{ch26:chapter-properties}. The results of this section are used in \cref{ch29:chapter} and in the weak-coupling analysis of \cref{ch30:chapter,ch31:chapter,ch32:chapter}, mainly through \cref{ch26:thm:tier-one,ch26:thm:finite-ceiling-tier-one,ch26:cor:common-ladder-family,ch26:thm:matched-paths}.

\paragraph{Conventions.}
Constants in deterministic flow estimates depend only on the data listed in each statement, with the dependence described in item (7) of \cref{ch01:conv:constants}. Stochastic convergence moduli and the number of constraints $m(K)$ used to define $\pi_K$ may in addition depend on the fixed coupling, on the parameters of the renormalization group hierarchy, on the base side, and on the observables. We claim no rate of convergence, no convergence of moments of the energy, and no uniformity as $\gamma\to0$. We use the Lie-algebra norm $\abs{\cdot}$ of \cref{ch01:chapter} on connections, and for a lattice potential $A$ at mesh $a$ we write
\[
 \norm A_{C_a^1}=\norm A_\infty+\max_{j\in\{1,2,3\},\ \epsilon\in\{+,-\}}\norm{D_{a,j}^\epsilon A}_\infty,
\]
where $D_{a,j}^\pm$ are the forward and backward physical differences. The finite-difference norms of \cref{ch01:def:enhancement} likewise include both directions and all translates.

\section{The trajectory space and its Borel structure}\label{ch26:sec:trajectory-space}

Recall from \cref{s2:def:trajectories} the space $\SpaceA=C^\infty(\Torus;\su^3)$ of smooth connections, the group $\SpaceG=C^\infty(\Torus;\SU)$ of smooth periodic gauge transformations (including all its connected components), acting by $A^k=kAk^{-1}-(dk)k^{-1}$, and the Yang--Mills heat semigroup $(\Flowcov_t)_{t\ge0}$ on $\SpaceA/\SpaceG$. Global existence of smooth solutions for smooth initial data is due to R\aa de \cite{Rade1992}; we use it in the form of \cite[Theorem 3.14, p.~25]{CCState2023v4}, which also relies on Charalambous and Gross \cite{CharalambousGross2013}. The trajectory space is
\[
 \OrbitSpace=\bigl\{X:(0,\infty)\to\SpaceA/\SpaceG:\ X(t)=\Flowcov_{t-s}X(s)\text{ for all }0<s<t\bigr\},
\]
the Wilson topology $\WilsonTopology$ is the weakest topology for which all the functions $W_{\ell,\chi,t}(X)=\chi(\Hol_\ell X(t))$ are continuous, where $\ell$ ranges over piecewise $C^1$ loops, $\chi$ over characters of finite-dimensional representations of $\SU$, and $t$ over $(0,\infty)$. The energy $E_L$ is defined in \eqref{s2:eq:energy}. Our parallel transport solves $H'(s)=H(s)A(\ell(s))\dot\ell(s)$ with $H(0)=\Id$, as in \cref{ch01:def:orbit-space}, and our gauge variable is the inverse of the one in \cite[(1.1), p.~2]{CCState2023v4}.

In \cite{CCState2023v4}, Cao and Chatterjee introduced trajectories of the heat flow at positive times as a state space for three-dimensional Yang--Mills theory, following the proposal of Charalambous and Gross \cite{CharalambousGross2013} to regularize Wilson loops by the heat flow. We work in their framework. The separation of smooth gauge orbits by holonomies is due to Sengupta \cite{Sengupta1994}; we use it in the formulation of \cite[Lemma 1.2, p.~4]{CCState2023v4}. The compactness of energy sublevel sets modulo gauge is the form of gauge compactness proved in \cite[Theorem 3.8 and Theorem 3.51]{CCState2023v4}, which rests on Uhlenbeck's theorem \cite{Uhlenbeck1982Connections}. We add a countable determining metric, a comparison of its Borel structure with that of the Wilson topology, and the continuity of the energy after a positive time in the form needed below.

\subsection{Sobolev connections modulo gauge}

\begin{definition}\label{ch26:def:sobolev-trajectory-space}
Let $\mathcal G_L^{2,2}$ be the group of all periodic maps $\Torus\to\SU$ of class $W^{2,2}$, including all connected components, and set
\[
 \mathcal H_L=H^1(\Torus;\su^3)/\mathcal G_L^{2,2}.
\]
For $[A_n],[A]\in\mathcal H_L$ we write $[A_n]\rightharpoonup_q[A]$ if there exist representatives $B_n$ of $[A_n]$ and $B$ of $[A]$ such that $B_n\rightharpoonup B$ weakly in $H^1$. The \emph{sequential weak quotient topology} $\mathcal T_q$ on $\mathcal H_L$ is defined by declaring a set $\mathcal U$ open if every sequence $[A_n]\rightharpoonup_q[A]$ with $[A]\in\mathcal U$ eventually lies in $\mathcal U$. We write $\Flowcov^{1,2}_t$, $t\ge0$, for the Yang--Mills heat semigroup on $\mathcal H_L$ of Cao and Chatterjee \cite{CCState2023v4}; the properties of it that we use are recalled, with locators, in \cref{ch26:lem:sobolev-quotient-facts}. Let $\OrbitSpace^{1,2}$ be the set of trajectories $Z:(0,\infty)\to\mathcal H_L$ with $Z(t)=\Flowcov^{1,2}_{t-s}Z(s)$ for all $0<s<t$, with the weakest topology $\mathcal T_{1,2}$ for which every evaluation $Z\mapsto Z(t)$, $t>0$, is continuous into $(\mathcal H_L,\mathcal T_q)$. This is the point-evaluation topology of \cite[Definition 3.70, p.~41]{CCState2023v4}; it is not a topology of uniform weak $H^1$ convergence on time intervals. Finally, let $i^{1,2}:\OrbitSpace\to\OrbitSpace^{1,2}$ send a trajectory of smooth orbits to the trajectory of the Sobolev orbits containing them.
\end{definition}

For a finite energy bound $R$, we write $\Omega_R=\{[A]\in\mathcal H_L:E_L(A)\le R\}$. We also need a countable family of regularized Wilson loop functions on $\mathcal H_L$: let $\Psi_0:\mathcal H_L\to\C^{\N}$ be the map whose components are the functions $[A]\mapsto\chi(\Hol_\ell\Flowcov^{1,2}_v[A])$, where $\ell$ ranges over the countable family of loops of \cref{ch26:thm:wilson-borel-space} below, $v$ over $L^2\mathbb Q_{>0}$, and $\chi$ over the characters of the irreducible representations of $\SU$. The following facts are taken from \cite{CCState2023v4}.

\begin{lemma}\label{ch26:lem:sobolev-quotient-facts}
Let $L>0$. Then the following statements hold.
\begin{enumerate}
\item The group $\mathcal G_L^{2,2}$ coincides with the set of continuous maps $k:\Torus\to\SU$ with a weak derivative such that $k^{-1}dk\in H^1$, and with the set of maps $s\exp\xi$, where $s:\Torus\to\SU$ is smooth and $\xi\in H^2(\Torus;\su)$.
\item Every $A\in H^1(\Torus;\su^3)$ has finite energy, and $\norm{F_A}_2\le C_L(\norm A_{H^1}+\norm A_{H^1}^2)$ with $C_L$ depending only on $L$.
\item The space $(\mathcal H_L,\mathcal T_q)$ is Hausdorff, each $\Omega_R$ is closed and compact metrizable, and the map $\Psi_0$ is continuous and injective, with $\Psi_0(F\cap\Omega_R)$ compact for every closed set $F\subset\mathcal H_L$ and every $R$.
\item For every $v\ge0$ the map $\Flowcov^{1,2}_v$ is continuous on $(\mathcal H_L,\mathcal T_q)$.
\item Restriction to times in $L^2\mathbb Q_{>0}$ is a homeomorphism of $\OrbitSpace^{1,2}$ onto the corresponding space of compatible trajectories at these times, and the Borel $\sigma$-algebra of $(\OrbitSpace^{1,2},\mathcal T_{1,2})$ is generated by the evaluations at these times.
\item For every $t>0$, every orbit $Z(t)$ of a trajectory $Z\in\OrbitSpace^{1,2}$ has a smooth representative, and a $W^{2,2}$ gauge transformation relating two smooth connections is smooth, so that the map $j^{1,2}:\OrbitSpace^{1,2}\to\OrbitSpace$ that replaces each orbit by its smooth representatives is well defined. This map satisfies $j^{1,2}i^{1,2}=\mathrm{Id}$ and $i^{1,2}j^{1,2}=\mathrm{Id}$, it is continuous from $\mathcal T_{1,2}$ to $\WilsonTopology$, and it preserves every function $W_{\ell,\chi,t}$.
\item Every function $W_{\ell,\chi,t}\circ j^{1,2}$ is continuous on $(\OrbitSpace^{1,2},\mathcal T_{1,2})$.
\end{enumerate}
\end{lemma}

\begin{proof}
On the unit torus, (1) is \cite[Definition 3.5 and (3.2), p.~22]{CCState2023v4} (we verify the identification below), (2) is \cite[Lemma 3.7, p.~23]{CCState2023v4}, (3) is \cite[Lemma 3.49, p.~35; Definition 3.50 and Theorem 3.51, pp.~35--36]{CCState2023v4}, (4) is \cite[Lemma 3.68, p.~40]{CCState2023v4}, (5) is \cite[Definitions 3.70 and 3.74, pp.~41--42; Lemmas 3.75 and 3.78, pp.~42--44]{CCState2023v4}, (6) is \cite[Lemma 3.10, p.~24; Lemmas 3.84--3.85, pp.~47--48; Definition 3.86 and Lemmas 3.87--3.89, pp.~48--49]{CCState2023v4}, and (7) is \cite[Definition 3.82, p.~47]{CCState2023v4}. In (3) the countable family of regularized Wilson loop functions may be chosen as above, from our dense loop family, rational positive delays, and all characters. The identity $i^{1,2}j^{1,2}=\mathrm{Id}$ in (6) holds because at each time the smooth representative lies in the given Sobolev orbit. It remains to check the hypotheses of these results and to transfer them to side $L$.

The bundle is trivial, the base is the periodic three-torus, and the group $\SU$ belongs to the class allowed in \cite[Section 1.1, p.~2]{CCState2023v4}. All connected components of the gauge group are included. For $y=x/L$ let $\widetilde A(y)=LA(Ly)$. Differentiating, we find
\[
 F_{ij}(\widetilde A)(y)=L^2F_{ij}(A)(Ly),\qquad E_1(\widetilde A)=LE_L(A),\qquad \widetilde t=t/L^2,
\]
where $\widetilde t$ is the time of the rescaled flow. Gauge transformations transform by composition with $y\mapsto Ly$, and inversion converts the gauge convention of \cite{CCState2023v4} into ours. All results on the unit torus therefore apply at every fixed $L$ to the spaces defined here. For $f_L(y)=f(Ly)$ we have
\[
 \norm{f_L}_{L^p(\mathbb T^3_1)}=L^{-3/p}\norm f_{L^p(\Torus)},\qquad
 \norm{f_L}_{H^1(\mathbb T_1^3)}^2=L^{-3}\norm f_{L^2(\Torus)}^2+L^{-1}\norm{\nabla f}_{L^2(\Torus)}^2 .
\]
Applying the Sobolev inequality $\norm f_p\le C_p\norm f_{H^1}$ on the unit torus for $1\le p\le6$, with compact embedding for $p<6$ \cite[Theorem 3.3, p.~21]{CCState2023v4}, componentwise to Lie-algebra and matrix coefficients, we obtain at each fixed $L>0$
\begin{equation}\label{ch26:eq:sobolev-rescaling}
 \norm f_{L^p(\Torus)}\le C_p\bigl(L^{3/p-3/2}\norm f_{L^2(\Torus)}+L^{3/p-1/2}\norm{\nabla f}_{L^2(\Torus)}\bigr),\qquad 1\le p\le6,
\end{equation}
and the compactness for $p<6$ transfers under the same linear rescaling. Below we use $p=6$ for the gauge group and $p=4$ for the curvature. The constants depend only on $L$, $p$, and the fixed coefficient norms.

We now verify (1), that is, that $\mathcal G^{2,2}_L$ is the full group used in \cite{CCState2023v4}. The description there, as the set of maps $s\exp\xi$ with $s$ smooth (ranging over all components) and $\xi\in H^2$, and as the set of continuous maps with $k^{-1}dk\in H^1$, transfers to side $L$ by composition with $y\mapsto Ly$. A periodic $H^2$ matrix function is continuous, since its Fourier series converges absolutely and uniformly by the Cauchy--Schwarz inequality and $\sum_{p\in\Z^3}(1+\abs p^2)^{-2}<\infty$. For a $W^{2,2}$ group-valued map $k$ we have $dk\in H^1\subset L^6$ by \eqref{ch26:eq:sobolev-rescaling}. The derivative of $k^{-1}dk$ consists of a bounded matrix times $d^2k\in L^2$ and products of two factors $dk$, which lie in $L^3\subset L^2$. This shows that $k^{-1}dk\in H^1$. Conversely, let $k$ be continuous with values in the compact group, with $\alpha=k^{-1}dk\in H^1$. Then $dk=k\alpha\in L^6$, the derivative of this identity consists of $dk\,\alpha\in L^3$ and $k\,d\alpha\in L^2$, and we conclude that $k\in W^{2,2}$. These product identities hold weakly, by smooth convolution and convergence in the displayed Lebesgue norms. This identifies the two groups, including all periodic components. Finally, for (2) we apply \cite[Lemma 3.7]{CCState2023v4} to $\widetilde A$; its only hypothesis is $A\in H^1$ on the unit torus. We then use the scaling of curvature and energy displayed above. The constant $C_L$ depends only on $L$ and the fixed coefficient norms.
\end{proof}

\subsection{The determining metric}

The trajectory space carries the Wilson topology, which is defined by uncountably many functions. The following theorem replaces it, for measure-theoretic purposes, by a countable family.

\begin{theorem}\label{ch26:thm:wilson-borel-space}
Let $L>0$. On piecewise $C^1$ loops $\ell,\ell':[0,1]\to\Torus$ consider the metric
\[
 d_{\mathcal L}(\ell,\ell')=\sup_{u\in[0,1]}d_{\Torus}(\ell(u),\ell'(u))+\int_0^1\abs{\dot\ell(u)-\dot\ell'(u)}\,du .
\]
Fix a countable family of piecewise $C^1$ loops that is dense for $d_{\mathcal L}$ and contains loops of every winding class (such families exist; see the proof), and enumerate its product with $L^2\mathbb Q_{>0}$ as $(\ell_j,t_j)_{j\ge1}$. Set
\[
 w_j(X)=\tfrac12\tr\Hol_{\ell_j}X(t_j),\qquad \CoordMetric(X,Y)=\sum_{j\ge1}2^{-j}\abs{w_j(X)-w_j(Y)},\qquad X,Y\in\OrbitSpace .
\]
Then the following statements hold.
\begin{enumerate}
\item $\CoordMetric$ is a metric on $\OrbitSpace$, and $(\OrbitSpace,\CoordMetric)$ is separable.
\item $(\OrbitSpace,\WilsonTopology)$ is separable, and the identity map from $(\OrbitSpace,\WilsonTopology)$ to $(\OrbitSpace,\CoordMetric)$ is continuous.
\item The Borel $\sigma$-algebras satisfy
\[
 \mathcal B(\CoordMetric)=\sigma(w_j:j\ge1)=\mathcal B(\WilsonTopology).
\]
\item Two Borel probability measures on $\OrbitSpace$ under which all finite vectors $(w_1,\dots,w_b)$ have the same laws are equal. In particular, a Borel probability measure on $\OrbitSpace$ is determined by the joint laws of all finite families of the functions $W_{\ell,\chi,t}$.
\end{enumerate}
\end{theorem}

\begin{remark}\label{ch26:rem:no-polish}
We do not claim that the two topologies coincide, that $\CoordMetric$ is complete, or that $\OrbitSpace$ or $\mathcal H_L$ is a Polish space. Weak convergence on $\OrbitSpace$ is always stated in two forms: against bounded $\WilsonTopology$-continuous functions, and weakly with respect to $\CoordMetric$.
\end{remark}

We call the functions $w_j$ the determining coordinates. Each is one half of a regularized Wilson loop for the fundamental character. The proof of \cref{ch26:thm:wilson-borel-space} uses the reduction of all characters of $\SU$ to the fundamental trace. Let $P_p$ be the polynomials defined by
\[
 P_0(u)=1,\qquad P_1(u)=u,\qquad P_{p+1}(u)=uP_p(u)-P_{p-1}(u).
\]

\begin{lemma}\label{ch26:lem:su2-characters}
The character of every finite-dimensional representation of $\SU$ is a finite sum of the functions $H\mapsto P_p(\tr H)$, $p\ge0$.
\end{lemma}

\begin{proof}
This is the classical highest-weight classification; we include the short argument. If $H$ has eigenvalues $z,z^{-1}$, the recursion shows that $P_p(z+z^{-1})=z^p+z^{p-2}+\dots+z^{-p}$ for $z\ne\pm1$, and by continuity the identity also holds for $z=\pm1$. Averaging a Hermitian inner product over the Haar probability measure makes a finite-dimensional representation $\rho$ unitary. An invariant subspace then has an invariant orthogonal complement, and by induction on the dimension $\rho$ is a direct sum of irreducible representations. If $\rho$ is only continuous, convolving its matrix coefficients with a smooth bump supported near the identity gives a matrix arbitrarily close to $\Id$, and in particular an invertible one. Translating the bump on the left shows that $\rho$ multiplied by this matrix is smooth, which implies that $\rho$ is smooth. In the complexified differential of an irreducible $\rho$ we set $H=d\rho(h)$, $E=d\rho(e)$, $F=d\rho(f)$ for
\[
 h=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad e=\begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad f=\begin{pmatrix}0&0\\1&0\end{pmatrix}.
\]
Then $[H,E]=2E$, $[H,F]=-2F$, $[E,F]=H$, $H^*=H$, and $E^*=F$, the last two because $ih$, $e-f$, and $i(e+f)$ are anti-Hermitian. Since $\exp(2\pi ih)=\Id$, the eigenvalues of $H$ are integers. Let $n$ be the largest one and $Hv=nv$ with $v\ne0$; then $Ev=0$, and by induction, using the commutation relations, we obtain
\[
 EF^qv=q(n-q+1)F^{q-1}v,\qquad \norm{F^{q+1}v}^2=(q+1)(n-q)\norm{F^qv}^2 .
\]
The case $q=0$ shows that $n\ge0$. The vectors $v,Fv,\dots,F^nv$ are nonzero with distinct weights $n,n-2,\dots,-n$, and $F^{n+1}v=0$. Their span is invariant under $H,E,F$. It is also invariant under the group, since every element of $\SU$ is an exponential after unitary diagonalization. By irreducibility the span is the whole space, and the character on $\operatorname{diag}(z,z^{-1})$ is $P_n(z+z^{-1})$. Unitary diagonalization covers every group element.
\end{proof}

\begin{proof}[Proof of \cref{ch26:thm:wilson-borel-space}]
The proof has six steps.

\paragraph{Step 1: a dense family.}
The continuity and separability results \cite[Lemmas 3.24--3.25 and 3.28, p.~28]{CCState2023v4} apply to every fixed smooth connection and character here. A dense countable family of loops can be chosen among polygonal loops whose lifts have vertices in $L\mathbb Q^3$ and rational subdivision parameters, with final vertex equal to the initial vertex plus $Lz$, for every $z\in\Z^3$. To see that this family is dense for $d_{\mathcal L}$, we approximate each $C^1$ piece of a loop by its polygonal interpolant and then perturb the finitely many vertices and subdivision parameters within these dense sets. The first approximation converges uniformly, with derivatives in $L^1$, by uniform continuity of the derivative on each piece; for a fixed interpolant the second does so because the velocities are constant on finitely many intervals. The final vertex is imposed using the same $Lz$. This family contains every winding class and the constant loops at rational points.

\paragraph{Step 2: separation.}
Suppose that $w_j(X)=w_j(Y)$ for all $j$. Fix $t\in L^2\mathbb Q_{>0}$. Then $\tr\Hol_\ell X(t)=\tr\Hol_\ell Y(t)$ for every loop $\ell$ of the dense family, and by the continuity of holonomies in $d_{\mathcal L}$ \cite[Lemmas 3.24--3.25]{CCState2023v4} for every piecewise $C^1$ loop. By \cref{ch26:lem:su2-characters}, all characters of $\Hol_\ell X(t)$ and $\Hol_\ell Y(t)$ agree on every piecewise $C^1$ loop. The holonomy separation theorem \cite[Lemma 1.2, p.~4]{CCState2023v4}, whose hypotheses are exactly these, implies that $X(t)=Y(t)$. For an arbitrary $t>0$, let $s\in L^2\mathbb Q_{>0}$ with $s<t$; by compatibility we have $X(t)=\Flowcov_{t-s}X(s)=\Flowcov_{t-s}Y(s)=Y(t)$. No backward uniqueness is used. Thus $\CoordMetric$ separates points.

\paragraph{Step 3: metric properties.}
Symmetry and the triangle inequality hold termwise. Since $\abs{w_j}\le1$, the tail $\sum_{j>b}2^{-j}\abs{w_j(X)-w_j(Y)}$ is at most $2^{1-b}$. This implies that convergence in $\CoordMetric$ is equivalent to convergence of every coordinate, and the coordinate map $X\mapsto(w_j(X))_{j\ge1}$ is a homeomorphism of $(\OrbitSpace,\CoordMetric)$ onto a subspace of $[-1,1]^{\N}$. The countable base of cylinder sets of the product restricts to a countable base, and choosing a point in each nonempty member, we obtain a countable dense set. The same observation shows that $\mathcal B(\CoordMetric)=\sigma(w_j:j\ge1)$. The partial sums defining $\CoordMetric$ are $\WilsonTopology$-continuous and the tails are uniformly small. Then the coordinate map is continuous from $\WilsonTopology$ into the product, and the identity from $(\OrbitSpace,\WilsonTopology)$ to $(\OrbitSpace,\CoordMetric)$ is continuous.

\paragraph{Step 4: the reverse Borel inclusion.}
Since every $w_j$ is $\WilsonTopology$-continuous, it remains to show that $\mathcal B(\WilsonTopology)\subset\sigma(w_j:j\ge1)$. We first show that the coordinates of $\Psi_0$ generate the Borel $\sigma$-algebra of $(\mathcal H_L,\mathcal T_q)$. By \cref{ch26:lem:sobolev-quotient-facts}(2), every element of $\mathcal H_L$ has finite energy, and the sets $\Omega_b$, $b\in\N$, exhaust $\mathcal H_L$. For a closed set $F\subset\mathcal H_L$ we therefore have
\begin{equation}\label{ch26:eq:closed-energy-image}
 \Psi_0(F)=\bigcup_{b\ge1}\Psi_0(F\cap\Omega_b).
\end{equation}
By \cref{ch26:lem:sobolev-quotient-facts}(3), the right side is a countable union of compact, hence closed, subsets of the Hausdorff space $\C^{\N}$, and in particular it is Borel. Since $\Psi_0$ is injective, $F=\Psi_0^{-1}(\Psi_0(F))$ lies in the $\sigma$-algebra generated by the coordinates of $\Psi_0$; the converse inclusion holds because $\Psi_0$ is continuous. This argument uses the compactness of the images $\Psi_0(F\cap\Omega_b)$; injectivity and measurability of $\Psi_0$ alone would not give measurability of its inverse.

Now let $u\in L^2\mathbb Q_{>0}$ and $X\in\OrbitSpace$. Each component of $\Psi_0(i^{1,2}X(u))$ is of the form $\chi(\Hol_\ell X(u+v))$ with $\ell$ in the dense family and $v\in L^2\mathbb Q_{>0}$. By \cref{ch26:lem:su2-characters} it is a polynomial in $(\tr\Hol_\ell X(u+v))/2$, which is one of the functions $w_j$, since $u+v\in L^2\mathbb Q_{>0}$. Since the coordinates of $\Psi_0$ generate the Borel $\sigma$-algebra of $\mathcal H_L$, the map $X\mapsto i^{1,2}X(u)$ is measurable from $\sigma(w_j:j\ge1)$ into the Borel $\sigma$-algebra of $\mathcal H_L$. By \cref{ch26:lem:sobolev-quotient-facts}(5), the map $i^{1,2}$ is measurable from $\sigma(w_j:j\ge1)$ into the Borel $\sigma$-algebra of $\OrbitSpace^{1,2}$. Let $\mathcal B\in\mathcal B(\WilsonTopology)$. Since $j^{1,2}$ is continuous (\cref{ch26:lem:sobolev-quotient-facts}(6)), the set $(j^{1,2})^{-1}(\mathcal B)$ is Borel in $\OrbitSpace^{1,2}$, and since $j^{1,2}i^{1,2}=\mathrm{Id}$,
\[
 \mathcal B=(i^{1,2})^{-1}\bigl((j^{1,2})^{-1}(\mathcal B)\bigr)\in\sigma(w_j:j\ge1).
\]
This proves the Borel identity in (3).

\paragraph{Step 5: separability of the Wilson topology.}
We consider the countable set of trajectories $t\mapsto\Flowcov_t[b]$, where $b$ ranges over the trigonometric polynomial one-forms with rational coefficients. Let $X\in\OrbitSpace$, and fix a basic Wilson neighborhood of $X$ determined by finitely many functions $W_{\ell,\chi,t}$. The shifted trajectories $X_\epsilon(t)=X(t+\epsilon)$ approach $X$ in every finite list of these functions as $\epsilon\downarrow0$, since $X$ is the smooth solution started at any earlier positive time. Each $X_\epsilon$ is the trajectory started from a smooth representative of $X(\epsilon)$. Approximating this representative in $C^3$ by a rational trigonometric polynomial and using \cref{ch21:thm:continuum-atlas} on a finite horizon containing the listed times, we find a trajectory of the countable set in the given neighborhood.

\paragraph{Step 6: determination of probability measures.}
If two measures have the same finite joint laws of the $w_j$, then their image measures on $[-1,1]^{\N}$ agree on the cylinder sets. The class of sets on which the two image measures agree is a Dynkin class containing the class of cylinder sets, which is closed under intersections. By Dynkin's $\pi$--$\lambda$ theorem, it contains the $\sigma$-algebra generated by the cylinders. Pulling back and using (3), we find that the two measures agree on $\mathcal B(\WilsonTopology)$. The joint laws of finite families of the functions $W_{\ell,\chi,t}$ include those of the $w_j$, which proves the last assertion. This also verifies the hypotheses of the uniqueness statement \cite[Lemma 1.4, p.~7]{CCState2023v4}.
\end{proof}

\subsection{Compactness of energy sublevel sets}

\begin{theorem}\label{ch26:thm:energy-compact-containment}
Let $L>0$. On the Borel space of \cref{ch26:thm:wilson-borel-space}, the function $X\mapsto E_L(X(t))$ is measurable for every $t>0$, and $t\mapsto E_L(X(t))$ is nonincreasing for every $X\in\OrbitSpace$. Let $s_j=L^22^{-j}$ for $j\ge1$. For every sequence $R=(R_j)_{j\ge1}$ of finite numbers $R_j\ge0$, the set
\[
 \mathcal K(R)=\bigl\{X\in\OrbitSpace:E_L(X(s_j))\le R_j\text{ for all }j\ge1\bigr\}
\]
is compact for $\WilsonTopology$ and for $\CoordMetric$. Let $\{\lambda_\iota\}$ be a family of Borel probability measures on $\OrbitSpace$ such that
\[
 \lim_{R\to\infty}\sup_\iota\lambda_\iota\bigl\{E_L(X(s_j))>R\bigr\}=0\qquad\text{for every }j\ge1 .
\]
Then for every $\eta>0$ there exists $R$ with $\lambda_\iota(\mathcal K(R))\ge1-\eta$ for all $\iota$, and every sequence in the family has a subsequence that converges, against every bounded $\WilsonTopology$-continuous function and weakly with respect to $\CoordMetric$, to a Borel probability measure on $\OrbitSpace$. Finally, if $A$ is a smooth connection with $\norm A_{C^1}\le R$, then
\[
 E_L(\Flowcov_t[A])\le E_L(A)\le CL^3(R+R^2)^2\qquad(t\ge0),
\]
where $C$ depends only on the normalization of the Lie-algebra norm.
\end{theorem}

No moment condition on the measures $\lambda_\iota$ is needed. Subsequential compactness from energy tightness is due to Cao and Chatterjee \cite[Theorem 1.6, p.~7]{CCState2023v4}. The theorem adds the explicit compact sets $\mathcal K(R)$, which are used in \cref{ch26:sec:measurable-maps}. We say that a family of Borel probability measures on $\OrbitSpace$ has \emph{compact containment} if for every $\eta>0$ some set $\mathcal K(R)$ has mass at least $1-\eta$ under every member of the family. Since the sets $\mathcal K(R)$ are compact for both $\WilsonTopology$ and $\CoordMetric$, this is compact containment in both topologies.

\begin{proof}
For probability measures on the trajectory space with its Wilson Borel $\sigma$-algebra, the energy at each positive time is measurable and nonincreasing in time \cite[Lemma 1.5, p.~7; Lemma 4.1, p.~50]{CCState2023v4}. The hypotheses on the group, the bundle, the scaling, and the gauge group were checked in \cref{ch26:lem:sobolev-quotient-facts}, and the energy in the statement has exactly this normalization.

We consider the product $\prod_{j\ge1}\Omega_{R_j}$ of subsets of $\mathcal H_L$. It is compact and metrizable, by \cref{ch26:lem:sobolev-quotient-facts}(3) and a diagonal extraction of subsequences in the factors, using a summable bounded product metric. We impose the compatibility conditions
\begin{equation}\label{ch26:eq:closed-compatibility}
 x_i=\Flowcov^{1,2}_{s_i-s_j}x_j\qquad(j>i).
\end{equation}
Each of these equations defines a closed set, since $\mathcal H_L$ is Hausdorff and $\Flowcov^{1,2}_v$ is continuous for $\mathcal T_q$ (\cref{ch26:lem:sobolev-quotient-facts}(3),(4)). The compatible subset is therefore compact. Given a compatible sequence $(x_j)$, we define $Z(t)=\Flowcov^{1,2}_{t-s_j}x_j$ for any $j$ with $s_j<t$. By \eqref{ch26:eq:closed-compatibility} and the semigroup property, $Z(t)$ does not depend on $j$, and $Z$ is compatible at all times. Fixing one $j$ with $s_j<t$ for each $t$, we see that $Z(t)$ is a continuous function of $x_j$, and therefore the map $(x_j)\mapsto Z$ is continuous into $(\OrbitSpace^{1,2},\mathcal T_{1,2})$. By \cref{ch26:lem:sobolev-quotient-facts}(6), composing with $j^{1,2}$, we obtain a continuous map into $(\OrbitSpace,\WilsonTopology)$.

The image of this map is exactly $\mathcal K(R)$. To see this, let $k>j$; then $Z(s_j)=\Flowcov^{1,2}_{s_j-s_k}x_k=x_j$ by \eqref{ch26:eq:closed-compatibility}. Every $x_j$ is therefore the orbit at time $s_j$ of the trajectory, it has a smooth representative, and its energy is at most $R_j$. Conversely, the values $i^{1,2}X(s_j)$ of any $X\in\mathcal K(R)$ form such a compatible sequence. As a continuous image of a compact set, $\mathcal K(R)$ is $\WilsonTopology$-compact, and by \cref{ch26:thm:wilson-borel-space}(2) it is also $\CoordMetric$-compact. It is Borel because the energies are measurable. The argument also covers an empty compatible set and thresholds equal to zero.

Let $\eta>0$, and for each $j$ fix $R_j$ such that $\sup_\iota\lambda_\iota\{E_L(X(s_j))>R_j\}\le\eta2^{-j}$. By the union bound, we have $\lambda_\iota(\mathcal K(R))\ge1-\eta$ for every $\iota$. For any $t>0$, choosing $s_j<t$ and using monotonicity, we see that the energy laws at time $t$ are also tight. The subsequence theorem \cite[Theorem 1.6, p.~7]{CCState2023v4} applies to probability measures on this Borel space with tight energy laws at each positive time, and it yields a subsequence converging against every bounded $\WilsonTopology$-continuous function. Every bounded $\CoordMetric$-continuous function is $\WilsonTopology$-continuous by \cref{ch26:thm:wilson-borel-space}(2), and the same subsequence converges weakly for $\CoordMetric$.

Finally, $\abs{[X,Y]}\le\abs X\abs Y$ in our normalization, which implies that $\abs{F_{ij}(A)}\le C(R+R^2)$ if $\norm A_{C^1}\le R$. There are three pairs $i<j$ and the volume is $L^3$, which gives the bound on $E_L(A)$; the bound along the flow follows from monotonicity.
\end{proof}

\subsection{Continuity of energy after a positive time}

The determining coordinates $w_j$ do not control the energy, and we do not know whether $X\mapsto E_L(X(t))$ is continuous for $\CoordMetric$ or for $\WilsonTopology$. The heat flow provides a substitute: on the Sobolev quotient, the energy after any positive time is a continuous function of the initial orbit. This property lets us identify limits of lattice energies with energies of the limiting trajectories in \cref{ch26:thm:selected-energy-loop-limit}.

\begin{lemma}\label{ch26:lem:sobolev-positive-time-energy}
Let $L>0$ and $u>0$. The function $[A]\mapsto E_L(\Flowcov^{1,2}_u[A])$ is continuous on $(\mathcal H_L,\mathcal T_q)$. Moreover, for every $t>0$ the function $Z\mapsto E_L(Z(t))$ is continuous on $(\OrbitSpace^{1,2},\mathcal T_{1,2})$. Here the energy of an orbit at a positive time is the energy of its smooth representatives, which does not depend on the representative.
\end{lemma}

The lemma does not assert that $[A]\mapsto E_L(A)$ itself is continuous on $(\mathcal H_L,\mathcal T_q)$.

\begin{proof}
We work on the unit torus first. Let $A_n\rightharpoonup A$ weakly in $H^1$, and set $R_0=\sup_n\norm{A_n}_{H^1}+\norm A_{H^1}$, which is finite. Fix $0<v<\min(u,\tau_0(R_0))$, where $\tau_0(R_0)$ is the existence time of \cite[Lemma 3.23, pp.~27--28]{CCState2023v4}. By that lemma, the local solutions $B_n$, $B$ of the gauge-fixed heat equation (in the DeTurck gauge) started at $A_n$, $A$ satisfy $B_n(v)\to B(v)$ strongly in $H^1$. These endpoints are smooth, by \cite[Proposition 3.19, pp.~26--27]{CCState2023v4}, and they represent the orbits $\Flowcov^{1,2}_v[A_n]$ and $\Flowcov^{1,2}_v[A]$, by \cite[Lemma 3.21, p.~27]{CCState2023v4}. Applying \cite[Lemma 3.15, p.~25]{CCState2023v4} to the smooth, strongly convergent initial data $B_n(v)\to B(v)$, we obtain strong $H^1$ convergence of representatives of the solutions of the covariant flow at time $u-v$, that is, of representatives of $\Flowcov^{1,2}_u[A_n]$ and $\Flowcov^{1,2}_u[A]$. The smooth-data lemma is applied only after the smoothing step, and never to the weakly convergent data $A_n$.

Strong $H^1$ convergence implies convergence of the energy, by the embedding $H^1\subset L^4$:
\[
 \norm{F(C)-F(D)}_2\le C\bigl(1+\norm C_{H^1}+\norm D_{H^1}\bigr)\norm{C-D}_{H^1}.
\]
Indeed, the derivative part of $F$ is linear, and $[C_i,C_j]-[D_i,D_j]=[C_i-D_i,C_j]+[D_i,C_j-D_j]$ is bounded in $L^2$ by H\"older's inequality and the embedding. Multiplying by $\norm{F(C)}_2+\norm{F(D)}_2$, we obtain convergence of the squared norms. By gauge invariance, $E_1(\Flowcov^{1,2}_u[A_n])\to E_1(\Flowcov^{1,2}_u[A])$.

If $[A_n]\rightharpoonup_q[A]$, we apply this argument to weakly convergent representatives. Since $\mathcal T_q$ is generated by exactly this sequential convergence, \cite[Lemma 3.38 and Corollary 3.39, p.~32; Lemma 3.41, p.~33]{CCState2023v4} give continuity into $\R$; we do not replace weakly convergent nets by bounded sequences. For trajectories, we fix $s\in(0,t)$ and factor the energy as $Z\mapsto Z(s)\mapsto E_1(\Flowcov^{1,2}_{t-s}Z(s))$. Finally, the rescaling $\widetilde A(y)=LA(Ly)$, $\widetilde t=t/L^2$, $E_1(\widetilde A)=LE_L(A)$ of \cref{ch26:lem:sobolev-quotient-facts} transfers every assertion to side $L$.
\end{proof}

\subsection{A countable dense family of trajectories and finite-dimensional approximation}

Fix an enumeration $(b_q)_{q\ge1}$ of the real $\su$-valued trigonometric polynomial one-forms on $\Torus$ with rational coefficients in a fixed basis, with $b_1=0$, and set
\[
 X_q(t)=\Flowcov_t[b_q],\qquad t>0 .
\]
In particular, $X_1$ is the zero trajectory, $X_1(t)=[0]$ for all $t$. The trajectories $X_q$ are the candidates among which the maps $\pi_K$ of \cref{ch26:sec:measurable-maps} choose.

\begin{lemma}\label{ch26:lem:energy-loop-dictionary}
Let $X\in\OrbitSpace$, let $W_{\ell_1,\chi_1,t_1},\dots,W_{\ell_b,\chi_b,t_b}$ be finitely many Wilson loop functions, let $v_1,\dots,v_p>0$, and let $\delta>0$. Then there exists $q$ such that
\[
 \abs{W_{\ell_h,\chi_h,t_h}(X_q)-W_{\ell_h,\chi_h,t_h}(X)}<\delta\quad(h\le b),\qquad \abs{E_L(X_q(v_i))-E_L(X(v_i))}<\delta\quad(i\le p).
\]
\end{lemma}

\begin{proof}
Rational trigonometric polynomials are dense in $C^3$ in the space of smooth real one-forms. Indeed, integration by parts bounds the Fourier coefficients of a smooth form by $C_p(1+\abs k)^{-p}$, so for $p>6$ the Fourier truncations converge in $C^3$, and the finitely many real sine and cosine coefficients of a truncation can be approximated by rational numbers. Since the frequencies are $2\pi k/L$, no rationality condition on $L$ is needed.

For $\eta>0$, let $c_\eta$ be a smooth representative of $X(\eta)$. By compatibility, $\Flowcov_t[c_\eta]=X(t+\eta)$ for $t>0$. Smooth forward evolution from an earlier positive time shows that the energy and the holonomies are continuous in time at each of the finitely many listed times. Then the listed values on $X(\cdot+\eta)$ converge to those on $X$ as $\eta\downarrow0$. Fix $\eta$ such that all these errors are less than $\delta/2$. By \cref{ch21:thm:continuum-atlas}, the listed energies and loops of the flow are continuous functions of the initial datum in $C^3$ on the finite horizon. Approximating $c_\eta$ in $C^3$ by some $b_q$, we make the remaining errors less than $\delta/2$. The representative $c_\eta$ is used only to prove the existence of $q$.
\end{proof}

\begin{lemma}\label{ch26:lem:compact-wilson-cylinder}
Let $\mathcal C\subset\OrbitSpace$ be $\WilsonTopology$-compact, and let $h:\OrbitSpace\to\R$ be $\WilsonTopology$-continuous with $\abs h\le D$. For every $\delta>0$ there exist $b<\infty$ and a continuous function $G:[-1,1]^b\to[-D,D]$ such that
\[
 \sup_{X\in\mathcal C}\abs{h(X)-G(w_1(X),\dots,w_b(X))}<\delta .
\]
\end{lemma}

This applies in particular to the compact sets $\mathcal K(R)$ of \cref{ch26:thm:energy-compact-containment} and to $h=f(W_{\ell_1,\chi_1,t_1},\dots,W_{\ell_m,\chi_m,t_m})$ with $f$ bounded and continuous.

\begin{proof}
If $\mathcal C$ is empty, we take $G=0$. Otherwise, by \cref{ch26:thm:wilson-borel-space}(2) the identity from $(\mathcal C,\WilsonTopology)$ to $(\mathcal C,\CoordMetric)$ is a continuous bijection from a compact space to a Hausdorff space, and it is a homeomorphism: closed subsets of the compact domain have compact, hence closed, images. Thus $h$ is uniformly continuous on $(\mathcal C,\CoordMetric)$. Let $\rho>0$ be such that $\CoordMetric(X,Y)<\rho$ with $X,Y\in\mathcal C$ implies $\abs{h(X)-h(Y)}<\delta$. Fix $b$ with $2^{1-b}<\rho/4$ and a finite $\rho/8$-net $X^1,\dots,X^l$ of $(\mathcal C,\CoordMetric)$. For $u,v\in[-1,1]^b$ and $X\in\OrbitSpace$ write
\[
 d_b(u,v)=\sum_{j\le b}2^{-j}\abs{u_j-v_j},\qquad p_bX=(w_j(X))_{j\le b},\qquad h_\alpha(u)=\bigl(\rho/2-d_b(u,p_bX^\alpha)\bigr)_+ ,
\]
and let $h_0(u)$ be the $d_b$-distance from $u$ to the compact set $p_b\mathcal C$. The function $h_0+\sum_\alpha h_\alpha$ is positive on the cube: off $p_b\mathcal C$ we have $h_0>0$, and on $p_b\mathcal C$ the net property gives some $h_\alpha>0$. We define
\[
 G(u)=\frac{\sum_\alpha h_\alpha(u)h(X^\alpha)}{h_0(u)+\sum_\alpha h_\alpha(u)} .
\]
Then $G$ is continuous and $\abs G\le D$. For $X\in\mathcal C$ we have $h_0(p_bX)=0$, and $h_\alpha(p_bX)>0$ implies $\CoordMetric(X,X^\alpha)<\rho/2+2^{1-b}<\rho$. Thus $G(p_bX)$ is a convex combination of values $h(X^\alpha)$ within $\delta$ of $h(X)$.
\end{proof}

\section{Lattice observables and deterministic estimates}\label{ch26:sec:lattice-observables}

\subsection{Lattice approximations of loops}

Let $\ell,\ell':[0,1]\to\Torus$ be piecewise $C^1$ loops with base points $x=\ell(0)$ and $x'=\ell'(0)$, and let $c$ be a piecewise $C^1$ path from $x$ to $x'$ (the constant path if $x=x'$). A \emph{comparison homotopy} between $\ell$ and $\ell'$ with connector $c$ is a piecewise $C^1$ map $H:[0,1]^2\to\Torus$ such that $H(\cdot,0)=\ell$, $H(\cdot,1)$ is a parametrization of the concatenation $c*\ell'*c^{-1}$, and $H(0,v)=H(1,v)=x$ for all $v\in[0,1]$. Its swept area is
\[
 \operatorname{Area}(H)=\int_0^1\!\!\int_0^1\abs{\partial_uH\wedge\partial_vH}\,du\,dv,
\]
where for $v,w\in\R^3$ we write $\abs{v\wedge w}$ for the area of the parallelogram spanned by $v$ and $w$. The swept area is counted with multiplicity: parts of the homotopy with opposite orientations do not cancel. Since transport along a concatenation is the product of the transports, $\Hol_{c*\ell'*c^{-1}}A=(\Hol_cA)(\Hol_{\ell'}A)(\Hol_cA)^{-1}$, and the characters of $\Hol_{\ell'}A$ and $\Hol_{c*\ell'*c^{-1}}A$ coincide. In this language, a sequence of closed lattice paths $(\ell_k)$, with $\ell_k$ in $\Lat{N_k}$ and $N_k\to\infty$, is an admissible approximation of $\ell$ in the sense of \cref{s2:def:approx} if the physical lengths of the $\ell_k$ are bounded and, for all sufficiently large $k$, there exists a comparison homotopy $H_k$ between $\ell$ and $\ell_k$ (with some connector) such that $\operatorname{Area}(H_k)\to0$.

\begin{lemma}\label{ch26:lem:matched-grid-paths}
Let $L>0$, let $\ell$ be a piecewise $C^1$ loop in $\Torus$, and let $a=L/N$ with an integer $N\ge4$. There exist a closed lattice path $\ell_a$ in $\Lat N$ and a comparison homotopy $H_a$ between $\ell$ and $\ell_a$, whose connector is a straight segment of length at most $\sqrt3a/2$, such that
\begin{equation}\label{ch26:eq:constructed-path-bounds}
 \operatorname{length}(\ell_a)\le C\bigl(\operatorname{length}(\ell)+L\bigr),\qquad \operatorname{Area}(H_a)\le Ca\bigl(\operatorname{length}(\ell)+L\bigr),
\end{equation}
where $C$ is an absolute constant. The path $\ell_a$ has the same winding class as $\ell$. The homotopy $H_a$ is piecewise $C^1$, and piecewise smooth if $\ell$ is polygonal. If $\ell$ is constant, then $\ell_a$ is constant and $\operatorname{Area}(H_a)=0$. The path $\ell_a$ and the homotopy $H_a$ depend only on the parametrized loop $\ell$ and on $a$.
\end{lemma}

In particular, for every sequence of sides $N_k\to\infty$ the paths $\ell_{a_{N_k}}$ form an admissible approximation of $\ell$, with swept areas $O(a_{N_k})$.

\begin{proof}
Let $x:[0,1]\to\R^3$ be the lift of $\ell$ with $x(0)\in[0,L)^3$; then $x(1)=x(0)+Lz$ for a unique $z\in\Z^3$. Set $\mathfrak l=\operatorname{length}(\ell)$. Suppose first that $\mathfrak l>0$, and set $p=\lceil\mathfrak l/a\rceil$, so that $p\le1+\mathfrak l/a$. We subdivide $\ell$ by arclength into $p$ pieces of length $\mathfrak l/p\le a$. At an interior subdivision value we take the earliest parameter with that accumulated length, and we keep the two endpoint parameters; this fixes the choice also when $x$ is stationary on some subintervals. We write $x_j$, $0\le j\le p$, for the subdivision points.

We round each coordinate by the rule
\[
 q_j^i=a\bigl\lfloor x_j^i/a+\tfrac12\bigr\rfloor,\qquad\text{so that}\qquad \abs{q_j-x_j}\le\tfrac{\sqrt3}{2}a .
\]
Since $L/a=N\in\N$, this rule commutes with translations by $L\Z^3$, and therefore $q_p=q_0+Lz$. Let $\sigma_j$ be the lattice path from $q_j$ to $q_{j+1}$ that changes first the first coordinate, then the second, and then the third, each monotonically, and let $\ell_a$ be the projection of the concatenation of the $\sigma_j$ to the torus. It is closed and has the same winding class as $\ell$. Its length satisfies
\[
 \sum_{j=0}^{p-1}\abs{q_{j+1}-q_j}_1\le\sqrt3\sum_{j=0}^{p-1}\abs{x_{j+1}-x_j}+3pa\le(\sqrt3+3)\mathfrak l+3a,
\]
where we used $\abs{q_{j+1}-q_j}_1\le\sqrt3\abs{q_{j+1}-q_j}\le\sqrt3\abs{x_{j+1}-x_j}+3a$ and $pa\le\mathfrak l+a$. Since $a\le L/4$, this proves the first bound in \eqref{ch26:eq:constructed-path-bounds}, including coarse meshes.

Let $\eta_j$ be the $j$th subarc of the lift, from $x_j$ to $x_{j+1}$, let $c_j=[x_j,q_j]$ be the straight segments, and let $\delta_j=c_j*\sigma_j*c_{j+1}^{-1}$, which also runs from $x_j$ to $x_{j+1}$. The curves $\eta_j$, $\sigma_j$, $c_j$, and $c_{j+1}$ lie in a ball of radius $Ca$ about $x_j$. We parametrize $\eta_j$ and $\delta_j$ on $[0,1]$, piecewise $C^1$, and consider the strip $H_j(u,v)=(1-v)\eta_j(u)+v\delta_j(u)$, whose endpoints are fixed. Since $\abs{\partial_vH_j}=\abs{\delta_j(u)-\eta_j(u)}\le Ca$, its swept area satisfies
\[
 \begin{split}
 \int_0^1\!\!\int_0^1\abs{\partial_uH_j\wedge\partial_vH_j}\,du\,dv&\le Ca\int_0^1\!\!\int_0^1\bigl((1-v)\abs{\eta_j'(u)}+v\abs{\delta_j'(u)}\bigr)\,du\,dv\\
 &\le Ca\bigl(\operatorname{length}(\eta_j)+\operatorname{length}(\delta_j)\bigr)\le Ca^2 .
 \end{split}
\]
For polygonal loops we may instead triangulate these strips by coning their polygonal boundaries to $x_j$; each triangle has area at most $Ca$ times the length of its boundary edge, which gives the same bound and piecewise smooth strips. We concatenate the strips. The interior pairs $c_j^{-1}*c_j$ are removed by retracing homotopies, whose differentials have rank at most one and which therefore have zero swept area. The final connector is the initial one translated by $Lz$. After projection to the torus we obtain a comparison homotopy $H_a$ between $\ell$ and $\ell_a$ with connector $c_0$, and since swept areas add,
\[
 \operatorname{Area}(H_a)\le Cpa^2\le Ca(\mathfrak l+a)\le Ca(\mathfrak l+L).
\]
All constructions take place in the lift before projection, and they are valid across the periodic identifications and at self-intersections. For piecewise $C^1$ loops the strips are piecewise $C^1$, which suffices for the holonomy variation formula of \cref{ch26:lem:holonomy-area-estimates}. If $\mathfrak l=0$, we round $x(0)$ by the same rule and take the constant lattice loop at the rounded point; the connector followed by its inverse and the constant loop are related by a retracing homotopy of zero area. These rules involve only $\ell$ and $a$.
\end{proof}

\begin{lemma}\label{ch26:lem:holonomy-area-estimates}
Let $L>0$ and let $A$ be a smooth connection on $\Torus$.
\begin{enumerate}
\item Let $H:[0,1]^2\to\Torus$ be continuous and $C^1$ on the cells of a finite $C^1$ subdivision of the parameter square, with $H(0,v)$ and $H(1,v)$ independent of $v$. Then
\[
 \bigl\lVert\Hol_{H(\cdot,1)}A-\Hol_{H(\cdot,0)}A\bigr\rVert_{\mathrm{op}}\le C\norm{F_A}_\infty\operatorname{Area}(H),
\]
where $C$ is an absolute constant. In particular, if $H$ is a comparison homotopy between loops $\ell$ and $\ell'$ with connector $c$, then $\Hol_\ell A$ and $(\Hol_cA)(\Hol_{\ell'}A)(\Hol_cA)^{-1}$ differ by at most $C\norm{F_A}_\infty\operatorname{Area}(H)$ in operator norm, and for every character $\chi$ and every $A$ with $\norm A_{C^1}\le R$,
\[
 \abs{\chi(\Hol_\ell A)-\chi(\Hol_{\ell'}A)}\le C_\chi(R+R^2)\operatorname{Area}(H).
\]
\item Let $a=L/N$, and let $U^A$ be the lattice configuration $U^A_{(x,x+ae_i)}=\exp(aA_i(x))$. If $\norm A_{C^1}\le R$ and $\ell_a$ is a closed lattice path of physical length at most $\mathfrak l$, then $\norm{\Hol_{\ell_a}A-\Hol_{\ell_a}U^A}_{\mathrm{op}}\le C_R\mathfrak la$, and $\abs{\chi(\Hol_{\ell_a}A)-\chi(\Hol_{\ell_a}U^A)}\le C_{\chi,R}\mathfrak la$.
\item Let $\ell,\ell_K:[0,1]\to\Torus$ be piecewise $C^1$ loops with $\sup_K\operatorname{length}(\ell_K)<\infty$ and $\delta_K=\sup_{u}d_{\Torus}(\ell(u),\ell_K(u))\to0$. If $\delta_K<L/2$, then $\ell_K$ has the same winding class as $\ell$, and there exists a comparison homotopy $H_K$ between $\ell$ and $\ell_K$, whose connector is the shortest segment from $\ell(0)$ to $\ell_K(0)$, such that
\begin{equation}\label{ch26:eq:ruled-strip-area}
 \operatorname{Area}(H_K)\le\frac{\delta_K}2\bigl(\operatorname{length}(\ell)+\operatorname{length}(\ell_K)\bigr).
\end{equation}
In particular, a sequence of closed lattice paths of bounded physical length that converges uniformly to $\ell$, as parametrized loops, is an admissible approximation of $\ell$.
\end{enumerate}
The constants $C_\chi$, $C_R$, and $C_{\chi,R}$ depend only on the indicated quantities.
\end{lemma}

\begin{proof}
(1) We first consider a piece of $H$ on which $H$ is $C^2$, and write $B=A(H)\partial_uH$ and $\widetilde C=A(H)\partial_vH$ for the pulled-back components of the connection. Let $P$ solve $\partial_uP=PB$ with $P(0,v)=\Id$, so that $P(1,v)=\Hol_{H(\cdot,v)}A$, and set $Q=\partial_vP-P\widetilde C+\widetilde C(0,v)P$. Differentiating, we find
\[
 \partial_uQ=QB-P\bigl(\partial_u\widetilde C-\partial_vB+[B,\widetilde C]\bigr),\qquad Q(0,v)=0 .
\]
The expression in parentheses is the curvature $F_A(H)(\partial_uH,\partial_vH)$. Since $\partial_u(QP^{-1})=-PF_A(H)(\partial_uH,\partial_vH)P^{-1}$ and all transports are unitary, we obtain
\begin{equation}\label{ch26:eq:curvature-variation}
 \norm{Q(1,v)}_{\mathrm{op}}\le C\norm{F_A}_\infty\int_0^1\abs{\partial_uH\wedge\partial_vH}\,du .
\end{equation}
If $H(0,v)$ and $H(1,v)$ do not depend on $v$, then $\widetilde C(0,v)=\widetilde C(1,v)=0$, so $Q(1,v)=\partial_vP(1,v)$. Integrating \eqref{ch26:eq:curvature-variation} over $v\in[0,1]$, we obtain the first assertion. For a piece that is only $C^1$, we extend a $C^1$ lift slightly beyond its parameter rectangle by reflection, $f(-u,v)=2f(0,v)-f(u,v)$ at the boundary $u=0$ and analogously at the other sides, and mollify. The mollified maps and their first derivatives converge uniformly. By their integral form, the solutions of the transport equations then converge uniformly, and the integrands in \eqref{ch26:eq:curvature-variation} converge in $L^1$. The integrated identity and the inequality therefore pass to the $C^1$ piece. For a piecewise $C^1$ map, use its finite $C^1$ cell subdivision, triangulating and using $C^1$ cell parametrizations when necessary. A triangle with vertices $a,b,c$ is parametrized by $\psi(s,t)=a+s(b-a)+(1-s)t(c-a)$ on $[0,1]^2$; the side $s=1$ is collapsed and its area is counted once, since the Jacobian is $(1-s)\det(b-a,c-a)$. The moving-endpoint identity above bounds the boundary holonomy of each cell minus the identity by $C\norm{F_A}_\infty$ times its swept area. Glue the cells along a dual spanning tree, transporting their boundary loops to a common basepoint. In the resulting path-ordered product the internal edge transports cancel; equivalently, cut along the tree and concatenate the rooted face boundaries. Unitarity and $\norm{UV-I}_{\mathrm{op}}\le\norm{U-I}_{\mathrm{op}}+\norm{V-I}_{\mathrm{op}}$ bound the outer boundary error by the sum of these cell bounds, without a factor depending on the number of cells. The two constant sides of the outer square contribute identity transports. Self-intersections of the image are harmless because swept area is counted with multiplicity. For a comparison homotopy, $H(0,v)=H(1,v)$ is the base point of $\ell$, and $H(\cdot,1)$ is the concatenation $c*\ell'*c^{-1}$. A fixed character is Lipschitz on the compact group, and $\norm{F_A}_\infty\le C(R+R^2)$ if $\norm A_{C^1}\le R$.

(2) Let $P$ be the exact transport along the edge from $x$ to $x+ae_i$, that is, $P'(v)=P(v)A_i(x+ve_i)$, $P(0)=\Id$. By Duhamel's formula and unitarity,
\[
 \norm{P(a)-e^{aA_i(x)}}_{\mathrm{op}}\le C\int_0^a\abs{A_i(x+ve_i)-A_i(x)}\,dv\le C_Ra^2 .
\]
Reversed edges satisfy the same bound. A closed lattice path of physical length at most $\mathfrak l$ has at most $\mathfrak l/a$ edges, and by telescoping the product of unitary matrices we obtain the bound $C_R\mathfrak la$. The character bound follows since $\chi$ is Lipschitz on $\SU$.

(3) Since $\delta_K<L/2$, the shortest displacement from $\ell(u)$ to $\ell_K(u)$ is unique and has a unique continuous lift $d_K(u)\in\R^3$ with $\abs{d_K(u)}\le\delta_K$. Let $q$ be a lift of $\ell$, and set $q_K=q+d_K$, a lift of $\ell_K$. Since $\ell(1)=\ell(0)$ and $\ell_K(1)=\ell_K(0)$, we have $d_K(1)=d_K(0)$. The two lifts therefore have the same displacement $q(1)-q(0)$ and the loops have the same winding class. The ruled homotopy $G_K(u,v)=q(u)+vd_K(u)$ descends to the torus. Differentiating piecewise, we find
\[
 \abs{\partial_vG_K}\le\delta_K,\qquad \partial_uG_K=(1-v)q'(u)+vq_K'(u),
\]
so $\operatorname{Area}(G_K)\le\delta_K\int_0^1\!\int_0^1((1-v)\abs{q'}+v\abs{q_K'})\,du\,dv$, which is the right side of \eqref{ch26:eq:ruled-strip-area}. The endpoints $G_K(0,v)=G_K(1,v)$ move along the segment $c_K(v)=q(0)+vd_K(0)$ from $\ell(0)$ to $\ell_K(0)$. The homotopy $v\mapsto c_K|_{[0,v]}*G_K(\cdot,v)*(c_K|_{[0,v]})^{-1}$, suitably parametrized, is a comparison homotopy between $\ell$ and $\ell_K$ with connector $c_K$; the added retracing parts have differentials of rank at most one and contribute no swept area. This proves \eqref{ch26:eq:ruled-strip-area}. The finitely many paths with $\delta_K\ge L/2$ may have another winding class; this does not affect convergence statements.
\end{proof}

\begin{remark}\label{ch26:rem:length-needed}
Uniform convergence of the paths alone does not suffice for convergence of holonomies; the bound on the lengths in \cref{s2:def:approx} is needed. Consider a smooth periodic connection that agrees in a coordinate ball with $A=bx_1\tau_3\,dx_2$, where $b\notin4\pi\Z$, and the loops that traverse a square of side $\delta$ based at the origin $m_\delta=\lfloor\delta^{-2}\rfloor$ times. These loops converge uniformly to the constant loop, but their lengths $4m_\delta\delta$ tend to infinity, and their holonomies $\exp(bm_\delta\delta^2\tau_3)$ converge to $\exp(b\tau_3)\ne\Id$. Taking the sides of the squares to be integer multiples of the mesh gives the same example with lattice loops. The length and area conditions of \cref{s2:def:approx} exclude it.
\end{remark}

\subsection{Lattice loop observables}

\begin{definition}\label{ch26:def:actual-loop-coordinates}
Let $N\ge4$, let $\ell$ be a piecewise $C^1$ loop, let $\chi$ be a character of a finite-dimensional representation of $\SU$, let $t>0$, and let $\ell_N$ be a closed lattice path in $\Lat N$. Set
\begin{equation}\label{ch26:eq:actual-loop-character}
 W^{\mathrm{lat}}_{N,\ell,\chi,t}(U)=\chi\bigl(\Hol_{\ell_N}(\Flowlat{N}_tU)\bigr),\qquad U\in\Conf N,
\end{equation}
where the dependence on $\ell_N$ is suppressed. For the loops and times $(\ell_j,t_j)$ of \cref{ch26:thm:wilson-borel-space}, let $\ell_{j,a_N}$ be the lattice paths of \cref{ch26:lem:matched-grid-paths}, fixed once and for all $j$ and $N$, and set
\begin{equation}\label{ch26:eq:actual-determining-coordinate}
 W^{\mathrm{lat}}_{N,j}(U)=\tfrac12\tr\Hol_{\ell_{j,a_N}}\bigl(\Flowlat{N}_{t_j}U\bigr),\qquad U\in\Conf N .
\end{equation}
On a sequence of sides $(N_K)_K$ we write $W^{\mathrm{lat}}_{K,\ell,\chi,t}$ and $W^{\mathrm{lat}}_{K,j}$ for these functions on $\Conf{N_K}$.
\end{definition}

The paths $\ell_{j,a_N}$ depend only on the loop and the mesh, and not on the configuration, on any parameter of the renormalization group, or on the coarse comparison side used below. By \cref{ch26:lem:matched-grid-paths}, along every sequence $N_K\to\infty$ they form admissible approximations of the loops $\ell_j$, with swept areas $O(a_{N_K})$.

The Wilson flow and the holonomies of closed lattice paths are continuous and covariant under lattice gauge transformations, and a character removes the conjugation at the base point. The functions \eqref{ch26:eq:actual-loop-character} and \eqref{ch26:eq:actual-determining-coordinate} are therefore continuous, in particular Borel, and invariant under all lattice gauge transformations on the whole configuration space. By unitarity, $\abs{W^{\mathrm{lat}}_{N,\ell,\chi,t}}\le\chi(\Id)$, and the functions $W^{\mathrm{lat}}_{N,j}$ are real with absolute value at most one. In particular,
\begin{equation}\label{ch26:eq:normalized-discrepancy-bound}
 \abs{w_j(X)-W^{\mathrm{lat}}_{N,j}(U)}\le2\qquad\text{for all }X\in\OrbitSpace,\ U\in\Conf N .
\end{equation}
The results of \cref{ch25:chapter} allow characters of arbitrary finite-dimensional representations, including the unnormalized fundamental character. Whenever we apply \cref{ch25:thm:selected-loop-limit,ch25:thm:original-loop-stitching} to the functions $W^{\mathrm{lat}}_{N,j}$, we apply them to the vector of fundamental characters and multiply its entries by $1/2$. This continuous linear map preserves joint convergence in law, and for complex source functionals it replaces the sources $z_i$ by $z_i/2$. The limits are the corresponding joint laws of the determining coordinates $w_j$.

\subsection{The lattice energy}

Recall the physical lattice energy $\mathsf E_a(U)=(8/a)\sum_{p\in\Faces N}q(U_p)$ of \eqref{s2:eq:lattice-energy}, $a=L/N$, in which each positive plaquette is counted once. In terms of the Wilson action $S_W$ of \cref{ch01:def:ensemble}, which equals $E_0$, we have $\mathsf E_a=2S_W/a$. For a lattice potential $A$ at mesh $a$ we write $e^{aA}$ for the configuration with $(e^{aA})_{(x,x+ae_i)}=\exp(aA_i(x))$, and for a smooth one-form $b$ on $\Torus$ we write $S_ab$ for its restriction to the lattice, $(S_ab)_i(x)=b_i(x)$.

\begin{lemma}\label{ch26:lem:lattice-energy-supplier}
Let $L>0$ and $a=L/N$ with $N\ge4$.
\begin{enumerate}
\item The function $\mathsf E_a$ is continuous on $\Conf N$, invariant under lattice gauge transformations, and nonincreasing along the Wilson flow $\Flowlat N_t=\Phi^{\mathrm W}_{4t/a^2}$.
\item For every $R>0$ there exists $C_{L,R}<\infty$, independent of $N$, such that for lattice potentials $A$, $B$ at mesh $a$ with $\norm A_{C_a^1},\norm B_{C_a^1}\le R$,
\[
 \abs{\mathsf E_a(e^{aA})-\mathsf E_a(e^{aB})}\le C_{L,R}\norm{A-B}_{C_a^1},\qquad 0\le\mathsf E_a(e^{aA})\le C_{L,R}.
\]
\item For every smooth periodic one-form $b$ we have $\mathsf E_a(e^{aS_ab})\to E_L(b)$ as $a\to0$. More precisely, if $\norm b_{C^2}\le R$ and $a$ is sufficiently small, then $\abs{\mathsf E_a(e^{aS_ab})-E_L(b)}\le C_{L,R}a$.
\item Let $\mathcal E_a(U)=(4/a)\sum_{p\in\Faces N}q(U_p)$ be the normalization used in \cref{ch21:chapter}. Then $\mathsf E_a=2\mathcal E_a$ on $\Conf N$.
\end{enumerate}
\end{lemma}

The factor $8/a$ is chosen so that the limit in (3) is the energy $E_L$ of \eqref{s2:eq:energy}, without a factor $1/2$; the exponent in \eqref{s2:eq:wilson} equals $\mathsf E_{a_N}/(2g_3^2)$. The point of (2) is that the Lipschitz constant does not depend on the mesh: a plaquette logarithm is $O(a^2)$, so a plaquette energy and its variation are $O(a^4)$, which compensates the factor $a^{-1}$ and the $3(L/a)^3$ plaquettes.

\begin{proof}
(1) Continuity follows from the finite products and the trace. A lattice gauge transformation conjugates each plaquette matrix, which leaves $q(U_p)$ unchanged. Since $\mathsf E_a$ is a positive multiple of the Wilson action, it is nonincreasing along the negative gradient flow $\Phi^{\mathrm W}$, and the positive change of time $s=4t/a^2$ does not affect this.

(2) We consider one plaquette $p_{ij}(x)$ and set
\[
 v=\bigl(aA_i(x),\,aA_j(x+ae_i),\,-aA_i(x+ae_j),\,-aA_j(x)\bigr).
\]
For $aR$ small, the expansion of the logarithm of a product of four exponentials in \cref{ch21:lem:wilson-local-algebra} reads
\[
 f_A=\Log U_{p_{ij}(x)}=\sum_{k=1}^4v_k+\frac12\sum_{k<l}[v_k,v_l]+\mathcal R(v),\qquad \abs{\mathcal R(v)}\le C\abs v^3,\quad \norm{D\mathcal R(v)}\le C\abs v^2 .
\]
The bound on $D\mathcal R$ follows from Taylor's integral formula for the analytic logarithm of a word of fixed length: the remainder has vanishing Taylor coefficients up to order two, and its third derivative is bounded on a smaller fixed chart. The linear sum equals $a^2(D_i^+A_j-D_j^+A_i)(x)$. If we freeze the shifted entries at $x$, the quadratic sum equals $a^2[A_i(x),A_j(x)]$, and changing one entry back costs at most $C_Ra^3$. We conclude that
\begin{equation}\label{ch26:eq:physical-plaquette-expansion}
 a^{-2}f_A=D_i^+A_j-D_j^+A_i+[A_i,A_j]+O_R(a),\qquad \abs{f_A}\le C_Ra^2 .
\end{equation}
Let $\delta=\norm{A-B}_{C_a^1}$. By the exact cancellation in the linear term, we have $\abs{\sum v(A)-\sum v(B)}\le Ca^2\delta$, the difference of the quadratic terms is at most $C_Ra^2\delta$, and the difference of the remainders is at most $C_Ra^3\delta$. Thus $\abs{f_A-f_B}\le C_Ra^2\delta$. By \eqref{ch01:eq:haar-coordinates}, $q(e^f)=\abs f^2/8+O(\abs f^4)$, and the differential of $f\mapsto q(e^f)$ has norm at most $C\abs f$ on this chart. Hence the plaquette energies differ by at most $C_Ra^4\delta$. There are $3(L/a)^3$ positive plaquettes, and multiplication by $8/a$ gives the bound $24L^3C_R\delta$, with no remaining power of the mesh. This proves the Lipschitz bound for $a\le a_0(L,R)$. Meshes $a>a_0$ correspond to finitely many sides $N<L/a_0$; for them, the differential of the unitary exponential and telescoping give the plaquette bound $Ca\norm{A-B}_\infty$, which yields a Lipschitz constant $24CN^3\le24C(L/a_0)^3$. We enlarge $C_{L,R}$ to cover these meshes. Since $\mathsf E_a(\Id)=0$, taking $B=0$, we obtain $\mathsf E_a(e^{aA})\le C_{L,R}R$, and we absorb $R$ into the constant. Nonnegativity follows from $q\ge0$ on $\SU$.

(3) For $A=S_ab$, forward differences differ from derivatives by $O_R(a)$ on the ball $\norm b_{C^2}\le R$. By \eqref{ch26:eq:physical-plaquette-expansion} and the expansion of $q$,
\[
 \mathsf E_a(e^{aS_ab})=a^3\sum_{x\in\Lat N}\sum_{i<j}\abs{F_{ij}(b)(x)}^2+O_{L,R}(a).
\]
Since the summand has bounded first derivatives on this ball, replacing the Riemann sum by the integral costs a further $O_{L,R}(a)$. Finally, since $\abs X^2=-2\tr X^2$ and $F_{ji}=-F_{ij}$, we have $\sum_{i,j}-\tr F_{ij}^2=\sum_{i<j}\abs{F_{ij}}^2$, and the limit is exactly $E_L(b)$.

(4) This is immediate from the definitions.
\end{proof}

\subsection{Stability along the Wilson flow}

We recall the setting of \cref{ch21:chapter,ch22:chapter}. Fix $1/2<\alpha<2/3$ and a horizon $T_0>0$. For a lattice potential $A_0$ at mesh $a$, its linear and quadratic flow data are $x(t)=\Heat ta A_0$ and $y=\Duhamel a(x,x)$. We measure them by the flow-data norm $\Xnorm\alpha a(x)+\Ynorm\alpha a(y)$, with the norms of \cref{ch01:def:enhancement} on $[0,T_0]$, including all physical first differences and shifts. For two potentials $A_0$, $A_0'$ in the same gauge, with flow data $(x,y)$ and $(x',y')$, we write
\[
 d_a=\Xnorm\alpha a(x-x')+\Ynorm\alpha a(y-y').
\]
On the smaller link coordinate domain used in \cref{ch21:lem:wilson-local-algebra}, the Wilson flow has damped representatives: they are obtained by a time-dependent lattice gauge transformation and solve the gauge-fixed lattice equation of that lemma, whose linear part is the lattice heat equation. A finite reference family for a smooth solution of the Yang--Mills heat flow on a time interval $[s,T]$ consists of a finite partition of $[s,T]$, smooth solutions of the DeTurck equation on the subintervals, and fixed smooth gauge transformations at the partition times, as provided by \cref{ch21:thm:continuum-atlas}. Each of these DeTurck solutions is a reference solution.

The first lemma transfers a small error at a positive time $s$ to all later times up to a fixed horizon. It follows directly from the comparison with a fixed smooth reference in \cref{ch22:lem:physical-volterra}.

\begin{lemma}\label{ch26:lem:continuation-from-handoff}
Let $0<s<T$, and let $b$ be a smooth solution of the Yang--Mills heat flow on $[s,T]$ with a finite reference family, consisting of DeTurck solutions $b^{(i)}$ on intervals $I_i$. For lattice meshes $a\to0$, let $V_a$ be configurations with representatives $V_a=e^{aA_a(s)}$ such that
\[
 e_a=\norm{A_a(s)-S_ab(s)}_\infty+\norm{D_aA_a(s)-S_a\partial b(s)}_\infty\longrightarrow0,
\]
where $D_a$ and $\partial$ denote all first differences and the corresponding derivatives. Then for all sufficiently small $a$, the Wilson flow $t\mapsto\Flowlat{N}_{t-s}V_a$, $t\in[s,T]$, has representatives $A_a^{(i)}$ solving that gauge-fixed lattice equation on the intervals $I_i$, in the gauges of the reference family, such that
\[
 \max_i\sup_{t\in I_i}\norm{A_a^{(i)}(t)-S_ab^{(i)}(t)}_{C_a^1}\le C(e_a+a).
\]
The constant $C$ and the smallness threshold depend only on $L$, the horizon $T-s$, the smooth bounds of the reference family, its gauge transformations, and its chart margins. They do not depend on the mesh, the coupling, or any probability measure, and the convergence $e_a\to0$ may be arbitrarily slow.
\end{lemma}

\begin{proof}
We translate the initial time to zero, so that the horizon is $T-s$. By Taylor's formula in our difference conventions, $\norm{D_aS_ab(s)-S_a\partial b(s)}_\infty\le Ca\norm{b(s)}_{C^2}$, so
\[
 \eta_a=\norm{A_a(s)-S_ab(s)}_{C_a^1}\le e_a+Ca\norm{b(s)}_{C^2}.
\]
Every reference solution of the family is smooth on its closed space-time domain, and in particular its spatial derivatives up to order five are bounded. The finitely many reference solutions and fixed smooth gauge transformations have common bounds, which are part of the data of the reference family and not bounds on higher derivatives of nearby lattice fields. The fixed-reference and finite-family parts of \cref{ch22:lem:physical-volterra} choose the constants and the thresholds for the mesh and the initial error from these bounds, before the incoming error is made small. At the $i$th partition time, using \eqref{ch22:eq:reference-C1-stability} together with the change of gauge, we obtain a recursion
\[
 \eta_{i+1}\le G_iC_i(\eta_i+a)+d_ia
\]
for the error $\eta_i$ at the start of the $i$th interval, with finitely many constants $G_i,C_i,d_i$ depending only on the reference family. Iterating it finitely many times, and taking the minimum of the resulting thresholds, we obtain
\[
 \max_i\sup_{t\in I_i}\norm{A_a^{(i)}(t)-S_ab^{(i)}(t)}_{C_a^1}\le C(\eta_a+a)\le C'(e_a+a).
\]
The same lemma keeps the representatives inside the coordinate domain of \cref{ch21:lem:wilson-local-algebra}, with the required positive distance from its boundary. It also identifies the solution of the gauge-fixed lattice equation on each interval with the Wilson flow, whose time normalization $4t/a^2$ is that of \cref{ch21:lem:wilson-local-algebra}. Since $e_a\to0$ and $a\to0$, the thresholds are eventually satisfied.
\end{proof}

\begin{theorem}\label{ch26:thm:bounded-input-energy-loop-stability}
Fix $L,T_0,R>0$, $1/2<\alpha<2/3$, $0<\tau\le T<\infty$, and $u$ as in \cref{ch22:lem:bounded-input-continuation}, together with finitely many characters $\chi_1,\dots,\chi_b$ and lengths $\mathfrak l_1,\dots,\mathfrak l_b>0$. There exist $a_*>0$ and $C<\infty$, depending only on these data, with the following property. Let $a=L/N\le a_*$, and let $U$, $U'$ be the configurations of two lattice potentials at mesh $a$ in the same gauge, whose flow data have norms at most $R$ on $[0,T_0]$ and discrepancy $d_a$. Then
\begin{equation}\label{ch26:eq:bounded-input-energy-loop-stability}
 \sup_{\tau\le t\le T}\Bigl(\bigl\lvert\mathsf E_a(\Flowlat N_tU)-\mathsf E_a(\Flowlat N_tU')\bigr\rvert+\sum_{i=1}^b\bigl\lvert\chi_i(\Hol_{\ell_{i,a}}\Flowlat N_tU)-\chi_i(\Hol_{\ell_{i,a}}\Flowlat N_tU')\bigr\rvert\Bigr)\le Cd_a
\end{equation}
for all closed lattice paths $\ell_{i,a}$ in $\Lat N$ of physical length at most $\mathfrak l_i$, and
\[
 \sup_{\tau\le t\le T}\mathsf E_a(\Flowlat N_tU)\le C .
\]
\end{theorem}

The constants do not depend on the coupling, on any probability measure, or on the number of averaging steps. The estimate requires no convergence of the configurations as $a\to0$, no condition on swept areas, and no bound on higher derivatives, and it has no additive error term in the mesh. This allows us to apply it to finite-scale reconstructions with a growing number of scales.

\begin{proof}
Let $\delta$, $K$ be the constants of \cref{ch22:lem:bounded-input-continuation}. Suppose first that $d_a\le\delta$. By that lemma, the two Wilson flows have damped representatives $B$, $B'$, solving the gauge-fixed lattice equation on the intervals of a common reference family. They satisfy the individual bounds $\norm{B(t)}_{C_a^1},\norm{B'(t)}_{C_a^1}\le K$ and the difference bound $\norm{B(t)-B'(t)}_{C_a^1}\le Cd_a$. By gauge invariance and \cref{ch26:lem:lattice-energy-supplier}(2), the energies differ by at most $C_{L,K}Cd_a$, and each energy is bounded on every interval. Explicitly, a plaquette logarithm is $O_K(a^2)$, the difference of two of them is $O_K(a^2\norm{B-B'}_{C_a^1})$, and, since the differential of $f\mapsto q(e^f)$ is $O(\abs f)$, the difference of two plaquette energies is $O_K(a^4\norm{B-B'}_{C_a^1})$. The normalization cancels as
\[
 \frac8a\cdot3\Bigl(\frac La\Bigr)^3C_Ka^4\norm{B-B'}_{C_a^1}=24L^3C_K\norm{B-B'}_{C_a^1}.
\]
This is the energy $\mathsf E_a$, not $\mathcal E_a$. For the loops we apply \cref{ch22:cor:bounded-input-trace-stability} at each $t\in[\tau,T]$; its constant is uniform over the times in $[\tau,T]$ and over all paths within the length bounds.  The observables are continuous in $t$, which joins the finitely many intervals. If $d_a>\delta$, we use the individual energy bound and $\abs{\chi_i}\le\chi_i(\Id)$: the left side of \eqref{ch26:eq:bounded-input-energy-loop-stability} is at most $2C+2\sum_i\chi_i(\Id)\le(2C+2\sum_i\chi_i(\Id))d_a/\delta$, and we enlarge $C$ accordingly. All constants were fixed before the two configurations were chosen.
\end{proof}

The last deterministic statement concerns a fixed compact family of smooth fields: the cardinal interpolants, in the sense of \cref{ch13:lem:cardinal-columns}, of arrays on a fixed coarse mesh. Here the constants may depend on all derivatives of the family, unlike those of \cref{ch26:thm:bounded-input-energy-loop-stability}.

\begin{lemma}\label{ch26:lem:fixed-prefix-energy-paths}
Fix a coarse mesh $h>0$, a bound $M_h<\infty$, a finite horizon, and the cardinal basis, and let $f$ range over the cardinal interpolants of arrays on the lattice of mesh $h$ with supremum at most $M_h$, as in \cref{ch25:lem:fixed-smooth-prefix}. Let $0<\tau<T<\infty$, and let $\ell_1,\dots,\ell_b$ be loops with characters $\chi_1,\dots,\chi_b$ and time-independent admissible approximations $(\ell_{i,a})$, with comparison homotopies of swept area $\mathcal A_{i,a}\to0$. Then, as $a\to0$ along meshes compatible with $h$, the paths
\[
 t\mapsto\Bigl(\mathsf E_a\bigl(\Flowlat N_te^{af|_a}\bigr),\ \bigl(\chi_i(\Hol_{\ell_{i,a}}\Flowlat N_te^{af|_a})\bigr)_{i\le b}\Bigr),\qquad t\in[\tau,T],
\]
converge uniformly in $t\in[\tau,T]$, and uniformly over the family, to the paths $t\mapsto(E_L(\Flowcov_t[f]),(\chi_i(\Hol_{\ell_i}\Flowcov_t[f]))_{i\le b})$. More precisely, the uniform distance between these paths is at most
\begin{equation}\label{ch26:eq:fixed-prefix-energy-loop-consistency}
 C_{h,M_h,\tau,T,\mathscr W}\bigl(a+\max_i\mathcal A_{i,a}\bigr),
\end{equation}
where $\mathscr W$ denotes the list of loops, characters, and lengths. The limit map from arrays to $C([\tau,T];\R\times\C^b)$ is continuous.
\end{lemma}

\begin{proof}
We use the finite reference families and the consistency of the lattice flow with the sampled smooth flow in the proof of \cref{ch25:lem:fixed-smooth-prefix}. On each reference interval the $C_a^1$ distance between the damped representative and the sampled reference solution tends to zero uniformly over the family. The Lipschitz bound and the consistency for smooth samples in \cref{ch26:lem:lattice-energy-supplier} bound the error in the energy by $C\norm{A_a-S_ab}_{C_a^1}+Ca$. The reference bounds are uniform over this compact family and its finitely many reference families. The error in the loops is at most $C(a+\mathcal A_{i,a})$, by \cref{ch26:lem:holonomy-area-estimates}(1),(2) (as in the proof of \cref{ch25:lem:fixed-smooth-prefix}), plus the propagated error in the potential. All these bounds are uniform in time, which gives \eqref{ch26:eq:fixed-prefix-energy-loop-consistency}. The continuity of the limit map follows from the smooth dependence of the flow on its initial datum and the continuity of the energy in $C^1$.
\end{proof}

\section{Joint convergence under the conditioned measures}\label{ch26:sec:conditioned}

\paragraph{Standing assumptions.}
In \cref{ch26:sec:conditioned,ch26:sec:measurable-maps,ch26:sec:unconditioning} we fix $L>0$ and an odd integer $M\ge3$, together with the integer $J$, the remaining parameters $\Theta$ of the small-field event, and the coupling bound $\gamma_0\in(0,1]$ of \cref{ch20:thm:common-parameters}, for which \cref{ch20:thm:literal-payment} holds. We fix $\gamma\in(0,\gamma_0]$ and $n_*\in4\N$, and set $B=M^J$, $N_K=n_*B^K$, $a_K=L/N_K$, and $n_r=n_*B^r$. For $0\le r\le K$ let
\[
 \nu_{K\mid r}=\nu_{N_K,n_r,\gamma}=\mu_{N_K,\gamma}\bigl(\,\cdot\mid S_{N_K,n_r,\gamma}\bigr),\qquad e_{K\mid r}=\mu_{N_K,\gamma}\bigl(S_{N_K,n_r,\gamma}^c\bigr)
\]
be the conditioned Wilson measure with coarse side $n_r$ and the corresponding small-field failure probability. Let $\mathcal R$ be the set of indices $r$ for which \cref{ch25:thm:finite-mesh-prefix-control}, and hence \cref{ch25:thm:selected-loop-limit,ch25:thm:original-loop-stitching}, apply at the coarse side $n_r$; this set is infinite. By \cref{ch20:thm:literal-payment}, as recorded in \cref{ch25:thm:original-loop-stitching}, for $r\in\mathcal R$ we have
\begin{equation}\label{ch26:eq:failure-bound}
 e_{K\mid r}\le\epsilon_K+F_\gamma(n_r),\qquad \epsilon_K\to0\ (K\to\infty),\qquad F_\gamma(n_r)\to0\ (r\to\infty),
\end{equation}
and one may take $\epsilon_K=0$ and $F_\gamma(u)=C'u^3e^{-\bar cu/\gamma}+C_{\mathrm w}u^3e^{-a_{\mathrm w}\log^2\sqrt{Mu/\gamma}}$.

The conditioning is removed by the following elementary identity. If $e_{K\mid r}<1$, then $\mu_{N_K,\gamma}=(1-e_{K\mid r})\nu_{K\mid r}+e_{K\mid r}\rho_{K\mid r}$ with $\rho_{K\mid r}=\mu_{N_K,\gamma}(\,\cdot\mid S^c_{N_K,n_r,\gamma})$ (any probability measure if $e_{K\mid r}=0$). In particular,
\begin{equation}\label{ch26:eq:tail-transfer}
 \mu_{N_K,\gamma}(\mathcal B)\le\nu_{K\mid r}(\mathcal B)+e_{K\mid r}\qquad\text{for every Borel event }\mathcal B,
\end{equation}
and $\abs{\E_{\mu_{N_K,\gamma}}F-\E_{\nu_{K\mid r}}F}\le De_{K\mid r}$ for every measurable $F$ with $0\le F\le D$, and $\le2e_{K\mid r}\norm F_\infty$ for every bounded complex measurable $F$ (\cref{ch02:lem:bounded-transfer}). We always use these bounds in the following order: first $K\to\infty$ at a fixed $r\in\mathcal R$, and then $r\to\infty$ in $\mathcal R$.

\paragraph{Finite-scale reconstructions.}
Fix $r\in\mathcal R$ and write $n=n_r$ and $\nu_K=\nu_{nB^K,n,\gamma}$, so that $\nu_K=\nu_{K+r\mid r}$. We recall the following objects from \cref{ch25:thm:finite-mesh-prefix-control}, with input horizon $T_0=L^2$; they are all defined on the joint realization of \cref{ch12:rem:joint-haar-realization,ch25:thm:finite-mesh-prefix-control}, whose fine-configuration marginal is $\nu_K$. The reconstruction coupled to $U$ with the reconstruction maps of \cref{ch12:thm:replacement-family} gives arrays $A_j$, $0\le j\le K$, on the lattices of mesh $a_j=(L/n)B^{-j}$, and the configuration $e^{a_KA_K}$ is a gauge representative of $U$. For $0\le q\le K$, the finite-scale reconstruction from the first $q$ renormalization group steps from the coarse side is the fine configuration $U_K^{[q]}=\exp(a_KI_{a_q\to a_K}A_q)$, where $I_{a_q\to a_K}$ is the cardinal interpolation of \cref{ch13:lem:cardinal-columns}. Its flow data at mesh $a_K$ are $x_q=\Heat\cdot{a_K}I_{a_q\to a_K}A_q$ and $y_q=\Duhamel{a_K}(x_q,x_q)$, and those of $U$ are $x_K$, $y_K$. We set
\[
 \begin{gathered}
 \mathsf R_K=\Xnorm\alpha{a_K}(x_K)+\Ynorm\alpha{a_K}(y_K),\qquad \rho(R)=\sup_{K\ge0}\nu_K\{\mathsf R_K>R\},\\
 D_{K,q}=\Xnorm\alpha{a_K}(x_K-x_q)+\Ynorm\alpha{a_K}(y_K-y_q).
 \end{gathered}
\]
By \cref{ch25:thm:finite-mesh-prefix-control}, we have $\rho(R)\to0$ as $R\to\infty$ and
\begin{equation}\label{ch26:eq:finite-scale-tail}
 \lim_{q\to\infty}\sup_{K\ge q}\nu_K\{D_{K,q}>\eta\}=0\qquad\text{for every }\eta>0 .
\end{equation}
For each fixed $q$, there exists a compact set $\mathcal C_q$ of arrays, independent of $K\ge q$, that supports the law of $A_q$ under every $\nu_K$. These laws converge weakly as $K\to\infty$ to a law supported on $\mathcal C_q$ (\cref{ch12:thm:representative-prefixes}). Let $f_q$ be the cardinal interpolant of $A_q$ on the torus, a one-form, and let $\lambda_q=\lambda_{r,q}$ be the law of the trajectory $t\mapsto\Flowcov_t[f_q]$ when $A_q$ has this limiting law.

\begin{theorem}\label{ch26:thm:selected-energy-loop-limit}
Assume the standing assumptions, and let $r\in\mathcal R$. There exists a Borel probability measure $\lambda_r$ on $\OrbitSpace$, written $\lambda_{r,\gamma}$ when the coupling is displayed, with the following properties.
\begin{enumerate}
\item As $q\to\infty$, every finite vector of energies $E_L(X(v))$, $v>0$, and functions $W_{\ell,\chi,t}$ under $X\sim\lambda_q$ converges in law to the same vector under $X\sim\lambda_r$, and $(i^{1,2})_\#\lambda_q\to(i^{1,2})_\#\lambda_r$ against bounded $\mathcal T_{1,2}$-continuous functions.
\item Let $v_1,\dots,v_p>0$. For $h\le b$ let $\ell_h$ be loops with admissible approximations $(\ell_{h,K})_K$ along $(N_K)_K$, let $\chi_h$ be characters, let $t_h>0$, and write $W^{\mathrm{lat}}_{K,h}=\chi_h(\Hol_{\ell_{h,K}}\Flowlat{N_K}_{t_h}U)$. Then, under $\nu_{K\mid r}$, as $K\to\infty$,
\[
 \Bigl(\bigl(\mathsf E_{a_K}(\Flowlat{N_K}_{v_i}U)\bigr)_{i\le p},\bigl(W^{\mathrm{lat}}_{K,h}\bigr)_{h\le b}\Bigr)\Longrightarrow\Bigl(\bigl(E_L(X(v_i))\bigr)_{i\le p},\bigl(W_{\ell_h,\chi_h,t_h}(X)\bigr)_{h\le b}\Bigr),
\]
where $X\sim\lambda_r$.
\item Suppose that the paths $\ell_{h,K}$ do not depend on the time, and let $0<\tau<T<\infty$. Then, under $\nu_{K\mid r}$, the processes
\[
 t\mapsto\Bigl(\mathsf E_{a_K}(\Flowlat{N_K}_tU),\bigl(\chi_h(\Hol_{\ell_{h,K}}\Flowlat{N_K}_tU)\bigr)_{h\le b}\Bigr),\qquad t\in[\tau,T],
\]
converge in law in $C([\tau,T];\R\times\C^b)$ to $t\mapsto(E_L(X(t)),(W_{\ell_h,\chi_h,t}(X))_{h\le b})$ with $X\sim\lambda_r$. If $(\ell'_{h,K})_K$ are other time-independent admissible approximations of the same loops, then
\[
 \lim_{K\to\infty}\E_{\nu_{K\mid r}}\sup_{\tau\le t\le T}\max_{h\le b}\bigl\lvert\chi_h(\Hol_{\ell_{h,K}}\Flowlat{N_K}_tU)-\chi_h(\Hol_{\ell'_{h,K}}\Flowlat{N_K}_tU)\bigr\rvert=0 .
\]
\item For admissible approximations with swept areas $O(a_K)$, in particular those of \cref{ch26:def:actual-loop-coordinates}, the limit laws of the loop vectors in (2) are those of \cref{ch25:thm:selected-loop-limit}.
\item For every $t>0$,
\[
 \lim_{A\to\infty}\sup_{K\ge r}\nu_{K\mid r}\bigl\{\mathsf E_{a_K}(\Flowlat{N_K}_tU)>A\bigr\}=0,\qquad \lim_{A\to\infty}\sup_{K\ge0}\mu_{N_K,\gamma}\bigl\{\mathsf E_{a_K}(\Flowlat{N_K}_tU)>A\bigr\}=0 .
\]
\end{enumerate}
\end{theorem}

All convergence moduli are at the fixed coupling $\gamma$ and, for the conditioned measures, at the fixed index $r$.

\begin{proof}
We fix $r\in\mathcal R$ and use the reindexed measures $\nu_K$ and the notation introduced above; the statements for $\nu_{K\mid r}$ follow by the shift $K\mapsto K+r$. We first construct the laws $\lambda_q$ and show that the lattice observables of $U$ are close in law to those of the finite-scale reconstructions, whose limits are continuum observables under $\lambda_q$; this produces joint limits of the lattice observables. We then prove that the energies under $\lambda_q$ are tight, extract a limit $\lambda_r$ using the compactness theorem of Cao and Chatterjee for Sobolev trajectories, identify $\lambda_r$ by its Wilson loops, and use the continuity of energies after a positive time (\cref{ch26:lem:sobolev-positive-time-energy}) to identify the joint limits of energies and loops.

\paragraph{Step 1: the laws $\lambda_q$.}
The map from arrays $A_q$ to the initial datum $f_q$ is linear and continuous in every smooth norm, and by \cref{ch21:thm:continuum-atlas} the smooth flow depends continuously on its initial datum on every finite horizon. Hence every determining coordinate $w_j$ of the trajectory $t\mapsto\Flowcov_t[f_q]$ is a continuous function of the array. Since the Borel $\sigma$-algebra of $\OrbitSpace$ is generated by the $w_j$ (\cref{ch26:thm:wilson-borel-space}), the map from arrays to trajectories is measurable, and $\lambda_q$ is a Borel probability measure on $\OrbitSpace$. Its image $(i^{1,2})_\#\lambda_q$ is a Borel probability measure on $\OrbitSpace^{1,2}$, by Step 4 of the proof of \cref{ch26:thm:wilson-borel-space}.

\paragraph{Step 2: approximation by finite-scale reconstructions.}
Fix a finite list as in (2), respectively a time-independent list and an interval $[\tau,T]$ as in (3). Let $Z_K$ be the corresponding finite vector, respectively path, of observables of $U$, with values in the complete separable metric space $E=\R^p\times\C^b$, respectively $E=C([\tau,T];\R\times\C^b)$, which we equip with the bounded metric $d=\min(2,\norm{\cdot}_\infty)$. Let $Z_K^{[q]}$ be the same observables of the finite-scale reconstruction $U_K^{[q]}$, on that same joint realization. Since $e^{a_KA_K}$ is gauge equivalent to $U$ there, their joint gauge-invariant observables agree sample by sample, and their law is the required law under the $U$-marginal $\nu_K$.

On the event $\{\mathsf R_K\le R,\ D_{K,q}\le\eta\}$ with $\eta\le1$, both flow data have norm at most $R+1$, and the two potentials are in the same gauge. By \cref{ch26:thm:bounded-input-energy-loop-stability} at radius $R+1$, applied on an interval containing all times of the list, we have $d(Z_K,Z_K^{[q]})\le C_R\eta$ whenever $a_K\le a_*(R+1)$. We conclude that, for every test function $\phi$ on $E$ bounded by one and with Lipschitz constant at most one,
\begin{equation}\label{ch26:eq:joint-observable-prefix-BL-bound}
 \bigl\lvert\E_{\nu_K}\phi(Z_K)-\E_{\nu_K}\phi(Z_K^{[q]})\bigr\rvert\le C_R\eta+2\rho(R)+2\nu_K\{D_{K,q}>\eta\}
\end{equation}
for all $K$ with $a_K\le a_*(R+1)$. This threshold does not depend on $q$. By \eqref{ch26:eq:finite-scale-tail}, the right side of \eqref{ch26:eq:joint-observable-prefix-BL-bound} tends to zero, uniformly in $K\ge q$, if we choose first $R$ large, then $\eta$ small, and then $q$ large, as in the proof of \cref{ch25:thm:selected-loop-limit}.

Fix $q$, and let $G$ be the map that sends a trajectory to the continuum energies and Wilson loops of the list. By \cref{ch26:lem:fixed-prefix-energy-paths}, applied with the coarse mesh $a_q$ and the compact set $\mathcal C_q$, the observables of $U_K^{[q]}$ converge as $K\to\infty$, uniformly for $A_q\in\mathcal C_q$, to the continuous function $A_q\mapsto G(t\mapsto\Flowcov_t[f_q])$. Combining this with the weak convergence of the laws of $A_q$, which are all supported on $\mathcal C_q$, we obtain $Z_K^{[q]}\Rightarrow G_\#\lambda_q$. The observable maps converge uniformly on $\mathcal C_q$ to a continuous map, and each fixed-$K$ map is continuous on $\mathcal C_q$. By uniform convergence, compactness of $\mathcal C_q$, and completeness of $E$, the union of their images has compact closure, and so does the union of the supports of the laws of $Z_K^{[q]}$, $K\ge q$. Each $Z_K$ has compact support, since the compact configuration space is mapped continuously into $E$ by the finite-dimensional Wilson flow. By \cref{ch25:lem:probability-approximation}, a version of the converging-together principle \cite[Theorem 3.2]{Billingsley1999} that also constructs the limit, the laws of $Z_K$ converge to a probability measure $\rho_G$ on $E$. Letting $K\to\infty$ at fixed $q$ in \eqref{ch26:eq:joint-observable-prefix-BL-bound}, we find that $G_\#\lambda_q\to\rho_G$ as $q\to\infty$. The argument applies to every finite list, and in particular to the union of any two lists. The limits are therefore consistent under unions and projections, and we never combine separately obtained marginal limits.

\paragraph{Step 3: tightness of the energies under $\lambda_q$.}
Let $t>0$ and $\varepsilon>0$. Fix $R$ with $\rho(R)<\varepsilon$. By \eqref{ch26:eq:finite-scale-tail}, for all sufficiently large $q$ we have $\sup_{K\ge q}\nu_K\{D_{K,q}>1\}<\varepsilon$, and we may also assume $a_q\le a_*(R+1)$, so that $a_K\le a_*(R+1)$ for all $K\ge q$. On the event $\{\mathsf R_K\le R,\ D_{K,q}\le1\}$ the flow data of $U_K^{[q]}$ have norm at most $R+1$, and by the individual bound in \cref{ch26:thm:bounded-input-energy-loop-stability} we have $\mathsf E_{a_K}(\Flowlat{nB^K}_tU_K^{[q]})\le C_{R,t}$ for a deterministic $C_{R,t}$. Let $\phi$ be continuous, with $\phi=0$ on $(-\infty,C_{R,t}]$, $\phi=1$ on $[C_{R,t}+1,\infty)$, and $0\le\phi\le1$. Then $\E_{\nu_K}\phi(\mathsf E_{a_K}(\Flowlat{nB^K}_tU^{[q]}_K))\le2\varepsilon$ for $K\ge q$. Letting $K\to\infty$, by \cref{ch26:lem:fixed-prefix-energy-paths} and the convergence of the law of $A_q$, we obtain
\[
 \lambda_q\bigl\{E_L(X(t))>C_{R,t}+1\bigr\}\le\E_{\lambda_q}\phi\bigl(E_L(X(t))\bigr)\le2\varepsilon .
\]
The finitely many smaller $q$ have laws supported on compact sets of smooth initial data, and their energies at time $t$ are bounded. We conclude that the energies at time $t$ are tight under $\{\lambda_q\}_{q\ge0}$, for every $t>0$.

\paragraph{Step 4: the limit $\lambda_r$.}
The compactness theorem for Sobolev trajectories \cite[Theorem 3.73, pp.~41--42]{CCState2023v4} applies to Borel $\OrbitSpace^{1,2}$-valued random variables whose energy laws at each positive time are tight, which we have just verified for $(i^{1,2})_\#\lambda_q$. For fixed $L$ we use the rescaling of \cref{ch26:lem:sobolev-quotient-facts}. We obtain a subsequence along which $(i^{1,2})_\#\lambda_q$ converges, against bounded $\mathcal T_{1,2}$-continuous functions, to a Borel probability measure $\eta$ on $\OrbitSpace^{1,2}$. We set $\lambda_r=(j^{1,2})_\#\eta$, a Borel probability measure on $\OrbitSpace$. By \cref{ch26:lem:sobolev-quotient-facts}(6),(7), $j^{1,2}$ preserves the functions $W_{\ell,\chi,t}$, and these are continuous on $\OrbitSpace^{1,2}$. Hence the finite joint laws of the functions $W_{\ell,\chi,t}$ under $\lambda_r$ are the limits of those under $\lambda_q$ along the subsequence. By Step 2, these are the marginals of the limits $\rho_G$, so they do not depend on the subsequence. By \cref{ch26:thm:wilson-borel-space}(4), $\lambda_r$ does not depend on the subsequence. Since $i^{1,2}j^{1,2}=\mathrm{Id}$, we have $\eta=(i^{1,2})_\#\lambda_r$, so the limit $\eta$ is unique. The whole sequence $(i^{1,2})_\#\lambda_q$ therefore converges to $(i^{1,2})_\#\lambda_r$: otherwise a subsequence would stay away from it, and a further subsequence would converge to $(i^{1,2})_\#\lambda_r$, a contradiction.

\paragraph{Step 5: identification of the energies.}
By \cref{ch26:lem:sobolev-positive-time-energy}, for every $v>0$ the function $Z\mapsto E_L(Z(v))$ is continuous on $(\OrbitSpace^{1,2},\mathcal T_{1,2})$; one factors the evaluation at time $v$ through an earlier time $s\in(0,v)$. The functions $W_{\ell,\chi,t}\circ j^{1,2}$ are continuous as well. Applying bounded continuous functions to the whole vector, we see from Step 4 that every finite vector of energies and Wilson loops under $\lambda_q$ converges in law to the same vector under $\lambda_r$. This proves (1). By Step 2 applied to finite vectors, the same vectors under $\lambda_q$ converge to the limit law $\rho_G$ of the lattice observables. We conclude that $\rho_G$ is the law of the continuum vector under $\lambda_r$, which proves (2). This step uses the continuity of the energy after a positive time; measurability of the energy, or convergence of the energy marginals separately, would not suffice.

\paragraph{Step 6: paths and comparison of approximations.}
In the setting of (3), the limit $\rho_G$ is a probability measure on continuous paths, and by Step 5 its finite-dimensional distributions at rational times coincide with those of $G_\#\lambda_r$. Evaluations at rational times generate the Borel $\sigma$-algebra of $C([\tau,T];\R\times\C^b)$ and determine probability measures on it, and the continuum path map $G$ is Borel for the same reason. This implies that $\rho_G=G_\#\lambda_r$. For two time-independent admissible approximations, we apply this to the union of the two lists. In the limit, the corresponding loop paths coincide. The supremum over $[\tau,T]$ of their maximal difference is a continuous function of the joint path, bounded by $2\max_h\chi_h(\Id)$. It converges in law to zero, and since it is bounded, its expectation tends to zero. This proves (3).

For approximations with swept areas $O(a_K)$ and lists consisting only of loops, Step 2 is the argument of \cref{ch25:thm:selected-loop-limit}, and both limits are the limits as $q\to\infty$ of the laws $G_\#\lambda_q$; this proves (4).

\paragraph{Step 7: tails of the lattice energies.}
The tails under the conditioned measures follow from the tightness of $\mathsf R_K$ and the individual energy bound of \cref{ch26:thm:bounded-input-energy-loop-stability}, applied with $U'=U$. The finitely many meshes above the threshold $a_*$ are covered by the deterministic bound $\mathsf E_a(U)\le(8/a)\cdot3N^3\cdot2=48N^3/a$, since $0\le q\le2$. For the Wilson measures we use \eqref{ch26:eq:tail-transfer} and \eqref{ch26:eq:failure-bound}:
\[
 \mu_{N_K,\gamma}\bigl\{\mathsf E_{a_K}(\Flowlat{N_K}_tU)>A\bigr\}\le\nu_{K\mid r}\bigl\{\mathsf E_{a_K}(\Flowlat{N_K}_tU)>A\bigr\}+\epsilon_K+F_\gamma(n_r).
\]
We take the limit superior as $K\to\infty$, then let $A\to\infty$ at fixed $r$, and finally let $r\to\infty$ in $\mathcal R$. This shows that $\lim_{A\to\infty}\limsup_{K\to\infty}\mu_{N_K,\gamma}\{\mathsf E_{a_K}(\Flowlat{N_K}_tU)>A\}=0$. The finitely many remaining sides $N_K$ have the deterministic bound $48N_K^3/a_K$, which proves (5).
\end{proof}

\section{Measurable approximation by smooth trajectories}\label{ch26:sec:measurable-maps}

We now construct Borel maps $\pi_K$ that approximate the lattice Wilson loop coordinates by smooth trajectories, subject to one-sided energy bounds. The maps choose from the countable family of trajectories $X_q$ of \cref{ch26:lem:energy-loop-dictionary}, so no measurable choice of gauges is needed. The energy bounds transfer the tightness of the lattice energies to the trajectories $\pi_K(U)$. The map $\pi_K$ is an auxiliary measurable approximation, not a canonical continuum interpolation of a lattice configuration.

\begin{theorem}\label{ch26:thm:energy-constrained-matching}
Assume the standing assumptions of \cref{ch26:sec:conditioned}. Let $(X_q)_{q\ge1}$ be the trajectories of \cref{ch26:lem:energy-loop-dictionary}, let $w_j$ and $W^{\mathrm{lat}}_{K,j}$ be as in \cref{ch26:thm:wilson-borel-space,ch26:def:actual-loop-coordinates}, and set $s_i=L^22^{-i}$ and $\varepsilon_m=2^{-m}$. For $m\ge1$, $K\ge0$, and $U\in\Conf{N_K}$, we say that $q$ satisfies the level-$m$ conditions at $U$ if
\begin{equation}\label{ch26:eq:energy-constrained-feasibility}
 \begin{aligned}
 \abs{w_j(X_q)-W^{\mathrm{lat}}_{K,j}(U)}&<\varepsilon_m &&(j\le m),\\
 E_L(X_q(s_i))&<\mathsf E_{a_K}(\Flowlat{N_K}_{s_i}U)+\varepsilon_m &&(i\le m).
 \end{aligned}
\end{equation}
Let $\pi_{K,m}(U)=X_q$ for the least $q$ satisfying the level-$m$ conditions at $U$, let $\pi_{K,m}(U)=X_1$, the zero trajectory, if there is no such $q$, and let $\pi_{K,0}=X_1$. Then the following statements hold.
\begin{enumerate}
\item Each map $\pi_{K,m}:\Conf{N_K}\to\OrbitSpace$ is Borel and invariant under all lattice gauge transformations.
\item For each fixed $m\ge1$, the probability that no $q$ satisfies the level-$m$ conditions tends to zero as $K\to\infty$, both under $\nu_{K\mid r}$ for every $r\in\mathcal R$ and under $\mu_{N_K,\gamma}$.
\item There exists a nondecreasing sequence of integers $m(K)\to\infty$, depending only on the data fixed in the standing assumptions and in this theorem, and not on $U$, such that the maps $\pi_K=\pi_{K,m(K)}$ satisfy, for every $r\in\mathcal R$, every $j\ge1$, and every $t>0$,
\[
 \lim_{K\to\infty}\E_{\nu_{K\mid r}}\abs{w_j(\pi_K(U))-W^{\mathrm{lat}}_{K,j}(U)}=0,\qquad \lim_{R\to\infty}\sup_{K\ge r}\nu_{K\mid r}\bigl\{E_L(\pi_K(U)(t))>R\bigr\}=0,
\]
and such that the image measures $(\pi_K)_\#\nu_{K\mid r}$ converge to $\lambda_r$ against every bounded $\WilsonTopology$-continuous function and weakly with respect to $\CoordMetric$.
\item Let $\mathscr W$ be a finite list of loops with admissible approximations, characters, and positive times as in \cref{ch26:thm:selected-energy-loop-limit}(2), with lattice vector $\mathscr W^{\mathrm{lat}}_K(U)$ and continuum vector $\mathscr W(X)$. Then for every bounded continuous function $f$ of this vector and every $r\in\mathcal R$,
\[
 \lim_{K\to\infty}\E_{\nu_{K\mid r}}\bigl\lvert f(\mathscr W(\pi_K(U)))-f(\mathscr W^{\mathrm{lat}}_K(U))\bigr\rvert=0 .
\]
\end{enumerate}
\end{theorem}

The sequence $m(K)$ may depend on $L$, $\gamma$, $M$, $J$, $\Theta$, $n_*$, the enumeration $(b_q)$, the loops and times $(\ell_j,t_j)$, and the convergence moduli in (2) for the countably many indices $r\in\mathcal R$. The maps $\pi_K$ do not depend on the index $r$ that is later used to study their laws.

\begin{proof}
We prove (1) directly from the definition, (2) from the joint convergence of \cref{ch26:thm:selected-energy-loop-limit} and an open-set argument, and then choose $m(K)$ by a diagonal argument. The energy constraint gives the tails in (3), the compactness of energy sublevel sets and the determining property of the $w_j$ identify the limits, and an approximation by functions of finitely many coordinates gives (4).

\paragraph{Step 1: measurability and invariance.}
Each condition in \eqref{ch26:eq:energy-constrained-feasibility} is a strict inequality between continuous gauge-invariant functions of $U$. Then the set $F_{K,m,q}$ of configurations at which $q$ satisfies the level-$m$ conditions is open, in particular Borel, and invariant under lattice gauge transformations. The event that $q$ is the least such index is $F_{K,m,q}\setminus\bigcup_{q'<q}F_{K,m,q'}$, and the event that no index satisfies the conditions is the complement of $\mathcal S_{K,m}=\bigcup_qF_{K,m,q}$. For a Borel set $\mathcal B\subset\OrbitSpace$, the preimage $\pi_{K,m}^{-1}(\mathcal B)$ is the countable union of the events that $q$ is the least index, over those $q$ with $X_q\in\mathcal B$, together with the failure event if $X_1\in\mathcal B$. This proves that $\pi_{K,m}$ is Borel. Gauge invariance holds event by event.

\paragraph{Step 2: success at a fixed level.}
Fix $m\ge1$. Let $\mathcal O_m\subset\R^{2m}$ be the union over $q$ of the sets
\[
 \bigl\{(u,v)\in\R^m\times\R^m:\ \abs{w_j(X_q)-u_j}<\varepsilon_m,\ E_L(X_q(s_i))<v_i+\varepsilon_m\ (i,j\le m)\bigr\}.
\]
It is open, and by \cref{ch26:lem:energy-loop-dictionary} it contains the vector $((w_j(X))_{j\le m},(E_L(X(s_i)))_{i\le m})$ for every $X\in\OrbitSpace$. By \cref{ch26:thm:selected-energy-loop-limit}(2), applied to the joint vector of the first $m$ lattice coordinates and the lattice energies at the times $s_1,\dots,s_m$, and by the portmanteau theorem for open sets \cite[Theorem 2.1]{Billingsley1999},
\[
 \liminf_{K\to\infty}\nu_{K\mid r}(\mathcal S_{K,m})\ge\lambda_r\bigl\{\bigl((w_j(X))_{j\le m},(E_L(X(s_i)))_{i\le m}\bigr)\in\mathcal O_m\bigr\}=1 .
\]
This uses the joint convergence of energies and loops on the same configuration. By \eqref{ch26:eq:tail-transfer} and \eqref{ch26:eq:failure-bound},
\[
 \limsup_{K\to\infty}\mu_{N_K,\gamma}(\mathcal S_{K,m}^c)\le F_\gamma(n_r),
\]
and letting $r\to\infty$ in $\mathcal R$, we obtain (2) for the Wilson measures.

\paragraph{Step 3: the choice of $m(K)$ and the coordinates.}
We enumerate $\mathcal R$ as $r(1),r(2),\dots$. We choose strictly increasing integers $K_m\ge\max\{m,r(1),\dots,r(m)\}$ such that for every $K\ge K_m$ the probability of $\mathcal S_{K,m}^c$ is at most $2^{-m}$, under $\mu_{N_K,\gamma}$ and under each of $\nu_{K\mid r(1)},\dots,\nu_{K\mid r(m)}$. This is possible by Step 2, since each $K_m$ involves only finitely many requirements. We set $m(K)=\max\{m:K_m\le K\}$, and $m(K)=0$ if this set is empty. This is a single deterministic definition along the sequence $N_K$. Fix $j\ge1$ and $r=r(l)\in\mathcal R$. For all sufficiently large $K$ we have $m(K)\ge\max(j,l)$, and then, both under $\nu_{K\mid r}$ and under $\mu_{N_K,\gamma}$,
\begin{equation}\label{ch26:eq:matching-coordinate-error}
 \E\abs{w_j(\pi_K(U))-W^{\mathrm{lat}}_{K,j}(U)}\le2^{-m(K)}+2\,\Prob(\mathcal S_{K,m(K)}^c)\le3\cdot2^{-m(K)} .
\end{equation}
Here we used the conditions \eqref{ch26:eq:energy-constrained-feasibility} with $j\le m(K)$ on the event $\mathcal S_{K,m(K)}$, and \eqref{ch26:eq:normalized-discrepancy-bound} on its complement.

\paragraph{Step 4: energies.}
Let $i\le m(K)$. On the event $\mathcal S_{K,m(K)}$ the energy condition in \eqref{ch26:eq:energy-constrained-feasibility} holds, and on its complement the zero trajectory has energy zero. We conclude that for every configuration $U\in\Conf{N_K}$,
\begin{equation}\label{ch26:eq:matching-energy-domination}
 E_L(\pi_K(U)(s_i))\le\mathsf E_{a_K}(\Flowlat{N_K}_{s_i}U)+2^{-m(K)}\qquad(i\le m(K)).
\end{equation}
Fix $i$. By \cref{ch26:thm:selected-energy-loop-limit}(5), the lattice energies at time $s_i$ have tails that are uniform in $K\ge r$ under $\nu_{K\mid r}$ and uniform in $K\ge0$ under $\mu_{N_K,\gamma}$. By \eqref{ch26:eq:matching-energy-domination} the same holds for $E_L(\pi_K(U)(s_i))$ for all $K$ with $m(K)\ge i$. For each of the finitely many other $K$, every output $\pi_K(U)$ is one of the smooth trajectories $X_q$. Then $E_L(\pi_K(U)(s_i))$ is a finite measurable function of $U$, and its tail probabilities tend to zero by continuity from above of the measure. Combining the two cases, we find that for every $i$ the energies $E_L(\pi_K(U)(s_i))$ have tails that are uniform in $K\ge r$ under $\nu_{K\mid r}$ and uniform in $K\ge0$ under $\mu_{N_K,\gamma}$. For an arbitrary $t>0$ we choose $s_i\le t$ and use the monotonicity of the continuum energy. This proves the tail bound in (3).

\paragraph{Step 5: convergence of the image measures.}
Fix $r\in\mathcal R$. By Step 4 and \cref{ch26:thm:energy-compact-containment}, the image measures $(\pi_K)_\#\nu_{K\mid r}$ have compact containment, and every subsequence has a further subsequence converging against bounded $\WilsonTopology$-continuous functions and weakly for $\CoordMetric$. By \cref{ch26:thm:selected-energy-loop-limit}(2), the finite vectors $(W^{\mathrm{lat}}_{K,j})_{j\le b}$ converge in law under $\nu_{K\mid r}$ to $(w_j)_{j\le b}$ under $\lambda_r$. By \eqref{ch26:eq:matching-coordinate-error}, Markov's inequality, and uniform continuity of bounded continuous functions on the cube $[-1,1]^b$, the vectors $(w_j(\pi_K(U)))_{j\le b}$ have the same limit laws. Then every subsequential limit of the image measures has the same finite joint laws of the $w_j$ as $\lambda_r$, and by \cref{ch26:thm:wilson-borel-space}(4) it equals $\lambda_r$. Since every subsequence has a further subsequence with this limit, every bounded $\WilsonTopology$-continuous function converges along the whole sequence. A bounded $\CoordMetric$-continuous function is $\WilsonTopology$-continuous, which gives the weak convergence for $\CoordMetric$. This completes the proof of (3).

\paragraph{Step 6: additional lists.}
We now prove (4); the argument uses only compact sets and does not require the functions $W_{\ell,\chi,t}$ of the list to be $\CoordMetric$-continuous. It suffices to treat real $f$; for complex $f$ we apply the result to the real and imaginary parts. Let $h(X)=f(\mathscr W(X))$ and $D=\norm f_\infty$; only the values of $f$ on the compact range of the character vector matter. Let $\eta>0$. By Step 4, \cref{ch26:thm:energy-compact-containment}, and the finiteness of the energies under $\lambda_r$, there exists a compact set $\mathcal C=\mathcal K(R)$ with mass at least $1-\eta$ under every image measure $(\pi_K)_\#\nu_{K\mid r}$ and under $\lambda_r$. Let $\delta>0$. By \cref{ch26:lem:compact-wilson-cylinder} there exist $b$ and a continuous $G:[-1,1]^b\to[-D,D]$ with $\abs{h-G\circ p_b}<\delta$ on $\mathcal C$, where $p_bX=(w_j(X))_{j\le b}$. Then
\[
 \E_{\nu_{K\mid r}}\abs{h(\pi_K(U))-G(p_b\pi_K(U))}\le\delta+2D\eta .
\]
By (3) and the uniform continuity of $G$, $\E_{\nu_{K\mid r}}\abs{G(p_b\pi_K(U))-G((W^{\mathrm{lat}}_{K,j}(U))_{j\le b})}\to0$. Next we apply \cref{ch26:thm:selected-energy-loop-limit}(2) to the single joint list consisting of the first $b$ coordinates and the whole list $\mathscr W$. Its limit is the corresponding vector under $\lambda_r$, and applying the bounded continuous function $\abs{G(u)-f(v)}$ to the joint vector, we obtain
\[
 \lim_{K\to\infty}\E_{\nu_{K\mid r}}\bigl\lvert G\bigl((W^{\mathrm{lat}}_{K,j}(U))_{j\le b}\bigr)-f(\mathscr W^{\mathrm{lat}}_K(U))\bigr\rvert=\E_{\lambda_r}\abs{G(p_bX)-h(X)}\le\delta+2D\eta .
\]
By the triangle inequality, the limit superior in (4) is at most $2\delta+4D\eta$, and we let $\delta,\eta\to0$.
\end{proof}

\section{Removal of the conditioning}\label{ch26:sec:unconditioning}

\begin{theorem}\label{ch26:thm:orbit-limit}
Assume the standing assumptions of \cref{ch26:sec:conditioned}, and let $\pi_K$ be the maps of \cref{ch26:thm:energy-constrained-matching}. Then the following statements hold.
\begin{enumerate}
\item For every $t>0$,
\[
 \lim_{R\to\infty}\sup_{K\ge0}\mu_{N_K,\gamma}\bigl\{E_L(\pi_K(U)(t))>R\bigr\}=0 .
\]
\item The image measures $(\pi_K)_\#\mu_{N_K,\gamma}$ have compact containment, and they converge, against every bounded $\WilsonTopology$-continuous function and weakly with respect to $\CoordMetric$, to a Borel probability measure $\OrbitLaw$ on $\OrbitSpace$.
\item For every $j\ge1$, $\lim_{K\to\infty}\E_{\mu_{N_K,\gamma}}\abs{w_j(\pi_K(U))-W^{\mathrm{lat}}_{K,j}(U)}=0$.
\item For every finite list $\mathscr W$ as in \cref{ch26:thm:energy-constrained-matching}(4) and every bounded continuous function $f$ of its vector,
\[
 \begin{gathered}
 \lim_{K\to\infty}\E_{\mu_{N_K,\gamma}}f\bigl(\mathscr W^{\mathrm{lat}}_K(U)\bigr)=\int f(\mathscr W(X))\,d\OrbitLaw(X),\\
 \lim_{K\to\infty}\E_{\mu_{N_K,\gamma}}\bigl\lvert f(\mathscr W(\pi_K(U)))-f(\mathscr W^{\mathrm{lat}}_K(U))\bigr\rvert=0 .
 \end{gathered}
\]
\end{enumerate}
\end{theorem}

All statements concern the whole sequence $N_K=n_*B^K$ at the fixed coupling $\gamma$, and the convergence moduli and $m(K)$ may depend on $\gamma$ and on this sequence.

\begin{proof}
Statement (1) and the bound \eqref{ch26:eq:matching-coordinate-error} under $\mu_{N_K,\gamma}$, which gives (3), were proved in Steps 3 and 4 of the proof of \cref{ch26:thm:energy-constrained-matching}. By (1) and \cref{ch26:thm:energy-compact-containment}, the image measures have compact containment, and every subsequence has a further subsequence converging against bounded $\WilsonTopology$-continuous functions and weakly for $\CoordMetric$. By \cref{ch25:thm:original-loop-stitching}, applied to the fundamental characters and multiplied by $1/2$, every finite vector $(W^{\mathrm{lat}}_{K,j})_{j\le b}$ converges in law under $\mu_{N_K,\gamma}$ along the whole sequence. By (3), every subsequential limit of the image measures has these limits as the finite joint laws of the $w_j$, and by \cref{ch26:thm:wilson-borel-space}(4) all subsequential limits coincide. Applying the compactness to a subsequence that stays away from this common limit gives a contradiction, which proves (2).

Fix a finite list $\mathscr W$ and a bounded continuous $f$. By \cref{ch26:thm:energy-constrained-matching}(4), the nonnegative discrepancy
\[
 D_K=\bigl\lvert f(\mathscr W(\pi_K(U)))-f(\mathscr W^{\mathrm{lat}}_K(U))\bigr\rvert\le2\norm f_\infty
\]
satisfies $\E_{\nu_{K\mid r}}D_K\to0$ for every $r\in\mathcal R$. By \cref{ch02:lem:bounded-transfer} and \eqref{ch26:eq:failure-bound}, for every $r\in\mathcal R$,
\[
 \limsup_{K\to\infty}\E_{\mu_{N_K,\gamma}}D_K\le2\norm f_\infty F_\gamma(n_r),
\]
and letting $r\to\infty$ shows that the expected absolute discrepancy tends to zero. Since $f\circ\mathscr W$ is bounded and $\WilsonTopology$-continuous, by (2) we have $\E_{\mu_{N_K,\gamma}}f(\mathscr W(\pi_K(U)))\to\int f(\mathscr W(X))\,d\OrbitLaw(X)$, and the first assertion of (4) follows. This argument covers every finite list of loops with admissible approximations, since \cref{ch26:thm:selected-energy-loop-limit} and \cref{ch26:thm:energy-constrained-matching}(4) apply to such lists; no comparison of paths under the Wilson measures is needed.
\end{proof}

\section{Couplings below a fixed bound}\label{ch26:sec:coupling-bound}

\Cref{ch26:sec:conditioned,ch26:sec:measurable-maps,ch26:sec:unconditioning} use the parameters of \cref{ch20:thm:common-parameters}, which are adapted to small couplings $\gamma\le\gamma_0$. For an arbitrary fixed coupling we use instead the parameters of \cref{ch20:thm:finite-ceiling-parameters}, which are chosen for all couplings below a given bound $\Gamma$. In this subsection we check that the construction carries over, and we collect the statements about general admissible approximations of loops.

\paragraph{The setting below a coupling bound.}
Fix $0<\Gamma<\infty$, $L>0$, and an odd integer $M\ge3$. Let $J$, the parameters $\Theta$, and the minimum coarse side $n_\Gamma\in4\N$ be as in \cref{ch20:thm:finite-ceiling-parameters}; they are chosen before the coupling, and \cref{ch20:thm:finite-ceiling-payment} holds for all $\gamma\in(0,\Gamma]$, $u\in4\N$ with $u\ge n_\Gamma$, and $K\ge0$. Fix $\gamma\in(0,\Gamma]$ and $n_*\in4\N$, and define $B$, $N_K$, $a_K$, $n_r$, $\nu_{K\mid r}$, and $e_{K\mid r}$ as in the standing assumptions of \cref{ch26:sec:conditioned}. Let $\mathcal R$ be an infinite set of indices $r$ for which \cref{ch25:lem:finite-ceiling-selected-chain} applies at the coarse side $n_r$. By \cref{ch20:thm:finite-ceiling-payment}, the bound \eqref{ch26:eq:failure-bound} holds for $r\in\mathcal R$, with $\epsilon_K=0$ and $F_\gamma(u)$ equal to the right side of \eqref{ch20:eq:finite-ceiling-absorbed}. We refer to these assumptions as the setting below the coupling bound $\Gamma$.

\begin{theorem}\label{ch26:thm:finite-ceiling-matching}
Assume the setting below the coupling bound $\Gamma$. Then all conclusions of \cref{ch26:thm:selected-energy-loop-limit,ch26:thm:energy-constrained-matching,ch26:thm:orbit-limit} hold in this setting, with the same lattice energy $\mathsf E_a$, the same trajectories $X_q$, the same level-$m$ conditions, and the zero trajectory when no index satisfies them. In particular, there exist Borel maps $\pi_K:\Conf{N_K}\to\OrbitSpace$, invariant under all lattice gauge transformations and independent of $r$, and Borel probability measures $\lambda_r$, $r\in\mathcal R$, and $\OrbitLaw$ on $\OrbitSpace$, with the following properties.
\begin{enumerate}
\item For every $r\in\mathcal R$, the joint limits of lattice energies and loops under $\nu_{K\mid r}$ in \cref{ch26:thm:selected-energy-loop-limit}(2),(3) are the laws of the corresponding continuum vectors under $\lambda_r$, and the image measures $(\pi_K)_\#\nu_{K\mid r}$ converge to $\lambda_r$, with tight energies at positive times and $L^1$ convergence of the coordinates $w_j(\pi_K(U))-W^{\mathrm{lat}}_{K,j}(U)\to0$.
\item Under $\mu_{N_K,\gamma}$, the image measures $(\pi_K)_\#\mu_{N_K,\gamma}$ converge to $\OrbitLaw$, the energies of $\pi_K(U)$ at every positive time have tails that are uniform in $K\ge0$, the coordinates converge in $L^1$, and every finite list of loops with admissible approximations, characters, and positive times converges in law to its continuum vector under $\OrbitLaw$.
\end{enumerate}
\end{theorem}

These are statements at each fixed coupling; the success probabilities at a fixed level and the sequence $m(K)$ may depend on $\gamma$.

\begin{proof}
We fix $\gamma$ after $J$, $\Theta$, and $n_\Gamma$, and we go through the proofs of the three theorems. The results of \cref{ch26:sec:trajectory-space,ch26:sec:lattice-observables} do not involve the coupling.

The proof of \cref{ch26:thm:selected-energy-loop-limit} used the following stochastic inputs: the reconstruction arrays, the gauge representative property, the tightness $\rho(R)\to0$, the tail bound \eqref{ch26:eq:finite-scale-tail}, and the convergence of the laws of the arrays $A_q$, all from \cref{ch25:thm:finite-mesh-prefix-control}; the argument of \cref{ch25:thm:selected-loop-limit}; and \cref{ch25:lem:fixed-smooth-prefix}. In the present setting, \cref{ch25:lem:finite-ceiling-selected-chain} provides all of them, for the same conditional fluctuation kernels, reconstruction maps, and configurations, with constants depending on the fixed coupling. Steps 1--6 of that proof therefore apply without change and construct the measures $\lambda_r$ with properties (1)--(4) of \cref{ch26:thm:selected-energy-loop-limit}. Step 7 used \cref{ch20:thm:literal-payment} only through \eqref{ch26:eq:failure-bound}, which holds here by \cref{ch20:thm:finite-ceiling-payment}; property (5) therefore holds as well.

In the proof of \cref{ch26:thm:energy-constrained-matching}, Step 1 involves neither the coupling nor a measure. In Step 2, the set $\mathcal O_m$ is defined by the trajectories $X_q$, which do not depend on $\gamma$. It contains the vector of every trajectory, and in particular of $\lambda_r$-almost every one. By the joint convergence just established, we have $\nu_{K\mid r}(\mathcal S^c_{K,m})\to0$ for every fixed $m$ and $r\in\mathcal R$, and \eqref{ch26:eq:tail-transfer} with \eqref{ch26:eq:failure-bound} implies that $\limsup_K\mu_{N_K,\gamma}(\mathcal S^c_{K,m})\le F_\gamma(n_r)$, which tends to zero as $r\to\infty$. The choice of $K_m$ and $m(K)$ in Step 3 is the same; it may now depend on the fixed coupling, and \eqref{ch26:eq:matching-coordinate-error} holds under $\nu_{K\mid r}$ and under $\mu_{N_K,\gamma}$. The bound \eqref{ch26:eq:matching-energy-domination} holds on every configuration. Step 4 then gives the energy tails under both measures, using property (5) for the lattice energies and the finiteness of the energies of the finitely many other outputs. Steps 5 and 6 use only these facts and the measures $\lambda_r$ constructed above.

In the proof of \cref{ch26:thm:orbit-limit}, compact containment follows from the energy tails. The whole-sequence limits of the finite vectors $(W^{\mathrm{lat}}_{K,j})_{j\le b}$ under $\mu_{N_K,\gamma}$ are given by \cref{ch25:thm:original-loop-stitching}, which holds in this setting by \cref{ch25:lem:finite-ceiling-selected-chain}. The identification of all subsequential limits of the image measures with one measure $\OrbitLaw$ is then the same. So is the treatment of additional lists: the discrepancy $D_K\le2\norm f_\infty$ has conditioned expectations tending to zero, which gives $\limsup_K\E_{\mu_{N_K,\gamma}}D_K\le2\norm f_\infty F_\gamma(n_r)$ for every $r\in\mathcal R$, and we let $r\to\infty$.
\end{proof}

The next lemma records the role of the deterministic estimates of \cref{ch26:lem:holonomy-area-estimates} for general admissible approximations of loops, below a coupling bound.

\begin{lemma}\label{ch26:lem:vanishing-area-selected-passage}
The following statements hold.
\begin{enumerate}
\item The estimates of \cref{ch26:lem:holonomy-area-estimates} hold with constants that do not depend on the coupling or on any probability measure.
\item On every compact family of cardinal interpolants as in \cref{ch26:lem:fixed-prefix-energy-paths}, they give the bound \eqref{ch26:eq:fixed-prefix-energy-loop-consistency} for every finite list of loops with time-independent admissible approximations.
\item Assume the setting below a coupling bound $\Gamma$, and let $r\in\mathcal R$. For every finite list of positive energy times and of loops with admissible approximations, characters, and positive times, the lattice vector converges in law under $\nu_{K\mid r}$ to the corresponding continuum vector under the measure $\lambda_r$ of \cref{ch26:thm:finite-ceiling-matching}. For time-independent admissible approximations, the corresponding processes converge in law in $C([\tau,T];\R\times\C^b)$ for every $0<\tau<T<\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
Statement (1) is \cref{ch26:lem:holonomy-area-estimates}, whose proof is purely geometric. For (2), at a fixed coarse mesh the family of cardinal interpolants is compact with bounds on all derivatives. The comparison of the lattice flow with the sampled smooth flow, together with (1), then gives \cref{ch26:lem:fixed-prefix-energy-paths}, including general admissible approximations. Statement (3) is \cref{ch26:thm:selected-energy-loop-limit}(2),(3) in the setting below the coupling bound, which holds by \cref{ch26:thm:finite-ceiling-matching}. There is no circularity: the proof of \cref{ch26:thm:selected-energy-loop-limit} uses (2) through \cref{ch26:lem:fixed-prefix-energy-paths}, which rests on (1) and on \cref{ch25:lem:fixed-smooth-prefix}, and neither of these uses (3).
\end{proof}

\begin{theorem}\label{ch26:thm:matched-paths}
Let $\ell$ be a piecewise $C^1$ loop in $\Torus$, let $a_K\to0$, and let $(\ell_K)$ be an admissible approximation of $\ell$ along these meshes: $\sup_K\operatorname{length}(\ell_K)\le\mathfrak l<\infty$, and for all sufficiently large $K$ there exist comparison homotopies $H_K$ between $\ell$ and $\ell_K$, with connectors $c_K$, such that $A_K=\operatorname{Area}(H_K)\to0$.
\begin{enumerate}
\item For every smooth connection $A$ we have $\norm{\Hol_\ell A-(\Hol_{c_K}A)(\Hol_{\ell_K}A)(\Hol_{c_K}A)^{-1}}_{\mathrm{op}}\le C\norm{F_A}_\infty A_K$. If $\norm A_{C^1}\le R$, then $\abs{\chi(\Hol_\ell A)-\chi(\Hol_{\ell_K}A)}\le C_\chi(R+R^2)A_K$, and replacing the exact transports along the edges of $\ell_K$ by $\exp(a_KA_i(x))$ changes $\chi(\Hol_{\ell_K}A)$ by at most $C_{\chi,R}\mathfrak la_K$. These constants do not depend on the coupling or on $K$.
\item Assume the setting below a coupling bound $\Gamma$, with $a_K=L/N_K$. Every finite list of loops with admissible approximations, characters, and positive times converges in law under $\nu_{K\mid r}$, $r\in\mathcal R$, to its continuum vector under $\lambda_r$, and under $\mu_{N_K,\gamma}$ to its continuum vector under the measure $\OrbitLaw$ of \cref{ch26:thm:finite-ceiling-matching}.
\item In the setting of (2), let $(\ell_{h,K})$ and $(\ell'_{h,K})$, $h\le b$, be two admissible approximations of the same loops, with lattice vectors $\mathscr W^{\mathrm{lat}}_K$ and $\mathscr W'^{\mathrm{lat}}_K$ for fixed characters and times. Then $\E_{\mu_{N_K,\gamma}}\abs{\mathscr W^{\mathrm{lat}}_K(U)-\mathscr W'^{\mathrm{lat}}_K(U)}\to0$, and $\E_{\mu_{N_K,\gamma}}\abs{f(\mathscr W^{\mathrm{lat}}_K(U))-f(\mathscr W'^{\mathrm{lat}}_K(U))}\to0$ for every bounded continuous $f$.
\item In the setting of (2), for every $R<\infty$,
\[
 \lim_{K\to\infty}\sup_{\sum_h\abs{z_h}\le R}\Bigl\lvert\E_{\mu_{N_K,\gamma}}\exp\Bigl(\sum_hz_hW^{\mathrm{lat}}_{K,h}\Bigr)-\int\exp\Bigl(\sum_hz_hW_{\ell_h,\chi_h,t_h}(X)\Bigr)\,d\OrbitLaw(X)\Bigr\rvert=0 .
\]
\item In the setting of (2), for time-independent admissible approximations the path convergence of \cref{ch26:thm:selected-energy-loop-limit}(3) under $\nu_{K\mid r}$ holds on every interval $[\tau,T]\subset(0,\infty)$, and for two such approximations
\[
 \lim_{K\to\infty}\E_{\mu_{N_K,\gamma}}\sup_{\tau\le t\le T}\max_{h\le b}\bigl\lvert\chi_h(\Hol_{\ell_{h,K}}\Flowlat{N_K}_tU)-\chi_h(\Hol_{\ell'_{h,K}}\Flowlat{N_K}_tU)\bigr\rvert=0 .
\]
\item A sequence of closed lattice paths of bounded physical length that converges uniformly to $\ell$, as parametrized loops, is an admissible approximation of $\ell$.
\end{enumerate}
\end{theorem}

\begin{proof}
Statements (1) and (6) are \cref{ch26:lem:holonomy-area-estimates}, and the convergence under $\nu_{K\mid r}$ in (2) and (5) is \cref{ch26:lem:vanishing-area-selected-passage}(3). The convergence under $\mu_{N_K,\gamma}$ in (2) is \cref{ch26:thm:finite-ceiling-matching}(2). We give the comparison argument, which also proves (3)--(5). Let $D=\max_h\chi_h(\Id)$ for a nonempty list, and let $G_K=\abs{\mathscr W^{\mathrm{lat}}_K(U)-\mathscr W'^{\mathrm{lat}}_K(U)}_\infty$, so that $0\le G_K\le2D$. By \cref{ch26:lem:vanishing-area-selected-passage}(3), applied to the union of the two lists, the two vectors converge jointly under $\nu_{K\mid r}$ to the same continuum vector, and $\E_{\nu_{K\mid r}}G_K\to0$. By \cref{ch02:lem:bounded-transfer} and \eqref{ch26:eq:failure-bound},
\[
 \limsup_{K\to\infty}\E_{\mu_{N_K,\gamma}}G_K\le2DF_\gamma(n_r).
\]
We take the limit in $K$ first at this fixed $r$, and then let $r\to\infty$ in $\mathcal R$; the right side tends to zero. This proves the first assertion of (3) for the maximum norm, hence for any norm. Taking for $(\ell'_{h,K})$ the lattice paths of \cref{ch26:lem:matched-grid-paths}, whose limit under $\mu_{N_K,\gamma}$ is identified by \cref{ch26:thm:orbit-limit} in the setting of \cref{ch26:thm:finite-ceiling-matching}, we obtain the limit in (2) for every admissible approximation. The second assertion of (3) follows from uniform continuity of $f$ on the compact range of the character vectors and Markov's inequality. For (4), the vectors are bounded by $D$, and for $\sum_h\abs{z_h}\le R$,
\[
 \bigl\lvert e^{z\cdot v}-e^{z\cdot v'}\bigr\rvert\le Re^{DR}\max_h\abs{v_h-v'_h}.
\]
Then (3) transfers the uniform convergence of source functionals for the paths of \cref{ch26:lem:matched-grid-paths}, which holds by \cref{ch25:thm:original-loop-stitching} (in this setting by \cref{ch25:lem:finite-ceiling-selected-chain}), to every admissible approximation, and (2) identifies the limit. For the supremum in (5), we apply \cref{ch26:thm:selected-energy-loop-limit}(3), in the setting below the coupling bound, to the two time-independent approximations simultaneously. Their joint limit has identical loop paths, and the supremum of the difference is bounded by $2D$, so its conditioned expectation tends to zero. The bound of \cref{ch02:lem:bounded-transfer} at the same lattice side, followed by the limit $r\to\infty$, gives the conclusion under $\mu_{N_K,\gamma}$. Two arbitrary time-independent approximations are compared through the paths of \cref{ch26:lem:matched-grid-paths}, which do not depend on time.
\end{proof}

\section{The continuum limit along the sequences \texorpdfstring{$n_*M^{JK}$}{n*M\^{}(JK)}}\label{ch26:sec:refinement-sequences}

\begin{theorem}\label{ch26:thm:finite-ceiling-tier-one}
Let $0<\Gamma<\infty$, $L>0$, and $M\ge3$ odd. Fix any tuple $(J,\Theta,n_\Gamma)$ satisfying the conclusions of \cref{ch20:thm:finite-ceiling-parameters,ch20:thm:finite-ceiling-payment}, chosen before the coupling; in particular one may use the tuples of \cref{ch20:cor:finite-ceiling-macro-depths} at any prescribed admissible depth. The following holds for every $\gamma\in(0,\Gamma]$ and every $n_*\in4\N$ with $n_*\ge n_\Gamma$. Let $B=M^J$ and $N_K=n_*B^K$, and write $\mu_K=\mu_{N_K,\gamma}$. Then, as $K\to\infty$:
\begin{enumerate}
\item For loops $\ell_1,\dots,\ell_m$ with admissible approximations $(\ell_{i,K})_K$, characters $\chi_1,\dots,\chi_m$ of finite-dimensional representations of $\SU$, and times $t_1,\dots,t_m>0$, the vector $(\chi_i(\Hol_{\ell_{i,K}}\Flowlat{N_K}_{t_i}U))_{i\le m}$ converges in law under $\mu_K$, and for every $R<\infty$ the expectations $\E_{\mu_K}\exp(\sum_iz_i\chi_i(\Hol_{\ell_{i,K}}\Flowlat{N_K}_{t_i}U))$ converge uniformly in $z\in\C^m$ with $\sum_i\abs{z_i}\le R$.
\item There exist Borel maps $\pi_K:\Conf{N_K}\to\OrbitSpace$, invariant under all lattice gauge transformations, such that the image measures $(\pi_K)_\#\mu_K$ have compact containment and converge, against every bounded $\WilsonTopology$-continuous function and weakly with respect to $\CoordMetric$, to a Borel probability measure $\OrbitLaw$ on $\OrbitSpace$.
\item For every $t>0$ and every $j\ge1$,
\[
 \lim_{R\to\infty}\sup_{K\ge0}\mu_K\bigl\{E_L(\pi_K(U)(t))>R\bigr\}=0,\qquad \lim_{K\to\infty}\E_{\mu_K}\abs{w_j(\pi_K(U))-W^{\mathrm{lat}}_{K,j}(U)}=0,
\]
and the limit law in (1) is the law of $(W_{\ell_i,\chi_i,t_i}(X))_{i\le m}$ under $X\sim\OrbitLaw$.
\item The limits in (1) do not depend on the choice of the admissible approximations, and for two admissible approximations of the same loops the difference of the vectors in (1) tends to zero in $L^1(\mu_K)$.
\end{enumerate}
\end{theorem}

Here the Wilson flow runs for the lattice time $4t/a_{N_K}^2$, and the characters need not be normalized; they are bounded by the dimensions of the representations. The convergence moduli, the maps $\pi_K$, and the measure may depend on $\gamma$, on the sequence $N_K$, and on the observables. Every fixed $\gamma>0$ lies below some bound $\Gamma$, so the theorem applies to every $\gamma>0$. By \cref{ch26:cor:common-ladder-family} below, its conclusions hold for every $n_*\in4\N$, not only for $n_*\ge n_\Gamma$.

\begin{proof}
Fix any tuple $J$, $\Theta$, and $n_\Gamma$ satisfying the stated finite-ceiling parameter and payment conclusions; these choices precede the coupling. Fix $\gamma\in(0,\Gamma]$ and $n_*\ge n_\Gamma$. By \cref{ch25:lem:finite-ceiling-selected-chain}, the conditioned estimates of \cref{ch25:chapter} hold at all coarse sides $n_r$ with $r$ in an infinite set $\mathcal R$. The minimum coarse sides there, the bounds on the flow data, and the convergence moduli may depend on the fixed coupling. We are therefore in the setting below the coupling bound $\Gamma$ of \cref{ch26:sec:coupling-bound}. \Cref{ch26:thm:finite-ceiling-matching} gives (2) and (3), including the energy tails with supremum over all $K\ge0$ and the identification of every finite list of loops with admissible approximations under the same measure $\OrbitLaw$. By \cref{ch26:thm:matched-paths}(2)--(4), we obtain (1) and (4), including the uniform convergence of the source functionals. The maps $\pi_K$ are defined on the configuration spaces of all sides $N_K$, $K\ge0$. For the finitely many $K$ with $m(K)=0$ their value is the zero trajectory, which adds a single compact point and does not affect compact containment, the energy tails, or any limit. If the conditioned estimates require coarse sides larger than a bound depending on $\gamma$, we use only indices $r\in\mathcal R$ above it. No parameter of the hierarchy is chosen again.
\end{proof}

The case $\Gamma=1$ is used in the weak-coupling analysis, where the parameters of \cref{ch20:thm:common-parameters} enter. We state it separately, with the quantifiers in the form in which it is used.

\begin{theorem}\label{ch26:thm:tier-one}
Let $L>0$ and $M\ge3$ odd. There exist $J\in\N$ and parameters $\Theta$, chosen before the coupling, the lattice sides, and the number of steps, such that for every $\gamma\in(0,1]$ there exists $n_0<\infty$, which may depend on $L$, $\gamma$, $M$, $J$, and $\Theta$, with the following property. For every $n_*\in4\N$ with $n_*\ge n_0$, with $B=M^J$ and $N_K=n_*B^K$, the conclusions (1)--(4) of \cref{ch26:thm:finite-ceiling-tier-one} hold along the whole sequence $K\to\infty$, for the Wilson measures $\mu_{N_K,\gamma}$ of \cref{ch01:def:ensemble}.
\end{theorem}

All bounds that are uniform in the lattice side range over every $K\ge0$.

\begin{proof}
Fix $L$ and $M$, and choose the bound $\Gamma=1$ in \cref{ch20:thm:finite-ceiling-parameters,ch20:thm:finite-ceiling-payment}; the construction there keeps the parameters of \cref{ch20:thm:common-parameters} and provides the corresponding minimum side. The proof of \cref{ch26:thm:finite-ceiling-tier-one} establishes conclusions (1)--(4) directly from \cref{ch25:lem:finite-ceiling-selected-chain} and \cref{ch26:thm:finite-ceiling-matching,ch26:thm:matched-paths}, without using the present theorem. Specializing it to $\Gamma=1$, with $n_0=n_1$, we obtain the theorem; in fact $n_0$ can be chosen independently of $\gamma$, and larger minimum sides depending on $\gamma$ are also allowed. No choice of $m(K)$ uniform in $\gamma$ is claimed.
\end{proof}

The next corollary removes the lower bound on the base side and records how the limit is used when a comparison side is fixed before the coupling, as in \cref{ch30:chapter,ch31:chapter,ch32:chapter}.

\begin{corollary}\label{ch26:cor:common-ladder-family}
Let $0<\Gamma<\infty$, $L>0$, and $M\ge3$ odd, let $(J,\Theta,n_\Gamma)$ be any tuple satisfying the hypotheses of \cref{ch26:thm:finite-ceiling-tier-one}, and set $B=M^J$. Fix $n_*\in4\N$ before the coupling.
\begin{enumerate}
\item Let $\gamma\in(0,\Gamma]$, and let $a_\gamma\ge0$ be an integer with $n_*B^{a_\gamma}\ge n_\Gamma$. The measure given by \cref{ch26:thm:finite-ceiling-tier-one} for the base side $n_*B^{a_\gamma}$ does not depend on the choice of $a_\gamma$; we denote it by $\OrbitLaw$. Let $\pi'_K$ be the maps of that theorem for the base side $n_*B^{a_\gamma}$, and set $\pi_K=\pi'_{K-a_\gamma}$ for $K\ge a_\gamma$ and $\pi_K=X_1$, the zero trajectory, for $K<a_\gamma$. Then the conclusions (1)--(4) of \cref{ch26:thm:finite-ceiling-tier-one} hold along the sequence $N_K=n_*B^K$, $K\ge0$, for these maps and this measure, including the energy tails with supremum over all $K\ge0$.
\item Let $n=n_*B^a$ be a comparison side, fixed before the coupling, with $n\ge n_\Gamma$, and possibly subject to further side conditions used in later sections, such as the margin \eqref{ch20:eq:whole-flat-side} for the flat connections and the conditions on the analytic radius. Then the bound of \cref{ch20:thm:finite-ceiling-payment} on $\mu_{nB^k,\gamma}(S^c_{nB^k,n,\gamma})$ holds uniformly in $\gamma\in(0,\Gamma]$ and $k\ge0$. Moreover, for each fixed $\gamma\in(0,\Gamma]$, the limits along $N=nB^k$ of the expectations of bounded continuous functions of finite loop vectors as in \cref{ch26:thm:finite-ceiling-tier-one}(1) are the corresponding expectations under $\OrbitLaw$, also when $a_\gamma>a$.
\end{enumerate}
\end{corollary}

In (2), every further estimate at the side $n$ keeps its own range of couplings, and neither the side $n$ nor a fixed number of scales used in a later weak-coupling estimate is replaced by a side depending on $\gamma$. The coupling bound $\gamma_0$ of \cref{ch20:thm:common-parameters} is not changed. We claim no choice of $m(K)$ independent of $\gamma$, no interchange of the limits $K\to\infty$ and $\gamma\to0$, and no comparison between different classes $[n]_M$.

\begin{proof}
We fix $\Gamma$, the parameters, and $n_\Gamma$ first, and then $n_*$, before the coupling. Since $B>1$, there exists an integer $a_\gamma\ge0$ with $n_*B^{a_\gamma}\ge n_\Gamma$. For fixed $\gamma\in(0,\Gamma]$ we apply \cref{ch26:thm:finite-ceiling-tier-one} with the base side $u=n_*B^{a_\gamma}$. That theorem allows further minimum sides depending on $\gamma$ internally, and it gives its conclusions along the sequence $uB^K=N_{K+a_\gamma}$, $K\ge0$. This sequence is a tail of the sequence $(N_K)_K$, with the same configuration spaces, Wilson measures, Wilson flow, and lattice paths. Hence every finite loop vector, and every expectation of a bounded continuous function of it, has the same limit along $(N_K)_K$. Two choices of $a_\gamma$ give sequences that share a common tail. The finite joint laws of the limits of the coordinates $W^{\mathrm{lat}}_{K,j}$ therefore coincide, and by \cref{ch26:thm:wilson-borel-space}(4) the two measures coincide.

The maps $\pi_K$ are Borel and gauge invariant. Changing finitely many terms of a sequence does not affect convergence or the $L^1$ convergence of the coordinates. Adding the zero trajectory to a compact set does not affect compactness in either topology, so compact containment is preserved. The added image measures have zero energy at every positive time, and the energy tails with supremum over all $K\ge0$ are therefore unchanged. This proves (1).

For (2), the uniform bound on the small-field failure probability follows from \cref{ch20:thm:finite-ceiling-payment}, since $n\ge n_\Gamma$. The reindexing in (1) does not change any measure, event, or observable at the side $n$. For fixed $\gamma$, all sufficiently large sides $nB^k$ belong to the tail $(uB^K)_K$ used above, so the expectations of bounded continuous functions of finite loop vectors converge to the expectations under $\OrbitLaw$, also when $a_\gamma>a$. Every further estimate at the side $n$ keeps its own range of couplings, and no parameter of the comparison side or bound on the coupling was changed.
\end{proof}

\section{The sequence \texorpdfstring{$nM^k$}{nM\^{}k}}\label{ch26:sec:full-sequence}

The results of \cref{ch26:sec:refinement-sequences} give convergence along the subsequences $n_*M^{JK}$ for one fixed $J$. To obtain convergence along the full sequence $nM^k$, we use two consecutive values $J$ and $J+1$, both of which are available by \cref{ch20:cor:finite-ceiling-macro-depths}. Each residue class of $k$ modulo $J$ shares infinitely many lattice sides with the sequence of depth $J+1$, and at a common lattice side the Wilson measures and the lattice observables are identical. This identifies the limits along all residue classes. 

\begin{lemma}\label{ch26:lem:consecutive-depth-intersection}
Let $J\ge1$, $n\in\N$, and $r\in\{0,\dots,J-1\}$. For every integer $s\ge0$ let $K=r+(J+1)s$ and $K'=r+Js$. Then $r+JK=(J+1)K'$, so that
\begin{equation}\label{ch26:eq:common-original-cutoffs}
 nM^{r+JK}=nM^{(J+1)K'} ,
\end{equation}
and $K,K'\to\infty$ as $s\to\infty$.
\end{lemma}

\begin{proof}
We have $r+J(r+(J+1)s)=(J+1)r+J(J+1)s=(J+1)(r+Js)$.
\end{proof}

\begin{theorem}\label{ch26:thm:full-M-ladder}
Let $0<\Gamma<\infty$, $L>0$, $M\ge3$ odd, and $n\in4\N$. There exist two choices of the parameters of \cref{ch20:thm:finite-ceiling-parameters}, with consecutive numbers $J$ and $J+1$ of averaging steps per renormalization group step, made before the coupling, such that for every $\gamma\in(0,\Gamma]$ the following statements hold, with $N_k=nM^k$ and $a_k=L/N_k$.
\begin{enumerate}
\item For loops $\ell_1,\dots,\ell_m$ with admissible approximations $(\ell_{i,k})_k$ along $(N_k)_k$, characters $\chi_1,\dots,\chi_m$, and times $t_1,\dots,t_m>0$, the vector $(\chi_i(\Hol_{\ell_{i,k}}\Flowlat{N_k}_{t_i}U))_{i\le m}$ converges in law under $\mu_{N_k,\gamma}$ as $k\to\infty$, and for every $R<\infty$ its source functionals $\E_{\mu_{N_k,\gamma}}\exp(\sum_iz_i\chi_i(\Hol_{\ell_{i,k}}\Flowlat{N_k}_{t_i}U))$ converge uniformly in $z\in\C^m$ with $\sum_i\abs{z_i}\le R$.
\item There exist Borel maps $\pi_k:\Conf{N_k}\to\OrbitSpace$, invariant under all lattice gauge transformations, such that the image measures $(\pi_k)_\#\mu_{N_k,\gamma}$ have compact containment and converge, against every bounded $\WilsonTopology$-continuous function and weakly with respect to $\CoordMetric$, to a Borel probability measure $\lambda_{L,\gamma,[n]_M}$ on $\OrbitSpace$. Here $[n]_M$ is the class of $n$ for the relation
\[
 n\sim_Mn'\quad\Longleftrightarrow\quad nM^a=n'M^b\ \text{for some integers }a,b\ge0 .
\]
\item For every $t>0$ and every $j\ge1$,
\[
 \lim_{R\to\infty}\sup_{k\ge0}\mu_{N_k,\gamma}\bigl\{E_L(\pi_k(U)(t))>R\bigr\}=0,\qquad \lim_{k\to\infty}\E_{\mu_{N_k,\gamma}}\abs{w_j(\pi_k(U))-W^{\mathrm{lat}}_{N_k,j}(U)}=0,
\]
and the limit law in (1) is the law of $(W_{\ell_i,\chi_i,t_i}(X))_{i\le m}$ under $X\sim\lambda_{L,\gamma,[n]_M}$.
\item The measure $\lambda_{L,\gamma,[n]_M}$ depends only on $L$, $\gamma$, and $[n]_M$: for every $n'\in[n]_M$, every bound $\Gamma'\ge\gamma$, and every choice of the parameters of \cref{ch20:thm:finite-ceiling-parameters} for $\Gamma'$, the measure obtained from $n'$ and these parameters in \cref{ch26:cor:common-ladder-family}, and every measure obtained in (2) from $n'$ using an admissible pair of consecutive depths, coincide with $\lambda_{L,\gamma,[n]_M}$. For two admissible approximations of the same loops, the difference of the vectors in (1) tends to zero in $L^1(\mu_{N_k,\gamma})$.
\item The conclusions of \cref{ch26:thm:actual-observable-paths,ch26:thm:sobolev-image-limit,ch26:thm:spatial-center-symmetry} (convergence of the processes of lattice energies and loops on compact intervals of positive times, agreement of time-independent admissible approximations in expected supremum, convergence of the images in the Sobolev trajectory space, and invariance under spatial isometries and center symmetries) hold along the full sequence $N_k=nM^k$, for the maps $\pi_k$ and the measure $\lambda_{L,\gamma,[n]_M}$.
\end{enumerate}
\end{theorem}

Since $M$ is odd and $4\mid n$, every $n'\in[n]_M$ is also divisible by four. The maps and convergence moduli may depend on the fixed coupling, on $n$, and on the two parameter choices. The proof of (5), which applies the arguments of \cref{ch26:chapter-properties} on each residue class and then the assembly below, is given in \cref{ch26:chapter-properties}.

\begin{remark}\label{ch26:rem:scope-full-sequence}
The theorem identifies the limit within one class $[n]_M$. It does not compare the measures for different classes or for different odd integers $M$. It gives no rate of convergence, no convergence of moments of the energy, and no uniformity as $\gamma\to0$, as $\Gamma\to\infty$, or in $J$. The statements about conditioned measures remain statements along the sequences $n_*B^K$ at fixed coarse sides; we do not identify the limits of the conditioned measures along different residue classes. Likewise, the bounds on the small-field failure probability refer to the sequences $uB^K$ and the coarse sides $u$ for which they are stated.
\end{remark}

\begin{proof}[Proof of \cref{ch26:thm:full-M-ladder}(1)--(4)]
We prove the convergence along each residue class modulo $J$ by \cref{ch26:cor:common-ladder-family}, identify the limits through the common lattice sides of \cref{ch26:lem:consecutive-depth-intersection}, and then interlace the maps.

\paragraph{Step 1: the two parameter choices.}
By \cref{ch20:cor:finite-ceiling-macro-depths} there exists $J_0$ such that for every $J\ge J_0$ there exist parameters $\Theta_J$ and a minimum side, fixed before the coupling, with all conclusions of \cref{ch20:thm:finite-ceiling-parameters,ch20:thm:finite-ceiling-payment} for $0<\gamma\le\Gamma$. We fix such choices for two consecutive values $J$ and $J+1$. This use of the corollary is not circular. Its proof first applies \cref{ch20:lem:all-large-macro-depths} with the bound one and then the construction of \cref{ch20:thm:finite-ceiling-parameters}, which changes only the constants in the failure bound and the minimum sides and keeps $J$ and the structural parameters. Now fix $\gamma\in(0,\Gamma]$. For each of the two depths, \cref{ch26:thm:finite-ceiling-tier-one}, with \cref{ch25:lem:finite-ceiling-selected-chain} and \cref{ch26:thm:finite-ceiling-matching}, provides maps with all the stated properties along the corresponding sequences. These maps choose among the trajectories $X_q$, with value $X_1$ when no index satisfies the conditions and with a sequence $m(K)$ depending on the fixed coupling, and the energy constraint uses the lattice energy of \cref{ch26:lem:lattice-energy-supplier}. The additional minimum side depending on $\gamma$ is finite and does not change $J$ or the parameters. No modulus of convergence and no sequence $m(K)$ is claimed to be uniform in the coupling or in $J$.

\paragraph{Step 2: the residue classes.}
For each $r\in\{0,\dots,J-1\}$ we apply \cref{ch26:cor:common-ladder-family}(1) with depth $J$ and base side $nM^r$. This is allowed even if $nM^r$ is below the minimum side, since the corollary provides a finite shift and the zero trajectory for the finitely many omitted sides. Let $\lambda^{(r)}$ be the resulting measure and $\pi^{(r)}_K$ the resulting maps along the sequence $nM^rB^K=nM^{r+JK}$. We also apply the corollary with depth $J+1$ and base side $n$, and let $\lambda'$ be the resulting measure along the sequence $nM^{(J+1)K'}$.

\paragraph{Step 3: identification of the limits.}
For the comparison we use the lattice paths of \cref{ch26:lem:matched-grid-paths}, which depend only on the loop and the mesh and not on the parameters of the hierarchy. By \cref{ch26:lem:consecutive-depth-intersection}, for every $r$ the sequences $nM^{r+JK}$ and $nM^{(J+1)K'}$ have infinitely many common terms. At each common side $N$, the Wilson measure $\mu_{N,\gamma}$, the Wilson flow, the times, and the lattice loop vectors are identical. The two whole-sequence limits of every finite vector $(W^{\mathrm{lat}}_{N,j})_{j\le b}$ therefore agree. By \cref{ch26:thm:wilson-borel-space}(4), $\lambda^{(r)}=\lambda'$ for every $r$; we write $\lambda_{L,\gamma,[n]_M}$ for this common measure. No conditioned measure, density, or reconstruction has been compared.

\paragraph{Step 4: interlacing.}
For $k=r+JK$ with $r\in\{0,\dots,J-1\}$ and $K\ge0$, set $\pi_k=\pi^{(r)}_K$. Since each side $N_k$ belongs to exactly one residue class, these maps are Borel and gauge invariant. For every bounded $\WilsonTopology$-continuous function, the expectations along each of the $J$ residue sequences converge to its expectation under $\lambda_{L,\gamma,[n]_M}$. Taking the largest of the finitely many thresholds, we obtain convergence along the whole sequence. The same argument gives the weak convergence for $\CoordMetric$ and the $L^1$ convergence of the coordinates. If $\mathcal K(R^{(r)})$ has mass at least $1-\eta$ under all image measures of residue $r$, then $\mathcal K(R)$ with $R_j=\max_rR^{(r)}_j$ contains all these sets and has mass at least $1-\eta$ for all $k$. Moreover,
\[
 \sup_{k\ge0}\mu_{N_k,\gamma}\bigl\{E_L(\pi_k(U)(t))>R\bigr\}\le\max_{0\le r<J}\sup_{K\ge0}\mu_{nM^{r+JK},\gamma}\bigl\{E_L(\pi^{(r)}_K(U)(t))>R\bigr\},
\]
which tends to zero as $R\to\infty$. The convergence of finite loop vectors, the uniform convergence of the source functionals, and the agreement of admissible approximations follow by the same finite argument from \cref{ch26:cor:common-ladder-family}(1) on each residue class, with the limit identified by Step 3. This assembly uses different sequences $m(K)$ on the finitely many residue classes; it never identifies their values, the indices $q$ chosen, or the conditioned measures.

\paragraph{Step 5: dependence only on the class.}
Let $n'\in[n]_M$ with $nM^a=n'M^b$, and consider a construction as in \cref{ch26:cor:common-ladder-family} with base side $n'$, depth $J'$, and parameters for a bound $\Gamma'\ge\gamma$. Its sides satisfy $n'M^{J'K}=nM^{a-b+J'K}$ for all sufficiently large $K$, so they form a subsequence of a tail of $(nM^k)_k$. Its loop limits therefore coincide with those along the full sequence, and \cref{ch26:thm:wilson-borel-space}(4) identifies its measure with $\lambda_{L,\gamma,[n]_M}$. The full sequence $n'M^k=nM^{a-b+k}$, $k\ge b-a$, is a shifted tail of the full sequence $nM^k$, and the measure obtained in (2) from $n'$ is the same. In particular, constructions with two different bounds $\Gamma,\Gamma'\ge\gamma$ give the same measure. This proves (4) and completes the proof of (1)--(4).
\end{proof}

\paragraph{Proof of \cref{s2:thm:main}.}
Let $L>0$, $\gamma>0$, $M\ge3$ odd, and $n\in4\N$, and apply \cref{ch26:thm:full-M-ladder} with any bound $\Gamma\ge\gamma$. Part (1) of \cref{s2:thm:main} is \cref{ch26:thm:full-M-ladder}(1); the independence of the limit from the admissible approximations follows from the $L^1$ agreement in \cref{ch26:thm:full-M-ladder}(4). For part (2), \cref{ch26:thm:full-M-ladder}(3) shows that every limit law in part (1) is the law of the corresponding continuum vector under $\lambda=\lambda_{L,\gamma,[n]_M}$, and uniqueness follows from \cref{ch26:thm:wilson-borel-space}(4). Part (3) is \cref{ch26:thm:full-M-ladder}(2),(3) for the paths of \cref{ch26:def:actual-loop-coordinates}; for any other fixed admissible approximation $(\ell_{j,k})_k$ of $\ell_j$ it follows from the $L^1$ agreement in \cref{ch26:thm:full-M-ladder}(4) and the triangle inequality. Part (4) is the energy bound in \cref{ch26:thm:full-M-ladder}(3), and part (5) is \cref{ch26:thm:full-M-ladder}(4).

\chapter{Further properties of the continuum measure}\label{ch26:chapter-properties}

In this section, we prove the properties of the continuum measure stated in \cref{s2:thm:further,s2:thm:altflow}. In \cref{ch26:chapter}, we constructed the measure $\lambda=\lambda_{L,\gamma,[n]_M}$ on the trajectory space $\OrbitSpace$ at each fixed $\gamma>0$, together with Borel, gauge-invariant maps $\pi_k$ from lattice configurations to $\OrbitSpace$, and showed that every finite family of flowed lattice Wilson loops converges in law to the corresponding regularized Wilson loops under $\lambda$ (\cref{ch26:thm:full-M-ladder}). We prove the following further properties.
\begin{enumerate}
\item The measures on tori of different side lengths are related by an exact dilation (\cref{ch26:thm:exact-L-dilation}).
\item The joint processes of lattice energy and flowed Wilson loops converge in distribution on every compact time interval in $(0,\infty)$, in the uniform topology (\cref{ch26:thm:actual-observable-paths}). A deterministic input is a uniform Lipschitz bound in time for these processes (\cref{ch26:lem:positive-window-observable-modulus}).
\item The image laws also converge in the finer Sobolev topology of Cao and Chatterjee (\cref{ch26:thm:sobolev-image-limit}).
\item The measure is invariant under the isometries $x\mapsto Qx+y$ of $\Torus$, with $Q$ a signed permutation matrix, and under the center symmetries; in particular, products of Wilson loops with odd total winding have mean zero (\cref{ch26:thm:spatial-center-symmetry}).
\item These conclusions hold along the full sequence of lattice sides $nM^k$ (\cref{ch26:sec:properties-full-sequence}).
\item The map $\gamma\mapsto\lambda_{L,\gamma,[n]_M}$ is weakly continuous. On every compact interval $I\subset(0,\infty)$, each fixed finite vector of flowed lattice Wilson loops converges uniformly in the bounded-Lipschitz distance. The approximating maps can be chosen independently of $\gamma\in I$, with uniform convergence against each bounded Wilson-continuous test and in the bounded-Lipschitz distance for $\CoordMetric$, and with uniform tails of the energies of the image trajectories (\cref{ch26:thm:positive-coupling-uniform-UV}). Uniformity in $\gamma$ is not asserted for the path laws or for the laws in the Sobolev topology.
\item At each fixed $0<\gamma\le1$, along the sequence $N_K=n_*B^K$ of \cref{ch26:thm:tier-one}, replacing the Wilson flow by the gradient flow of $\sum_p[q(U_p)+cq(U_p)^2]$, with $0\le c\le C_0<\infty$, preserves the limits of finite vectors of Wilson loops and the limits of the joint processes of energies and Wilson loops at positive times (\cref{ch26:thm:bounded-quartic-flow-universality,ch26:thm:bounded-quartic-observable-paths}).
\end{enumerate}

The inputs are the results of \cref{ch26:chapter} on the trajectory space, the energy, the joint limits under conditioned measures, and the approximating maps; the deterministic estimates for the Wilson flow and its modifications in \cref{ch21:chapter,ch22:chapter}; the finite-mesh control of the linear and quadratic flow data in \cref{ch25:chapter}; and the bound on the small-field failure probability in \cref{ch20:chapter}. The convergence of the energy and loop processes is used in \cref{ch30:chapter,ch32:chapter}, and the convergence in the Sobolev topology in \cref{ch29:chapter,ch30:chapter}.

Most proofs below have the same structure. Fix a coarse side $n_r=n_*B^r$. Under the conditioned Wilson measure $\nu_{N_K,n_r,\gamma}$, the configuration is, up to a gauge transformation, the field built by the reconstruction maps of \cref{ch12:chapter}, and the norm of its linear and quadratic flow data is tight in $K$ (\cref{ch25:thm:finite-mesh-prefix-control}). On the event that this norm is at most $R$, the deterministic flow estimates of \cref{ch21:chapter,ch22:chapter} apply. We then remove the conditioning using the elementary inequality \eqref{ch26:eq:conditioning-inequality} below, taking first the limit $K\to\infty$ at fixed $r$ and then $r\to\infty$. Since the lattice energy is unbounded, only bounded functions of it, such as indicators of tail events or bounded continuous path tests, are transferred in this way. No convergence of moments of the energy is claimed in this section.

\section{Setting and notation}\label{ch26:sec:properties-setting}

Fix $L>0$, an odd integer $M\ge3$, and $0<\Gamma<\infty$. Before the coupling is chosen, we fix the integer $J$, the parameter tuple $\Theta$, and the minimum coarse side $n_\Gamma$ of \cref{ch26:thm:finite-ceiling-tier-one}, that is, of \cref{ch20:thm:finite-ceiling-parameters}. Then fix $0<\gamma\le\Gamma$ and $n_*\in4\N$, and set
\[
 B=M^J,\qquad N_K=n_*B^K,\qquad a_K=L/N_K.
\]
If $n_*<n_\Gamma$, we use the convention of \cref{ch26:cor:common-ladder-family}: the results are applied to the shifted base $n_*B^{a_\gamma}\ge n_\Gamma$, and at the finitely many cutoffs $K<a_\gamma$ the maps are the stationary zero trajectory. We write $\lambda=\lambda_{L,\gamma,[n_*]}$ for the continuum measure along $(N_K)_{K\ge0}$, and $\pi_K$ for the maps of \cref{ch26:thm:finite-ceiling-matching}. For the full sequence $N_k=nM^k$ of \cref{ch26:thm:full-M-ladder}, the maps are instead those of that theorem, which are obtained by interlacing finitely many sequences of the previous form, and the measure is $\lambda_{L,\gamma,[n]_M}$. By part~(4) of that theorem, $\lambda=\lambda_{L,\gamma,[n_*]_M}$. The two consecutive values $J$ and $J+1$ and their parameter tuples are given by \cref{ch20:cor:finite-ceiling-macro-depths}, and no constant uniform in $J$ is used. Every assertion in \cref{ch26:sec:dilation,ch26:sec:paths,ch26:sec:sobolev,ch26:sec:symmetry,ch26:sec:properties-full-sequence} is made at one fixed coupling; \cref{ch26:sec:compact-coupling-addendum} treats compact intervals of couplings.

All gauge transformations are periodic, and all homotopy classes are included. Deterministic constants have the dependence described in item (7) of \cref{ch01:conv:constants}. They may depend on the stated bounds on the flow data, the waiting times and horizons, the lengths of the lattice paths, the representations, and the margins of the smooth reference solutions, but not on the coupling, the cutoff, the depth of the hierarchy, or the law. Stochastic constants and convergence moduli may in addition depend on $\gamma$, on the coarse side, and on the parameters. No estimate is uniform as the waiting time or the coupling tends to zero.

By \cref{ch25:lem:finite-ceiling-selected-chain}, the results of \cref{ch25:chapter} that we use hold at each fixed $0<\gamma\le\Gamma$, with \cref{ch20:thm:finite-ceiling-payment} as the bound on the small-field failure probability. These are the finite-mesh control of the flow data (\cref{ch25:thm:finite-mesh-prefix-control}), the consistency estimate for a fixed finite-scale reconstruction (\cref{ch25:lem:fixed-smooth-prefix}), and the removal of conditioning (\cref{ch25:thm:original-loop-stitching}). By \cref{ch26:thm:finite-ceiling-matching}, the conclusions of \cref{ch26:thm:selected-energy-loop-limit,ch26:thm:energy-constrained-matching,ch26:thm:orbit-limit} hold in the present setting, with their fixed-coupling dependence.

\paragraph{Conditioned measures.}
For an integer $r\ge0$ and $K\ge r$ write
\[
 n_r=n_*B^r,\qquad
 \nu_{K\mid r}=\nu_{N_K,n_r,\gamma}=\mu_{N_K,\gamma}(\,\cdot\mid S_{N_K,n_r,\gamma}),\qquad
 e_{K\mid r}=\mu_{N_K,\gamma}(S_{N_K,n_r,\gamma}^c).
\]
For all sufficiently large $r$, by \cref{ch20:thm:finite-ceiling-payment,ch25:thm:original-loop-stitching}, we have
\begin{equation}\label{ch26:eq:properties-failure-bound}
 e_{K\mid r}\le\epsilon_K^{\mathrm{sf}}+F_\gamma(n_r),\qquad \epsilon_K^{\mathrm{sf}}\longrightarrow0,\qquad
 F_\gamma(u)=C'u^3e^{-\bar cu/\gamma}+C_{\mathrm w}u^3e^{-a_{\mathrm w}\log^2\sqrt{Mu/\gamma}},
\end{equation}
and $F_\gamma(n_r)\to0$ as $r\to\infty$ at fixed $\gamma>0$; here $\epsilon_K^{\mathrm{sf}}$ is the remainder denoted by $\epsilon_K$ in \eqref{ch26:eq:failure-bound}. Let $r_0$ be so large that, for every $r\ge r_0$, we have $n_r\ge n_\Gamma$, all additional thresholds on the coarse side in \cref{ch25:lem:finite-ceiling-selected-chain} are satisfied for the fixed coupling and input horizon, and \eqref{ch26:eq:properties-failure-bound} holds. All conditioned trajectory laws and conditioned estimates below are used only for these indices. We write $\lambda_r$ for the trajectory law of \cref{ch26:thm:selected-energy-loop-limit}, which is the limit of the flowed observables under $\nu_{K\mid r}$ as $K\to\infty$, and $Y^r$ for the identity map of $\OrbitSpace$ under $\lambda_r$. Since $\nu_{K\mid r}$ is $\mu_{N_K,\gamma}$ conditioned on an event of probability $1-e_{K\mid r}$, there exists a probability measure $\rho_{K\mid r}$ (arbitrary if $e_{K\mid r}=0$) such that $\mu_{N_K,\gamma}=(1-e_{K\mid r})\nu_{K\mid r}+e_{K\mid r}\rho_{K\mid r}$. This implies that, for every bounded complex Borel function $F$, every Borel function $0\le G\le D$, and every Borel event $A$,
\begin{equation}\label{ch26:eq:conditioning-inequality}
 \begin{gathered}
 \bigl\lvert\E_{\mu_{N_K,\gamma}}F-\E_{\nu_{K\mid r}}F\bigr\rvert\le2e_{K\mid r}\norm F_\infty,\\
 \E_{\mu_{N_K,\gamma}}G\le\E_{\nu_{K\mid r}}G+De_{K\mid r},\qquad
 \mu_{N_K,\gamma}(A)\le\nu_{K\mid r}(A)+e_{K\mid r}.
 \end{gathered}
\end{equation}
This is \cref{ch02:lem:bounded-transfer}; the last inequality is \eqref{ch26:eq:tail-transfer}.

\paragraph{Observables.}
For a mesh $a=L/N$ we use the lattice energy
\[
 \mathsf E_a(U)=\frac8a\sum_{p\in\Faces N}q(U_p)
\]
of \eqref{s2:eq:lattice-energy} and \cref{ch26:lem:lattice-energy-supplier}, with each positive plaquette counted once. Its smooth limit is the energy $E_L$ of \eqref{s2:eq:energy}. For a closed lattice path $\ell_a$ and a character $\chi$, the flowed lattice Wilson loop is $\chi(\Hol_{\ell_a}\Flowlat{N}_tU)$, where $\Flowlat{N}_t$ is the Wilson flow run for the lattice time $4t/a^2$. We use the determining coordinates $w_j(X)=(1/2)\tr\Hol_{\ell_j}X(t_j)$ and the metric $\CoordMetric$ of \cref{ch26:thm:wilson-borel-space}, and their lattice counterparts $W^{\mathrm{lat}}_{K,j}$ of \cref{ch26:def:actual-loop-coordinates}. On lattice one-forms, $\norm A_{C_a^1}=\norm A_\infty+\max_{j,\epsilon}\norm{D^\epsilon_{a,j}A}_\infty$ is the supremum norm plus the maximum of the forward and backward differences divided by $a$, and $S_ab$ denotes the sampling of a smooth one-form $b$ at the lattice vertices.

\paragraph{Admissible approximations.}
Throughout this section, the lattice paths approximating a loop $\ell$ form an admissible approximation in the sense of \cref{s2:def:approx}. That is, they are closed lattice paths $\ell_K$ in $\Lat{N_K}$, fixed in time and of uniformly bounded physical length, such that for all sufficiently large $K$ there exists a based piecewise $C^1$ homotopy between $\ell_K$ and $\ell$, together with a connecting path between the basepoints when these differ, whose swept area $A_K$, counted with multiplicity, tends to zero. No homotopy is required at finitely many initial indices, and all comparisons below are made on the tail. This is the class of \cref{ch26:thm:matched-paths}, and it contains the paths of \cref{ch26:lem:matched-grid-paths}.

\paragraph{Flow data and reference solutions.}
For an initial potential $A_0$ on mesh $a$, its linear and quadratic flow data are the linear heat evolution $x_a(t)=\Heat ta A_0$ and the quadratic Picard term $y_a=\Duhamel a(x_a,x_a)$. We measure them on a horizon $[0,T_0]$ by the norm $\Xnorm\alpha a(x_a)+\Ynorm\alpha a(y_a)$ of \cref{ch01:def:enhancement,ch21:def:two-grade-datum}, which includes the difference components. Under $\nu_{K\mid r}$, we write $\mathsf R_{K\mid r}$ for this norm of the flow data of the reconstructed field coupled to $U$ as in \cref{ch25:thm:finite-mesh-prefix-control}; its gauge-invariant observables have their joint law under $\nu_{K\mid r}$. By \cref{ch25:thm:finite-mesh-prefix-control}, we have
\begin{equation}\label{ch26:eq:properties-radius-tightness}
 \lim_{R\to\infty}\sup_{K\ge r}\nu_{K\mid r}\{\mathsf R_{K\mid r}>R\}=0
\end{equation}
for every fixed $r\ge r_0$. By \cref{ch21:thm:continuum-atlas}, every smooth trajectory has, on a finite horizon, a finite reference family: smooth solutions of the Yang--Mills heat equation in DeTurck gauge, that is, of the gauge-fixed equation of that theorem, on consecutive time intervals, together with fixed smooth gauge transformations at the transition times. We call each of these solutions a reference solution. On the lattice, after a time-dependent gauge transformation that adds a damping term of the same kind, the Wilson flow is represented by the solution of a damped lattice equation whose linear part is the lattice heat equation (\cref{ch21:lem:wilson-local-algebra}). As in \cref{ch22:chapter}, we call these solutions damped representatives and say that they are in the damped gauge. We compare them with the reference solutions using \cref{ch22:lem:physical-volterra}.

\section{Exact dilation}\label{ch26:sec:dilation}

Once the lattice sites are indexed by $(\Z/N\Z)^3$, the Wilson measure \eqref{s2:eq:wilson} does not depend on $L$: the side length enters only through the physical units of time and length. The following theorem transfers this to the continuum measures. We write $\mathcal X_1$ for the trajectory space of the unit torus.

\begin{theorem}\label{ch26:thm:exact-L-dilation}
Fix an odd integer $M\ge3$, an equivalence class $[n]_M$, and $\gamma>0$, and let $\lambda_{L,\gamma,[n]_M}$ be the measure of \cref{ch26:thm:full-M-ladder}, constructed with any $\Gamma\ge\gamma$. For $L>0$ define $D_L:\mathcal X_1\to\OrbitSpace$ on representatives by
\[
 (D_LA)(t,x)=L^{-1}A(t/L^2,x/L).
\]
Then $D_L$ is a bijection, a homeomorphism for the Wilson topologies, and a Borel isomorphism. The measures satisfy
\begin{equation}\label{ch26:eq:dilated-orbit-law}
 \lambda_{L,\gamma,[n]_M}=(D_L)_\#\lambda_{1,\gamma,[n]_M}.
\end{equation}
For every $X\in\mathcal X_1$ and $t>0$,
\begin{equation}\label{ch26:eq:dilated-energy}
 LE_L((D_LX)(t))=E_1(X(t/L^2)).
\end{equation}
In particular, for loops $\ell_i$ on the unit torus, characters $\chi_i$, and times $\theta_i>0$, the joint law under $\lambda_{L,\gamma,[n]_M}$ of the Wilson loops $W_{L\ell_i,\chi_i,L^2\theta_i}$ and the energies $LE_L(X(L^2\theta_i))$ does not depend on $L$.

This independence holds exactly at every finite cutoff for the flowed lattice Wilson loops on the dilated lattice paths. Let $\pi_{k,1}$ be the maps of \cref{ch26:thm:full-M-ladder} on the unit torus, and set $\pi_{k,L}=D_L\circ\pi_{k,1}$. These maps are Borel and invariant under lattice gauge transformations on the full configuration spaces of side $L$, and at every cutoff they have the same dimensionless energy tails and the same coordinate errors $\E|w_j(\pi_{k,L})-W^{\mathrm{lat}}_{k,j}|$ as on the unit torus, when the determining family on side $L$ is the dilation of that on the unit torus. Consequently, the convergence errors are uniform in $L>0$ for each fixed bounded Wilson-continuous or bounded $\CoordMetric$-continuous test transported from the unit torus, and for each fixed bounded continuous test of a finite vector of flowed lattice Wilson loops. For other bounded Borel tests the transported errors equal the unit-side errors, and they tend to zero only if the unit-side errors do. No convergence of the energy laws of the maps $\pi_{k,L}$ is asserted, and no uniformity in $\gamma$, or for parameters chosen independently at different $L$, is asserted.
\end{theorem}

\begin{proof}
We first prove the identities at a finite cutoff, then check that $D_L$ is a well-defined map of trajectory spaces that transforms energies and Wilson loops as stated, and then identify the limiting measures. Finally, we construct the maps $\pi_{k,L}$.

\paragraph{Step 1: identities at a finite cutoff.}
We index the sites by $(\Z/N\Z)^3$ and the links by a site and a direction. Under this identification, the finite measures, including their normalizing constants, are identical for all $L$, since the product Haar measure and the exponent $-4N\gamma^{-1}\sum_pq(U_p)$ in \eqref{s2:eq:wilson} do not involve $L$. The Wilson flow is the gradient flow of $\sum_pq(U_p)$ for the product bi-invariant metric, which does not involve $L$ either. By the definition $\Flowlat N_t=\Phi^{\mathrm W}_{4t/a_N^2}$, the physical time $t$ on side $L$ corresponds to the lattice time $4tN^2/L^2$; at $t=L^2\theta$, this is the lattice time $4\theta N^2$ of the physical time $\theta$ on the unit torus. Dilation by $L$ sends each edge of the lattice in the unit torus to the corresponding edge of the lattice in $\Torus$ and preserves the order of the edges in a path. We conclude that every joint identity for the flowed lattice Wilson loops stated in the theorem holds configuration by configuration, before any expectation is taken.

\paragraph{Step 2: the continuum dilation.}
The map is well defined on gauge orbits. If $k$ is a periodic gauge transformation of the unit torus, then $k_L(x)=k(x/L)$ is periodic on side $L$, and direct differentiation gives $(D_LA)^{k_L}=D_L(A^k)$ at each time. Further,
\[
 F_{ij}(D_LA)(t,x)=L^{-2}F_{ij}(A)(t/L^2,x/L),\qquad
 \partial_t(D_LA)(t,x)=L^{-3}(\partial_tA)(t/L^2,x/L),
\]
and the covariant divergence $\sum_jD_jF_{ji}$ of the curvature scales in the same way as $\partial_tA$, with the factor $L^{-3}$. Thus $D_L$ maps solutions of the Yang--Mills heat flow to solutions and preserves the compatibility relation $X(t)=\Phi_{t-s}X(s)$. By the uniqueness of smooth covariant solutions recalled in input~(C1) of \cref{ch21:sec:continuum}, $D_L$ is a map of trajectory spaces; its inverse is $X\mapsto((t,y)\mapsto LX(L^2t,Ly))$. Parallel transport along $u\mapsto L\ell(u)$ has coefficient $L^{-1}A(\ell(u))\cdot L\dot\ell(u)=A(\ell(u))\cdot\dot\ell(u)$, so
\begin{equation}\label{ch26:eq:dilated-holonomy}
 W_{L\ell,\chi,L^2\theta}(D_LX)=W_{\ell,\chi,\theta}(X).
\end{equation}
Composition with the dilation therefore permutes bijectively the regularized Wilson loops, which generate the Wilson topologies, so $D_L$ is a homeomorphism for these topologies. By \cref{ch26:thm:wilson-borel-space}, it is a Borel isomorphism. Squaring the curvature and changing variables $x=Ly$, we obtain $E_L(D_LA)=L^{-1}E_1(A)$, which is \eqref{ch26:eq:dilated-energy}.

\paragraph{Step 3: identification of the measures.}
We use the same sequence $N_k=nM^k$ and the dilated lattice paths in the identities of Step~1. Since dilation multiplies lengths by $L$ and swept areas by $L^2$, for each fixed $L$ the dilation of an admissible approximation is an admissible approximation; the same holds for the paths of \cref{ch26:lem:matched-grid-paths}. \Cref{ch26:thm:full-M-ladder} identifies the limiting joint laws of finitely many Wilson loops on both tori. By \eqref{ch26:eq:dilated-holonomy} and the determination of probabilities by these laws (\cref{ch26:thm:wilson-borel-space}), we obtain \eqref{ch26:eq:dilated-orbit-law}.

\paragraph{Step 4: a simultaneous choice of maps.}
We identify the finite link spaces as in Step~1 and set $\pi_{k,L}=D_L\circ\pi_{k,1}$. These maps are Borel and gauge invariant on the full configuration spaces. Since continuous images of compact sets are compact, the image laws have compact containment for each $L$, and they converge to $(D_L)_\#\lambda_{1,\gamma,[n]_M}$. We choose the determining family on side $L$ by dilating the loops of the unit family by $L$ and its rational times by $L^2$. Then $d_{c,L}(D_LX,D_LY)=d_{c,1}(X,Y)$, and the coordinate errors at each cutoff agree exactly. Further, for every $\theta>0$ and $R$,
\[
 \mu_{N_k,\gamma}\{LE_L(\pi_{k,L}(L^2\theta))>R\}=\mu_{N_k,\gamma}\{E_1(\pi_{k,1}(\theta))>R\}.
\]
For a fixed bounded test $F$ on $\mathcal X_1$, let $F_L=F\circ D_L^{-1}$ on $\OrbitSpace$. Its error at each cutoff, against the limiting measure, is exactly the unit-side error of $F$. By \cref{ch26:thm:full-M-ladder}, this error tends to zero for bounded Wilson-continuous $F$ and for bounded $\CoordMetric$-continuous $F$. The same identity and the same convergence hold for a fixed bounded continuous test of a finite vector of flowed lattice Wilson loops. Finally, the joint identities for energies and Wilson loops under the limiting measures follow from \eqref{ch26:eq:dilated-orbit-law}, \eqref{ch26:eq:dilated-energy}, and \eqref{ch26:eq:dilated-holonomy}, which do not involve the convergence of lattice energies.
\end{proof}

\begin{remark}\label{ch26:rem:dilation-scope}
At fixed $\gamma$, the continuum coupling $g_3^2=\gamma/L$ changes with $L$. At fixed $g_3^2>0$, the dimensionless coupling $\gamma=g_3^2L$ eventually exceeds any fixed $\Gamma$ as $L\to\infty$, and \cref{ch26:thm:finite-ceiling-tier-one} gives no uniformity as $\Gamma\to\infty$. Thus \cref{ch26:thm:exact-L-dilation} is not a statement about large volumes: it yields no infinite-volume limit, no mass gap, no uniform bound on the unscaled energies, and no comparison between different equivalence classes $[n]_M$. The continuity in $L$ at fixed $g_3^2$ is \cref{ch26:cor:continuous-torus-side}.
\end{remark}

\section{Energy and loop processes at positive times}\label{ch26:sec:paths}

In this section, we prove that the processes $t\mapsto\mathsf E_{a_K}(\Flowlat{N_K}_tU)$ and $t\mapsto\chi_i(\Hol_{\ell_{i,K}}\Flowlat{N_K}_tU)$ converge jointly, on every compact interval $[\tau,T]\subset(0,\infty)$ and in the uniform topology, to the corresponding processes under $\lambda$. The main difficulty is the energy. The function $X\mapsto E_L(X(t))$ is Borel, but it is not known to be continuous for $\CoordMetric$ or for the Wilson topology. The convergence of the image laws $(\pi_K)_\#\mu_{N_K,\gamma}$ therefore does not by itself identify the limit of the lattice energies. We use instead the joint convergence under the conditioned measures in \cref{ch26:thm:selected-energy-loop-limit}, whose proof identifies the energies through the Sobolev topology (\cref{ch26:lem:sobolev-positive-time-energy}), together with a comparison of the conditioned and unconditioned limits that holds for all bounded Borel tests.

\begin{lemma}\label{ch26:lem:positive-window-observable-modulus}
Fix $L,T_0,R>0$, $1/2<\alpha<2/3$, $0<\tau<T<\infty$, finitely many characters $\chi_i$, and lengths $\ell_i^*>0$. For a mesh $a=L/N$ let $\ell_{i,a}$ be closed lattice paths of physical length at most $\ell_i^*$, fixed in time. Let $U\in\Conf N$ have a gauge representative whose flow data on $[0,T_0]$ have norm at most $R$, and set $U(t)=\Flowlat N_tU$. There are $a_0>0$ and $C<\infty$ such that, for all $a\le a_0$ and $t,u\in[\tau,T]$,
\begin{equation}\label{ch26:eq:positive-window-modulus}
 \begin{gathered}
 \sup_{\tau\le t\le T}\mathsf E_a(U(t))\le C,\\
 \bigl\lvert\mathsf E_a(U(t))-\mathsf E_a(U(u))\bigr\rvert
 +\sum_i\bigl\lvert\chi_i(\Hol_{\ell_{i,a}}U(t))-\chi_i(\Hol_{\ell_{i,a}}U(u))\bigr\rvert\le C\abs{t-u}.
 \end{gathered}
\end{equation}
The constants may depend on $L,T_0,R,\alpha,\tau,T$, the characters, the lengths $\ell_i^*$, the fixed difference stencil and interpolations, and the margins of the reference solutions used in the proof, but not on the coupling, the cutoff, the depth of the hierarchy, or the particular configuration.

Suppose in addition that, along a sequence $a\to0$, the paths $\ell_{i,a}$ form admissible approximations of loops $\ell_i$, and that at a fixed time $s<\tau$ a smooth one-form $b$ and the reference solutions of its trajectory are given, such that a representative $A_a(s)$ of $U(s)$, in the gauge of the first reference solution, satisfies $e_a=\norm{A_a(s)-S_ab}_{C_a^1}\to0$. Then $\mathsf E_a(U(t))$ and $\chi_i(\Hol_{\ell_{i,a}}U(t))$ converge, uniformly for $t\in[\tau,T]$, to the energy and the Wilson loops at time $t-s$ of the continuum trajectory started at $b$.
\end{lemma}

\begin{proof}
At a small positive time $s$, the lattice solutions have bounded differences of every order, so they lie close to samples of a compact family of smooth fields. Finitely many reference solutions for this compact family control the lattice flow up to time $T$ with uniform bounds on three differences. The equation of the flow then bounds the time derivative in $C_a^1$, and the energy and the loops inherit a Lipschitz bound.

\paragraph{Step 1: smoothing at a small positive time.}
Let $T_R$ be the existence time of \cref{ch21:thm:enhanced-local-flow} for flow data of norm at most $R$, and fix $0<s<\min(T_R,T_0,\tau/4)$, with a positive waiting interval before $s$. The local solution in the damped gauge and its identification with the Wilson flow follow from \cref{ch21:thm:enhanced-local-flow,ch21:lem:wilson-local-algebra}. By the first part of \cref{ch22:thm:positive-window-bootstrap}, every fixed order of differences at time $s$ is bounded, uniformly over the configurations in the statement.

These bounds produce a compact family of smooth limiting fields, uniformly over the configurations. We interpolate each value array and each difference array by piecewise multilinear interpolation. A bound on the next difference bounds the modulus of continuity, also across the cells of the lattice. Then the Arzel\`a--Ascoli theorem and a diagonal extraction give uniform limits of all these arrays along every sequence of meshes tending to zero. Discrete summation by parts identifies the limit of $D_a^\nu A_a$ with the corresponding distributional derivative of the limit of the value arrays, so the limits are smooth. Their bounds at every order imply that the set of all such limiting fields is compact in each fixed $C^q$ norm and consists of smooth fields; closedness follows from a diagonal sequence of approximating lattice fields. Further, as $a\to0$, the lattice fields at time $s$ are uniformly close, in value and first differences, to samples of fields in this compact family. Otherwise, an offending sequence and the preceding extraction would give a contradiction.

\paragraph{Step 2: continuation to the time $T$.}
We apply \cref{ch21:thm:continuum-atlas}, with a regularity index at least six, to this compact family of smooth fields. We use the open neighborhood given there, not a claim that families with finitely many bounded derivatives have smooth closure. By the part of \cref{ch22:lem:physical-volterra} on compact families of reference solutions, the restarted lattice solutions in the damped gauge satisfy a uniform $C_a^1$ bound. The compact set in that lemma is the family just constructed, which is compact in $C^3$ and in every higher norm, and its thresholds and its finitely many reference solutions are fixed before the configuration or the mesh is chosen. For a quantitative comparison with a given smooth limiting trajectory, we apply the fixed-reference estimate of the same lemma on each time interval; the regularity index six provides the five derivatives that it requires. The incoming error in \cref{ch26:lem:continuation-from-handoff} is measured with sampled first derivatives. By Taylor's formula, we have $\norm{D_aS_ab-S_a\partial b}_\infty\le Ca\norm b_{C^2}$, so this error differs from the $C_a^1$ error by $O(a)$. Thus \cref{ch26:lem:continuation-from-handoff} is an instance of \cref{ch22:lem:physical-volterra}. Only after the $C_a^1$ bound is available do we apply the second part of \cref{ch22:thm:positive-window-bootstrap}, which gives uniform bounds on three differences.

The waiting times leave no gap at the transition times. By the local existence statement in $C^6$ of \cref{ch21:thm:continuum-atlas}, each reference solution extends a fixed positive amount beyond the right endpoint of its interval. Since the finitely many families of endpoints are bounded, we can choose a common extension time. The comparison in a common gauge extends the lattice representative over this overlap. We choose the waiting time on the next interval shorter than the overlap, so that the bounds of the second part of \cref{ch22:thm:positive-window-bootstrap} on the next interval overlap those on the preceding one, and the first waiting interval ends before $\tau$. We obtain finitely many overlapping representations in the damped gauge that cover $[\tau,T]$, each with uniform bounds on three differences. The fixed gauge transformations at the transition times preserve each of these difference bounds. Indeed, for a smooth gauge transformation $k$, the function $a^{-1}\Log(k(x)e^{aZ}k(x+ae_i)^{-1})$ extends smoothly to $a=0$, and the exact product rule gives the bound at each order, using finitely many derivatives of $k$. These derivatives are part of the data of the reference family.

\paragraph{Step 3: the time derivative.}
In each of these representations, the equation of the flow is exactly
\[
 \partial_tA_a=\Delta_aA_a+\mathcal N_a(A_a,A_a)+a^{-3}R_3(aA_a),
\]
by \cref{ch21:lem:wilson-local-algebra}. One difference of the Laplacian uses at most three differences of $A_a$, and one difference of the quadratic term uses at most two. A term of degree $d\ge3$ in the last summand carries the factor $a^{d-3}$. Using the absolute convergence of the analytic series and the shifted product rule, we have
\begin{equation}\label{ch26:eq:positive-window-time-derivative}
 \norm{\partial_tA_a}_{C_a^1}\le C
\end{equation}
on the bounds of Step~2, with no inverse power of the mesh. In particular, the time derivative of a link variable $e^{aA_{a,i}}$ has norm at most $Ca\norm{\partial_tA_{a,i}}_\infty$. Differentiating a path with $n_i$ links and using unitarity, we find that the time derivative of its character is at most $C_{\chi_i}an_i\norm{\partial_tA_a}_\infty\le C_{\chi_i}\ell_i^*C$, since $an_i\le\ell_i^*$. By the Lipschitz estimate of \cref{ch26:lem:lattice-energy-supplier} and \eqref{ch26:eq:positive-window-time-derivative}, the energy difference is at most $C\abs{t-u}$, and the same lemma bounds the energy itself. Both observables are invariant under the damping gauge transformations and under the fixed gauge transformations at the transition times. Since the lattice flow is continuous in time, the finitely many estimates on the intervals concatenate with the largest constant. This proves \eqref{ch26:eq:positive-window-modulus}.

\paragraph{Step 4: comparison with a given smooth trajectory.}
The last assertion uses the given incoming error $e_a$ rather than recovering a limiting field from the flow data. Applying the fixed-reference estimate of \cref{ch22:lem:physical-volterra} on the consecutive intervals of the reference solutions, we find the error $C(e_a+a)$ in $C_a^1$ up to time $T$, as in \cref{ch26:lem:continuation-from-handoff}. By \cref{ch26:lem:lattice-energy-supplier}, the energy error is bounded in the same way. For the loops, comparing exact edge transports with sampled link variables and using the curvature-area estimate of \cref{ch26:thm:matched-paths}, we obtain the error $C(e_a+a+A_{i,a})$, where $A_{i,a}$ is the swept area of the comparison homotopy for $\ell_{i,a}$. These errors tend to zero uniformly in $t\in[\tau,T]$.
\end{proof}

\begin{theorem}\label{ch26:thm:actual-observable-paths}
Work in the setting of \cref{ch26:sec:properties-setting}: fix $0<\gamma\le\Gamma$, the sequence $N_K=n_*B^K$, the maps $\pi_K$ of \cref{ch26:thm:finite-ceiling-matching}, and the measure $\lambda$. Let $0<\tau<T<\infty$, let $\ell_1,\dots,\ell_m$ be loops, $\chi_1,\dots,\chi_m$ characters of finite-dimensional representations of $\SU$, and $(\ell_{i,K})_K$ admissible approximations of $\ell_i$. Then, under $\mu_{N_K,\gamma}$,
\[
 \begin{aligned}
 &\Bigl(t\mapsto\bigl(\mathsf E_{a_K}(\Flowlat{N_K}_tU),(\chi_i(\Hol_{\ell_{i,K}}\Flowlat{N_K}_tU))_{i=1}^m\bigr)\Bigr)\\
 &\qquad\Longrightarrow
 \Bigl(t\mapsto\bigl(E_L(X(t)),(W_{\ell_i,\chi_i,t}(X))_{i=1}^m\bigr)\Bigr),\qquad X\sim\lambda,
 \end{aligned}
\]
in distribution in $C([\tau,T];\R\times\C^m)$ with the uniform norm. If $(\ell^{(1)}_{i,K})_K$ and $(\ell^{(2)}_{i,K})_K$ are two admissible approximations of the same loops, with flowed lattice Wilson loops $W^{(1)}_{K,i}(t)$ and $W^{(2)}_{K,i}(t)$, then
\[
 \lim_{K\to\infty}\E_{\mu_{N_K,\gamma}}\sup_{\tau\le t\le T}\max_i\bigl\lvert W^{(1)}_{K,i}(t)-W^{(2)}_{K,i}(t)\bigr\rvert=0.
\]
In particular, every finite joint vector of lattice energies and flowed lattice Wilson loops at times in $(0,\infty)$ converges in law to the corresponding vector under $\lambda$. The same path convergence and the same comparison of two admissible approximations hold along the full sequence $N_k=nM^k$, for the maps and the measure $\lambda_{L,\gamma,[n]_M}$ of \cref{ch26:thm:full-M-ladder}; this is proved in \cref{ch26:sec:properties-full-sequence}.
\end{theorem}

The convergence is tested only by bounded continuous functions on the path space. In particular, the theorem gives no moment bound for time derivatives under the Wilson measure.

\begin{proof}
We first recall that the joint path convergence holds under the conditioned measures, with limit $\lambda_r$. Then we show that $\lambda_r$ and $\lambda$ are close for all bounded Borel tests, which lets us pass to the Wilson measure. The comparison of two approximations is a consequence.

\paragraph{Step 1: conditioned measures.}
Let $r\ge r_0$, so that \eqref{ch26:eq:properties-failure-bound} holds. At fixed $r$, by \cref{ch26:thm:selected-energy-loop-limit}, the energy and loop paths under $\nu_{K\mid r}$ converge jointly to the image of $\lambda_r$ under the continuum path map. The proof of that theorem compares the lattice flows of the full field and of a finite-scale reconstruction, identifies the energies through the Sobolev topology, and uses \cref{ch25:thm:finite-mesh-prefix-control} for the bounds on the flow data; no limiting initial potential is constructed. That theorem applies to every finite union of admissible approximations, so two approximations of the same loops have identical limiting loop paths.

\paragraph{Step 2: comparison of the limits for Borel tests.}
We now identify the limit of the lattice energies under the Wilson measure with the same $\lambda$; this does not follow from the agreement of the loop marginals alone. By \cref{ch26:thm:energy-constrained-matching,ch26:thm:orbit-limit}, the same maps $\pi_K$ have image limit $\lambda_r$ under $\nu_{K\mid r}$ and image limit $\lambda$ under $\mu_{N_K,\gamma}$, for bounded $\CoordMetric$-continuous tests. We claim that
\begin{equation}\label{ch26:eq:selected-orbit-bounded-payment}
 \Bigl\lvert\int f\,d\lambda_r-\int f\,d\lambda\Bigr\rvert\le2\norm f_\infty F_\gamma(n_r)
\end{equation}
for every bounded Borel function $f$ on $\OrbitSpace$. For bounded $\CoordMetric$-continuous $f$, this follows by applying \eqref{ch26:eq:conditioning-inequality} to $f(\pi_K)$ at the same cutoff, using \eqref{ch26:eq:properties-failure-bound}, and passing to the two image limits. By \cref{ch26:thm:energy-compact-containment,ch26:thm:wilson-borel-space}, both limits are tight probability measures on the separable metric space $(\OrbitSpace,\CoordMetric)$, and in particular inner regular. A bounded Borel function on a metric space can then be approximated in $L^1(\lambda+\lambda_r)$ by bounded continuous functions with the same bound on the supremum. Indeed, we first approximate it uniformly by a simple function $\sum_kc_k\one_{A_k}$ with disjoint $A_k$ and $\abs{c_k}\le\norm f_\infty$. We then choose disjoint compact sets $K_k\subset A_k$ that carry all but an arbitrarily small part of the mass of $\lambda+\lambda_r$, then disjoint open neighborhoods $O_k\supset K_k$ of arbitrarily small additional mass, and continuous functions $0\le\phi_k\le1$ equal to one on $K_k$ and supported in $O_k$. The function $\sum_kc_k\phi_k$ has the required bound and approximation property. This proves \eqref{ch26:eq:selected-orbit-bounded-payment} for every bounded Borel $f$, without any continuity of the energy for $\CoordMetric$.

\paragraph{Step 3: the Wilson measure.}
Let $G(X)$ be the continuum path $t\mapsto(E_L(X(t)),(W_{\ell_i,\chi_i,t}(X))_i)$ on $[\tau,T]$, and $G_K(U)$ the corresponding lattice path. The map $G$ is Borel into $C([\tau,T];\R\times\C^m)$. Indeed, its Wilson-loop coordinates at rational times are Borel by \cref{ch26:thm:wilson-borel-space}, its energy coordinates are Borel by \cref{ch26:thm:energy-compact-containment}, each trajectory gives continuous paths because the flow is smooth, and evaluations at rational times generate the Borel $\sigma$-algebra of the path space. Then \eqref{ch26:eq:selected-orbit-bounded-payment} applies to $f\circ G$ for every bounded continuous path test $f$. Using \eqref{ch26:eq:conditioning-inequality} at the cutoff $N_K$ and then Step~1, we obtain
\[
 \limsup_{K\to\infty}\Bigl\lvert\E_{\mu_{N_K,\gamma}}f(G_K(U))-\int f(G(X))\,d\lambda(X)\Bigr\rvert\le4\norm f_\infty F_\gamma(n_r).
\]
Letting $r\to\infty$ proves the convergence along the whole sequence. The tightness of the lattice paths under the Wilson measure can also be seen directly. By \cref{ch26:lem:positive-window-observable-modulus}, on the event $\{\mathsf R_{K\mid r}\le R\}$, the paths lie, for small meshes, in a compact set of the path space given by the Arzel\`a--Ascoli theorem. We first make $F_\gamma(n_r)$ small, then the probability in \eqref{ch26:eq:properties-radius-tightness} small, and then take $K$ large. By \eqref{ch26:eq:conditioning-inequality}, the complement of the compact set has Wilson probability at most its conditioned probability plus $e_{K\mid r}$. The finitely many remaining cutoffs have compact path images.

The source functionals of admissible approximations also converge locally uniformly. Indeed, path convergence implies the convergence of every finite joint vector of Wilson loops, and the vector is bounded by the dimensions of the representations. On each ball $\{\sum_i\abs{z_i}\le R'\}$, the functions $e^{\sum_iz_iw_i}$ are bounded and have a common Lipschitz constant in $z$, so a finite net of the ball gives uniform convergence.

\paragraph{Step 4: two approximations.}
Applying \cref{ch26:thm:selected-energy-loop-limit} to the union of the two approximations, we find that the limiting joint path has identical loop paths. Let $\Delta$ be the supremum over $t\in[\tau,T]$ of the maximal loop discrepancy; it is continuous in the uniform topology. If the list of loops is empty, there is nothing to prove; otherwise, let $D=\max_i\chi_i(\Id)$. The bounded continuous test $\min(2D,\Delta)$ equals $\Delta$ on all lattice and limiting paths of characters, and it vanishes under the limiting law. Its expectation under $\nu_{K\mid r}$ then tends to zero. Applying \eqref{ch26:eq:conditioning-inequality} at the same cutoff and then letting $r\to\infty$, we obtain the conclusion under the Wilson measure.
\end{proof}

\section{Convergence in the Sobolev topology}\label{ch26:sec:sobolev}

In \cite{CCState2023v4}, Cao and Chatterjee also consider trajectories of Sobolev gauge orbits. Recall from \cref{ch26:def:sobolev-trajectory-space} that $\mathcal H_L=H^1(\Torus;\su^3)/\mathcal G_L^{2,2}$ carries the sequential weak quotient topology $\mathcal T_q$, that $\mathcal X_L^{1,2}$ is the space of trajectories $Z:(0,\infty)\to\mathcal H_L$ with $Z(t)=\Phi^{1,2}_{t-s}Z(s)$ for $0<s<t$, with the topology $\mathcal T_{1,2}$ of pointwise evaluation \cite[Definition~3.70, p.~41]{CCState2023v4}, and that $i^{1,2}:\OrbitSpace\to\mathcal X_L^{1,2}$ sends a smooth orbit at each time to its Sobolev orbit. The compactness behind this topology is the weak compactness of gauge orbits with bounded energy, which goes back to Uhlenbeck \cite{Uhlenbeck1982Connections}; we use it only through the results of Cao and Chatterjee cited below. We consider $\mathcal T_{1,2}$ because, for each $t>0$, the energy $Z\mapsto E_L(Z(t))$ is continuous for it (\cref{ch26:lem:sobolev-positive-time-energy}); the energy is not known to be continuous for the Wilson topology. Convergence in $\mathcal T_{1,2}$ therefore carries the convergence of the energies of the approximating trajectories.

\begin{theorem}\label{ch26:thm:sobolev-image-limit}
Work in the setting of \cref{ch26:sec:properties-setting}. The maps $i^{1,2}\circ\pi_K$ are Borel on the full configuration spaces, and
\[
 (i^{1,2}\circ\pi_K)_\#\mu_{N_K,\gamma}\Longrightarrow(i^{1,2})_\#\lambda
\]
against every bounded $\mathcal T_{1,2}$-continuous real function. The topology on $\OrbitSpace$ pulled back by $i^{1,2}$ is finer than $\WilsonTopology$ and has the same Borel $\sigma$-algebra. For each fixed $r\ge r_0$, the same conclusion holds under the conditioned measures $\nu_{K\mid r}$, with limit $(i^{1,2})_\#\lambda_r$. The conclusion under the Wilson measures also holds for the maps of \cref{ch26:thm:full-M-ladder} along $N_k=nM^k$, with limit $(i^{1,2})_\#\lambda_{L,\gamma,[n]_M}$. The conclusion under conditioned measures is asserted only along the sequences $(n_*B^K)_K$; no sequence of conditioned measures along $nM^k$ is considered, and no conditioned limits along different residue classes are compared. In each case, every finite joint vector of energies at positive times and Wilson loops of the image trajectories converges in distribution.

More generally, let $X_K$, $K\ge0$, be Borel $\OrbitSpace$-valued random variables such that, for every $t>0$, the laws of $E_L(X_K(t))$ are tight, and such that the finite joint laws of the Wilson loops of $X_K$ converge to those of a Borel probability $\lambda'$ on $\OrbitSpace$. Then the laws of $i^{1,2}(X_K)$ converge to $(i^{1,2})_\#\lambda'$ against every bounded $\mathcal T_{1,2}$-continuous real function.
\end{theorem}

Each assertion has exactly the uniformity of its input convergence: the theorem adds no uniformity in the coupling and no rate.

\begin{proof}
We first show that $i^{1,2}$ is a Borel bijection with a Borel inverse that preserves Wilson loops, then prove the general assertion by compactness, and finally check its hypotheses for the maps $\pi_K$.

By \cite[Lemma~3.84, pp.~47--48]{CCState2023v4}, $i^{1,2}$ is Borel. Every trajectory in $\mathcal X_L^{1,2}$ has a smooth representative at every positive time \cite[Lemma~3.85, p.~48]{CCState2023v4}, and choosing its smooth orbit defines a map $j^{1,2}:\mathcal X_L^{1,2}\to\OrbitSpace$ \cite[Definition~3.86, p.~48]{CCState2023v4}; a Sobolev gauge transformation between two smooth connections is smooth \cite[Lemma~3.10, p.~24]{CCState2023v4}, so this choice is unambiguous. We have $j^{1,2}\circ i^{1,2}=\mathrm{Id}$ \cite[Lemma~3.87, p.~48]{CCState2023v4}, and $i^{1,2}\circ j^{1,2}=\mathrm{Id}$ directly at each time. By \cite[Lemmas~3.88--3.89, pp.~48--49]{CCState2023v4}, $j^{1,2}$ preserves all Wilson loops and is continuous into $\WilsonTopology$. Thus $i^{1,2}$ and $j^{1,2}$ are inverse Borel bijections. Since $j^{1,2}$ is continuous, every $\WilsonTopology$-open set $V=(j^{1,2}\circ i^{1,2})^{-1}(V)$ is open for the pulled-back topology, which is therefore finer than $\WilsonTopology$. The measurability of $i^{1,2}$ gives the reverse inclusion of Borel $\sigma$-algebras; the continuity of $i^{1,2}$ is not used.

We now consider the general sequence. The variables $i^{1,2}(X_K)$ are measurable $\mathcal X_L^{1,2}$-valued, and their energies at every positive time have tight laws, since passing to the Sobolev orbit does not change the energy. These are the hypotheses of \cite[Theorem~3.73, pp.~41--42]{CCState2023v4}. Applying this theorem to an arbitrary subsequence, we obtain a further subsequence converging against all bounded $\mathcal T_{1,2}$-continuous functions to a Borel probability measure $\eta$ on $\mathcal X_L^{1,2}$. The regularized Wilson loops on $\mathcal X_L^{1,2}$ are bounded and continuous \cite[Definition~3.82, p.~47]{CCState2023v4}, and they become the usual Wilson loops at positive times after applying $j^{1,2}$ \cite[Lemma~3.88, p.~48]{CCState2023v4}. Hence every finite joint law of the Wilson loops under $j^{1,2}_\#\eta$ equals that under $\lambda'$. Since these laws determine probability measures (\cref{ch26:thm:wilson-borel-space}), we have $j^{1,2}_\#\eta=\lambda'$. Applying the inverse Borel map $i^{1,2}$, we find $\eta=(i^{1,2})_\#\lambda'$, independently of the subsequence. If the expectations of a bounded continuous test did not converge to the claimed limit, some subsequence would stay at a positive distance from it, which contradicts what we just proved. This proves the general assertion.

For the image laws under the Wilson measures, the hypotheses are the energy tails and the convergence of the finite joint laws of the Wilson loops in \cref{ch26:thm:finite-ceiling-matching,ch26:thm:orbit-limit}, which hold in the present setting. For the conditioned measures, they are the corresponding conditioned statements in \cref{ch26:thm:energy-constrained-matching}. For the maps along $N_k=nM^k$, they are the convergence of the image laws and the energy tails at every positive time asserted in \cref{ch26:thm:full-M-ladder}. No other property of the construction of $\pi_K$ is used. The convergence of finite joint vectors of energies of the image trajectories follows from \cref{ch26:lem:sobolev-positive-time-energy}, and the Wilson loops are continuous for $\mathcal T_{1,2}$ by the preceding paragraph. The rescaling to side $L$ and all measurability statements are those of \cref{ch26:thm:wilson-borel-space}.
\end{proof}

\section{Spatial isometries and center symmetry}\label{ch26:sec:symmetry}

Two groups act on the trajectory space. The first consists of the isometries $f(x)=Qx+y$ of $\Torus$ with $Q\in O(3,\Z)$, the signed permutation matrices, and $y\in\Torus$; they act at every time by pullback of one-forms, and then on gauge orbits. The second is the group $\{\pm\Id\}^3$ of center symmetries. On the lattice, a center symmetry multiplies the link variables crossing one coordinate plane by a central element; this is the familiar center symmetry of pure gauge theories on a torus (compare 't~Hooft \cite{Hooft1979}). Both groups preserve the Wilson measure and commute with the Wilson flow, and we pass these exact identities to the limit. For a loop $\ell$ whose lift to $\R^3$ runs from $x$ to $x+Lw(\ell)$, the vector $w(\ell)\in\Z^3$ is its winding vector; the winding vector of a closed lattice path is defined in the same way. This is the vector denoted by $\nu(\ell)$ in \cref{s2:thm:further}; it is distinct from the determining coordinates $w_j$.

\begin{theorem}\label{ch26:thm:spatial-center-symmetry}
Work in the setting of \cref{ch26:sec:properties-setting}. The measure $\lambda$ is invariant under the pullback $f^*$ by every isometry $f(x)=Qx+y$ with $Q\in O(3,\Z)$ and $y\in\Torus$. It is also invariant under the following action of $\{\pm\Id\}^3$. For $z=(z_1,z_2,z_3)\in\{\pm\Id\}^3$ choose a smooth map $h_z:\R^3\to\SU$ with $h_z(x+Le_i)=z_ih_z(x)$, and set
\[
 C_z[A]=[A^{h_z}],\qquad A^{h_z}=h_zAh_z^{-1}-(dh_z)h_z^{-1}.
\]
The connection $A^{h_z}$ is periodic, the class $C_z[A]$ does not depend on the choice of $h_z$ or of the representative $A$ modulo periodic smooth gauge transformations, and $C_z$ defines a group action on $\SpaceA/\SpaceG$ that commutes with the Yang--Mills heat flow, hence an action on $\OrbitSpace$. The spatial and center maps are homeomorphisms for the Wilson topology and Borel automorphisms, and they preserve the energy.

For normalized fundamental Wilson loops $W_{\ell,t}(X)=(1/2)\tr\Hol_\ell X(t)$, integers $b_1,\dots,b_m\ge0$, and times $t_1,\dots,t_m>0$,
\[
 \E_\lambda\prod_{j=1}^mW_{\ell_j,t_j}^{\,b_j}=0\qquad\text{if}\qquad\sum_{j=1}^mb_jw(\ell_j)\ne0\ \text{in }(\Z/2\Z)^3.
\]
For characters of the irreducible representations of highest weights $n_j$, the same holds with $b_j$ replaced by $b_jn_j$ in the parity condition. The corresponding selection rule holds at every finite cutoff, with the winding vectors of the lattice paths. All these conclusions also hold for the measure $\lambda_{L,\gamma,[n]_M}$ of \cref{ch26:thm:full-M-ladder}.
\end{theorem}

The center symmetry acts on periodic gauge orbits; it is not an additional identification in the quotient by periodic gauge transformations, since $h_z$ is not periodic when $z\ne(\Id,\Id,\Id)$.

\begin{proof}
We first prove exact identities on the lattice, then construct the continuum actions and compute their effect on Wilson loops, and finally pass to the limit.

\paragraph{Step 1: lattice symmetries.}
A lattice translation or a signed permutation of the coordinates relabels the directed edges, inverting a link variable when the orientation of its edge is reversed. It preserves the product Haar measure and the product bi-invariant Riemannian metric. A plaquette path is mapped to a plaquette path, up to cyclic permutation and inversion. Since $q(V)=q(V^{-1})$ and $q$ is a class function, the Wilson action, and hence the Wilson measure \eqref{s2:eq:wilson}, are preserved. The invariance of Haar measure under inversion also follows from \cref{ch02:lem:haar-and-forests} and the uniqueness of the Haar probability measure.

Let $c_e\in\{\pm\Id\}$, with $c_{\bar e}=c_e^{-1}$, be a center-valued function on links such that $\prod_{e\in\partial p}c_e=\Id$ for every plaquette $p$. The map $U_e\mapsto c_eU_e$ preserves the product Haar measure, the product metric, and the trace of every plaquette variable, so it preserves the Wilson measure. An explicit choice with monodromy $z$ is $c_e=z_i$ on the positive direction-$i$ links from the plane $x_i=L-a$ to the plane $x_i=0$, and $c_e=\Id$ on all other links. Its product around every plaquette is $\Id$, and for a closed lattice path $\ell_a$,
\begin{equation}\label{ch26:eq:center-word-sign}
 c(\ell_a)=\prod_{i=1}^3z_i^{w_i(\ell_a)},\qquad\Hol_{\ell_a}(cU)=c(\ell_a)\Hol_{\ell_a}(U).
\end{equation}
Every such flat center-valued function acts, modulo lattice gauge transformations, as one of these explicit choices. Indeed, we lift the lattice to $a\Z^3$. On the lift, the product of a flat function along a path with fixed endpoints does not depend on the path, since any closed lattice path can be reduced to the trivial path by cancellations and by moves across elementary squares. Thus the lifted function is the lattice differential of a center-valued function on the vertices of $a\Z^3$, whose three monodromies under the periods $Le_i$ are the $z_i$. For two flat functions with the same monodromies, the ratio of these vertex functions is periodic, so their actions on periodic lattice gauge orbits agree.

An isometry that preserves a smooth function maps its Riemannian gradient to its gradient. All the maps above are isometries of $\Conf N$ that preserve the Wilson action, so they commute with the Wilson flow, which exists and is unique globally on the compact configuration space; the rescaling of time by $4/a^2$ preserves this commutation. We conclude that the exact identities of joint laws, and \eqref{ch26:eq:center-word-sign}, hold simultaneously for any finite list of lattice paths, characters, and positive times, without conditioning and without choosing representatives.

\paragraph{Step 2: the continuum actions.}
Write $z_i=(-\Id)^{\varepsilon_i}$ with $\varepsilon_i\in\{0,1\}$, and let
\[
 h_z(x)=\exp\Bigl(\frac{2\pi}{L}\tau_3\sum_i\varepsilon_ix_i\Bigr),
\]
where $\tau_3=-i\sigma_3/2$. Since $e^{2\pi\tau_3}=-\Id$, this map has the required monodromy. Since the $z_i$ are central, $A^{h_z}$ is periodic and smooth whenever $A$ is. If $A$ is replaced by $A^k$ with $k$ periodic, then $(A^k)^{h_z}=(A^{h_z})^{h_zkh_z^{-1}}$, and $h_zkh_z^{-1}$ is periodic. If $h'_z$ has the same monodromy as $h_z$, then $h'_zh_z^{-1}$ is periodic and $A^{h'_z}=(A^{h_z})^{h'_zh_z^{-1}}$. This proves both independence claims, for gauge transformations in all homotopy classes. The product $h_zh_{z'}$ has monodromy $zz'$, so the induced maps on orbits form a group action.

The curvature transforms as $F(A^{h_z})=h_zF(A)h_z^{-1}$, so the energy is preserved. The Yang--Mills heat equation is covariant under the time-independent smooth gauge transformation $h_z$ on $\R^3$, and both the transformed initial datum and the transformed solution are periodic. By the uniqueness of periodic smooth solutions (\cref{ch21:thm:continuum-atlas}), $C_z$ commutes with the flow. The same facts for the pullback $f^*$ follow from the chain rule, the orthogonality of $Q$, the invariance of volume, and the same uniqueness. Hence both kinds of maps act on trajectories.

For a loop $\ell$ whose lift runs from $x$ to $x+Lw(\ell)$, the transformation rule $H^k(s)=k(\ell(0))H(s)k(\ell(s))^{-1}$ for parallel transport gives
\begin{equation}\label{ch26:eq:continuum-center-holonomy}
 \Hol_\ell(A^{h_z})=h_z(x)\Hol_\ell(A)h_z(x+Lw(\ell))^{-1}=\Bigl(\prod_iz_i^{w_i(\ell)}\Bigr)h_z(x)\Hol_\ell(A)h_z(x)^{-1}.
\end{equation}
For $f(x)=Qx+y$, parallel transport gives $W_{\ell,\chi,t}(f^*X)=W_{f\ell,\chi,t}(X)$. The character of the irreducible representation of highest weight $n$ satisfies $\chi_n(-H)=(-1)^n\chi_n(H)$, since $-\Id$ acts as $(-1)^n$ on the $n$th symmetric power of the fundamental representation. For a general finite-dimensional representation $\rho$, the two eigenspaces of the involution $\rho(-\Id)$ are invariant subrepresentations, and the transformed character is the difference of their characters. It follows that every Wilson loop composed with either kind of map is a finite linear combination of Wilson loops. Since $\WilsonTopology$ is the initial topology of the Wilson loops, both kinds of maps and their inverses are continuous, and by \cref{ch26:thm:wilson-borel-space} they are Borel.

\paragraph{Step 3: spatial invariance.}
Fix $y\in\Torus$ and $Q\in O(3,\Z)$. Let $y_K$ be lattice translations with $d(y_K,y)\le\sqrt3a_K/2$, and set $f_K(x)=Qx+y_K$, which maps the lattice to itself. The exact identity of Step~1 for $f_K$ applies to a finite list of admissible approximations $(\ell_{i,K})_K$. The transformed paths have the same lengths, and the comparison homotopies transformed by $f_K$ connect them to $f_K\ell_i$ with the same swept areas, which tend to zero. We append the translation strip between $f_K\ell_i$ and $f\ell_i$, together with a connecting path between their basepoints. On the universal cover, its swept area is at most $\abs{y_K-y}\operatorname{length}(\ell_i)$, and the same bound holds after projection to the torus, for the swept area counted with multiplicity. Thus the transformed paths form an admissible approximation of $f\ell_i$, with swept areas $A_{i,K}+O(a_K)\to0$. Using the identification of the limiting finite joint laws of the Wilson loops in \cref{ch26:thm:orbit-limit} (along $nM^k$, in \cref{ch26:thm:full-M-ladder}) together with \cref{ch26:thm:matched-paths}, we pass the exact identities to every finite joint law of the Wilson loops of $f^*X$ and of $X$ under $\lambda$. By \cref{ch26:thm:wilson-borel-space}, we have $(f^*)_\#\lambda=\lambda$. This proves invariance under continuous as well as lattice translations.

\paragraph{Step 4: center invariance and the selection rule.}
We now use the exact center identity of Step~1. Since a based homotopy preserves the integer winding vector, for large $K$ the central sign in \eqref{ch26:eq:center-word-sign} for $\ell_{i,K}$ is the sign in \eqref{ch26:eq:continuum-center-holonomy} for $\ell_i$. By the convergence of joint loop laws, the identity passes to every finite joint vector under $\lambda$. Since these laws determine probability measures, we have $(C_z)_\#\lambda=\lambda$. For a product of normalized fundamental Wilson loops raised to the powers $b_j$, this invariance multiplies the expectation by $\prod_iz_i^{\sum_jb_jw_i(\ell_j)}$. If the vector $\sum_jb_jw(\ell_j)$ has a nonzero component modulo two, we choose $z_i=-\Id$ at such a component and $z_i=\Id$ elsewhere. Then the multiplier is $-1$, so the expectation equals its negative and vanishes; the variables are bounded, so no integrability issue arises. The rule for irreducible characters follows in the same way, with the additional parities $n_j$, and the rule at a finite cutoff follows directly from the exact identities of Step~1. For the measure $\lambda_{L,\gamma,[n]_M}$ along the full sequence, see \cref{ch26:sec:properties-full-sequence}.
\end{proof}

\section{Collected conclusions and the full sequence}\label{ch26:sec:properties-full-sequence}

We collect the conclusions of \cref{ch26:sec:paths,ch26:sec:sobolev,ch26:sec:symmetry} in the setting of \cref{ch26:thm:finite-ceiling-matching}, and then prove their extension to the full sequence $N_k=nM^k$.

\begin{corollary}\label{ch26:cor:finite-ceiling-observable-upgrades}
At every fixed $0<\gamma\le\Gamma$, in the setting of \cref{ch26:thm:finite-ceiling-matching}, all conclusions of \cref{ch26:thm:actual-observable-paths,ch26:thm:sobolev-image-limit,ch26:thm:spatial-center-symmetry} hold, with admissible approximations fixed in time. In particular, the joint processes of lattice energies $\mathsf E_a$ and flowed lattice Wilson loops converge in distribution in the uniform topology on $[\tau,T]$ to the corresponding processes under the same measure $\lambda$, and the expected supremum of the loop discrepancy between two admissible approximations tends to zero. The image laws of the maps $\pi_K$ in the Sobolev topology converge, together with every finite joint vector of energies and Wilson loops of the image trajectories. The measure $\lambda$ is invariant under the spatial and center symmetries, and the winding selection rules hold. These conclusions hold at each fixed coupling; no modulus of convergence for the paths or in the Sobolev topology is uniform in the coupling.
\end{corollary}

\begin{proof}
\Cref{ch26:thm:actual-observable-paths,ch26:thm:sobolev-image-limit,ch26:thm:spatial-center-symmetry} are formulated and proved at every fixed $0<\gamma\le\Gamma$, for the maps and the measure of \cref{ch26:thm:finite-ceiling-matching}, and their inputs have no further restriction on $\gamma$. The deterministic \cref{ch26:lem:positive-window-observable-modulus} uses \cref{ch21:thm:enhanced-local-flow,ch22:thm:positive-window-bootstrap,ch22:lem:physical-volterra}, which have no restriction on the coupling, together with the energy estimates of \cref{ch26:lem:lattice-energy-supplier}; its Lipschitz bound in time uses only the lengths of the paths. The bounds on the flow data are tight by \cref{ch25:lem:finite-ceiling-selected-chain}. The joint loop limits used in the proof of \cref{ch26:thm:spatial-center-symmetry} are given by \cref{ch26:thm:finite-ceiling-matching,ch26:thm:matched-paths}; the strip added when a continuous translation is approximated by lattice translations has vanishing swept area and is covered by \cref{ch26:thm:matched-paths}. The Sobolev assertion requires only the energy tails and the convergence of the finite joint laws of the Wilson loops, which are part of \cref{ch26:thm:finite-ceiling-matching}.

We also record a second proof of the convergence of the conditioned path laws used in Step~1 of the proof of \cref{ch26:thm:actual-observable-paths}. By \cref{ch26:lem:positive-window-observable-modulus}, on each event $\{\mathsf R_{K\mid r}\le R\}$ and for small meshes, the joint energy and loop paths are bounded and Lipschitz in time with constants depending on $R$. By \eqref{ch26:eq:properties-radius-tightness} and the Arzel\`a--Ascoli theorem, the conditioned path laws are tight. By \cref{ch26:thm:finite-ceiling-matching,ch26:thm:matched-paths}, their joint laws at rational times are those of the paths under $\lambda_r$, and these laws determine a probability measure on the continuous path space. Hence the conditioned path laws converge to the image of $\lambda_r$ under the continuum path map, which is Borel because its coordinates at rational times are Borel and its paths are continuous. This argument does not require the energy to be continuous in the Wilson topology. The passage to the Wilson measure is then Steps~2 and~3 of the proof of \cref{ch26:thm:actual-observable-paths}.
\end{proof}

We now prove the assertions on the full sequence $N_k=nM^k$ in \cref{ch26:thm:actual-observable-paths,ch26:thm:sobolev-image-limit,ch26:thm:spatial-center-symmetry}, which are also the additional assertions of \cref{ch26:thm:full-M-ladder} on paths, the Sobolev topology, and symmetries.

\begin{proof}[Proof of the assertions on the full sequence]
We take the consecutive integers $J,J+1$ of \cref{ch20:cor:finite-ceiling-macro-depths} and the maps used in \cref{ch26:thm:full-M-ladder}. In this paragraph, $r\in\{0,\dots,J-1\}$ denotes a residue index. For each residue $r$, the subsequence $nM^{r+Jl}$, $l\ge0$, is a sequence of the form $n_*B^l$ with base $nM^r\in4\N$, and the maps of \cref{ch26:thm:full-M-ladder} on it are those of \cref{ch26:cor:common-ladder-family}.

On every such residue-class subsequence, \cref{ch26:thm:actual-observable-paths}, applied through \cref{ch26:thm:finite-ceiling-matching}, yields the convergence of the energy and loop paths and the comparison of two admissible approximations. By \cref{ch26:thm:full-M-ladder}, the limiting measure is the same $\lambda_{L,\gamma,[n]_M}$ for every residue. The continuum path map is Borel: its energy coordinates at fixed times are Borel by \cref{ch26:thm:energy-compact-containment}, its Wilson-loop coordinates are Borel by \cref{ch26:thm:wilson-borel-space}, its paths are continuous, and the Borel $\sigma$-algebra of the uniform path space is generated by the evaluations at a countable dense set of times. Hence the limiting path law is the same for every residue. For a bounded continuous path test, the expectations converge along each of the finitely many residue classes, and taking the largest of the finitely many thresholds proves the convergence along the whole sequence. The same finite maximum proves the comparison of two admissible approximations.

For the Sobolev assertion, the general part of \cref{ch26:thm:sobolev-image-limit} applies directly to the interlaced maps, since \cref{ch26:thm:full-M-ladder} gives the tightness of the energies of the image trajectories at every positive time and the convergence of all joint laws of determining coordinates. Alternatively, the Sobolev limit along each residue class is the same Borel image $(i^{1,2})_\#\lambda_{L,\gamma,[n]_M}$, and the finite maximum argument above applies to every bounded continuous test for $\mathcal T_{1,2}$. \Cref{ch26:lem:sobolev-positive-time-energy} identifies the finite joint vectors of energies and Wilson loops of the image trajectories.

Finally, the limiting measure equals, for example, the measure along the sequence $n(M^{J+1})^l$ used in the proof of \cref{ch26:thm:full-M-ladder}. \Cref{ch26:thm:spatial-center-symmetry} for that sequence therefore gives the spatial and center invariance of this measure, and the selection rule is an identity for this measure. The proof uses only fixed couplings and finitely many values of $J$, so no uniformity in the coupling, in $\Gamma$, or in $J$ is involved.
\end{proof}

\section{Continuity and uniform convergence in the coupling}\label{ch26:sec:compact-coupling-addendum}

In this section, the coupling varies in a compact interval $I=[\gamma_-,\gamma_+]\subset(0,\infty)$, $\gamma_->0$. We show that the convergence statements for finite vectors of Wilson loops and for the image laws specified in \cref{ch26:thm:positive-coupling-uniform-UV} hold uniformly for $\gamma\in I$, with approximating maps that do not depend on $\gamma$, and that $\gamma\mapsto\lambda_{L,\gamma,[n]_M}$ is weakly continuous. The main point is the order of the choices: the parameters, the minimum coarse side, and the sequence $m(K)$ that determines the maps must be fixed before $\gamma\in I$ is chosen. To that end, we first prove, for each fixed number of constraints, that the probability that no element of the countable family of \cref{ch26:lem:energy-loop-dictionary} satisfies the constraints tends to zero uniformly in $\gamma\in I$. Only then do we choose $m(K)$.

Constants with a subscript $I$ may depend on both endpoints $\gamma_\pm$, on the coarse side, on $L,M,J,\Theta$, on the analytic radii, the exponents, and the moment orders, and on the stated lists of times and observables. They do not depend on $\gamma\in I$, on the depth of the hierarchy, or on the finer mesh; that is, they have the dependence described in item (7) of \cref{ch01:conv:constants}, with the additional dependence on $I$. Lattice paths are admissible approximations as in \cref{ch26:sec:properties-setting}; they and their swept areas do not depend on $\gamma$. The first of two lemmas restates the deterministic comparison of \cref{ch26:thm:bounded-input-energy-loop-stability} at finitely many observation times.

\begin{lemma}\label{ch26:lem:bounded-input-energy-comparison}
Fix $L,T_0,R>0$, $1/2<\alpha<2/3$, $0<\tau\le T<\infty$, and a finite list $(\ell_{h,a},\chi_h,t_h)$ of closed lattice paths, characters, and times $t_h\in[\tau,T]$, where the paths have physical lengths bounded by fixed numbers. For $n=L/a\in\N$ set
\[
 W_h^{\mathrm{lat}}(U)=\chi_h\bigl(\Hol_{\ell_{h,a}}\Flowlat n_{t_h}U\bigr).
\]
Consider two flow data $(x_a,y_a)$ and $(x'_a,y'_a)$ on the same lattice and in the same gauge, of initial configurations $U$ and $U'$, with norms on $[0,T_0]$ at most $R$, and set $d_a=\Xnorm\alpha a(x_a-x'_a)+\Ynorm\alpha a(y_a-y'_a)$, where both norms include their difference components. There are $a_*>0$, $d_*>0$, and $C_R<\infty$, depending only on the displayed deterministic data, such that $d_a\le d_*$ and $a\le a_*$ imply
\[
 \sup_{\tau\le t\le T}\bigl\lvert\mathsf E_a(\Flowlat n_tU)-\mathsf E_a(\Flowlat n_tU')\bigr\rvert+\max_h\bigl\lvert W^{\mathrm{lat}}_h(U)-W^{\mathrm{lat}}_h(U')\bigr\rvert\le C_Rd_a,
\]
and each of these energies is at most $C_R$ on $[\tau,T]$. The constants do not depend on the coupling, the law, the cutoff, the depth of the hierarchy, the index of a finite-scale reconstruction, or the derivatives of its arrays. For a fixed finite-scale reconstruction, interpolated by the cardinal interpolation of \cref{ch13:lem:cardinal-columns}, the joint vector of lattice energies and flowed lattice Wilson loops converges, uniformly over the bounded set of its arrays on the coarse mesh, to the corresponding vector of the continuum flow from the interpolated field, for admissible approximations.
\end{lemma}

\begin{proof}
We work in the common gauge in which $d_a$ is measured and apply \cref{ch26:thm:bounded-input-energy-loop-stability} with the window $[\tau,T]$ and the given length bounds. After enlarging the constant, the supremum over time in that theorem bounds the discrepancy of each loop at its own time $t_h$, as well as the energy discrepancy, and its bound on the individual energies gives the bound $C_R$. We take $d_*$ below the threshold for the discrepancy in \cref{ch22:lem:bounded-input-continuation}. These are deterministic results with no restriction on the coupling. For the bounded set of coarse arrays, the uniform consistency of the joint energy and loop paths in \cref{ch26:lem:fixed-prefix-energy-paths} implies the stated consistency of the finite vector. Only this consistency constant may depend on the derivatives of the arrays of the fixed finite-scale reconstruction.
\end{proof}

For the second lemma, fix a coarse side $n$ and write $a_q=(L/n)B^{-q}$. Under $\nu_{nB^k,n,\gamma}$, let $\widehat\theta_q$ be the link logarithms of the field reconstructed at scale $q$ by the reconstruction maps (\cref{ch12:thm:representative-prefixes}), and let $f_q=I_{a_q\to0}(\widehat\theta_q/a_q)$ be its cardinal interpolation to a smooth one-form on $\Torus$ (\cref{ch13:lem:cardinal-columns}). We write $X^{[q]}$ for the continuum trajectory started at $f_q$, and $d_{k,q}$ for the norm of the difference between the flow data of the fields reconstructed at scales $k$ and $q$, computed on the lattice of mesh $a_k$, as in \cref{ch25:lem:finite-ceiling-finite-mesh-estimates}.

\begin{lemma}\label{ch26:lem:compact-coupling-smooth-prefix-approximation}
Fix $L>0$, $I=[\gamma_-,\gamma_+]\subset(0,\infty)$, $\Gamma\ge\gamma_+$, the parameters of \cref{ch20:thm:finite-ceiling-parameters}, and a coarse side $n$ above the common threshold of \cref{ch25:lem:finite-ceiling-finite-mesh-estimates}. Fix a finite list of energies at positive times and of admissible approximations of loops with characters and positive times. Under $\nu_{nB^k,n,\gamma}$, let $Z_{k,\gamma}$ be the joint vector of lattice energies and flowed lattice Wilson loops, and let $Z^{[q]}_{k,\gamma}$ be the joint vector of continuum energies and Wilson loops of $X^{[q]}$, computed on the same sample. Then
\begin{equation}\label{ch26:eq:compact-coupling-smooth-prefix-error}
 \lim_{q\to\infty}\limsup_{k\to\infty}\sup_{\gamma\in I}\E_{\nu_{nB^k,n,\gamma}}\min\bigl(1,\abs{Z_{k,\gamma}-Z^{[q]}_{k,\gamma}}\bigr)=0.
\end{equation}
For each fixed $q$, the laws of $Z^{[q]}_{k,\gamma}$ converge as $k\to\infty$, uniformly in $\gamma\in I$, to laws that depend continuously on $\gamma$ and have a common compact support. For each fixed $t>0$, the tails of the lattice energy at time $t$ under $\nu_{nB^k,n,\gamma}$ are uniform over $\gamma\in I$ and over all cutoffs.
\end{lemma}

\begin{proof}
The coarse side satisfies $n\ge n_I\ge n_\Gamma$. By \cref{ch20:thm:finite-ceiling-parameters}, all structural, image, product, and coupling conditions of \cref{ch12:thm:fixed-resolution-cutoff} hold for every $\gamma\in I$. For fixed $q$, the array on the coarse mesh lies in a fixed compact set, and the continuum vector is a continuous function of this array by \cref{ch21:thm:continuum-atlas}. The assertion about the laws at fixed $q$, including the continuity in $\gamma$ and the compact support, then follows from \cref{ch12:lem:finite-ceiling-compact-prefixes}.

Let $\rho_I(R)$ be the tail of the norm of the flow data in \eqref{ch25:eq:finite-ceiling-radius-tightness}, and let $d_*(R+1)$ be the threshold for the discrepancy in \cref{ch26:lem:bounded-input-energy-comparison} at the radius $R+1$. Fix $0<\delta\le\min\{1,d_*(R+1)\}$. On the event that the flow data of the full field have norm at most $R$ and $d_{k,q}\le\delta$, the flow data of the full field and of the field reconstructed at scale $q$ both have norm at most $R+1$, and the hypotheses of \cref{ch26:lem:bounded-input-energy-comparison} hold for all sufficiently small meshes. Applying that lemma, followed by its consistency statement for the fixed scale $q$, we obtain
\[
 \abs{Z_{k,\gamma}-Z^{[q]}_{k,\gamma}}\le C_R\delta+\omega_q(a_k),\qquad\omega_q(a_k)\longrightarrow0,
\]
uniformly over the bounded set of coarse arrays and over $\gamma$; the mesh threshold for the first comparison does not depend on $q$. This implies that the expectation in \eqref{ch26:eq:compact-coupling-smooth-prefix-error} is at most
\[
 \rho_I(R)+\sup_{\gamma\in I}\nu_{nB^k,n,\gamma}\{d_{k,q}>\delta\}+C_R\delta+\omega_q(a_k).
\]
With $R$ and $\delta$ fixed, we first take the limit superior in $k$ at fixed $q$, then let $q\to\infty$ using \eqref{ch25:eq:finite-ceiling-compact-tail}, then let $\delta\to0$, and finally let $R\to\infty$. This proves \eqref{ch26:eq:compact-coupling-smooth-prefix-error}. The energy tails follow from the uniform tail $\rho_I(R)$ and the deterministic bound on the energy for flow data of norm at most $R$ in \cref{ch26:lem:bounded-input-energy-comparison}. The finitely many coarse cutoffs below the mesh threshold are included by the bound $\mathsf E_a\le48N^3/a$, which holds because $0\le q(U_p)\le2$ for every plaquette and there are $3N^3$ positive plaquettes. This yields the supremum over all cutoffs.
\end{proof}

\begin{theorem}\label{ch26:thm:positive-coupling-uniform-UV}
Fix $L>0$, an odd integer $M\ge3$, and $I=[\gamma_-,\gamma_+]\subset(0,\infty)$ with $\gamma_->0$. Choose $\Gamma\ge\gamma_+$ and the parameters of \cref{ch20:thm:finite-ceiling-parameters}. There is a minimum coarse side $n_I$ such that, on every sequence $N_K=n_*B^K$ with $n_*\in4\N$, after a finite shift of the base, common to all $\gamma\in I$, if $n_*<n_I$, the following statements hold, with $\lambda_\gamma=\lambda_{L,\gamma,[n_*]_M}$.
\begin{enumerate}
\item For every fixed finite vector of flowed lattice Wilson loops on admissible approximations, the laws under $\mu_{N_K,\gamma}$ converge to the corresponding law under $\lambda_\gamma$ in the bounded-Lipschitz distance, uniformly for $\gamma\in I$. The complex source functionals and each of their fixed derivatives converge uniformly for $\gamma\in I$ and $z$ in each fixed finite ball.
\item There are Borel maps $\pi_K$ on the full configuration spaces, invariant under periodic lattice gauge transformations and independent of $\gamma$ and of any coarse side chosen afterwards, such that for each fixed $j$ and $t>0$,
\[
 \sup_{\gamma\in I}\E_{\mu_{N_K,\gamma}}\bigl\lvert w_j(\pi_K)-W^{\mathrm{lat}}_{K,j}\bigr\rvert\longrightarrow0,\qquad
 \lim_{R\to\infty}\sup_{K\ge0,\,\gamma\in I}\mu_{N_K,\gamma}\{E_L(\pi_K(t))>R\}=0.
\]
For every further fixed finite vector $\mathscr W$ of Wilson loops on admissible approximations, with lattice counterpart $\mathscr W^{\mathrm{lat}}_K$, and every bounded continuous test $f$ of that vector,
\[
 \sup_{\gamma\in I}\E_{\mu_{N_K,\gamma}}\bigl\lvert f(\mathscr W(\pi_K))-f(\mathscr W^{\mathrm{lat}}_K)\bigr\rvert\longrightarrow0.
\]
The same statements on determining coordinates and energy tails hold uniformly in $\gamma\in I$ under every fixed conditioned measure $\nu_{N_K,n_r,\gamma}$ with $n_r=n_*B^r\ge n_I$.
\item For every bounded $\WilsonTopology$-continuous function $F$ on $\OrbitSpace$,
\[
 \sup_{\gamma\in I}\bigl\lvert\E_{\mu_{N_K,\gamma}}F(\pi_K)-\lambda_\gamma(F)\bigr\rvert\longrightarrow0.
\]
The convergence is also uniform in the bounded-Lipschitz distance of $(\OrbitSpace,\CoordMetric)$. The image laws and the limiting measures have common compact containment in the Wilson topology and in $\CoordMetric$.
\item The map $\gamma\mapsto\lambda_\gamma$ is weakly continuous on $I$ for both topologies, and the law of every fixed finite vector of Wilson loops and its source functional depend continuously on $\gamma$. These statements hold on all of $(0,\infty)$, by covering it with compact intervals.
\end{enumerate}
The same conclusions under the Wilson measures hold along the full sequence $N_k=n_*M^k$. The parameters, $n_I$, and the sequence $m(K)$ defining the maps are fixed before $\gamma\in I$ is chosen; the constants may depend on $I$ and on the sequence.
\end{theorem}

\begin{remark}\label{ch26:rem:compact-coupling-scope}
The constants may diverge as $\gamma_-\to0$ or $\gamma_+\to\infty$, and no rate of convergence is asserted. The uniformity concerns each fixed finite list and each fixed bounded test; it is not asserted for the path laws of \cref{ch26:thm:actual-observable-paths}, for the Sobolev laws of \cref{ch26:thm:sobolev-image-limit}, or for the energy laws of the image trajectories, whose convergence at each fixed $\gamma$ follows from \cref{ch26:thm:sobolev-image-limit}. The maps chosen for two overlapping intervals may differ, but their limiting measures agree on the overlap, since these are determined by the joint laws of Wilson loops. Finally, if $I\subset(0,\gamma_0]$ for the coupling bound $\gamma_0\le1$ of \cref{ch20:thm:common-parameters}, one may take $\Gamma=\gamma_0$; by the clause of \cref{ch20:thm:finite-ceiling-parameters} that retains a prescribed $J$, the parameter tuple of \cref{ch20:thm:common-parameters} can then be kept, with one common enlargement of the minimum coarse side.
\end{remark}

\begin{proof}[Proof of \cref{ch26:thm:positive-coupling-uniform-UV}]
The proof has six steps. We fix the parameters and $n_I$, and then prove uniform convergence of finite vectors of Wilson loops. Next, we prove that the failure probability at each fixed level tends to zero uniformly, choose the maps by a diagonal argument, and treat the early cutoffs. Finally, we deduce the convergence of the image laws, the continuity in $\gamma$, and the statement along the full sequence.

\paragraph{Step 1: parameters.}
\Cref{ch20:thm:finite-ceiling-parameters} gives the common parameter tuple. We fix the horizon $T_0=L^2$ and the exponents of the norms of the flow data before any list of observables is chosen. All later lists use this horizon; their positive waiting times and later horizons affect the deterministic flow constants and the mesh thresholds, but not the minimum coarse side. Let $t_*>0$ be so small that the finitely many smallness conditions of \cref{ch25:lem:finite-ceiling-finite-mesh-estimates} on the largest effective coupling $t_1=(\gamma/(Mn))^{1/2}$ hold whenever $t_1\le t_*$, and take $n_I\ge\max(n_\Gamma,\gamma_+/(Mt_*^2))$, rounded up to an element of $4\N$; then $t_1\le t_*$ for all $\gamma\in I$ and $n\ge n_I$. All other conditions are already included in $n_\Gamma$. No local constant is chosen using $n_I$ or a later failure-probability constant, and every coarse side $n\ge n_I$ in the sequence is allowed with the same tuple.

\paragraph{Step 2: finite vectors of Wilson loops.}
At a fixed coarse side, the Wilson loops lie in a fixed compact box, since each is bounded by the dimension of its representation. By \cref{ch26:lem:compact-coupling-smooth-prefix-approximation}, the approximation errors are uniformly small, and for fixed $q$ the approximating laws converge uniformly and depend continuously on $\gamma$. For a test function $f$ with $\max(\norm f_\infty,\Lip f)\le1$, that is, with bounded-Lipschitz norm at most one, the triangle inequality between two cutoffs shows that the expectations under the conditioned measures form a Cauchy sequence uniformly in $\gamma\in I$; passing to a common finer cutoff, we find that the same holds for the limiting approximating laws at two indices $q,q'$. The probability measures on the compact box form a compact, hence complete, space for the bounded-Lipschitz distance. To see this, we partition the box into nested finite families of half-open cubes with diameters tending to zero, assigning the outer boundary to the last cells. From any sequence of laws, we extract by a diagonal argument a subsequence along which the mass of every cell converges. The limiting weights are consistent under refinement and sum to one. We subdivide $[0,1]$ into nested intervals with these lengths, so that the intervals of the children partition that of the parent. Apart from the countably many endpoints of these intervals, each point of $[0,1]$ selects a nested chain of cells, whose closures determine one point of the box. This map is measurable as a limit of step functions, and its image of Lebesgue measure is a probability measure on the box. At each level of the partition, the integral of a test with bounded-Lipschitz norm at most one against either the laws of the subsequence or this law differs from the corresponding weighted sum of values at fixed representatives of the cells by at most the largest cell diameter. Since the cell masses converge, the subsequence converges to this law in the bounded-Lipschitz distance. Hence for each coarse index $r$, the laws of the vector under the conditioned measures have a unique limit $P^r_\gamma$, and the convergence is uniform on $I$. The same approximation shows that $P^r_\gamma$ is continuous in $\gamma$, as a uniform limit of the continuous laws at fixed $q$. The limits for different finite lists are compatible, since the laws at each cutoff are.

We write $n_r=n_*B^r$ and $\nu_{K\mid r,\gamma}=\nu_{N_K,n_r,\gamma}$. For $u\ge n_\Gamma$, the right side of \eqref{ch20:eq:finite-ceiling-absorbed} is nondecreasing in $\gamma\in(0,\Gamma]$, since $Mu/\gamma\ge Mn_\Gamma/\Gamma>1$. Let $F_\Gamma(u)$ denote its value at $\gamma=\Gamma$. By \cref{ch20:thm:finite-ceiling-payment}, we have
\[
 \sup_{K\ge r,\,\gamma\in I}\mu_{N_K,\gamma}(S^c_{N_K,n_r,\gamma})\le F_\Gamma(n_r),\qquad F_\Gamma(n_r)\longrightarrow0\quad(r\to\infty).
\]
By \eqref{ch26:eq:conditioning-inequality}, at each cutoff, the expectation of a test with bounded-Lipschitz norm at most one under the Wilson measure differs from that under the conditioned measure by at most $2F_\Gamma(n_r)$. Taking the uniform limit in $K$ at fixed $r$, and then letting $r\to\infty$, we obtain uniform convergence of the vector laws under the Wilson measures. By \cref{ch26:thm:finite-ceiling-tier-one,ch26:thm:matched-paths}, their pointwise limit is the law of the vector under $\lambda_\gamma$. The continuity in $\gamma$ follows from the continuity of the conditioned limits and the same uniform error. For the source functionals, since the coordinates are bounded, the exponentials and their fixed derivatives in $z$ are uniformly bounded and uniformly continuous on a fixed complex ball; a finite net of the ball gives the stated uniformity. In particular, fixed moments and cumulants converge uniformly and depend continuously on $\gamma$. On a common small ball of sources, the logarithm with value zero at the origin is defined, since $\abs{Z(z)-1}\le e^{D\sum_h\abs{z_h}}-1<1/2$ there, where $D$ bounds the dimensions of the representations. The uniform convergence of the fixed derivatives then implies the convergence of the derivatives of the logarithms of the source functionals at the origin, with no additional nonvanishing hypothesis.

The tails of the lattice energy under the Wilson measures are also uniform. At fixed $r$, the conditioned tail is uniform by \cref{ch26:lem:compact-coupling-smooth-prefix-approximation}, and by \eqref{ch26:eq:conditioning-inequality}, the Wilson probability of a tail event is at most its conditioned probability plus $F_\Gamma(n_r)$. We take first the limits in the cutoff and in the size of the tail at fixed $r$, and then let $r\to\infty$. The finitely many earlier cutoffs are included by the bound $\mathsf E_a\le48N^3/a$.

\paragraph{Step 3: uniform feasibility at a fixed level.}
Let $(X_b)_{b\ge1}$ be the countable family of continuum trajectories of \cref{ch26:lem:energy-loop-dictionary}, started at the trigonometric polynomials with rational coefficients, with $X_1=0$; it does not depend on $\gamma$. Set $s_i=L^22^{-i}$ and $\epsilon_m=2^{-m}$, and let $\pi_{K,m}(U)$ be the first $X_b$ that satisfies
\begin{equation}\label{ch26:eq:finite-ceiling-uniform-feasibility}
 \begin{split}
 \bigl\lvert w_j(X_b)-W^{\mathrm{lat}}_{K,j}(U)\bigr\rvert&<\epsilon_m\qquad(j\le m),\\
 E_L(X_b(s_i))&<\mathsf E_{a_K}(\Flowlat{N_K}_{s_i}U)+\epsilon_m\qquad(i\le m),
 \end{split}
\end{equation}
and the zero trajectory if there is no such $b$; this is the construction of \cref{ch26:thm:energy-constrained-matching}. We say that level $m$ fails at $U$ if no $b$ satisfies \eqref{ch26:eq:finite-ceiling-uniform-feasibility}.

Fix $m$, a coarse index $r$ with $n_r\ge n_I$, and $\eta>0$. By \cref{ch26:lem:compact-coupling-smooth-prefix-approximation}, applied to the $m$ determining coordinates and the $m$ energies in \eqref{ch26:eq:finite-ceiling-uniform-feasibility}, there exists a fixed $q$ such that, for all sufficiently large $K$ and uniformly in $\gamma\in I$, the lattice vector differs from the continuum vector of $X^{[q]}$ on the same sample by less than $\epsilon_m/4$ with conditioned probability at least $1-\eta$. To deduce this from the truncated expectation in \eqref{ch26:eq:compact-coupling-smooth-prefix-error}, we apply Markov's inequality with the threshold $\min(1,\epsilon_m/4)$ and make that expectation smaller than $\eta\min(1,\epsilon_m/4)$. By \cref{ch26:lem:energy-loop-dictionary}, for every realization of $X^{[q]}$, there exists an element of the countable family whose joint vector differs from that of $X^{[q]}$ by less than $\epsilon_m/4$. Then the strict inequalities \eqref{ch26:eq:finite-ceiling-uniform-feasibility} hold, since every loop error is less than $\epsilon_m/2$ and every energy of the family element is less than the lattice energy plus $\epsilon_m/2$. Thus the conditioned probability that level $m$ fails is at most $\eta$, uniformly in $\gamma\in I$. No measurable choice of the approximating element is needed, since its existence places the configuration in the countable union of the sets where \eqref{ch26:eq:finite-ceiling-uniform-feasibility} holds. This proves uniform feasibility at each fixed level directly, without a limiting initial potential and without using the compactness of $I$ to make a pointwise statement uniform.

For the failure event under the Wilson measure, \eqref{ch26:eq:conditioning-inequality} bounds the limit superior in $K$ by $F_\Gamma(n_r)$ for every fixed $r$ with $n_r\ge n_I$, uniformly in $\gamma\in I$. Letting $r\to\infty$ after this limit, we find that the Wilson probability that level $m$ fails also tends to zero uniformly. For each $K$ and $m$, the conditions in \eqref{ch26:eq:finite-ceiling-uniform-feasibility} are strict inequalities between continuous gauge-invariant functions of the configuration. Therefore the events that a given $b$ is the first to satisfy them, and the failure event, are Borel, and $\pi_{K,m}$ is Borel and invariant under periodic lattice gauge transformations. The conditions do not involve $\gamma$.

\paragraph{Step 4: the diagonal choice.}
We enumerate the coarse indices $r$ with $n_r\ge n_I$ as $r(1),r(2),\dots$. By Step~3, we can choose increasing integers $K_m\ge\max(m,r(1),\dots,r(m))$ such that for every $K\ge K_m$ the probability that level $m$ fails is at most $2^{-m}$, uniformly in $\gamma\in I$, under the Wilson measure and under each of the first $m$ conditioned measures. Set $m(K)=\max\{m:K_m\le K\}$, or $m(K)=0$ if this set is empty, and $\pi_K=\pi_{K,m(K)}$. When level $m(K)$ does not fail, the error of each coordinate $w_j$ with $j\le m(K)$ is less than $2^{-m(K)}$; when it fails, the error is at most two. Thus each fixed coordinate has error in $L^1$ at most $3\cdot2^{-m(K)}$, uniformly in $\gamma\in I$, under the Wilson measure and eventually under each fixed conditioned measure. On every configuration and for $i\le m(K)$, we have
\begin{equation}\label{ch26:eq:finite-ceiling-matching-energy}
 E_L(\pi_K(s_i))\le\mathsf E_{a_K}(\Flowlat{N_K}_{s_i}U)+2^{-m(K)},
\end{equation}
since on failure the output is the zero trajectory, whose energy is zero. Combined with the uniform tails of the lattice energies from Step~2, this yields uniform tails of the energies of the image trajectories for all sufficiently large $K$. By the monotonicity of the continuum energy along the flow, these tails hold at every $t>0$.

\paragraph{Step 5: the early cutoffs.}
It remains to include the finitely many cutoffs below this threshold, uniformly in $\gamma$; the finiteness of the energy of each image trajectory, pointwise in $\gamma$, would not suffice. On a fixed finite link space, the densities of the Wilson measures with respect to Haar measure are positive and continuous on the product of the compact link space with $I$, hence bounded above and below by positive constants. For a fixed conditioned measure, the small-field event contains one open neighborhood of the identity configuration for all $\gamma\in I$. Indeed, its finitely many conditions on charts, constraint Jacobians, and fluctuation variables hold with strict margins at the identity, and the normalized fluctuation variables are continuous near the identity and vanish there. Further, every cutoff radius $A_{\mathrm w}\log(1/t_k)$ has a positive minimum over $I$ because $t_k\le t_*<1$. We shrink one neighborhood $O$ so that it satisfies all these finitely many conditions. Then $\mu_{N_K,\gamma}(S_{N_K,n_r,\gamma})\ge c\,H_{N_K}(O)>0$ uniformly in $\gamma\in I$, and the densities of the conditioned measures are bounded above by $C_{K,r,I}$ times Haar measure. For each configuration, $\pi_K(U)$ is an element of the countable family or the zero trajectory, and has finite energy. Its tail under Haar measure tends to zero by continuity from above, and the domination by Haar measure makes this convergence uniform in $\gamma$. Hence the finitely many early cutoffs can be included, and the energy tails hold with the supremum over all cutoffs, without assuming a deterministic bound on the energies of all elements of the countable family.

\paragraph{Step 6: convergence of the image laws, continuity, and the full sequence.}
By \cref{ch26:thm:energy-compact-containment}, the image laws under the Wilson measures have common compact containment. At each fixed $\gamma$, the coordinate errors and the convergence of finite vectors identify every subsequential limit of the image laws with $\lambda_\gamma$, by the determination of probabilities in \cref{ch26:thm:wilson-borel-space,ch26:thm:orbit-limit}. The image laws therefore converge to $\lambda_\gamma$. Fix $\eta>0$ and choose a common compact set $\mathcal K(R)$ of \cref{ch26:thm:energy-compact-containment} with $(\pi_K)_\#\mu_{N_K,\gamma}(\mathcal K(R))\ge1-\eta$ for all $K\ge0$ and $\gamma\in I$. This set is $\CoordMetric$-compact and hence closed. The closed-set inequality in the portmanteau theorem therefore gives
\[
 \lambda_\gamma(\mathcal K(R))
 \ge\limsup_{K\to\infty}(\pi_K)_\#\mu_{N_K,\gamma}(\mathcal K(R))
 \ge1-\eta,\qquad \gamma\in I.
\]
Thus the family of limits has the same compact containment.

Let $C$ be a common compact set whose complement has probability at most $\eta$ under all image laws and all limits. On $C$, the Wilson topology and the $\CoordMetric$ topology agree. By \cref{ch26:lem:compact-wilson-cylinder}, a bounded Wilson-continuous $F$ with $\abs F\le D$ is approximated within $\delta$ on $C$ by $G(w_1,\dots,w_b)$, with $G$ continuous on $[-1,1]^b$ and $\abs G\le D$. Using the coordinate errors and the uniform continuity of $G$, we compare the expectation of $G$ on the image with its expectation on the lattice coordinates, uniformly in $\gamma$, and the latter converges uniformly by Step~2. The two complements of $C$ contribute at most $4D\eta$. Therefore
\[
 \limsup_{K\to\infty}\sup_{\gamma\in I}\bigl\lvert\E_{\mu_{N_K,\gamma}}F(\pi_K)-\lambda_\gamma(F)\bigr\rvert\le2\delta+4D\eta,
\]
and we let $\delta,\eta\to0$. For the class of functions with bounded-Lipschitz norm at most one for $\CoordMetric$, the restrictions to $C$ have a finite uniform net. To construct it, we take a finite fine net of $C$, round the values of each test at its points, and choose one test realizing each rounded list of values. The Lipschitz bound controls the error between net points. The uniform convergence for these finitely many tests and the common bound on the complements give uniform convergence in the bounded-Lipschitz distance.

For a further fixed finite vector $\mathscr W$ and a bounded continuous test $f$, the function $h=f\circ\mathscr W$ is bounded and Wilson-continuous; let $G$ be its approximation on $C$ as above, and write $p_bX=(w_j(X))_{j\le b}$ and $\mathbf W^{\mathrm{lat}}_{K,b}=(W^{\mathrm{lat}}_{K,j})_{j\le b}$. Then
\[
 \begin{split}
 \bigl\lvert f(\mathscr W(\pi_K))-f(\mathscr W^{\mathrm{lat}}_K)\bigr\rvert
 \le{}&\bigl\lvert h(\pi_K)-G(p_b\pi_K)\bigr\rvert
 +\bigl\lvert G(p_b\pi_K)-G(\mathbf W^{\mathrm{lat}}_{K,b})\bigr\rvert\\
 &+\bigl\lvert G(\mathbf W^{\mathrm{lat}}_{K,b})-f(\mathscr W^{\mathrm{lat}}_K)\bigr\rvert.
 \end{split}
\]
The expectation of the first term is at most $\delta+2D\eta$, and that of the second tends to zero uniformly by the coordinate errors. The last term is a bounded continuous test of the single joint lattice vector consisting of the determining coordinates and $\mathscr W^{\mathrm{lat}}_K$. By Step~2, its expectation converges uniformly to $\E_{\lambda_\gamma}\abs{G\circ p_b-h}\le\delta+2D\eta$. This proves the statement for further vectors without combining separately given marginals. For complex tests, we apply the argument to the real and imaginary parts.

At each fixed $N$, the density $Z_{N,\gamma}^{-1}\exp(-4N\gamma^{-1}\sum_pq(U_p))$ of the Wilson measure is continuous in $L^1(H_N)$ as a function of $\gamma\in I$, since the numerator is bounded and jointly continuous and the normalizing constant is positive and continuous. Hence the finite measures are continuous in total variation. Since the maps $\pi_K$ do not depend on $\gamma$, the expectation of every bounded Borel function of $\pi_K$ is continuous in $\gamma$. Combined with the uniform convergence for bounded Wilson-continuous $F$, this proves the weak continuity of $\gamma\mapsto\lambda_\gamma$ for the Wilson topology. Since the identity map from the Wilson topology to $\CoordMetric$ is continuous, we also obtain weak continuity for $\CoordMetric$. Similarly, the uniform convergence of the finite vectors implies the continuity of their laws and source functionals. The measures $\lambda_\gamma$ do not depend on $I$, so continuity on every compact interval gives continuity on $(0,\infty)$.

In this paragraph, $r\in\{0,\dots,J-1\}$ denotes a residue index. For the full sequence $n_*M^k$, the statements above apply to the finitely many residue bases $n_*M^r$, $0\le r<J$, with one common shift of the base. By \cref{ch26:thm:full-M-ladder}, their pointwise limits are the same $\lambda_\gamma$, and the maximum of finitely many uniform errors tends to zero. Let $m_r(l)$ be the diagonal sequences of the finitely many residue classes. On the full sequence, the maps are defined by \eqref{ch26:eq:finite-ceiling-uniform-feasibility} at the level $m(k)=\min_{0\le r<J}m_r(\lfloor k/J\rfloor)$, which is a nondecreasing sequence tending to infinity. A configuration that does not fail at some level does not fail at any lower level, since there are fewer conditions with larger tolerances. Hence the failure probabilities at level $m(k)$ are bounded by those of the residue classes, and all estimates on the coordinate errors and the energies persist. The finitely many initial zero outputs affect no limit and no tail.
\end{proof}

\begin{corollary}\label{ch26:cor:continuous-torus-side}
Fix a physical coupling $c=g_3^2>0$, an odd integer $M\ge3$, and an equivalence class $[n]_M$, and identify $\OrbitSpace$ with $\mathcal X_1$ by $D_L^{-1}$. Then the map
\[
 L\longmapsto(D_L^{-1})_\#\lambda_{L,cL,[n]_M}=\lambda_{1,cL,[n]_M}
\]
is weakly continuous on $(0,\infty)$ for both topologies on $\mathcal X_1$. On each compact interval of side lengths in $(0,\infty)$, the limits of the dilated finite vectors of flowed lattice Wilson loops, and the convergence of the laws of the common maps, are uniform in $L$. The same holds jointly in $(c,L)$ on compact rectangles in $(0,\infty)^2$, after transporting tests and times by dilation.
\end{corollary}

\begin{proof}
The notation $c$ is local to this corollary. The displayed identity is \eqref{ch26:eq:dilated-orbit-law}, and the identities of \cref{ch26:thm:exact-L-dilation} at a finite cutoff include the measure, the lattice time, and the ordered lattice paths. A compact rectangle of pairs $(c,L)$ is mapped by $(c,L)\mapsto cL$ onto a compact interval of couplings on the unit torus. We apply \cref{ch26:thm:positive-coupling-uniform-UV} on that interval and compose the continuous functions $\gamma\mapsto\lambda_{1,\gamma,[n]_M}(F)$ with $(c,L)\mapsto cL$. We then transport the maps on the unit torus, which do not depend on the coupling, by $D_L$; their dimensionless errors and energy tails are exactly those on the unit torus. No uniformity as $L\to\infty$, or for physical observation windows that are not transported by dilation, is obtained.
\end{proof}

\section{Modified smoothing flows}\label{ch26:sec:bounded-quartic-flow-addendum}

The flowed Wilson loops are defined with the Wilson flow, the gradient flow of $\sum_pq(U_p)$ introduced by L\"uscher \cite{Luscher2010WilsonFlow}. We now show that the limits do not change when the flow is replaced by the gradient flow of a modified plaquette function, within a bounded family. For $c\ge0$ and $a=L/N$, let
\[
 \mathcal A_c(U)=\sum_{p\in\Faces N}\bigl\{q(U_p)+c\,q(U_p)^2\bigr\},\qquad
 \Flowlat{N,c}_t=\Phi^{\mathcal A_c}_{4t/a^2},
\]
where $\Phi^{\mathcal A_c}$ is the flow of the vector field $-\nabla\mathcal A_c$ for the product bi-invariant metric, as in \cref{ch21:chapter} (see \cref{ch21:lem:quartic-plaquette-force}). In particular, $\Flowlat{N,0}_t=\Flowlat N_t$. Since the vector field is smooth on the compact configuration space, the flow exists for all times, and it commutes with lattice gauge transformations because $\mathcal A_c$ is gauge invariant and the metric is invariant. Only the smoothing changes: the measure $\mu_{N,\gamma}$, the block averaging map, and all conditional kernels are unchanged. Near the identity, $q(U_p)^2$ is quartic in the plaquette logarithm, and in the damped gauge the modification adds to the equation of the flow only terms of degree at least three in the field (\cref{ch21:lem:quartic-plaquette-force}).

In this section and the next we use the setting of \cref{ch26:thm:tier-one}: the parameters, the order of the quantifiers, and the sequence $N_K=n_*B^K$ are those of that theorem, so the coupling is fixed in $(0,1]$, and $\OrbitLaw$ denotes the corresponding continuum measure. We define the integer $r_0$ of \cref{ch26:sec:properties-setting} for these parameters, enlarged if necessary so that the conditioned estimates used below hold for all $r\ge r_0$.

\begin{theorem}\label{ch26:thm:bounded-quartic-flow-universality}
Work in the setting of \cref{ch26:thm:tier-one}, and fix $0\le C_0<\infty$. Under the Wilson measure $\mu_{N_K,\gamma}$ let $U_K^c(t)=\Flowlat{N_K,c}_tU$. For loops $\ell_i$ with admissible approximations $(\ell_{i,K})_K$, characters $\chi_i$, and times $t_i>0$, $1\le i\le m$, set
\[
 W^c_{K,i}=\chi_i\bigl(\Hol_{\ell_{i,K}}U^c_K(t_i)\bigr).
\]
Then
\begin{equation}\label{ch26:eq:alternative-original-comparison}
 \lim_{K\to\infty}\E_{\mu_{N_K,\gamma}}\sup_{0\le c\le C_0}\max_i\bigl\lvert W^c_{K,i}-W^0_{K,i}\bigr\rvert=0.
\end{equation}
Consequently, the laws of $(W^c_{K,i})_i$ converge to the joint law of $(W_{\ell_i,\chi_i,t_i})_i$ under $\OrbitLaw$, uniformly in $c\in[0,C_0]$ in the bounded-Lipschitz distance. For every finite $Z$, the complex source functionals $\E_{\mu_{N_K,\gamma}}\exp(\sum_iz_iW^c_{K,i})$ converge uniformly on $[0,C_0]\times\{z:\sum_i\abs{z_i}\le Z\}$ to the limit of those of the Wilson flow. In particular, these conclusions hold for every bounded sequence $c=c_K\ge0$.

The maps $\pi_K$ of \cref{ch26:thm:tier-one} can be used for every $c$. Their compact containment, their convergence in both topologies, their limit, and the tightness of their energies over all $K$ are unchanged, and for the normalized fundamental coordinates $W^c_{K,j}=(1/2)\tr\Hol_{\ell_{j,K}}U^c_K(t_j)$ of the determining family,
\begin{equation}\label{ch26:eq:alternative-orbit-fidelity}
 \lim_{K\to\infty}\E_{\mu_{N_K,\gamma}}\sup_{0\le c\le C_0}\bigl\lvert w_j(\pi_K)-W^c_{K,j}\bigr\rvert=0\qquad(j\ge1).
\end{equation}
Every finite vector of Wilson loops for the modified flows converges jointly to the corresponding vector under $\OrbitLaw$, for every choice of admissible approximations.

The number $C_0$ is chosen after the parameters and the coupling, and neither the parameter tuple nor the minimum side is changed. Deterministic mesh thresholds may depend on $C_0$ and on the bounds on the flow data; convergence moduli may in addition depend on $\gamma$, on the coarse side, and on the observables, as in item (7) of \cref{ch01:conv:constants}. No uniformity as $\gamma\to0$ or $C_0\to\infty$ is asserted.
\end{theorem}

\begin{proof}
If the list of loops is empty, there is nothing to prove, so we assume it is not. We first prove \eqref{ch26:eq:alternative-original-comparison} under the conditioned measures, using the deterministic comparison of \cref{ch22:lem:alternative-uniform-handoff}, then remove the conditioning, and finally deduce the remaining assertions.

\paragraph{Step 1: conditioned measures.}
Fix $r\ge r_0$, write $u_r=n_*B^r$ and $\nu_{K\mid r}=\mu_{N_K,\gamma}(\,\cdot\mid S_{N_K,u_r,\gamma})$. In the joint realization of \cref{ch25:thm:finite-mesh-prefix-control}, with $U$-marginal $\nu_{K\mid r}$, the reconstructed field is gauge equivalent to $U$, and the norm $\mathsf R_{K\mid r}$ of its flow data is tight by \cref{ch25:thm:finite-mesh-prefix-control}. Since each flow $\Flowlat{N_K,c}$ commutes with gauge transformations, the Wilson loops of the flow of $U$ equal those of the flow of this representative, for every $c$, and the supremum of the discrepancies is gauge invariant.

Let $D=\max_i\chi_i(\Id)$ and
\[
 \Delta_K=\sup_{0\le c\le C_0}\max_i\bigl\lvert W^c_{K,i}-W^0_{K,i}\bigr\rvert\le2D.
\]
On each finite lattice, the smooth flow depends continuously on $c$ and on the initial configuration. This follows by subtracting the integral equations for two values of the parameters and applying the Lipschitz bound of the vector field on the compact configuration space. Hence the supremum over $c$ equals the supremum over a countable dense subset of $[0,C_0]$, and $\Delta_K$ is Borel. For fixed $R$, the early time interval of \cref{ch21:thm:common-enhancement-alternative-flow} for flow data of norm at most $R$ is deterministic, and the norm of the flow data on it is at most $\mathsf R_{K\mid r}$. The admissible approximations have a common bound on their lengths. Then \cref{ch22:lem:alternative-uniform-handoff}, which applies to any fixed finite set of characters, yields a deterministic $\omega_R(a)\to0$ such that
\[
 \E_{\nu_{K\mid r}}\Delta_K\le\omega_R(a_K)+2D\,\nu_{K\mid r}\{\mathsf R_{K\mid r}>R\}.
\]
We let $K\to\infty$ at fixed $r$, $R$, and $C_0$, and then $R\to\infty$. By \eqref{ch26:eq:properties-radius-tightness}, we conclude that $\E_{\nu_{K\mid r}}\Delta_K\to0$.

\paragraph{Step 2: the Wilson measure.}
At the same cutoff, by \cref{ch20:thm:literal-payment}, applied with the coupling bound one as in \cref{ch26:thm:tier-one}, we have $\mu_{N_K,\gamma}(S^c_{N_K,u_r,\gamma})\le F_\gamma(u_r)$ for all $K\ge r$, with $F_\gamma(u_r)\to0$ as $r\to\infty$ at fixed $\gamma>0$. The second inequality in \eqref{ch26:eq:conditioning-inequality} then implies that
\[
 \E_{\mu_{N_K,\gamma}}\Delta_K\le\E_{\nu_{K\mid r}}\Delta_K+2DF_\gamma(u_r).
\]
Letting first $K\to\infty$ and then $r\to\infty$ proves \eqref{ch26:eq:alternative-original-comparison}, with the same order of limits as in \cref{ch25:thm:original-loop-stitching}.

\paragraph{Step 3: consequences.}
For a test with bounded-Lipschitz norm, the difference of its expectations for the modified flow and for the Wilson flow is at most $\sqrt m$ times its Euclidean Lipschitz constant times $\E\Delta_K$, uniformly in $c$. By \cref{ch26:thm:tier-one}, the vector for the Wilson flow converges to its law under $\OrbitLaw$, which proves the uniform convergence in the bounded-Lipschitz distance. For a bounded continuous test $f$ with modulus of continuity $\varpi_f$ for the maximum norm on the compact range of the vector, Markov's inequality implies that the error is at most $\varpi_f(\eta)+2\norm f_\infty\E\Delta_K/\eta$ for every $\eta>0$. For the source functionals, we have
\[
 \sup_{\sum_i\abs{z_i}\le Z}\Bigl\lvert e^{\sum_iz_iW^c_{K,i}}-e^{\sum_iz_iW^0_{K,i}}\Bigr\rvert\le Ze^{DZ}\Delta_K,
\]
since both exponents are bounded by $DZ$ in absolute value and differ by at most $Z\Delta_K$. Combined with the convergence of the source functionals of the Wilson flow in \cref{ch26:thm:tier-one}, this implies the uniform convergence. The uniformity in $c$ covers every bounded deterministic sequence $c_K$.

The maps $\pi_K$ are those of \cref{ch26:thm:orbit-limit,ch26:thm:tier-one}; their definition does not involve $c$, so their law, gauge invariance, Borel measurability, energy tails, and compact containment are unchanged. For each determining coordinate,
\[
 \E\sup_c\bigl\lvert w_j(\pi_K)-W^c_{K,j}\bigr\rvert\le\E\bigl\lvert w_j(\pi_K)-W^0_{K,j}\bigr\rvert+\E\sup_c\bigl\lvert W^c_{K,j}-W^0_{K,j}\bigr\rvert\longrightarrow0,
\]
which is \eqref{ch26:eq:alternative-orbit-fidelity}. For every other finite list, \eqref{ch26:eq:alternative-original-comparison} and the identification of the limit of the Wilson-flow vector in \cref{ch26:thm:orbit-limit} identify its limit under the same $\OrbitLaw$; this identifies the law of the joint vector, not only its marginals. By \cref{ch26:thm:matched-paths,ch26:thm:tier-one}, all admissible approximations have the same limits for the Wilson flow, and applying the comparison to each of them proves the independence of the choice of approximation.
\end{proof}

\section{Energy and loop processes for the modified flows}\label{ch26:sec:alternative-observable-paths-addendum}

We now extend \cref{ch26:thm:actual-observable-paths} to the modified flows, jointly in $c\in[0,C_0]$ and $t\in[\tau,T]$, including the lattice energy. The loops are controlled by \cref{ch22:lem:alternative-uniform-handoff}; the new deterministic input is the comparison of the energies.

\begin{lemma}\label{ch26:lem:alternative-energy-handoff}
Fix $L>0$, $1/2<\alpha<2/3$, $0\le R,C_0<\infty$, $0<\tau<T<\infty$, finitely many characters $\chi_i$, and lengths $\ell_i^*>0$. Consider any initial configuration on the lattice of mesh $a=L/N$ whose flow data, on the common early time interval of \cref{ch21:thm:common-enhancement-alternative-flow}, have norm at most $R$, and let $U^c_a(t)=\Flowlat{N,c}_tU$ for $0\le c\le C_0$. Let $\ell_{i,a}$ be closed lattice paths of physical length at most $\ell_i^*$. There is a deterministic function $\omega_{R,C_0,\tau,T}(a)\to0$ as $a\to0$ such that, uniformly over all such configurations and paths,
\[
 \begin{split}
 \sup_{\substack{0\le c\le C_0\\\tau\le t\le T}}\Bigl\{&\bigl\lvert\mathsf E_a(U^c_a(t))-\mathsf E_a(U^0_a(t))\bigr\rvert\\
 &+\max_i\bigl\lvert\chi_i(\Hol_{\ell_{i,a}}U^c_a(t))-\chi_i(\Hol_{\ell_{i,a}}U^0_a(t))\bigr\rvert\Bigr\}\le\omega_{R,C_0,\tau,T}(a).
 \end{split}
\]
The maximum over an empty family of loops is zero. The function $\omega$ and the mesh thresholds depend only on the displayed data, the representations, and the margins of the charts and of the difference stencil, and not on the coupling or the depth of the hierarchy. No rate is asserted.
\end{lemma}

\begin{proof}
The assertion for the loops is \cref{ch22:lem:alternative-uniform-handoff}; we prove the assertion for the energy on the same configurations, uniformly in both $c$ and $t$. Fix $s>0$ smaller than $\tau$ and than the length of the common early time interval, with a positive waiting interval before $s$. By \cref{ch21:thm:common-enhancement-alternative-flow}, we have
\[
 \sup_{0\le c\le C_0}\norm{A^c_a(s)-A^0_a(s)}_{C_a^1}\longrightarrow0
\]
uniformly over the configurations, where $A^c_a$ is the solution in the damped gauge for the flow with parameter $c$. The bootstrap of \cref{ch22:thm:positive-window-bootstrap} bounds every fixed order of differences of the Wilson-flow solution on the waiting interval before $s$, and the equation of \cref{ch21:lem:wilson-local-algebra} bounds its time derivatives at each fixed order of differences by the next two orders.

Suppose that the assertion for the energy fails. Then there exist meshes $a_j\to0$, configurations, parameters $c_j\in[0,C_0]$, and times $t_j\in[\tau,T]$ with a fixed positive discrepancy of the energies. We interpolate the value and difference arrays of the Wilson-flow solution at time $s$ by piecewise multilinear interpolation. The bounds on the next differences give equicontinuity across the cells. Then the Arzel\`a--Ascoli theorem with a diagonal extraction gives uniform limits of the arrays of all orders, and discrete summation by parts identifies them as the derivatives of one smooth periodic one-form $b_s$. In particular, $\norm{A^0_{a_j}(s)-S_{a_j}b_s}_{C_{a_j}^1}\to0$, and by the early comparison, the same convergence holds for all $c\in[0,C_0]$, uniformly.

We apply \cref{ch21:thm:continuum-atlas} to the single field $b_s$ up to time $T-s$, with at least five derivatives and strict chart margins. This gives a finite reference family, whose fixed gauge transformations we sample at the transition times. Next, \cref{ch22:lem:alternative-smooth-reference} applies on the consecutive intervals, for $c=0$ and for every $c\le C_0$. If the initial errors are $\eta_j\to0$, this lemma gives errors at most $C(\eta_j+a_j)\to0$ in $C_{a_j}^1$ throughout the reference solutions. At a transition time, the fixed smooth gauge transformation $k$ changes the $C_a^1$ norm by a bounded factor on the chart, since $a^{-1}\Log(k(x)e^{aA_i(x)}k(x+ae_i)^{-1})$ extends smoothly to $a=0$. Thus the errors propagate across every transition, with constants uniform in $c$.

On each interval, both lattice representatives have a common bound on their $C_a^1$ norms, and their distance tends to zero. By the Lipschitz estimate of \cref{ch26:lem:lattice-energy-supplier}, which is uniform in the mesh, the difference of their energies is at most this distance times a fixed constant. By the gauge invariance of $\mathsf E_a$, these are the energies of the two flows, also at the transition times. This contradicts the assumed discrepancy at $t_j$. Therefore the supremum over the configurations, $c$, and $t$ defines a function of $a$ that tends to zero, and combining it with the function for the loops proves the lemma. The only reference solutions used for a hypothetical offending sequence are those of its extracted smooth limit $b_s$, so no derivatives of finite-scale reconstructions of growing index enter the constants.
\end{proof}

\begin{theorem}\label{ch26:thm:bounded-quartic-observable-paths}
Work in the setting of \cref{ch26:thm:bounded-quartic-flow-universality}; in particular $\gamma\in(0,1]$ is fixed. Fix $0\le C_0<\infty$, $0<\tau<T<\infty$, loops $\ell_1,\dots,\ell_m$ with admissible approximations $(\ell_{i,K})_K$ fixed in time, and characters $\chi_1,\dots,\chi_m$. Under the Wilson measure $\mu_{N_K,\gamma}$ let
\[
 U^c_K(t)=\Flowlat{N_K,c}_tU,\qquad W^c_{K,i}(t)=\chi_i\bigl(\Hol_{\ell_{i,K}}U^c_K(t)\bigr).
\]
Then
\begin{equation}\label{ch26:eq:alternative-energy-path-comparison}
 D_K=\sup_{\substack{c\in[0,C_0]\\t\in[\tau,T]}}\Bigl\{\bigl\lvert\mathsf E_{a_K}(U^c_K(t))-\mathsf E_{a_K}(U^0_K(t))\bigr\rvert+\max_i\bigl\lvert W^c_{K,i}(t)-W^0_{K,i}(t)\bigr\rvert\Bigr\}\longrightarrow0
\end{equation}
in $\mu_{N_K,\gamma}$-probability. The random continuous fields $(c,t)\mapsto(\mathsf E_{a_K}(U^c_K(t)),(W^c_{K,i}(t))_i)$ converge in distribution in $C([0,C_0]\times[\tau,T];\R\times\C^m)$, with the uniform norm, to the field that does not depend on $c$ and has the time path
\[
 t\longmapsto\bigl(E_L(X(t)),(W_{\ell_i,\chi_i,t}(X))_i\bigr),\qquad X\sim\OrbitLaw.
\]
Moreover $\E_{\mu_{N_K,\gamma}}\sup_{c,t}\max_i\abs{W^c_{K,i}(t)-W^0_{K,i}(t)}\to0$. The number $C_0$, the time interval, and the observables are fixed before $K\to\infty$, and the convergence moduli have the dependence described in item (7) of \cref{ch01:conv:constants}, with these additional data.
\end{theorem}

The theorem asserts convergence in probability of the energy discrepancy, not convergence of its expectation: only the indicator of the event $\{D_K>\eta\}$ is transferred from the conditioned measures.

\begin{proof}
We first recall the tightness of the norm of the flow data under the conditioned measures, then apply \cref{ch26:lem:alternative-energy-handoff} on the event where this norm is bounded and transfer the probability of the complementary event, and finally deduce the convergence of the fields.

\paragraph{Step 1: tightness of the flow data.}
Fix $r\ge r_0$, write $u_r=n_*B^r$ and $\nu_{K\mid r}=\mu_{N_K,\gamma}(\,\cdot\mid S_{N_K,u_r,\gamma})$. In the joint realization of \cref{ch25:thm:finite-mesh-prefix-control}, the field reconstructed at the finest scale is gauge equivalent to $U$, whose marginal is $\nu_{K\mid r}$. Let $x_j$ be the linear heat evolutions, on the finest lattice, of the cardinal interpolations of the fields reconstructed at the scales $j$, and $y_j=\Duhamel{a_K}(x_j,x_j)$, as in \cref{ch25:thm:finite-mesh-prefix-control}. The tightness \eqref{ch26:eq:properties-radius-tightness} of $\mathsf R_{K\mid r}=\Xnorm\alpha{a_K}(x_{K-r})+\Ynorm\alpha{a_K}(y_{K-r})$ is part of \cref{ch25:thm:finite-mesh-prefix-control}; we recall the argument, since it uses only finite-scale reconstructions. \Cref{ch23:lem:four-piece-increment} gives the exact identity
\[
 (x_k,y_k)-(x_{h-1},y_{h-1})=\Bigl(\sum_{j=h}^kd_j,\ \sum_{j=h}^k\bigl\{\Polarized{a_K}(x_{j-1},d_j)+\Duhamel{a_K}(d_j,d_j)\bigr\}\Bigr),\qquad d_j=x_j-x_{j-1},
\]
where $\Polarized{a}(u,v)=\Duhamel a(u,v)+\Duhamel a(v,u)$. By the estimate for the linear heat evolution in \cref{ch25:thm:all-prefix-first-grade} and the two tail estimates in \cref{ch25:thm:both-enhanced-tails}, this difference is small in probability as $h\to\infty$, uniformly in the remaining depth. For each fixed $h$, the arrays of the field reconstructed at scale $h-1$ range over a bounded finite-dimensional set, by the construction of the reconstruction maps and the cutoffs on the normalized fluctuation variables, and their cardinal interpolations have bounded derivatives of every fixed order. Using the estimates for cardinal interpolation and the heat semigroup in \cref{ch13:lem:cardinal-columns,ch13:lem:heat-and-chaining}, we bound $x_{h-1}$ and its fixed differences on every finer lattice. The exact shifted quadratic term of \cref{ch21:lem:wilson-local-algebra}, the contraction of the heat semigroup, and the Duhamel integral then bound $y_{h-1}$ and its first difference by $C_ht$. Hence the norm of the flow data of the field reconstructed at scale $h-1$ has a deterministic bound $C_h$, independent of the finest mesh. We choose $h$ so that the probability that the difference above exceeds one is less than a given $\varepsilon>0$, and then a bound $R>C_h+1$. The finitely many remaining depths have bounded arrays and are included by enlarging $R$. This proves \eqref{ch26:eq:properties-radius-tightness} at the fixed $r$ and $\gamma$. Restricting the horizon to the common early time interval does not increase the norm.

\paragraph{Step 2: the discrepancy.}
The flows are gauge equivariant and the energies and Wilson loops are gauge invariant. On the event $\{\mathsf R_{K\mid r}\le R\}$, \cref{ch26:lem:alternative-energy-handoff} implies that $D_K\le\omega_R(a_K)$. The random variable $D_K$ is Borel, since the finite flow and its dependence on $c$ and on the initial configuration are continuous, so the supremum over $(c,t)$ equals the supremum over a countable dense set. For every fixed $\eta>0$ and all sufficiently large $K$, we have $\omega_R(a_K)<\eta$ and hence
\[
 \nu_{K\mid r}\{D_K>\eta\}\le\nu_{K\mid r}\{\mathsf R_{K\mid r}>R\}.
\]
Applying the last inequality in \eqref{ch26:eq:conditioning-inequality} to the event $\{D_K>\eta\}$, and using \cref{ch20:thm:literal-payment} with the coupling bound one, we obtain
\[
 \limsup_{K\to\infty}\mu_{N_K,\gamma}\{D_K>\eta\}\le\sup_{K\ge r}\nu_{K\mid r}\{\mathsf R_{K\mid r}>R\}+F_\gamma(u_r),\qquad F_\gamma(u_r)\longrightarrow0.
\]
Letting first $R\to\infty$ at the fixed $r$ and then $r\to\infty$ proves \eqref{ch26:eq:alternative-energy-path-comparison}.

\paragraph{Step 3: convergence of the fields.}
The finite flow is smooth in $(c,t)$ on its compact time interval, so each field is continuous. By \cref{ch26:thm:actual-observable-paths}, the path of the Wilson flow, $c=0$, converges in distribution. Its image under the continuous map that sends a time path to the field that is constant in $c$ therefore converges to the stated field. With the maximum norm on $\R\times\C^m$, the uniform distance between the field for the modified flows and this image is at most $D_K$. For a test $f$ with bounded-Lipschitz norm, the difference of the two expectations is at most $\Lip(f)\eta+2\norm f_\infty\mu_{N_K,\gamma}\{D_K>\eta\}$, which proves convergence for such tests. For bounded continuous tests, we also need the compact containment of the paths of the Wilson flow. It follows from the bounds on the values and the Lipschitz bound in time of \cref{ch26:lem:positive-window-observable-modulus}, with the same localization to $\{\mathsf R_{K\mid r}\le R\}$ and the same removal of the conditioning as in Step~2. By a finite covering argument, a bounded continuous test is uniformly continuous between the points of a compact set and all sufficiently nearby paths, and outside the compact set we use the bound on the test. This proves the convergence in distribution of the fields. Finally, the supremum of the loop discrepancy is bounded by twice the largest dimension of the representations, so its convergence to zero in probability implies the convergence of its expectation.
\end{proof}

\begin{remark}\label{ch26:rem:modified-flow-scope}
The results concern parameters $c$ in a bounded interval and fixed positive observation times. No assertion is made for unbounded $c_K$, for other modifications of the flow, for observation times tending to zero with the lattice spacing, or for different equivalence classes $[n]_M$, and no rate and no uniformity as $\gamma\to0$ is asserted. Statements formulated only in terms of $\OrbitLaw$, such as those in \cref{ch29:chapter,ch30:chapter,ch31:chapter,ch32:chapter}, concern the same measure; the theorems above do not give new proofs of the estimates at finite cutoff on which those statements rest.
\end{remark}

\begin{proof}[Proof of \cref{s2:thm:further,s2:thm:altflow}]
The measure $\lambda=\lambda_{L,\gamma,[n]_M}$ and the maps $\pi_k$ are those of \cref{ch26:thm:full-M-ladder}. Part~(1) of \cref{s2:thm:further} is the assertion along the full sequence $nM^k$ in \cref{ch26:thm:actual-observable-paths}, proved in \cref{ch26:sec:properties-full-sequence}. Part~(2) is the assertion under the Wilson measures along $nM^k$ in \cref{ch26:thm:sobolev-image-limit}. Part~(3) is \cref{ch26:thm:spatial-center-symmetry}, applied to $\lambda_{L,\gamma,[n]_M}$ as shown in \cref{ch26:sec:properties-full-sequence}; the winding vectors $w(\ell_j)$ of that theorem are the vectors $\nu(\ell_j)$ of \cref{s2:thm:further}. Part~(4) is \eqref{ch26:eq:dilated-orbit-law} in \cref{ch26:thm:exact-L-dilation}. Part~(5) is \cref{ch26:thm:positive-coupling-uniform-UV}. Items (1)--(3) of that theorem, together with its assertion along the full sequence, give the uniform convergence of finite vectors in the bounded-Lipschitz distance and the choice of maps independent of $\gamma\in I$ for which the convergence in \cref{s2:thm:main}(3) and the tightness in \cref{s2:thm:main}(4) hold uniformly. Item (4) gives the weak continuity of $\gamma\mapsto\lambda_{L,\gamma,[n]_M}$ on $(0,\infty)$ for both topologies. \Cref{s2:thm:altflow} is \cref{ch26:thm:bounded-quartic-flow-universality,ch26:thm:bounded-quartic-observable-paths}, along the sequence $N_K=n_*B^K$ of \cref{ch26:thm:tier-one}.
\end{proof}

\backmatter
\setlength{\bibsep}{3pt plus 1pt minus 1pt}

\end{document}